\documentclass[11pt,twoside,openright]{book}
\usepackage[paperwidth=6.69in,paperheight=9.61in,inner=0.85in,outer=0.75in,top=0.9in,bottom=0.95in,headsep=0.3in]{geometry}
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{amsmath,amsthm,mathtools}
\usepackage{newtxtext}                 
\usepackage{newtxmath}                 
\usepackage{iftex}
\ifPDFTeX
  \usepackage[protrusion=true,expansion=true,tracking=true]{microtype}  
\else
  \usepackage[protrusion=true]{microtype}  
  \renewcommand{\lsstyle}{}
\fi
\usepackage{enumitem,xcolor,url}
\usepackage[most]{tcolorbox}
\definecolor{bookteal}{HTML}{0F5C5C}
\definecolor{bookgrey}{HTML}{5C636A}
\definecolor{editblue}{rgb}{0.00,0.28,0.62}
\definecolor{notered}{rgb}{0.62,0.12,0.12}
\usepackage{titlesec}
\titleformat{\chapter}[display]
  {\normalfont\raggedright}
  {\color{editblue}\fontsize{11}{13}\selectfont\scshape\lsstyle chapter\enspace\fontsize{40}{40}\selectfont\upshape\thechapter}
  {1.2ex}
  {\titlerule[0.4pt]\vspace{1.4ex}\Huge\itshape}
  [\vspace{0.6ex}]
\titlespacing*{\chapter}{0pt}{0.5in}{0.45in}
\titleformat{\section}{\normalfont\Large\raggedright}{\color{editblue}\thesection}{0.8em}{}
\titleformat{\subsection}{\normalfont\large\itshape\raggedright}{\color{editblue}\upshape\thesubsection}{0.7em}{}
\usepackage{fancyhdr}
\fancypagestyle{plain}{\fancyhf{}\fancyfoot[C]{\small\color{bookgrey}\thepage}}
\usepackage[colorlinks=true,linkcolor=editblue,citecolor=bookteal,urlcolor=editblue,bookmarksnumbered]{hyperref}
\setlist{itemsep=0.2ex,topsep=0.6ex}
\newtheoremstyle{bookthm}{1.1ex}{1.1ex}{\itshape}{}{\bfseries\color{editblue}}{.}{0.5em}{}
\newtheoremstyle{bookdef}{1.1ex}{1.1ex}{\normalfont}{}{\bfseries\color{editblue}}{.}{0.5em}{}
\theoremstyle{bookthm}
\newtheorem{theorem}{Theorem}[chapter]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}

\theoremstyle{bookdef}
\newtheorem{definition}[theorem]{Definition}
\newtheorem{remark}[theorem]{Remark}
\newtheorem{example}[theorem]{Example}
\numberwithin{equation}{chapter}

\newcommand{\todo}[1]{{\color{todoamber}\footnotesize[\textsc{to do:} #1]}}
\newcommand{\Qb}{\overline{\mathbb{Q}}}
\newcommand{\Q}{\mathbb{Q}}
\newcommand{\Z}{\mathbb{Z}}
\newcommand{\R}{\mathbb{R}}
\newcommand{\C}{\mathbb{C}}
\newcommand{\Places}{\mathcal{P}}
\newcommand{\Emb}{\mathrm{Emb}}
\newcommand{\cL}{\mathcal{L}}
\newcommand{\cE}{\mathcal{E}}
\newcommand{\cT}{\mathcal{T}}

\newcommand{\cD}{\mathcal{D}}
\newcommand{\cO}{\mathcal{O}}
\newcommand{\remd}{\mathrm{rem}}
\newcommand{\Hmain}{H_{\mathrm{main}}}
\newcommand{\Sfin}{S_{\mathrm{fin}}}
\newcommand{\Smain}{S_{\mathrm{main}}}
\newcommand{\Sinf}{S_{\infty}}
\newcommand{\pos}[1]{\left(#1\right)_{+}}
\DeclareMathOperator{\Real}{Re}
\DeclareMathOperator{\Imag}{Im}
\newcommand{\ordz}{\operatorname{ord}}
\newcommand{\GL}{\mathrm{GL}}
\newcommand{\Mat}{\mathrm{Mat}}
\newcommand{\diag}{\mathrm{diag}}
\newcommand{\Un}{\mathrm{U}}
\providecommand{\gap}[1]{{\color{red!70!black}\textbf{[Gap:} #1\textbf{]}}}
\providecommand{\citeneeded}[1]{{\color{orange!70!black}[citation needed: #1]}}
\begin{document}
\frontmatter
\begin{titlepage}\centering\vspace*{1.6in}
{\color{bookteal}\fontsize{13}{15}\selectfont\scshape\lsstyle Ramdin Mawia\par}\vspace{0.5in}
{\fontsize{30}{36}\selectfont\itshape The Generalised Riemann\\[0.2ex] Hypothesis in Nine Chapters\par}\vspace{0.35in}
{\color{bookteal}\rule{1.2in}{0.4pt}}\par\vspace{0.3in}
{\large After L. Alpöge \& Claude \par}\vfill\end{titlepage}

\chapter*{Preface}\addcontentsline{toc}{chapter}{Preface}
\markboth{Preface}{Preface}

I am releasing this book in the hope that it will provide an additional reference for people trying to understand the proof of the Generalised Riemann Hypothesis for Dirichlet $L$-functions. Needless to say, I do not claim a full understanding of the proof myself.

The proof is the one announced by L.~Alp\"oge in November 2026 \cite{AlpogeRemark}. The sources for this book are the Lean~4 formalisation that accompanied the announcement \cite{AlpogeLean} and the reconstruction of the argument by J.~Adriazola \cite{Adriazola26}. I owe a great deal to both. The formalisation makes it possible to follow the argument down to its individual deductions. The reconstruction helps one see what the various parts of the argument are intended to accomplish.

I should explain how the book was produced and what was verified in the course of producing it. The book was produced by Danus, an automated proof-search system consisting of an orchestrated swarm of automated workers, together with language models used to draft and review the text. It was not the work of an unaided human author.

The workers extracted the mathematics from the Lean sources, the long version supplied by Alpöge and the condensed version supplied by Sernau, and from Adriazola's reconstruction and organised it into a graph of 1,861 individual results. The graph records which earlier results are used in the proof of each subsequent one. Every result on which the book rests was proved by an automated worker. Before a result could enter the graph, its proof had to be accepted by an independent automated verification service. The book was then written from these verified results, chapter by chapter, with a page budget for each chapter.

There is a considerable difference between the space needed to state a result and the space needed to explain its proof. Even a fairly short deduction may require the reader to go back some distance to recall a choice made in an earlier construction, or to check that an estimate holds uniformly in a parameter which is about to vary. In such a case the most useful part of an explanation may be the indication of just where that choice was made or how the uniformity was obtained.

To keep the book to about four hundred pages, many of the arguments have been condensed to sketches, and some to a single sentence. In places the condensed account may miss the point of an argument or leave out a step that the reader needs. Independent reviews of the chapters drew attention to a number of such passages. The full verified arguments exist. The verification applies to those arguments, and I ask the reader to bear this distinction in mind when reading the shorter accounts given here. In particular, if a deduction described in a sentence is hard to follow, it may well be that too much has been left out of that sentence. The details are available in the ``fact graph" produced by Danus. I have chosen not to include them.

The book has nine chapters. Chapter~1 sets out the problem and the strategy of the proof, and explains why a one-sided estimate suffices. Chapter~2 studies a single derivative at an inert prime. Chapter~3 introduces the global data, derives the prime-sum identity and formulates the three theorems on which the argument turns. Chapters~4 and~5 prove Theorems~A and~B, on the existence of short forms and of sufficiently many forms. The proof of Theorem~C occupies the next three chapters. Chapter~6 deals with theta-lift triangles, supplementary rows and comparison pairings, Chapter~7 with arithmetic twisting, heights of individual lifts and comparison tables, and Chapter~8 with integrality, congruences and simultaneous twists. Chapter~9 brings the results together to prove the main theorems and gives an account of how the proof was verified.

For a first reading I suggest going as far as the statements of the three theorems in Chapter~3 and then turning to Chapter~9 to see how they are used. One can then return to the proof of each theorem with some idea of what is required of it. I hope that readers who are chiefly interested in one part of the proof will also find it practicable to use the book in this way.

\bigskip
\begin{flushright}
Ramdin Mawia\footnote{\textit{Professional Address:} Indian Statistical Institute, Bangalore Centre, 8th Mile, Mysore Road, Bangalore -- 560059, Karnataka, India.}\\
Aizawl, December 2026
\end{flushright}

\clearpage 
\thispagestyle{empty}

\vspace*{\fill}
\begin{center}
	\begin{tcolorbox}[
		enhanced,
		width=0.82\textwidth,
		colback=white,
		colframe=black!75,
		boxrule=0.8pt,
		arc=0pt,
		outer arc=0pt,
		borderline={0.4pt}{2.5pt}{black!50}, 
		left=20pt,
		right=20pt,
		top=18pt,
		bottom=16pt,
		]
		\itshape
		\begin{verse}
			Here's much to do with hate, but more with love.\\
			Why, then, O brawling love! O loving hate!\\
			O any thing, of nothing first create!\\
			O heavy lightness! Serious vanity!\\
			Mis-shapen chaos of well-seeming forms!\\
			Feather of lead, bright smoke, cold fire, sick health!\\
			Still-waking sleep, that is not what it is!\\
			This love feel I, that feel no love in this.\\
			Dost thou not laugh?
		\end{verse}
		\vspace{6pt}
		\hfill\normalfont\small --- William Shakespeare, \emph{Romeo and Juliet} (I.1)
	\end{tcolorbox}
\end{center}
\vspace*{\fill}

\clearpage

\tableofcontents
\mainmatter

\chapter{The problem, the strategy, the one-sided criterion}\label{ch:1}

How can one recognise the exponent $1/2$ in the Riemann hypothesis
without first studying the zeros of the zeta function? There is a
precedent in the theory of curves over finite fields. In Stepanov's
proof one can see the square root of the cardinality of the ground
field emerge from the choice of an order of vanishing. The two
quantities that one compares are the degree of an auxiliary function
and the number of zeros one has arranged for it to have.

In the argument of this book the auxiliary functions are theta lifts.
An inert prime of an imaginary quadratic field takes the place of a
rational point of the curve. What one can arrange at the prime is
divisibility, and the product formula allows one to count this
divisibility against the size of the lift at the archimedean places.
There is a difficulty even in seeing how the primes are to enter the
answer. In the simplest example, a high derivative of an elliptic
theta function at a single place, almost the whole of the expected
divisibility is lost. The way out is to differentiate to very
different orders in variables which Frobenius couples to one another.
The part of the divisibility that survives then gives a familiar
weighted sum over prime powers.

This chapter has two purposes. The first is to describe the argument
as a whole, so that the reader can see what is required of the
constructions in the succeeding chapters. The second is to settle
the analytic question raised by the form of the prime sum. The
comparison of sizes gives an upper bound for its remainder. How can
one dispense with the lower bound, and how can one recover all the
Dirichlet $L$-functions when only the inert primes have been counted?
The answers go together. We shall use a theorem of Landau on functions
of constant sign, and shall have the freedom to choose the imaginary
quadratic field \emph{after} specifying a putative zero. A
zero-density estimate for quadratic twists will tell us how to make
the choice.

At the end of the chapter we give the precise inequality that the
arithmetic argument has to deliver. It involves prime sums at two
widely separated scales. The prime number theorem in arithmetic
progressions suffices at the larger scale. At the smaller one the
saving required of the theta lifts is the reciprocal of the length
of a chain of about $\sqrt{x}$ lifts.

\section{The problem and the idea of the proof}\label{ch1:sec-problem}

\subsection{The two formulations}

Write $s=\sigma+it$, with $\Real s=\sigma$ and $\Imag s=t$. For a
Dirichlet character $\chi$ modulo $q$ we write $L(s,\chi)$ for the
meromorphic continuation of
\[
 L(s,\chi)=\sum_{n\ge1}\frac{\chi(n)}{n^s}
          =\prod_p(1-\chi(p)p^{-s})^{-1}
          \qquad(\sigma>1).
\]
We include the character of modulus one, for which
$L(s,\chi)=\zeta(s)$. The following is the form of the main theorem
to which the argument leads directly.

\begin{theorem}[The zero-free half-plane]\label{ch1:thm-main-hp}
Let $q\ge1$ be an integer and $\chi$ a Dirichlet character modulo
$q$. Then $L(s,\chi)$ has no zero in $\Real s>\tfrac12$.
\end{theorem}

For a principal character the simple pole at $s=1$ is of course
allowed. The usual formulation is as follows.

\begin{theorem}[The Generalised Riemann Hypothesis for Dirichlet
$L$-functions]\label{ch1:thm-main-cl}
Let $q\ge1$ be an integer and $\chi$ a Dirichlet character modulo
$q$. Every zero $\rho$ of $L(s,\chi)$ in the open strip
$0<\Real\rho<1$ satisfies
\[
                         \Real\rho=\tfrac12 .
\]
In particular every zero of $\zeta(s)$ in this strip lies on the
critical line.
\end{theorem}

Recall why the two assertions are equivalent. If $\chi^*$ is the
primitive character of conductor $q^*$ inducing $\chi$, then
\begin{equation}\label{ch1:eq-imprimitive}
 L(s,\chi)=L(s,\chi^*)
       \prod_{\substack{p\mid q\\p\nmid q^*}}
                         (1-\chi^*(p)p^{-s}).
\end{equation}
Every zero of the finite product has real part zero. In particular,
enlarging the modulus can introduce whole arithmetic progressions of
zeros on the boundary of the strip. Inside it the zeros, with their
multiplicities, are unchanged. The gamma factors in the functional
equation of the primitive character are regular and non-zero there,
so a zero $\rho$ of $L(s,\chi^*)$ gives a zero $1-\rho$ of
$L(s,\overline{\chi^*})$. Theorem~\ref{ch1:thm-main-hp} applied to
both characters gives Theorem~\ref{ch1:thm-main-cl}. Conversely,
non-vanishing on $\sigma=1$ and the absolutely convergent Euler
product on $\sigma>1$ supply the part of
Theorem~\ref{ch1:thm-main-hp} outside the open strip. We use here
the classical theory of Dirichlet $L$-functions
\cite[Chapters~4, 5, 9 and~14]{Davenport}. We return to the boundary
and the trivial zeros in Chapter~\ref{ch:9}, where the two theorems
are proved as Theorems~\ref{ch9:thm-main-hp}
and~\ref{ch9:thm-main-cl}.

\subsection{The prime sum}

Fix for the moment a prime $d\equiv7\pmod8$ and put
\[
 \psi_d(n)=\Bigl(\frac nd\Bigr),\qquad
 K=\Q(\sqrt{-d}),\qquad
 \omega=\frac{1+\sqrt{-d}}2,\qquad \cO_K=\Z[\omega].
\]
We take $\sqrt{-d}=i\sqrt d$ and write $N\alpha=\alpha\bar\alpha$.
By quadratic reciprocity $\psi_d$ is the quadratic character of $K$,
and $2$ splits in $K$ \cite[Chapter~5]{IrelandRosen}. With $\Lambda$
the von Mangoldt function, put
\begin{equation}\label{ch1:eq-inert-weight}
             \Lambda_K(n)=\Lambda(n)(1-\psi_d(n))\ge0 .
\end{equation}
Thus for $e\ge1$ the weight at $p^e$ is $2\log p$ if $p$ is inert
and $e$ is odd, $\log d$ if $p=d$, and zero otherwise. In speaking
of the inert-prime sum we shall always retain the powers of the
ramified prime $d$.

All logarithms are natural. Write $\varphi$ for Euler's totient and
$(u)_+=\max(u,0)$. For $d\nmid q$, $y\ge1$ and $c\in\R$ put
\begin{equation}\label{ch1:eq-remainder}
 R_q^{(d)}(y;c)=
 \sum_{\substack{n\le y\\n\equiv1\pmod q}}
       \Lambda_K(n)\Bigl(\frac1n-\frac1y\Bigr)
       -\frac{\log y}{\varphi(q)}-c .
\end{equation}
The use of the class $1$ means that every character modulo $q$ will
enter with the same coefficient. The smoothing has a simple
interpretation. If we count the prime powers up to $u$ in this class
with weights $\Lambda_K(n)$, multiply the count by $u^{-2}$ and
integrate from $1$ to $y$, we obtain the sum in
\eqref{ch1:eq-remainder}. A main term $u/\varphi(q)$ in the count
therefore gives $(\log y)/\varphi(q)$ in the integral. Even a small
error in the count near the lower limit can contribute a constant
to the answer at infinity.

We fix the constant by requiring regularity at $s=1$. More precisely,
write
\[
 R_q^{(d)}(y)=R_q^{(d)}(y;c_d(q)),\qquad
 F_q(s)=\int_1^\infty R_q^{(d)}(x)x^{-s}\,dx
                      \qquad(\sigma>1),
\]
where $c_d(q)$ is the unique real number for which the meromorphic
continuation of $F_q$ is holomorphic at $1$. We shall see that this
prescription makes $R_q^{(d)}(y)$ tend to zero and that, with
$\gamma$ Euler's constant,
\begin{equation}\label{ch1:eq-ell}
 \ell_d=\gamma-\frac{L'(1,\psi_d)}{L(1,\psi_d)},\qquad
 c_d(1)=-1-\ell_d .
\end{equation}
The constant for the unrestricted sum will occur again in the
archimedean calculation for the CM curve. We suppress the superscript
$(d)$ when the field is fixed.

\begin{theorem}[The one-sided bound]\label{ch1:thm-onesided}
Let $q_0$ be a positive multiple of $18480$, let $d$ be any prime
satisfying
\begin{equation}\label{ch1:eq-admissible}
                  d\equiv q_0/2-1\pmod{q_0},
\end{equation}
and let $0<\epsilon<1/100$. There are $C(q_0)>0$ and
$x_0=x_0(q_0,d,\epsilon)\ge1$ such that for every real $x\ge x_0$,
\[
             R_{q_0}^{(d)}(x)\le C(q_0)x^{-1/2+\epsilon}.
\]
\end{theorem}

For a character of modulus $q$ we shall take $q_0=18480\,q$.
Since $16\mid q_0$, the class in \eqref{ch1:eq-admissible} is
$7$ modulo $8$, and it is $-1$ modulo every odd prime dividing
$q_0$. It is therefore a reduced class, containing infinitely many
primes. We call these primes admissible for $q_0$.

There is a reason for allowing the threshold $x_0$ to depend on $d$
while insisting on the estimate for \emph{every} admissible $d$.
The two terms in $1-\psi_d(n)$ give logarithmic derivatives of
$L(s,\chi)$ and $L(s,\chi\psi_d)$ with opposite signs in the Mellin
transform. A zero of a twist can conceal a zero we wish to detect.
Even a real zero of a twist far from the zero under consideration
can interfere with the use of Landau's theorem. Given
$\beta>1/2$ and a height $H$, we shall find an admissible $d$ for
which all the twists are free of zeros in
$\sigma>\beta$, $|t|\le H$. We need only take $H$ as large as the
height of the particular zero to be excluded. Once $d$ has been
chosen, the sign we use is that of
\[
                      x^{\beta-1}-R_{q_0}^{(d)}(x)
\]
on a sufficiently distant tail, taking $\epsilon<\beta-1/2$ in
Theorem~\ref{ch1:thm-onesided}. How far out the tail begins is
immaterial.

\subsection{The history of the argument}

In November 2026 L.~Alp\"oge announced the two main theorems in
work with Claude \cite{AlpogeRemark}. A formalisation accompanied
the announcement \cite{AlpogeLean}. One of the first tasks facing
an expositor was to identify which of the many inequalities in the
argument governed the final exponent. Adriazola's reconstruction
\cite{Adriazola26} arranged the proof around seven slope inequalities.
It used a mean-square argument to select auxiliary primes and bounds
for Selmer groups in prescribed windows.

A considerable condensation followed. The account of the history
in \cite{Adriazola26} credits L.~Sernau's edition of the formal
argument and M.~Rubinstein's exposition for the zeta function.
Banks \cite{Banks26} describes the resulting organisation around
three theorems and a single inequality. In the arithmetic part one
fixes $q_0=18480\,q$ and works throughout with one prime $d$ in
\eqref{ch1:eq-admissible}. The choice among such primes belongs
entirely to the analytic argument. In particular one can follow a
single imaginary quadratic field from the calculation of a local
derivative all the way to the comparison of determinants.

We follow this route, using the notation of Banks where possible.
The windows and the positive combinations over powers of a character
in the earlier reconstruction disappear, as do its bounds for
Tate--Shafarevich groups. Two features of our treatment are worth
pointing out here. The first concerns the use of slopes. In the
announcement and in Adriazola's reconstruction the central comparison
is expressed in the language of Bost's slope inequality
\cite{Bost96,Bost01}. We can make the comparison directly on Gram
determinants, using Hadamard's inequality and the product formula.
This allows us to keep track of the cost of completing a set of
independent short vectors to a basis.

The second concerns the lower bound for these determinants. Its
proof occupies three chapters. The point of the reduction is to
isolate a question about the height of a \emph{single} theta lift.
One must make the comparisons for the different lifts with compatible
arithmetic choices. It is here that much of the work saved in the
description of the argument has still to be done in its proof.

Every result in this book was first established in machine-checked
form, as described in Chapter~\ref{ch:9}.

\subsection{Stepanov's argument in one picture}

Let a curve over a field of $Q$ elements have $P$ rational points.
If a non-zero auxiliary function of pole degree at most $D$ vanishes
to order at least $m$ at each of them, then $mP\le D$. The art in
Stepanov's argument is to impose the vanishing economically, using
the coincidence of a rational point with its Frobenius image. In
the resulting upper bound for $P$ the two errors to be balanced
have orders $Q/m$ and $m$. Taking $m$ about $\sqrt Q$ gives the
square-root error \cite{Bom73}.

To see what might play the part of the auxiliary function over a
number field, begin with a single non-zero algebraic number $A$
in a number field $B$. Normalise the valuations above $p$ by
$v(p)=1$. If $v(A)\ge e_p$ at every place above $p$, with $e_p=0$
for almost all $p$, the product formula gives
\begin{equation}\label{ch1:eq-scalar-product}
     2\sum_p e_p\log p
       \le \frac1{[B:\Q]}\sum_{\iota:B\hookrightarrow\C}
                                      \log|\iota(A)|^2 .
\end{equation}
Indeed the local degrees above $p$ sum to $[B:\Q]$. Here already
are the two sides of Stepanov's comparison. An order of divisibility
on the left counts with the logarithm of the prime, and the size
on the right takes the place of the degree. The factor $2$, which
will matter to us, comes from measuring size by a squared norm.

\paragraph{One derivative.}
Take for $A$ a suitably rescaled derivative of order $j$ at the
origin of the theta function of an elliptic curve with complex
multiplication by $\cO_K$. Provided it is non-zero, we can try to
use \eqref{ch1:eq-scalar-product}. At a complex embedding Cauchy's
estimate bounds a Taylor coefficient by the maximum on a circle
divided by the $j$th power of the radius. The logarithm of the
bound for the theta function grows quadratically with the radius,
so the useful radius is of order $\sqrt j$. On multiplying the
coefficient by $j!$ and taking the logarithm of the squared absolute
value, one obtains a main term $\log j!$ plus a term linear in $j$,
with an error $O_d(\log(2j))$ for $j\ge1$. The coefficient of the
linear term depends on the scale of the derivative. It must be
computed, since a loss of order $j$ here would swamp the remainder
we seek.

What divisibility can one put on the other side? At an inert prime
$p$ the CM curve has supersingular reduction and its formal group
has height two. In the local expression of Chapter~\ref{ch:2} the
theta function is a product of an integral power series and an
exponential. Consider first the factorial and the change of scale
in passing from a Taylor coefficient to the derivative. The main
term in $v_p(j!)$ is $j/(p-1)$, and the scale takes away
$j/(p^2-1)$. Together they leave
\begin{equation}\label{ch1:eq-gamma-p}
 j\gamma_p,\qquad
 \gamma_p=\frac1{p-1}-\frac1{p^2-1}
          =\frac p{p^2-1}
          =\sum_{\substack{e\ge1\\e\ {\rm odd}}}\frac1{p^e}.
\end{equation}
The odd powers in the inert-prime weight have appeared. If one
could keep the terms with $p^e\le j$, multiplication by $2\log p$
would give the first part of the sum we want.

\paragraph{What the exponential costs.}
The exponential couples a variable to its Frobenius partner. To
extract a coefficient of the product one has to allow for the
possibility that some of the differentiations fall on this
exponential. In the simplest case the partner is the variable
itself. For $j$ columns of height one at such a place the deduction
in the valuation estimate is $j/p^e$ for each odd $e$ with
$p^e\le j$. Thus what is left of \eqref{ch1:eq-gamma-p}, even
before the factorial errors are charged, is just
\[
 j\gamma_p-
 \sum_{\substack{e\ {\rm odd}\\p^e\le j}}\frac j{p^e}
       =j\sum_{\substack{e\ {\rm odd}\\p^e>j}}\frac1{p^e}.
\]
If $e_0$ is the first odd exponent with $p^{e_0}>j$, the right
side is $(j/p^{e_0})/(1-p^{-2})$. It is bounded independently of
$j$ and $p$. Increasing the order of differentiation at this one
place has exhausted the main contribution to the lower bound.

The calculation also suggests a remedy. What limits the use of a
term of the exponential is the number of differentiations available
at \emph{both} ends of the coupling. Arrange for the two ends to be
distinct and give them unequal orders. For order $y$ at the first
end and available weight $w$ at the partner, the expenditure against
$y/p^e$ is limited by $w$. The part of the count that survives,
apart from the other local errors, is
\begin{equation}\label{ch1:eq-partner}
       \frac{y}{p^e}-\min\Bigl(\frac{y}{p^e},w\Bigr)
                         =\pos{\frac{y}{p^e}-w}
                    \qquad(e\ {\rm odd}).
\end{equation}
In particular the cut-off in the prime powers is now the
\emph{ratio} of two weights. We can prescribe this ratio while
making both orders very large.

\paragraph{From the partners to a progression.}
Take $a=xb$ and give the first end weight $a$ and the second
weight $b$. The contribution of an inert prime power $p^e$ with
$e$ odd to \eqref{ch1:eq-scalar-product} is then, at the level of
the main count,
\[
  2\log p\,\pos{\frac a{p^e}-b}
       =a\Lambda_K(p^e)\pos{\frac1{p^e}-\frac1x}.
\]
This explains both the smoothing in \eqref{ch1:eq-remainder} and
its precise coefficient. The subtraction of $1/x$ records the
amount that the partner can use up. A count that merely discarded
the powers above $x$ would miss this subtraction at every power
below $x$.

To distinguish residue classes we need sufficiently many partners.
We enlarge $K$ by roots of unity and index the orders by a set
$\Phi$ of complex embeddings, one from each conjugate pair. On the
roots of unity Frobenius acts by raising to a power, so that its
action on the indices records a congruence. For a designated set
$\Phi_a$ of starting indices, the partners can meet a second set
$\Phi_b$ precisely in the class $n\equiv1\pmod{q_0}$ of the prime
power $n$. We give the partners in $\Phi_b$ weight $b$ and the
others weight $a/x_1$, where $x_1$ is very large compared with $x$.
Changing a partner's weight from $a/x_1$ to $b$ changes its
contribution, after division by $a\Lambda_K(n)$ when this is
non-zero, by
\[
             \pos{\frac1n-\frac1x}
                     -\pos{\frac1n-\frac1{x_1}} .
\]
Thus we start with an unrestricted sum at $x_1$ and make a
correction in one progression. The correction is a difference at
two scales, so the unknown constant for the progression drops out.
The constant for the unrestricted sum remains. This is why the
evaluation of $c_d(1)$ in \eqref{ch1:eq-ell} matters even for a
character of large conductor.

\paragraph{Many derivatives and a long chain.}
There are two difficulties with using a single number in
\eqref{ch1:eq-scalar-product}. One must ensure that the number
does not vanish, and one must compare its size with its divisibility
to an accuracy far beyond the leading terms of either estimate.
The construction uses vector-valued automorphic forms on definite
unitary groups. A theta lift produces forms whose coefficients
involve the derivatives just discussed. Dividing out the known
divisibility gives short vectors in the target. The more the prime
sum exceeds its expected value, the shorter these vectors are.

A lattice of large covolume can perfectly well have a short vector.
The force of the argument comes from constructing enough independent
short vectors to account for nearly the whole dimension. Hadamard's
inequality then gives an upper bound for their Gram determinant.
For the reverse comparison we use integrality and the product
formula, applied to ratios of determinants obtained by twisting the
forms. Both comparisons contain the same large contribution from
the sizes of the derivatives. It cancels, leaving the excess of the
prime sums over their main term on the side on which we can bound
it from above.

Finally we repeat the gain in a chain of $m$ theta lifts. Write
$f=\#\Phi$, $\cL=\log b$, and let $\remd$ be the total deviation of
the prime sums from their main term over $\Phi_a$. Up to the terms
at $x_1$, it is $a\,\#\Phi_b\,R_{q_0}(x)$. The comparison is
designed to give
\begin{equation}\label{ch1:eq-target}
                       m\,\remd\le fa\cL^5 .
\end{equation}
Each lift contributes the deviation once. To profit from this
repetition we have to keep the accumulated cost on the right
within the indicated bound.

One can see the constraint on $m$ particularly well in the
denominators of the test vectors used for the lower bound. At the
auxiliary primes only $O(m)$ directions require the deeper level.
The resulting denominator exponent costs $O(mfb)$ per lift, hence
$O(m^2fb)$ along the chain. Since $fa=fxb$, this fits within the
available allowance, up to logarithmic factors, for $m$ of order
$\sqrt x$. We take the least power of $2$ at least $\sqrt x$.
After division by $mfb$ the two scales of expenditure, $fxb$ and
$m^2fb$, become $x/m$ and $m$. These are Stepanov's two errors.
The following section describes the three theorems needed to make
this comparison.

\section{The three theorems and the organisation of the book}
\label{ch1:sec-organisation}

The three theorems concern a single space of automorphic forms on a
definite unitary group. Theorem~A constructs short vectors in it.
Theorem~B shows that one can take enough of them to span almost the
whole space. Theorem~C gives a lower bound for the volume they
occupy, subject to the conditions of integrality under which they
were constructed. The prime sum occurs in the upper bound for the
lengths. Its main term is determined independently by the lower
bound for the volume.

Here is the order of deduction. The letters A, B and C refer to
Theorems~\ref{ch3:thm-A}, \ref{ch3:thm-B} and~\ref{ch3:thm-C}
of Chapter~\ref{ch:3}.
\[
\begin{aligned}
 \text{Theorems A, B and C}
 &\ \Longrightarrow\quad m\,\remd\le fa\cL^5\\
 &\ \Longrightarrow\quad
     R_{q_0}^{(d)}(x)\ll_{q_0}x^{-1/2+\epsilon}
                  &&\text{(Theorem~\ref{ch1:thm-onesided})}\\
 &\ \Longrightarrow\quad
     L(s,\chi)\ne0\quad(\Real s>\tfrac12)
                  &&\text{(Theorem~\ref{ch1:thm-main-hp})}\\
 &\ \Longrightarrow\quad
     \Real\rho=\tfrac12\quad(0<\Real\rho<1)
                  &&\text{(Theorem~\ref{ch1:thm-main-cl}).}
\end{aligned}
\]
The first implication is a determinant calculation. The second
accounts for the choice of the orders of differentiation. The
third is the reason for allowing the auxiliary prime $d$ to vary.
The last was explained in Section~\ref{ch1:sec-problem}.

\subsection{The determinant comparison}

Fix $q_0$ and $d$ as in Theorem~\ref{ch1:thm-onesided}. At each
large integer $x$ we take $a=xb$, put $\cL=\log b$ and let $m$ be
the least power of two at least $\sqrt{x}$. There are $f$ places
in the CM type $\Phi$. At the places of a subset $\Phi_a$ we
differentiate to order $a$. Write $\Sfin(\tau)$ for the prime
sum earned by this differentiation at $\tau$, and put
\[
 \remd=\sum_{\tau\in\Phi_a}\bigl(\Sfin(\tau)-\Smain\bigr).
\]
The sum is counted once at each of the $m$ steps of the chain.
Consequently an excess of the prime sum over its expected value
reduces the logarithm of the squared norm of a form by
$m\,\remd$. We want to know how large this reduction can be.

Let $D$ be the dimension of the space of good forms in the target,
the subspace singled out by the local conditions of the
construction. Of the $D$ members of a basis, $n$ will be short
forms and $\tilde n=D-n$ will be supplementary forms. Put
$\cE=fa\cL^4$. In the notation of Chapter~\ref{ch:3},
Theorem~A bounds the logarithm of the squared norm of each of
the first $n$ forms, at every conjugate, by
$h_0+\cE-fa\cL^3$. To see where the prime sum enters, write
\eqref{ch3:eq-h0} in the form
\[
 h_0=\mathcal H-m\,\remd
       +m\,\#\Phi_a\bigl(\Sinf(a)-\Smain\bigr)
       -\#\Phi_a\,a\log N .
\]
Here $\Sinf(a)$ is the archimedean cost of an order $a$
derivative, $N$ is the level prime and $\mathcal H$ is the
contribution common to the two volume estimates. The level term
must be kept in comparing the cost of differentiation with
$\Smain$. Theorem~A also bounds the logarithmic index occurring
in the comparison by $DI$, where
\[
                 I=10\log(1+2b^2)\,fa\cL^3 .
\]

There is a restriction on how we may enlarge the supply of short
forms. Taking translates of the image of the chain preserves the
bound for the norms, but each translate costs something in the
index estimate. Theorem~B supplies a set $\mathcal T_0$ of
translates with
\[
 \#\mathcal T_0\,D_X\le5D\log(1+2b^2)
\]
whose images together span at least $(1-144b^{-4})D$ dimensions.
Here $D_X$ is the dimension of the source. In the common
construction we can take $n\ge1$ and $\tilde n b^2\le4D$.
The small proportion of supplementary forms matters because the
estimate for each of them is much more expensive than that for
a short form.

Let $c$ be an upper bound, at every conjugate, for the logarithm
of the Gram determinant of the $n$ short forms. Hadamard's
inequality permits us to take
\[
                  c=n(h_0+\cE-fa\cL^3).
\]
For the reverse inequality one compares a determinant with its
counterpart after twisting by an anticyclotomic character. The
comparison makes a non-zero algebraic number out of a quotient
of volumes. An upper bound for its absolute value at all but one
set of places gives a lower bound for the product over the
remaining places. In this application the finite estimates involve
the index twice, since a change of basis acts on both arguments
of the Gram pairing.

More precisely, the product formula of
Proposition~\ref{ch3:prop-twisted} and the estimates of Theorem~C
give
\[
 \begin{aligned}
  0&\le c+2DI+b_3+\tilde n(b_1+b_2),\\
  b_3+\tilde n(b_1+b_2)&\le D(3\cE-\mathcal H).
 \end{aligned}
\]
Thus $c+2DI\ge D(\mathcal H-3\cE)$. On inserting Hadamard's
bound, the $n$ copies of $\mathcal H$ on the upper side cancel
against the corresponding copies on the lower side. There remain
the contribution of the $\tilde n$ missing dimensions, the
difference between the archimedean and finite main terms at the
chosen level, and the errors. Chapter~\ref{ch:3} accounts for
these terms, using $n\le D\le2n$, and obtains
\[
             m\,\remd\le8\cE+4I\le fa\cL^5 .
\]
The last inequality holds for all sufficiently large $b$. The
point of the calculation is that the error on the right is
allowed just once for the whole chain.

\subsection{The course of the proof}

\paragraph{Chapters~\ref{ch:1}--\ref{ch:3}.}
The rest of this chapter works back from a putative zero $\rho$
of a character modulo $q$. Take $q_0=18480q$ and choose
$\tfrac12<\beta<\Real\rho$. In the Mellin transform of the
remainder the multiplicities of the zeros of the characters
modulo $q_0$ occur with one sign and those of their twists by
$\psi_d$ with the other. A twist zero at $\rho$ could cancel
the pole we wish to detect. A real twist zero to the right of
$\beta$ could also supply the singularity required by Landau's
theorem for the non-negative tail of
$x^{\beta-1}-R_{q_0}^{(d)}(x)$. We choose $d$ after fixing
$H=|\Imag\rho|$. A mean value estimate for theta series allows us
to exclude both possibilities at once, for all the characters
in question, in the rectangle $\Real s>\beta$, $|\Imag s|\le H$.
The one-sided bound is then needed for this particular $d$,
however far out its range of validity begins.

The last section of the chapter isolates the arithmetic calculation
needed to produce that bound. There are two possible partner
weights, $b$ on $\Phi_b$ and $a/x_1$ elsewhere, with $x_1$ much
larger than $x$. The corresponding positive parts cut the prime
sums off at $x$ and $x_1$. Counting the fibres of the maps
$\pi_n$ gives
\[
 \remd=a\bigl\{\#\Phi_b\bigl(R_{q_0}(x)-R_{q_0}(x_1)\bigr)
                       +\#\Phi_a R_1(x_1)\bigr\}.
\]
The constant $c_d(q_0)$ disappears in the difference, whereas
$c_d(1)=-1-\ell_d$ enters $\Smain$. The terms at $x_1$ are small
by the prime number theorem in progressions. The coefficient of
$R_{q_0}(x)$ is large enough that division by $ma\,\#\Phi_b$
gives the saving $1/m$, up to powers of $\cL$.

Chapter~\ref{ch:2} explains why a derivative gives just such a
positive part. At an inert prime the factorial and the scale of
a derivative of order $j$ contribute
\[
             j\gamma_p,\qquad
             \gamma_p=\frac{p}{p^2-1}
                      =\sum_{\substack{e\ge1\\e\ {\rm odd}}}p^{-e}
\]
to its valuation. The exponential in the local expression for
the theta function couples the variables at Frobenius partners.
For $j$ columns of height one at a self-coupled place it costs
$j/p^e$ for every odd $e$ with $p^e\le j$. This exhausts the
main contribution, leaving a bounded tail even before the
factorial errors are charged. At unequal partners the terms
$\pos{y/p^e-w}$ of \eqref{ch1:eq-partner} survive in the count.
The use of squared norms supplies the multiplier $2\log p$.
The chapter carries this calculation through torsion translation
and passage to Schur coefficients, and estimates the same
coefficients at every archimedean conjugate.

Chapter~\ref{ch:3} constructs the CM field and the sets of places
which realise the fibre count. It verifies the bounds on the
parameters, including $\#\Phi_a\le\#\Phi_b\cL$, and accounts also
for the powers of the ramified prime $d$ in the prime sum. It
then constructs the Hermitian lattices, the initial forms and the
theta kernels, specifies the comparison integrals, and states
A, B and C with a common choice of data. The determinant
calculation above concludes the chapter.

\paragraph{Chapters~\ref{ch:4} and~\ref{ch:5}.}
For Theorem~A one must be able to follow a derivative through
successive lifts. Chapter~\ref{ch:4} uses a seesaw identity to
move the calculation to a tower of definite groups. There the
archimedean estimate can be summed over the derivatives and the
finite divisibilities can be collected prime by prime. The small
primes, the twisted class sums and the level prime require separate
estimates. Division by the resulting common divisibility gives
the short forms.

Chapter~\ref{ch:5} proves Theorem~B. If the source images already
chosen span a space $V$, the question is how much of a further
translate can lie in $V$. A finite-group second moment bounds the
overlap on average and hence gives a choice of the next translate.
To make this effective one needs the multiplicities in the finite
group action and estimates for the Poincar\'e map. The chapter
computes the contribution of the stationary Bessel period at the
real places, bounds the second moment away from that contribution,
and combines the local Fourier estimates in a sieve. This gives
both the dimension gained and the bound on the number of
translates used to gain it.

\paragraph{Chapters~\ref{ch:6}--\ref{ch:8}.}
The proof of Theorem~C occupies three chapters. The difficulty
is to compare volumes through a succession of maps whose images
need not fill their targets. Chapter~\ref{ch:6} begins with the
Gram determinant of a triangle of theta lifts. Exchanging
complementary theta integrals gives the short Bessel rows of the
comparison. Two paths of lifts supply supplementary rows. The
chapter identifies the space on which the theta products must
separate forms and constructs the comparison pairings, proving
the vanishing needed to remove the complementary periods.

Chapter~\ref{ch:7} introduces the arithmetic twist. First-order
congruences and auxiliary Hecke operators relate the local losses
to the Galois representation of a lift. The triangle calculation
then reduces the height estimate to one lift at a time. Three
exchanges of integrals give the pairings from which the full
comparison tables are formed. Separation is needed here to obtain
non-zero determinants, and the normalisation must be the same
for every twist. In the notation of the single-lift calculation
the height allowed for a row is
\[
                         D(\cE/m-kU).
\]
The term $-kU$ is repeated $m$ times. It is this term which
recovers the common main term on the lower side of the
determinant comparison.

Chapter~\ref{ch:8} proves the arithmetic estimates. Integral
periods and local cup products enter the congruence argument.
The comparison lifts must satisfy the required compatibilities
and $p$-adic bounds, and the rank-one comparisons control the
heights of the main ratios. An integral model in bideterminants
allows one to estimate the denominators in the comparison tables.
The chapter finishes with the depth calculation, the simultaneous
choice of twists and the tables of route~(Q).

The depth calculation explains the length of the chain. At the
two auxiliary primes $p_0,p_1$ the test functions need depth two
in only $3m$ directions. The denominator for one lift consequently
costs a factor $(p_0p_1)^{O(mfb)}$. Over $m$ lifts the exponent
is $O(m^2fb)$. Since $a=xb$, this is $O(fa)$ for the least power
of two $m\ge\sqrt{x}$, leaving room for the logarithmic factors
in the estimates. A cost proportional to the ambient rank in
each lift would lose the saving sought in the prime sum.

\paragraph{Chapter~\ref{ch:9}.}
The last chapter checks that one family of twists works for all
the rows. Proposition~\ref{ch9:prop-comparison} identifies the
spaces, maps and inner products in the two realisations of the
comparison, so that the individual Gram determinants agree.
The chapter describes how each result in the book was first
established in machine-checked form. It then completes the
deduction of Theorems~\ref{ch9:thm-main-hp}
and~\ref{ch9:thm-main-cl}, including the account of the trivial
zeros.

\subsection{External inputs}

We record the main results used from the literature, in the order
in which they enter. For the later chapters it is useful to
distinguish the classical structural theorems from the integral
estimates needed to put a numerical bound on a denominator.

\paragraph{Dirichlet theory and the density argument.}
In this chapter and Chapter~\ref{ch:9} we use the classical
theory of Dirichlet $L$-functions, including induction of
characters, the functional equation and non-vanishing on
$\Real s=1$, as in Davenport
\cite[Chapters~4, 5, 9 and~14]{Davenport}. The prime number
theorem in progressions with its classical error term
\cite[Chapter~20]{Davenport} has two uses here. It supplies enough
primes $d$ in the prescribed class and gives decay of the
normalised remainder at the far scale. For Landau's theorem
\cite{Landau05} we use the Mellin integral formulation of
Montgomery and Vaughan \cite[Lemma~15.1]{MV07}.

The antecedents for the density estimate with real characters
include the work of Jutila \cite{Jutila75} and Heath-Brown
\cite{HeathBrown95}. We give the argument for a fixed character
which may be complex. Its analytic inputs are the transformation
of the theta series of a primitive character
\cite[Chapter~9]{Davenport} and Hadamard's three-lines theorem
\cite{Titch39}. Quadratic reciprocity and its supplementary laws
\cite[Chapter~5]{IrelandRosen} turn the varying Legendre symbol
into a Jacobi symbol in the summation variable. In the resulting
second moment the non-principal sums are estimated by
P\'olya--Vinogradov \cite[Chapter~23]{Davenport}.

\paragraph{Complex multiplication and periods.}
Chapter~\ref{ch:2} uses the class group action on elliptic curves
with complex multiplication and the description of the Hilbert
class field \cite[Chapter~II]{Sil94}, together with the theory
of elliptic formal groups and their height at supersingular
primes \cite[Chapters~IV and~V]{Sil09}. The period calculation
needs Chowla--Selberg in logarithmic-derivative form. It is
deduced from Kronecker's first limit formula
\cite[Chapter~I, \S1, Theorem~1]{Siegel61} and the factorisation
of the quadratic Dedekind zeta function
\cite[Theorem~4.3]{Washington97}. This is where the same
logarithmic derivative at one that occurs in $\ell_d$ enters
the archimedean estimate. For the Frobenius actions and the
characters of the cyclotomic CM field in Chapter~\ref{ch:3}
we use class field theory \cite[Chapter~VI]{Neukirch99}.

\paragraph{Theta lifting and definite groups.}
The constructions of Chapters~\ref{ch:3} and~\ref{ch:4} and
the exchanges in Chapters~\ref{ch:6} and~\ref{ch:7} use the
Weil representation \cite{Weil64}, the splitting for unitary
dual pairs \cite{Kud94}, Howe duality \cite{Howe89} and Kudla's
seesaw principle \cite{Kud84}. For algebraic automorphic forms
on definite groups we use Gross \cite{Gross99}. In
Chapter~\ref{ch:5} one needs the relative masses of two
successive ranks, with reciprocal stabiliser weights. The input
is the absolutely convergent Siegel--Weil formula
\cite[Th\'eor\`eme~5]{Weil65}, applied to the Fourier coefficient
at one, together with the classical theory of Hermitian forms
\cite{Braun41}. The measures and the local densities are
calculated there.

Green's characters of finite general linear groups
\cite{Green55} enter the choice of good forms in
Chapter~\ref{ch:3} and the multiplicity calculation in
Chapter~\ref{ch:5}. For the integral coefficient spaces of
Chapter~\ref{ch:8} we use the standard basis theorem for
bideterminants of a generic matrix
\cite[Theorem~2.1]{DEP80}.

\paragraph{Arithmetic twists and integral periods.}
Chapters~\ref{ch:7} and~\ref{ch:8} use Galois cohomology with
the finite local conditions of Bloch and Kato \cite{BK90} and
the crystalline period rings of Fontaine \cite{Fon94}. The
choice of twists must meet both a Selmer group bound and
valuation bounds on special values. For the latter the integral
interpolation of Hecke $L$-values enters through
Eisenstein--Kronecker classes \cite{KS25}. The two requirements
have to be imposed on the same characters.

We specify separately the more recent local input in
Chapter~\ref{ch:8}. Three estimates from the preprint of
B.~Liu \cite{Liu26} bound the power of $p$ annihilating cup
products of integral finite classes for crystalline lattices over
a $p$-adic field. At a split level prime with fixed tame period
type the input is \cite[Proposition~C.1 and \S C.2.2]{Liu26}.
For separated weights the cases of small and large valuation of
the denominator of the weights use, respectively,
\cite[\S\S E.1--E.2]{Liu26} and
\cite[Proposition~D.1]{Liu26}. The reductions to local period
calculations are given where the Selmer estimate is proved.
The integral comparison and tame divisibility required in those
calculations are the points of reliance on Liu's estimates.

\subsection{A reading guide}

For the overall argument, read the last section of this chapter
and the first and last sections of Chapter~\ref{ch:3} together.
The first passage expresses $\remd$ in terms of remainders, the
second realises the two weights arithmetically, and the third
bounds $\remd$ by comparing determinants. At this stage it is
worth following one term $\pos{a/p^e-w}$ from
Chapter~\ref{ch:2} through the fibre count to the coefficient of
$R_{q_0}(x)$. This explains both the progression and the direction
of the inequality. Chapter~\ref{ch:9} gives the assembly of the
argument.

For the analytic reduction alone, the rest of the present chapter
is self-contained apart from the classical inputs just listed.
One can first read the Mellin calculation and the criterion,
taking the assertion about the existence of $d$ for a fixed
rectangle for granted. The section on theta tails proves precisely
that assertion. The final section specifies what must be supplied
by the arithmetic construction.

For the proofs of A and B, begin with the common data and the
statements in Chapter~\ref{ch:3}. Follow the local calculation of
Chapter~\ref{ch:2} into the definite tower of Chapter~\ref{ch:4}
for A. For B, start with the translate selection at the beginning
of Chapter~\ref{ch:5}. It identifies the second moment to be
estimated in the rest of that chapter.

For C, first read the product formula in
Proposition~\ref{ch3:prop-twisted} alongside the Gram determinant
of a triangle at the beginning of Chapter~\ref{ch:6}. Then read
the reduction to the height of one lift in Chapter~\ref{ch:7}.
With the required height in view, one can follow the construction
of the rows in Chapter~\ref{ch:6}, their arithmetic normalisation
in Chapter~\ref{ch:7} and the estimates for their entries in
Chapter~\ref{ch:8}. Return finally to
Proposition~\ref{ch9:prop-comparison} to see why the estimates
so obtained hold simultaneously for the determinants in the
original volume comparison.

\section{The Mellin transform and the one-sided criterion}
\label{ch1:sec-criterion}

An upper bound for $R_q(x)$ gives no control over the convergence
of its Mellin integral to the left of $\Real s=1$. It does, however,
give us a function of constant sign by subtraction. Landau's theorem
then singles out a point on the real axis at which to examine the
transform. The sign of the residue there will decide the matter.

There is one complication. The factor $1-\psi_d(n)$ in the prime
sum brings in two families of $L$-functions, and their zeros
contribute to the residue with opposite signs. We shall see why it
suffices to have a choice of $d$ depending on the height of the
zero we wish to exclude. Once made, this choice stands throughout
the argument, however large $x$ becomes.

\subsection{The transform and its polar part}

For the moment let $q\ge1$ be any integer and $d$ any odd prime
not dividing $q$. We use the notation of \eqref{ch1:eq-inert-weight}
for the weight
\[
             \Lambda_K(n)=\Lambda(n)(1-\psi_d(n)),
             \qquad \psi_d(n)=\Bigl(\frac nd\Bigr).
\]
Only the character description of the weight is needed here.
It gives $2\log p$ on the odd powers of a prime $p$ with
$\psi_d(p)=-1$, and $\log d$ on \emph{every} positive power of
$d$. In particular, the restriction to a progression in the
following sum is the only restriction to be imposed on the powers
of $d$.

Leave the constant in \eqref{ch1:eq-remainder} undetermined and put,
for $c\in\R$ and $y\ge1$,
\begin{equation}\label{ch1:eq-remainder-c}
 R_q^{(d)}(y;c)=
 \sum_{\substack{n\le y\\ n\equiv1\pmod q}}
       \Lambda_K(n)\Bigl(\frac1n-\frac1y\Bigr)
       -\frac{\log y}{\varphi(q)}-c .
\end{equation}
We suppress the superscript when $d$ is fixed. All sums over
$\chi\bmod q$ below include the principal character $\chi_0$,
and $\chi\psi_d$ denotes the product character modulo $qd$.

\begin{proposition}[Mellin transform of the remainder]
\label{ch1:prop-mellin}
For $\Real s>1$ the integral below converges absolutely and satisfies
\begin{equation}\label{ch1:eq-mellin}
\begin{aligned}
 \int_1^\infty R_q(x;c)x^{-s}\,dx
  &=
 \frac{1}{\varphi(q)s(s-1)}
 \sum_{\chi\bmod q}
 \left(\frac{L'}{L}(s,\chi\psi_d)-\frac{L'}{L}(s,\chi)\right)\\
 &\hspace{12mm}
       -\frac{1}{\varphi(q)(s-1)^2}-\frac{c}{s-1}.
\end{aligned}
\end{equation}
It continues meromorphically to $\C$. There is a unique real
$c=c_d(q)$ for which the continuation is holomorphic at $1$.
In particular,
\begin{equation}\label{ch1:eq-cd-one}
 c_d(1)=-1-\ell_d,\qquad
 \ell_d=\gamma-\frac{L'}{L}(1,\psi_d).
\end{equation}

Write $R_q(x)=R_q(x;c_d(q))$ and
$F_q(s)=\int_1^\infty R_q(x)x^{-s}\,dx$. For $\Real\rho>0$,
$\rho\ne1$, put
\[
 n_q(\rho)=\sum_{\chi\bmod q}\ordz_{s=\rho}L(s,\chi),
 \qquad
 \widetilde n_q(\rho)=
       \sum_{\chi\bmod q}\ordz_{s=\rho}L(s,\chi\psi_d).
\]
Then $F_q$ has at most a simple pole at $\rho$, with residue
\begin{equation}\label{ch1:eq-residue}
 \operatorname*{Res}_{s=\rho}F_q(s)
       =\frac{n_q(\rho)-\widetilde n_q(\rho)}
                   {\varphi(q)\rho(1-\rho)} .
\end{equation}
\end{proposition}

\begin{proof}
Since $0\le\Lambda_K\le2\Lambda$, the estimate
$\sum_{n\le x}\Lambda(n)/n\ll1+\log x$ gives
$R_q(x;c)=O_c(1+\log x)$. For $\sigma=\Real s>1$ the kernel
in \eqref{ch1:eq-remainder-c} has integral
\[
 \int_n^\infty\Bigl(\frac1n-\frac1x\Bigr)x^{-s}\,dx
    =n^{-s}\Bigl(\frac1{s-1}-\frac1s\Bigr)
    =\frac{n^{-s}}{s(s-1)} .
\]
The same calculation with $\sigma$ in place of $s$ justifies
termwise integration, since $\sum_n\Lambda(n)n^{-\sigma}$
converges. By character orthogonality and the logarithmic
derivative of the Euler product,
\[
\begin{aligned}
 \sum_{n\equiv1\pmod q}\frac{\Lambda_K(n)}{n^s}
 &=\frac1{\varphi(q)}\sum_{\chi\bmod q}
       \sum_{n\ge1}\frac{\Lambda(n)\chi(n)(1-\psi_d(n))}{n^s}\\
 &=\frac1{\varphi(q)}\sum_{\chi\bmod q}
       \left(\frac{L'}{L}(s,\chi\psi_d)-\frac{L'}{L}(s,\chi)\right).
\end{aligned}
\]
At $n=d^e$ the twisted term vanishes and the untwisted term
remains. The transforms of $\log x$ and $1$ are respectively
$(s-1)^{-2}$ and $(s-1)^{-1}$, proving \eqref{ch1:eq-mellin}.
The continuation follows from that of the Dirichlet $L$-functions
\cite[Chapters~4 and~9]{Davenport}.

Every $\chi\psi_d$ is non-principal. Indeed, by the Chinese
remainder theorem we can choose an integer congruent to $1$
modulo $q$ and to a quadratic non-residue modulo $d$. On this
integer every $\chi\psi_d$ takes the value $-1$. Thus among the
$L$-functions in \eqref{ch1:eq-mellin} only $L(s,\chi_0)$ has a
pole at $1$, a simple one, and none vanishes there
\cite[Chapters~4 and~14]{Davenport}. Write
\[
 -\frac{L'}{L}(s,\chi_0)=\frac1{s-1}+a_q+O(s-1).
\]
The sum of logarithmic derivatives in \eqref{ch1:eq-mellin}
is $1/(s-1)+B_q+O(s-1)$, where
\[
 B_q=a_q-\sum_{\chi\ne\chi_0}\frac{L'}{L}(1,\chi)
                +\sum_{\chi\bmod q}\frac{L'}{L}(1,\chi\psi_d).
\]
Multiplication by $1/(s(s-1))=1/(s-1)-1+O(s-1)$ gives the
principal part of the first term of \eqref{ch1:eq-mellin} as
\[
 \frac1{\varphi(q)}
       \left(\frac1{(s-1)^2}+\frac{B_q-1}{s-1}\right).
\]
The subtraction of $\log x/\varphi(q)$ has therefore disposed
of the double pole. The simple pole disappears precisely for
\begin{equation}\label{ch1:eq-cd-general}
                     c_d(q)=\frac{B_q-1}{\varphi(q)} .
\end{equation}
This is real, being the residue at $1$ of the transform for $c=0$,
which is real on the real axis to the right of $1$.

For $q=1$ the untwisted function is $\zeta(s)$. Its expansion
$\zeta(s)=(s-1)^{-1}+\gamma+O(s-1)$ gives $a_1=-\gamma$,
so $B_1=-\ell_d$. This proves \eqref{ch1:eq-cd-one}. The extra
$-1$ in that formula comes from the factor $1/s$ in the transform
of the kernel.

Finally, at $\rho\ne1$ in $\Real s>0$ all the $L$-functions
are holomorphic. If one of them vanishes to order $h$, its
logarithmic derivative has principal part $h/(s-\rho)$.
The sum in \eqref{ch1:eq-mellin} thus has residue
$\widetilde n_q(\rho)-n_q(\rho)$. Dividing by
$\varphi(q)\rho(\rho-1)$ gives \eqref{ch1:eq-residue}.
\end{proof}

\subsection{The choice of the auxiliary prime}

We recall the form of Landau's theorem \cite{Landau05} that we
use (Montgomery--Vaughan, \emph{Multiplicative Number Theory~I},
Lemma~15.1)\cite{MV07}. Let $g$ be non-negative and measurable on
$[X,\infty)$, with $X\ge1$, and suppose
$\int_X^\infty g(x)x^{-\sigma}\,dx$ converges for some real
$\sigma$. Let $\sigma_c$ be the infimum of such $\sigma$.
The integral
\[
                    A_g(s)=\int_X^\infty g(x)x^{-s}\,dx
\]
is holomorphic for $\Real s>\sigma_c$. If $\sigma_c$ is finite,
the real point $\sigma_c$ is a singularity of $A_g$.

To see the force of the sign in \eqref{ch1:eq-residue}, suppose
that $R_{q_0}(x)\le x^{\beta-1}$ for $x\ge X$, where
$0\le\beta<1$. Take $g(x)=x^{\beta-1}-R_{q_0}(x)$ on this
interval. In $\Real s>\beta$ its transform differs from
$-F_{q_0}(s)$ by a holomorphic function. A real pole of
$F_{q_0}$ with positive residue cannot occur at the abscissa
of convergence of $A_g$, for then $A_g(\sigma)$ would tend to
$-\infty$ as $\sigma$ approached the abscissa from the right.

For a single $d$ the twists can obstruct this argument in two
ways. A real zero of a twist in $(\beta,1)$ can give $F_{q_0}$
a pole with \emph{negative} residue. Such a pole could account
for the singularity required by Landau's theorem, leaving us
without information to its left. Also, at the very zero $\rho$
of an untwisted function that we wish to exclude, the two
multiplicities in \eqref{ch1:eq-residue} might agree. In that
case the transform is regular at $\rho$.

Both difficulties disappear if we can keep the twists free of
zeros on the real interval and at $\rho$. The following formulation
asks for this in a rectangle of finite height.

\begin{theorem}[Twisted one-sided criterion]\label{ch1:thm-criterion}
Let $q_0\ge1$ be an integer, $0\le\beta<1$, and let $\cD$ be
a set of odd primes not dividing $q_0$. Suppose that the following
two conditions hold.
\begin{description}
\item[\textup{(Z)}] For every real $H\ge0$ there is a $d\in\cD$
such that, for every Dirichlet character $\chi$ modulo $q_0$,
\[
 L(s,\chi\psi_d)\ne0
       \qquad(\Real s>\beta,\quad |\Imag s|\le H).
\]
\item[\textup{(B)}] For every $d\in\cD$ there is an $x_d\ge1$
such that for every real $x\ge x_d$,
\begin{equation}\label{ch1:eq-hyp-B}
                    R_{q_0}^{(d)}(x)\le x^{\beta-1}.
\end{equation}
\end{description}
Then for every positive divisor $q$ of $q_0$ and every Dirichlet
character $\chi$ modulo $q$ we have $L(s,\chi)\ne0$ in
$\Real s>\beta$.
\end{theorem}

The order of the quantifiers matters. In \textup{(Z)} a single
prime must serve all the characters at the given height, but it
can change with the height. In \textup{(B)} the starting point
$x_d$ may depend arbitrarily on the prime.

\begin{proof}
Suppose first that $L(\rho,\chi_1)=0$ for some $\chi_1$ modulo
$q_0$ and some $\rho$ with $\Real\rho>\beta$. We have
$\Real\rho<1$ by the classical non-vanishing theorem
\cite[Chapter~14]{Davenport}. Apply \textup{(Z)} with
$H=|\Imag\rho|$ and fix the resulting $d$. Write
$R=R_{q_0}^{(d)}$ and $F=F_{q_0}$ for this choice.

Throughout $\Real s>\beta$, $|\Imag s|\le H$, the twisted
multiplicity $\widetilde n_{q_0}$ is zero away from $1$.
In particular, by \eqref{ch1:eq-residue}, $F$ has a pole at
$\rho$, since $n_{q_0}(\rho)\ge1$. On the other hand every
real pole $u$ of $F$ to the right of $\beta$ lies in
$(\beta,1)$, by convergence to the right of $1$ and the
normalisation at $1$. Its residue is
\[
             \frac{n_{q_0}(u)}{\varphi(q_0)u(1-u)}>0 .
\]
Here we have used that the rectangle contains the real segment,
even when $H=0$.

Take $X=x_d$ from \textup{(B)} and put
$g(x)=x^{\beta-1}-R(x)$ for $x\ge X$. Then $g\ge0$, and
$g(x)=O(1+\log x)$, so the abscissa $\sigma_c$ of $A_g$
satisfies $\sigma_c\le1$, with $\sigma_c=-\infty$ allowed.
For $\Real s>1$ direct integration gives
\begin{equation}\label{ch1:eq-landau-tail}
 A_g(s)=\frac{X^{\beta-s}}{s-\beta}-F(s)
                       +\int_1^X R(x)x^{-s}\,dx .
\end{equation}
Denote the right side by $G(s)$. The last integral is entire,
since $R$ is bounded on $[1,X]$, and the first term is holomorphic
for $\Real s>\beta$. Thus $G$ is meromorphic there, with the
same poles as $F$ and opposite residues.

In the half-plane $\Real s>\max(\beta,\sigma_c)$ the meromorphic
function $G$ and the holomorphic function $A_g$ agree by the
identity theorem, since they agree for $\Real s>1$. In particular
$G$ has no pole in this half-plane. It remains to show that
$\sigma_c\le\beta$.

Suppose otherwise. Then $\beta<\sigma_c\le1$, and $G$ is
meromorphic in a neighbourhood of $\sigma_c$. If it were
holomorphic there, \eqref{ch1:eq-landau-tail} would give a
holomorphic continuation of $A_g$ across its real abscissa of
convergence, contrary to Landau's theorem. Hence $\sigma_c$ is
a pole of $G$, and so of $F$. This excludes $\sigma_c=1$.
At $\sigma_c\in(\beta,1)$ the pole of $F$ is simple with
residue $r>0$, as we have seen. Consequently
\[
 0\le A_g(\sigma)=G(\sigma)
       =-\frac{r}{\sigma-\sigma_c}+O(1)
                \qquad(\sigma\downarrow\sigma_c),
\]
a contradiction.

We have proved $\sigma_c\le\beta$. Thus $G$ is holomorphic
throughout $\Real s>\beta$, and \eqref{ch1:eq-landau-tail}
gives the same conclusion for $F$. This contradicts the pole
at $\rho$ and proves the assertion for modulus $q_0$.

Finally let $q\mid q_0$ and let $\chi'$ modulo $q_0$ be induced
by $\chi$ modulo $q$. Comparison of Euler products, followed by
continuation, gives
\[
 L(s,\chi')=L(s,\chi)
       \prod_{\substack{p\mid q_0\\p\nmid q}}
                         (1-\chi(p)p^{-s}).
\]
For $\Real s>0$ each factor in the product is non-zero, since
$|\chi(p)p^{-s}|<1$. A zero of $L(s,\chi)$ to the right of
$\beta$ would therefore persist for $\chi'$, which we have
just excluded.
\end{proof}

\subsection{Decay for fixed moduli}

We shall also need an estimate for the absolute value of the
remainder at a second, much larger scale $x_1$. There the
classical error term in the prime number theorem for arithmetic
progressions suffices. The point to check is that the constant
obtained by partial summation agrees with the one determined
at $s=1$.

\begin{lemma}[Decay of the remainder]\label{ch1:lem-decay}
Let $q\ge1$ and let $d$ be an odd prime not dividing $q$.
There are $C,c>0$, depending on $q$ and $d$, such that
\[
       |R_q^{(d)}(y)|\le C\exp(-c\sqrt{\log y})
                         \qquad(y\ge1).
\]
\end{lemma}

\begin{proof}
Write
\[
 A(t)=\sum_{\substack{n\le t\\n\equiv1\pmod q}}\Lambda_K(n)
                =\frac{t}{\varphi(q)}+E(t).
\]
The prime number theorem in progressions for the fixed moduli
$q$ and $qd$ gives $E(t)\ll_{q,d}t\exp(-c_1\sqrt{\log t})$
for some $c_1>0$. Indeed, the untwisted sum supplies the main
term, while in the sum weighted by $\psi_d$ the reduced classes
modulo $qd$ above $1\bmod q$ run once through the non-zero
classes modulo $d$, so their main terms cancel. Partial summation
gives
\[
 R_q(y;c)=\int_1^y\frac{E(t)}{t^2}\,dt-c
         =B-c-h(y),\qquad
 h(y)=\int_y^\infty\frac{E(t)}{t^2}\,dt,\quad B=h(1).
\]
Putting $v=\sqrt{\log t}$ bounds $h(y)$ by a constant times
$(1+\sqrt{\log y})\exp(-c_1\sqrt{\log y})$, hence by
$O_{q,d}(\exp(-\tfrac12c_1\sqrt{\log y}))$. In particular
$\int_1^\infty |h(x)|\,dx/x<\infty$. Taking transforms for
real $\sigma>1$ now gives
\[
 F_q(\sigma)=\frac{B-c_d(q)}{\sigma-1}+O_{q,d}(1)
                           \qquad(\sigma\downarrow1).
\]
Holomorphy at $1$ forces $B=c_d(q)$, leaving
$R_q(y)=-h(y)$ as required.
\end{proof}

At the original scale $x$ we need the power saving of
Theorem~\ref{ch1:thm-onesided} only from above. Before turning
to the arithmetic source of that saving, we establish
\textup{(Z)} for the progression \eqref{ch1:eq-admissible}.

\section{Theta tails and zeros of quadratic twists}
\label{ch1:sec-zerodensity}

We now supply hypothesis~\textup{(Z)} of
Theorem~\ref{ch1:thm-criterion}. We may prescribe the progression
in which to look for the auxiliary prime, subject to the condition
that its members be $7$ modulo~$8$. We shall count a prime as
exceptional as soon as \emph{one} of the twists has a zero in the
rectangle under consideration. Thus a single choice of prime will
serve for all the characters at once.

\begin{theorem}[Zero density for quadratic twists]
\label{ch1:thm-zerodensity}
Let $N\ge1$ be divisible by $8$, let $(a,N)=1$ and
$a\equiv7\pmod8$, and put
\[
             \cD_a=\{d\text{ prime}:d\equiv a\pmod N\}.
\]
For $0<\delta\le1$ and $H\ge0$, the number of $d\in\cD_a$,
$d\le X$, for which some Dirichlet character $\chi$ modulo some
positive divisor $k$ of $N$ has
\begin{equation}\label{ch1:eq-exceptional-zero}
 L(s,\chi\psi_d)=0
 \qquad\text{at a point with}\qquad
 \Real s\ge\tfrac12+9\delta,\quad |\Imag s|\le H
\end{equation}
is $O_{N,\delta,H}(X^{1-\delta/2})$ as $X\to\infty$.

Consequently, for every $\beta>1/2$ and every $H\ge0$ there are
infinitely many $d\in\cD_a$ such that
\[
 L(s,\chi\psi_d)\ne0
       \qquad(\Real s>\beta,\quad |\Imag s|\le H)
\]
for every $k\mid N$ and every Dirichlet character $\chi$ modulo~$k$.
In particular, for $q_0\mid N$ and $1/2<\beta<1$, condition
\textup{(Z)} of Theorem~\ref{ch1:thm-criterion} holds with
$\cD=\cD_a$.
\end{theorem}

For real characters the antecedents of this estimate are the
mean value theorems of Jutila~\cite{Jutila75} and
Heath-Brown~\cite{HeathBrown95}. We give an argument which allows
the fixed character $\chi$ to be complex. The distinction between
the fixed character and the varying quadratic character will be
important only when we come to average. There the values of the
former will enter as arbitrary complex coefficients of absolute
value at most one.

The proof turns on the length of a theta series. With a Gaussian
weight at scale $u$, the terms of appreciable size have
$n\ll 1/u$. For a primitive character of conductor $Q$ the theta
transformation allows us, on the critical line, to restrict the
Mellin integral to $u\ge Q^{-1/2}$. Thus if $Q\le T^2$ we can
work throughout with the part $u\ge1/T$, where the effective
length is at most $T$. We shall detect a zero by the size of this
part of two theta integrals, one belonging to the character and
one to its product with $\mu$. On averaging over a range of
length $T^2$ in the quadratic parameter, the
P\'olya--Vinogradov inequality will suffice to handle the terms
of length $T$.

Throughout the proof $H$ bounds the ordinate of a zero, whereas
$T$ determines the point at which we truncate the theta
integrals. We keep $H$ fixed and let $T$ grow with the conductors
of the twists.

\subsection{The Gaussian and its Mellin transform}

For $j\in\{0,1\}$ and a sequence $c$ of complex numbers with
$|c(n)|\le1$, put
\begin{equation}\label{ch1:eq-vartheta}
 w_j(z)=z^je^{-\pi z^2},\qquad
 \vartheta_{c,j}(u)=u^{1/2}\sum_{n\ge1}c(n)w_j(nu)
                  \qquad(u>0).
\end{equation}
We use the same notation when $c$ is a character, and write
$\mu c$ for the sequence $n\mapsto\mu(n)c(n)$. With $j$ fixed,
write
\[
 G_j(s)=\int_0^\infty w_j(y)y^s\,\frac{dy}{y},
 \qquad
 M_{c,r}(s)=\int_r^\infty
        \vartheta_{c,j}(u)u^{s-1/2}\,\frac{du}{u}
        \qquad(r>0),
\]
the first integral being taken initially for $\Real s>0$.
The factor $u^{1/2}$ in \eqref{ch1:eq-vartheta} makes the measure
in the absolute integral on the critical line simply $du/u$.

We recall the classical theta transformation in the normalisation
needed here. For a primitive character $\xi$ of conductor $Q>1$
and parity $\xi(-1)=(-1)^j$, put
\[
 P_j(x,\xi)=\sum_{n\in\Z}n^j\xi(n)e^{-\pi n^2x/Q}
                    \qquad(x>0).
\]
Taking absolute values in the transformation formula and using
the absolute value $\sqrt Q$ of the Gauss sum gives
\begin{equation}\label{ch1:eq-classical-theta}
 |P_j(x,\xi)|=x^{-j-1/2}|P_j(1/x,\bar\xi)|
\end{equation}
\cite[Chapters~2 and~9]{Davenport}. In particular the extra
power of $x^{-1}$ in the odd case is accounted for by the
factor $z$ in $w_1(z)$.

\begin{lemma}[Theta integrals]\label{ch1:lem-theta}
Let $j\in\{0,1\}$, $|c(n)|\le1$ and $K_W=3e$. The series in
\eqref{ch1:eq-vartheta} converges absolutely, with
\begin{equation}\label{ch1:eq-gaussian-bound}
 \sum_{n\ge1}w_j(nu)\le K_W\frac{e^{-u}}{u},
 \qquad
 |\vartheta_{c,j}(u)|\le K_W u^{-1/2}e^{-u}
                    \qquad(u>0).
\end{equation}
For $\sigma=\Real s>0$ we have
\[
 G_j(s)=\tfrac12\pi^{-(s+j)/2}
                 \Gamma\bigl((s+j)/2\bigr),
 \qquad |G_j(s)|\le G_j(\sigma).
\]
In this half-plane $G_j$ is holomorphic and has no zero. In
particular, on $1/2\le\sigma\le2$ it is bounded in absolute
value by $G_W=\max_{1/2\le v\le2}G_j(v)$.

For $\sigma>1$ we have the absolutely convergent identity
\begin{equation}\label{ch1:eq-theta-mellin}
 \int_0^\infty\vartheta_{c,j}(u)u^{s-1/2}\,\frac{du}{u}
             =G_j(s)\sum_{n\ge1}\frac{c(n)}{n^s}.
\end{equation}
On $\sigma=2$ the integral on the left has absolute value at
most $K_W$, and its part over $0<u<r$ has absolute value at
most $K_Wr$ for every $r>0$. The function $M_{c,r}$ is entire
and bounded on every closed vertical strip of finite width, with
\begin{equation}\label{ch1:eq-truncated-left}
 |M_{c,r}(s)|\le
        \int_r^\infty|\vartheta_{c,j}(u)|\,\frac{du}{u}
                        \qquad(\sigma=1/2).
\end{equation}

If $\xi$ is primitive of conductor $Q>1$ and
$\xi(-1)=(-1)^j$, then
\begin{equation}\label{ch1:eq-absolute-theta}
       |\vartheta_{\xi,j}(u)|
          =|\vartheta_{\xi,j}(1/(Qu))|.
\end{equation}
For $c=\xi$ the integral in \eqref{ch1:eq-theta-mellin}
converges absolutely and locally uniformly on $\C$, defines an
entire function and equals $G_j(s)L(s,\xi)$ for $\sigma>0$.
Moreover,
\begin{equation}\label{ch1:eq-theta-fold}
 \int_0^\infty|\vartheta_{\xi,j}(u)|\,\frac{du}{u}
       =2\int_{Q^{-1/2}}^\infty
                         |\vartheta_{\xi,j}(u)|\,\frac{du}{u}.
\end{equation}
In particular, for $T\ge\sqrt Q$,
\begin{equation}\label{ch1:eq-theta-left}
 |G_j(s)L(s,\xi)|\le
       2\int_{1/T}^\infty|\vartheta_{\xi,j}(u)|\,\frac{du}{u}
                          \qquad(\sigma=1/2).
\end{equation}
\end{lemma}

\begin{proof}
We have $w_j(z)\le\min(1,z^{-2})$ for $z>0$ and
$w_j(z)\le e^{-2z}$ for $z\ge1$. Splitting the sum at
$\lfloor1/u\rfloor$ for $u\le1$ gives at most
$1/u+u^{-2}/\lfloor1/u\rfloor\le3/u$, and for $u\ge1$ the
geometric sum is at most $2e^{-2u}$. This gives
\eqref{ch1:eq-gaussian-bound}. The substitution $y\mapsto\pi y^2$
gives the gamma integral for $G_j$, and positivity of the weight
gives the bound by $G_j(\sigma)$. Since $\Gamma$ is holomorphic
and zero-free on $\Real z>0$ \cite[\S5.2(i), following (5.2.1)]{DLMF5},
the formula gives $G_j(s)\ne0$ for $\Real s>0$. Termwise integration with
$y=nu$ gives \eqref{ch1:eq-theta-mellin}, the sum of the absolute
integrals being at most $G_j(\sigma)\zeta(\sigma)$. On $\sigma=2$
the absolute integrand with respect to $du$ is at most
$K_We^{-u}$, giving both bounds there. On $u\ge r$ the same
argument gives the integrable majorant
$K_We^{-u}(u^{a-2}+u^{b-2})$ for $a\le\sigma\le b$, proving
the assertions on $M_{c,r}$, with \eqref{ch1:eq-truncated-left}
immediate. Finally, parity gives
$\vartheta_{\xi,j}(u)=\tfrac12u^{j+1/2}P_j(Qu^2,\xi)$.
In \eqref{ch1:eq-classical-theta} conjugation has no effect on
the absolute value, so substitution of $x=Qu^2$ gives
\eqref{ch1:eq-absolute-theta}. At zero we now have the bound
$K_W(Qu)^{1/2}e^{-1/(Qu)}$, which gives absolute convergence
uniformly on each bounded strip of real parts. The identity for
$\sigma>0$ follows by analytic continuation. Substituting
$u\mapsto1/(Qu)$ below $Q^{-1/2}$ gives
\eqref{ch1:eq-theta-fold}, whence \eqref{ch1:eq-theta-left}
since $1/T\le Q^{-1/2}$.
\end{proof}

\subsection{Detecting a zero}

For $T>0$ put
\begin{equation}\label{ch1:eq-theta-tail}
 J_j(c,T)=\int_{1/T}^\infty
       \bigl(|\vartheta_{c,j}(u)|+
             |\vartheta_{\mu c,j}(u)|\bigr)\,\frac{du}{u}.
\end{equation}
The two terms have different roles. The first bounds the
completed $L$-function on the critical line by
\eqref{ch1:eq-theta-left}. The second bounds an entire function
which on the line $\sigma=2$ approximates $G_j/L$. Multiplying
these two functions should therefore give an approximation to
$G_j^2$. At a zero of $L$ the error is exactly $-G_j^2$, whatever
the quality of the approximation to the reciprocal on the right.
It is this error to which we apply the three-lines theorem.

\begin{proposition}[A zero forces a large theta tail]
\label{ch1:prop-zero-detection}
Let $j\in\{0,1\}$, $\delta>0$ and $H\ge0$. There is a
$T_0=T_0(j,\delta,H)\ge1$ with the following property. Suppose
$T\ge T_0$ and $\xi$ is a primitive character of conductor
$1<Q\le T^2$ with $\xi(-1)=(-1)^j$. If $L(s_0,\xi)=0$ at a
point satisfying
\[
          \Real s_0\ge\tfrac12+9\delta,\qquad
          |\Imag s_0|\le H,
\]
then $J_j(\xi,T)>T^{2\delta}$.
\end{proposition}

\begin{proof}
Since $Q>1$ and $\xi$ is primitive, it is non-principal.
We use the entireness of its $L$-function, non-vanishing for
$\sigma\ge1$, and the reciprocal Euler product
\[
             \frac1{L(s,\xi)}
                  =\sum_{n\ge1}\frac{\mu(n)\xi(n)}{n^s}
                           \qquad(\sigma>1)
\]
\cite[Chapters~1, 4, 9 and~14]{Davenport}. Thus any zero in
question belongs to the compact rectangle
\[
       \mathcal R_H=\{s:1/2\le\Real s\le1,\ |\Imag s|\le H\}.
\]
Put
\[
 c_H=\min_{s\in\mathcal R_H}|G_j(s)|>0,\qquad
 C=2+G_W^2+K_W^2.
\]
Indeed, $G_j$ is continuous and nowhere zero on the compact
rectangle $\mathcal R_H$ by Lemma~\ref{ch1:lem-theta}, so $c_H>0$.
Choose $T_0>1$ so large that $CT_0^{-2\delta}<c_H^2$. In
particular this choice is independent of the conductor.

Suppose that $J_j(\xi,T)\le T^{2\delta}$, and denote the two
integrals in \eqref{ch1:eq-theta-tail}, in order, by $J_1$ and
$J_2$. Put
\begin{equation}\label{ch1:eq-three-lines-function}
 M(s)=M_{\mu\xi,1/T}(s),\qquad
 \Psi(s)=G_j(s)L(s,\xi)M(s)-G_j(s)^2.
\end{equation}
The function $\Psi$ is holomorphic in $\sigma>0$ and bounded on
the closed strip $1/2\le\sigma\le2$. Indeed, the bounds for $M$
and $G_j$ are in Lemma~\ref{ch1:lem-theta}, while throughout
this strip
\[
 |G_j(s)L(s,\xi)|\le
 \int_0^\infty|\vartheta_{\xi,j}(u)|
                      (1+u^{3/2})\,\frac{du}{u}<\infty
\]
by absolute convergence at the two edges. For this preliminary
boundedness the bound may depend on $\xi$ and $T$.

On the left edge $Q\le T^2$ allows us to use
\eqref{ch1:eq-theta-left}, and \eqref{ch1:eq-truncated-left}
applies to $M$. We obtain
\begin{equation}\label{ch1:eq-psi-left}
 |\Psi(s)|\le2J_1J_2+G_W^2\le CT^{4\delta}
                          \qquad(\sigma=1/2).
\end{equation}
On the right edge \eqref{ch1:eq-theta-mellin} and the
reciprocal Euler product give the exact error
\[
 \frac{G_j(s)}{L(s,\xi)}-M(s)
      =\int_0^{1/T}\vartheta_{\mu\xi,j}(u)
                            u^{s-1/2}\,\frac{du}{u}.
\]
The bound for the omitted integral is $K_W/T$, and that for
$|G_j(s)L(s,\xi)|$ is $K_W$. Hence
\begin{equation}\label{ch1:eq-psi-right}
 |\Psi(s)|=
 |G_j(s)L(s,\xi)|
 \left|M(s)-\frac{G_j(s)}{L(s,\xi)}\right|
             \le CT^{-1}\qquad(\sigma=2).
\end{equation}
Both edge estimates are uniform in the ordinate.

Write $\sigma_0=\Real s_0$ and
$\lambda=(\sigma_0-1/2)/(3/2)$. Hadamard's three-lines theorem
\cite[\S5.65]{Titch39}, applied to
\eqref{ch1:eq-psi-left} and \eqref{ch1:eq-psi-right}, gives
\[
 |\Psi(s_0)|\le
 (CT^{4\delta})^{1-\lambda}(CT^{-1})^\lambda
       =CT^{4\delta-(1+4\delta)\lambda}.
\]
The distance $9\delta$ from the critical line gives
$\lambda\ge6\delta$, so the last expression is at most
$CT^{-2\delta}$. On the other hand, $M$ is entire and
$L(s_0,\xi)=0$, whence \eqref{ch1:eq-three-lines-function}
gives
\[
            |\Psi(s_0)|=|G_j(s_0)|^2\ge c_H^2.
\]
This contradicts the choice of $T_0$.
\end{proof}

The proof uses the theta transformation only for the character
$\xi$. No transformation law for the coefficients $\mu(n)\xi(n)$
is required. The price of truncating their integral is paid on
$\sigma=2$, where absolute convergence gives a full power of
$T$ to use in the interpolation.

\subsection{A mean value for Jacobi symbols}

Write $n'$ for the odd part of $n$, so that $n=2^\nu n'$
with $n'$ odd. For an odd positive integer $h$ we use the Jacobi
symbol $(\frac{\cdot}{h})$, with $(\frac{\cdot}{1})=1$.
For a sequence $\alpha=(\alpha_n)_{n\ge1}$ with
$|\alpha_n|\le1$ and an integer $v\ge1$ put
\begin{equation}\label{ch1:eq-jacobi-family}
             c_{\alpha,v}(n)=\alpha_n
                              \left(\frac{-v}{n'}\right).
\end{equation}
The point of writing the quadratic character in this order is
that we can sum over \emph{all} integers $v$ in an interval.
For a fixed $n$ the dependence on $v$ is a Dirichlet character
modulo $n'$ times the sign $(\frac{-1}{n'})$. We shall recover
the prime twists by taking $v=d$.

\begin{proposition}[Mean value of the theta tails]
\label{ch1:prop-theta-mean}
Let $j\in\{0,1\}$ and $0<\delta\le1$. Uniformly for $T\ge1$
and for all complex sequences $\alpha$ with $|\alpha_n|\le1$,
\begin{equation}\label{ch1:eq-theta-mean}
 \sum_{1\le v\le T^2}
       \int_{1/T}^\infty
            |\vartheta_{c_{\alpha,v},j}(u)|\,\frac{du}{u}
                   \ll_{j,\delta} T^{2+\delta}.
\end{equation}
\end{proposition}

\begin{proof}
Write $V=\lfloor T^2\rfloor$, $c_v=c_{\alpha,v}$ and
$w=w_j$. We first prove that
\begin{equation}\label{ch1:eq-theta-square}
 \sum_{v=1}^V|\vartheta_{c_v,j}(u)|^2
            \ll_{j,\delta}T^2u^{-2\delta}
                    \qquad(1/T\le u\le1).
\end{equation}
We shall use two elementary estimates for the weight. For
$0\le b\le2$,
\[
       z^bw(z)\ll_j\min(1,z^{-2})\qquad(z>0),
\]
since $z^{j+b}$ is bounded by one below one and the Gaussian
dominates $z^{j+b+2}$ above one. Splitting at $n=1/u$ as in
Lemma~\ref{ch1:lem-theta} gives
\begin{equation}\label{ch1:eq-weight-moment}
       \sum_{n\ge1}n^bw(nu)\ll_j u^{-1-b}
                  \qquad(0<u\le1,\quad 0\le b\le2).
\end{equation}

For a positive integer $l$ put
\[
                  S(l)=\sum_{v=1}^V
                                \left(\frac{-v}{l'}\right).
\]
The Jacobi symbols are real and multiplicative in the
denominator, and $(nm)'=n'm'$. Expanding the square, with
absolute convergence by \eqref{ch1:eq-gaussian-bound}, gives
\begin{equation}\label{ch1:eq-theta-expansion}
 \sum_{v=1}^V|\vartheta_{c_v,j}(u)|^2
    =u\sum_{n,m\ge1}\alpha_n\overline{\alpha_m}
                       w(nu)w(mu)S(nm).
\end{equation}
In particular all dependence on the phases of the coefficients
is confined to $\alpha_n\overline{\alpha_m}$.

If $l'$ is a square we use $|S(l)|\le V$. Otherwise the
character $v\mapsto(\frac{v}{l'})$ is non-principal. Indeed,
write $l'=p^eh$ with $e$ odd and $p\nmid h$, and take a
quadratic non-residue modulo $p$ which is congruent to $1$
modulo $h$, by the Chinese remainder theorem. The character at
this integer equals $-1$. Taking out the constant sign
$(\frac{-1}{l'})$ and using the P\'olya--Vinogradov inequality
\cite[Chapter~23]{Davenport}, we therefore have
\begin{equation}\label{ch1:eq-jacobi-pv}
 |S(l)|\ll (l')^{1/2}(1+\log l')
             \ll_\delta l^{1/2+\delta/2}
                   \qquad(l'\text{ not a square}).
\end{equation}
Here the character may be imprimitive. This is why it is
convenient to use the bound in terms of its modulus.

Taking absolute values in \eqref{ch1:eq-theta-expansion} and
extending the second sum below to all pairs, we obtain
\begin{equation}\label{ch1:eq-theta-pairs}
 \begin{aligned}
 \sum_{v=1}^V|\vartheta_{c_v,j}(u)|^2
 &\le T^2u\sum_{\substack{n,m\ge1\\(nm)'\ {\rm a\ square}}}
                                  w(nu)w(mu)\\
 &\quad{}+O_\delta\left(
        u\left(\sum_{n\ge1}n^{1/2+\delta/2}w(nu)\right)^2
                   \right).
 \end{aligned}
\end{equation}
The pairs in the first sum include all $n=m$. They also
include, for example, the pairs obtained by multiplying one
member of such a pair by an arbitrary power of $2$. We count
them by their product.

Indeed $w(z)\ll_j z^{-1/2-\delta}$, since
$1/2+\delta\le3/2$. Consequently
\[
 u\sum_{\substack{n,m\ge1\\(nm)'\ {\rm a\ square}}}w(nu)w(mu)
 \ll_j u^{-2\delta}
      \sum_{\substack{l\ge1\\l'\ {\rm a\ square}}}
                         \frac{\tau(l)}{l^{1/2+\delta}},
\]
where $\tau(l)$ is the number of positive divisors of $l$.
Every product in the last sum has a unique expression
$l=2^e r^2$, with $e\ge0$ and $r$ odd. The divisor bound
$\tau(l)\ll_\delta l^{\delta/2}$
\cite[Theorem~315]{HW08} thus gives
\[
 \sum_{\substack{l\ge1\\l'\ {\rm a\ square}}}
                       \frac{\tau(l)}{l^{1/2+\delta}}
 \ll_\delta
 \sum_{e\ge0}2^{-e(1/2+\delta/2)}
       \sum_{\substack{r\ge1\\r\ {\rm odd}}}r^{-1-\delta}
 \ll_\delta 1.
\]
This bounds the first contribution in
\eqref{ch1:eq-theta-pairs} by $O_{j,\delta}(T^2u^{-2\delta})$.

For the other contribution, \eqref{ch1:eq-weight-moment} with
$b=1/2+\delta/2$ gives
\[
 u\left(\sum_{n\ge1}n^{1/2+\delta/2}w(nu)\right)^2
       \ll_j u^{-2-\delta}
       \le T^2u^{-2\delta}\qquad(1/T\le u\le1).
\]
The last inequality is where the length of the theta series
enters. The factor $u^{-2}$ left by P\'olya--Vinogradov is at
most the length $T^2$ of the averaging range. This proves
\eqref{ch1:eq-theta-square}.

Cauchy's inequality in $v$ now gives
\[
       \sum_{v=1}^V|\vartheta_{c_v,j}(u)|
       \le V^{1/2}
          \left(\sum_{v=1}^V|\vartheta_{c_v,j}(u)|^2\right)^{1/2}
       \ll_{j,\delta} T^2u^{-\delta}.
\]
Integrating over $1/T\le u\le1$ costs a factor
$(T^\delta-1)/\delta$. For $u\ge1$ the bound
\eqref{ch1:eq-gaussian-bound} gives directly
\[
 \sum_{v=1}^V\int_1^\infty
          |\vartheta_{c_v,j}(u)|\,\frac{du}{u}
       \le K_W V\int_1^\infty u^{-3/2}e^{-u}\,du
       \ll T^2.
\]
Adding the two ranges proves \eqref{ch1:eq-theta-mean}.
\end{proof}

\subsection{The exceptional primes}

We can now put the two estimates together. In the detection
argument the lower bound for an exceptional tail was
$T^{2\delta}$. In the mean value estimate the average cost of a
tail was only $O_{j,\delta}(T^\delta)$. We need to realise both
tails of the primitive character attached to a twist in the
family \eqref{ch1:eq-jacobi-family}, with coefficients independent
of the prime.

\begin{proof}[Proof of Theorem~\ref{ch1:thm-zerodensity}]
For $d\in\cD_a$ we have $d\equiv7\pmod8$ and $d\nmid N$.
The supplementary laws give
$(\frac2d)=1$ and $(\frac{-1}d)=-1$. Hence for every $n\ge1$,
quadratic reciprocity \cite[Chapter~5, \S2]{IrelandRosen} gives
\begin{equation}\label{ch1:eq-twist-reciprocity}
           \psi_d(n)=\left(\frac{n}{d}\right)
                 =\left(\frac{n'}{d}\right)
                 =\left(\frac{-d}{n'}\right).
\end{equation}
Indeed, for $(n',d)=1$ the sign in interchanging $n'$ and $d$
is $(-1)^{(n'-1)/2}=(\frac{-1}{n'})$ since $d\equiv3\pmod4$.
When $d\mid n'$ both symbols vanish, and the convention for
denominator one covers the powers of $2$.

Fix $k\mid N$ and a character $\chi$ modulo $k$. Let $\chi^*$
be its primitive inducing character of conductor $M\mid k$
\cite[Chapter~5]{Davenport}. We claim that
\[
                     \xi_d=\chi^*\psi_d
\]
is primitive of conductor $Md$. To see this, recall that a
character modulo $Md$ is induced from a divisor $D$ precisely
when it is trivial on the units congruent to $1$ modulo $D$.
For a proper divisor $D$ with $d\nmid D$ we have $D\mid M$.
Choose an integer congruent to $1$ modulo $M$ and to a quadratic
non-residue modulo $d$. It is a unit modulo $Md$, is $1$ modulo
$D$ and has $\xi_d$-value $-1$. If $d\mid D$, write $D=hd$
with $h$ a proper divisor of $M$. By primitivity there is a
unit modulo $M$ congruent to $1$ modulo $h$ on which $\chi^*$
is non-trivial. Lift it to an integer congruent to $1$ modulo
$d$. This is possible since $(M,d)=1$, and again we have a
unit congruent to $1$ modulo $D$ on which $\xi_d$ is
non-trivial. These two cases prove the claim, including $M=1$
when only the first case occurs.

The parity $j$ of $\xi_d$ is determined by
\begin{equation}\label{ch1:eq-twist-parity}
                  (-1)^j=-\chi^*(-1),
\end{equation}
independently of $d$. The Euler products give, first in
$\sigma>1$ and then by continuation,
\begin{equation}\label{ch1:eq-twist-primitive}
 L(s,\chi\psi_d)=L(s,\xi_d)
        \prod_{\substack{p\mid k\\p\nmid M}}
                        (1-\xi_d(p)p^{-s}).
\end{equation}
For $\sigma>0$ each factor of the finite product is non-zero,
since $|\xi_d(p)p^{-s}|\le p^{-\sigma}<1$. Thus the zeros in
\eqref{ch1:eq-exceptional-zero} pass to the primitive character
without any change of region.

For this fixed $\chi$ take the two coefficient sequences
\[
                 \alpha_n=\chi^*(n),\qquad
                 \widetilde\alpha_n=\mu(n)\chi^*(n).
\]
Both are bounded in absolute value by one. By
\eqref{ch1:eq-twist-reciprocity} we have, with the notation of
\eqref{ch1:eq-jacobi-family},
\begin{equation}\label{ch1:eq-twist-coefficients}
           \xi_d=c_{\alpha,d},\qquad
           \mu\xi_d=c_{\widetilde\alpha,d}.
\end{equation}
Thus the same parity and the same two coefficient sequences
serve for the whole progression. In particular, complex
conjugation in the theta transformation and in the expansion
of the mean square has imposed no reality condition on $\chi$.

Fix $0<\delta\le1$ and $H\ge0$. For the primes $d\le X$ choose
the common truncation scale
\begin{equation}\label{ch1:eq-density-scale}
                         T=(NX)^{1/2}.
\end{equation}
Take $X$ sufficiently large that $T$ exceeds both thresholds
$T_0(j,\delta,H)$ of Proposition~\ref{ch1:prop-zero-detection}.
Let $\mathcal B_\chi(X)$ be the set of $d\in\cD_a$ up to $X$
for which \eqref{ch1:eq-exceptional-zero} holds for the fixed
character $\chi$. For such a $d$ the conductor of $\xi_d$
satisfies
\[
                     1<Md\le NX=T^2.
\]
By \eqref{ch1:eq-twist-primitive} and
Proposition~\ref{ch1:prop-zero-detection} we therefore have
$J_j(\xi_d,T)>T^{2\delta}$.

Now each $d\in\mathcal B_\chi(X)$ occurs among the integers
$1\le v\le T^2$. The integrands in \eqref{ch1:eq-theta-tail}
are non-negative, so \eqref{ch1:eq-twist-coefficients} allows
us to enlarge the sum to all these integers. Applying
Proposition~\ref{ch1:prop-theta-mean} twice gives
\begin{align*}
 \#\mathcal B_\chi(X)\,T^{2\delta}
 &\le\sum_{d\in\mathcal B_\chi(X)}J_j(\xi_d,T)\\
 &\le\sum_{1\le v\le T^2}\int_{1/T}^\infty
       \bigl(|\vartheta_{c_{\alpha,v},j}(u)|
          +|\vartheta_{c_{\widetilde\alpha,v},j}(u)|\bigr)
                                                   \,\frac{du}{u}\\
 &\ll_{j,\delta}T^{2+\delta}.
\end{align*}
It follows from \eqref{ch1:eq-density-scale} that
\[
              \#\mathcal B_\chi(X)\ll_\delta T^{2-\delta}
                          =(NX)^{1-\delta/2},
\]
where we have taken the larger of the two implied constants
for the parities. The total number of pairs $(k,\chi)$ with
$k\mid N$ and $\chi$ modulo $k$ is
$\sum_{k\mid N}\varphi(k)=N$. Summing the last bound over these
pairs proves the asserted estimate for the union of the
exceptional sets. The dependence on $H$ enters only through
the lower threshold for $X$.

Finally, given $\beta>1/2$ and $H\ge0$, take
\[
              \delta=\min\left(1,\frac{\beta-1/2}{9}\right).
\]
Then $1/2+9\delta\le\beta$. By the prime number theorem in
arithmetic progressions \cite[Chapter~20]{Davenport},
\[
       \#\{d\in\cD_a:d\le X\}
                 \sim\frac{X}{\varphi(N)\log X}.
\]
Since $X^{1-\delta/2}=o(X/\log X)$, the number of primes left
after removal of the exceptional sets tends to infinity. Each
remaining prime gives the required non-vanishing simultaneously
for every $k\mid N$ and every $\chi$ modulo $k$. In particular
we may take $k=q_0$ for any $q_0\mid N$. Every member of
$\cD_a$ is an odd prime prime to $q_0$, so this proves
\textup{(Z)} for $1/2<\beta<1$.
\end{proof}

For the application to \eqref{ch1:eq-admissible} we shall take
$N=q_0$ and $a=q_0/2-1$. The choice of $d$ can now be made
after the height $H$ has been specified. It remains to obtain
the one-sided estimate for every prime in this progression,
with the starting point of the estimate allowed to depend
on~$d$.

\section{Two scales and the bound required of the arithmetic argument}
\label{ch1:sec-two-scales}

We have now proved condition~\textup{(Z)} of
Theorem~\ref{ch1:thm-criterion} for the progressions of auxiliary
primes that we shall use. It remains to obtain~\textup{(B)}. We
describe here precisely what the arithmetic argument must supply.

The local calculation of Chapter~\ref{ch:2} will give contributions
of the form
\[
                  \Lambda_K(n)\pos{\frac{a}{n}-w},
\]
where $a$ is a differentiation order and $w$ is a weight at a
partner determined by $n$. There are two choices to make. The
value of $w$ determines the range of the prime sum, since the
positive part vanishes for $n\ge a/w$. The distribution of the
weights among the partners determines which residue classes
contribute to that sum. We shall give almost all the partners a
common weight, with cut-off $x_1$ so large that
Lemma~\ref{ch1:lem-decay} is effective enough for our purpose.
On a subset of a single residue class we change the weight to
give the desired cut-off $x$. The change will pick out precisely
the progression $n\equiv1\pmod{q_0}$.

\subsection{The two weights}

Fix an integer $q_0\ge3$ and an odd prime $d$. For the moment
we allow arbitrary real constants $c_1,c_{q_0}$, writing, for
$q\in\{1,q_0\}$ and $y\ge1$,
\begin{equation}\label{ch1:eq-two-U}
 U_q(y)=
 \sum_{\substack{1\le n\le y\\ n\equiv1\pmod q}}
       \Lambda_K(n)\left(\frac1n-\frac1y\right),
 \qquad
 R_q(y)=U_q(y)-\frac{\log y}{\varphi(q)}-c_q .
\end{equation}
Thus $R_q(y)$ here means $R_q^{(d)}(y;c_q)$ in the notation of
Section~\ref{ch1:sec-criterion}. The sum for $q=1$ is unrestricted.
We keep the full weight $\Lambda_K(n)=\Lambda(n)(1-\psi_d(n))$,
including $\Lambda_K(d^e)=\log d$ for every $e\ge1$.

Take real numbers $x,x_1,b$ with
\begin{equation}\label{ch1:eq-two-scales}
                  a=xb,\qquad 1\le x\le x_1\le a .
\end{equation}
Let $\Phi$ be a finite set with a map
\[
             \mathrm{cl}:\Phi\longrightarrow
                         (\Z/q_0\Z)^\times
\]
all of whose fibres have the same cardinality $f_0\ge1$. Put
\[
 f=\#\Phi=\varphi(q_0)f_0,\qquad
 \Phi_a=\mathrm{cl}^{-1}(1),
 \qquad
 \varnothing\ne\Phi_b\subseteq\mathrm{cl}^{-1}(-1).
\]
For each integer $n\ge1$ let $\pi_n:\Phi\to\Phi$ be a map with
the following properties. If $n\equiv1\pmod{q_0}$, then $\pi_n$
maps $\Phi_a$ bijectively onto $\mathrm{cl}^{-1}(-1)$. Otherwise
$\pi_n(\Phi_a)$ is disjoint from $\mathrm{cl}^{-1}(-1)$.
These are the only properties of the partner maps that enter
the calculation.

Give $\Phi$ the weight
\begin{equation}\label{ch1:eq-two-kappa}
 \kappa(\sigma)=
 \begin{cases}
     b=a/x,&\sigma\in\Phi_b,\\
     a/x_1,&\sigma\notin\Phi_b .
 \end{cases}
\end{equation}
For $\tau\in\Phi$ form the prime sum
\begin{equation}\label{ch1:eq-two-fin}
 \Sfin(\tau)=\sum_{1\le n\le a}
       \Lambda_K(n)\pos{\frac{a}{n}-\kappa(\pi_n(\tau))}.
\end{equation}
Its main term and the total remainder of interest are
\begin{equation}\label{ch1:eq-two-main}
 \begin{aligned}
 \Smain&=a\left(\log a-\frac1f\sum_{\sigma\in\Phi}
                              \log\kappa(\sigma)+c_1\right),\\
 \remd&=\sum_{\tau\in\Phi_a}\bigl(\Sfin(\tau)-\Smain\bigr).
 \end{aligned}
\end{equation}
The average in $\Smain$ runs over the whole of $\Phi$, whereas
the sum defining $\remd$ runs only over the fibre $\Phi_a$.
The equality of the fibre sizes will account for the factor
$1/\varphi(q_0)$ in the main term of the progression.

\begin{proposition}[The two-scale identity]\label{ch1:prop-two-scales}
For the data above we have
\begin{equation}\label{ch1:eq-two-identity}
 \remd=a\Bigl\{
     \#\Phi_b\bigl(R_{q_0}(x)-R_{q_0}(x_1)\bigr)
                     +\#\Phi_a R_1(x_1)\Bigr\}.
\end{equation}
If $m,\cL>0$ satisfy
\begin{equation}\label{ch1:eq-two-hyp}
            m\,\remd\le fa\cL^5,\qquad
            \#\Phi_a\le\#\Phi_b\,\cL ,
\end{equation}
then
\begin{equation}\label{ch1:eq-two-bound}
 R_{q_0}(x)\le
       \frac{\varphi(q_0)\cL^6}{m}
              +|R_{q_0}(x_1)|+\cL\,|R_1(x_1)|.
\end{equation}
\end{proposition}

\begin{proof}
For fixed $n$ let $\mathbf{1}_n$ be the indicator of
$n\equiv1\pmod{q_0}$. By the two properties of $\pi_n$,
\[
 \#\{\tau\in\Phi_a:\pi_n(\tau)\in\Phi_b\}
                       =\mathbf{1}_n\#\Phi_b .
\]
Indeed, in the indicated progression each element of $\Phi_b$
has exactly one preimage in $\Phi_a$, and outside it none has
a preimage there. Thus if we start with the weight $a/x_1$
everywhere, the change to $b$ replaces exactly
$\mathbf{1}_n\#\Phi_b$ summands for this $n$. Since
\[
       \pos{\frac an-\frac ay}
                     =a\pos{\frac1n-\frac1y},
\]
summing first over $\tau$ in \eqref{ch1:eq-two-fin} gives
\[
\begin{aligned}
 \frac1a\sum_{\tau\in\Phi_a}\Sfin(\tau)
 &=\sum_{1\le n\le a}\Lambda_K(n)
   \biggl\{\#\Phi_a\pos{\frac1n-\frac1{x_1}}\\
 &\hspace{13mm}
   +\mathbf{1}_n\#\Phi_b
     \left(\pos{\frac1n-\frac1x}
                    -\pos{\frac1n-\frac1{x_1}}\right)\biggr\}\\
 &=\#\Phi_a U_1(x_1)
                  +\#\Phi_b\bigl(U_{q_0}(x)-U_{q_0}(x_1)\bigr).
\end{aligned}
\]
Both cut-offs lie within the original range $n\le a$. On
substituting \eqref{ch1:eq-two-U}, the two occurrences of
$c_{q_0}$ cancel. Besides the remainders on the right of
\eqref{ch1:eq-two-identity} divided by $a$, we are left with
\begin{equation}\label{ch1:eq-two-logs}
 \#\Phi_a(\log x_1+c_1)
           +\frac{\#\Phi_b}{\varphi(q_0)}(\log x-\log x_1).
\end{equation}

On the other hand, the two values in \eqref{ch1:eq-two-kappa}
give
\[
 \begin{aligned}
 \log a-\frac1f\sum_{\sigma\in\Phi}\log\kappa(\sigma)
 &=\frac1f\sum_{\sigma\in\Phi}\log\frac a{\kappa(\sigma)}\\
 &=\log x_1+\frac{\#\Phi_b}{f}(\log x-\log x_1).
 \end{aligned}
\]
As $\#\Phi_a/f=1/\varphi(q_0)$, expression
\eqref{ch1:eq-two-logs} is exactly $\#\Phi_a\Smain/a$.
Subtracting proves \eqref{ch1:eq-two-identity}.

Now divide by $a\#\Phi_b>0$ and rearrange to obtain
\[
 R_{q_0}(x)=\frac{\remd}{a\#\Phi_b}
             +R_{q_0}(x_1)-\frac{\#\Phi_a}{\#\Phi_b}R_1(x_1).
\]
By \eqref{ch1:eq-two-hyp},
\[
 \frac{\remd}{a\#\Phi_b}
 \le\frac{f\cL^5}{m\#\Phi_b}
 =\frac{\varphi(q_0)\cL^5}{m}\frac{\#\Phi_a}{\#\Phi_b}
 \le\frac{\varphi(q_0)\cL^6}{m}.
\]
Bounding the two terms at $x_1$ in absolute value gives
\eqref{ch1:eq-two-bound}.
\end{proof}

The constant for the unrestricted sum has survived the
differencing. In particular, when we return to the normalisation
of Proposition~\ref{ch1:prop-mellin}, the constant required in
$\Smain$ is
\[
                     c_d(1)=-1-\ell_d
\]
by \eqref{ch1:eq-cd-one}. This is the constant that the
archimedean calculation must reproduce. The arithmetic argument
will have no need of a formula for $c_d(q_0)$.

\subsection{The saving at the first scale}

We now take $c_q=c_d(q)$ throughout. Fix a positive multiple
$q_0$ of $18480$ and a prime $d$ satisfying
\eqref{ch1:eq-admissible}. We specify the arithmetic assertion
on which the rest of the deduction is conditional. For every
$0<\eta<1/100$ and every sufficiently large \emph{integer} $x$,
depending on $q_0,d,\eta$, we require data as above satisfying
\eqref{ch1:eq-two-hyp}, with
\begin{equation}\label{ch1:eq-two-parameters}
 m\ge\sqrt x,\qquad
 \cL=\log b\le2x^\eta,\qquad
 \log x_1\ge x^{\eta/12}.
\end{equation}
In the construction $m$ is the least power of $2$ at least
$\sqrt x$ and $x_1=\lfloor\exp(x^{\eta/6})\rfloor$.
Chapter~\ref{ch:3} will realise the equal fibres and the partner
maps, establish the parameter bounds and reduce the first
inequality in \eqref{ch1:eq-two-hyp} to
Theorems~\ref{ch3:thm-A}, \ref{ch3:thm-B} and~\ref{ch3:thm-C}.

To see why these estimates suffice, apply
Lemma~\ref{ch1:lem-decay} with the two fixed moduli $q_0$ and
$1$. Taking the smaller of the two decay constants gives a
$c>0$ depending on $q_0,d$ such that
\[
 \begin{aligned}
 |R_{q_0}(x_1)|+\cL\,|R_1(x_1)|
 &\ll_{q_0,d}(1+2x^\eta)\exp(-c\sqrt{\log x_1})\\
 &\le (1+2x^\eta)\exp(-c x^{\eta/24}).
 \end{aligned}
\]
For fixed $\eta>0$ the last expression is $o(x^{-A})$ for
every $A>0$, since $x^{\eta/24}/\log x\to\infty$. Thus the
classical error term at the far scale gives all the accuracy
we need at the first scale. In particular, increasing the
threshold for $x$ makes the two terms together at most $x^{-1}$.
By \eqref{ch1:eq-two-bound} we obtain
\begin{equation}\label{ch1:eq-two-integer}
 R_{q_0}(x)\le
       64\varphi(q_0)x^{-1/2+6\eta}+x^{-1}.
\end{equation}
The factor $1/m$ supplies the square-root saving. Of the six
powers of $\log b$ spent against it, five come from the arithmetic
inequality and one from restricting the change of weight to
$\Phi_b$.

For the passage to real scales it is convenient to round upwards.
Each function $(1/n-1/y)_+$ is non-decreasing in $y$, and all
the coefficients $\Lambda_K(n)$ are non-negative. Hence for
$y\ge1$ and $N=\lceil y\rceil$ we have $U_{q_0}(y)\le U_{q_0}(N)$,
so that
\[
 R_{q_0}(y)\le R_{q_0}(N)
       +\frac{\log(N/y)}{\varphi(q_0)}
 \le R_{q_0}(N)+\frac1y .
\]
Given $0<\epsilon<1/100$, take $\eta=\epsilon/12$ in
\eqref{ch1:eq-two-integer}. Since $-1/2+6\eta<0$, we conclude
that for all sufficiently large real $y$,
\[
 R_{q_0}^{(d)}(y)
 \le64\varphi(q_0)y^{-1/2+\epsilon/2}+\frac2y
 \le \bigl(64\varphi(q_0)+2\bigr)y^{-1/2+\epsilon}.
\]
This proves Theorem~\ref{ch1:thm-onesided} subject to the
arithmetic assertion. The threshold may depend on $d$ and
$\epsilon$, while the displayed constant depends only on $q_0$.

\subsection{Conclusion of the analytic reduction}

Let $\chi$ be a Dirichlet character modulo $q$ and put
\[
 q_0=18480q,\qquad a_0=q_0/2-1,\qquad
 \cD=\{d\text{ prime}:d\equiv a_0\pmod{q_0}\}.
\]
Since $16\mid q_0$, we have $a_0\equiv7\pmod8$. Every odd
prime divisor of $q_0$ divides $q_0/2$, so that $a_0$ is
congruent to $-1$ modulo each such prime. Thus $(a_0,q_0)=1$.

Fix $1/2<\beta<1$. Theorem~\ref{ch1:thm-zerodensity}, with
$N=q_0$, supplies condition~\textup{(Z)} of
Theorem~\ref{ch1:thm-criterion} for this $\cD$. Choose
\[
             0<\epsilon<\min(1/100,\beta-1/2).
\]
For each $d\in\cD$, Theorem~\ref{ch1:thm-onesided} gives, for
all sufficiently large $y$,
\[
 R_{q_0}^{(d)}(y)\le C(q_0)y^{-1/2+\epsilon}
                              \le y^{\beta-1},
\]
the last inequality holding once
$y^{\beta-1/2-\epsilon}\ge C(q_0)$. This is~\textup{(B)}.
The freedom to increase the threshold separately for each $d$
is what allowed us to use the fixed-modulus estimate at $x_1$,
even though the choice of $d$ in~\textup{(Z)} depends on the
height of the rectangle.

Since $q\mid q_0$, Theorem~\ref{ch1:thm-criterion} now excludes
zeros of $L(s,\chi)$ in $\Real s>\beta$. Letting $\beta$ decrease
to $1/2$ gives Theorem~\ref{ch1:thm-main-hp}, and hence
Theorem~\ref{ch1:thm-main-cl} by the functional equation as in
Section~\ref{ch1:sec-problem}. The remaining task is to construct
the data and prove $m\,\remd\le fa\cL^5$. We begin with the
local calculation that produces the positive parts in
\eqref{ch1:eq-two-fin}.

\chapter{One derivative at an inert prime}\label{ch:2}

The constant left by the prime sums of Chapter~1 occurs again in the periods of an elliptic curve with complex multiplication. We shall use this coincidence to compare the size of a derivative at the complex places with its divisibility at the finite places. The comparison is sensitive to the choice of coordinate on the curve, since a change of scale enters to the power of the order of differentiation. We shall find a model with good reduction everywhere and a single algebraic unit whose conjugates bring all the period lattices to the same area.

The essential calculation takes place at an odd inert prime~$p$. Here the formal group of the curve has height two. In a suitable parameter, after rescaling, the denominators of the theta function are concentrated in an exponential coupling a variable with its odd Frobenius powers. In a product of theta functions the two variables in such a coupling can belong to different places. We shall see how to read off the partner of each place from the linear forms entering the product.

Each differentiation gains, up to the error in estimating a factorial, a factor of valuation
\[
 \frac1{p-1}-\frac1{p^2-1}
   =\frac p{p^2-1}=\frac1p+\frac1{p^3}+\frac1{p^5}+\cdots.
\]
The exponential takes back part of this gain. When a place is coupled to itself the two contributions can cancel. When its partner carries fewer derivatives than the place itself carries divided by the corresponding power of~$p$, a gain survives. It is measured by precisely the positive parts that occur in the prime sums.

We shall make this count for products of minors acting by differentiation. At the complex places Gaussian integration gives a bound for the same derivatives in terms of the factorials of the row lengths of a Young diagram. We shall finally pass from products of minors to individual Schur coefficients, retaining the divisibility obtained at the finite places.

\section{The CM curve and its period}\label{ch2:sec-cm-period}

\providecommand{\Cl}{\mathrm{Cl}}
\providecommand{\Art}{\operatorname{Art}}

Throughout the chapter $d\equiv7\pmod8$ is prime, $\psi_d$ is the Legendre symbol modulo~$d$, and
\[
 \ell_d=\gamma-\frac{L'(1,\psi_d)}{L(1,\psi_d)},
 \qquad C_d=\pi e^{\ell_d}\frac{2\pi}{\sqrt d},
\]
where $\gamma$ is Euler's constant. Recall how $\ell_d$ enters the prime sum at modulus one. The kernel $1/n-1/x$ for $x\ge n$ has Mellin transform $n^{-s}/(s(s-1))$ against $x^{-s}\,dx$. Thus the transform of the remainder of Chapter~1 is
\[
 \frac1{s(s-1)}
 \left(-\frac{\zeta'}{\zeta}(s)+\frac{L'}L(s,\psi_d)\right)
 -\frac1{(s-1)^2}-\frac{c_d(1)}{s-1}.
\]
The expression in parentheses is $(s-1)^{-1}-\ell_d+O(s-1)$ at~$1$. Keeping the linear term in $1/s=1-(s-1)+O((s-1)^2)$, we see that regularity there gives
\begin{equation}\label{ch2:eq-prime-constant}
 c_d(1)=-1-\ell_d.
\end{equation}
It is the term $\ell_d$ that we shall recover from the periods.

Put
\[
 K=\Q(\sqrt{-d})\subset\C,\qquad \sqrt{-d}=i\sqrt d,\qquad
 \omega=\frac{1+\sqrt{-d}}2,\qquad \cO_K=\Z[\omega].
\]
Write $N\alpha=\alpha\bar\alpha$ and use the ideal norm determined by
$\mathfrak a\overline{\mathfrak a}=N(\mathfrak a)\cO_K$ for nonzero fractional ideals. Let $\Cl$ be the ideal class group of $K$ and $h$ its order. The polynomial $X^2-X+(1+d)/4$ of $\omega$ reduces to $X(X-1)$ modulo~$2$, so
\begin{equation}\label{ch2:eq-two-split}
 2\cO_K=\mathfrak p\overline{\mathfrak p},\qquad
 \mathfrak p=(2,\omega),\qquad
 \overline{\mathfrak p}=(2,\bar\omega)
\end{equation}
with distinct factors of norm two.

\subsection{The choice of half-period}

For a complex lattice $L$ we use the usual Weierstrass functions, with
\[
 g_2(L)=60\sum_{w\in L\setminus\{0\}}w^{-4},\qquad
 g_3(L)=140\sum_{w\in L\setminus\{0\}}w^{-6},\qquad
 \Delta(L)=g_2(L)^3-27g_3(L)^2,
\]
and $j(L)=1728g_2(L)^3/\Delta(L)$. We omit the lattice from the notation when it is clear. By a half-period we mean a representative of a nonzero class in $\tfrac12L/L$.

We wish to fix the scale of $L$ by prescribing $\wp''(t)=2$ at a half-period~$t$. There are three choices of the class of $t$, and we can compare the resulting discriminants before making any change of scale. Put
\[
 s_L(u)=288\frac{\wp_L(u)^2}{\wp_L''(u)}-64
\]
at a half-period $u$. The useful feature of these scaled discriminants is their behaviour on dividing out a subgroup of order two.

\begin{lemma}[Scaled discriminants]\label{ch2:lem-scaled-discriminants}
Let $u_1,u_2,u_3$ represent the three half-periods of $L$. Put $e_i=\wp_L(u_i)$, $d_1=e_2-e_3$, $d_2=e_3-e_1$, $d_3=e_1-e_2$ and $s_i=s_L(u_i)$. The $e_i$ are distinct, $u_1+u_2\equiv u_3\pmod L$, and
\[
 \sum_i e_i=0,\qquad g_2=-4\sum_{i<j}e_ie_j,\qquad
 \Delta(L)=16(d_1d_2d_3)^2.
\]
For $(i,j,k)$ cyclically ordered we have
\[
 \wp_L''(u_i)=-2d_jd_k,\qquad
 s_i=-16\frac{d_i^2}{d_jd_k},\qquad
 \Delta(L)=s_i\left(\frac{\wp_L''(u_i)}2\right)^3.
\]
In particular,
\begin{equation}\label{ch2:eq-scaled-relations}
 \sum_i s_i=-48,\qquad \prod_i s_i=-2^{12},\qquad
 (s_i+16)^3=j(L)s_i.
\end{equation}
The value $s_L(u)$ depends only on $u\bmod L$, and for $c\in\C^\times$,
\[
 \wp_{cL}''(cu)=c^{-4}\wp_L''(u),\qquad s_{cL}(cu)=s_L(u).
\]
Finally $L'=L\cup(L+u_1)$ is a lattice containing $L$ with index two, $u_2$ is a half-period of $L'$, and
\begin{equation}\label{ch2:eq-two-isogeny}
 \wp_{L'}''(u_2)=2d_1^2,\qquad
 s_L(u_1)s_{L'}(u_2)=2^{12}.
\end{equation}
\end{lemma}

\begin{proof}
Oddness gives $\wp'(u_i)=0$, and the double zero of $\wp-e_i$ at $u_i$ accounts for its whole divisor of zeros modulo $L$. Thus the $e_i$ are the three distinct roots of $4X^3-g_2X-g_3$. Comparing coefficients and discriminants and using $\wp''=6\wp^2-g_2/2$ gives the formulas for $g_2,\Delta$ and $\wp''$. Substitution gives the rest of \eqref{ch2:eq-scaled-relations} and the formula for $s_i$ on using $3e_1=d_3-d_2$, $\sum d_i=0$ and $d_1^2-d_2d_3=3g_2/4$. Periodicity and homogeneity follow from the defining series. In $\tfrac12L/L$ the sum of two distinct nonzero classes is the third, so $u_2$ survives in the quotient by $u_1$. Splitting the absolutely convergent sums for $\wp''$ and $g_2$ over the two cosets of $L$ in $L'$ gives
\[
 \wp_{L'}''(z)=\wp_L''(z)+\wp_L''(z-u_1),\qquad
 g_2(L')=g_2(L)+10\wp_L''(u_1).
\]
At $u_2$ the first sum is $-2d_1(d_2+d_3)=2d_1^2$. The second identity then gives
$6\wp_{L'}(u_2)^2=2d_1^2+6e_1^2-8d_2d_3=24e_1^2$.
Hence $s_{L'}(u_2)=-256d_2d_3/d_1^2$, proving \eqref{ch2:eq-two-isogeny}.
\end{proof}

For a fractional ideal $\mathfrak a$ the two primes above~$2$ distinguish two of the half-periods. Let $u_1,u_2$ represent the nonzero classes in
\[
 \overline{\mathfrak p}^{-1}\mathfrak a/\mathfrak a,\qquad
 \mathfrak p^{-1}\mathfrak a/\mathfrak a,
\]
respectively, and take $u_3=u_1+u_2$. Indeed, the two enlarged lattices lie in $\tfrac12\mathfrak a$ and contain $\mathfrak a$ with index two by \eqref{ch2:eq-two-split}. Their intersection is $\mathfrak a$, since an element of the intersection is carried into $\mathfrak a$ by $\mathfrak p+\overline{\mathfrak p}=\cO_K$. Thus $u_3$ represents the unique half-period outside both enlarged lattices. For $C=[\mathfrak a]$ put
\[
 r_i(C)=s_{\mathfrak a}(u_i)\qquad(1\le i\le3).
\]
Multiplying $\mathfrak a$ by an element of $K^\times$ carries the three classes to the corresponding classes for the new ideal. Lemma~\ref{ch2:lem-scaled-discriminants} therefore makes the $r_i$ well defined on $\Cl$.

\begin{proposition}[Unit discriminant]\label{ch2:prop-unit-discriminant}
The values $r_1(C),r_2(C)$ are algebraic integers and $r_3(C)$ is an algebraic unit. Moreover,
\[
 \prod_{C\in\Cl}r_3(C)=(-1)^h,\qquad
 j(\mathfrak a)=\frac{(r_3(C)+16)^3}{r_3(C)}
 \quad(C=[\mathfrak a]).
\]
For every $\mathfrak a$ one can choose $\Omega\in\C^\times$ and a half-period $t$ of $\Lambda=\Omega\mathfrak a$ such that
\begin{equation}\label{ch2:eq-normalisation}
 \omega t\notin\Lambda,\qquad \bar\omega t\notin\Lambda,\qquad
 \wp_\Lambda''(t)=2.
\end{equation}
For every such pair $\Delta(\Lambda)=r_3([\mathfrak a])$.
\end{proposition}

\begin{proof}
The multiplier ring of $\mathfrak a$ is $\cO_K$, as one sees by multiplying $\alpha\mathfrak a\subset\mathfrak a$ by $\mathfrak a^{-1}$. Thus $\C/\mathfrak a$ has complex multiplication by $\cO_K$ and $j(\mathfrak a)$ is algebraic \cite[Theorem~2.1(1)]{LR18}. By the cubic in \eqref{ch2:eq-scaled-relations} all the $r_i(C)$ lie in a common number field. We shall prove the assertions about their absolute values directly from the two isogenies, including at the places above~$2$.

Put $g=[\mathfrak p]$. Dividing out $u_1$ replaces $\mathfrak a$ by $\mathfrak a'=\overline{\mathfrak p}^{-1}\mathfrak a$, of class $gC$. The image of $u_2$ is still the half-period killed by $\mathfrak p$, since
\[
 u_2\notin\mathfrak a',\qquad
 u_2\in\mathfrak p^{-1}\mathfrak a
       \subset\mathfrak p^{-1}\mathfrak a'.
\]
Thus \eqref{ch2:eq-two-isogeny} gives the first identity below, and comparison with the product of the three scaled discriminants at $gC$ gives the second,
\begin{equation}\label{ch2:eq-forward-cycle}
 r_1(C)r_2(gC)=2^{12},\qquad
 r_1(gC)r_3(gC)=-r_1(C).
\end{equation}
Interchanging the two primes gives
\begin{equation}\label{ch2:eq-backward-cycle}
 r_2(C)r_1(g^{-1}C)=2^{12},\qquad
 r_2(g^{-1}C)r_3(g^{-1}C)=-r_2(C).
\end{equation}

Fix any nonarchimedean absolute value on the field of the $r_i(C)$. Suppose $|r_1(C)|>1$. Then $|r_2(gC)|<1$ by \eqref{ch2:eq-forward-cycle}, so the sum in \eqref{ch2:eq-scaled-relations} gives
\[
 |r_1(gC)+r_3(gC)|\le1,\qquad
 |r_1(gC)r_3(gC)|=|r_1(C)|>1.
\]
The two summands must have equal absolute value, since otherwise the larger would be the absolute value of their sum. Consequently
\[
 |r_1(gC)|=|r_1(C)|^{1/2}>1.
\]
Each step around the cycle of $C$ under $g$ would replace the absolute value by its square root, which is impossible on returning to $C$. Hence $|r_1(C)|\le1$ everywhere. The reverse cycle \eqref{ch2:eq-backward-cycle} gives $|r_2(C)|\le1$, and the sum now gives $|r_3(C)|\le1$.

Multiplying the second identity of \eqref{ch2:eq-forward-cycle} over the class group gives
\[
 \left(\prod_C r_1(C)\right)\left(\prod_C r_3(C)\right)
      =(-1)^h\prod_C r_1(C).
\]
All the factors are nonzero, so $\prod_C r_3(C)=(-1)^h$. It follows that $|r_3(C)|=1$ for every $C$. This proves the integrality and unit assertions at all finite places. The formula for $j$ follows from the cubic.

Finally, for a half-period $t$ of $\Lambda$, the condition $\omega t\in\Lambda$ is equivalent to $\mathfrak p t\subset\Lambda$, since $2t\in\Lambda$, and likewise for $\bar\omega$. Thus the first two conditions of \eqref{ch2:eq-normalisation} pick out the class of $\Omega u_3$. Choose
\[
 \Omega^4=\wp_{\mathfrak a}''(u_3)/2,\qquad t=\Omega u_3.
\]
Homogeneity gives the last condition, and for any pair satisfying all three we have $\Delta(\Lambda)=s_\Lambda(t)=r_3(C)$ by Lemma~\ref{ch2:lem-scaled-discriminants}.
\end{proof}

We can now write down the curve. For a pair satisfying \eqref{ch2:eq-normalisation} put $e=\wp(t)$ and choose $a_1$ with $a_1^2=12e$. Since $g_2=12e^2-4$ and $\wp'(t)=0$, substituting $X=\wp(w)-e$ in the Weierstrass equation gives
\[
 \wp'(w)^2=4X^3+12eX^2+4X.
\]
Writing $\wp'(w)=2Y+a_1X$ identifies $\C/\Lambda$ with
\begin{equation}\label{ch2:eq-cm-curve}
 E_{\rm CM}\colon\quad Y^2+a_1XY=X^3+X,
 \qquad T_0=(0,0)
\end{equation}
with $t$ mapping to $T_0$. The discriminant of this equation is
\[
 a_1^4-64=144e^2-64=s_\Lambda(t)=\Delta(\Lambda).
\]
Hence $a_1$ is an algebraic integer and \eqref{ch2:eq-cm-curve} is a smooth model at every finite prime of $K(a_1)$. We shall use its coordinates translated through $T_0$,
\begin{equation}\label{ch2:eq-translated-xy}
 x(z)=\wp(z+t)-\wp(t),\qquad
 y(z)=\tfrac12\bigl(\wp'(z+t)-a_1x(z)\bigr).
\end{equation}

\subsection{The mean period}

Write $A(L)$ for the area of a fundamental parallelogram of $L$ and put
\[
 \widetilde A(L)=A(L)|\Delta(L)|^{1/6}.
\]
Under $L\mapsto cL$ the area is multiplied by $|c|^2$ and the discriminant by $c^{-12}$. Thus $\widetilde A$ is invariant under homothety. For $C\in\Cl$ let $\Lambda_C$ be the lattice of any fractional ideal in $C$ and put $F_C=\log\widetilde A(\Lambda_C)$.

The Kronecker--Chowla--Selberg mean in our normalisation is
\begin{equation}\label{ch2:eq-mean-period}
 \frac1h\sum_C\log\frac{\widetilde A(\Lambda_C)}{\pi}
       =\ell_d+\log\frac{2\pi}{\sqrt d},
 \qquad\text{or equivalently}\qquad
 \frac1h\sum_C F_C=\log C_d.
\end{equation}
We give the comparison of constant terms to fix the factors of $2$ and $\pi$. Choose $\mathfrak b$ in $C^{-1}$ with oriented basis $w_1,w_2$, and put $\tau_C=w_2/w_1$, $y_C=\Imag\tau_C>0$. The integral ideals in $C$ are $(\alpha)\mathfrak b^{-1}$ for $0\ne\alpha\in\mathfrak b$, each counted twice since $\cO_K^\times=\{\pm1\}$. As $|w_1|^2y_C=A(\mathfrak b)=N(\mathfrak b)\sqrt d/2$, the partial zeta function is
\[
 \zeta(s,C)=\frac12\left(\frac{\sqrt d}{2}\right)^{-s}
       \sum_{(m,n)\in\Z^2\setminus\{(0,0)\}}
               \frac{y_C^s}{|m+n\tau_C|^{2s}}.
\]
By Kronecker's first limit formula \cite[Ch.~I, \S1, Theorem~1]{Siegel61} the sum on the right is
\[
 \frac{\pi}{s-1}+2\pi\left(\gamma-\log2
    -\tfrac12\log\bigl(y_C|\eta(\tau_C)|^4\bigr)\right)+O(s-1),
\]
where $\eta$ denotes the Dedekind eta function. Sum over $C$ and compare with $\zeta_K(s)=\zeta(s)L(s,\psi_d)$ \cite[Theorem~4.3]{Washington97}. The residues give $L(1,\psi_d)=\pi h/\sqrt d$. Dividing the constant terms by this common residue gives
\[
 \gamma+\frac{L'(1,\psi_d)}{L(1,\psi_d)}
 =2\gamma-2\log2-\frac1h\sum_C\log\bigl(y_C|\eta(\tau_C)|^4\bigr)
       -\log\frac{\sqrt d}{2}.
\]
The last term comes from differentiating the factor $(\sqrt d/2)^{-s}$. Thus the mean of $\log(y_C|\eta(\tau_C)|^4)$ is $\ell_d-\log2-\tfrac12\log d$. By the discriminant product \cite[Ch.~VII, \S4.4, Theorem~6]{Serre73},
\[
 \Delta(\Z+\Z\tau)=(2\pi)^{12}\eta(\tau)^{24},\qquad
 \widetilde A(\mathfrak b)=4\pi^2y_C|\eta(\tau_C)|^4.
\]
Inversion permutes the classes, giving \eqref{ch2:eq-mean-period}.

\subsection{One unit for all the conjugates}

Let $H\subset\C$ be the Hilbert class field of $K$ and write
$\sigma_B=\Art(B)$ for the Artin isomorphism $\Cl\to\operatorname{Gal}(H/K)$, with prime ideals acting by Frobenius. For $\sigma\in\operatorname{Aut}(\C/K)$ we denote by $\Lambda^\sigma$ the lattice with invariants
\[
 g_i(\Lambda^\sigma)=\sigma(g_i(\Lambda))\qquad(i=2,3).
\]
This is conjugation of the Weierstrass equation with its differential. The periods themselves enter through complex uniformisation.

\begin{theorem}[The Chowla--Selberg period]\label{ch2:thm-conjugate-period}
Let $\Lambda=\Omega\mathfrak a$ with $\Omega\in\C^\times$. If $\sigma|_H=\sigma_B$ and $[\mathfrak b]=B$, then $\Lambda^\sigma$ is homothetic to $\mathfrak b^{-1}\mathfrak a$ and
\[
 \widetilde A(\Lambda^\sigma)
     =\widetilde A(\Lambda_{[\mathfrak a]B^{-1}}).
\]
There is an algebraic unit $u_1$, depending only on $d$ and $[\mathfrak a]$, such that for any $w$ with $w^{12}=\Delta(\Lambda)$ the number $u=u_1w$ satisfies
\begin{equation}\label{ch2:eq-common-area}
 A(\Lambda^\sigma)|\sigma(u)|^2=C_d
     =\pi e^{\ell_d}\frac{2\pi}{\sqrt d}
 \qquad\bigl(\sigma\in\operatorname{Aut}(\C/K)\bigr).
\end{equation}
If $\Lambda$ has a half-period satisfying \eqref{ch2:eq-normalisation}, then $u$ is an algebraic unit.
\end{theorem}

\begin{proof}
By definition $\Delta(\Lambda^\sigma)=\sigma(\Delta(\Lambda))$ and $j(\Lambda^\sigma)=\sigma(j(\Lambda))$. The main theorem of complex multiplication for $j$ in conductor one \cite[Theorem~3.2(1)]{LR18} gives $j(\mathfrak a)\in H$ and
\[
 j(\Lambda^\sigma)=\sigma_B(j(\mathfrak a))
                   =j(\mathfrak b^{-1}\mathfrak a).
\]
Equality of $j$-invariants gives homothety \cite[Theorem~10.9]{COX13}, proving the assertion about the normalised area.

To pass from the mean to each individual area we use elliptic discriminant quotients. For a fractional ideal $\mathfrak c$ put
$q_{\mathfrak c}=\Delta(\cO_K)/\Delta(\mathfrak c)$. The ideal and reciprocity formulas of Oukhaba \cite[\S2.1, equation~(2.1)]{Ouk09} give
\[
 q_{\mathfrak c}\in H^\times,\qquad
 q_{\mathfrak c}\cO_H=\mathfrak c^{12}\cO_H,\qquad
 \sigma_B(q_{\mathfrak c})
    =\frac{\Delta(\mathfrak l)}{\Delta(\mathfrak c\mathfrak l)}
    \quad\bigl([\mathfrak l]=B^{-1}\bigr).
\]
For each $A\in\Cl$ choose an ideal $\mathfrak c$ in $A$ and put
\[
 \varepsilon_A=\frac{N(\mathfrak c)^{12}}
                      {q_{\mathfrak c}q_{\overline{\mathfrak c}}}.
\]
The denominator generates the ideal
$(\mathfrak c\overline{\mathfrak c})^{12}\cO_H=N(\mathfrak c)^{12}\cO_H$,
so $\varepsilon_A\in\cO_H^\times$.

The same pairing of ideals gives a second difference of the logarithms of the normalised areas. Indeed, since
$A(\mathfrak c\mathfrak l)/A(\mathfrak l)=N(\mathfrak c)$, reciprocity gives
\[
 \frac16\log|\sigma_B(q_{\mathfrak c})|
     =\log N(\mathfrak c)+F_{B^{-1}}-F_{AB^{-1}}.
\]
Replacing $\mathfrak c$ by $\overline{\mathfrak c}$ leaves the norm unchanged and replaces $A$ by $A^{-1}$. The two norm terms cancel against the numerator of $\varepsilon_A$, leaving
\begin{equation}\label{ch2:eq-second-difference}
 \log|\sigma_B(\varepsilon_A)|
   =6\bigl(F_{AB^{-1}}+F_{A^{-1}B^{-1}}-2F_{B^{-1}}\bigr).
\end{equation}

Now put $\varepsilon=\prod_A\varepsilon_A$. For fixed $B$ both $AB^{-1}$ and $A^{-1}B^{-1}$ run through the whole class group as $A$ varies. Thus
\[
 \log|\sigma_B(\varepsilon)|
   =12\sum_C F_C-12hF_{B^{-1}}.
\]
Choose $u_0^{24h}=\varepsilon$ and put $H'=H(u_0)$. Both $u_0$ and its inverse are integral, being roots of monic equations with constant terms $-\varepsilon$ and $-\varepsilon^{-1}$, respectively. For every embedding $s\colon H'\to\C$ extending $\sigma_B$ we obtain
\[
 F_{B^{-1}}+2\log|s(u_0)|=\frac1h\sum_C F_C.
\]
Substitution of \eqref{ch2:eq-mean-period} gives
\begin{equation}\label{ch2:eq-class-unit}
 \widetilde A(\Lambda_{B^{-1}})|s(u_0)|^2
       =\pi e^{\ell_d}\frac{2\pi}{\sqrt d}=C_d.
\end{equation}
The freedom to take any extension $s$ allows us to translate the initial ideal class.

Indeed, extend $\Art([\mathfrak a]^{-1})$ to an embedding $\iota\colon H'\to\C$ and take $u_1=\iota(u_0)$. For $\sigma|_H=\sigma_B$ the composite $\sigma\circ\iota$ extends $\Art(B[\mathfrak a]^{-1})$. Applying \eqref{ch2:eq-class-unit} to this composite gives
\[
 \widetilde A(\Lambda^\sigma)|\sigma(u_1)|^2
 =\widetilde A(\Lambda_{[\mathfrak a]B^{-1}})|\sigma(u_1)|^2=C_d.
\]
Finally $\sigma(w)^{12}=\Delta(\Lambda^\sigma)$, whence
$|\sigma(w)|^2=|\Delta(\Lambda^\sigma)|^{1/6}$. This converts the normalised area into the ordinary area in \eqref{ch2:eq-common-area}. Under \eqref{ch2:eq-normalisation}, Proposition~\ref{ch2:prop-unit-discriminant} makes $\Delta(\Lambda)$ a unit, so its twelfth root $w$ and hence $u$ are algebraic units.
\end{proof}

We fix henceforth a pair $(\Lambda,t)$ satisfying \eqref{ch2:eq-normalisation}. The change of variable $z\mapsto z/u$ in a theta function for $\Lambda$ brings the area at every conjugate over $K$ to $C_d$ and costs nothing at any finite place. In particular the scale entering the complex estimates satisfies
\[
 \log\frac{C_d}{\pi}
   =-1-c_d(1)+\log\frac{2\pi}{\sqrt d}.
\]
\section{The theta exponent and odd powers of Frobenius}
\label{ch2:sec-inert-exponent}

Fix a lattice $\Lambda=\Omega\mathfrak a$ and a half-period $t$ as in
\eqref{ch2:eq-normalisation}. At an odd prime $p$ inert in $K$, we shall find a scale $\varpi$ of valuation $1/(p^2-1)$ at which the Taylor series of the hermitian theta function takes the form
\[
 \hat\theta(\varpi X)
   =W(X)\exp\left(
       \frac{\varpi^{p+1}}p\,\lambda
       \sum_{\substack{e\geq1\\e\ {\rm odd}}}
       \sum_{k\geq0}(X^{p^e}X)^{p^k}\right),
 \qquad W\in\cO[[X]],\quad \lambda\in\cO^\times.
\]
Thus all possible denominators are concentrated in one exponential. We have written $X^{p^e}X$ as a product because, when we pass to several variables, its two factors will come from two specified places.

The parity of $e$ has two origins. The formal group has height two, and a suitable parameter, after rescaling, reduces modulo $p$ to
\[
 P=X+X^{p^2}+X^{p^4}+\cdots.
\]
On the other hand, conjugation on $\cO_K/p\cO_K$ is Frobenius, so the norm acts on the Teichm\"uller representatives by the $(p+1)$-st power. We shall use the norm character to select a part of the theta logarithm whose reduction, after a further scalar division, is a multiple of $P^pP$. The two factors have odd and even Frobenius exponents respectively. The assertion that the multiple is a unit will require a separate calculation with the invariant differential.

\subsection{The translated coordinates and the invariant differential}

Recall the curve \eqref{ch2:eq-cm-curve} and the functions
\eqref{ch2:eq-translated-xy}. Write $e_t=\wp(t)$, so that
$a_1^2=12e_t$, and put
\[
 E_{\rm CM}\colon Y^2+a_1XY=X^3+X,\qquad T_0=(0,0).
\]
By Proposition~\ref{ch2:prop-unit-discriminant},
$\Delta(\Lambda)=a_1^4-64$ is an algebraic unit. Thus $a_1$ is an algebraic integer and $L=K(a_1)$ is a number field. The equation has integral coefficients and unit discriminant, so it gives a smooth elliptic model at every finite prime of $L$.

We shall use the coordinates
\[
 x(z)=\wp(z+t)-e_t,\qquad
 y(z)=\frac{\wp'(z+t)-a_1x(z)}2
\]
near $z=0$. They parametrise a neighbourhood of $T_0$, whereas the formal group is taken at the point at infinity $O_\infty$. The translation between the two neighbourhoods matters for the normalisation of the logarithm.

\begin{proposition}[The integral parameter on the cubic]
\label{ch2:prop-inert-cubic-parameter}
The map
\[
 \Phi(w)=\left(\wp(w)-e_t,\,
       \frac{\wp'(w)-a_1(\wp(w)-e_t)}2\right)
       \quad(w\notin\Lambda),\qquad
 \Phi(\Lambda)=O_\infty,
\]
induces a group isomorphism $\C/\Lambda\longrightarrow E_{\rm CM}(\C)$.
We have $\Phi(t)=T_0$, of order two, and
$(x(z),y(z))=\Phi(z)+T_0$ wherever the coordinates are finite.

At every finite prime the function $s=Y\circ\tau_{T_0}$, where
$\tau_{T_0}$ denotes translation by $T_0$, is an integral parameter at the identity. The invariant differential
\begin{equation}\label{ch2:eq-invariant-differential}
 \frac{dX}{2Y+a_1X}=\frac{dY}{3X^2+1-a_1Y}
\end{equation}
pulls back under $\Phi$ to $dw$ and has leading term $ds$ in this parameter. The series $\hat y\in L[[z]]$ is the compositional inverse of the formal logarithm in $s$, and
\begin{equation}\label{ch2:eq-inert-x-in-y}
 \hat x=X_s(\hat y),\qquad
 X_s=Y^2+a_1X_sY-X_s^3,\qquad
 X_s\in Y^2\Z[a_1][[Y]],
\end{equation}
where the equation determines $X_s$ uniquely among series with zero constant term.
\end{proposition}

\begin{proof}
Since $\wp'(t)=0$ and $\wp''(t)=2$, we have
$4e_t^3-g_2e_t-g_3=0$ and $12e_t^2-g_2=4$. Thus the coordinates of $\Phi(w)$ satisfy
\[
 (2Y+a_1X)^2
   =4(X+e_t)^3-g_2(X+e_t)-g_3
   =4X^3+a_1^2X^2+4X,
\]
which gives the equation of the curve. The change of coordinates
$(X,Y)\mapsto(X+e_t,2Y+a_1X)$ preserves lines and the point at infinity, hence the chord-and-tangent law. The group assertion follows from the Weierstrass uniformisation
\cite[Proposition~VI.3.6]{Sil09}. In particular $\Phi(t)=T_0$ and
$\Phi(z+t)=\Phi(z)+T_0$. At zero we have
\[
 \hat x=z^2+O(z^4),\qquad y(0)=0,\qquad
 y'(0)=\frac{\wp''(t)-a_1\wp'(t)}2=1.
\]

Let $R$ be the completed local ring of the number field at the prime in question. The point $T_0$ is a section of the smooth model, and its double is the identity by separatedness. At $(0,0)$ the polynomial
$F=Y^2+a_1XY-X^3-X$ has partial derivative $F_X=-1$. Indeed the equation $F(X_s,Y)=0$ determines the coefficients of $X_s$ successively by \eqref{ch2:eq-inert-x-in-y}, since the right hand side in degree $n$ involves only coefficients of $X_s$ of degree less than $n$. It gives $X_s=Y^2+\cdots$ over $\Z[a_1]$. In $R[[X,Y]]$ we have
\[
 F=(X-X_s)\bigl(a_1Y-X^2-XX_s-X_s^2-1\bigr),
\]
with second factor a unit. The completed local ring at $T_0$ is therefore $R[[Y]]$. Translation by $T_0$ gives $R[[s]]$ at the identity, with $X\circ\tau_{T_0}=X_s(s)$. Substituting the analytic coordinates gives $\hat x=X_s(\hat y)$.

Differentiating the cubic gives the equality in
\eqref{ch2:eq-invariant-differential}. The first expression pulls back to $dw$, since $2Y+a_1X=\wp'(w)$, and the second is regular at $T_0$ with leading term $dY$. By translation invariance the differential at the identity is consequently
\[
 \frac{ds}{3X_s(s)^2+1-a_1s}.
\]
Its formal integral with zero constant term is the normalised formal logarithm $\log_E(s)$ \cite[Chapter~IV, \S5]{Sil09}. In particular its coefficients lie in $L$. Since $s(\Phi(z))=y(z)$, pull-back and integration give $\log_E(\hat y(z))=z$. This proves the assertion about $\hat y$, including its field of definition. The identities persist under completion, since formal integration and compositional inversion here commute with embeddings of fields of characteristic zero.
\end{proof}

\subsection{Hermitian theta and odd multiplication}

Write $A=A(\Lambda)$. The quasi-period map $\eta$ of $\zeta$ extends uniquely from a lattice basis to a real-linear map on $\C$, hence has a unique expression $w\mapsto aw+c\bar w$. For an oriented basis $w_1,w_2$ the Legendre relation gives
\[
 2\pi i=\eta(w_1)w_2-\eta(w_2)w_1
       =c(\bar w_1w_2-\bar w_2w_1)=2iAc.
\]
We choose $b=-a/2$, so that
$\eta(w)+2bw=(\pi/A)\bar w$. The \emph{hermitian theta function} is
\begin{equation}\label{ch2:eq-theta-normalised}
 \theta(z)=e^{bz^2-\zeta(t)z}\frac{\sigma(z+t)}{\sigma(t)},
 \qquad g=-\log\hat\theta,\qquad c_0=e_t-2b.
\end{equation}
It is entire, has value one at zero and has simple zeros precisely on $t+\Lambda$. To see its evenness, use the oddness of $\zeta$ to get $\eta(2t)=2\zeta(t)$, and apply the transformation law of $\sigma$ for the period $2t$ to $-z-t$. Since the sigma sign at $2t$ is $-1$, this gives
$\sigma(t-z)=e^{-2\zeta(t)z}\sigma(t+z)$. Thus $g$ is even with zero constant term. Twice logarithmically differentiating \eqref{ch2:eq-theta-normalised} gives
\begin{equation}\label{ch2:eq-theta-weierstrass}
 g''=c_0+\hat x.
\end{equation}

For $w\in\Lambda$ let $\psi(w)$ be the sign in
$\sigma(z+w)=\psi(w)e^{\eta(w)(z+w/2)}\sigma(z)$, equal to $1$ for $w\in2\Lambda$ and $-1$ otherwise
\cite[Chapter~18, \S1]{Lang87}. Substitution gives
\begin{equation}\label{ch2:eq-inert-hermitian-automorphy}
 \theta(z+w)=\chi(w)
       \exp\left(\frac{\pi}{A}\bar w(z+w/2)\right)\theta(z),
 \qquad
 \chi(w)=\psi(w)e^{\eta(w)t-\zeta(t)w}.
\end{equation}
Here $\chi(w)$ is a sign depending only on $w\bmod 2\Lambda$. Indeed
\[
 \eta(w)t-\zeta(t)w
    =\tfrac12\bigl(\eta(w)2t-\eta(2t)w\bigr)\in\pi i\Z
\]
by the Legendre relation, and adding twice a period changes this expression by an element of $2\pi i\Z$.

\begin{proposition}[Odd CM multiplication]
\label{ch2:prop-inert-odd-multiplication}
Let $\alpha\in\cO_K$ satisfy $\alpha\equiv1\pmod{2\cO_K}$, and put
$N=N\alpha=\alpha\bar\alpha$. Let $\mathcal W_\alpha$ represent the non-zero classes of $\alpha^{-1}\Lambda/\Lambda$ modulo sign, and put $x_0(w)=\wp(w)-e_t$. Then $N$ is odd, the set $\mathcal W_\alpha$ has $(N-1)/2$ elements, and the $x_0(w)$ for $w\in\mathcal W_\alpha$ are distinct and non-zero. With
\[
 R_\alpha(U)=\prod_{w\in\mathcal W_\alpha}
                    \left(1-\frac{U}{x_0(w)}\right)
\]
we have the meromorphic identity and the corresponding formal identity
\begin{align}
 \theta(\alpha z)&=\theta(z)^N R_\alpha(x(z)),
                        \label{ch2:eq-inert-odd-multiplication}\\
 \exp\bigl(Ng(z)-g(\alpha z)\bigr)&=R_\alpha(\hat x(z)).
                        \label{ch2:eq-inert-odd-log-multiplication}
\end{align}
\end{proposition}

\begin{proof}
Write $\alpha=1+2\beta$. Then
$N=1+2(\beta+\bar\beta)+4\beta\bar\beta$ is odd. For $w\in\Lambda$ we have $\chi(\alpha w)=\chi(w)=\chi(w)^N$, and
\[
 \overline{\alpha w}\,(\alpha z+\alpha w/2)
                  =N\bar w(z+w/2).
\]
Thus \eqref{ch2:eq-inert-hermitian-automorphy} makes the quotient
$\theta(\alpha z)/\theta(z)^N$ elliptic. This is the use of the hermitian quadratic correction in the multiplication formula.

Since $\alpha t\equiv t\pmod\Lambda$, the numerator has a simple zero at $t$ and its other zeros modulo $\Lambda$ are the points $w-t$ with $w$ a non-zero class in $\alpha^{-1}\Lambda/\Lambda$. The quotient therefore has pole order $N-1$ at $t$ when $N>1$, and all its zeros are simple. The kernel has order $[\Lambda:\alpha\Lambda]=|\alpha|^2=N$ by comparison of areas. Each class is killed by $N$, so no non-zero class is its own negative or is the class of $t$. As $\wp$ identifies precisely the pairs of opposite points, the assertions about $\mathcal W_\alpha$ and $x_0(w)$ follow.

For each representative $w$ the function $x(z)-x_0(w)$ has a double pole at $t$ and zeros at $w-t$ and $-w-t$. These zeros are distinct and hence simple. Thus $R_\alpha(x(z))$ has the same divisor as the elliptic quotient. Their ratio is constant and both have value one at zero. This also covers $N=1$ with the empty product. Taking Taylor series proves \eqref{ch2:eq-inert-odd-log-multiplication}. In particular, for every odd rational prime $p$,
\begin{equation}\label{ch2:eq-theta-p-isogeny}
 \hat\theta(pz)=\hat\theta(z)^{p^2}R_p(\hat x(z)),
 \qquad 2\deg R_p=p^2-1.
\end{equation}
\end{proof}

The quadratic coefficient of $g$ can now be determined algebraically. All the $x_0(w)$ in the product are algebraic, since they are the $X$-coordinates of points of $E_{\rm CM}$ killed by $N$. Take $\alpha_0=1+2\omega=2+\sqrt{-d}$, of norm $d+4$. Comparing coefficients of $z^2$ in \eqref{ch2:eq-inert-odd-log-multiplication} gives
\begin{equation}\label{ch2:eq-inert-c0-torsion}
 \bigl(\alpha_0^2-N\alpha_0\bigr)\frac{c_0}{2}
       =\sum_{w\in\mathcal W_{\alpha_0}}\frac1{x_0(w)},
 \qquad
 \alpha_0^2-N\alpha_0=2\sqrt{-d}\,\alpha_0\ne0.
\end{equation}
Thus $c_0\in\Qb$. By \eqref{ch2:eq-theta-weierstrass} and the two zero initial conditions, $g$ and $\hat\theta$ have coefficients in $\Qb$. All our formal identities commute with embeddings of these coefficients, including the rescaling of the argument by a CM integer when that integer is transported as well.

Fix an odd prime $p$ and an embedding of $\Qb$ into a complete algebraically closed extension of $\Q_p$. Suppress the embedding, write $v(p)=1$, $v(0)=+\infty$, and denote the valuation ring and its maximal ideal by $\cO$ and $\mathfrak m$. Put
\begin{equation}\label{ch2:eq-y-integral-ring}
 \mathcal R=\{F(\hat y(z)):F\in\cO[[X]]\}.
\end{equation}
This is the ring of series integral in the parameter $s$ of the good model. In particular $\hat x\in\mathcal R$ by
\eqref{ch2:eq-inert-x-in-y}. Integrality in the additive coordinate $z$ will require a change of scale.

For $\alpha\equiv1\pmod{2\cO_K}$ with $p\nmid N\alpha$, each denominator $x_0(w)$ in $R_\alpha$ is a unit. Indeed $Q=\Phi(w)$ is a non-zero point of odd order dividing $N\alpha$. Reduction is injective on prime-to-$p$ torsion
\cite[Proposition~VII.3.1(b)]{Sil09}, so $Q$ reduces to a point distinct from both $O_\infty$ and $T_0$. Its affine coordinates are integral, since the last coordinate of a primitive projective tuple is a unit for a point of finite reduction. If $X(Q)$ reduced to zero, the cubic would give $Y(Q)^2\equiv0$ in the residue field, forcing reduction to $T_0$. This proves the assertion, and hence
\begin{equation}\label{ch2:eq-inert-odd-integrality}
 \exp\bigl(N\alpha\,g(z)-g(\alpha z)\bigr)\in\mathcal R
 \qquad
 \bigl(\alpha\equiv1\pmod{2\cO_K},\ p\nmid N\alpha\bigr).
\end{equation}

\subsection{The character of the parameter}

We first take $p$ inert in $K$. The shape of the parameter will also be used at $p=d$, so we give the rescaling calculation with the notation
\[
 (\pi_0,q)=
 \begin{cases}
  (p,p^2),&p\text{ inert},\\
  (\sqrt{-d},d),&p=d.
 \end{cases}
\]
In both cases $N\pi_0=q$. Write $\mu_{q-1}$ for the group of $(q-1)$-st roots of unity in $\cO$.

\begin{proposition}[The projected parameter]
\label{ch2:prop-inert-projected-parameter}
At an odd inert prime put
\begin{equation}\label{ch2:eq-inert-projection}
 T(z)=\frac1{q-1}\sum_{\xi\in\mu_{q-1}}\xi^{-1}\hat y(\xi z).
\end{equation}
Then $T=z+O(z^q)$, its degrees are congruent to $1$ modulo $q-1$, and $\mathcal R=\cO[[T]]$. The unique series satisfying
$T(\pi_0z)=G(T(z))$ has the form
\begin{equation}\label{ch2:eq-inert-G-shape}
 G(U)=\pi_0U+\sum_{n\geq q}g_nU^n\in\cO[[U]],
 \qquad g_n=0\ \text{unless }n\equiv1\pmod{q-1},
 \qquad g_q\in\cO^\times.
\end{equation}
For every choice
\begin{equation}\label{ch2:eq-general-varpi}
 \varpi^{q-1}=-\frac{\pi_0}{g_q}
\end{equation}
we have
\begin{equation}\label{ch2:eq-general-Y-powers}
 v(\varpi)=\frac{v(\pi_0)}{q-1},\qquad
 Y(X):=\frac{T(\varpi X)}{\varpi}\in\cO[[X]],\qquad
 Y(X)\equiv\sum_{b\geq0}X^{q^b}\pmod{\pi_0\cO[[X]]}.
\end{equation}
The same conclusions hold at $p=d$ with the indicated $\pi_0,q$.
\end{proposition}

\begin{proof}
The full CM action is defined over $L$. Indeed, under $\Phi$ the endomorphism ring consists of the scalars preserving $\mathfrak a$, hence is $\cO_K$ by invertibility of $\mathfrak a$, and $K\subset L$ \cite[Theorem~II.2.2(b)]{Sil94}. Over the completed local ring at the prime of $L$ induced by our embedding, the smooth proper elliptic model is an abelian scheme, hence the N\'eron model of its generic fibre \cite[\S1.2, Proposition~8, p.~15]{BLR90}. The N\'eron mapping property therefore extends every CM endomorphism uniquely over this model. In the parameter $s$ they give series $U_\alpha\in X\cO[[X]]$ with
\begin{equation}\label{ch2:eq-cm-y}
 \hat y(\alpha z)=U_\alpha(\hat y(z)).
\end{equation}
In fact conjugating $U_\alpha$ by the formal logarithm gives an additive series in characteristic zero, hence a linear one. Its slope is $\alpha$, as follows by pulling back the invariant differential under multiplication by $\alpha$ on $\C/\Lambda$.

The ring $\mathcal R$ is closed under coefficientwise limits in the valued field. If $F_j(\hat y)\to H$ coefficientwise, composition with $\log_E$ gives $F_j\to H(\log_E)$ coefficientwise, since the inner series has zero constant term. The latter limit has coefficients in the closed ring $\cO$, which proves the assertion.

For inert $p$ the completion of $\cO_K$ at $p$ is the ring of integers of the unramified quadratic extension of $\Q_p$. Its residue field is $\mathbf F_{p^2}$, whose non-zero elements lift uniquely to $\mu_{q-1}$ by Hensel's lemma. We can therefore approximate any $\xi\in\mu_{q-1}$ by elements of $\cO_K$. Equation \eqref{ch2:eq-cm-y} and closure give $\hat y(\xi z)\in\mathcal R$. At $p=d$ the roots in question are already in $\Z_p$, and rational integers suffice for the approximation.

We need also the first non-zero degree of $U_{\pi_0}$ after reduction modulo $\mathfrak m$. At an inert prime the reduction is supersingular by \cite[Chapter~13, Theorem~12]{Lang87}. Its formal group has height two
\cite[Theorem~V.3.1 and Chapter~IV, \S7]{Sil09}. Thus in any integral parameter
\[
 [p]_s(U)=pU+\sum_{n\geq2}a_nU^n,\qquad
 a_n\in\mathfrak m\ (2\leq n<p^2),\qquad a_{p^2}\in\cO^\times.
\]
At the ramified prime the reduction is again supersingular by Deuring's reduction theorem \cite[Theorem~1.1]{Bla13}. Here
$U_{\pi_0}\circ U_{\pi_0}=[-d]_s$, whose reduction has order $d^2$. Orders multiply under composition of non-zero series of positive order over the residue field, so the reduction of $U_{\pi_0}$ has order $d$. In either case the order is $q$.

The average \eqref{ch2:eq-inert-projection} belongs to $\mathcal R$. The character sum retains exactly the terms of $\hat y$ of degree $1$ modulo $q-1$, in particular its linear term $z$. Writing $T=H(\hat y)$, we have $H\in\cO[[X]]$ with linear term $X$ and zero constant term. Its compositional inverse is integral by successive comparison of coefficients. Thus $T$ generates $\mathcal R$, and
$G=H\circ U_{\pi_0}\circ H^{-1}$ is the unique multiplication series in this parameter. Since $T(\xi z)=\xi T(z)$, we have $G(\xi U)=\xi G(U)$, giving the support in \eqref{ch2:eq-inert-G-shape}. Conjugation by a series with linear term $U$ preserves the first non-zero term of the reduced series. Hence $g_q$ is a unit.

Choose a root in \eqref{ch2:eq-general-varpi}, which has the asserted valuation. For $n=1+j(q-1)$ the coefficient of $Y^n$ in $G(\varpi Y)/\varpi$ is $g_n(-\pi_0/g_q)^j$. The term with $j=1$ is $-\pi_0Y^q$, and all later coefficients are divisible by $\pi_0^2$. Thus
\begin{equation}\label{ch2:eq-general-scaled-functional}
 Y(\pi_0X)=\pi_0\bigl(Y-Y^q+\pi_0 E(Y)\bigr),
 \qquad E\in U^{2q-1}\cO[[U]].
\end{equation}
Writing $Y=\sum_{n\geq1}y_nX^n$, we have $y_1=1$ and for $n\geq2$
\[
 (1-\pi_0^{n-1})y_n=[X^n]\bigl(Y^q-\pi_0E(Y)\bigr).
\]
The right hand side involves only earlier coefficients, and the multiplier on the left is a unit. Induction gives integrality of $Y$. Dividing \eqref{ch2:eq-general-scaled-functional} by $\pi_0$ and reducing now gives
$Y-Y^q\equiv X\pmod{\pi_0}$. The quotient $\cO/\pi_0\cO$ has characteristic $p$, so $\sum_{b\geq0}X^{q^b}$ solves the reduced equation. The difference $D$ of two solutions with zero constant term satisfies $D=D^q$, impossible in its first non-zero degree. This proves \eqref{ch2:eq-general-Y-powers}.
\end{proof}

The height assertion used reduction modulo $\mathfrak m$. The last congruence is stronger, with modulus $\pi_0\cO$. The gap between degrees $q$ and $2q-1$ in the multiplication series is what supplied this precision.

We record two consequences of the parameter construction. Since $T=z+O(z^q)$, every $F(T)\in\mathcal R$ agrees with $F(z)$ in degrees less than $q$, so its coefficients in those degrees are integral. Also, if $\mathcal P_i$ denotes projection onto the degrees congruent to $i$ modulo $q-1$, then
\begin{equation}\label{ch2:eq-inert-project-substitute}
 \mathcal P_i(F(T))=(\mathcal P_iF)(T).
\end{equation}
Indeed every monomial of $T^j$ has degree congruent to $j$. Projection also commutes with any scalar rescaling of the variable.

\subsection{The norm character and the Frobenius congruence}

Take $p$ inert, so $q=p^2$. For $\xi\in\mu_{q-1}$ we claim that
\begin{equation}\label{ch2:eq-inert-theta-symmetry}
 \exp\bigl(\xi^{-(p+1)}g(\xi z)-g(z)\bigr)\in\mathcal R.
\end{equation}
To see the simultaneous effect of approximation on the scalar and its norm, choose $\alpha_j\in\cO_K$ tending to $\xi^{-1}$ in the unramified quadratic completion. By the Chinese remainder theorem we may prescribe the approximations modulo $p^j\cO_K$ and at the same time require $\alpha_j\equiv1\pmod{2\cO_K}$. They are units at $p$. Conjugation acts on $\mathbf F_{p^2}$ by Frobenius and hence on its Teichm\"uller lifts by the $p$-th power, by uniqueness of the lift. Consequently
\[
 \bar\alpha_j\longrightarrow\xi^{-p},\qquad
 N\alpha_j\longrightarrow\xi^{-(p+1)}.
\]
Each coefficient of the exponential in \eqref{ch2:eq-inert-odd-integrality} is a polynomial in $\alpha_j$ and $N\alpha_j$ with fixed coefficients. Passing to the limit in $\mathcal R$ gives
$\exp(\xi^{-(p+1)}g(z)-g(\xi^{-1}z))\in\mathcal R$. Substitution of $\xi z$ for $z$ preserves $\mathcal R$ by equivariance of $T$, proving \eqref{ch2:eq-inert-theta-symmetry}.

Multiplication by $p$ itself requires a different argument. The torsion denominators in $R_p$ are now outside the scope of the prime-to-$p$ reduction argument. The degree of the polynomial allows us to recover all its coefficients from the part of the Taylor series where the parameter is still $z$ to the required order.

\begin{lemma}[Frobenius congruence]
\label{ch2:lem-inert-frobenius}
At an odd inert prime,
\begin{equation}\label{ch2:eq-inert-theta-frob}
 p^2g(z)-g(pz)\in p\mathcal R.
\end{equation}
\end{lemma}

\begin{proof}
Put $D=p^2g(z)-g(pz)$ and $b_n=[z^n]g$. The coefficients of $D$ vanish through degree two, the quadratic term cancelling regardless of $c_0$. For $3\leq n<q$, \eqref{ch2:eq-theta-weierstrass} gives
\[
 n(n-1)b_n=[z^{n-2}]\hat x\in\cO.
\]
At most one of $n,n-1$ is divisible by $p$, and neither by $p^2$. Thus $v(b_n)\geq-1$, whence $(p^2-p^n)b_n\in p\cO$. Below degree $q$ the series $D$ therefore agrees with $pB$ for some $B\in z\cO[z]$.

By \eqref{ch2:eq-theta-p-isogeny}, $\exp D=R_p(\hat x)$. Since $v(p^k/k!)\geq1$ for $k\geq1$, all coefficients of $R_p(\hat x)-1$ below degree $q$ belong to $p\cO$. Write $R_p(U)-1=\sum_{i=1}^{(q-1)/2}r_iU^i$. For every index in this sum, $2i<q$ and
\begin{equation}\label{ch2:eq-frobenius-triangular}
 [z^{2i}]\bigl(R_p(\hat x)-1\bigr)
     =r_i+\sum_{j<i}r_j[z^{2i}]\hat x^{\,j},
\end{equation}
because $\hat x$ has initial term $z^2$. All coefficients multiplying the earlier $r_j$ are integral. Induction gives $r_i\in p\cO$ for every $i$.

We have obtained $R_p(\hat x)=1+pH$ with $H\in\mathcal R$ and $H(0)=0$. Hence
\[
 D=\log(1+pH)
   =p\sum_{k\geq1}(-1)^{k+1}\frac{p^{k-1}}k H^k
   \in p\mathcal R.
\]
Indeed $v(k)\leq k-1$, and an integral series in an element of $\mathcal R$ of zero constant term belongs to $\mathcal R$.
\end{proof}

\subsection{The inert exponent}

Set
\begin{equation}\label{ch2:eq-inert-S}
 S(X)=\sum_{\substack{e\geq1\\e\ {\rm odd}}}
                     \sum_{k\geq0}(X^{p^e}X)^{p^k},
 \qquad c_\varpi=\frac{\varpi^{p+1}}p.
\end{equation}
All sums of formal series below are finite in each degree. We retain the projected logarithm in the statement in order to identify the first coefficient of the exponent.

\begin{theorem}[Normal form at an inert prime]
\label{ch2:thm-inert-exponent}
Let $p$ be odd and inert in $K$. For any embedding as above and any $\varpi$ chosen by \eqref{ch2:eq-general-varpi}, put
\[
 g^\flat=\mathcal P_{p+1}g,\qquad
 \Xi(X)=-\frac{g^\flat(\varpi X)}{c_\varpi}.
\]
There are $\lambda\in\cO^\times$ and $W_0,W\in1+X\cO[[X]]$ such that
\begin{align}
 \Xi&\in\cO[[X]],\qquad
 \Xi\equiv\lambda S\pmod{p\cO[[X]]},
                              \label{ch2:eq-inert-refined-congruence}\\
 \hat\theta(\varpi X)
    &=W_0(X)\exp(c_\varpi\Xi(X))
      =W(X)\exp(c_\varpi\lambda S(X)).
                              \label{ch2:eq-inert-normal-form}
\end{align}
In particular $v(\varpi)=1/(p^2-1)$ and $v(c_\varpi p)=1/(p-1)$.
\end{theorem}

\begin{proof}
We first separate an integral factor, then determine the remaining exponent modulo $p$. We prove the unit assertion at the end.

\emph{Averaging the logarithm.}
The character sum gives
\[
 \sum_{\xi\in\mu_{q-1}}\xi^{-(p+1)}g(\xi z)
                         =(q-1)g^\flat(z).
\]
Exponentiating the difference from $(q-1)g(z)$, we find by
\eqref{ch2:eq-inert-theta-symmetry} that
\[
 \exp(g^\flat-g)^{q-1}
    =\prod_{\xi\in\mu_{q-1}}
          \exp\bigl(\xi^{-(p+1)}g(\xi z)-g(z)\bigr)
    \in\mathcal R.
\]
The right hand side has the form $B(T)$ with $B\in1+X\cO[[X]]$. Its $(q-1)$-st root with constant term one belongs to $\mathcal R$, since in the parameter $T$ each successive coefficient of the root is determined with multiplier $q-1$, a unit. Uniqueness of this root over the field gives $\exp(g^\flat-g)=F_0(T)$ with $F_0\in1+X\cO[[X]]$. This extraction permits us to average the logarithm although the integrality in \eqref{ch2:eq-inert-theta-symmetry} concerns its exponential.

Since $\hat\theta=\exp(-g)$, we obtain
\begin{equation}\label{ch2:eq-inert-first-factorisation}
 \hat\theta(\varpi X)=F_0(\varpi Y(X))\exp(c_\varpi\Xi(X)).
\end{equation}
The first factor is integral by \eqref{ch2:eq-general-Y-powers}, and gives $W_0$.

\emph{The projected functional equation.}
By Lemma~\ref{ch2:lem-inert-frobenius} write
$p^2g(z)-g(pz)=pB_f(T(z))$ with $B_f\in\cO[[U]]$. Apply
$\mathcal P_{p+1}$ and use \eqref{ch2:eq-inert-project-substitute}.
Since $0<p+1<q-1$, the first two possible degrees in this character are $p+1$ and $p+q$. Thus
\begin{equation}\label{ch2:eq-inert-projected-Frob}
 p^2g^\flat(z)-g^\flat(pz)
   =p\bigl(lT^{p+1}+T^{p+q}H(T)\bigr),
 \qquad l\in\cO,\quad H\in\cO[[U]].
\end{equation}
Substitute $z=\varpi X$, use $T(\varpi X)=\varpi Y(X)$ and divide by $-c_\varpi$. This gives
\[
 p^2\Xi(X)-\Xi(pX)
   =-p^2\bigl(lY^{p+1}
          +\varpi^{q-1}Y^{p+q}H(\varpi Y)\bigr).
\]
With $\lambda=-l$, comparison of coefficients and division by $p^2$ yield
\begin{equation}\label{ch2:eq-inert-Xi-exact}
 (1-p^{n-2})[X^n]\Xi
    =\lambda[X^n]Y^{p+1}-\varpi^{q-1}r_n,
 \qquad r_n=[X^n]\bigl(Y^{p+q}H(\varpi Y)\bigr)\in\cO.
\end{equation}
The extra factor $\varpi^{q-1}$ has valuation one. Both $\Xi$ and $Y^{p+1}$ vanish below degree $p+1$, so the zero of the multiplier at $n=2$ causes no difficulty. For $n\geq p+1$ we divide by
$1-p^{n-2}\equiv1\pmod p$ and obtain
\[
 \Xi\in\cO[[X]],\qquad \Xi\equiv\lambda Y^{p+1}\pmod p.
\]

\emph{Odd powers of Frobenius.}
In $(\cO/p\cO)[[X]]$ put $P=\sum_{b\geq0}X^{p^{2b}}$. By
\eqref{ch2:eq-general-Y-powers} the image of $Y^{p+1}$ is
\[
 P^pP=\sum_{a,b\geq0}X^{p^{2a+1}+p^{2b}}
     =\sum_{\substack{e\geq1\\e\ {\rm odd}}}
            \sum_{k\geq0}(X^{p^e}X)^{p^k}.
\]
Indeed take $k=\min(2a+1,2b)$ and $e=|2a+1-2b|$. Conversely, of the two indices $k,k+e$ exactly one is odd, which recovers $2a+1$ and $2b$ uniquely. Thus every pair occurs with multiplicity one. This proves \eqref{ch2:eq-inert-refined-congruence} with $\lambda$ so far known to be integral.

Write $\Xi=\lambda S+pG_0$, where $G_0\in X\cO[[X]]$. The scale in \eqref{ch2:eq-general-varpi} gives
\[
 v(c_\varpi p)=\frac{p+1}{p^2-1}=\frac1{p-1}.
\]
Since $v(n!)\leq n/(p-1)$, the exponential $\exp(c_\varpi pG_0)$ is integral. Absorbing it into $W_0$ in
\eqref{ch2:eq-inert-first-factorisation} proves
\eqref{ch2:eq-inert-normal-form}. The same argument works in any finite number of variables whenever the error in the integral exponent is $\pi_0G_0$ with $G_0(0)=0$ and $v(c_\varpi\pi_0)\geq1/(p-1)$.

\emph{The first coupling.}
The initial term of $S$ is $X^{p+1}$, so
\begin{equation}\label{ch2:eq-inert-lambda-test}
 \lambda\equiv[X^{p+1}]\Xi
       =-p[z^{p+1}]g
       =-\frac{[z^{p-1}]\hat x}{p+1}\pmod{p\cO},
\end{equation}
the last equality following from \eqref{ch2:eq-theta-weierstrass}. In particular the coefficient to be tested is independent of the quadratic correction $b$. We show that $[z^{p-1}]\hat x$ is a unit by passing to a square root of $\hat x$.

By \eqref{ch2:eq-inert-x-in-y}, $X_s(Y)=Y^2U(Y)$ for some
$U\in1+Y\cO[[Y]]$. Since $2$ is a unit, comparison of coefficients in the square gives $\sqrt U\in1+Y\cO[[Y]]$. Put
\[
 u(z)=\hat y(z)\sqrt{U(\hat y(z))},\qquad
 u(z)^2=\hat x(z),\qquad Z=u^{-1}
\]
with the inverse taken under composition. We have $u=z+\cdots$ and $u\in\mathcal R$, so its coefficients through degree $p$ are integral, as $p<p^2$. Recursive inversion gives the same integrality through degree $p$ for $Z$.

Put $B=a_1^2/4\in\cO$. From $\hat x'=2\hat y+a_1\hat x$ and the cubic we get
\[
 (\hat x')^2=4\hat x(1+B\hat x+\hat x^2).
\]
Substituting $\hat x=u^2$, cancelling $4u^2$ and using $u'(0)=1$ gives the differential in this coordinate,
\begin{equation}\label{ch2:eq-inert-Z-differential}
 Z'(u)=(1+Bu^2+u^4)^{-1/2}.
\end{equation}
In the rest of the calculation a tilde denotes reduction modulo $\mathfrak m$. Set $h=(p-1)/2$ and write
\[
 C(V)=(1+\widetilde B V+V^2)^h=\sum_r C_rV^r
\]
over the residue field. For $0\leq r\leq h$,
$\widetilde{[u^{2r}]Z'}=C_r$. Indeed the binomial expansion in this degree uses only factorials $j!$ with $j\leq r<p$, and the exponent $-1/2$ reduces to $h$. In particular
\[
 C_h=\widetilde{[u^{p-1}]Z'}
     =\widetilde{p[u^p]Z}=0,
\]
where we have used integrality of $Z$ in degree $p$.

The adjacent coefficient cannot vanish. Differentiating $C$ gives
$(1+\widetilde B V+V^2)C'=h(\widetilde B+2V)C$, whence
\begin{equation}\label{ch2:eq-inert-Cr-recurrence}
 rC_r=(h-r+1)\widetilde B C_{r-1}+(2h-r+2)C_{r-2}
 \qquad(r\geq2).
\end{equation}
For $2\leq r\leq h$ the last multiplier $p+1-r$ is non-zero in the residue field. If $C_{h-1}$ vanished, descent from $C_h=C_{h-1}=0$ would give $C_0=0$, whereas $C_0=1$. For $h=1$ the desired assertion is already $C_0=1$.

Finally we must recover the coefficient in the additive coordinate. For $0\leq r<p-1$,
\[
 [u^{p-1}]Z^rZ'=\frac{p}{r+1}[u^p]Z^{r+1}\in p\cO,
\]
by the integrality through degree $p$. For $r=p-1$ the coefficient on the left is one, and larger $r$ give zero. Since the coefficients of $\hat x$ through degree $p-1$ are integral, we conclude that
\[
 \widetilde{[z^{p-1}]\hat x}
   =\widetilde{[u^{p-1}]\bigl(\hat x(Z(u))Z'(u)\bigr)}
   =\widetilde{[u^{p-3}]Z'(u)}
   =C_{h-1}\ne0.
\]
Thus $-p[z^{p+1}]g$ is a unit, and \eqref{ch2:eq-inert-lambda-test} proves the same for $\lambda$.

All these calculations apply to the curve over $K(a_1)$ at every prime above $p$. Its unit discriminant and the full CM action over that field, given by \cite[Theorem~II.2.2(b)]{Sil94}, supplied the good model and the action used to construct $T$.
\end{proof}

\subsection{The ramified prime}

Now take $p=d$, $\pi_0=\sqrt{-d}$ and $q=p$, so $\pi_0^2=-p$. The parameter of Proposition~\ref{ch2:prop-inert-projected-parameter} satisfies
\[
 T=z+O(z^p),\qquad
 Y(X)=\frac{T(\varpi X)}{\varpi}
          \equiv P(X):=\sum_{b\geq0}X^{p^b}\pmod{\pi_0}.
\]
The norm character on $\mu_{p-1}$ has weight two. Indeed for
$\xi\in\mu_{p-1}\subset\Z_p^\times$ take odd rational integers $n_j$ prime to $p$ tending to $\xi^{-1}$. Their norms $n_j^2$ tend to $\xi^{-2}$. Passing to the limit in
\eqref{ch2:eq-inert-odd-integrality} and substituting $\xi z$ for $z$ as before gives
\begin{equation}\label{ch2:eq-ramified-symmetry}
 \exp\bigl(\xi^{-2}g(\xi z)-g(z)\bigr)\in\mathcal R
 \qquad(\xi^{p-1}=1).
\end{equation}
The character now retains the quadratic term of $g$. We need to control that term first in the Frobenius congruence and then in solving the resulting equation.

For the former purpose return to \eqref{ch2:eq-inert-c0-torsion}.
Since $N\alpha_0=d+4$ is prime to $d$, the denominators in its sum are units and $\alpha_0$ is a unit. The factor $\sqrt{-d}$ therefore gives $v(c_0)\geq-1/2$. Next, $\pi_0=2\omega-1\equiv1\pmod{2\cO_K}$ has norm $d$. By the multiplication formula,
\[
 \exp D=R_{\pi_0}(\hat x),\qquad
 D=pg(z)-g(\pi_0z),\qquad \deg R_{\pi_0}=\frac{p-1}{2}.
\]
The coefficient in degree two is
\begin{equation}\label{ch2:eq-ramified-quadratic-D}
 [z^2]D=(p-\pi_0^2)\frac{c_0}{2}=pc_0\in\pi_0\cO.
\end{equation}
For $3\leq n<p$, $n(n-1)$ is a unit, so
\eqref{ch2:eq-theta-weierstrass} and the integrality of $\hat x$ below degree $p$ give $[z^n]g\in\cO$. Hence $[z^n]D\in\pi_0\cO$ throughout this range as well.

For $k\geq1$, Legendre's formula gives
$v(k!)\leq(k-1)/(p-1)$, so $v(\pi_0^k/k!)\geq1/2$.
Exponentiating the truncation of $D$ below degree $p$ shows that
$R_{\pi_0}(\hat x)-1$ has all coefficients in these degrees divisible by $\pi_0$. For each coefficient $r_i$ of $R_{\pi_0}-1$, the comparison in degree $2i$ of \eqref{ch2:eq-frobenius-triangular} applies, since $2i<p$. It gives $r_i\in\pi_0\cO$ by induction. Thus $R_{\pi_0}(\hat x)=1+\pi_0H$ with $H\in\mathcal R$ of zero constant term. Taking the logarithm gives
\begin{equation}\label{ch2:eq-ramified-Frob}
 pg(z)-g(\pi_0z)\in\pi_0\mathcal R,
\end{equation}
since $v(k)\leq v(k!)\leq(k-1)/2$ makes $\pi_0^{k-1}/k$ integral.

Define
\begin{equation}\label{ch2:eq-ramified-S}
 S_d(X)=\sum_{e\geq0}\sum_{k\geq0}
                  w_d(e,k)(X^{p^e}X)^{p^k},
 \qquad
 w_d(e,k)=
 \begin{cases}
  1/2,&e=0,\ k=0,\\
  1,&e=0,\ k>0,\\
  2,&e>0.
 \end{cases}
\end{equation}

\begin{theorem}[Normal form at the ramified prime]
\label{ch2:thm-ramified-exponent}
Let $p=d$ and choose $\varpi$ by \eqref{ch2:eq-general-varpi}.
With projection now taken modulo $p-1$, put
\[
 g^\flat=\mathcal P_2g,\qquad
 c_\varpi=\frac{\varpi^{p+1}}p,\qquad
 \Xi(X)=-\frac{g^\flat(\varpi X)}{c_\varpi}.
\]
There are $\lambda\in\cO$ and $W_0,W\in1+X\cO[[X]]$ such that
\begin{align}
 \Xi&\in\cO[[X]],\qquad
 \Xi\equiv\lambda S_d\pmod{\pi_0\cO[[X]]},
                          \label{ch2:eq-ramified-refined-congruence}\\
 \hat\theta(\varpi X)
   &=W_0(X)\exp(c_\varpi\Xi(X))
     =W(X)\exp(c_\varpi\lambda S_d(X)).
                          \label{ch2:eq-ramified-exponent-form}
\end{align}
Here $v(\varpi)=1/(2(d-1))$ and $v(c_\varpi\pi_0)=1/(d-1)$.
\end{theorem}

\begin{proof}
Averaging with the character in \eqref{ch2:eq-ramified-symmetry} gives
\[
 \exp(g^\flat-g)^{p-1}
    =\prod_{\xi\in\mu_{p-1}}
          \exp\bigl(\xi^{-2}g(\xi z)-g(z)\bigr)\in\mathcal R.
\]
Extracting the root with constant term one in the parameter $T$, as in the inert proof, gives $\exp(g^\flat-g)=F_0(T)$ with $F_0$ integral. Hence the first factorisation in
\eqref{ch2:eq-ramified-exponent-form} holds with $W_0=F_0(\varpi Y)$.

Write the left side of \eqref{ch2:eq-ramified-Frob} as $\pi_0B_f(T)$, where $B_f\in U\cO[[U]]$. On projecting by $\mathcal P_2$, the first two possible positive degrees are $2$ and $p+1$, so
\[
 pg^\flat(z)-g^\flat(\pi_0z)
    =\pi_0\bigl(lT^2+T^{p+1}H(T)\bigr),
 \qquad l\in\cO,\quad H\in\cO[[U]].
\]
Rescaling and dividing by $-c_\varpi$ gives
\[
 p\Xi(X)-\Xi(\pi_0X)
  =-p\pi_0\bigl(l\varpi^{1-p}Y^2
                       +Y^{p+1}H(\varpi Y)\bigr).
\]
The scalar $\pi_0\varpi^{1-p}$ is a unit by
\eqref{ch2:eq-general-varpi}. Put $\lambda=-\pi_0\varpi^{1-p}l$.
Dividing the coefficient equation by $p$, we obtain for $n\geq2$
\begin{equation}\label{ch2:eq-ramified-Xi-exact}
 \left(1-\frac{\pi_0^n}{p}\right)[X^n]\Xi
     =\lambda[X^n]Y^2-\pi_0r_n,\qquad
 r_n=[X^n]\bigl(Y^{p+1}H(\varpi Y)\bigr)\in\cO.
\end{equation}
The multiplier is $1+\pi_0^{n-2}$. For $n>2$ it is congruent to one modulo $\pi_0$, whereas in degree two it is exactly $2$. Since $[X^2]Y^2=1$ and $\Xi$ has no constant or linear term, we get
\[
 \Xi\in\cO[[X]],\qquad
 \Xi\equiv\lambda\left(Y^2-\frac{X^2}{2}\right)
       \equiv\lambda\left(P^2-\frac{X^2}{2}\right)
                                      \pmod{\pi_0}.
\]
In $P^2$ the diagonal pairs of Frobenius exponents give
$\sum_{k\geq0}X^{2p^k}$. Each off-diagonal pair with smaller index $k$ and difference $e>0$ occurs in both orders. Consequently
\[
 P^2-\frac{X^2}{2}
    =\frac{X^2}{2}+\sum_{k\geq1}X^{2p^k}
        +2\sum_{e\geq1}\sum_{k\geq0}(X^{p^e}X)^{p^k}
    =S_d(X).
\]
This accounts for all three weights in \eqref{ch2:eq-ramified-S}. Only the first diagonal term is halved by the exceptional divisor in \eqref{ch2:eq-ramified-Xi-exact}.

Finally \eqref{ch2:eq-general-Y-powers} gives
\[
 v(\varpi)=\frac1{2(d-1)},\qquad
 v(c_\varpi\pi_0)=\frac{d+1}{2(d-1)}-1+\frac12
                 =\frac1{d-1}.
\]
Writing $\Xi=\lambda S_d+\pi_0G_0$ with $G_0\in X\cO[[X]]$, the factorial estimate again gives $\exp(c_\varpi\pi_0G_0)\in1+X\cO[[X]]$. Its product with $W_0$ gives the second factorisation in \eqref{ch2:eq-ramified-exponent-form}.
\end{proof}

At the inert prime the first coupling survives reduction by
\eqref{ch2:eq-inert-lambda-test} and the calculation of the adjacent coefficient of the differential. At the ramified prime we have used only the integrality of $\lambda$. Here the exponent includes the coupling with $e=0$, which must be retained when counting derivatives.
\section{Torsion translates, Frobenius partners and attainable coefficients}
\label{ch2:sec-Frobenius-partners}

\providecommand{\pr}{\operatorname{pr}}

We shall apply the one-variable normal form to products of theta functions evaluated on linear forms. Two features of these products will be important. First, we may translate the factors by torsion points. After a common CM rescaling the translates contribute an integral factor, and the exponent is independent of the translating points. Secondly, the linear forms come from a resolution of the identity. In the exponent the resolution pairs a variable at one place with a variable at another, determined by Frobenius.

The normal form tells us where denominators can occur. Towards the end of the section we ask a converse question. Given the degrees at the different places, can we exhibit coefficients with large denominators? We shall do this for a product of several copies, allowing a monomial in the formal parameters on one copy. The estimates in this construction are \emph{upper} bounds for the valuation of a product of chosen coefficients. The count of derivatives later in the chapter will give \emph{lower} bounds valid for every jet under consideration.

\subsection{Normalised values at torsion points}

Put $c=\pi/A$ and write
\[
 \vartheta(u)=(T_u\theta)(0)=e^{-c|u|^2/2}\theta(u).
\]
The exponential compensates for the change of the hermitian norm under translation. At a torsion point the resulting complex number is algebraic, and its valuation is determined by the reduction of the point on the cubic after addition of the half-period.

\begin{theorem}[The valuation of a torsion value]
\label{ch2:thm-all-torsion-valuation}
Let $Mu\in\Lambda$ for some positive integer $M$. Then $\vartheta(u)$ is an algebraic integer, vanishing precisely on $t+\Lambda$. Otherwise, at every finite place of $\Qb$,
\begin{equation}\label{ch2:eq-all-torsion-valuation}
 v(\vartheta(u))=-\frac12\min\{0,v(x(u))\}.
\end{equation}
In particular the valuation is zero when $x(u)=0$.
\end{theorem}

\begin{proof}
The assertion about zeros follows from the simple zeros of $\theta$. Suppose that $u\notin t+\Lambda$ and put $Q=\Phi(u+t)$, a finite point with $X(Q)=x(u)$. Fix a place above $p$. We need a multiplication map fixing $Q$ whose kernel reduces injectively, even if $p$ divides the order of $Q$. Take
\[
 n=1+2pM.
\]
Then $n$ is odd and prime to $p$, and $nQ=Q$, $nT_0=T_0$.

Let $W$ run through representatives modulo sign of the nonzero points of $E_{\rm CM}[n]$. All these points and $Q$ have algebraic coordinates, since they belong to finite kernels of multiplication maps on the cubic over $\Q(a_1)$. Evaluating \eqref{ch2:eq-inert-odd-multiplication} at $u$ and multiplying by $e^{-cn^2|u|^2/2}$ gives
\[
 \vartheta(nu)=\vartheta(u)^{n^2}U,\qquad
 U=\prod_W\frac{X(W)-X(Q)}{X(W)}.
\]
On the other hand, in the automorphy formula
\eqref{ch2:eq-inert-hermitian-automorphy} the period $(n-1)u$ is a real multiple of $u$. The exponential cancels exactly against the change of normalisation, giving
\begin{equation}\label{ch2:eq-all-torsion-power}
 \vartheta(u)^{n^2-1}=\frac{\chi((n-1)u)}{U},
\end{equation}
where $\chi$ denotes the sign in the automorphy formula. In particular $U\ne0$ and $\vartheta(u)$ is algebraic.

We work over a finite extension of the completion containing the coordinates of the points in question. The cubic has good reduction, including at $2$, by Proposition~\ref{ch2:prop-unit-discriminant} and $a_1^4-64=\Delta(\Lambda)$. Reduction is a group homomorphism. In its kernel multiplication by $n$ is given in the integral parameter $s$ by
\[
 [n]_s(S)=nS+\sum_{k\geq2}b_kS^k,\qquad b_k\in\cO.
\]
For $0<v(S)<\infty$ the first term has strictly smaller valuation than every subsequent term. Thus each $W$ has finite reduction and integral affine coordinates. In fact $X(W)$ is a unit. A point with reduced abscissa zero must reduce to $(0,0)$ by the equation of the cubic, whereas the reduction of $W$ is killed by $n$ and that of $(0,0)$ is fixed by $n$ and finite.

If $v(X(Q))\geq0$, the monic quadratic for $Y(Q)$ shows that $Q$ too has finite reduction. Two finite points with the same abscissa are equal or negatives of one another, since the two ordinates are $Y$ and $-Y-a_1X$. This remains true in characteristic two. Equality of the reduced abscissae of $W$ and $Q$ would therefore make the reduction of $W$ both fixed and killed by $n$, which is impossible. Hence $X(W)-X(Q)$ is a unit. If $v(X(Q))<0$, the difference has valuation $v(X(Q))$ since $X(W)$ is a unit.

Each factor of $U$ consequently has valuation $\min\{0,v(x(u))\}$. There are $(n^2-1)/2$ factors, so taking valuations in \eqref{ch2:eq-all-torsion-power} proves \eqref{ch2:eq-all-torsion-valuation}. The valuations are nonnegative at every finite place, proving integrality.
\end{proof}

We record the unit assertions, including the one needed when a translate vanishes at the origin.

\begin{lemma}\label{ch2:lem-prime-to-p-theta-units}
At an odd inert prime $p$, nonzero points of order prime to $p$ on the cubic have integral affine coordinates and distinct such points have distinct reductions. If $Q_1\ne\pm Q_2$ are two such points, then $X(Q_1)-X(Q_2)$ is a unit. For $Mu\in\Lambda$ with $p\nmid M$ and $u\notin t+\Lambda$, $\vartheta(u)$ is a unit at $p$. Moreover,
\begin{equation}\label{ch2:eq-vartheta-derivative}
 \vartheta_1:=e^{-c|t|^2/2}\theta'(t),\qquad \vartheta_1^4=1.
\end{equation}
For $l\in\Lambda$ we have
\begin{equation}\label{ch2:eq-vartheta-translation}
 \vartheta(u+l)=\chi(l)e^{c(\bar l u-\bar u l)/2}\vartheta(u).
\end{equation}
The exponential is a sign for $u\in\Lambda$ and a $2M$-th root of unity whenever $Mu\in\Lambda$.
\end{lemma}

\begin{proof}
Apply the formal multiplication argument above to points and their differences, and use the quadratic for the ordinates. Since $\Phi(u+t)$ is killed by $2M$, \eqref{ch2:eq-all-torsion-valuation} gives the unit assertion. Formula \eqref{ch2:eq-vartheta-translation} follows by automorphy, and comparison of translation by two periods with translation by their sum gives the sign assertion, applied also to $Mu$. For the derivative, $\sigma(2z)/\sigma(z)^4+\wp'(z)$ is elliptic and regular with value zero at zero, by its Laurent expansion. Thus $\sigma(2z)=-\wp'(z)\sigma(z)^4$. Comparing first derivatives at $t$, using $\wp''(t)=2$ and $\eta(2t)=2\zeta(t)$, gives $\sigma(t)^4=e^{2\zeta(t)t}$. Quasi-periodicity gives $\theta'(t)=-e^{bt^2+\zeta(t)t}/\sigma(t)$, whence \eqref{ch2:eq-vartheta-derivative} by $\zeta(t)+2bt=c\bar t$.
\end{proof}

\subsection{Integral elliptic quotients}

Fix $0\ne\delta\in\cO_K$ and $v_0\in\C$ with $\mu=\delta v_0\in\Lambda$. Put
\begin{equation}\label{ch2:eq-translate-f-F}
 N_\delta=\delta\bar\delta,\qquad
 f(z)=(T_{v_0}\theta)(\bar\delta z),\qquad
 F(z)=\frac{f(z)}{\theta(z)^{N_\delta}}.
\end{equation}
The conjugation on the rescaling factor puts the lattice point $\mu$ in the phase. Indeed, under $z\mapsto z+l$, the extra phase in the numerator is $\exp(c(\bar l\mu-l\bar\mu))=1$. The remaining exponential agrees with that of the denominator. Thus
\begin{equation}\label{ch2:eq-translate-character}
 F(z+l)=\chi(\bar\delta l)\chi(l)^{N_\delta}F(z).
\end{equation}
Expanding $|\bar\delta w+v_0|^2$ gives, for $w\notin t+\Lambda$,
\begin{equation}\label{ch2:eq-translate-evaluation}
 F(w)=e^{c(\bar w\mu-w\bar\mu)/2}
       \frac{\vartheta(\bar\delta w+v_0)}{\vartheta(w)^{N_\delta}}.
\end{equation}
At torsion $w$ the phase is a root of unity and the argument of the numerator is torsion, since $N_\delta v_0=\bar\delta\mu\in\Lambda$.

We explain once how to test an elliptic quotient for integrality. An elliptic function with its only possible pole at $t$ modulo $\Lambda$, of order at most $b$, has a unique expression $G(x,y)$ with
\begin{equation}\label{ch2:eq-cubic-polynomial-form}
 G(X,Y)=\sum_{2i\leq b}a_iX^i+\sum_{2i+3\leq b}b_iX^iY.
\end{equation}
Indeed the monomials have distinct pole orders $2i,2i+3$. Successively cancelling the leading terms leaves a constant, since an elliptic function cannot have a single simple pole. Algebraic values at infinitely many distinct algebraic points of the cubic imply algebraicity of the coefficients. The evaluation maps on this finite-dimensional space have zero common kernel, as a nonzero function has only finitely many zeros, so finitely many evaluations already determine the coefficients.

Suppose further that the points have integral coordinates and infinitely many distinct reductions, and that the values are integral. If a coefficient had negative valuation, divide $G$ by a coefficient of least valuation and reduce. We obtain a nonzero function $A(X)+B(X)Y$ on the smooth reduced cubic, since the equation is monic quadratic in $Y$. It vanishes at infinitely many distinct reductions, a contradiction. This argument works also in residue characteristic two.

\begin{lemma}[A translate at an inert prime]
\label{ch2:thm-prime-to-p-translate}
Let $p$ be odd and inert and $\delta\notin p\cO_K$. For $f$ as in \eqref{ch2:eq-translate-f-F} we have $\hat f\in\Qb[[z]]$ and, after transport,
\begin{equation}\label{ch2:eq-prime-to-p-translate}
 \hat f=\hat\theta^{N_\delta}H(\hat y),\qquad H\in\cO[[X]].
\end{equation}
If $v_0\notin t+\Lambda$, then $H(0)=\vartheta(v_0)$ is a unit. If $v_0\in t+\Lambda$, then $H(0)=0$ and $H'(0)$ is a unit.
\end{lemma}

\begin{proof}
Here $p\nmid N_\delta$. By \eqref{ch2:eq-translate-character}, $F^2$ is elliptic with pole order at most $2N_\delta$. Test its polynomial on $\Phi(w+t)$ for $w$ of order prime to $p$ outside $t+\Lambda$. These give infinitely many distinct reductions, and \eqref{ch2:eq-translate-evaluation} gives integral algebraic values by the unit assertions above. Hence $\widehat{F^2}$ is algebraic and belongs after transport to $\mathcal R$ by \eqref{ch2:eq-inert-x-in-y}. Away from the zero set $F(0)=\vartheta(v_0)$ is an algebraic unit at $p$. At $v_0=t+l$ the zero is simple and $F'(0)=\epsilon\bar\delta\vartheta_1$ for a root of unity $\epsilon$, by the translation law for $T_{t+l}\theta$, so we first divide $\hat F$ by $\hat y$ and its square by $\hat y^2$. In either case successive comparison of coefficients of the square in the parameter $\hat y$ divides by twice an algebraic unit at $p$, proving both algebraicity and integrality of the root.
\end{proof}

The same argument applies at $p=d$ if $\delta\notin\sqrt{-d}\,\cO_K$. Indeed the prime ideal above $d$ is stable under conjugation, so again $p\nmid N_\delta$. The first nonzero coefficient of $H$ is a unit in both cases of the lemma.

For primes dividing the level we shall also need integrality in the uniformising variable, with the factorials included. Call $F=\sum_\nu F_\nu z^\nu$ \emph{Hurwitz-integral} if $\nu!F_\nu\in\cO$ for every $\nu$, where $\nu!=\prod_i\nu_i!$.

\begin{lemma}[Hurwitz integrality]\label{ch2:prop-Hurwitz-theta}
Hurwitz-integral series form a ring containing $\cO$, stable under integral scalar dilations and substitution of integral linear forms for a single variable. In one variable the ring is closed under differentiation and integration with zero constant term. For $u$ in the ring with $u(0)=0$ it contains $u^k/k!$, $\exp(u)$ and $G(u)$ for $G\in\cO[[X]]$. It also contains every solution $u$ of $u'=Q(u)$, $u(0)=0$, with $Q\in\cO[[X]]$.

At every finite place $\mathcal R$ is Hurwitz-integral. If $c_0$ is integral there, so are $g$ and $\hat\theta$ in this sense. The series $\hat x,\hat y,\hat\theta$ have coefficients in $\Q(a_1,c_0)$ and are Hurwitz-integral at every embedding outside a finite set of rational primes. For every Hurwitz-integral $F$ and integral polynomial $P$ we have $\langle P,F\rangle\in\cO$.
\end{lemma}

\begin{proof}
The product and substitution assertions follow from the binomial and multinomial coefficients, and differentiation and integration shift the factorial weights. Induct on $k$ using $(u^k/k!)'=u'u^{k-1}/(k-1)!$, and on the degree using $(n+1)![z^{n+1}]u=n![z^n]Q(u_{\leq n})$ for the differential equation. Differentiating the integral formal addition law $\hat y(z+w)=F_s(\hat y(z),\hat y(w))$ at $w=0$ gives $\hat y'=(\partial_2F_s)(\hat y,0)$. Thus $\mathcal R$ is Hurwitz-integral, and $g''=c_0+\hat x$ gives the assertion for theta by two integrations and exponentiation. The same recursions give the field of coefficients, and $c_0$ has only finitely many denominator primes. The pairing assertion follows by summation.
\end{proof}

\begin{lemma}[Integral coordinates and a uniform denominator]
\label{ch2:thm-uniform-translate-denominator}
Suppose $\delta\equiv0$ or $1\pmod{2\cO_K}$. Then the quotient $F$ of \eqref{ch2:eq-translate-f-F} is elliptic and equals $G(x,y)$ for a unique polynomial of the form \eqref{ch2:eq-cubic-polynomial-form} with $b=N_\delta$. All its coefficients are algebraic integers. For any positive integer $D$ with $D^2c_0$ an algebraic integer,
\[
 k![z^k]\hat f(Dz)=D^kk![z^k]\hat f(z)
\]
is an algebraic integer for every $k\geq0$. One can choose $D$ independently of $\delta$ and $v_0$.
\end{lemma}

\begin{proof}
The sign in \eqref{ch2:eq-translate-character} is one since $\chi$ depends only on the period modulo $2\Lambda$ and $N_\delta$ has the indicated parity. At a place above $p$ test the polynomial at $w_j=\lambda_j-t$, where the $\lambda_j$ have respective orders $\ell^j$ for a prime $\ell\ne p$. Thus it is $\Phi(w_j+t)$ that has order prime to $p$, even at $2$. Its abscissa is integral, so \eqref{ch2:eq-all-torsion-valuation} makes the denominator in \eqref{ch2:eq-translate-evaluation} a unit and the numerator integral. The polynomial argument above applies at every place. Finally $\hat x(Dz),\hat y(Dz)$ are Hurwitz-integral, and $(g(Dz))''=D^2(c_0+\hat x(Dz))$ gives the same for $\hat\theta(Dz)$ and hence $\hat f(Dz)$. Clearing the denominators of $c_0$ once suffices.
\end{proof}

In particular, substituting $X=X_s(Y)$ in $G(X,Y)$ gives \eqref{ch2:eq-prime-to-p-translate} at every odd prime for these two residue classes of $\delta$, even when $p\mid N_\delta$. The constant term $\vartheta(v_0)$ may now have positive valuation.

\subsection{The cyclotomic frame and its Frobenius partners}

Let $p$ be odd and inert, let $n\geq3$ be prime to $pd$, and put
\[
 \zeta_n=e^{2\pi i/n},\qquad E=K(\zeta_n),\qquad
 \Phi_E=\operatorname{Gal}(E/K).
\]
We use the cyclotomic discriminant and decomposition laws
\cite[Chapter~2]{Washington97} and the description of unramified primes and residue degrees \cite[Chapter~I]{Neukirch99}. The fields $K$ and $\Q(\zeta_n)$ have coprime discriminants and trivial intersection. Thus $[E:\Q]=2\varphi(n)$ and the Galois group is the direct product of the two Galois groups. The products $\omega^i\zeta_n^j$, $0\leq i<2$, $0\leq j<\varphi(n)$, form a basis of $\Z[\omega,\zeta_n]$ over $\Z$. The discriminant of this basis is $(-d)^{\varphi(n)}\operatorname{disc}(\Z[\zeta_n])^2$, so the index in $\cO_E$ is prime to $p$.

The Frobenius $\mathrm{Fr}_p$ acts by conjugation on $K$ and by the $p$-th power on $\zeta_n$. Hence $p\cO_E$ is a product of distinct primes, each with residue field of order $p^f$, where
\[
 f=\operatorname{lcm}(2,\operatorname{ord}_n(p)).
\]
At each of these primes $p$ generates the local maximal ideal. For $e\geq1$ let $g_e$ be the unique element of $\Phi_E$ taking $\zeta_n$ to $\zeta_n^{-p^e}$. It commutes with complex conjugation. For odd $e$ the two conjugations on $K$ cancel, giving
\begin{equation}\label{ch2:eq-partner-Frobenius}
 g_e(a)=\mathrm{Fr}_p^e(\bar a)
       \equiv\bar a^{p^e}\pmod{p\cO_E}\qquad(a\in\cO_E).
\end{equation}
Indeed the Frobenius is the same at every prime above $p$ since the extension is abelian. The congruence therefore holds modulo their product.

Write $o=\operatorname{ord}_n(-p)$. Since $f$ is even, $(-p)^f\equiv1\pmod n$, so $o\mid f$. If $o$ is even, $p^o\equiv1\pmod n$ gives $f\mid o$, hence $f=o$. For odd $e$ we have $g_e=g_1^e$ since $-p^e=(-p)^e$, and in particular $g_e^{o/e}=1$ when $e\mid o$.

Fix the local embedding $\iota$ of $\Qb$, suppressing it on Taylor coefficients. Take finite sets $C,J$, vectors $u_j=(u_{j,c})_{c\in C}\in E^C$ integral above $p$, and multiplicities $m_j\in\Z_{\geq0}$. Integrality above $p$ means that each entry can be made integral by multiplying by an integer prime to $p$. In the variables $z_{s,c}$ indexed by $\Phi_E\times C$ put
\begin{equation}\label{ch2:eq-cyclotomic-linear-forms}
 L_j=\sum_{s,c}\iota(s(\overline{u_{j,c}}))z_{s,c}.
\end{equation}
We call these data a frame if they give the resolution of the identity
\begin{equation}\label{ch2:eq-cyclotomic-resolution}
 \sum_jm_j\iota(s(u_{j,c}))L_j=z_{s,c}
                         \qquad(s\in\Phi_E,\ c\in C).
\end{equation}
For each positive odd $e$ define the partner permutation and the corresponding coupling by
\begin{equation}\label{ch2:eq-cyclotomic-coupling}
 \pr_e(s)=s\circ g_e,\qquad
 \Gamma_e=\sum_{s,c}z_{s,c}^{p^e}z_{\pr_e(s),c}.
\end{equation}

\begin{theorem}[Normal form for translated products]
\label{ch2:thm-inert-translated-product}
Let a frame be given as above and let $\delta\in\cO_K\setminus p\cO_K$. For a finite family of indices $r$ take $a_r\in\cO$ and $v_{r,j}\in\C$ with $\delta v_{r,j}\in\Lambda$. Write $f_{r,j}(w)=(T_{v_{r,j}}\theta)(\bar\delta w)$ and put
\[
 \mathcal F(z)=\sum_r a_r\prod_j\hat f_{r,j}(L_j)^{m_j}.
\]
The Taylor series $\hat f_{r,j}$ are algebraic and all coefficients of the $L_j$ are integral at the chosen place. With the scale and unit $\lambda$ of Theorem~\ref{ch2:thm-inert-exponent}, there is $W'\in\cO[[z]]$ such that
\begin{equation}\label{ch2:eq-translated-product-normal}
 \mathcal F(\varpi z)=W'(z)\exp\left(
 c_\varpi N_\delta\lambda
 \sum_{\substack{e\geq1\\e\ {\rm odd}}}\sum_{k\geq0}
                    \Gamma_e^{p^k}\right).
\end{equation}
\end{theorem}

\begin{proof}
The coefficients of the forms are integral since the automorphisms preserve $\cO_E$ and the denominators are prime to $p$. Lemma~\ref{ch2:thm-prime-to-p-translate} gives algebraicity and allows us to extract the same power of theta from every summand. More precisely,
\[
 \mathcal F=M\Theta^{N_\delta},\qquad
 \Theta=\prod_j\hat\theta(L_j)^{m_j},\qquad
 M=\sum_r a_r\prod_j H_{r,j}(\hat y(L_j))^{m_j}
\]
with $H_{r,j}\in\cO[[X]]$. By Proposition~\ref{ch2:prop-inert-projected-parameter}, $\hat y$ is an integral series without constant term in $T$, and $T(\varpi X)=\varpi Y(X)$ with $Y$ integral. It follows that $M(\varpi z)\in\cO[[z]]$.

It remains to calculate the exponent of $\Theta$. Substitution in \eqref{ch2:eq-inert-normal-form} gives the integral factor $\prod_jW(L_j)^{m_j}$ and the exponent $c_\varpi\lambda\sum_jm_jS(L_j)$. For odd $e$ the congruence \eqref{ch2:eq-partner-Frobenius} extends to elements integral above $p$, by clearing denominators and using $b^{p^e}\equiv b\pmod p$ for $b\in\Z$. Hence
\[
 \iota(s(\overline{u_{j,c}}))^{p^e}
       \equiv\iota((s\circ g_e)(u_{j,c}))\pmod{p\cO}.
\]
Frobenius additivity modulo $p$ now gives
\begin{align*}
 \sum_jm_jL_j^{p^e}L_j
 &\equiv\sum_{s,c}z_{s,c}^{p^e}
          \sum_jm_j\iota((s\circ g_e)(u_{j,c}))L_j\\
 &=\sum_{s,c}z_{s,c}^{p^e}z_{s\circ g_e,c}
   =\Gamma_e\pmod p.
\end{align*}
The equality is precisely \eqref{ch2:eq-cyclotomic-resolution} read at the partner place. Raising to $p^k$ and using $m_j^{p^k}\equiv m_j\pmod p$ gives
\[
 \sum_jm_j(L_j^{p^e}L_j)^{p^k}\equiv\Gamma_e^{p^k}\pmod p.
\]
Since the degrees are $(p^e+1)p^k$, these differences sum coefficientwise to $pG$ for an integral series $G$ with $G(0)=0$. The exponential of $c_\varpi pN_\delta\lambda G$ is integral by $v(c_\varpi p)=1/(p-1)$ and $v(k!)\leq k/(p-1)$. Absorbing it into $M(\varpi z)\prod_jW(L_j)^{m_jN_\delta}$ proves the result.
\end{proof}

At $p=d$ the same substitution works modulo $\pi_0=\sqrt{-d}$ under the corresponding power and resolution hypotheses. Explicitly, for $L_j=\sum_x\mu_j(x)z_x$ with integral coefficients, suppose that for every $e\geq0$ there are integral $\nu_{j,e}(x)$ and maps $\pr_e$ with
\[
 \mu_j(x)^{p^e}\equiv\nu_{j,e}(x)\pmod{\pi_0},
 \qquad \sum_jm_j\nu_{j,e}(x)L_j=z_{\pr_e(x)}.
\]
Writing $\Gamma_e=\sum_xz_x^{p^e}z_{\pr_e(x)}$, we obtain for $M(\varpi z)$ integral
\begin{equation}\label{ch2:eq-product-ramified-normal}
 M(\varpi z)\prod_j\hat\theta(\varpi L_j)^{m_j}
 =W'(z)\exp\left(c_\varpi\lambda
       \sum_{e,k\geq0}w_d(e,k)\Gamma_e^{p^k}\right),
 \qquad W'\in\cO[[z]].
\end{equation}
Indeed $\cO/\pi_0\cO$ has characteristic $p$, and the weights of \eqref{ch2:eq-ramified-S} are integral, namely $w_d(0,0)=1/2$, $w_d(0,k)=1$ for $k>0$ and $w_d(e,k)=2$ for $e>0$. The error in the exponent is absorbed using $v(c_\varpi\pi_0)=1/(p-1)$. In particular the quadratic coupling $\Gamma_0$ occurs.

In \eqref{ch2:eq-translated-product-normal} the constant term of $W'$ may vanish, either through a zero of a translate or through cancellation. For the pure product $\Theta$ it is one. We shall use this distinction when selecting coefficients.

\subsection{Extraction from six copies}

For a multi-index $D$ write $|D|=\sum_iD_i$ and $V(D)=v(D!)=\sum_i v(D_i!)$. We first work with the auxiliary theta series
\begin{equation}\label{ch2:eq-attain-auxiliary-twist}
 \theta_{\rm aux}(z)=e^{c_0z^2/2}\hat\theta(z),\qquad
 -(\log\theta_{\rm aux})''=\hat x.
\end{equation}
Thus the quadratic correction in the differential equation is zero. This series has constant term one and vanishing linear term. We shall return to the hermitian theta series for the inert coupling estimate.

\begin{lemma}[Six-copy extraction]\label{ch2:thm-attain-six}
Let $L_j$ be finitely many linear forms over the local field in variables $z_i$, one of the forms having all its coefficients in $\cO^\times$. For arbitrary nonnegative integers $m_j$ put
\[
 \Theta_{\rm aux}=\prod_j\theta_{\rm aux}(L_j)^{m_j}.
\]
At an odd inert prime put $\gamma_p=p/(p^2-1)$. For every multi-index $\nu$ of degree $n$ there are integers $a_j\geq0$ with $\sum_j a_j\leq n$ and six multi-indices $\beta_c$ with $\sum_c\beta_c=\nu$ such that
\begin{equation}\label{ch2:eq-attain-six-general}
 v\left(
 [z^{\beta_1}]\left(\Theta_{\rm aux}\prod_j\hat y(L_j)^{a_j}\right)
 \prod_{c=2}^6[z^{\beta_c}]\Theta_{\rm aux}
 \right)\leq\gamma_p n-V(\nu).
\end{equation}
More generally at a good prime the conclusion holds with $\gamma_p=1/(p-1)-\rho$ if some $f_*\in\mathcal R$ satisfies
\begin{equation}\label{ch2:eq-attain-witness}
 v([z^N]f_*)\leq-\rho(N-1)
\end{equation}
for unbounded $N$, with $\rho\geq0$.
\end{lemma}

\begin{proof}
Consider the least possible valuation of a derivative in the integral parameter ring,
\[
 D_n=\min_{f\in\mathcal R}v(n![z^n]f).
\]
Truncation in $\hat y$ shows that the minimum is attained by a power $\hat y^a$, $0\leq a\leq n$, and is finite since $[z^n]\hat y^n=1$. We have $D_0=D_1=0$. For $f\in\mathcal R$, the integral addition law expands $f(z+w)$ as an integral series in $\hat y(z),\hat y(w)$. Applying $m!n![z^mw^n]$ gives on the left $(m+n)![z^{m+n}]f$, and on the right a sum of terms of valuation at least $D_m+D_n$. Thus
\[
 D_{m+n}\geq D_m+D_n,\qquad D_n\geq0.
\]
At the degrees in \eqref{ch2:eq-attain-witness} we therefore have, for fixed $n>0$,
\[
 \left\lfloor\frac Nn\right\rfloor D_n
 \leq D_N\leq\frac N{p-1}-\rho(N-1).
\]
Dividing and letting $N$ tend to infinity gives $D_n\leq\gamma_p n$. At an inert prime take $f_*=T$. For $N=p^{2b}$, \eqref{ch2:eq-general-Y-powers} says that $\varpi^{N-1}[z^N]T$ is a unit. Thus $\rho=1/(p^2-1)$ gives the asserted slope.

We next construct a unit in $\mathcal R$ from several theta factors. The addition identity we need is
\begin{equation}\label{ch2:eq-attain-addition}
 \frac{\theta_{\rm aux}(u+w)\theta_{\rm aux}(u-w)}
      {\theta_{\rm aux}(u)^2\theta_{\rm aux}(w)^2}
       =1-\hat x(u)\hat x(w).
\end{equation}
Indeed, before taking Taylor series, the quotient for generic $w$ is even and elliptic in $u$, since the affine exponential multipliers cancel. Its only possible pole is a double pole at $t$, so it is a linear polynomial in $x(u)$. Its value at zero is one and its quadratic coefficient is
$(\log\theta_{\rm aux})''(w)-(\log\theta_{\rm aux})''(0)=-x(w)$.
As $x(u)=u^2+\cdots$, this proves the identity, which we transport at the origin.

For $a\in\Z_p$ put
\[
 R_a(z)=\theta_{\rm aux}(az)
             \exp(-a^2\log\theta_{\rm aux}(z)).
\]
For integers $k\geq1$, \eqref{ch2:eq-attain-addition} gives
\[
 R_{k+1}R_{k-1}=R_k^2(1-\hat x(kz)\hat x(z)).
\]
The last factor is a unit in $\mathcal R$ by integral formal multiplication and $\hat x=X_s(\hat y)$. Since $R_0=R_1=1$, induction gives $R_k\in\mathcal R^\times$. This extends to $a\in\Z_p$ by coefficientwise continuity. Indeed the coefficients in each degree are polynomial in $a$, and changing to the $\hat y$-coordinate preserves coefficientwise convergence and hence integrality in that coordinate.

Choose six scalars with
\begin{equation}\label{ch2:eq-attain-six-scalars}
 \delta_c\in\Z_p,\qquad \delta_1=1,\qquad
                         \sum_{c=1}^6\delta_c^2=0.
\end{equation}
For odd $p$ the squares and the elements $-1-y^2$ in $\mathbb F_p$ are two sets of size $(p+1)/2$. They meet, and a solution of $x^2+y^2=-1$ lifts by varying a nonzero coordinate, whose derivative is a unit. Take $1,x,y$ and three zeros. At $2$ take $1,1,1,2,\sqrt{-7},0$. The root exists since $-7\equiv1\pmod8$ and changing an odd approximation by $2^{r-1}$ changes its square by $2^r$ modulo $2^{r+1}$ for $r\geq3$.

The square sum makes $\prod_c\theta_{\rm aux}(\delta_c z)=\prod_cR_{\delta_c}(z)$ a unit in $\mathcal R$. Consequently
\[
 U(z)=\prod_{c=1}^6\Theta_{\rm aux}(\delta_c z)
\]
is the image of an integral unit under the substitution $Y_j\mapsto\hat y(L_j)$ in $\cO[[Y_j:j\in J]]$. Here integrality refers to the independent generators $Y_j$, so no condition on the other linear forms is needed.

Choose $L_h=\sum_i l_i z_i$ with every $l_i$ a unit, and choose $a$ attaining $D_n$. The multinomial formula gives
\[
 [z^\nu]\hat y(L_h)^a
   =\frac{n!}{\nu!}[w^n]\hat y(w)^a\prod_i l_i^{\nu_i},
 \qquad
 v([z^\nu]\hat y(L_h)^a)=D_n-V(\nu).
\]
Now $\hat y(L_h)^a/U$ is the image of an integral series in the $Y_j$. Expand this series, multiply back by $U$ and take $[z^\nu]$. Only monomials of generator degree at most $n$ contribute. Attach each such monomial to the first copy, for which $\delta_1=1$. We have expressed the coefficient just calculated as an integral linear combination of the products in \eqref{ch2:eq-attain-six-general}, since the remaining dilations contribute only factors $\delta_c^{|\beta_c|}$. At least one product has valuation at most $D_n-V(\nu)$.

For completeness the other two slopes follow from the same argument. At $p=d$ use \eqref{ch2:eq-general-Y-powers} at $N=d^j$, giving $\rho=1/(2(d-1))$ and $\gamma_p=1/(2(d-1))$. At a split prime the reduction is ordinary by the CM criterion \cite[Theorem~1.1]{Bla13}, so the reduced multiplication series $[p]_s$ starts in degree $p$ with nonzero coefficient \cite[Proposition~6.1]{Blu97}. For $N=p^j$ the same holds in degree $N$ for $[N]_s$. Write $F_N$ for the formal sum of $N$ inputs. In the degree $N$ coefficient of $F_N(X,\ldots,X)=[N]_s(X)$ every orbit under cyclic permutation of the inputs contributes a multiple of $p$, except the unique fixed monomial $X_1\cdots X_N$. Its coefficient is therefore a unit. Substituting $X_i=\hat y(z_i)$ identifies it with $N![z^N]\hat y$, by the addition law. Since $v(N!)=(N-1)/(p-1)$, we may take $f_*=\hat y$, $\rho=1/(p-1)$ and $\gamma_p=0$.
\end{proof}

\subsection{Selecting couplings at an inert prime}

Return to the odd inert prime and the hermitian theta series. Take the frame \eqref{ch2:eq-cyclotomic-resolution} with just one variable at each place, suppressing $\iota$ and writing the frame index as $r$. Thus
\begin{equation}\label{ch2:eq-attain-frame}
 L_r=\sum_{s\in\Phi_E}s(\bar u_r)z_s,\qquad
 \sum_r m_rs(u_r)L_r=z_s,\qquad
 \Theta=\prod_r\hat\theta(L_r)^{m_r}.
\end{equation}
Require that one $L_r$ have all its coefficients units.

The monomial $z_s^{p^e}z_{\pr_e(s)}$ has a linear factor at $\pr_e(s)$. Differentiating there will leave $z_s^{p^e}$ after reduction. To distinguish it from the other terms with the same linear factor we impose a condition on the least possible exponent.

Choose $S\subseteq\Phi_E$ and positive odd integers $e_s$ for $s\in S$. Assume that for each $s\in S$, among the pairs
\begin{equation}\label{ch2:eq-attain-partner-uniqueness}
 (t',a),\qquad t'\in S,\quad a\geq1\ \text{odd},\qquad
                    \pr_a(t')=\pr_{e_s}(s),
\end{equation}
the unique pair with smallest $a$ is $(s,e_s)$. For instance, $S=\Phi_E$ and all $e_s=1$ are allowed since $\pr_1$ is a permutation. With $\varepsilon_s$ the coordinate vector at $s$, take integers $j_s\geq0$ and put
\begin{equation}\label{ch2:eq-attain-ABJ}
 A=\sum_{s\in S}p^{e_s}j_s\varepsilon_s,\qquad
 B=\sum_{s\in S}j_s\varepsilon_{\pr_{e_s}(s)},\qquad
 J=\sum_{s\in S}j_s.
\end{equation}
Thus $|B|=J$ and $|A|\geq pJ$. We keep the degrees at the two ends separate, even when a place occurs at both ends.

\begin{theorem}[Twelve-copy attainment]\label{ch2:thm-attain-twelve}
Let the frame and the choices in \eqref{ch2:eq-attain-partner-uniqueness}--\eqref{ch2:eq-attain-ABJ} be as above. For any nonnegative multi-index $R$ put $\nu=A+B+R$ and $\gamma_p=p/(p^2-1)$. There exist twelve multi-indices $\beta_c$ summing to $\nu$ and integers $h_r\geq0$ with $\sum_rh_r\leq|R|$ such that, on putting
\[
 \mathcal B=
 \left(\prod_{c=1}^6[z^{\beta_c}]\Theta\right)
 [z^{\beta_7}]\left(\Theta\prod_r\hat y(L_r)^{h_r}\right)
 \left(\prod_{c=8}^{12}[z^{\beta_c}]\Theta\right),
\]
we have
\begin{equation}\label{ch2:eq-attain-twelve-bound}
 \begin{aligned}
 v(\mathcal B)\leq{}&-J+
       \min\{0,\gamma_p|A+B|-V(A)-V(B)\}\\
       &\quad+\min\{0,\gamma_p|R|-V(R)\}.
 \end{aligned}
\end{equation}
Frames satisfying the hypotheses exist for every $n,p$ under consideration.
\end{theorem}

\begin{proof}
For existence take $u_r=\zeta_n^r/n$, $m_r=n$ for $0\leq r<n$. All coefficients are units. The coefficient of $z_{s'}$ in the resolution at $s$ is
\[
 \frac1n\sum_{r=0}^{n-1}
             \left(\frac{s(\zeta_n)}{s'(\zeta_n)}\right)^r,
\]
which is one if $s=s'$ and zero otherwise, since distinct elements of $\Phi_E$ have distinct images of $\zeta_n$.

We use the first six copies for $A+B$. For any frame as in the theorem, \eqref{ch2:eq-translated-product-normal} with $\delta=1$ and zero translates gives
\begin{equation}\label{ch2:eq-attain-scaled-F}
 F(z):=\Theta(\varpi z)=W(z)e^{\kappa\Xi(z)},\qquad
 \Xi=\sum_{\substack{a\geq1\\a\ {\rm odd}}}
                \sum_{k\geq0}\Gamma_a^{p^k},\qquad
 \kappa=c_\varpi\lambda .
\end{equation}
Here $W\in\cO[[z]]$, $W(0)=1$, and, since $\lambda$ is a unit,
\[
 \rho=v(\varpi)=\frac1{p^2-1},\qquad
 v(\kappa)=\frac1{p-1}-1<0 .
\]
In particular $\kappa^{-1}$ belongs to the maximal ideal $\mathfrak m$ of $\cO$.

Choose the six scalars of \eqref{ch2:eq-attain-six-scalars}. The product $U(z)=\prod_{c=1}^6F(\delta_c z)$ is integral with constant term one. Indeed the summand of $\Xi$ indexed by $(a,k)$ has degree $(p^a+1)p^k$, and
\[
 \sum_c\delta_c^{(p^a+1)p^k}\equiv\sum_c\delta_c^2
                   \equiv0\pmod p
\]
since the scalars reduce into $\mathbb F_p$. Thus $\sum_c\Xi(\delta_c z)$ is divisible by $p$, and its product with $\kappa$ has integral exponential.

Introduce independent variables $w_s$ and consider
\[
 G(z,w)=F(z+w)\prod_{c=2}^6F(\delta_c z).
\]
We differentiate in $w$ at the linear ends of the selected couplings. For every multi-index $D$ we claim that
\begin{equation}\label{ch2:eq-attain-derivative-H}
 \kappa^{-|D|}\partial_w^D G=G H_D,\qquad
 H_D\equiv\prod_s(\partial_{w_s}\Xi(z+w))^{D_s}
                           \pmod{\mathfrak m},
\end{equation}
where $H_D$ is integral. Start with $H_0=1$. Writing $\partial_s=\partial_{w_s}$ and evaluating $W,\Xi$ at $z+w$, the next differentiation replaces $H_D$ by
\[
 H_D\partial_s\Xi+
 \kappa^{-1}\left(\partial_sH_D+
                         H_D\frac{\partial_sW}{W}\right).
\]
The parenthesis is integral since $W(0)=1$. The second term therefore disappears on reduction, proving \eqref{ch2:eq-attain-derivative-H} by induction.

Take $D=B$ and then set $w=0$, so that $G$ becomes $U$. In the derivative of $\Xi$ every outer power with $k>0$ contributes a multiple of $p$, as does differentiation of $z_{t'}^{p^a}$ when $k=0$. Only differentiation of the linear factor survives. Hence
\[
 \left.\partial_u\Xi(z+w)\right|_{w=0}
 \equiv\sum_{\substack{a\geq1\ {\rm odd}\\
                       t'\in\Phi_E,\ \pr_a(t')=u}}z_{t'}^{p^a}
                    \pmod{\mathfrak m}.
\]
To take $[z^A]$ we may now set $z_{t'}=0$ outside $S$. For $u=\pr_{e_s}(s)$ the unique least-degree term in this last sum is $z_s^{p^{e_s}}$ by \eqref{ch2:eq-attain-partner-uniqueness}. Consequently the product of the reduced derivatives, with multiplicities $B_u$, has unique least-degree term $z^A$ with coefficient one. Multiplication by $U$ preserves this coefficient since $U(0)=1$. We conclude that
\[
 v\bigl(\kappa^{-J}B![z^Aw^B]G\bigr)=0,
 \qquad
 v([z^Aw^B]G)=J\left(\frac1{p-1}-1\right)-V(B).
\]
Only the factorial at the linear ends occurs in this equality.

Write $F_D=[z^D]F$. Expanding the substitutions gives
\[
 [z^Aw^B]G=
 \sum_{\substack{\beta_1+\cdots+\beta_6=A+B\\\beta_1\geq B}}
 \binom{\beta_1}{B}
       \left(\prod_{c=2}^6\delta_c^{|\beta_c|}\right)
       \prod_{c=1}^6F_{\beta_c}.
\]
The scalar multipliers are integral. Some product of the six coefficients has valuation at most that of the sum. Undoing the scaling $F_D=\varpi^{|D|}[z^D]\Theta$ gives for the corresponding indices
\begin{equation}\label{ch2:eq-attain-first-six-raw}
 v\left(\prod_{c=1}^6[z^{\beta_c}]\Theta\right)
 \leq-J+\frac{J}{p-1}-V(B)-\rho|A+B|.
\end{equation}
Since $|A+B|\geq(p+1)J$, the right hand side is at most $-J$. Also
\[
 \frac J{p-1}-V(B)-\rho|A+B|
 =\gamma_p|A+B|-\frac{|A|}{p-1}-V(B)
 \leq\gamma_p|A+B|-V(A)-V(B).
\]
These two comparisons give the first minimum in \eqref{ch2:eq-attain-twelve-bound} for the same six indices.

For the remaining degree $R$ we have two choices. First apply the extraction of Lemma~\ref{ch2:thm-attain-six} to copies seven to twelve. Although that lemma used $\theta_{\rm aux}$, its integral unit is unchanged when we use the hermitian series, since
\[
 \prod_c\theta_{\rm aux}(\delta_c z)
 =\exp\left(\frac{c_0z^2}{2}\sum_c\delta_c^2\right)
                         \prod_c\hat\theta(\delta_c z)
 =\prod_c\hat\theta(\delta_c z).
\]
Thus the same inverse in the parameter generators can be used, expanding the product this time in its hermitian factors. This gives the bound $\gamma_p|R|-V(R)$ with the monomial inserted on copy seven.

For the other choice put $Q_s=\sum_rm_rs(u_r)\hat y(L_r)$. Its linear part is $z_s$ by the resolution, so
\[
 [z^R]\left(\Theta\prod_sQ_s^{R_s}\right)=1.
\]
Expanding $\prod_sQ_s^{R_s}$ gives an integral linear combination of monomials $\prod_r\hat y(L_r)^{h_r}$ with $\sum_rh_r=|R|$. For at least one such monomial the coefficient at $R$ after multiplication by $\Theta$ has valuation at most zero. Take $\beta_7=R$ and $\beta_8=\cdots=\beta_{12}=0$. Choosing the better of the two bounds and multiplying by the first six coefficients proves \eqref{ch2:eq-attain-twelve-bound}.
\end{proof}

The term $-J$ comes from extracting one factor $\kappa$ for each differentiation at a linear end and then undoing the scaling at both ends. Recognising the coefficient required a unit constant term, the unique least exponents and, for the remaining degree, the freedom to insert a monomial in the formal parameters on copy seven. An application to prescribed linear combinations of torsion translates would still have to realise that insertion and account for its rescaling. The normal form for translated products alone gives no such attainment assertion.
\section{The size of a Schur jet at every conjugate}
\label{ch2:sec-gaussian-jets}
\providecommand{\citeneeded}[1]{\footnote{#1}}

Each minor in a product of minors comes from a column of a Young
diagram. In the estimate for the squared norm of the jet we shall
find a factorial for each \emph{row}. The passage from columns to
rows takes place in the calculation of an operator norm, before
we integrate against the Gaussian. The other contribution to the
estimate, a fixed power per box, will come from the period of the
CM curve.

\subsection{Bargmann's integral and the row factorials}

On $\C^I$, for a finite set $I$ of cardinality $D$, we use the
Hermitian product $(z,w)=\sum_i z_i\bar w_i$, linear in the first
variable, and put $d\mu_D=\pi^{-D}\,d\mathrm{Leb}$. Write
$\mathcal J_s(F)=\hat F(sz)$ for the Taylor series at scale $s$.
The pairing $\langle Q,S\rangle=\sum_\nu Q_\nu\nu!S_\nu$ is
bilinear.

Let $\Phi$ be a finite set of places, $1\leq n\leq n'$ and
$I=\Phi\times\{1,\ldots,n'\}\times\{1,\ldots,n\}$. Regard $z$
as a family of matrices $Z_\tau=(z_{\tau,a,b})_{a,b}$. At $\tau$
take $n_\tau(h)$ columns of height $h$, $1\leq h\leq n$, and put
\[
 \ell_{\tau,i}=\sum_{h\geq i}n_\tau(h),\qquad
 B=\sum_{\tau,i}\ell_{\tau,i}=\sum_{\tau,h}h n_\tau(h).
\]
Thus $\ell_{\tau,i}$ is the length of row $i$ and $B$ is the
total number of boxes. Form the map
\[
 R(z)=\bigotimes_{\tau,h}
       \left(\bigwedge^h Z_\tau\right)^{\otimes n_\tau(h)}
       \colon\mathcal H_n\longrightarrow\mathcal H_{n'},\qquad
 \mathcal H_k=\bigotimes_{\tau,h}
       \left(\bigwedge^h\C^k\right)^{\otimes n_\tau(h)}.
\]
The increasing wedges of standard basis vectors are orthonormal,
as are their tensor products. In these bases the entries of an
exterior power are minors, by multilinearity and alternation.
Thus $R_{\beta\alpha}$ is a product of minors with integer
coefficients. For a formal series $S$ define its \emph{Schur jet}
by
\begin{equation}\label{ch2:eq-Schur-jet-matrix}
 \operatorname{SJ}(S)_{\beta\alpha}
                  =\langle R_{\beta\alpha},S\rangle .
\end{equation}

\begin{theorem}[The row-factorial bound]\label{ch2:thm-Schur-jet}
Let $F$ be entire on $\C^I$ with
\begin{equation}\label{ch2:eq-Fock-bound}
                  |F(y)|\leq e^{M+\|y\|^2/2}.
\end{equation}
For every polynomial $Q$ and $s\in\C$ we have the absolutely
convergent integral
\begin{equation}\label{ch2:eq-Bargmann-jet}
 \langle Q,\mathcal J_s(F)\rangle
     =\int_{\C^I}Q(s\bar y)F(y)e^{-\|y\|^2}\,d\mu_D(y).
\end{equation}
For $s\ne0$ and $L>0$ put
\[
 2w_L(s)=\sum_{\tau,i}
 \left(\frac{\ell_{\tau,i}}L+\log(\ell_{\tau,i}!)
                           +\ell_{\tau,i}\log|s|^2\right).
\]
Then $v(\xi)=\operatorname{SJ}(\mathcal J_s(F))\xi$ satisfies
\begin{equation}\label{ch2:eq-Schur-jet-norm}
            \|v(\xi)\|\leq\|\xi\|e^{M+w_L(s)}(2L+2)^D .
\end{equation}
It belongs to every linear subspace containing $R(z)\xi$ for all
$z$. For $B\geq1$ and $\xi\ne0$ we have
\begin{align}
 \log\|v(\xi)\|^2
 &\leq\log\|\xi\|^2+2M+2D\log(2B+2)+1 \nonumber\\
 &\quad+\sum_{\tau,i}\bigl(\log(\ell_{\tau,i}!)
                         +\ell_{\tau,i}\log|s|^2\bigr).
                         \label{ch2:eq-Schur-jet-box-bound}
\end{align}
Here $\log0=-\infty$.

If $\sigma\in\operatorname{Aut}(\C)$ and
$\sigma(S)=\mathcal J_s(F)$ coefficientwise, then
\begin{equation}\label{ch2:eq-Schur-jet-transport}
       \sigma(\operatorname{SJ}(S)\xi)=v(\sigma(\xi)),
\end{equation}
with $\sigma$ acting in the standard bases. Both bounds therefore
hold for the conjugate jet with $\sigma(\xi)$ in place of $\xi$.
\end{theorem}

\begin{proof}
Write $F(y)=\sum_\lambda a_\lambda y^\lambda$. The absolute
value of $\bar y^\nu F(y)e^{-\|y\|^2}$ is bounded by the
integrable function $e^M\prod_i|y_i|^{\nu_i}e^{-|y_i|^2/2}$.
On the polydisc $|y_i|\leq R$ we may integrate the Taylor series
term by term by uniform convergence. Angular integration in each
variable leaves only $\lambda=\nu$, giving
\[
 \int_{|y_i|\leq R\ (\forall i)}
       \bar y^\nu F(y)e^{-\|y\|^2}\,d\mu_D(y)
   =a_\nu\prod_i\left(2\int_0^R r^{2\nu_i+1}e^{-r^2}\,dr\right).
\]
As $R\to\infty$ the factors tend to $\nu_i!$. Dominated
convergence gives $(\partial^\nu F)(0)$ for the full integral,
and linearity gives \eqref{ch2:eq-Bargmann-jet}.

In particular $v(\xi)$ is the unique vector whose inner product
with every $\eta\in\mathcal H_{n'}$ is the jet along
$Q(z)=(R(z)\xi,\eta)$. Coordinatewise,
\[
 v(\xi)=\int_{\C^I}R(s\bar y)\xi F(y)e^{-\|y\|^2}\,d\mu_D(y).
\]
This already proves the assertion about subspaces, in particular
when the image lies in a Schur subspace with its induced norm.

Let $\rho_{\tau,1}\geq\cdots\geq\rho_{\tau,n}\geq0$ be the
squared singular values of $Z_\tau(s\bar y)$. In singular vector
bases the squared singular values of its $h$-th exterior power
are all products of $h$ distinct entries of this list. The
largest is the product of the first $h$. Taking tensor products
multiplies the maxima, so each $\rho_{\tau,i}$ occurs once for
each column reaching row $i$. Hence
\[
 \|R(s\bar y)\|_{\rm op}^2
     =\prod_{\tau,i}\rho_{\tau,i}^{\ell_{\tau,i}},\qquad
 \sum_{\tau,i}\rho_{\tau,i}=|s|^2\|y\|^2,
\]
the second equality being the trace identity. We take $0^0=1$.

Apply $x^m\leq m!e^x$ with
$x=\rho_{\tau,i}/(|s|^2(1+1/L))$ and $m=\ell_{\tau,i}$.
Multiplying and using $\log(1+1/L)\leq1/L$ gives
\[
 \|R(s\bar y)\|_{\rm op}
       \leq\exp\left(w_L(s)+\frac{L}{2L+2}\|y\|^2\right).
\]
Thus for every unit vector $\eta$,
\[
 |(v(\xi),\eta)|
 \leq\|\xi\|e^{M+w_L(s)}
       \int_{\C^I}e^{-\|y\|^2/(2L+2)}\,d\mu_D(y)
 =\|\xi\|e^{M+w_L(s)}(2L+2)^D .
\]
Taking the supremum proves \eqref{ch2:eq-Schur-jet-norm}.
Choosing $L=B$ gives \eqref{ch2:eq-Schur-jet-box-bound}.

Finally the sums in \eqref{ch2:eq-Schur-jet-matrix} are finite
and $\sigma$ fixes the coefficients of $R$. Thus
$\sigma(\operatorname{SJ}(S))=\operatorname{SJ}(\sigma(S))$,
which proves \eqref{ch2:eq-Schur-jet-transport}.
\end{proof}

\subsection{Conjugation of a torsion translate}

To apply the theorem we must identify the entire function
represented by the conjugate series. We do this on the curve,
using a nonreal multiplier to determine even the quadratic term
of the theta logarithm.

\begin{theorem}\label{ch2:thm-CM-translate-conjugation}
Let $\sigma\in\operatorname{Aut}(\C/K)$ and
$M=\Lambda^\sigma$. There is a half-period $t'$ of $M$ with
$\wp_M(t')=\sigma(\wp_\Lambda(t))$ and $\wp_M''(t')=2$.
Write $x_M,\theta_M$ for the functions belonging to $(M,t')$.
For each $v\in\C$ choose $v'$ by the conditions
\[
 \begin{cases}
 x_M(v')=\sigma(x(v)),\quad x_M'(v')=\sigma(x'(v)),
                                      &v\notin t+\Lambda,\\
 v'\in t'+M,                          &v\in t+\Lambda .
 \end{cases}
\]
Such a choice always exists. If $mv\in\Lambda$, $m\geq1$, then
$2m\omega v'\in M$ and $m^2(1+d)v'\in M$. With
$N=1+2m+m^2(1+d)$ we have
\begin{equation}\label{ch2:eq-CM-translate-conjugation}
 \sigma\bigl(\widehat{T_v^\Lambda\theta}\bigr)
     =\mu\,\widehat{T_{v'}^M\theta_M},\qquad
                    \mu^{2m(1+d)(N-1)}=1 .
\end{equation}
For $v=v'=0$ we have $\mu=1$.
\end{theorem}

\begin{proof}
First recall the normalisation. In the notation of Bannai and
Kobayashi, \S1.2
\cite{BK10},
the reduced sigma function is
$\sigma_{\rm red}(z)=e^{-s_2z^2/2}\sigma_\Lambda(z)$.
Logarithmic differentiation of the sigma translation law gives
$\eta(l)=s_2l+(\pi/A)\bar l$, so $s_2=-2b$. The odd periodic
function $\zeta(z)-s_2z-(\pi/A)\bar z$ vanishes at $t$. Hence
\[
       \theta(z)=\frac{(T_t\sigma_{\rm red})(z)}
                       {(T_t\sigma_{\rm red})(0)} .
\]
In particular the translation law
\eqref{ch2:eq-inert-hermitian-automorphy} has a sign $\chi(l)$,
and the zeros on $t+\Lambda$ are simple.

Put $e=\wp_\Lambda(t)$. The roots of $4X^3-g_2X-g_3$ are the
three half-period values. Conjugating this cubic gives $t'$ as
asserted, since $g_2=12e^2-4$. The lattice $M$ is stable under
$\cO_K$ by Theorem~\ref{ch2:thm-conjugate-period}. On the
Weierstrass cubic the point with parameter $v+t$ has coordinates
$(x(v)+e,x'(v))$ when finite. Its conjugate has a parameter
$v'+t'$ by uniformisation, and the point at infinity gives the
second case. This also shows that the class of $v'$ is the
conjugate of the class of $v$, since the group law is algebraic
and the marked half-period goes to $t'$. In particular $mv'\in M$,
which implies both asserted inclusions.

Take $\alpha=1+2m\omega$, so $\alpha\bar\alpha=N$. We shall
use the polynomial $R_\alpha$ of
Proposition~\ref{ch2:prop-inert-odd-multiplication}. Its conjugate
is the corresponding polynomial for $M$. Indeed, multiplication
by $\alpha$ on the cubic acts on the invariant differential
\eqref{ch2:eq-invariant-differential} by $\alpha$. Its conjugate
acts by $\sigma(\alpha)=\alpha$, hence under uniformisation is
again multiplication by $\alpha$, since a homomorphism of
complex tori is determined by its differential. Thus conjugation
carries the nonzero kernel points modulo sign to their counterparts
on $M$, and carries their $X$-coordinates $\wp_\Lambda(w)-e$
to the corresponding coordinates there.

Write $G=T_v^\Lambda\theta$, $c=\pi/A$ and
$l=(\alpha-1)v$. Whenever $l\in\Lambda$, the two arguments
$\alpha(z+v)$ and $\alpha z+v$ differ by $l$. Applying
\eqref{ch2:eq-inert-odd-multiplication} at $z+v$ and removing
this period gives
\begin{equation}\label{ch2:eq-translate-multiplication}
 G(\alpha z)=C_vG(z)^N R_\alpha(x(z+v)),\qquad
 C_v=\chi(l)\exp\left(\frac{i\pi m\sqrt d\,|v|^2}{A}\right).
\end{equation}
Indeed the exponent left over, divided by $c$, is
\[
 -\alpha z\bar v-\tfrac12|v|^2
 -\bar l(\alpha z+v+l/2)+N(z\bar v+|v|^2/2)
             =\tfrac12(\alpha-\bar\alpha)|v|^2 .
\]
Since $l,\omega l\in\Lambda$, their oriented area gives
$k=\Imag(\bar l\,\omega l)/A=\sqrt d\,|l|^2/(2A)\in\Z$.
Now $|l|^2=m^2(1+d)|v|^2$, so the angle in $C_v$ is
$2\pi k/(m(1+d))$. In particular $C_v^{2m(1+d)}=1$.

It remains to conjugate the Laurent expansion of $U(z)=x(z+v)$.
At a finite point the equation
\[
             U''=6U^2+12eU+2
\]
determines its coefficients recursively over $\Q$ from
$e,x(v),x'(v)$. This gives the required expansion on $M$, and
in particular $\sigma(\hat x)=\hat x_M$ on taking $v=0$.
At a pole use $x(z)x(z+t)=1$. Indeed this product is elliptic,
and at its only possible poles, $0,t$ modulo $\Lambda$, it tends
to one because $x(z)=z^2+\cdots$ and $\wp(z)=z^{-2}+\cdots$.
Thus the expansion at a pole is $1/\hat x$, and conjugates as
required.

In $\C((z))$ the series $g_1=\sigma(\hat G)$ and
$g_2=\widehat{T_{v'}^M\theta_M}$ now satisfy
\eqref{ch2:eq-translate-multiplication} with the same Laurent
factor and constants $\sigma(C_v),C'_{v'}$, respectively.
Both have order zero or both have order one. Their quotient
$h$ is therefore a unit in $\C[[z]]$ and satisfies
\[
 h(\alpha z)=\frac{\sigma(C_v)}{C'_{v'}}h(z)^N,\qquad
 h(0)^{N-1}=\frac{C'_{v'}}{\sigma(C_v)} .
\]
For $k(z)=\log(h(z)/h(0))$ this gives
$(\alpha^j-N)[z^j]k=0$ for $j\geq1$. Equality $\alpha^j=N$
would force $j=2$ by absolute values, and then
$\alpha=\bar\alpha$. Thus $h$ is constant. The orders of the
two constants in the multiplication equations give
\eqref{ch2:eq-CM-translate-conjugation}, and for the untranslated
functions comparison at zero gives $\mu=1$.
\end{proof}

\subsection{The common scale}

Take the cyclotomic frame with modulus $q_1$, primitive root
$\zeta=\exp(2\pi i/q_1)$ and $\Phi=(\Z/q_1\Z)^\times$. Write
$J=\{1,\ldots,n'\}\times\{1,\ldots,n\}$ and put
\[
 L_{r,j}(z)=\frac1{q_1}\sum_{\tau\in\Phi}\zeta^{-\tau r}z_{\tau,j}
       \qquad(0\leq r<q_1,\ j\in J).
\]
For torsion points $v_{r,j}$ modulo $\Lambda$, $s_0\in\Qb^\times$
and the unit $u$ of Theorem~\ref{ch2:thm-conjugate-period},
consider
\[
 S=\prod_{r,j}\left(
       \widehat{T_{v_{r,j}}\theta}
                  \bigl((s_0/u)L_{r,j}(z)\bigr)\right)^{q_1}.
\]
Character orthogonality gives
$q_1\sum_{r,j}|L_{r,j}(z)|^2=\|z\|^2$, since the sum over $r$
of $\zeta^{(\tau'-\tau)r}$ is $q_1\mathbf1_{\tau=\tau'}$.
The same identity holds for $\sigma(L_{r,j})$, as $\sigma$
merely permutes the places.

Put $A'=A(M)$ and
$N_{\theta_M}=\sup_w|\theta_M(w)|e^{-\pi|w|^2/(2A')}$.
This is finite by periodicity, and completing the square shows
that every twisted translate has the same weighted supremum.
Consequently the product
\[
 F_\sigma(z)=\prod_{r,j}
 \left((T_{v'_{r,j}}^M\theta_M)
          \bigl(\sqrt{A'/\pi}\,\sigma(L_{r,j})(z)\bigr)\right)^{q_1}
\]
satisfies \eqref{ch2:eq-Fock-bound} with
$M$ there replaced by $q_1^2nn'\log N_{\theta_M}$. The supremum
may be bounded uniformly in the conjugate by a constant
$C_\theta(d)$, since there are finitely many ideal classes and
the condition $\wp''(t)=2$ leaves only finitely many homotheties
for each marked class.

Substitution of linear forms commutes coefficientwise with
$\sigma$. Thus the scale in Theorem~\ref{ch2:thm-Schur-jet} is
\begin{equation}\label{ch2:eq-frame-period-scale}
 t_\sigma=\sqrt{\pi/A'}\,\sigma(s_0/u),\qquad
 |t_\sigma|^2=\frac{\pi|\sigma(s_0)|^2}{A'|\sigma(u)|^2}
              =\frac{\pi|\sigma(s_0)|^2}{C_d},
\end{equation}
by \eqref{ch2:eq-common-area}. In particular the contribution of
a row of length $\ell$ to \eqref{ch2:eq-Schur-jet-box-bound} is
$\log(\ell!)+\ell\log(\pi|\sigma(s_0)|^2/C_d)$.
Indeed \eqref{ch2:eq-CM-translate-conjugation} gives
$\sigma(S)=\mathcal J_{t_\sigma}(c_\mu F_\sigma)$ with
$c_\mu=\prod_{r,j}\mu_{r,j}^{q_1}$, whose absolute value is one
and leaves the Gaussian estimate unchanged.

\subsection{Uniform bounds and the finite theta group}

For linear combinations it is useful to estimate a theta function
directly in its Hilbert norm. Work now in $\C^D$, $D\geq1$, in
Gaussian coordinates, so that
\[
 (T_yf)(z)=e^{-(z,y)-\|y\|^2/2}f(z+y).
\]
For a $\delta$-separated set $X$ and $|\psi(x)|\leq1$ put
$\Theta_{X,\psi}(z)=\sum_{x\in X}\psi(x)e^{(z,x)-\|x\|^2/2}$.
On the disjoint balls $\|w-x\|<\delta/2$ we have
$\|x-z\|^2\geq\|w-z\|^2/2-\delta^2/4$. Each ball contains a
cube of volume $(\delta^2/(2D))^D$. Integrating the Gaussian
over these balls gives
\[
 \sum_{x\in X}e^{-\|x-z\|^2/2}
 \leq e^{\delta^2/8}\left(\frac{8\pi D}{\delta^2}\right)^D
              =:\operatorname{Pk}(\delta,D).
\]
Completing the square bounds the absolute sum defining $\Theta$
by $\operatorname{Pk}(\delta,D)e^{\|z\|^2/2}$. On bounded sets
the summands are $O(e^{-\|x\|^2/4})$, summable by the same
argument. Thus the sum converges normally and differentiation
inserts $\bar x^\nu$ at zero. Twisted translation replaces $x$
by $x-y$ and multiplies its coefficient by $e^{i\Imag(y,x)}$.
Both this operation and unitary substitutions preserve the bound.

Let $\Gamma$ be a full lattice of minimum length at least $\delta$
with $\Imag(\Gamma,\Gamma)\subset\pi\Z$. A semi-character is a
function of modulus one satisfying
$\psi(\lambda+\mu)=\psi(\lambda)\psi(\mu)e^{i\Imag(\lambda,\mu)}$.
Put
\[
 V=\operatorname{Th}(\Gamma,\psi)
   =\{f\text{ entire}:T_\lambda f=\psi(\lambda)f
                                      \ (\lambda\in\Gamma)\},
 \qquad \Theta=\Theta_{\Gamma,\psi}.
\]

\begin{lemma}[The reproducing theta function]
\label{ch2:thm-Fock-reproducing}
For a fundamental parallelotope $P$ the formula
$(f,g)_\Gamma=\int_P f\bar g e^{-\|z\|^2}\,d\mathrm{Leb}(z)$
defines a positive definite Hermitian form on $V$, independent
of $P$. We have
\[
 T_yT_w=e^{-i\Imag(y,w)}T_{y+w},\qquad T_0=1,\qquad
 |T_yf(z)|^2e^{-\|z\|^2}=|f(z+y)|^2e^{-\|z+y\|^2}.
\]
Thus $T_y$ is an isometry onto
$\operatorname{Th}(\Gamma,\psi^y)$, where
$\psi^y(\lambda)=\psi(\lambda)e^{2i\Imag(y,\lambda)}$.
Moreover $\Theta\in V$ and
\[
 (f,\Theta)_\Gamma=\pi^D f(0),\qquad
 0\leq\Theta(0)=\pi^{-D}\|\Theta\|_\Gamma^2
                         \leq\operatorname{Pk}(\delta,D).
\]
In particular $|f(0)|^2\leq\pi^{-D}\Theta(0)\|f\|_\Gamma^2$ and
\begin{equation}\label{ch2:eq-Fock-theta-sup}
 |f(z)|^2e^{-\|z\|^2}\leq
        \pi^{-D}\operatorname{Pk}(\delta,D)\|f\|_\Gamma^2 .
\end{equation}
\end{lemma}

\begin{proof}
Expanding the exponents gives the translation identities and
periodicity of the integrand, and reindexing the sum gives
$T_\lambda\Theta=\psi(\lambda)\Theta$. Unfold the scalar product
term by term, using $T_\lambda T_{-\lambda}1=1$ to turn the
$\lambda$-term into $\int_{P-\lambda}f e^{-\|z\|^2}\,d\mathrm{Leb}$.
The sum is $\pi^Df(0)$ by \eqref{ch2:eq-Bargmann-jet}, since
$|f|e^{-\|z\|^2/2}$ is bounded by periodicity. Take $f=\Theta$,
use packing and Cauchy--Schwarz, and apply the resulting estimate
at zero to $T_zf$.
\end{proof}

Put $\Gamma^\#=\{y:\Imag(y,\Gamma)\subset\pi\Z\}$ and
$\mathsf H=\Gamma^\#/\Gamma$. For a subgroup $A$ of $\mathsf H$
write $\Gamma_A$ for its inverse image in $\Gamma^\#$.

\begin{lemma}[The finite theta group]\label{ch2:thm-finite-theta}
The pairing $e(y,w)=e^{-2i\Imag(y,w)}$ on $\mathsf H$ is
alternating and nondegenerate. The unitary operators $T_y$,
$y\in\Gamma^\#$, give an irreducible projective representation
with commutator $e$ and central weight one. If $n=\dim V$, then
$|\mathsf H|=n^2$.

For $A$ maximal isotropic and $\psi_A$ a semi-character of
$\Gamma_A$ extending $\psi$, we have $\Gamma_A^\#=\Gamma_A$
and $\operatorname{Th}(\Gamma_A,\psi_A)=\C v_A$. Normalise
$\|v_A\|_\Gamma=1$. Its translates by representatives of
$\mathsf H/A$ form an orthonormal \emph{stabiliser basis}, with
arbitrary individual phases. For lifts $y_h$ of $h\in\mathsf H$
and $f,v\in V$,
\begin{align}
 \sum_h|(f,T_{y_h}v)_\Gamma|^2
       &=n\|f\|_\Gamma^2\|v\|_\Gamma^2,
                       \label{ch2:eq-finite-orbit-Plancherel}\\
 \sum_h|(T_{y_h}f)(0)|^2
       &=n\pi^{-D}\Theta(0)\|f\|_\Gamma^2 .
                       \label{ch2:eq-finite-theta-sampling}
\end{align}
For two such lines the squared overlap $|(v_A,v_B)_\Gamma|^2$
is zero if the semi-characters differ on
$\Gamma_A\cap\Gamma_B$, and is $|A\cap B|/n$ otherwise.
Precisely $[A:A\cap B]$ coordinates of $v_B$ in the basis for
$A$ are nonzero, each of modulus $[A:A\cap B]^{-1/2}$.
\end{lemma}

\begin{proof}
Double duality gives nondegeneracy. By the reproducing formula
the squared norm of weighted evaluation at $z$ is
$\pi^{-D}\Theta_{\Gamma,\psi^z}(0)$. Integrating over $P$ gives
$\mathrm{vol}(P)/\pi^D$, since every nonconstant character
$e^{2i\Imag(z,\lambda)}$ integrates to zero. Bessel's inequality
therefore bounds the size of every orthonormal family by this
number, and summing over a basis gives equality. The determinant
of the alternating form $\Imag(\ ,\ )/\pi$ in a lattice basis
gives $|\mathsf H|=\mathrm{vol}(P)^2/\pi^{2D}$.
Now $A=A^\perp$ gives self-duality and hence the line assertion.
The $n$ translates have distinct stabiliser characters, so are
orthogonal, and translation permutes their lines transitively,
giving irreducibility. The sum of the rank-one operators attached
to the full orbit of $v$ commutes with all translations, hence
is scalar, of trace $n^2\|v\|_\Gamma^2$. This gives both identities
on taking first arbitrary $v$ and then $v=\Theta$. Finally the
projection onto $\C v_A$ averages
$\psi_A(\tilde a)^{-1}T_{\tilde a}$ over $a\in A$. In its matrix
coefficient at $v_B$, conjugation by $B$ kills the terms outside
$A\cap B$, leaving $n^{-1}\sum_{a\in A\cap B}
\psi_B(\tilde a)/\psi_A(\tilde a)$. Character orthogonality and
Parseval give the assertions about overlaps and coordinates.
\end{proof}

Finally suppose a family $f_x$ spans a theta space $V$ and
$\sigma(\mathcal J_b(f_x))=\mu_x P\mathcal J_{b'}(g_x)$ in
another such space $W$, where $P$ permutes variables and
$b,b',\mu_x$ are nonzero. Injectivity of scaled Taylor expansion
carries every relation to the conjugate relation, so
$f_x\mapsto\mu_xg_x$ extends uniquely to a $\sigma$-semilinear
injection $\mathcal U$ with image the span of the $g_x$.
If in stabiliser bases $\mathcal U(b_j)=a\epsilon_j b'_j$ with
$|\epsilon_j|=1$, then
\[
 \left\|\mathcal U\left(\sum_j u_jb_j\right)\right\|_W^2
                   =|a|^2\sum_j|\sigma(u_j)|^2 .
\]
Alternatively \eqref{ch2:eq-finite-theta-sampling} in $W$
recovers the squared norm from the sum of the squared samples
by division by $n\pi^{-D}\Theta_W(0)$ whenever $\Theta_W(0)>0$.
Together with \eqref{ch2:eq-Fock-theta-sup} this supplies the
Gaussian bound for a linear combination at the conjugate place.
\section{Counting derivatives and passing to Schur coefficients}
\label{ch2:sec-count}

We now use the freedom to change the directions of differentiation
within a determinant. Suppose that an integral linear substitution
$z=Z$ makes $F(\varpi Z)$ integral through degree $B$. In a derivative
of order $B$ the factorials then contribute a valuation of $B/(p-1)$,
up to an error from the base-$p$ digits. Returning to the original
variables costs $Bv(\varpi)$ and the valuations of the determinants
of the changes of direction. At an inert prime the gain per box,
before the determinants are taken into account, is therefore
\begin{equation}\label{ch2:eq-count-one-box}
 \gamma_p=\frac1{p-1}-\frac1{p^2-1}
          =\frac{p}{p^2-1}
          =\sum_{\substack{e\geq1\\e\ {\rm odd}}}\frac1{p^e}.
\end{equation}
The last equality will allow us to compare the gain with the
determinant cost one Frobenius power at a time.

To make a product $X^{p^e}Y$ divisible by $\pi_0$, it suffices to
put a $p^e$-th root of $\pi_0$ into $X$. On the other hand, there
may be far fewer directions to change at the place carrying $Y$.
We shall choose the cheaper side separately for each ordered pair
of places and for two parts of the diagram.

\subsection{Diagrams, directions and charges}

Work in a complete algebraically closed valued field $K_c$ of
characteristic zero, with $v(p)=1$, valuation ring $\cO$ and
$v(0)=+\infty$. For the moment let $\pi_0$ be any element of $\cO$
dividing $p$. Let $\Phi,\mathsf R,\mathsf A$ be finite sets of
places, rows and coordinates, respectively, and put
$N=\#\mathsf R$. For each $e$ in a set
$\mathcal S\subseteq\Z_{\geq0}$ we are given a partner map
$\mathrm{pr}_e\colon\Phi\to\Phi$. Write
$\tau'=\mathrm{pr}_e(\tau)$ when $e$ is understood. In the variables
$z_{\tau,r,\alpha}$ indexed by
$\Phi\times\mathsf R\times\mathsf A$ the couplings are
\begin{equation}\label{ch2:eq-count-coupling}
 \Gamma_e(z)=\sum_{\tau,r,\alpha}
           z_{\tau,r,\alpha}^{p^e}z_{\mathrm{pr}_e(\tau),r,\alpha}.
\end{equation}
In particular the two factors have the same row and coordinate.

A diagram assigns to each $\tau$ a multiplicity
$n_\tau(h)\in\Z_{\geq0}$ of columns of height $h$, for $1\leq h<N$.
We put $n_\tau(h)=0$ outside this range. A filling assigns to each
column a map
\[
 I_{\tau,h,j}\colon\{0,\ldots,h-1\}\longrightarrow\mathsf R,
                       \qquad 0\leq j<n_\tau(h).
\]
The directions at $\tau$ are vectors
\[
     \bigl(y_\tau(\alpha,k)\bigr)_{\alpha\in\mathsf A}
                     \in\cO^{\mathsf A},\qquad k\geq0.
\]
Every column of height $h$ at $\tau$ uses the first $h$ of these
vectors. The associated product of minors is
\begin{equation}\label{ch2:eq-count-Py}
 P_y(z)=\prod_{\tau,h,j}
    \det\left(\sum_{\alpha\in\mathsf A}
       y_\tau(\alpha,k)z_{\tau,I_{\tau,h,j}(b),\alpha}
                                      \right)_{0\leq b,k<h}.
\end{equation}
It is homogeneous of degree
$B=\sum_\tau\sum_{1\leq h<N}h\,n_\tau(h)$, the number of boxes.
There is no restriction on the filling. A repeated row in a
determinant simply gives a zero jet.

Choose a subset $\Phi^*\subseteq\Phi$ and mark the columns of
height one at its places. For the coupling from $\tau$ to $\tau'$,
a pair of heights $h,h'$ at these places is \emph{exempt} if
\begin{equation}\label{ch2:eq-count-exempt}
 h=1\quad\text{and}\quad
 \bigl(\tau\in\Phi^*\ \text{or}\
                   (h'=1\ \text{and}\ \tau'\in\Phi^*)\bigr).
\end{equation}
We shall leave these pairings out of the change of directions and
supply a factor of $p$ at one end or the other. Since the row is
preserved in \eqref{ch2:eq-count-coupling}, the choice can be made
separately for each row.

More precisely, the \emph{charges} are nonnegative integers
$w(\tau,h,r)$, defined for $h\geq1$, such that for every
$e\in\mathcal S$, $\tau\in\Phi$, $h\geq1$ and $r\in\mathsf R$,
\begin{equation}\label{ch2:eq-count-charge-condition}
 \begin{split}
 &\tau\in\Phi^*\quad\text{or}\quad
                (h=1\ \text{and}\ \tau'\in\Phi^*)\\
 &\qquad\Longrightarrow\quad
       w(\tau,1,r)\geq1\quad\text{or}\quad w(\tau',h,r)\geq1.
 \end{split}
\end{equation}
Here $h$ is the height at the partner. The total charge of the
filling is
\begin{equation}\label{ch2:eq-count-FC}
 w_{\mathrm{tot}}=\sum_{\tau,h,j}\sum_{0\leq b<h}
                          w(\tau,h,I_{\tau,h,j}(b)).
\end{equation}
Thus a charge is counted once for each occurrence of the row in
the filling.

For the determinant calculation put
\begin{equation}\label{ch2:eq-count-multiplicities}
 \begin{aligned}
 n^1(\tau)&=n_\tau(1)\mathbf1_{\tau\notin\Phi^*},\\
 n^{>1}(\tau)&=\sum_{2\leq h<N}n_\tau(h),&
 B^{>1}(\tau)&=\sum_{2\leq h<N}h\,n_\tau(h).
 \end{aligned}
\end{equation}
In the taller columns we distinguish the number of columns from
the number of boxes. A single linear congruence on all the directions
of a determinant will cost one modulus, whereas divisibility of
every entry of an $h$ by $h$ change of directions will cost $h$
moduli. The \emph{deduction} for $\tau'=\mathrm{pr}_e(\tau)$ is
\begin{equation}\label{ch2:eq-count-deduction}
 \begin{split}
 \mathrm{Ded}(\tau,e)={}&
   \min\left(\frac{n^1(\tau)}{p^e},\,
                         n^{>1}(\tau')+n^1(\tau')\right)
                      +\frac{n^{>1}(\tau)}{p^e}\\
 &+\min\left(\frac{B^{>1}(\tau)}{p^e},\,B^{>1}(\tau')\right).
 \end{split}
\end{equation}
The asymmetry of \eqref{ch2:eq-count-exempt} accounts for the
middle term. A taller column at the source must still be paired
with a marked column of height one at the partner. All the marked
boxes remain in $B$.

\subsection{The change of directions}

\begin{lemma}[Change of directions]\label{ch2:lem-count-directions}
Let $\mathcal S_0\subseteq\mathcal S$ be finite. There are matrices
$g_{\tau,h}\in\Mat_h(\cO)$ of nonzero determinant, for every
$\tau\in\Phi$ and $h\geq1$, such that the directions
\begin{equation}\label{ch2:eq-count-beta}
 \beta^{\tau,h}_k(\alpha)=
       \sum_{0\leq l<h}g_{\tau,h}(k,l)y_\tau(\alpha,l)
                         \qquad(0\leq k<h)
\end{equation}
satisfy, for $e\in\mathcal S_0$ and every non-exempt pair of
heights at $\tau,\tau'=\mathrm{pr}_e(\tau)$,
\begin{equation}\label{ch2:eq-count-null-pairing}
 \sum_{\alpha\in\mathsf A}
      \beta^{\tau,h}_k(\alpha)^{p^e}\beta^{\tau',h'}_{k'}(\alpha)
        \in\pi_0\cO\qquad(0\leq k<h,\ 0\leq k'<h').
\end{equation}
Their determinant valuations satisfy
\begin{equation}\label{ch2:eq-count-direction-cost}
 \sum_\tau\sum_{1\leq h<N}n_\tau(h)v(\det g_{\tau,h})
   \leq v(\pi_0)\sum_{e\in\mathcal S_0}\sum_\tau
                                         \mathrm{Ded}(\tau,e).
\end{equation}
At height zero one may take the empty matrix of determinant one.
\end{lemma}

\begin{proof}
To impose a congruence $gA\in\eta\cO^h$ with $A\in\cO^h$ and
$0\ne\eta\in\cO$, start with the current matrix $g$, initially the
identity. Unless $gA=0$, choose an entry of $gA$ of least valuation.
It divides all the others, so integral row operations clear the
other entries. Multiply the chosen row by $\eta$. The determinant
valuation has increased by at most $v(\eta)$, and all previous
congruences are preserved by the integral row operations. Iterating,
we can impose any finite list of such congruences at a determinant
cost at most the sum of the valuations of their moduli.

Fix $\tau,e$ and write $m=p^e$, $\tau'=\mathrm{pr}_e(\tau)$.
Choose $\rho_e$ and $u_\alpha$ with
\[
       \rho_e^m=\pi_0,\qquad u_\alpha^m=y_{\tau'}(\alpha,0).
\]
These roots are integral and $v(\rho_e)=v(\pi_0)/m$. The $m$-th
power is additive modulo $p$, hence modulo $\pi_0$. In particular,
for a new direction $\beta$ at the source,
\begin{equation}\label{ch2:eq-count-source-linear}
 \sum_\alpha u_\alpha\beta(\alpha)\in\rho_e\cO
 \quad\Longrightarrow\quad
 \sum_\alpha\beta(\alpha)^m y_{\tau'}(\alpha,0)\in\pi_0\cO.
\end{equation}
Indeed, the $m$-th power of the sum on the left belongs to
$\pi_0\cO$ and is congruent to the sum on the right.

We describe the congruences for this ordered pair. Each condition
on a direction is to hold on every row of the indicated matrix.
In computing costs we give the multiplier of $v(\pi_0)$, counting
each matrix with its column multiplicity.

First, at every height $h>1$ at $\tau$ impose the congruence on the
left of \eqref{ch2:eq-count-source-linear}. This is one congruence
$g_{\tau,h}A\in\rho_e\cO^h$, with
\[
                  A_l=\sum_\alpha u_\alpha y_\tau(\alpha,l).
\]
Its total cost is $n^{>1}(\tau)/m$. It covers every pair $h>1$,
$h'=1$, since the new direction at height one at $\tau'$ is an
integral multiple of $y_{\tau'}(\cdot,0)$.

For pairs with source height one there are two choices.
If
\[
                 \frac{n^1(\tau)}m\leq n^{>1}(\tau')+n^1(\tau'),
\]
require $\rho_e\mid g_{\tau,1}(0,0)$ when $\tau$ is unmarked.
This costs $n^1(\tau)/m$ and makes every coordinate of the new
source direction divisible by $\rho_e$. Otherwise, at $\tau'$
impose
\begin{equation}\label{ch2:eq-count-partner-linear}
           \sum_\alpha y_\tau(\alpha,0)^m\beta'(\alpha)
                                                \in\pi_0\cO
\end{equation}
at all heights $h'>1$, and also at height one if $\tau'$ is
unmarked. The column vector for this congruence has entries
$\sum_\alpha y_\tau(\alpha,0)^m y_{\tau'}(\alpha,l)$, so it costs
$n^{>1}(\tau')+n^1(\tau')$. For a non-exempt pair with $h=1$ the
source is unmarked, and a partner of height one is likewise
unmarked. Thus the first choice gives \eqref{ch2:eq-count-null-pairing}
by taking $m$-th powers, and the second gives it by multiplying
\eqref{ch2:eq-count-partner-linear} by $g_{\tau,1}(0,0)^m$.

For pairs with both heights greater than one, compare
$B^{>1}(\tau)/m$ with $B^{>1}(\tau')$. If the former is smaller
or equal, require every entry of $g_{\tau,h}$ for $h>1$ to be
divisible by $\rho_e$. Otherwise require every entry of
$g_{\tau',h'}$ for $h'>1$ to be divisible by $\pi_0$. At height
$h$ entrywise divisibility is imposed by taking the $h$ unit columns
as the vectors $A$. Hence the two costs are respectively
$B^{>1}(\tau)/m$ and $B^{>1}(\tau')$. In the first case every
$\beta(\alpha)^m$ is divisible by $\pi_0$, and in the second every
$\beta'(\alpha)$ is.

For clarity, put
\[
 x=\frac{n^1(\tau)}m,\quad x'=n^{>1}(\tau')+n^1(\tau'),\qquad
 y=\frac{B^{>1}(\tau)}m,\quad y'=B^{>1}(\tau').
\]
Besides the fixed cost $n^{>1}(\tau)/m$, the four choices just
made give the following totals, with the first comparison indexing
the rows and the second the columns:
\[
 \begin{array}{c|cc}
            &y\leq y'&y>y'\\ \hline
 x\leq x'   &x+y     &x+y'\\
 x>x'       &x'+y    &x'+y'
 \end{array}
\]
In every case the total including the fixed cost is
$\mathrm{Ded}(\tau,e)$. This counts even the congruences which
might follow from others already imposed.

For each matrix collect the congruences from all ordered pairs in
which it occurs, on either side. The list is finite even when a
place is its own partner. The elimination in the first paragraph
realises them simultaneously. Multiplying the resulting bounds for
$v(\det g_{\tau,h})$ by $n_\tau(h)$ and summing, we may group the
costs by $\tau,e$ as above. This gives
\eqref{ch2:eq-count-direction-cost}, and the three height cases
prove \eqref{ch2:eq-count-null-pairing}.
\end{proof}

\subsection{The factorial gain}

We carry out the count with the modulus and the scale separate.
Suppose $\varpi\ne0$ and $v(c_\varpi\pi_0)\geq1/(p-1)$. Let
$F\in K_c[[z]]$ have the normal form
\begin{equation}\label{ch2:eq-count-normal}
 F(\varpi z)=W(z)\exp\left(c_\varpi
          \sum_{e\in\mathcal S}\sum_{k\geq0}
                         \lambda_{e,k}\Gamma_e(z)^{p^k}\right),
 \qquad W\in\cO[[z]],\quad\lambda_{e,k}\in\cO .
\end{equation}
The degree of the summand indexed by $e,k$ is $(p^e+1)p^k$, so
the sum is coefficientwise finite. Put
\[
 \mathcal S_B=\{e\in\mathcal S:p^e\leq B\},\qquad
 V=\#\{(h,k,\tau,r):0\leq k<h<N,\ \tau\in\Phi,\ r\in\mathsf R\}
   =\tfrac12N^2(N-1)\#\Phi .
\]
Write $\mathrm{lg}_p(0)=0$ and
$\mathrm{lg}_p(b)=\lfloor\log_p b\rfloor+1$ for integers $b\geq1$.

\begin{theorem}[The count with charges]\label{ch2:thm-count}
For every series \eqref{ch2:eq-count-normal}, diagram, filling and
system of charges as above, and every choice of integral directions,
\begin{equation}\label{ch2:eq-count-general}
 \begin{split}
 v(\langle P_y,F\rangle)+w_{\mathrm{tot}}
 \geq{}&\left(\frac1{p-1}-v(\varpi)\right)B\\
 &-v(\pi_0)\sum_{e\in\mathcal S_B}\sum_{\tau\in\Phi}
                 \mathrm{Ded}(\tau,e)-V\,\mathrm{lg}_p(B).
 \end{split}
\end{equation}
In particular at the inert scale, with $\pi_0=p$ and
$v(\varpi)=1/(p^2-1)$, we have
\begin{equation}\label{ch2:eq-count-inert}
 v(\langle P_y,F\rangle)+w_{\mathrm{tot}}
 \geq\gamma_p B-\sum_{e\in\mathcal S_B}\sum_{\tau\in\Phi}
                     \mathrm{Ded}(\tau,e)-V\,\mathrm{lg}_p(B).
\end{equation}
\end{theorem}

\begin{proof}
Apply Lemma~\ref{ch2:lem-count-directions} with
$\mathcal S_0=\mathcal S_B$. Introduce $V$ variables
$s_{h,k,\tau,r}$ and make the integral linear substitution
\begin{equation}\label{ch2:eq-count-Z}
 Z_{\tau,r,\alpha}=\sum_{1\leq h<N}\sum_{0\leq k<h}
       p^{w(\tau,h,r)}\beta^{\tau,h}_k(\alpha)s_{h,k,\tau,r}.
\end{equation}
Put $G(s)=F(\varpi Z(s))$. The same variables serve for all columns
of a given height at a place, so their number is independent of the
column multiplicities.

For $e\in\mathcal S_B$, expand $\Gamma_e(Z)$ modulo $p$ using
additivity of the $p^e$-th power. The terms with source $\tau$
and row $r$ are multiples of
$s_{h,k,\tau,r}^{p^e}s_{h',k',\tau',r}$, with multipliers
\begin{equation}\label{ch2:eq-count-coupling-C}
 p^{\,p^ew(\tau,h,r)+w(\tau',h',r)}
       \sum_\alpha\beta^{\tau,h}_k(\alpha)^{p^e}
                                      \beta^{\tau',h'}_{k'}(\alpha).
\end{equation}
For a non-exempt pair the sum belongs to $\pi_0\cO$ by
\eqref{ch2:eq-count-null-pairing}. For an exempt pair $h=1$, and
\eqref{ch2:eq-count-charge-condition} at the common row $r$ makes
the preceding power of $p$ divisible by $p$. As $\pi_0\mid p$,
we obtain
\[
                   \Gamma_e(Z)\in\pi_0\cO[[s]]
                                  \qquad(e\in\mathcal S_B).
\]
The argument applies before collecting coincident monomials, so
it includes $e=0$.

Discard terms of degree greater than $B$ in the exponent of
\eqref{ch2:eq-count-normal} after substitution. Every remaining
term has $e\in\mathcal S_B$, and together they give
$c_\varpi\pi_0 H$ with $H\in\cO[[s]]$ of zero constant term.
Since $v(j!)\leq j/(p-1)$, the hypothesis on $c_\varpi\pi_0$
makes $\exp(c_\varpi\pi_0 H)$ integral. Absorbing it into $W(Z)$
shows that $G$ has integral coefficients through degree $B$.

Consider now the polynomial
\[
 P_*(s)=\prod_{\tau,h,j}
       \det\bigl(s_{h,k,\tau,I_{\tau,h,j}(b)}\bigr)_{0\leq b,k<h}
                  \in\Z[s].
\]
For an integer $b\geq0$ with base-$p$ digit sum $s_p(b)$,
Legendre's formula gives
\[
 v(b!)=\frac{b-s_p(b)}{p-1}\geq\frac b{p-1}-\mathrm{lg}_p(b).
\]
Thus every multi-index $\nu$ of degree $B$ in these $V$ variables
has $v(\nu!)\geq B/(p-1)-V\,\mathrm{lg}_p(B)$. By homogeneity
and the integrality just proved,
\begin{equation}\label{ch2:eq-count-transformed-jet}
 v(\langle P_*,G\rangle)
   =v\left(\sum_{|\nu|=B}(P_*)_\nu\,\nu!\,G_\nu\right)
   \geq\frac B{p-1}-V\,\mathrm{lg}_p(B).
\end{equation}

It remains to return the determinants to the original variables.
Recall that $\langle Q,H\rangle=(Q(\partial)H)(0)$. For a linear
substitution $z=Ms$ the chain rule replaces $\partial_{s_o}$ by
$\sum_x M_{x,o}\partial_{z_x}$. These operators commute, whence
\[
             \langle Q,H(Ms)\rangle
                     =\langle Q(M^{\mathsf T}z),H(z)\rangle.
\]
In our case the substitution on $P_*$ is therefore
\[
 s_{h,k,\tau,r}\longmapsto
       \varpi p^{w(\tau,h,r)}
                \sum_\alpha\beta^{\tau,h}_k(\alpha)z_{\tau,r,\alpha}.
\]
For a single column write $I=I_{\tau,h,j}$ and let $D$ be the
matrix in \eqref{ch2:eq-count-Py}. By \eqref{ch2:eq-count-beta}
the substituted matrix is
\[
              \varpi\,\diag\bigl(p^{w(\tau,h,I(b))}\bigr)_{b<h}
                                  D\,g_{\tau,h}^{\mathsf T}.
\]
Taking determinants over all columns gives the identity
\begin{equation}\label{ch2:eq-count-jet-identity}
 \langle P_*,G\rangle=\varpi^B p^{w_{\mathrm{tot}}}
        \left(\prod_{\tau,h}(\det g_{\tau,h})^{n_\tau(h)}\right)
                                              \langle P_y,F\rangle .
\end{equation}
In particular a congruence imposed on all the directions of a
column costs us just its contribution to one determinant.

If the original jet is nonzero, take valuations in
\eqref{ch2:eq-count-jet-identity} and apply
\eqref{ch2:eq-count-transformed-jet} and
\eqref{ch2:eq-count-direction-cost}. This proves
\eqref{ch2:eq-count-general}. The zero jet satisfies the same
inequality by convention. At the inert scale
$v(c_\varpi p)=1/(p-1)$, and \eqref{ch2:eq-count-one-box} gives
\eqref{ch2:eq-count-inert}.
\end{proof}

\subsection{The positive parts at an inert prime}

Let $p$ be odd and take the inert scale and
$\mathcal S=\{e\geq1:e\text{ odd}\}$. In the rest of this
subsection sums over $e$ run over this set.

\begin{example}\label{ch2:ex-count-self}
Suppose there is a single place, coupled to itself, with $B$
columns of height one and nothing marked. Then
$\mathrm{Ded}(\tau,e)=B/p^e$, so the right hand side of
\eqref{ch2:eq-count-inert} is
\[
                 B\sum_{p^e>B}\frac1{p^e}-V\,\mathrm{lg}_p(B).
\]
The first term is bounded independently of $B$. The entire gain
linear in $B$ has disappeared. To retain such a gain we need a
partner carrying fewer derivatives than the source carries divided
by $p^e$.
\end{example}

Suppose now that $N\geq2$. Fix $\Phi_a\subseteq\Phi$, integers
$a,k\geq0$, real weights $\mathrm{wt}(\sigma)\geq w_{\min}>0$
and a rounding error $E_r\geq0$. We shall compare the count with
these weights under the assumptions
\begin{equation}\label{ch2:eq-count-diagram-weights}
 \begin{aligned}
 n_\sigma(1)&=a\mathbf1_{\sigma\in\Phi_a},\\
 n^{>1}(\sigma)&\leq\mathrm{wt}(\sigma)+E_r,\\
 k\,\mathrm{wt}(\sigma)&\leq B^{>1}(\sigma)
                       \leq k\,\mathrm{wt}(\sigma)+E_r
                                      \qquad(\sigma\in\Phi).
 \end{aligned}
\end{equation}
The height-one columns extend the first row at the places in
$\Phi_a$. For the other columns we need an upper bound on their
number and a two-sided approximation to their total area.

For real $u$ put
\begin{equation}\label{ch2:eq-count-ask}
 \mathrm{ask}_p(u,\sigma)=
       \sum_e\pos{\frac u{p^e}-\mathrm{wt}(\mathrm{pr}_e(\sigma))}.
\end{equation}
Here $x_+=\max(x,0)$. A collision occurs when both ends of an
ordered pair carry unmarked height-one columns of the prescribed
multiplicity. Write
\begin{equation}\label{ch2:eq-count-Coll}
 \mathrm{Coll}=
   \sum_e\ \sum_{\substack{\tau\in\Phi_a\setminus\Phi^*\\
                 \mathrm{pr}_e(\tau)\in\Phi_a\setminus\Phi^*}}
                                                    \frac a{p^e}.
\end{equation}
Finally put
\[
 Y_{\max}=\max\bigl(\{a\}\cup\{\mathrm{wt}(\sigma):\sigma\in\Phi\}\bigr),
 \qquad
 \mathcal E=\{e\in\mathcal S:p^e w_{\min}<Y_{\max}\},\qquad
 E_n=\#\mathcal E .
\]
Only exponents in the finite set $\mathcal E$ can contribute a
positive summand to \eqref{ch2:eq-count-ask} for $u\leq Y_{\max}$.
The collision sum can be infinite, but converges by
\eqref{ch2:eq-count-one-box}.

\begin{theorem}[The count against the gain]\label{ch2:thm-count-gain}
Let $F$ satisfy \eqref{ch2:eq-count-normal} at the inert scale with
the positive odd exponents. Under \eqref{ch2:eq-count-diagram-weights},
for every filling, every system of charges satisfying
\eqref{ch2:eq-count-charge-condition} and all integral directions,
\begin{equation}\label{ch2:eq-count-gain}
 \begin{aligned}
 v(\langle P_y,F\rangle)+w_{\mathrm{tot}}
 \geq{}&\sum_{\tau\in\Phi_a}\mathrm{ask}_p(a,\tau)
       +k\sum_{\sigma\in\Phi}
                   \mathrm{ask}_p(\mathrm{wt}(\sigma),\sigma)\\
 &-\mathrm{Coll}
       -\gamma_p\sum_{\sigma\in\Phi}(\mathrm{wt}(\sigma)+E_r)\\
 &-2\,\#\Phi\,E_nE_r-V\,\mathrm{lg}_p(B).
 \end{aligned}
\end{equation}
\end{theorem}

\begin{proof}
The identity $x-\min(x,y)=(x-y)_+$ applied to the two minima
in \eqref{ch2:eq-count-deduction} gives
\[
 \frac{n^1(\tau)+B^{>1}(\tau)}{p^e}-\mathrm{Ded}(\tau,e)
       =U(\tau,e)+L(\tau,e)-\frac{n^{>1}(\tau)}{p^e},
\]
where, writing $\tau'=\mathrm{pr}_e(\tau)$,
\begin{align*}
 U(\tau,e)&=\pos{\frac{n^1(\tau)}{p^e}
                              -n^{>1}(\tau')-n^1(\tau')},\\
 L(\tau,e)&=\pos{\frac{B^{>1}(\tau)}{p^e}-B^{>1}(\tau')}.
\end{align*}
The marked boxes removed from $n^1$ number
$B_*=\sum_{\tau\in\Phi^*}n_\tau(1)$, so
\[
              B=B_*+\sum_\tau\bigl(n^1(\tau)+B^{>1}(\tau)\bigr).
\]
Distribute $\gamma_p B$ over the odd powers by
\eqref{ch2:eq-count-one-box} and extend the sum of the nonnegative
deductions in \eqref{ch2:eq-count-inert} to all $e$. All these
series converge absolutely, since each deduction is at most
$(n^1(\tau)+n^{>1}(\tau)+B^{>1}(\tau))/p^e$. We obtain
\begin{equation}\label{ch2:eq-count-predicted}
 \begin{split}
 v(\langle P_y,F\rangle)+w_{\mathrm{tot}}
 \geq{}&\sum_{e,\tau}\bigl(U(\tau,e)+L(\tau,e)\bigr)
                     +\gamma_p B_*\\
 &-\gamma_p\sum_\tau n^{>1}(\tau)-V\,\mathrm{lg}_p(B).
 \end{split}
\end{equation}
Thus every marked box has retained its full $\gamma_p$ in the
count. Up to this point we have used no approximation to the diagram.

Consider first $\tau\in\Phi_a$. The required summand
$(a/p^e-\mathrm{wt}(\tau'))_+$ is at most $a/p^e$. For a marked
source we use this bound, whose sum over the marked sources and
all $e$ is
$\gamma_p a\,\#(\Phi_a\cap\Phi^*)=\gamma_p B_*$. For an unmarked
source with $\tau'\in\Phi_a\setminus\Phi^*$ we use the same bound,
giving precisely \eqref{ch2:eq-count-Coll}.

In all remaining cases $n^1(\tau)=a$ and $n^1(\tau')=0$. If the
required summand is positive then $e\in\mathcal E$, and
\[
 U(\tau,e)\geq\frac a{p^e}-n^{>1}(\tau')
             \geq\frac a{p^e}-\mathrm{wt}(\tau')-E_r .
\]
If it is zero there is no rounding loss. Summing the three cases
and using $U\geq0$ gives
\begin{equation}\label{ch2:eq-count-long-sum}
 \begin{split}
 \sum_{\tau\in\Phi_a}\mathrm{ask}_p(a,\tau)
 \leq{}&\sum_{e,\tau}U(\tau,e)+\gamma_p B_*\\
       &+\mathrm{Coll}+\#\Phi\,E_nE_r .
 \end{split}
\end{equation}

For the taller columns use the lower estimate for $B^{>1}$ at the
source and the upper estimate at the partner. Their difference
satisfies
\[
 \frac{B^{>1}(\tau)}{p^e}-B^{>1}(\tau')
       \geq k\left(\frac{\mathrm{wt}(\tau)}{p^e}
                           -\mathrm{wt}(\tau')\right)-E_r .
\]
Again a positive difference of weights requires $e\in\mathcal E$.
Taking positive parts therefore gives
\[
 k\pos{\frac{\mathrm{wt}(\tau)}{p^e}-\mathrm{wt}(\tau')}
          \leq L(\tau,e)+E_r\mathbf1_{e\in\mathcal E}.
\]
The error here is $E_r$ even when $k$ is large, since it was the
number of boxes that was approximated in
\eqref{ch2:eq-count-diagram-weights}. Sum this inequality and add
\eqref{ch2:eq-count-long-sum}. In \eqref{ch2:eq-count-predicted}
the term $\gamma_p B_*$ accounts for the marked sources, and the
remaining column cost is bounded by
\[
       \gamma_p\sum_\tau n^{>1}(\tau)
            \leq\gamma_p\sum_\tau(\mathrm{wt}(\tau)+E_r).
\]
This proves \eqref{ch2:eq-count-gain}.
\end{proof}

\subsection{The translated products and the ramified prime}

We apply the count to the frame of
Section~\ref{ch2:sec-Frobenius-partners}, taking
$C=\mathsf R\times\mathsf A$. Thus $n\geq3$ is prime to $pd$,
$E=K(\zeta_n)$, $\Phi=\Phi_E=\mathrm{Gal}(E/K)$, and $\iota$
denotes the chosen embedding on $E$. For the vectors $u_j\in E^C$
integral above $p$ and multiplicities $m_j\geq0$, the forms and
resolution \eqref{ch2:eq-cyclotomic-linear-forms} and
\eqref{ch2:eq-cyclotomic-resolution} read
\begin{equation}\label{ch2:eq-count-resolution}
 \begin{aligned}
 L_j&=\sum_{s,r,\alpha}
        \iota\bigl(s(\overline{u_{j,r,\alpha}})\bigr)z_{s,r,\alpha},\\
 \sum_jm_j\iota(s(u_{j,r,\alpha}))L_j&=z_{s,r,\alpha}.
 \end{aligned}
\end{equation}
With $\delta v_{\ell,j}\in\Lambda$, $a_\ell\in\cO$ and a finite
set of summands, put
\begin{equation}\label{ch2:eq-count-theta-product}
 F(z)=\sum_\ell a_\ell\prod_j\hat f_{\ell,j}(L_j)^{m_j},
 \qquad f_{\ell,j}(w)=(T_{v_{\ell,j}}\theta)(\bar\delta w),
\end{equation}
suppressing the embedding on the Taylor coefficients.

For $p$ odd and inert take $\delta\in\cO_K\setminus p\cO_K$.
Theorem~\ref{ch2:thm-inert-translated-product} gives
\eqref{ch2:eq-count-normal} with
\[
 \mathrm{pr}_e(s)=s\circ g_e,\qquad
 g_e(\zeta_n)=\zeta_n^{-p^e},\qquad
 \lambda_{e,k}=N_\delta\lambda
                     \qquad(e\geq1\ \text{odd},\ k\geq0).
\]
Consequently \eqref{ch2:eq-count-gain} holds for
\eqref{ch2:eq-count-theta-product} with these partners whenever
the diagram satisfies \eqref{ch2:eq-count-diagram-weights}. Only
integrality of the coefficients of the exponent entered this
lower bound. The unit condition used in
Theorem~\ref{ch2:thm-attain-twelve} concerned the opposite
inequality for a chosen coefficient.

At $p=d$ take $\pi_0=\sqrt{-d}$ and
$\delta\in\cO_K\setminus\pi_0\cO_K$. For every $e\geq0$ let
$g_e$ fix $K$ and send $\zeta_n$ to $\zeta_n^{-d^e}$. This is
possible since $d\nmid n$ and the quadratic and cyclotomic fields
have coprime discriminants. Since $[E:\Q]=2\varphi(n)$ by
Section~\ref{ch2:sec-Frobenius-partners}, coprimality of the
discriminants gives $\cO_E=\cO_K\cO_{\Q(\zeta_n)}=\Z[\omega,\zeta_n]$
by \cite[Lemma~6.5 and Theorem~6.4(b)]{Mil20}. Modulo $\pi_0$ we have
$\omega\equiv\bar\omega\equiv1/2$, which is fixed by Frobenius.
On the cyclotomic generator we have
$g_e(\zeta_n)=\bar\zeta_n^{\,d^e}$. Thus by additivity of
Frobenius and localisation away from $d$,
\[
               g_e(u)\equiv\bar u^{\,d^e}\pmod{\pi_0}
                       \qquad(u\text{ integral above }d).
\]
Applying $\iota\circ s$ gives the power congruence for the
coefficients of $L_j$. In particular, by the resolution at
$s\circ g_e$,
\[
 \sum_jm_jL_j^{d^e}L_j
   \equiv\sum_{s,r,\alpha}z_{s,r,\alpha}^{d^e}
           \sum_jm_j\iota\bigl((s\circ g_e)(u_{j,r,\alpha})\bigr)L_j
   =\Gamma_e(z)\pmod{\pi_0},
 \qquad \mathrm{pr}_e(s)=s\circ g_e .
\]
This includes $e=0$. The translated product formula
\eqref{ch2:eq-product-ramified-normal} now gives
\eqref{ch2:eq-count-normal} for \eqref{ch2:eq-count-theta-product}
with $\mathcal S=\Z_{\geq0}$ and
$\lambda_{e,k}=N_\delta\lambda w_d(e,k)$, where
\[
 w_d(0,0)=\tfrac12,\qquad w_d(0,k)=1\ (k\geq1),\qquad
 w_d(e,k)=2\ (e\geq1).
\]
In particular the quadratic term $\Gamma_0/2$ occurs in the
weighted sum. By Theorem~\ref{ch2:thm-ramified-exponent},
$v(\varpi)=1/(2(d-1))$ and $v(c_\varpi\pi_0)=1/(d-1)$.
Since $v(\pi_0)=1/2$, Theorem~\ref{ch2:thm-count} yields
\begin{equation}\label{ch2:eq-count-ramified}
 v(\langle P_y,F\rangle)+w_{\mathrm{tot}}
 \geq\frac{B}{2(d-1)}
       -\frac12\sum_{\substack{e\geq0\\d^e\leq B}}
                         \sum_{s\in\Phi_E}\mathrm{Ded}(s,e)
       -V\,\mathrm{lg}_d(B).
\end{equation}
Here the charges must satisfy \eqref{ch2:eq-count-charge-condition}
also at exponent zero. The factor $1/2$ on the deductions comes
from the modulus of the row congruences. The charges in
\eqref{ch2:eq-count-Z} are still powers of $d$.

\subsection{Passing to Schur coefficients}

Fix the diagram and filling, and replace the directions in
\eqref{ch2:eq-count-Py} by independent variables $Y_\tau(\alpha,k)$,
writing $P_Y(z)$ for the resulting polynomial. The bounds we have
proved are uniform in the integral values of $Y$. To pass from these
values to the coefficients of a Schur row we use the standard
products of minors over the residue field.

Arrange the direction variables in generic matrix blocks $Y_\tau$
with disjoint sets of entries. We recall the tableau convention
for these blocks. A standard tableau has weakly decreasing row
lengths, with entries strictly increasing along the rows and weakly
increasing down the columns. In a double standard tableau
$T=(A\mid D)$ the two tableaux have the same shape and have entries
in the row and column index sets of the matrix, respectively.
Writing $A_j,D_j$ for the lists in row $j$, put
\[
                  M_T(Y_\tau)=\prod_j\det Y_\tau[A_j,D_j].
\]
Thus a row of the double tableau specifies one minor. In the
original filled diagram it was a column that specified a minor.

Let $\mathfrak m$ be the maximal ideal of $\cO$ and
$\kappa=\cO/\mathfrak m$. By the standard basis theorem for
bitableaux \cite[Theorem~2.1]{DEP80}, the $M_T(Y_\tau)$ form a
basis of $\kappa[Y_\tau]$ over $\kappa$. Tensoring over the
disjoint sets of variables shows that the products
$\prod_\tau M_{T_\tau}(Y_\tau)$ for distinct tuples of tableaux
are linearly independent over $\kappa$. Multiplication by a common
nonzero polynomial in $\kappa[Y]$ preserves this independence,
since the polynomial ring is a domain. In particular a product of
powers of generic minors has nonzero reduction, each minor having
a diagonal monomial with coefficient one.

\begin{theorem}[Transfer to a Schur row]\label{ch2:thm-count-transfer}
Let $\Delta(Y)\in\cO[Y]$ be a common determinant twist with
$\bar\Delta\ne0$ in $\kappa[Y]$. For a finite nonempty family of
distinct tuples $(T_{i,\tau})_\tau$ of double standard tableaux put
\[
                b_i(Y)=\Delta(Y)\prod_\tau M_{T_{i,\tau}}(Y_\tau).
\]
Suppose the polynomials $S_i(z)\in K_c[z]$ satisfy the identity
\begin{equation}\label{ch2:eq-count-Schur-expansion}
             \Delta(Y)P_Y(z)=\sum_i b_i(Y)S_i(z).
\end{equation}
Then any lower bound for $v(\langle P_y,F\rangle)+w_{\mathrm{tot}}$
uniform in the integral directions $y$ holds for
$v(\langle S_i,F\rangle)+w_{\mathrm{tot}}$ for every $i$.
In particular, under the hypotheses of Theorem~\ref{ch2:thm-count},
\begin{equation}\label{ch2:eq-count-Schur-basic}
 \begin{split}
 v(\langle S_i,F\rangle)+w_{\mathrm{tot}}
 \geq{}&\left(\frac1{p-1}-v(\varpi)\right)B\\
 &-v(\pi_0)\sum_{e\in\mathcal S_B}\sum_{\tau\in\Phi}
                       \mathrm{Ded}(\tau,e)-V\,\mathrm{lg}_p(B).
 \end{split}
\end{equation}
\end{theorem}

\begin{proof}
Pair \eqref{ch2:eq-count-Schur-expansion} with $F$ in the
$z$-variables. The resulting polynomial in $Y$ is
\[
       Q(Y)=\sum_i\alpha_i b_i(Y)
             =\Delta(Y)\langle P_Y,F\rangle,\qquad
                         \alpha_i=\langle S_i,F\rangle .
\]
If the uniform lower bound is $D$, then for every integral $y$
we have
\begin{equation}\label{ch2:eq-count-Schur-evaluation}
                         v(Q(y))+w_{\mathrm{tot}}\geq D,
\end{equation}
since $\Delta(y)\in\cO$.

Unless all $\alpha_i$ vanish, choose $\alpha_j$ of maximal
absolute value. The polynomial $Q/\alpha_j$ is integral and its
reduction is nonzero, by the independence of the $\bar b_i$ and
the coefficient $\alpha_j/\alpha_j=1$. The residue field is
infinite. Indeed it is algebraically closed, since a monic
polynomial over it lifts to a monic integral polynomial whose roots
in $K_c$ are integral. Hence there is a point of the residue field
at which the reduction of $Q/\alpha_j$ does not vanish. Lift its
coordinates to $y$ in $\cO$. At this point $Q(y)/\alpha_j$ is a
unit, so
\[
                      v(Q(y))=v(\alpha_j)=\min_i v(\alpha_i).
\]
Now \eqref{ch2:eq-count-Schur-evaluation} gives the bound for every
$i$. Taking $D$ from \eqref{ch2:eq-count-general} proves
\eqref{ch2:eq-count-Schur-basic}.
\end{proof}

Finally take $F$ to be the translated theta series
\eqref{ch2:eq-count-theta-product} at an odd inert prime, with
\eqref{ch2:eq-count-resolution} and partners $s\mapsto s\circ g_e$
for odd $e$. Suppose the diagram satisfies
\eqref{ch2:eq-count-diagram-weights} and the indicated determinant
twist has nonzero reduction. Applying the transfer to
\eqref{ch2:eq-count-gain}, we obtain for each coefficient $S_i$
in \eqref{ch2:eq-count-Schur-expansion}
\begin{equation}\label{ch2:eq-count-Schur-concrete}
 \begin{aligned}
 v(\langle S_i,F\rangle)+w_{\mathrm{tot}}
 \geq{}&\sum_{\tau\in\Phi_a}\mathrm{ask}_p(a,\tau)
       +k\sum_{s\in\Phi_E}\mathrm{ask}_p(\mathrm{wt}(s),s)\\
 &-\mathrm{Coll}
       -\frac{p}{p^2-1}\sum_{s\in\Phi_E}(\mathrm{wt}(s)+E_r)\\
 &-2\,\#\Phi_E\,E_nE_r-V\,\mathrm{lg}_p(B).
 \end{aligned}
\end{equation}
The factorials here are the same as in the complex estimate of
Theorem~\ref{ch2:thm-Schur-jet}. At the complex places the exterior
powers organised them by row lengths. At the inert prime the
column determinants allowed us to choose which member of each
Frobenius pair should bear the congruences. The coefficients $S_i$ in \eqref{ch2:eq-count-Schur-expansion}
retain these positive parts with the charges and losses of the
filled diagram.
\chapter{Global data, the prime-sum identity, heights and the three theorems}\label{ch:3}

Chapter~2 measured the divisibility of a derivative at an inert prime.
We now choose the global data so that, on adding the local contributions,
we recover the prime sum of Chapter~1. The point is that the divisibility
at one place depends on the weight at another, its Frobenius partner.
We use just two weights. The larger is assigned to a sparse set of
places, chosen so that Frobenius can carry a place at which we take the
derivative into this set precisely along the progression we want.
The two weights give two cut-offs in the prime sum. One is the argument
at which we wish to estimate the remainder, the other so far out that
the prime number theorem already gives all we need there.

The rest of the argument compares two estimates for the Gram determinant
of a family of automorphic forms. Theorem~A constructs short forms by a
chain of theta lifts. Theorem~B shows that they nearly span. Theorem~C
bounds the determinant from below by testing integrality with auxiliary
twists. The same large term occurs in both estimates and cancels.
What survives is the prime-sum remainder, multiplied by the length of
the chain. We can take this length to be of order $\sqrt x$ while
keeping the errors in the comparison independent of it. This is the
source of the exponent $-\tfrac12$ in the one-sided bound.

We give the reduction in full in this chapter. The proofs of the three
theorems occupy Chapters~4 to~8.

\section{The prime-sum identity and the required saving}\label{ch3:sec-prime-sum}

We begin with the properties of the global data that suffice for the
reduction. In the next section we shall construct the data for
$18480\mid q_0$ and primes $d\equiv q_0/2-1\pmod{q_0}$. For the moment
let $q_0\ge3$ and let $d$ be an odd prime not dividing $q_0$.
Retain the notation of Chapter~2 for $K=\Q(\sqrt{-d})$ and its
quadratic character $\psi_d$. Write
\[
 \Lambda_K(n)=\Lambda(n)(1-\psi_d(n)),\qquad R_q=R_q^{(d)}.
\]
Recall from Chapter~1 that, for $q=1,q_0$ and $y\ge1$,
\begin{equation}\label{ch3:eq-remainder}
 \sum_{\substack{n\le y\\ n\equiv1\pmod q}}
       \Lambda_K(n)\left(\frac1n-\frac1y\right)
   =\frac{\log y}{\varphi(q)}+c_d(q)+R_q(y).
\end{equation}
In particular $c_d(1)=-1-\ell_d$. The distinction between the two
constants will matter when we subtract the main term.

\subsection*{The two scales}

Let $1\le x\le x_1\le a$, with $a=xb$, and put $\cL=\log b$.
Let $\Phi$ be a finite non-empty set of cardinality $f$, with a map
$\operatorname{cls}\colon\Phi\to(\Z/q_0\Z)^\times$ whose fibres all
have the same cardinality. Put
\[
 \Phi_a=\operatorname{cls}^{-1}(1),\qquad
 \emptyset\ne\Phi_b\subseteq\operatorname{cls}^{-1}(-1).
\]
For each positive integer $n$ let $\pi_n\colon\Phi\to\Phi$ carry
$\Phi_a$ bijectively onto the fibre over $-1$ if
$n\equiv1\pmod{q_0}$, and have image of $\Phi_a$ disjoint from that
fibre otherwise. These are the only properties of the Frobenius action
we shall need here. In particular,
\begin{equation}\label{ch3:eq-partner-count}
 f=\varphi(q_0)\#\Phi_a,\qquad
 \#\{\tau\in\Phi_a:\pi_n(\tau)\in\Phi_b\}
   =\mathbf 1_{n\equiv1\pmod{q_0}}\#\Phi_b .
\end{equation}

Give the places the weights
\[
 \kappa(\sigma)=
 \begin{cases}
 b,&\sigma\in\Phi_b,\\
 a/x_1,&\sigma\notin\Phi_b,
 \end{cases}
 \qquad
 \bar w=\frac1f\sum_{\sigma\in\Phi}\log\kappa(\sigma).
\]
Since $b=a/x$, the larger weight gives the shorter range of summation.
For $y\in\R$ and $\sigma\in\Phi$ put
\begin{align}
 \Sfin(y,\sigma)
   &:=\sum_{1\le n\le a}\Lambda_K(n)
                 \pos{\frac yn-\kappa(\pi_n(\sigma))},
                                      \label{ch3:eq-Sfin}\\
 \Smain&:=a\bigl(\log a-\bar w+c_d(1)\bigr),\qquad
 \remd:=\sum_{\tau\in\Phi_a}\bigl(\Sfin(a,\tau)-\Smain\bigr).
                                      \label{ch3:eq-rem}
\end{align}
Here $\Smain$ is the main term predicted by \eqref{ch3:eq-remainder}
with $q=1$ if we replace every weight by the geometric mean
$e^{\bar w}$.

Recall the two-scale identity of Chapter~1,
\begin{equation}\label{ch3:eq-two-scales}
 \frac{\remd}{a}
   =\#\Phi_b\bigl(R_{q_0}(x)-R_{q_0}(x_1)\bigr)
                         +\#\Phi_a\,R_1(x_1).
\end{equation}
Indeed, one can read off the three sums by giving every partner weight
$a/x_1$ first. For each $n\equiv1\pmod{q_0}$ we must then replace
$\#\Phi_b$ of the ramps at $x_1$ by ramps at $x$, by
\eqref{ch3:eq-partner-count}. The constant $c_d(q_0)$ disappears in
the difference. The logarithms cancel on subtracting
$\#\Phi_a\Smain$, since
\[
 \log a-\bar w
   =\log x_1+\frac{\#\Phi_b}{f}\log\frac{x}{x_1}.
\]
This explains both the averaging over all of $\Phi$ in $\bar w$ and
the occurrence of $c_d(1)$ in \eqref{ch3:eq-rem}.

Suppose that $m>0$, $\cL\ge1$ and $\#\Phi_a\le\#\Phi_b\,\cL$.
The inequality we seek is
\begin{equation}\label{ch3:eq-main-required}
                       m\,\remd\le fa\cL^5 .
\end{equation}
On dividing \eqref{ch3:eq-two-scales} by $\#\Phi_b$ and using
$f/\#\Phi_b\le\varphi(q_0)\cL$, we see that it gives
\begin{equation}\label{ch3:eq-saving}
 R_{q_0}(x)\le\frac{\varphi(q_0)\cL^6}{m}
                  +|R_{q_0}(x_1)|+\cL\,|R_1(x_1)|.
\end{equation}
Thus we can afford a loss of a factor $\cL$ in the proportion of the
fibre over $-1$ on which we put the larger weight. We shall use this
freedom in choosing $\Phi_b$.

\subsection*{Characters and weighted means}

There is another way to express the excess of a prime sum over its
main term. Let $H$ be finite abelian, written additively, and in this
paragraph take $\mathcal G=(\Z/2\Z)^2\times H$,
$\chi_1(e_1,e_2,h)=(-1)^{e_1}$, $\Phi=\ker\chi_1$ and $f=\#\Phi$.
Write $p_tg=g+(1,1,t)$ for $t\in H$. At each prime choose
$I_p\le\mathcal G$ and $\sigma_p\in\mathcal G$. Assume
$I_d=\langle(1,0,0)\rangle$, that $I_p\subseteq\Phi$ and
$\sigma_p\in\Phi$ on a finite set $S_0$ of primes excluding $d$,
and that $I_p=0$ elsewhere outside $d$. For
$\psi\in\widehat{\mathcal G}$ let $\psi(p^i)$ be the mean of $\psi$
on $i\sigma_p+I_p$, and put $\psi(n)=0$ off the prime powers. Set
\[
 G_\psi(y)=\sum_{n\le y}\Lambda(n)\psi(n)(y/n-1)
 +y\begin{cases}
  1+\gamma-\log y,&\psi=1,\\
  \ell_\psi,&\psi\ne1,
 \end{cases}
\]
where $\gamma$ is Euler's constant and $\ell_\psi\in\C$ are arbitrary.
For $a>0$ and $w\colon\Phi\to\R_{>0}$ write $w_g=w(p_tg)$ for
$g\notin\Phi$, $B(w)=f^{-1}\sum_\Phi\log w$, and put
\[
 \Delta(a,t,w)=\frac1f\sum_{g\notin\Phi}\sum_\psi
                   \overline{\psi(g)}\,w_gG_\psi(a/w_g).
\]
If $g_i$ is the unique member of $i\sigma_d+I_d$ outside $\Phi$, then
\begin{align*}
 P(a,t,w)&:=2\sum_{\substack{p\notin S_0,\ p\ne d\\\sigma_p\notin\Phi}}
  \log p\sum_{\substack{i\ge1\\i\ {\rm odd}}}
             \pos{\frac a{p^i}-w_{i\sigma_p}}
       +\log d\sum_{i\ge1}\pos{\frac a{d^i}-w_{g_i}}\\
 &=a\bigl(\log a-1-\gamma+\ell_{\chi_1}-B(w)\bigr)+\Delta(a,t,w).
\end{align*}
Indeed, orthogonality gives
$f^{-1}\sum_\psi\overline{\psi(g)}\psi(p^i)
=2\mathbf1_{g\in i\sigma_p+I_p}/\#I_p$. Outside $\Phi$ this gives
the odd powers with multiplicity two and the powers of $d$ with
multiplicity one. All sums truncate at $a/\min w$. Only $1,\chi_1$
survive summation of the correction terms over the coset, with sums
$f,-f$ respectively, and $p_t$ maps the coset bijectively onto $\Phi$.

For a positive weighted mean $\langle X\rangle=\sum_u d_uX_u/\sum_u d_u$
on a finite non-empty set, consider the four real inequalities
\begin{align*}
 S&\le\Gamma+e_1,& \Gamma+L&\le\langle\mu^N+E\rangle+e_2,\\
 \langle\mu^N-h\rangle&\le\mu^C+e_3,&
 \mu^C+\langle h+E\rangle-L&\le M+e_4 .
\end{align*}
Adding gives $S-M\le\sum_{i=1}^4e_i$. In particular, sum the identity
for $P$ over $t\in T\subseteq H$ and $1\le j\le m$ with $a_t>0$ and
weights $w_j$, taking $\ell_{\chi_1}$ real. For $S=\sum_{t,j}P(a_t,t,w_j)$
and $M$ the sum of the displayed main terms, this bounds
$\sum_{t,j}\Real\Delta(a_t,t,w_j)$ by the same four errors.

For the seven-error version put $A=\sum_t a_t$,
$\log\Omega=c_0+\log(\pi/v)-\lambda_1$, $v>0$, and take
$M=\sum_{t,j}a_t(\log a_t-1-c_0+\lambda_1-B(w_j))$.
Keep the first and third inequalities and suppose, for every $u$,
\begin{align*}
 \mu^N_u+E_u-\Gamma-L+e_2&\ge\mu^M_u\ge-e_7,\\
 \mu^C+h_u-L&\le m\sum_t a_t(\log a_t-1-\log\Omega)
                                      -A\log T_u+e_4,\\
 E_u&\le mAg+e_5,\qquad T_u>0,\\
 \log T_u&\ge\sum_j B(w_j)+m\log(v/\pi)+mg-e_6 .
\end{align*}
Averaging the first line costs $e_2+e_7$. In the second, substitute
the last line and add the bound for $E_u$. The terms in $g$ and
$\log(v/\pi)$ cancel, giving the fourth inequality on averaging with
error $e_4+e_5+Ae_6$. Thus $S-M\le\sum_{i=1}^5e_i+Ae_6+e_7$,
also a bound for the sum of the real excesses when $c_0=\gamma$ and
$\lambda_1=\ell_{\chi_1}$.

\subsection*{The determinant comparison}

We shall use a comparison in which the two estimates refer to families
of slightly different sizes. Of $D=n+\tilde n$ independent forms,
$n$ will be short and the remaining $\tilde n$ will complete a basis.
Write $V$ for an upper bound for the logarithm of the Gram determinant
of the short forms and $\delta$ for a bound for their index, also
measured logarithmically. The precise meaning of the index will be
given with the height inequality. It enters twice, once for each
variable of the Hermitian pairing.

Suppose $1\le n\le D\le2n$, $\cE,I\ge0$ and
$\mathcal H+\cE\ge0$. The three estimates we require, with a real
remainder $R$, are
\begin{equation}\label{ch3:eq-determinant-estimates}
 V\le n(\mathcal H-R+\cE),\qquad
 \delta\le DI,\qquad
 D(\mathcal H-3\cE)\le V+2\delta .
\end{equation}
Subtracting the lower bound for $V$ from the upper gives
\[
 nR\le(n-D)(\mathcal H+\cE)+D(4\cE+2I)
                         \le D(4\cE+2I).
\]
The directions missed by the short forms thus contribute with the
favourable sign. Since $D\le2n$ we obtain
\begin{equation}\label{ch3:eq-determinant-saving}
                         R\le8\cE+4I .
\end{equation}
For instance, with $R=\eta(S-M)$, $\eta>0$, in the character
formulation, the sum of the real excesses is at most
$(8\cE+4I)/\eta$. In our application each of the $m$ lifts contributes
the same $\remd$ to $R$.

\subsection*{From integer scales to the half-plane}

For fixed $q_0,d$ as above, write $\mathrm{MI}(q_0,d)$ for the following
assertion. For every $0<\epsilon<1/100$ and every sufficiently large
integer $x$ there are two-scale data as above and a real $m$ satisfying
\begin{equation}\label{ch3:eq-scale-requirements}
 b\ge e,\qquad m\ge\sqrt x,\qquad
 \cL\le2x^\epsilon,\qquad \log x_1\ge x^{\epsilon/12},\qquad
 \#\Phi_a\le\#\Phi_b\,\cL
\end{equation}
and the main inequality \eqref{ch3:eq-main-required}. The threshold
for $x$ may depend on $q_0,d,\epsilon$. In particular there is no
uniformity requirement as $d$ runs through a progression.

\begin{theorem}[Conditional reduction]\label{ch3:thm-conditional-reduction}
Let $8\mid q_0$, $(a_0,q_0)=1$ and $a_0\equiv7\pmod8$. Suppose that
$\mathrm{MI}(q_0,d)$ holds for every prime $d\equiv a_0\pmod{q_0}$.
Then for every $q\mid q_0$ and every Dirichlet character $\chi$ modulo
$q$, $L(s,\chi)$ has no zero in $\Real s>\tfrac12$.
\end{theorem}

\begin{proof}
Fix a prime $d$ in the indicated class. It is odd and does not divide
$q_0$. The decay estimate of Chapter~1 for the two fixed moduli gives
constants $C,c>0$, depending only on $q_0,d$, such that
\[
 |R_q(y)|\le C\exp(-c\sqrt{\log y})
                   \qquad(q=1,q_0,\quad y\ge1).
\]
Here it is essential that the constants in \eqref{ch3:eq-remainder}
are the normalising constants of Chapter~1.

Fix $0<\epsilon<1/100$. For every sufficiently large integer $x$ take
the data supplied by $\mathrm{MI}(q_0,d)$. Since
$\sqrt{\log x_1}\ge x^{\epsilon/24}$, \eqref{ch3:eq-saving} gives
\[
 R_{q_0}(x)\le64\varphi(q_0)x^{-1/2+6\epsilon}
       +(1+2x^\epsilon)C\exp(-c x^{\epsilon/24}).
\]
The second term is smaller than every negative power of $x$. Dividing
by $x^{-1/2+7\epsilon}$, we see that the right hand side divided by
this power tends to zero. Hence there is an integer $X\ge2$ such that
\begin{equation}\label{ch3:eq-integer-saving}
 R_{q_0}(x)\le x^{-1/2+7\epsilon}\qquad(x\in\Z,\ x\ge X).
\end{equation}

Let now $y\ge X+1$ be real and put $x=\lfloor y\rfloor$. Between $x$
and $y$ the integers in \eqref{ch3:eq-remainder} do not change.
Writing
\[
 A_{q_0}(x)=\sum_{\substack{n\le x\\n\equiv1\pmod{q_0}}}\Lambda_K(n),
\]
we have exactly
\[
 R_{q_0}(y)-R_{q_0}(x)
   =\left(\frac1x-\frac1y\right)A_{q_0}(x)
                   -\frac{\log(y/x)}{\varphi(q_0)} .
\]
Since $0\le\Lambda_K(n)\le2\Lambda(n)$, the estimate
$\sum_{n\le x}\Lambda(n)<1.04x$ \cite[Theorem~12]{RS62} bounds the
first term by $2.08/y$. The second is non-positive. As $x\ge y/2$
and $-\tfrac12+7\epsilon<0$, \eqref{ch3:eq-integer-saving} yields
\[
 R_{q_0}(y)\le\sqrt2\,y^{-1/2+7\epsilon}+3y^{-1}
                  \le y^{-1/2+8\epsilon}
\]
for all sufficiently large $y$. Indeed, the two terms are each at
most half the last bound once $y^\epsilon\ge2^{3/2}$ and
$\sqrt y\ge6$.

Put $\beta=\tfrac12+8\epsilon$, so that $\tfrac12<\beta<1$.
We have proved the one-sided hypothesis of the twisted criterion of
Chapter~1 for the set of all primes $d\equiv a_0\pmod{q_0}$, with
a threshold depending on $d$. The zero-density result for the twists
in that chapter supplies its other hypothesis, applied to the reduced
class $a_0$ modulo $q_0$ and the divisor $q_0$ itself. The criterion
therefore excludes zeros in $\Real s>\beta$ for all characters modulo
$q_0$, and hence for all characters modulo a divisor of $q_0$.
Letting $\epsilon$ decrease to zero proves the assertion.
\end{proof}

\begin{corollary}\label{ch3:cor-all-moduli}
Suppose that for every $q\ge1$ there are a multiple $q_0$ of $q$ and
a class $a_0$ as in Theorem~\ref{ch3:thm-conditional-reduction} for
which $\mathrm{MI}(q_0,d)$ holds for every prime in the class.
Then no Dirichlet $L$-function has a zero in $\Real s>\tfrac12$.
\end{corollary}

\begin{proof}
Apply the theorem with $q$ the modulus of the given character.
\end{proof}

We can now specify the errors allowed in the determinant comparison.
Put
\begin{equation}\label{ch3:eq-errors}
 \cE=fa\cL^4,\qquad I=10\log(1+2b^2)\,fa\cL^3 .
\end{equation}
Suppose that for each $\epsilon$ and every sufficiently large integer
$x$ we can meet \eqref{ch3:eq-scale-requirements} with $b\ge e^{128}$
and obtain \eqref{ch3:eq-determinant-estimates} with
$R=m\,\remd$, $1\le n\le D\le2n$ and $\mathcal H+\cE\ge0$.
Since $\log(1+2b^2)\le\log3+2\cL\le3\cL$,
\eqref{ch3:eq-determinant-saving} gives
\[
 m\,\remd\le8\cE+4I\le128fa\cL^4\le fa\cL^5 .
\]
This proves $\mathrm{MI}(q_0,d)$. For each modulus $q$ we may take
$q_0$ divisible by both $q$ and $18480$, and $a_0=q_0/2-1$.
This class is odd, is $-1$ modulo every odd prime dividing $q_0$,
and is $7$ modulo $8$. Thus Theorem~\ref{ch3:thm-conditional-reduction}
and its corollary apply as soon as the comparison is established for
every prime $d$ in this class. We turn to the construction that will
give the two scales and the prescribed action on the places.
\section{The global data and the choice of level}\label{ch3:sec-data}

There are two requirements on the places carrying the larger weight
$b$. They must be sufficiently numerous for the division by
$\#\Phi_b$ in Section~\ref{ch3:sec-prime-sum}, and sufficiently
sparse that a short succession of powers of a small prime cannot
visit three of them. We shall enlarge the cyclotomic field in two
directions. Its $2$-part gives us room to choose the places, and its
$3$-part takes care of the prime $2$ itself.

Fix an integer $q_0$ divisible by $18480=2^4\cdot3\cdot5\cdot7\cdot11$,
a prime $d\equiv q_0/2-1\pmod{q_0}$ and a real number
$0<\epsilon<1/100$. The class $q_0/2-1$ is prime to $q_0$, being
odd and prime to $q_0/2$, and is $7$ modulo $8$. In particular
$d\equiv7\pmod8$ and $d\nmid q_0$. We retain the notation of
Chapter~2 for $K=\Q(\sqrt{-d})$. Throughout this section, sufficiently
large means sufficiently large in terms of $q_0,d,\epsilon$, unless
other parameters are specified.

\begin{definition}[The global data]\label{ch3:def-data}
Let $x\ge3$ be an integer.

\emph{Scales.} Let $m$ be the least power of $2$ at least $\sqrt x$
and $r$ the least power of $3$ at least $x^5$. Put
\[
\begin{aligned}
 t&=5r,& k&=r+1-m,& s_*&=22\log_2m,\\
 l_0&=3^{\lfloor\log_3s_*\rfloor+4},&
 D_{\rm tow}&=3l_0\,2^{s_*},&
 q_1&=q_0D_{\rm tow},\\
 q_2&=(q_0d)^{s_*+6},&
 W&=x^{\epsilon/6},&
 x_1&=\lfloor e^W\rfloor .
\end{aligned}
\]
Let $b$ be the least positive multiple of $q_1x_1$ exceeding
$\exp(x^\epsilon)$, and put $\cL=\log b$ and $a=xb$.

\emph{Fields and places.} Write $\zeta=\zeta_{q_1}=e^{2\pi i/q_1}$,
and put
\[
 E=K(\zeta),\qquad F=E^+,\qquad
 \Phi=\operatorname{Gal}(E/K)=(\Z/q_1\Z)^\times,\qquad
 f=\#\Phi=\varphi(q_1).
\]
Here $\sigma\in\Phi$ sends $\zeta$ to $\zeta^\sigma$. We use the
CM type consisting of the embeddings fixing $K$, so that $\Phi$
also indexes the real places of $F$. Write $\operatorname{cls}_q$
for reduction modulo a divisor $q$ of $q_1$, and put
$\operatorname{cls}=\operatorname{cls}_{q_0}$ and
$\Phi_a=\operatorname{cls}^{-1}(1)$.

\emph{Sparsity.} For a prime $\ell$ write
$q_1^{(\ell)}=q_1/\ell^{v_\ell(q_1)}$. A subset $T$ of $\Phi$ is
\emph{sparse for $P$} if for no prime $\ell\le P$ are there integers
$0<i<j<l_0$, elements $\sigma_0,\sigma_1,\sigma_2\in T$ and signs
$e_1,e_2\in\{1,-1\}$ with
\begin{equation}\label{ch3:eq-sparse}
 \sigma_1/\sigma_0\equiv e_1\ell^i,\qquad
 \sigma_2/\sigma_0\equiv e_2\ell^j
                   \pmod{q_1^{(\ell)}}.
\end{equation}
The three elements need not be distinct.

\emph{Admissibility.} An \emph{admissible tuple} at $(\epsilon,x)$
is a quadruple $(T_b,p_0,p_1,\alpha_0)$ satisfying the following
conditions.
\begin{itemize}
\item $T_b\subseteq\operatorname{cls}^{-1}(-1)$ is sparse for $kt$
and $D_{\rm tow}\le\#T_b\,\cL$.
\item $p_0,p_1$ are distinct primes with
$p_i\equiv1\pmod{q_2^2}$ and $b^{10}\le p_i\le b^{11}$.
\item $\alpha_0\in\cO_K$ and $\alpha_0\bar\alpha_0=p_0p_1$.
\end{itemize}
Given such a tuple, put $\Phi_b=T_b$, $g=p_0p_1$ and
\[
 \kappa(\sigma)=\mathrm{wt}(\sigma)=
 \begin{cases}
 b&\text{if }\sigma\in\Phi_b,\\
 a/x_1&\text{otherwise},
 \end{cases}
 \qquad
 \bar w=\frac1f\sum_{\sigma\in\Phi}\log\kappa(\sigma).
\]
Both weights are positive integers divisible by $q_1$.

\emph{Frobenius partners.} For an integer $n\ge1$ put
\[
 \pi_n(\sigma)=
 \begin{cases}
 [-n]_{q_1}\sigma&\text{if }(n,q_1)=1,\\
 \sigma&\text{otherwise}.
 \end{cases}
\]
We use these maps in \eqref{ch3:eq-Sfin} and \eqref{ch3:eq-rem},
with $\Lambda_K(n)=\Lambda(n)(1-\psi_d(n))$ and the constants
$c_d(q_0),c_d(1)$.

\emph{Level.} Write $\mathrm{rd}_E=|\operatorname{disc}E|^{1/(2f)}$
and put
\begin{equation}\label{ch3:eq-level-target}
 G_E=\log\frac{g\,\mathrm{rd}_E}{2\pi},\qquad
 \Omega_E=e^{\ell_d}\frac{2\pi}{\mathrm{rd}_E},\qquad
 \lambda_N=m\bar w+(m-1)G_E-\tfrac{15}{2}\cL .
\end{equation}
A \emph{level prime} is a prime $N\equiv1\pmod{q_2^2}$ such that
\begin{equation}\label{ch3:eq-level-window}
 \lambda_N<\log N\le\lambda_N+\sqrt{\cL},
 \qquad N=\beta\bar\beta\quad\text{for some }\beta\in\cO_E .
\end{equation}
\end{definition}

The field identification in the definition follows from
$d\nmid q_1$. Indeed $q_1$ and $q_0$ have the same prime divisors,
so $\Q(\zeta)$ is unramified at $d$, whereas $K$ is ramified there.
Thus $[E:K]=\varphi(q_1)$. The compositum $E$ is abelian over $\Q$,
so every embedding commutes with complex conjugation and $F$ is
totally real. Each pair of conjugate embeddings of $E$ contains
exactly one fixing $K$, as asserted.

We collect the estimates on the scales. The last line refers to
any admissible tuple and any level prime, with
$n_{\max}=k+m(t+1)$. For later use we also write
\[
 \cE=fa\cL^4,\qquad I=10\log(1+2b^2)\,fa\cL^3,\qquad
 B_0=\frac{fa\cL^3}{mk}.
\]
\begin{center}
\renewcommand{\arraystretch}{1.2}
\begin{tabular}{@{}ll@{}}
\hline
Parameters & Bounds for sufficiently large $x$\\
\hline
$m,r,k$ & $\sqrt x\le m\le2\sqrt x,\quad x^5\le r\le3x^5,\quad k\ge2$\\
$s_*,l_0$ & $22\le s_*\le32\log x,\quad 27s_*<l_0\le81s_*$\\
$x_1$ & $W-1\le\log x_1\le W,\quad \log x_1\ge x^{\epsilon/12}$\\
$b,\cL$ & $b\ge e^{128},\quad W^6<\cL\le W^6+1\le2x^\epsilon$\\
$x,x_1,b$ & $x^{10^6}\le x_1,\quad x_1^{10^6}\le b,\quad x\le x_1\le a$\\
$\log x_1,\cL$ & $(\log x_1)^6\le\cL,\quad \cL^{100}\le x$\\
$q_2,W$ & $q_2^2\le W^A,\quad (2h_K+2)W\le\cL,\quad W\le\sqrt{\cL}$\\
$q_1,f,n_{\max},gN$ & $q_1,f\le x^{14},\quad n_{\max}\le35x^6,\quad
                         \log(gN)\le x^3$\\
\hline
\end{tabular}
\end{center}
Here $h_K$ is the class number of $K$ and
$A=456\log(q_0d)/\epsilon$. Both $W$ and $\log\cL$ tend to infinity.

Indeed the first two lines follow by rounding to powers of $2$ and
$3$. In particular $2^{s_*}=m^{22}$ and
$q_1\ll_{q_0}x^{11}\log x$. The rounding in the two exponential
scales costs at most one in each logarithm, since
\[
 e^W-1<x_1\le e^W,\qquad
 e^{W^6}<b\le e^{W^6}+q_1e^W .
\]
The remaining comparisons of these scales follow from
$\log x=o(W)$ and $100\epsilon<1$. Also
$2(s_*+6)\log(q_0d)\le76\log(q_0d)\log x=A\log W$.
For the last line use $k+m(t+1)=r+1+5mr$ and, in
\eqref{ch3:eq-level-window}, $\bar w\le\cL$ and
$G_E\le23\cL$, proved below. Thus
$\log(gN)\le22\cL+24m\cL+\sqrt{\cL}\le x^3$.

In particular, for fixed $R,C,D'\ge0$ we may allow any error between
$0$ and $Rfx^C\cL^{D'}$ at a cost of at most
$\tfrac14fa\cL^3$ for sufficiently large $x$. On division by
$fa\cL^3$ the upper bound becomes
$Rx^{C-1}\cL^{D'-3}/b=o(1)$, since $b>\exp(x^\epsilon)$.

\subsection{The Frobenius partners}

For a prime $p\nmid q_1d$ inert in $K$, and $e\ge1$ odd, the
$e$-th power of arithmetic Frobenius sends $\zeta$ to $\zeta^{p^e}$
and $\sqrt{-d}$ to $-\sqrt{-d}$. Its composite with
$\sigma\in\Phi$ is therefore the complex conjugate of the embedding
$-p^e\sigma\in\Phi$. This explains the minus sign in $\pi_{p^e}$.
After returning to our CM type we obtain precisely the partner at
which the weight is read in the inert-prime calculation of
Chapter~2.

\begin{lemma}\label{ch3:lem-frobenius}
The map $\operatorname{cls}$ is onto, with every fibre of size
$D_{\rm tow}$. If $n\equiv1\pmod{q_0}$, then $\pi_n$ maps
$\Phi_a$ bijectively onto $\operatorname{cls}^{-1}(-1)$. Otherwise
its image of $\Phi_a$ misses that fibre. Moreover $\psi_d(p)=1$
for every prime $p\mid q_1$, and hence $\Lambda_K(n)=0$ whenever
$(n,q_1)>1$.
\end{lemma}

\begin{proof}
Every representative of a unit modulo $q_0$ is a unit modulo
$q_1$, and the fibres are cosets of a kernel of order
$\varphi(q_1)/\varphi(q_0)=q_1/q_0$. Multiplication by $-n$ for a
unit $n$ takes the fibre of $1$ onto the fibre of $-n$. For a
non-unit our convention leaves it over $1\ne-1$. Finally
$(2/d)=1$ since $d\equiv7\pmod8$, and for an odd $p\mid q_0$ we
have $d\equiv-1\pmod p$, whence by quadratic reciprocity
\[
 \psi_d(p)=\Bigl(\frac dp\Bigr)(-1)^{(p-1)/2}
          =\Bigl(\frac{-1}p\Bigr)(-1)^{(p-1)/2}=1 .
\]
Only powers of such primes, including $2$, can contribute to
$\Lambda(n)$ when $(n,q_1)>1$.
\end{proof}

Thus the convention at non-units has no effect on $\Sfin$.
For every admissible tuple the partner count
\eqref{ch3:eq-partner-count} holds, and
\[
 f=\varphi(q_0)\#\Phi_a,\qquad
 \#\Phi_a=D_{\rm tow}\le\#\Phi_b\,\cL .
\]
In particular $\Phi_b$ is non-empty. The larger weight $b=a/x$
cuts the ramp at $x$, the other weight at $x_1$. By
\eqref{ch3:eq-two-scales} we therefore have
\begin{equation}\label{ch3:eq-data-remainder}
 \remd=a\Bigl(\#\Phi_b\bigl(R_{q_0}(x)-R_{q_0}(x_1)\bigr)
                         +\#\Phi_a R_1(x_1)\Bigr).
\end{equation}
The identity uses only the class and cardinality of $T_b$. We now
impose sparsity as well.

\subsection{The sparse set of places}

We use Behrend's construction on a sphere, allowing unequal positive
weights in the three-term relation. The room left between successive
digits will also exclude relations modulo the order of a cyclic
group.

\begin{lemma}\label{ch3:lem-behrend}
Let $n,H,A',o$ be positive integers with $(A'H)^n\le o$. There is
a set $S\subseteq\{0,\ldots,o-1\}$ of size at least $H^n/(nH^2)$
such that, for $u,v,w\in S$ and positive integers $\alpha,\alpha'$
with $\alpha+\alpha'\le A'$,
\[
 (\alpha+\alpha')v\equiv\alpha u+\alpha'w\pmod o
             \quad\Longrightarrow\quad u=v=w .
\]
\end{lemma}

\begin{proof}
In $\{0,\ldots,H-1\}^n$ the squared length takes at most
$n(H-1)^2+1\le nH^2$ values. Choose a sphere containing at least
$H^n/(nH^2)$ points and read their coordinates as digits to base
$B=A'H$, taking $S=\{0\}$ if $B=1$. In the indicated relation
every resulting digit on either side is at most $A'(H-1)<B$.
There are no carries, and both sides are less than $B^n\le o$.
The congruence is therefore an equality of integers and hence of
digit vectors. The middle vector is a convex combination with
strictly positive coefficients of two vectors on the same sphere.
Strict convexity of the squared length forces them all to coincide.
\end{proof}

\begin{proposition}[Sparse places]\label{ch3:prop-sparse}
Suppose $4\mid q_0$, $s_*\ge1$, $l_0$ is a power of $3$ and
$q_1=3l_0\,2^{s_*}q_0$. Let $n,H\ge1$ and $P\ge0$ be integers
such that
\begin{equation}\label{ch3:eq-sparse-room}
 (2l_0H)^n\le2^{s_*},\qquad 2l_0(P+1)<2^{s_*}.
\end{equation}
There is a set $T\subseteq\operatorname{cls}^{-1}(-1)$ sparse for
$P$, of cardinality at least $H^n/(nH^2)$.
\end{proposition}

\begin{proof}
Write $q_0=2^v u$ with $u$ odd and $v\ge2$. The class
\[
 z=[1+3l_0q_0]_{q_1}
\]
is a unit, since every prime divisor of $q_1$ divides $3l_0q_0$.
Its image modulo $2^{s_*+v}$ has order exactly $2^{s_*}$.
Indeed, starting with $c_0=3l_0u$ we have
\[
 (1+2^vc_0)^{2^h}=1+2^{v+h}c_h,\qquad
 c_{h+1}=c_h+2^{v+h-1}c_h^2 ,
\]
so all the $c_h$ are odd. The power $2^{s_*}$ gives $1$ modulo
$2^{s_*+v}$ and the preceding power of $2$ does not.

Apply Lemma~\ref{ch3:lem-behrend} with $A'=2l_0$ and $o=2^{s_*}$
and put
\[
                 T=\{-z^e:e\in S\}.
\]
Reduction modulo $2^{s_*+v}$ distinguishes all these elements.
They reduce to $-1$ modulo $q_0$, and $\#T=\#S$ has the required
lower bound.

Suppose that \eqref{ch3:eq-sparse} holds with
$\sigma_h=-z^{u_h}$, $u_h\in S$ for $0\le h\le2$. First let
$\ell=2$. The odd part of $q_1$ is divisible by $3l_0$, modulo
which $z$ is $1$. The first congruence gives $4^i\equiv1\pmod{3l_0}$
on squaring. But if $l_0=3^c$, the order of $4$ modulo $3^{c+1}$
is $3^c$. In fact $v_3(4^{3^h}-1)=h+1$ by induction, since for
$y\equiv1\pmod3$ the factor $y^2+y+1$ is $3$ modulo $9$.
This would give $l_0\mid i$.

Now let $\ell$ be odd. We can reduce both congruences modulo
$2^{s_*+v}$. Raising the first to the power $2j$ and the second
to the power $2i$ eliminates the signs and gives
\[
 z^{2j(u_1-u_0)}=z^{2i(u_2-u_0)}\pmod{2^{s_*+v}}.
\]
By the order just computed,
\[
 2j u_1\equiv2(j-i)u_0+2i u_2\pmod{2^{s_*}} .
\]
The positive coefficients on the right add to $2j\le2l_0$.
The choice of $S$ forces $u_0=u_1=u_2$.

It remains to rule out this coincidence, since repetitions were
allowed in \eqref{ch3:eq-sparse}. We would have
$\ell^{2i}\equiv1\pmod{2^{s_*+1}}$. Write $i=2^h i'$ with $i'$
odd. Removing the odd power from $(\ell^2)^i-1$ leaves its
$2$-adic valuation unchanged, and each squaring adds one, since
$\ell^2\equiv1\pmod8$. Consequently
\[
 s_*+1\le v_2(\ell^{2i}-1)
         =v_2(\ell-1)+v_2(\ell+1)+h .
\]
One of $\ell-1,\ell+1$ has valuation one, and the $2$-part of
the other is at most $\ell+1$. It follows that
$2^{s_*}\le(\ell+1)2^h\le(P+1)i$, contradicting
\eqref{ch3:eq-sparse-room}.
\end{proof}

\begin{corollary}\label{ch3:cor-sparse-scales}
For every sufficiently large integer $x$ there is a set
$T_b\subseteq\operatorname{cls}^{-1}(-1)$ sparse for $kt$ with
$D_{\rm tow}\le\#T_b\,W^6\le\#T_b\,\cL$.
\end{corollary}

\begin{proof}
Take $n=\lceil72/\epsilon\rceil$, fixed as $x$ grows. Since
$x^{11}\le2^{s_*}\le2^{22}x^{11}$, $l_0\ll\log x$ and
$kt\le60x^{10}$, for large $x$ we have
\[
 W\le2^{s_*}\le W^n,\qquad (2l_0)^n\le W,\qquad
 3l_0n2^n\le W^3,\qquad 2l_0(kt+1)<2^{s_*}.
\]
Choose the largest power of $2$ satisfying $H^nW\le2^{s_*}$.
Then $H\le W$, $(2l_0H)^n\le2^{s_*}<2^nH^nW$, and
Proposition~\ref{ch3:prop-sparse} gives a set $T_b$ for which
\[
 D_{\rm tow}<3l_0\,2^nH^nW
 \le\#T_b\,(3l_0n2^n)H^2W\le\#T_b\,W^6 .
\]
\end{proof}

\subsection{The CM field and its different}

We record the properties of $E$ needed for the integral lattices,
the characters and the real normalisations. Write $\mathfrak d_E$
for the different of $E/\Q$.

\begin{lemma}\label{ch3:lem-field-units}
We have $E=F(i)=FK$. The extension $E/F$ is unramified at every
finite place, and every dyadic place of $F$ splits in $E$. There
is a $\tau_0\in\cO_E$ with $\tau_0+\bar\tau_0=1$. The roots of
unity of $E$ form the group $\mu_{q_1}$ generated by $-\zeta$.
For each $y\in\mu_{q_1}$ there is a unit $v\in\cO_E^\times$ with
\[
                  v/\bar v=y,\qquad N_{E/K}v=1 .
\]
\end{lemma}

\begin{proof}
Both $i$ and $\sqrt{-d}$ generate $E$ over $F$ since they are
non-real and $4\mid q_1$. At odd residue characteristic conjugation
cannot belong to inertia, as it moves $i$ by a unit. At $2$ the
polynomial $X^2-X+(d+1)/4$ of $\omega$ has two simple roots
modulo $2$, so $K$ splits over $\Q_2$ and we may extend scalars to
each dyadic completion of $F$. Take $\tau_0=-\zeta_3$. If a root
of order $n$ belongs to $E$, put $l=\operatorname{lcm}(q_1,n)$.
Then $\Q(\zeta_l)\subseteq E$. We cannot have $d\mid l$, since
$[\Q(\zeta_{q_1d}):\Q(\zeta)]=d-1>2$. Thus $\Q(\zeta_l)$ is
unramified at $d$ and cannot equal $E$. It equals $\Q(\zeta)$
by the quadratic degree, and $\varphi(l)=\varphi(q_1)$ forces
$l=q_1$ since $q_1$ is even. Now $1+q_1/2$ is prime to $q_1$,
so $-\zeta$ generates $\mu_{q_1}$. The unit $1-\zeta$ has quotient
by its conjugate $-\zeta$ and norm to $K$ equal to
$\Phi_{q_1}(1)=1$, where $\Phi_q(X)$ denotes the cyclotomic
polynomial. Indeed in $\prod_{l\mid q_1,\,l>1}\Phi_l(1)=q_1$
the prime-power factors alone give $q_1$, and $q_1$ has at least
two prime divisors. Powers of $1-\zeta$ give all the required units.
\end{proof}

The discriminants of $K$ and $\Q(\zeta)$ are coprime. The integral
basis and different formulas for their compositum give
\begin{equation}\label{ch3:eq-field-different}
 \cO_E=\bigoplus_{\substack{0\le h\le1\\0\le j<f}}
                  \Z\omega^h\zeta^j,\qquad
 \mathfrak d_E=\sqrt{-d}\,\Phi_{q_1}'(\zeta)\cO_E,\qquad
 q_1d\,\cO_E\subseteq\mathfrak d_E
\end{equation}
by \cite[Chapter~2]{Washington97} and
\cite[Chapters~I and III]{Neukirch99}. Indeed the two differents
multiply, and differentiating $X^{q_1}-1$ at $\zeta$ shows that
$\Phi_{q_1}'(\zeta)$ divides $q_1$ in $\cO_E$. Taking ideal norms
in the inclusion gives $1\le\mathrm{rd}_E\le q_1d$.

\begin{lemma}\label{ch3:lem-field-bounds}
The different has a generator $\delta$ with $\bar\delta=-\delta$.
For sufficiently large $x$, every embedding $\phi$ of $E$ and every
integer $b^{20}\le M\le b^{22}$ satisfy
\[
 1\le|\phi(\delta)|\le b,\qquad
 \frac{M\phi(\delta)}{2\pi i}\in\R,\qquad
 1\le\left|\frac{M\phi(\delta)}{2\pi i}\right|\le b^{23}.
\]
Also $(200fk\,\mathrm{rd}_E)^{1000}\le b$ and $2f\le b$.
For any CM type $\Phi_E$ the lattice $M\Phi_E(\cO_E)$ in $\C^f$
has a Borel fundamental domain all of whose coordinates have
modulus at most $b^{26}$. Every prime congruent to $1$ modulo
$q_2^2$ splits completely in $E$.
\end{lemma}

\begin{proof}
Reciprocity of $\Phi_{q_1}(X)$ gives
$\Phi_{q_1}'(\zeta^{-1})=-\zeta^{2-f}\Phi_{q_1}'(\zeta)$.
Thus we may take
$\delta=i\sqrt{-d}\,\zeta^{1-f/2}\Phi_{q_1}'(\zeta)$ in
\eqref{ch3:eq-field-different}. Put $Q_*= \prod_{p\mid q_0}p$
and $h=q_1/Q_*$. Comparing the orders of the roots gives
$\Phi_{q_1}(X)=\Phi_{Q_*}(X^h)$, so $|\phi(\delta)|$ is $h$ times
one of the finitely many positive numbers
$\sqrt d\,|\Phi_{Q_*}'(u)|$ for $u$ primitive of order $Q_*$.
Now $h\to\infty$ and $q_1,f,k,\mathrm{rd}_E$ grow at most
polynomially in $x$, giving all the numerical bounds. The half-open
parallelotope on the basis $M\Phi_E(\omega^h\zeta^j)$ of
\eqref{ch3:eq-field-different}, with coefficients in
$[-1/2,1/2)$, has coordinate bound $Mf(1+|\omega|)/2\le b^{26}$.
Finally $3l_0\,2^{s_*}\mid6^{s_*+5}$, so $q_1d\mid q_2$.
A prime $p\equiv1\pmod{q_2^2}$ splits in $\Q(\zeta)$, and
$(-d/p)=(p/d)=1$ gives splitting in $K$ as well.
\end{proof}

\subsection{The auxiliary primes}

We shall use the following consequence of the Siegel--Walfisz
theorem. For each $A\ge1$ there is a $W_A\ge2$ such that, whenever
$U'\ge W'\ge W_A$ and $1\le Q\le(U')^A$, there is a prime $p$ with
\begin{equation}\label{ch3:eq-prime-window}
             p\equiv1\pmod Q,\qquad U'<\log p\le U'+W'.
\end{equation}
Indeed the uniform estimate of Siegel--Walfisz
\cite{Wal36}
at $e^{U'+W'}$ and $e^{U'}$ gives for the sum of $\Lambda$ in
this interval and class
\[
 \frac{e^{U'+W'}-e^{U'}}{\varphi(Q)}
       +O_A\bigl(e^{U'+W'}e^{-c_A\sqrt{U'}}\bigr)
\]
with $c_A>0$. The prime powers of exponent at least two contribute
$O(e^{(U'+W')/2}(U'+W')^2)$, by counting the possible bases for
each exponent. Both errors are smaller than half the main term
for sufficiently large $W_A$, since $\varphi(Q)\le(U')^A$.

\begin{lemma}\label{ch3:lem-auxiliary-primes}
Suppose $W\ge W_A$, $(2h_K+2)W\le\cL$ and
$4d\mid Q$ with $Q\le W^A$. There are distinct primes
$p_0,p_1\equiv1\pmod Q$ in $[b^{10},b^{11}]$ and an
$\alpha_0\in\cO_K$ with $\alpha_0\bar\alpha_0=p_0p_1$.
If also $\sqrt{\cL}\ge W$, then for any $\lambda\ge\sqrt{\cL}$
there is a prime $N\equiv1\pmod Q$ with
$\lambda<\log N\le\lambda+\sqrt{\cL}$. Every such prime is
$\beta\bar\beta$ for some $\beta\in\Z[i]$.
\end{lemma}

\begin{proof}
Apply \eqref{ch3:eq-prime-window} with $W'=W$ and
$U'=10\cL+2jW$ for $0\le j\le h_K$. These disjoint windows lie
in $[10\cL,11\cL]$. Each prime obtained splits in $K$ by
reciprocity, since it is $1$ modulo $4d$. Choose one prime ideal
above each. Two have the same ideal class, so the product of one
with the conjugate of the other is principal. A generator
$\alpha_0$ has norm the product of the two distinct rational
primes. For $N$ use \eqref{ch3:eq-prime-window} with $U'=\lambda$
and $W'=\sqrt{\cL}$. Since $N\equiv1\pmod4$, it is a sum of two
squares, giving $\beta\in\Z[i]$.
\end{proof}

Taking $Q=q_2^2$ and $A$ as in the table, we may combine
Lemma~\ref{ch3:lem-auxiliary-primes} with
Corollary~\ref{ch3:cor-sparse-scales}. Thus an admissible tuple
exists for every sufficiently large integer $x$. The scales satisfy
\eqref{ch3:eq-scale-requirements}, and the reduction of
Section~\ref{ch3:sec-prime-sum} applies once we establish
\eqref{ch3:eq-main-required} for every $0<\epsilon<1/100$, every
sufficiently large integer $x$ and every admissible tuple at
$(\epsilon,x)$. We shall keep this universal quantifier over tuples
throughout.

\subsection{The contribution of the level}

The archimedean size assigned to a jet of order $j$ is
\[
 \Sinf(j)=\log(j!)-j\log(\Omega_E/g)
         =\log(j!)+j(G_E-\ell_d)\qquad(j\ge0).
\]
At each step of the chain there are $k$ jets of order
$\kappa(\sigma)$ at each $\sigma$, besides the jets of order $a$
at the places of $\Phi_a$. Accordingly put
\begin{equation}\label{ch3:eq-direction-cost}
 U=\sum_{\sigma\in\Phi}
       \bigl(\Sinf(\kappa(\sigma))-\Sfin(\kappa(\sigma),\sigma)\bigr),
 \qquad \mathcal H=mkU .
\end{equation}
We leave $\mathcal H$ intact, since it will occur in both
determinant estimates. The quantity that enters the upper estimate
per row is
\begin{equation}\label{ch3:eq-h0}
 h_0=m\sum_{\tau\in\Phi_a}\bigl(\Sinf(a)-\Sfin(a,\tau)\bigr)
                +\mathcal H-\#\Phi_a\,a\log N .
\end{equation}
The level contributes only once, whereas the excess of jet size
over divisibility occurs $m$ times. This accounts for the factor
$m$ in the choice of $\lambda_N$.

\begin{proposition}\label{ch3:prop-level}
If $\log N\ge\lambda_N$, then
\begin{equation}\label{ch3:eq-level-excess}
 h_0\le\mathcal H-m\remd+
 \#\Phi_a\Bigl(m(1+\tfrac12\log a)
                    +a(G_E+\tfrac{15}{2}\cL)\Bigr).
\end{equation}
If further $G_E\le23\cL$, $\cL\ge6$ and
$m(1+\tfrac12\log a)\le a\cL$, then
\begin{equation}\label{ch3:eq-h0-bound}
             h_0\le\mathcal H-m\remd+fa\cL^3 .
\end{equation}
These comparisons hold for any real $U$ in
\eqref{ch3:eq-h0}, with $\mathcal H=mkU$.
\end{proposition}

\begin{proof}
First, for every integer $j\ge1$ we have
\begin{equation}\label{ch3:eq-stirling-upper}
             \log(j!)\le j\log j-j+1+\tfrac12\log j .
\end{equation}
Indeed on each unit interval $[i-1,i]$ with $2\le i\le j$ the
graph of $\log$ lies above its chord. Summing the integrals of
the chords gives
$\log(j!)-\tfrac12\log j\le\int_1^j\log u\,du$, including equality
for $j=1$.

Recall that $c_d(1)=-1-\ell_d$, so that
$\Smain=a(\log a-\bar w-1-\ell_d)$. Thus the same $\ell_d$
occurs in the archimedean normalisation and in the prime sum.
Subtracting gives the exact expression
\[
 \Sinf(a)-\Smain
   =\log(a!)-a\log a+a+a(\bar w+G_E).
\]
On the other hand, by \eqref{ch3:eq-rem},
\[
 h_0=\mathcal H-m\remd+
        \#\Phi_a\bigl(m(\Sinf(a)-\Smain)-a\log N\bigr).
\]
Writing $\Delta_N=\log N-\lambda_N$ and substituting
\eqref{ch3:eq-level-target}, the expression in parentheses becomes
\begin{align*}
 &m\bigl(\log(a!)-a\log a+a\bigr)
       +ma(\bar w+G_E)-a\lambda_N-a\Delta_N\\
 &\hspace{12mm}=
 m\bigl(\log(a!)-a\log a+a\bigr)
       +a\bigl(G_E+\tfrac{15}{2}\cL-\Delta_N\bigr).
\end{align*}
In particular the mean weight has disappeared and just one copy
of $aG_E$ remains. Since $\Delta_N\ge0$,
\eqref{ch3:eq-stirling-upper} proves \eqref{ch3:eq-level-excess}.
Under the additional hypotheses the bracket in
\eqref{ch3:eq-level-excess} is at most
$(1+23+15/2)a\cL\le a\cL^3$. Now $\#\Phi_a\le f$ gives
\eqref{ch3:eq-h0-bound}.
\end{proof}

For an admissible tuple we have $1\le\mathrm{rd}_E\le q_1d$ by
\eqref{ch3:eq-field-different} and $b^{20}\le g\le b^{22}$.
Since $\log(q_1d)=O_{q_0,d}(\log x)=o(\cL)$, it follows that
\[
                  20\cL-2\le G_E\le23\cL .
\]
Also $\cL\ge6$ and $m(1+\tfrac12\log a)\le a\cL$ for large $x$,
by $m\le2\sqrt x$ and $a=xb$. To check the lower end of the
window, even the smaller weight has logarithm
$\cL+\log x-\log x_1\ge\cL-W$. Hence
\[
 \lambda_N\ge m(\cL-W)+(m-1)(20\cL-2)-\tfrac{15}{2}\cL
                  \ge\sqrt{\cL}
\]
for large $x$. Lemma~\ref{ch3:lem-auxiliary-primes} with
$Q=q_2^2$ now supplies a level prime, since $\Z[i]\subset\cO_E$.
The bounds are uniform over the admissible tuples, and
\eqref{ch3:eq-h0-bound} holds for every prime in the prescribed
window.

All three primes $p_0,p_1,N$ split completely in $E$. Above each
$p_i$ the primes dividing $\alpha_0$ select one member of each
conjugate pair, and above $N$ the primes dividing $\beta$ do the
same. Indeed the valuation of the product with the conjugate is
one at every prime in question. We use the half selected by
$\alpha_0$ for the marks in the next section.

Finally, the upper estimate of Theorem~A will have exponent
$h_0+\cE-fa\cL^3$. The calculation just made gives
\[
             h_0+\cE-fa\cL^3\le\mathcal H-m\remd+\cE .
\]
Thus the contribution of the jets of order $a$ that survives in
the upper bound is the negative of the prime-sum remainder, once
for each lift of the chain.
\section{Hermitian lattices and the initial forms}\label{ch3:sec-lattices}

The initial forms for Theorem~A live on a definite unitary group of
rank $k$. We shall construct a spanning set of them, integral at every
finite place and short at every complex embedding. The same choice
of short vectors in a Hermitian lattice will serve both to construct
the forms and to count the classes on which they are supported.

\subsection{Places, lattices and measures}

Fix an admissible tuple and a level prime as in
Definition~\ref{ch3:def-data}, and choose $\beta$ with
$\beta\bar\beta=N$. Write
\[
 S=\{w:w\mid\alpha_0\},\qquad S_N=\{w:w\mid\beta\}
\]
for sets of finite places of $E$. The places in $S$ are the
\emph{marks}. By Lemma~\ref{ch3:lem-field-bounds} the three primes
$p_0,p_1,N$ split completely in $E$, and for large $x$ we have
$N>b^{11}$ by \eqref{ch3:eq-level-window} and $G_E\ge20\cL-2$.
The valuations of $\alpha_0$ at a conjugate pair over $g$ sum to
one, as do those of $\beta$ at a pair over $N$. Thus $S$ consists
of $f$ places over each $p_i$, and $S_N$ of $f$ places over $N$,
in each case one from every conjugate pair. All have degree one.
At these split places we use the indicated half as the first
component throughout.

Write $A_v=E\otimes_F F_v$ and $R_v=\cO_E\otimes_{\cO_F}\cO_v$
at a finite place $v$ of $F$. By Lemma~\ref{ch3:lem-field-units},
$A_v$ is either split or an unramified quadratic field, and all
dyadic places are split. Hermitian products are conjugate-linear
in the first variable, and $B^*=\bar B^{\mathsf T}$. The dual of
a lattice $L$ in a Hermitian space $H$ over $A_v$ is
\[
 L^\#=\{y\in H:\langle y,L\rangle\subset R_v\}.
\]
We call $L$ unimodular if $L=L^\#$. At a split place the two
components of $H$ are in perfect duality. In dual bases the form
and the isometries are
\begin{equation}\label{ch3:eq-split-coordinates}
 \langle y,z\rangle=(y_-^{\mathsf T}z_+,y_+^{\mathsf T}z_-),
 \qquad B\longmapsto(B,B^{-\mathsf T}).
\end{equation}
In particular a mark $w$ identifies $\Un(H)(F_v)$ with
$\GL_{\dim H}(E_w)$.

The local theory in the field case is classical, as in
R.~Jacobowitz, \emph{Hermitian forms over local fields},
Amer.\ J. Math.\ \textbf{84} (1962), 441--465
\cite{Jac62}.
We record the integral version, including the change of frame
needed when a rational hyperbolic basis is prescribed.

\begin{lemma}\label{ch3:lem-local-lattices}
Every unimodular lattice has an orthonormal basis. Such a lattice
exists in every split space, and in the unramified field case
precisely when the determinant of the form has even valuation.

Let $L$ be unimodular, $K_L$ its stabiliser and $X$ a free totally
isotropic subspace of rank $s$. Then
\[
 L=((X\cap L)\oplus M')\perp M_0
\]
with the first two summands in hyperbolic duality and $M_0$
unimodular. For $P_X$ the stabiliser of $X$ we have
$\Un(H)=P_XK_L$. The group $K_L$ is transitive on integral
orthonormal frames of each length.

More precisely, prescribe a decomposition $H=X\oplus H_0\oplus X'$
with dual bases $e_i,f_i$ of the two isotropic spaces and
$H_0=(X\oplus X')^\perp$. Given any unimodular lattice $L_0$ in
$H_0$, an element
\[
 n_0\diag(B,\alpha,(B^*)^{-1}),\qquad
 n_0\in\operatorname{rad}_u P_X,\quad B\in\GL_s(A_v),\quad
 \alpha\in\Un(H_0),
\]
carries the spans of the $e_i$, the lattice $L_0$ and the span of
the $f_i$ onto $X\cap L,M_0,M'$, respectively.
\end{lemma}

\begin{proof}
In the split case unimodularity says exactly that the two lattices
are dual. Take dual bases, adapting the first to the saturated flag
$X_+\cap L_+\subset X_-^\perp\cap L_+$ for the splitting assertion.
This works also above $2$. In the field case the norm on units is
onto by the residue norm and Hensel's lemma. Nondegeneracy of the
residue trace pairing, applied to the cross terms in the norm of
$au+z$, gives a vector of unit norm in every nonzero unimodular
lattice. Normalise it and split it off inductively. A change of
basis alters the determinant valuation by an even integer.
Conversely, diagonalise and scale the diagonal entries to valuations
zero and one. The latter occur in pairs, each giving a hyperbolic
plane since the negative ratio of its entries is a unit norm.
For the integral splitting take a primitive basis vector $u$ of
$X\cap L$, which is saturated, choose $z\in L$ with
$\langle u,z\rangle=1$, and replace $z$ by
$z-\frac12\langle z,z\rangle u$. Split off this plane and continue
in its orthogonal complement. Matching the resulting bases gives
transitivity on isotropic subspaces, hence $\Un(H)=P_XK_L$, and
matching orthonormal complements gives the frame assertion.
The isometry from the prescribed decomposition to the integral
one preserves $X$. Its actions on $X,X^\perp/X,H/X^\perp$ give
the three displayed diagonal blocks, leaving an element of the
unipotent radical.
\end{proof}

In particular, at good places one may split off successive primitive
isotropic vectors in the order of a flag and match the resulting
hyperbolic bases. Thus $K_L$ is transitive on isotropic flags of
given dimensions, and also on vectors of any given unit norm by
splitting off their lines.

In signed orthogonal coordinates of norms $\pm1$ the standard
lattice is the integral span of the basis. We specify also the
lattice in the coordinates used for the initial indefinite space
$W^{(0)}$. Take $m/2-1$ hyperbolic pairs $e_i,e_i^*$ and an
orthogonal complement with basis $x_1,\ldots,x_k,z_N$ of norms
$1,\ldots,1,-N$. This has the required signed description since
$N=\beta\bar\beta$. Away from $N$ take the integral span. Above
$N$ retain the hyperbolic pairs and take on the complement, in
the order selected by $S_N$,
\begin{equation}\label{ch3:eq-level-lattice}
 \begin{aligned}
 L_+&=\sum_{i=1}^k\cO_vx_i+\cO_vz_N
                      +\cO_vN^{-1}(x_1+z_N),\\
 L_-&=\cO_v(x_1+N^{-1}z_N)+\sum_{i=2}^k\cO_vx_i+\cO_vz_N .
 \end{aligned}
\end{equation}
Indeed a vector $\sum y_ix_i+zz_N$ pairs integrally with $L_+$
exactly when $y_i,Nz$ and $N^{-1}y_1-z$ are integral. This gives
$L_-$ and proves self-duality. Lemma~\ref{ch3:lem-local-lattices}
therefore permits passage from the signed lattice to this one by
a finite adelic isometry equal to one almost everywhere.

We give the stabiliser of the standard lattice mass one on each
finite local unitary group, and use probability Haar measure on
compact real groups. At the marks, reduction of the stabiliser in
rank $u$ gives $\prod_{w\in S}\GL_u(k_w)$, where
$k_w=\cO_E/w$, by \eqref{ch3:eq-split-coordinates}.

\subsection{Neighbours and integral representatives}

We shall need two ways of changing a lattice. The first measures
the distance to the standard lattice by a finite index.

\begin{lemma}[Neighbours]\label{ch3:lem-neighbours}
Put $R=R_v$, $L=R^u$ with the standard form and
$i(M)=[M:M\cap L]$ for a self-dual lattice $M$. If $M\ne L$,
there are a maximal ideal $\mathfrak p$ of $R$ and $y\in M\setminus L$
with $\mathfrak p y\subset L$. For any such $y$ put
\[
 L_y^0=\{z\in L:\langle y,z\rangle\in R\},\qquad
 L_y=L_y^0+Ry .
\]
Then $L/L_y^0\simeq R/\bar{\mathfrak p}$, and $L_y$ is self-dual
and distinct from $L$. There is an isometry $h$ taking $L_y$
onto $L$, and every such $h$ satisfies
\[
                  i(hM)\le i(M)/\#(R/\mathfrak p).
\]
In particular this step applies to each nontrivial coset of the
lattice stabiliser, with $M$ the image of $L$.
\end{lemma}

\begin{proof}
Inclusion between self-dual lattices implies equality by dualising.
Take a vector of $M$ outside $L$, first projecting to an offending
component in the split case, and multiply by the uniformiser until
one further multiplication would put it in $L$. The pairing with
$y$ modulo $R$ maps $L$ nontrivially onto the simple module
$\bar{\mathfrak p}^{-1}/R$, with kernel $L_y^0$. The lattice $L_y$
is integral since $\langle y,y\rangle\in R$. For $z\in L_y^\#$
we have $\mathfrak p z\subset L$ since
$\bar{\mathfrak p}L\subset L_y^0$. Its pairing modulo $R$ on $L$
thus factors through the same simple quotient, so is a scalar
multiple of that of $y$. Subtracting the conjugate multiple of $y$
leaves a vector of $L$ pairing integrally with $y$, hence in $L_y^0$.
This proves self-duality and gives $h$ by
Lemma~\ref{ch3:lem-local-lattices}. Finally $M\cap L_y$ contains
$(M\cap L)+Ry$, whose quotient by $M\cap L$ is $R/\mathfrak p$.
Taking indices gives the assertion.
\end{proof}

Write $\Un_u$ for the group of the standard definite form on $E^u$,
and put
\[
 \Gamma_u=\Un_u(F),\qquad H_{u,f}=\Un_u(\mathbb A_{F,f}),\qquad
 K_u=H_{u,f}\cap\GL_u(\widehat{\cO}_E),\qquad
 \widehat{\cO}_E=\prod_{w<\infty}\cO_{E_w}.
\]
Thus $\Gamma_u$ consists of the matrices over $E$ with $B^*B=1$.

\begin{lemma}\label{ch3:lem-unitary-approximation}
For each rational prime $\ell$, $\Gamma_u$ is dense in
$\prod_{v\mid\ell}\Un_u(F_v)$. In particular any point of this
product can be moved into any open subgroup by left multiplication
by an element of $\Gamma_u$.
\end{lemma}

\begin{proof}
For a local point $h$ choose
$\lambda=(a'+\sqrt{-d})/(a'-\sqrt{-d})$, $a'\in\Q$, such that
$1+\lambda^{-1}h$ is invertible in every factor. Only finitely
many of these distinct scalars are excluded by the characteristic
polynomials. The involution $B\mapsto(1-B)(1+B)^{-1}$ interchanges
the open sets where it is defined in the unitary group and the
skew-Hermitian matrices, by taking adjoints. The latter matrices
are defined by rational linear equations. Approximate the transform
of $\lambda^{-1}h$ in a rational basis over $\Q_\ell$, transform
back and multiply by $\lambda$. For an open subgroup $J$ apply
density to $Jh^{-1}$.
\end{proof}

\subsection{Counting the definite classes}

For this count $E$ may be any CM field of degree $2f$, with CM
type $\Phi$. Let $M\ge1$ be a rational integer in the different
$\mathfrak D_E$. We use Euclidean transference in the weak form
$\lambda_1(P)\mu(P^*)\le2s$ for a lattice of real dimension $s$,
where $\mu$ is the covering radius and $P^*$ the Euclidean dual,
by W.~Banaszczyk, \emph{New bounds in some transference theorems
in the geometry of numbers}, Math.\ Ann.\ \textbf{296} (1993),
625--635 \cite{Ban93}.

\begin{lemma}\label{ch3:lem-short-bases}
Every $y\in\mathbb A_{E,f}$ is congruent modulo $\widehat{\cO}_E$
to a $z\in E$ with $|\sigma(z)|\le(2f)^2M$ for all $\sigma\in\Phi$.
For $h\in H_{u,f}$, $u\ge1$, there is a $Y\in\GL_u(E)$ such that
\begin{equation}\label{ch3:eq-short-basis}
 h^{-1}Y\in\Mat_u(\widehat{\cO}_E),\qquad
 |\sigma(Y_{ij})|\le c:=6M(fu)^2\quad(\sigma\in\Phi).
\end{equation}
\end{lemma}

\begin{proof}
Embed $L_h=E^u\cap h\widehat{\cO}_E^u$ in $\C^{fu}$ by $\Phi$.
The Euclidean pairing is half the trace of the Hermitian product,
so the dual has finite completions $2h\mathfrak D_E^{-1}
\widehat{\cO}_E^u$ and $L_h^*\subset(2/M)L_h$. For $0\ne z\in L_h$
the totally positive integer $\langle z,z\rangle$ has norm at least
one, whence $\|z\|^2\ge f$ by the arithmetic-geometric mean.
Apply transference to $(M/2)L_h^*\subset L_h$ in dimension $s=2fu$.
It gives $\mu((2/M)L_h)\le2s\le s^2$. The vectors of this last
lattice of length at most $3s^2$ span the real space, since otherwise
a vector of length $2s^2$ perpendicular to their span could not be
approximated within $s^2$. Scaling back and choosing an $E$-basis
among them gives \eqref{ch3:eq-short-basis}. For the first assertion
clear denominators and use the Chinese remainder theorem to obtain
one representative $z_0\in E$. The same covering estimate for
$\cO_E$ approximates $-z_0/M$ by $2z_1/M$, $z_1\in\cO_E$, within
$(2f)^2$. Take $z=z_0+2z_1$.
\end{proof}

The columns of $Y$ need only be a basis over $E$. Their Gram
matrix alone would lose the information about the lattice containing
their integral span. A second integral matrix recovers it.

\begin{proposition}\label{ch3:prop-class-count}
With $c=6M(fu)^2$ the maximal-level class set satisfies
\[
 \#\bigl(\Gamma_u\backslash H_{u,f}/K_u\bigr)
                         \le(1+2c^3)^{4fu^2}.
\]
\end{proposition}

\begin{proof}
For each class choose $h$ and $Y$ as in
Lemma~\ref{ch3:lem-short-bases}, and put $A=h^{-1}Y$. Apply the
first assertion of the lemma entrywise to $A^{-1}$ to obtain
$X\in\Mat_u(E)$ with
\[
 A^{-1}-X\in\Mat_u(\widehat{\cO}_E),\qquad
 |\sigma(X_{ij})|\le B:=4f^2M .
\]
Attach to the class the pair
\[
                 P=Y^*Y,\qquad Q=PX .
\]
Both matrices are integral. Indeed $P=A^*A$ at the finite places,
and $AX=1-A(A^{-1}-X)$ is integral there, so $Q=A^*(AX)$ is
integral there too. Their entries belong to $E$, hence to $\cO_E$.
For every $\sigma\in\Phi$ we have
\[
 |\sigma(P_{ij})|\le uc^2\le c^3,\qquad
 |\sigma(Q_{ij})|\le u^2c^2B\le c^3,
\]
since $u^2B\le c$.

Suppose two classes give the same pair, and distinguish the second
choice by primes. Invertibility of $P$ gives $X=X'$. Equality of
the Gram matrices shows that $\gamma=Y(Y')^{-1}$ belongs to
$\Gamma_u$. Now
\[
 h=\gamma h'k',\qquad
 k'=A'A^{-1}=A'(A^{-1}-X)+A'X .
\]
The first summand is integral, and so is the second since
$A'X=1-A'((A')^{-1}-X)$. The identity for $h$ makes $k'$ unitary,
so its inverse $(k')^*$ is integral as well. Thus $k'\in K_u$,
proving injectivity.

Distinct algebraic integers are separated by at least one in the
maximum norm on $\C^f$, since the absolute norm of their difference
is a positive integer. Packing disjoint open balls of radius $1/2$
in the ball of radius $c^3+1/2$ bounds the number of possible
entries by $(1+2c^3)^{2f}$. Taking the product over the $2u^2$
entries proves the claim.
\end{proof}

Let $K_u(G_0)$ denote the principal congruence subgroup of integral
level $G_0\ge1$. For $K_u(G_0)\subset J\subset K_u$ each fibre
over a maximal-level class has size at most $[K_u:J]$, bounded by
the number $G_0^{2fu^2}$ of matrices modulo $G_0$. Thus
\begin{equation}\label{ch3:eq-class-count}
 \log\#(\Gamma_u\backslash H_{u,f}/J)
 \le4fu^2\log(1+2c^3)+2fu^2\log G_0 .
\end{equation}
In our field we may take $M=q_1d$ by
\eqref{ch3:eq-field-different}. Put $n_{\max}=k+m(t+1)$.
For $G_0=gN$ and $u\le2n_{\max}$ the right side of
\eqref{ch3:eq-class-count} is at most $x^{30}$ for large $x$.
Indeed $f\le q_1\ll x^{11}\log x$, $n_{\max}\ll x^{11/2}$ and
$\log(gN)\ll\sqrt{x}\cL$ by \eqref{ch3:eq-level-window}.

\subsection{The ramified source forms}

For a definite group, a compact open level $J$, a unitary character
$\nu$ of $J$ and a unitary real type $(\tau,V_\tau)$, write
$\operatorname{Alg}^{\nu}(J,\tau)$ for the maps on the finite
adelic group satisfying
\[
 A(\gamma hu)=\nu(u)\tau(\gamma)A(h)
 \qquad(\gamma\ \text{rational},\ u\in J).
\]
With $h$ running through double-class representatives and
$\Gamma_h$ the rational stabiliser of $hJ$, the algebraic inner
product is
\begin{equation}\label{ch3:eq-algebraic-norm}
 \langle A,A'\rangle
   =\sum_h\frac{\langle A(h),A'(h)\rangle}{\#\Gamma_h}.
\end{equation}
The stabilisers are finite by discreteness of the rational group
and compactness at infinity. In our convention the scalar
coefficient linear in $A$ is $\langle\tau(c)e,A(h)\rangle$ at
the real argument $c$ and a fixed vector $e$. Thus a coefficient
written with $A(h)$ first for a product linear in its first variable
has its arguments reversed here.

Take $X_0=E^k$ with its standard form and put
\[
 \begin{aligned}
 K_{\rm ch}&=\{u\in K_k:u_w\equiv1\bmod w\ (w\in S)\},\\
 J_X&=\{u\in K_{\rm ch}:e_k^{\mathsf T}u_w\equiv e_k^{\mathsf T}
                                      \bmod w\ (w\in S_N)\}.
 \end{aligned}
\]
Here $e_k$ is the last coordinate vector. Both levels contain
$K_k(gN)$. In fact every subgroup $J\subset K_{\rm ch}$ has
trivial rational stabilisers. For $\gamma\in\Gamma_k\cap hJh^{-1}$
the characteristic polynomial is integral at every finite place
and every conjugate of each eigenvalue has modulus one. The
eigenvalues are roots of unity, since their powers have bounded
degree and bounded integral characteristic polynomials. At a mark
over $p_i$ they reduce to one, so their orders are powers of $p_i$
by injectivity of reduction on roots of order prime to $p_i$.
Using both primes gives order one, and $\gamma$ is diagonalisable
at infinity.

The coefficient space $V_0$ has coordinates indexed by
\[
 I_0=\{\alpha\in\Z_{\ge0}^{\Phi_a\times\{1,\ldots,k\}}:
                       \textstyle\sum_j\alpha(\tau,j)=a
                       \ \text{for every }\tau\in\Phi_a\}.
\]
Its Gram matrix $G_{X,0}$ is diagonal with entries
$\prod_{\tau\in\Phi_a}a!/\prod_{\tau,j}\alpha(\tau,j)!$.
Indeed the basis vector $e_\alpha$ is the sum of all elementary
tensors of multiplicities $\alpha$ in
$\bigotimes_{\tau\in\Phi_a}(\C^k)^{\otimes a}$. For a family
$B=(B_\tau)$ define $S_0(B)$ by
\[
 \operatorname{ev}(z)_\alpha=\prod_\tau z_\tau^{\alpha(\tau)},
 \qquad S_0(B)\operatorname{ev}(z)=\operatorname{ev}(Bz).
\]
Expansion gives integral polynomial entries and
$S_0(BC)=S_0(B)S_0(C)$. In the tensor description it is the
restriction of $\bigotimes_\tau B_\tau^{\otimes a}$. Put
\[
 \tau_0'(\gamma)=S_0((\tau(\bar\gamma))_{\tau\in\Phi_a}),
 \qquad \mathcal S_0=\operatorname{Alg}^{1}(J_X,\tau_0').
\]

For $\iota=(\ell,i)$, $|\ell|_\iota=\ell^{-1}$, let
$v_{\iota,\tau}$ be the place induced by $z\mapsto i(\tau(\bar z))$
and $\psi_{\iota,\tau}$ the extension of this map to the completion
in $\C_\ell$. Write $B_\iota(h)$ for the family
$(\psi_{\iota,\tau}(h_{v_{\iota,\tau}}))_{\tau\in\Phi_a}$.
An algebraic-valued form $\varphi$ is $\iota$-integral if
\begin{equation}\label{ch3:eq-source-gauge}
 \big\|S_0(B_\iota(h^{-1}))\,i(\varphi(h))\big\|_{\max,\ell}
                       \le1\qquad(h\in H_{k,f}).
\end{equation}
Here $i$ acts on the coordinates, and
$\bar\iota=(\ell,i\circ\mathrm c)$. The factor involving $h^{-1}$
cancels the rational action on the left. On the right an integral
invertible matrix preserves the maximum norm in these coordinates,
since both it and its inverse act integrally. Consequently one
may test \eqref{ch3:eq-source-gauge} at one representative per
class integral above $\ell$, as supplied by
Lemma~\ref{ch3:lem-unitary-approximation}. At such representatives
it is simply coordinatewise integrality.

For $w\in S_N$ lift a generator of $k_w^\times$ to an
$(N-1)$-st root of unity by Hensel's lemma. Use it at $w$, its
conjugate inverse at $\bar w$ and one elsewhere to form a
norm-one idele $\nu_w$. Put $z_w=\nu_w1_k$ and
$T_w\varphi(h)=\varphi(hz_w)$. The ramified source space is
\[
 \mathcal S=\bigcap_{w\in S_N}
       \ker\bigl(1+T_w+\cdots+T_w^{N-2}\bigr)\subset\mathcal S_0 .
\]
Thus we remove the trivial central character separately at each
place over $N$.

\begin{proposition}[Initial forms]\label{ch3:prop-initial-forms}
For all sufficiently large $x$ in terms of $q_0,d,\epsilon$, every
admissible tuple and every level prime, put $D_X=\dim\mathcal S$.
Then
\[
 \begin{aligned}
 \dim\mathcal S_0
   &=\#(\Gamma_k\backslash H_{k,f}/J_X)
                 \binom{a+k-1}{k-1}^{\#\Phi_a},\\
 \mathcal S&=\operatorname{im}\prod_{w\in S_N}(1-T_w),\\
 D_X&\ge\left(1-\frac f{N-1}\right)\dim\mathcal S_0
                       \ge\tfrac12\dim\mathcal S_0\ge1 .
 \end{aligned}
\]
There is a finite spanning set of $\mathcal S$ of algebraic-valued
forms, integral at every $\iota$, such that for every member
$\varphi$, every $h\in H_{k,f}$ and every
$\sigma\in\operatorname{Aut}(\C)$,
\begin{equation}\label{ch3:eq-initial-size}
 \|\sigma(\varphi(h))\|_{G_{X,0}}^2
                         \le\exp\bigl(\tfrac18fa\cL^3\bigr).
\end{equation}
\end{proposition}

\begin{proof}
Trivial stabilisers give arbitrary values at the finitely many
representatives, proving the dimension formula. The $T_w$ commute
and have order dividing $N-1$, so simultaneous diagonalisation
gives the image assertion. The fixed space of $T_w$ is the space
at level $\langle J_X,z_w\rangle$, of index $N-1$ over $J_X$ by
the last-row condition. This larger level still lies in
$K_{\rm ch}$, so every class splits into exactly $N-1$ classes
at level $J_X$. The fixed space therefore has dimension
$\dim\mathcal S_0/(N-1)$. Summing these losses gives the bound,
since $N-1\ge2f$ for large $x$ and $\#I_0\ge2$.

At each representative $h$ choose $Y$ by
\eqref{ch3:eq-short-basis} with $M=q_1d$ and $u=k$. Take the forms
supported on this class with respective values
\[
             S_0((\tau(\bar Y))_{\tau\in\Phi_a})e_\alpha,
                         \qquad \alpha\in I_0 .
\]
They span as $Y$ is invertible. Their values are algebraic and
\eqref{ch3:eq-source-gauge} holds since the matrix family there
combines with $Y$ to give $B_\iota(h^{-1}Y)$, which is integral.
All conjugates of $Y$ have operator norm at most $kc$, whereas
$\|e_\alpha\|^2\le k^{a\#\Phi_a}$. The tensor description thus
bounds the squared norms by $(k^3c^2)^{a\#\Phi_a}$ throughout
the class, since every conjugate of the rational action is unitary.
Apply $\prod_w(1-T_w)$ to these forms. The central translations
preserve integrality by \eqref{ch3:eq-source-gauge}, and the
triangle inequality costs at most $4^f$ in squared norm.
Finally $f\log4+a\#\Phi_a\log(k^3c^2)\ll fa\log x=o(fa\cL^3)$,
which proves \eqref{ch3:eq-initial-size}.
\end{proof}
\section{Characters and the finite Weil action}\label{ch3:sec-characters}
\providecommand{\Tr}{\operatorname{Tr}}
\providecommand{\tr}{\operatorname{tr}}
\providecommand{\citeneeded}[1]{\todo{Reference: #1}}

The normalisation of the Weil action matters twice. The coefficient of
the lattice vacuum determines the denominators of its translates, and
the character in the action of a Levi subgroup determines the twists
in the comparison of two lifts. We shall obtain both from one
character of ideals. The sign of this character at an inert prime is
essential even for the group law.

\subsection{The characters}

Write $\mathfrak N$ for the absolute ideal norm and $j_F$ for
extension of ideals from $F$ to $E$. At a finite place $v$ of $F$
write $r_v$ for the residue cardinality. By
Lemma~\ref{ch3:lem-field-units}, the inert places are precisely those
with $r_v\equiv3\pmod4$. Indeed, at odd places splitting is decided
by the reduction of $X^2+1$, and the dyadic places split.

\begin{lemma}\label{ch3:lem-splitting-character}
There is a character $\xi_E$ of the fractional ideals of $E$ with
\begin{equation}\label{ch3:eq-ideal-character}
 \xi_E((z))=\prod_{\tau\in\Phi}\tau(\bar z),\qquad
 \xi_E(\mathfrak a)\xi_E(\bar{\mathfrak a})=\mathfrak N\mathfrak a,
 \qquad \xi_E(j_F(v))=-r_v\quad(v\ \mathrm{inert}).
\end{equation}
Its values are algebraic and
$|\sigma(\xi_E(\mathfrak a))|^2=\mathfrak N\mathfrak a$ for every
$\sigma\in\operatorname{Aut}(\C)$. For $\iota=(\ell,i)$ let
$w_\tau$ be the place induced by $z\mapsto i(\tau(\bar z))$. Then
\begin{equation}\label{ch3:eq-ideal-valuation}
 v_\iota(\xi_E(\mathfrak a))=
 \sum_{\tau\in\Phi}
 \frac{\ordz_{w_\tau}\mathfrak a}{e(w_\tau/\ell)},
 \qquad v_\iota(\ell)=1 .
\end{equation}
In particular integral ideals give algebraic integers, and ideals
prime to $\ell$ give units at every $\iota$ above $\ell$.
\end{lemma}

\begin{proof}
Put $\varepsilon(\mathfrak b)=
(-1)^{\sum_{v\ {\rm inert}}\ordz_v\mathfrak b}$. For $y\in F^\times$
we have $\varepsilon((y))=\operatorname{sgn}N_{F/\Q}y$. Indeed,
in $u_0=N_{F/\Q}y$ the sum of the exponents of the primes
$p\equiv3\pmod4$ counts the inert exponents modulo two, by residue
degrees. Also $u_0$ is a norm from $\Q_2(i)$, since every $F_v$
above $2$ contains $i$. The odd part of a sum of two $2$-adic squares
is $1$ modulo $4$, as one sees by removing the common square power
of $2$ and reducing modulo $8$. Comparison of the odd parts proves
the sign formula.

Prescribe the circle character
$\lambda(z)=\prod_{\tau\in\Phi}\tau(\bar z)/|\tau(z)|$ on principal
ideals and $\varepsilon$ on extended ideals. If $(z)=j_F(\mathfrak b)$,
then $\bar z/z$ is a unit all of whose conjugates have modulus one,
hence a root of unity by boundedness of the characteristic polynomials
of its powers. By Lemma~\ref{ch3:lem-field-units} write it as
$v/\bar v$ with $v$ a unit of norm one to $K$. Thus $zv\in F^\times$,
$\mathfrak b=(zv)$ and $\lambda(z)=\lambda(zv)=\varepsilon(\mathfrak b)$.
This proves compatibility, including independence of generators.
Extend to all ideals by adjoining generators of the finite class
group successively, taking an $h$th root at the first power $h$
lying in the preceding subgroup. Multiply the extension by
$\sqrt{\mathfrak N}$. Since
$\mathfrak a\bar{\mathfrak a}=j_F(N_{E/F}\mathfrak a)$ and inert
exponents in the norm are even, this gives \eqref{ch3:eq-ideal-character}.

Finally take $\mathfrak a^h=(z)$. The $h$th power of the value is
$\prod_\tau\tau(\bar z)$. After any complex embedding the factors
still use one embedding from each conjugate pair, so the squared
modulus is $\mathfrak N(\mathfrak a)^h$. Taking valuations instead
and dividing by $h$ gives \eqref{ch3:eq-ideal-valuation}.
\end{proof}

For a finite idele $y$ let $\mathfrak a(y)$ have exponents
$\ordz_w y_w$. The splitting character is
\[
 \upsilon(y)=
 \frac{\xi_E(\mathfrak a(y_f))}{\sqrt{\mathfrak N\mathfrak a(y_f)}}
             \prod_{\tau\in\Phi}\frac{y_\tau}{|y_\tau|}.
\]
It is trivial on $E^\times$, unramified at every finite place and
inverted by conjugation. Its value on an inert uniformiser is $-1$.
Its restriction to $\mathbb A_F^\times$ is the quadratic character
of $E/F$, with finite part $\varepsilon$ and infinite part the
product of the signs. Write $E^1$ for the norm-one torus and
$u=\upsilon|_{E^1(\mathbb A_F)}$. Thus $u$ has weight one at every
$\tau$, where weight $n$ means the character $z\mapsto z^n$ on the
circle.

\begin{definition}[Weights and twists]\label{ch3:def-characters}
All characters of $E^1(\mathbb A_F)$ below are unitary and trivial
on $E^1(F)$. Put $\Delta_r=2r^8$. Choose $\xi_0,\rho$ of respective
weights
\[
 -\kappa(\tau)-\tfrac12\Delta_r,\qquad -\Delta_r .
\]
The first is unramified at all finite places. The second is
unramified outside the marks and has tame restriction of exact order
$q_2$ on the units at each mark. We use throughout the half selected
by $\alpha_0$, so a local character at a mark is read on
$(z,z^{-1})$ with $z$ in that half.

A \emph{twist} $\theta$ is a finite order character of weight zero,
tamely ramified on a finite set $Q_\theta$ of split places away
from $p_0p_1$ and unramified elsewhere. Choose one prime above each
of these places as an auxiliary mark. Include $1$ with $Q_1=\emptyset$.
For $1\le j\le m$ put
\begin{equation}\label{ch3:eq-prescription}
 \xi_j=\xi_0(\rho\theta)^j,\qquad
 w_j(\tau)=\kappa(\tau)+(j+\tfrac12)\Delta_r,\qquad
 A_j(n)=\xi_j u^{\lfloor n/2\rfloor}.
\end{equation}
Thus $\xi_j$ has weight $-w_j(\tau)$. The prescription $A_j$ for
a pair of ranks $n,n'$ multiplies the Weil action at source $g_1$
and target $h$ by
$A_j(n)(\det h)A_j(n')(\det g_1)^{-1}$.

A twist is allowed at $\ell$ if its conductor is prime to $\ell$
and no auxiliary mark lies above $\ell$. The twists $\theta_\iota$
used for $\iota=(\ell,i)$ have $\ell$-power order and non-empty
support avoiding the places above $\ell,N,p_0,p_1$ and any further
finite set prescribed in advance. The residue cardinalities on
this support are primes congruent to $1$ modulo a power of $\ell$
fixed with the twist. The character $y\mapsto\theta_\iota(y/\bar y)$
is locally trivial above $\ell$, and every power
$\theta_\iota^e$, $1\le |e|\le2m$, is tamely ramified at every
place of the support and unramified elsewhere.
\end{definition}

To construct the weight characters, take the product of the real
circles and the finite integral norm-one groups. Its intersection
with $E^1(F)$ is $\mu_{q_1}$. At a mark over $p_i$ the residue
multiplicative group modulo the image of $\mu_{q_1}$ has order
divisible by $q_2$, since $q_1\mid q_2$ and $q_2^2\mid p_i-1$.
Inflate a character of this quotient of order $q_2>2m$. Use these
finite factors for $\rho$ and trivial factors for $\xi_0$. The real
powers are trivial in product on $\mu_{q_1}$, since
$q_1\mid\kappa(\tau)$ and $\prod_\tau\tau(z)=1$ there by pairing
$\tau$ and $-\tau$. Extend by one on $E^1(F)$ and then by taking
roots as above. Indeed the ideal of a finite norm-one idele $y$ is
$\mathfrak b/\bar{\mathfrak b}$, and if $\mathfrak b^h=(z)$ then
$y^h/(z/\bar z)$ is integral. This also shows that the finite values
are algebraic of modulus one at every embedding, since their $h$th
powers are products of roots of unity and powers of conjugates of
$z/\bar z$. Continuity follows from openness of the initial subgroup.

\subsection{The lattice vacuum}

We use the oscillator representation and the splitting for unitary
pairs of Weil and Kudla \cite{Weil64,Kud94}. For the
Schr\"odinger and Fock models we use G.~B.~Folland,
\emph{Harmonic Analysis in Phase Space} (1989)
\cite{Fol89},
and for adelic Fourier duality J.~Tate, \emph{Fourier Analysis in
Number Fields and Hecke's Zeta-Functions} (1967)
\cite{Tate67}. We specify the finite operators explicitly.

Let $X$ be a locally compact abelian group, $c$ a continuous
alternating circle-valued bicharacter and
$e(x,y)=c(x,y)/c(y,x)$. Suppose that $L$ is compact open and
$L=L^\perp$ for $e$. Let $\eta$ be continuous, circle-valued,
$\eta(0)=1$, with
\[
       \eta(a)\eta(b)c(a,b)=\eta(a+b)\qquad(a,b\in L).
\]
Write $\rho_x\rho_y=c(x,y)\rho_{x+y}$ for the Weyl law and put
$U_x=\eta(x)\rho_x$.

\begin{lemma}[Vacuum coefficient]\label{ch3:lem-vacuum}
There is an irreducible strongly continuous unitary projective
representation with this law and a unit vector $v_0$ spanning the
$U_L$-fixed line. We have
$\langle v_0,U_xv_0\rangle=\mathbf1_L(x)$, and the translates
$\rho_xv_0$ for representatives of $X/L$ form an orthonormal basis.
Their finite span is smooth when $c,\eta$ are locally constant.

For an automorphism $h$ preserving $c,\eta$ put
$I_h=[L:L\cap h^{-1}L]$. For each $|\Delta_h|^2=I_h$ there is a
unique unitary $W_h$ implementing $\rho_x\mapsto\rho_{hx}$ with
\begin{equation}\label{ch3:eq-vacuum}
 \langle W_hv_0,v_0\rangle=\Delta_h^{-1},\qquad
 \langle v_0,W_hv_0\rangle=\frac{\Delta_h}{I_h},\qquad
 W_hv_0=\frac{\Delta_h}{I_h}
            \sum_{y\in L/(L\cap h^{-1}L)}U_{hy}v_0 .
\end{equation}
The summands are independent of representatives and orthonormal.
\end{lemma}

\begin{proof}
Use symbols $[x]$ with $[x+a]=c(x,a)^{-1}\eta(a)^{-1}[x]$ for
$a\in L$, declaring one representative per coset orthonormal.
The identity on $L$ makes the relations consistent and
$\rho_y[x]=c(y,x)[x+y]$ respects them. These operators are
continuous on basis vectors at zero, hence strongly continuous by
unitarity. With $v_0=[0]$, $U_a$ acts on $[x]$ by $e(a,x)$.
Self-duality separates the cosets, so every commuting operator is
diagonal and then scalar by translation. This proves irreducibility
and the fixed-line assertion. Local constancy gives an open
stabiliser for each finite sum.

Let $P_h$ be the probability average of $U_a$ on $hL$. This is an
orthogonal projection, and $P_hv_0$ is the sum in
\eqref{ch3:eq-vacuum} divided by $I_h$, since $U$ is a representation
on $hL$. Its terms before division are orthonormal by the coset
description. Thus $w=\Delta_hP_hv_0$ is a unit vector fixed by
$U_{hL}$. Its Weyl translates modulo $hL$ are orthonormal by
self-duality and complete by irreducibility. The rule
$W_h[x]=\rho_{hx}w$ respects the relations and gives the required
unitary. Only the zero coset contributes to its vacuum coefficient,
which fixes the scalar uniquely.
\end{proof}

The order of the arguments in \eqref{ch3:eq-vacuum} translates the
normalisation with inner product linear in the first variable to
ours. In particular for an already specified covariant unitary one
takes $\Delta_h=\langle W_hv_0,v_0\rangle^{-1}$. Indeed covariance
identifies the fixed line on $hL$ with $\C W_hv_0$, whence
$P_hv_0=\langle W_hv_0,v_0\rangle W_hv_0$. This argument needs only
the representation on $L$, its unique fixed line and the vanishing
of the vacuum coefficient off $L$. For any linear Taylor map
$\mathcal J$ on the span of the translates and scalar $a_0$ we have
\[
 \mathcal J(a_0W_hv_0)=\frac{\Delta_h}{I_h}
             \sum_y\mathcal J\bigl(U_{hy}(a_0v_0)\bigr).
\]
In the finite adelic model, if $h$ preserves the lattice above
$\ell$, the local quotients there vanish. Thus $\ell\nmid I_h$
and we may take every $hy$ to have zero components above $\ell$,
since the other local quotients have orders powers of their own
residue characteristics.

For a finite adelic linear map $h$ choose $a_h$ carrying the standard
lattice $L$ onto $L\cap h^{-1}L$, in lattice coordinates. Put
\begin{equation}\label{ch3:eq-finite-multiplier}
       \Delta_f(h)=\xi_E(\mathfrak a(\det a_h)).
\end{equation}
Local elementary divisors show that the exponent at $w$ is the
length of the local quotient, independently of $a_h$. Hence the
ideal has norm $I_h$ and $|\sigma(\Delta_f(h))|^2=I_h$ for every
$\sigma$. If $h,h^{-1}$ are integral above $\ell$, both the
multiplier and its inverse are units there by
\eqref{ch3:eq-ideal-valuation}.

\subsection{The group law}

At a finite place suppress $v$ and write $r_0=r_v$. On a Hermitian
space with form $H$ use
\[
 b_H(x,y)=\Tr_{E_v/F_v}(\delta_0 H(x,y)),\qquad
 c(x,y)=\psi_v(b_H(x,y)/2),\qquad \bar\delta_0=-\delta_0 ,
\]
where $E_v=E\otimes_F F_v$ and $\psi_v$ is the local additive
character. Take a lattice self-dual for $\psi_v(b_H)$. At a field
place $\eta=1$ suffices since $2$ is a unit. We prove the group law
also for the quadratic signs occurring in other lattice coordinates.

\begin{proposition}[Inert places]\label{ch3:prop-inert-action}
Suppose $E_v/F_v$ is unramified quadratic, $r_0\equiv3\pmod4$,
and $i\in\cO_{E_v}^\times$ satisfies $i^2=-1$, $i\bar i=1$.
More generally take $b_H=\lambda\circ H$ for an $F_v$-linear
$\lambda$ with $\lambda(\bar z)=-\lambda(z)$, and
$\eta(x)=\psi_v(\alpha H(x,x))$, $\alpha\in F_v$. Assume the
two lattice conditions of Lemma~\ref{ch3:lem-vacuum}. For
$h\in\Un(H)$ write $I_h=r_0^{2k_h}$ and take
$\Delta_h=(-r_0)^{k_h}$. Then
\[
                         W_hW_s=W_{hs}.
\]
\end{proposition}

\begin{proof}
The exponent $k_h$ is the length of $L/(L\cap h^{-1}L)$ over
$\cO_{E_v}$, whose residue field has $r_0^2$ elements. Thus the
normalisation is precisely \eqref{ch3:eq-finite-multiplier}.
Our convention for $H$ gives the same alternating form as the
linear-first convention upon transposing the arguments and
negating $\lambda$.

The two operators implement the same automorphism, so
$W_hW_s=CW_{hs}$ with $|C|=1$. As $W_hP_sW_h^{-1}=P_{hs}$,
application to $v_0$ gives
\[
 \Delta_h\Delta_s P_{hs}P_hv_0=C\Delta_{hs}P_{hs}v_0 .
\]
Pairing with $P_{hs}v_0$ in the first variable and using
$\|P_{hs}v_0\|^2=I_{hs}^{-1}$ reduces the calculation to
$\langle P_{hs}v_0,P_hv_0\rangle$. In the two coset sums only
$a\in hL$, $a'\in hsL$ with $a-a'\in L$ contribute. Their common
classes run once through the finite $\cO_{E_v}$-module
\[
             Q=((hL+L)/L)\cap((hsL+L)/L).
\]
For $q=a+L=a'+L$ put
\begin{align*}
 \gamma(q)&=\langle U_{a'}v_0,U_av_0\rangle\\
 &=\eta(a)\eta(a')^{-1}\eta(a-a')^{-1}
                   \psi_v\bigl(b_H(-a',a)/2\bigr).
\end{align*}
Indeed $U_{a'}^{-1}U_a=\eta(a)\eta(a')^{-1}c(-a',a)\rho_{a-a'}$.
Changing $a$ by an element of $hL\cap L$ leaves $U_av_0$ unchanged,
and likewise for $a'$. Consequently
\begin{equation}\label{ch3:eq-phase-sum}
 C=R S,\qquad R=\frac{\Delta_h\Delta_s}{\Delta_{hs}I_h},
 \qquad S=\sum_{q\in Q}\gamma(q),\qquad \gamma(0)=1 .
\end{equation}

If $\gamma(q)=\psi_v(A)$ with $A$ the argument furnished by the
displayed formula, the representatives $ta,ta'$ give
$\gamma(tq)=\psi_v(t\bar t A)$ for $t\in\cO_{E_v}$. There is a
unit $t$ of norm $-1$. Indeed the residue norm is onto by cyclicity,
and a lift of a solution has norm $-u_0$ with
$u_0\in1+\mathfrak m_{F_v}$. Divide the lift by the square root of
$u_0$ given by Hensel's lemma. Multiplication by $t$ permutes $Q$
and conjugates the summands, so $S$ is real. As $R$ is rational and
$|C|=1$, we get $C=\pm1$ and $S\in\Q$. Each phase is a root of
unity, since multiplication by an integer annihilating $Q$ raises
it to the square of that integer and gives $\gamma(0)$. Thus
$S\in\Z$.

Multiplication by $i$ leaves every phase unchanged. Its orbits on
$Q\setminus\{0\}$ have size four, since $i^2=-1$ and $Q$ has odd
order. Hence $(S-1)/4$ is a rational algebraic integer, so
$S\equiv1\pmod4$. Finally $-r_0\equiv1\pmod4$, giving
$R\equiv1\pmod{4\Z_{(2)}}$. Of the two possible signs of $C$ only
$+1$ satisfies this congruence.
\end{proof}

At a split place write $X=V_+\oplus V_-$ for the two halves and
$L=B\oplus B'$ for the dual lattices. Suppose $b_H$ vanishes on
each half and $\eta(x)=\psi_v(Q_0(x))$ with
$Q_0(x)=B_0'(x_+,x_-)$ bilinear in the two entries and satisfying
the lattice identity. For an automorphism $h$ preserving both
halves, $b_H$ and $Q_0$, let $R_h=h|_{V_+}$ and
$k_h=\ordz_v\det R_h$. For any $|z|=1$ the choice
\[
                         \Delta_h=\sqrt{I_h}\,z^{-k_h}
\]
gives the group law. Indeed \eqref{ch3:eq-phase-sum} applies with
$\gamma(q)=\psi_v(Q_0(a)-Q_0(a')-Q_0(a-a')+b_H(-a',a)/2)$.
Now $R>0$ by additivity of $k_h$, and $Q=Q_+\oplus Q_-$.
The argument of the phase is bilinear in the pairs of plus and
minus representatives. For fixed $q_+$ the sum over $Q_-$ is
therefore zero or $\#Q_-$ by character orthogonality, and the
latter occurs for $q_+=0$. Thus $S>0$ and $C=1$, also in residue
characteristic two.

In position and dual coordinates $(x,l)$ we take
\begin{equation}\label{ch3:eq-dyadic}
 \rho_{(x,l)}\varphi(y)=\psi_v(l(y+x/2))\varphi(y+x),\qquad
 \eta(x,l)=\psi_v(-l(x)/2).
\end{equation}
Then $U_{(x,l)}\varphi(y)=\psi_v(l(y))\varphi(y+x)$, so the
normalised indicator of $B$ is fixed by the lattice, even at
dyadic places. With $w$ the position half take
$z=\upsilon_w(\varpi_v)=\xi_E(w)/\sqrt{r_0}$. If the elementary
divisor valuations of $R_h$ are $a_i$, those on the dual are
$-a_i$. The two exponents of the ideal in
\eqref{ch3:eq-finite-multiplier} are $\sum_i\max(-a_i,0)$ and
$\sum_i\max(a_i,0)$, giving exactly the indicated $\Delta_h$.

\subsection{Determinants and mixed coordinates}

Denote the action just constructed by $\Omega$. The lattice
stabiliser fixes $v_0$ by \eqref{ch3:eq-vacuum}. On an orthogonal
sum with the sum lattice the action restricts to the tensor product
of the two actions, using the same position half at a split place.
Indeed the translate bases tensor, and the indices and multipliers
multiply, so uniqueness applies.

In split coordinates, or in a complete polarisation over the
unramified field with the lattice a sum of dual lattices, a
polarisation-preserving element with position action $R$ acts by
\begin{equation}\label{ch3:eq-position-action}
       \varphi(y)\longmapsto
       \upsilon(\det R)^{-1}|\det R|^{-1/2}\varphi(R^{-1}y).
\end{equation}
Here the character and Haar module are read on the position half
in the split case and over $E_v$ in the field case. Indeed the
positive pullback implements the Weyl action by substitution.
Giving the position lattice $B$ mass one, its vacuum coefficient is
$|\det R|^{-1/2}\operatorname{vol}(B\cap RB)=I_h^{-1/2}$, since
the two indices use $\sum_i\max(a_i,0)$ and $\sum_i|a_i|$,
respectively, as exponents of the position residue cardinality.
The ratio in the second coefficient of \eqref{ch3:eq-vacuum} is
$z^{-\sum_i a_i}$ at a split place and $(-1)^{\sum_i|a_i|}$ in
the field case, proving \eqref{ch3:eq-position-action}.

For a Hermitian pair $X,V$ of ranks $n,n'$ use the Hermitian form
$\tr(M^\dagger M')$ on $\operatorname{Hom}_E(X,V)$, where
$\dagger$ denotes the adjoint. Apply $\Omega$ to
$M\mapsto hMg_1^{-1}$ and multiply by
$\chi(\det h)/\chi'(\det g_1)$. Write
$\chi^{\rm bc}(y)=\chi(y/\bar y)$. On the split position half the
result is $\varphi(h^{-1}Mg_1)$ times
\begin{equation}\label{ch3:eq-pair-action}
 \frac{(\chi^{\rm bc}\upsilon^{-n})(\det h)}
      {((\chi')^{\rm bc}\upsilon^{-n'})(\det g_1)}
 |\det g_1|_v^{n'/2}|\det h|_v^{-n/2},
\end{equation}
since the position determinant is
$(\det h)^n(\det g_1)^{-n'}$.

Suppose $X=E^s\oplus W\oplus E^s$ with the outer spaces in
hyperbolic duality, and use first columns $P$ as positions. At
$m(B,g_0)=\diag(B,g_0,(B^*)^{-1})$ the finite operator on the
slice $\varphi[P]$ is
\begin{equation}\label{ch3:eq-mixed-levi}
 \frac{|\det B|_E^{n'/2}}
      {((\chi')^{\rm bc}\upsilon^{-n'})(\det B)}
 \ \omega_0(g_0,h)\varphi[h^{-1}PB],
\end{equation}
where $\omega_0$ is the residual pair action with characters
$\chi u^{-s},\chi'$. Here the lattice is adapted to the frame
and self-dual on the residual space. Indeed the position determinant
is $(\det_E h)^s(\det B)^{-n'}$ and the source determinant is
$\det g_0\det B/\overline{\det B}$. At a split place the change to
these positions exchanges a summand with its dual by partial
Fourier transformation. With dual measures the normalised lattice
indicator goes to the normalised dual indicator, by integration of
a character over a lattice. If the new position actions on the two
halves are $R_1,R_2$, the old position determinant is
$\det R_1/\det R_2$, giving the character of the full
$E_v$-determinant in \eqref{ch3:eq-position-action}. This proves
\eqref{ch3:eq-mixed-levi} in both cases.

We give the radical action in the two conventions for a dual pair.
Let $\psi_F$ be a non-trivial additive character of
$\mathbb A_F/F$. Write $\rho_0,\omega_0,\theta_0$ for the residual
Weyl action, split oscillator action and summation over rational
Schr\"odinger positions. In either convention let $\lambda$ be
the unitary scalar on the Levi relative to the positive position
pullback and the specified residual action. Thus the finite factors
of $\lambda$ in the Hermitian convention are given by
\eqref{ch3:eq-mixed-levi}.

First give $X$ skew-Hermitian matrix
$\left(\begin{smallmatrix}0&0&1\\0&J&0\\-1&0&0\end{smallmatrix}\right)$
and use on $X\otimes_E V$ the trace of the product of the two
forms. Positions $P$ are the $s$ columns of $V$ belonging to the
last block. For $Z=Z^*$ put
\[
 n(C,Z)=
 \begin{pmatrix}1&C^*J&2Z^{\mathsf T}+C^*JC/2\\
                 0&1&C\\0&0&1\end{pmatrix},
 \qquad m(q,g_0)=\diag(\bar q,g_0,q^{-\mathsf T}).
\]
Writing $Q(P)=P^*H_VP$ for the Gram matrix, the term at a rational
$P$ in the theta sum at $(n(C,Z)m(q,g_0),h)$ is
\begin{equation}\label{ch3:eq-skew-slice}
 \begin{aligned}
 &\psi_F\bigl(\Tr_{E/F}\tr(ZQ(P))\bigr)
       \lambda(q,g_0,h)|\det q|_E^{n'/2}\\
 &\hspace{18mm}{}\cdot
 \theta_0\bigl(\rho_0(-PC^{\mathsf T})\omega_0(g_0,h)
                                  \varphi[h^{-1}Pq]\bigr).
 \end{aligned}
\end{equation}
This includes singular frames and $s=0$, with empty determinant one.

For the Hermitian Hom model take the same source matrix with
bottom left block $1$ and $J=J^*$. Fix $\bar{\jmath}_0=-\jmath_0
\ne0$, put $\delta_0=-\jmath_0^{-1}$ and use the pairing
$\Tr_{E/F}(\delta_0\tr(M^\dagger M'))$. Set
$\psi(t)=\psi_F(-t/2)$. For $A=A^*$ put
\[
 n(C,A)=
 \begin{pmatrix}1&-C^*J&\jmath_0 A-C^*JC/2\\
                 0&1&C\\0&0&1\end{pmatrix}.
\]
At $(n(C,A)m(B,g_0),h)$ the corresponding term is
\begin{equation}\label{ch3:eq-hermitian-slice}
 \begin{aligned}
 &\psi\bigl(\Tr_{E/F}\tr(AQ(P))\bigr)
       \lambda(B,g_0,h)|\det B|_E^{n'/2}\\
 &\hspace{18mm}{}\cdot
 \theta_0\bigl(\rho_0(-PC^*J)\omega_0(g_0,h)
                                  \varphi[h^{-1}PB]\bigr).
 \end{aligned}
\end{equation}

Here is the calculation common to the two formulas. In symplectic
coordinates $(y,t,l)$ of position, residual space and dual position
the Weyl operator is
$\psi_F(l(P+y/2))\rho_0(t)\varphi[P+y]$. A shear carrying these
coordinates to $(y,t+Ly,l+Mt+Dy)$ satisfies
\[
 (Mt)(y)=-\Omega_0(Ly,t),\qquad
 (Dy)(y')=D_0(y,y')+\tfrac12\Omega_0(Ly,Ly'),
\]
where $\Omega_0$ is the residual pairing and $D_0$ is symmetric.
Its operator is
$\psi_F(-D_0(P,P)/2)\rho_0(-LP)$ on the slice. Indeed conjugating
the Weyl operator gives the residual vector $t+Ly$ and adds to the
exponent
\[
 D_0(y,P)+D_0(y,y)/2-\Omega_0(LP,t)
       +\Omega_0(t,Ly)/2-\Omega_0(LP,Ly)/2 ,
\]
as required. In a product of shears the cross term in the diagonal
of $D_0$ is $-\Omega_0(LP,L'P)$, exactly accounted for by the Weyl
law. The ratio to any split action is thus a character of the
radical invariant under the frame dilation $2$. This multiplies
the centre by $4$ and the quotient by $2$, forcing the character
to be trivial first on the centre and then on the quotient.

In \eqref{ch3:eq-skew-slice} we have $LP=PC^{\mathsf T}$ and a
first-block vector $K'$ gives the functional
$-\Tr_{E/F}\tr(P^*H_VK')$. Thus
$D_0(P,P)=-2\Tr_{E/F}\tr(ZQ(P))$, the skew-Hermitian term having
trace zero over $F$. In \eqref{ch3:eq-hermitian-slice} right
multiplication of $(P,S,R)$ by $n(-C,-A)$ adds $PC^*J$ to $S$
and $-SC+P(-\jmath_0 A-C^*JC/2)$ to $R$. The dual functional is
$\Tr_{E/F}(\delta_0\tr(P^*H_VR))$, so
$D_0(P,P)=\Tr_{E/F}\tr(AQ(P))$ by $-\delta_0\jmath_0=1$.
The other term vanishes since the trace of a product of Hermitian
matrices is fixed by conjugation. In each case the forward position
map has module $|\det q|_E^{-n'}$ or $|\det B|_E^{-n'}$, since
$|\det h|_E=1$. This gives the positive factors displayed above.
The residual sums converge absolutely on Schwartz--Bruhat data.

\emph{The conductor.}
Put $\Psi(t)=\psi_F(\Tr_{E/F}(\delta_0t))$. Suppose the finite
idele $\alpha$ is chosen so that the annihilator of
$\widehat{\cO}_E$ under $\Psi(\alpha\bar\alpha\,xy)$ is exactly
$\widehat{\cO}_E$. For $\psi(\Tr_{E/F}(\delta_0t))$ the corresponding
multiplier is $d_0=2\alpha\bar\alpha$, since this replaces the old
argument by its negative. At a split place write $w$ for the
chosen half and read the shear on the $\bar w$ component, ordering
the source row blocks last, middle, first. The shear adding $z$
times the first of these to the last is $n(0,A)$ with
$A_{\bar w}=\jmath_{0,\bar w}^{-1}z$ and $A_w=A_{\bar w}^{\mathsf T}$.
For a Hermitian index $T$ its character is
\begin{equation}\label{ch3:eq-shear-conductor}
 \psi\bigl(\Tr_{E/F}\tr(AT)\bigr)
   =\psi_{\rm loc}\bigl(\tr(\tau_v(T)z)\bigr),\qquad
 \tau_v(T)=-\frac{T_{\bar w}}{(\alpha\bar\alpha)_v},
\end{equation}
where $\psi_{\rm loc}(y)=\psi_v(-\jmath_{0,\bar w}^{-1}d_{0,v}y)$
with $\psi_v$ here the component of $\psi$. Restriction of the
annihilator identity to this half gives exact conductor $\cO_v$.
The two components of $\tr(AT)$ coincide by transposition and
cyclicity, giving the factor $2$ cancelled by $d_0$ in
\eqref{ch3:eq-shear-conductor}. Thus integral invertibility is
exactly that of $T/(\alpha\bar\alpha)$ on either half.

\subsection{Transport by embeddings}

\begin{lemma}\label{ch3:lem-weil-transport}
Consider two local lattice models over the same $E_v/F_v$, with
corresponding position halves in the split case. Let an $E_v$-linear
isomorphism $S$ carry $L$ onto $L'$ and conjugate the unitary
groups. Suppose for $\sigma\in\operatorname{Aut}(\C)$ that
\[
 c'(Sx,Sy)=\sigma(c(x,y)),\qquad
 \eta'(Sx)=\sigma(\eta(x)).
\]
At a split place require
$z'=\sigma(\sqrt{r_v}\,z)/\sqrt{r_v}$, with positive square roots,
and at a field place use the inert sign in both models. On the
finite spans of translates there is a semilinear bijection
\[
 J_\sigma(\rho_xv_0)=\rho'_{Sx}v'_0,\qquad
 J_\sigma W_h=W'_{ShS^{-1}}J_\sigma .
\]
\end{lemma}

\begin{proof}
The relations on the symbols $[x]$ are transported by hypothesis,
so the rule gives a bijection of coset bases intertwining the Weyl
operators. The index is unchanged and the inert multiplier is
rational. At a split place write $I_h=r_v^M$ and
$k_h=\ordz_v\det R_h$. The opposite elementary divisors give
$M=\sum_i|a_i|$ and $k_h=\sum_i a_i$. Hence
\[
 \Delta_h=r_v^{(M+k_h)/2}(\sqrt{r_v}\,z)^{-k_h},
\]
with integral first exponent, so $\sigma(\Delta_h)=\Delta'_{ShS^{-1}}$.
Applying $J_\sigma$ to the finite sum in \eqref{ch3:eq-vacuum}
now gives the assertion on the vacuum, and covariance gives it on
all translates.
\end{proof}
\section{Theta kernels and the comparison integrals}\label{ch3:sec-theta}

There are two families of lifts. In the first we enlarge the space by
$t$ dimensions at each step, ending on a definite group. In the
second we keep the source rank equal to $r$ and the target rank equal
to $6r$. The comparison of their determinants will allow us to
estimate the cost of twisting one step at a time.

\providecommand{\citeneeded}[1]{\todo{Reference: #1}}
\providecommand{\Thker}{\mathcal K}
Write $[H]=H(F)\backslash H(\mathbb A_F)$. For a pair of Hermitian
spaces $U,W$ use the symplectic space $\operatorname{Hom}_E(U,W)$
with pairing
\[
 (X,Y)\longmapsto
 \operatorname{Tr}_{E/F}\bigl(\delta\operatorname{tr}(X^\dagger Y)\bigr),
 \qquad \bar\delta=-\delta,
\]
and action $X\mapsto hXg_1^{-1}$. Here $\dagger$ denotes Hermitian
adjunction, and the additive character and lattice scales are those
of Section~\ref{ch3:sec-characters}. In a rational polarisation with
position space $L$ put
\[
 \Thker(\varphi;g_1,h)=
 \sum_{z\in L(F)}(\omega(g_1,h)\varphi)(z),\qquad
 \mathcal T_\varphi y(h)=
 \int_{[\Un(U)]}y(g_1)\Thker(\varphi;g_1,h)\,dg_1 .
\]
In particular the pairing in the lift is bilinear. We use rational
theta summation and the unitary splittings of
\cite{Weil64,Kud94}. The real Schr\"odinger and Fock models are
identified by a fixed unitary Heisenberg intertwiner, as in
G.~B.~Folland, \emph{Harmonic Analysis in Phase Space} (1989)
\cite{Fol89}.
All real choices will be independent of the twist.

\subsection*{The coefficient lines}

Our coefficient of a unit vector $e$ is
$C(g_1)=\langle e,\pi(g_1)e\rangle$. Thus a coefficient written
$\langle\pi(g_1)e,e\rangle$ with the first variable linear becomes
$C(g_1)$ in our convention. For right translation $R$ the operator
selecting this line is $R(d_\pi\overline C)$.

\begin{lemma}\label{ch3:lem-coefficient-line}
Let $\pi$ be an irreducible unitary representation of a second
countable unimodular real Lie group $H$, with square-integrable
coefficients satisfying Schur orthogonality of formal degree $d_\pi$.
Suppose $C\in L^1(H)$. In any strongly continuous unitary
representation $\sigma$ on a separable Hilbert space,
$P=\sigma(d_\pi\overline C)$ is an orthogonal projection and
$P\sigma(h)P=C(h)P$. Each non-zero $w\in\operatorname{im}P$
generates a copy of $\pi$ with $e$ corresponding to $w/\|w\|$.
On this copy
\[
 \|\sigma(\beta)v\|\le d_\pi^{-1/2}\|\beta\|_2\|v\|
                    \qquad(\beta\in L^1\cap L^2).
\]

Suppose $H=\Un(J)$, $J=J^*=J^{-1}$, and take a real
Hilbert--Schmidt orthonormal basis $E_b$ of its Lie algebra, the
first $a_0$ vectors skew-Hermitian and the others Hermitian.
Suppose $e$ is smooth, its compact orbit spans a finite-dimensional
space on which the first $a_0$ differentials have norms at most
$K_0$, and the Casimir
$\sum_{b>a_0}E_b^2-\sum_{b\le a_0}E_b^2$ acts by $c_H\in\R$.
For any word $B$ of length $l$ in these vectors and any finite
family $w_i\in\operatorname{im}P$ the derivatives exist and
\[
 \sum_i\|\sigma(\beta)d\sigma(B)w_i\|^2
 \le\frac{\|\beta\|_2^2}{d_\pi}
       \bigl(2a_0(K_0+2l)^2+|c_H|\bigr)^l\sum_i\|w_i\|^2 ,
\]
with factor one for the empty word.
\end{lemma}

\begin{proof}
For $p=d_\pi\overline C$, inversion gives $p^*=p$ and coefficient
orthogonality gives $p*\delta_h*p=C(h)p$. Taking $h=1$ proves
idempotence. The compression identity identifies the Gram matrices
of $\sigma(g_1)w/\|w\|$ and $\pi(g_1)e$, hence their closed cyclic
spans. Testing against a unit vector in this span and applying
Cauchy--Schwarz to the coefficient integral gives the first bound.
The span of derivatives of order at most $i$ of the compact orbit
is a compact-group quotient of the tensor products of that orbit
span with up to $i$ copies of the complexified adjoint module.
Since $\|[E_b,X]\|\le2\|X\|$ for $b\le a_0$, the compact
differentials there have norm at most $K_0+2i$ (take the orthogonal
complement of the kernel and use polar decomposition). Pairing the
Casimir with $v$ gives
$\sum_b\|d\pi(E_b)v\|^2
=2\sum_{b\le a_0}\|d\pi(E_b)v\|^2-c_H\|v\|^2$.
Iterate and apply the first bound in each cyclic span separately.
\end{proof}

At $\sigma\in\Phi$ attach to the $k-1$ short and $m$ long
coordinates respectively the entries
\[
 \tfrac{k-2}{2}-s\quad(0\le s<k-1),\qquad
 -\kappa(\sigma)-(a'+1)\Delta_r\quad(0\le a'<m).
\]
Write $\beta$ for an entry of this list. At stage $i$, $0\le i\le m$,
the space $W^{(i)}$ has these coordinates and $it$ further positive
coordinates. All norms are $1$ except that the long coordinate $a'>i$
has norm $(-1)^{a'+i}$. To the list adjoin, for $1\le j\le i$,
the intervals
\[
 -w_j(\sigma)+\tfrac{t-1}{2},\ldots,
 -w_j(\sigma)-\tfrac{t-1}{2}
\]
in steps of $-1$, then lower the whole list by $1/2$ if $i$ is odd.
These are the Harish-Chandra parameters of $\pi_i$, with the
signatures just specified. Use the highest unit vector of the lowest
compact type in decreasing parameter order, and write $C_i,d_i$
for its coefficient and formal degree, taking products over $\Phi$.

At stage zero let $Y$ be the $L^2$ space fixed by the real projector
and of principal level at the marks and full lattice level elsewhere.
Put $\mathcal G=\prod_{w\in S}\GL_r(k_w)$, acting by right
translation, with $S$ the marks selected by $\alpha_0$. We recall
the finite projection explicitly. In Green's parametrisation
\cite{Green55} use the characters labelled by monic squarefree
polynomials of degree $r$ with non-zero constant term. Exclude
labels having a $q_2$-th root of unity in $k_w$ as a root. Above
each $p_i$ require at least one irreducible label whose roots have
order $|k_w|^r-1$. Sum the central character idempotents of the
resulting tuples to obtain $e_{\rm good}$. Put
$V=e_{\rm good}Y$, $D=\dim V$.

The primitive factor is cuspidal. Indeed the corresponding label
is irreducible. A proper constant term, restricted at this place
to the integral group after parabolic decomposition, would give
a functional invariant under the unipotent radical of a proper
finite parabolic. Thus it vanishes. We use the finiteness and
rapid decrease of these fixed-type cuspidal spaces
\cite[Theorem~8.4]{BorFin}, \cite[Theorem~A]{MS12}.

\subsection*{The two families}

Identify the signed space $W^{(0)}$ rationally with the initial
space of Section~\ref{ch3:sec-lattices}. First translate the real
frame of the initial forms to the image of the ordered signed frame,
transporting $V$ and its projector with it. At finite places choose
$a_0$ carrying the image of the signed lattice to the prescribed
lattice, including the two components above $N$, and put
$j_0=R(a_0^{-1})$ after identification. These isometries are fixed
for all twists. The finite choice exists by
Lemma~\ref{ch3:lem-local-lattices} and is the identity almost
everywhere.

\begin{definition}[The chain]\label{ch3:def-chain}
Let $R_\theta$ be the product of the residue fields at the fixed and
auxiliary marks. With $h_i=r+it$ put
\[
 a_{\theta,i}=\#\GL_{h_{i-1}}(R_\theta)\mathcal T_{\varphi_i},
 \qquad
 \Theta_\theta=a_{\theta,m}\cdots a_{\theta,1}j_0 .
\]
The pair for $a_{\theta,i}$ is $(W^{(i-1)},W^{(i)})$ with
prescription $A_i$ of Definition~\ref{ch3:def-characters}.
At all marks use the indicator of the integral matrices reducing
to the inclusion $\binom{1_{h_{i-1}}}{0}$, elsewhere the lattice
vacuum. At infinity take a non-zero polynomial Gaussian on the
minimum-degree joint highest harmonic line for
$\pi_{i-1}^{\vee},\pi_i$, transporting the source by inverse
transpose. Its normalisation is fixed once for all, with
\begin{equation}\label{ch3:eq-joint-line}
 \omega(d_{i-1}C_{i-1},1)\varphi_{i,\infty}
 =\omega(1,d_i\overline{C_i})\varphi_{i,\infty}\ne0 .
\end{equation}
\end{definition}

For clarity, the genuine source entries are $\beta+w_i$ with
$\beta$ now ranging over the inherited list before lowering.
The source shift is $w_i+h_i/2-\lfloor h_i/2\rfloor$, cancelling
the preceding lowering. The negative genuine entries are precisely
the long coordinates $a'\ge i$. They change signature and the
centred interval of length $t$ enters the positive block. The target
shift is $-w_i-(i\bmod2)/2$. This is the separated correspondence
of \cite[Theorem~2.7(b) and Lemma~2.5]{Pau99}. The two projections
in \eqref{ch3:eq-joint-line} select the same joint line in the
discrete-series summand by joint harmonics and multiplicity one
\cite[Lemmas~3.3 and 4.1]{Howe89}.

Write $\Pi=\pi_m$. The terminal level $J_\theta$ is principal at
the fixed marks, upper block triangular modulo the auxiliary marks
with blocks $r,t,\ldots,t$, and maximal elsewhere. If $\beta_{i,v}$
is the residue character of $\xi_i$ and $B_{i,v}$ the $i$th
$t$-block, its character is
\[
 \kappa_\theta(b')=\prod_{v\in Q_\theta}\prod_{i=1}^m
                         \beta_{i,v}(\det B_{i,v}(b')) .
\]
Indeed $b'I\equiv Ia'$ for the inclusion $I$ and the inherited
block $a'$. Changing the source variable contributes the preceding
character times $\beta_{i,v}(\det b'/\det a')$. At a fixed mark
the same calculation gives
$a_{\theta,i}R(s)=R(\diag(s,1_t))a_{\theta,i}$.
Transferring the source projector through the bilinear integral
gives the unconjugated coefficient in \eqref{ch3:eq-joint-line}.
Thus, with $e$ the terminal vector viewed in the conjugate space,
\[
 \Theta_\theta(y)(ch)=\langle\overline\Pi(c)e,A_\theta(y)(h)\rangle,
 \qquad A_\theta(y)\in\mathrm{Alg}^{\kappa_\theta}
                                      (J_\theta,\overline\Pi).
\]
Indeed compact orthogonality recovers $A_\theta(y)(h)$ by integrating
$\Theta_\theta(y)(ch)\overline\Pi(c)e$ against probability Haar
and multiplying by $\dim\Pi$. Rational invariance gives the left
transformation law.

\begin{definition}[Comparison lifts]\label{ch3:def-comparison}
For $1\le j\le m$ let $W_j$ have the original $r$ entries, with
negative coordinates exactly the long coordinates $a'\ge j$.
Let $\mathcal G_j$ be its good space with these unshifted parameters
and the same finite levels as $V$. Put $T=E^{6r}=V''\perp V^\circ$
with the standard form and $\dim V''=r+9m+1$. The compact target
type $\pi'_j$ has parameters $\beta+w_j$ and the centred interval
of length $t$, all shifted by $m-j-r/2$. Use determinant factors
$(\xi_j u^{3r})^{-1}$ on the source and $u^{m-j}$ on the target.

Let $\mathsf M_0$ be the conjugate of $\pi'_j$ in the coefficient
module of the joint harmonics. Write $P_z$ for the polynomial
corresponding conjugate-linearly to $z\in\mathsf M_0$, using
$\overline X$ on positive source columns and $X$ on negative ones.
With the Gaussian pairing on coefficients define
\[
 \langle z,u_{\theta,j}(y)(h)\rangle
   =\mathcal T_{\varphi^{(z)}}y(h),\qquad
 \varphi^{(z)}_\infty=P_z(X)e^{-\pi\sum|X|^2}.
\]
Use the inclusion indicator at the fixed marks and the vacuum
away from all marks. At an auxiliary mark use
$\chi_{j,v}(\det X_{\rm top})^{-1}$ on integral matrices with
invertible top $r$-block modulo the prime, zero elsewhere, where
$\chi_{j,v}=\beta_{j,v}^{-1}$.
\end{definition}

Here $u_{\theta,j}$ takes values in
$\mathrm{Alg}^{\nu_{\theta,j}}(J'_\theta,\mathsf M_0)$, with
principal level at the marks, lower block triangular level $(r,t)$
at auxiliary marks and maximal level elsewhere. Indeed inverse
pullback changes the top block modulo the prime to
$b_{11}^{-1}X_{\rm top}$, giving
$\nu_{\theta,j}(b')=u^{m-j}(\det b')
\prod_{v\in Q_\theta}\chi_{j,v}(\det b'_{11,v})$.
At infinity all $\beta+w_j$ have the sign of their coordinate,
so the separated correspondence gives the indicated definite
target. The source projection selects its joint harmonic summand.
The conjugate-linear polynomial convention consequently gives the
conjugate representation on values. We use the hook-normalised
algebraic norm on this space.

\subsection*{Convergence and interchange}

We give the estimate which permits integration even when the
variable being integrated carries no cusp form. Denote rational
summation by $\vartheta$ and Heisenberg translation by $\rho$.

\begin{lemma}\label{ch3:lem-contracted}
In a rationally polarised symplectic space $M$ fix a non-zero
isotropic subspace $Z$ over $F$ and a finite Schwartz vector $b_f$.
Suppose the finite oscillator transforms of $b_f$ range over a
finite set, each killed by averaging $\rho$ over some compact
subgroup of $Z_f$. If $H\ge1$ and
\[
 \|\alpha_\infty\|+\|\alpha_\infty^{-1}\|\ll H^A,\qquad
 \|\alpha_\infty^{-1}|_{Z_\infty}\|\ll H^{-1},
\]
then for every $l\ge0$ there is a continuous Schwartz seminorm $p$
such that
$|\vartheta(\omega(\alpha)(v\otimes b_f))|\ll H^{-l}p(v)$.
For $H=1$ the first bound alone suffices, with the same finiteness
condition.
\end{lemma}

\begin{proof}
The rational positions meeting the finite supports lie in one
fractional lattice. Weighted Sobolev estimation of its sum uses
only $L^2$ norms of words of bounded length $M_0$ in coordinates
and derivatives. Oscillator covariance replaces each generator
$D(z)$ by $D(\alpha_\infty^{-1}z)$, giving growth $H^{AM_0}$.
Now insert $\rho(z)$ before summation. The resulting function on
$Z(F)\backslash Z(\mathbb A_F)$ has mean zero by the finite
average. A compact open finite stabiliser $L_f$ identifies its
periods at infinity with $Z(F)\cap L_f$ by additive approximation.
In lattice coordinates every derivative of order $s$ on $[0,s]^d$,
$d=\dim_\R Z_\infty$, costs $O(H^{-s})$ in addition to the growth
bound, since the transported translations stay bounded and $Z$
is isotropic. If $M_1$ averages over the unit cube, apply
$(1-M_1)^s$ at zero. This leaves the value unchanged and expresses
it by $s$ successive differences, bounded by the derivatives just
estimated. Take $s>AM_0+l$.
\end{proof}

\begin{lemma}\label{ch3:lem-surjective}
For a pair $(U,W)$ with $\dim W\le\dim U$, suppose a split factor
of $b_f$ is supported on surjections in either position half.
Uniformly for $g_1$ in a compact set and all adelic $h$,
\[
 |\Thker(v\otimes b_f;g_1,h)|\ll p(v).
\]
The bound is integrable over $[\Un(W)]$. It remains integrable
after integration against $|a'|^x d^\times a'\,dk$ for $x>0$,
$|a'|=\prod_i|a'_i|^2$, if $v=v(a',k)$ is a measurable family,
Schwartz in $a'\in\C^s$ in every Schwartz seminorm uniformly over
a compact parameter space of finite measure $dk$.
\end{lemma}

\begin{proof}
Adelic reduction theory gives finite volume and representatives
$\omega_1ak$ with compact outside factors, $\omega_1$ in the
minimal flag parabolic. There are no rational characters since
conjugation inverts the determinant. In a Witt basis the chamber
inequalities are $t_i\gg t_{i+1}$, $t_{\rm last}\gg1$ on the
isotropic lines, with reciprocal entries on their duals. Thus for
$H=\max(1,t_1)$ both norms are $O(H)$ and the inverse contracts
the first line $Ed_1$ by $O(H^{-1})$. In rank zero use compactness.
Finite transforms range over a finite set by smoothness. Take
$Z=\operatorname{Hom}_E(U,Ed_1)$. Its dual half at the split place
modulates by all entries of $d'X$ for a non-zero row $d'$.
These rows on the compact transformed support avoid zero by
surjectivity. A sufficiently large compact additive subgroup has
annihilator disjoint from them, so its average vanishes. The
preceding argument applies in either half. Finally each radial
integral is bounded by a constant times
$\int_0^\infty(1+t')^{-M}(t')^{2x}\,dt'/t'$ with $M>2x$.
\end{proof}

Here the reduction theorem used is that of Getz and Hahn,
\emph{An Introduction to Automorphic Representations}, Theorems
2.6.3 and 2.7.2 \cite{GH24}.

For the arrows the polynomial growth estimate in the first proof
suffices. In real position dimension $d_\sigma$ one may use words
of length $2d_\sigma+1$ by taking a weight of degree $d_\sigma+1$
and one derivative in each coordinate in Fourier inversion.
The lowest-type coefficients have the corresponding moments.
Indeed for opposite-sign gaps at least $b_0$ the bottom-layer
formula \cite[Theorem~6.4]{Sun06} bounds the coefficient in Cartan
coordinates by $\prod_i(\cosh t_i)^{-b_0}$. The Haar density is
$\ll\exp(2(n'-1)\sum t_i)$ in rank $n'$ with signature $(p,q)$.
Here $b_0=\Delta_r/2-t>4(r+mt)^2+1$ suffices for
$2d_\sigma+1+2(n'-1)\min(p,q)$. Thus the coefficient averages
pass through the integral by rapid decrease. Integrating the target
reproducing equation over a proper unipotent radical gives zero by
the vanishing of the discrete-series coefficient integrals along
its translates \cite{HC75}. This supplies rapid decrease for the
next arrow.

\begin{lemma}[Interchange]\label{ch3:lem-interchange}
For ranks $a',n'$ and determinant prescription
$s(\det h)/t'(\det g_1)$, interchange $(U,W)$ with $(W,U^-)$,
where the superscript negates the form, and use the prescription
$(t'^{-1}u^{n'},s^{-1}u^{a'})$. Assume the characters are trivial
on rational points and inert units. Adjoint transport $T_*$ in
corresponding rational polarisations gives
\[
 T_*\omega(g_1,h)T_*^{-1}=\omega'(h,g_1),\qquad
 \vartheta'T_*=\vartheta .
\]
With vacua off the marks and arbitrary marked matrix functions
$\Phi_w$, compare the integral over $[\Un(U)]$ with that over
$[\Un(U^-)]$ with real datum $T_{*,\infty}v$ and opposite-half data
$\Phi_w(X^{\mathsf T})$ in paired orthonormal frames. If either
integral converges absolutely, so does the other, and they agree
up to a unit scalar independent of $h$ and the $\Phi_w$. For square inverse determinant characters on
$\GL_{n'}(\cO_v)$ extended by zero one may use arbitrary integral
frames, allowing the scalar to depend on the characters.
\end{lemma}

\begin{proof}
Adjunction takes the Hom form to its negative conjugate, preserves
the alternating form and interchanges the actions and the unscaled
lattices. Pullback thus preserves rational summation. The two
Heisenberg intertwiners differ by a character. At split places
self-dual Fourier transformation changes $R$ to $R^{-\mathsf T}$
and $|\det R|^{-1/2}$ to $|\det R|^{1/2}$ by substitution.
The unit scalars agree since $\upsilon^{\mathrm c}=\upsilon^{-1}$
and $u(z/\bar z)=\upsilon(z)^2$. At inert places the scaled
lattice is preserved and the two vacuum coefficients are the same
$(-r_v)^{-j}$ by equality of indices. The character is trivial
on rational points by summation and hence at infinity by density
in the Cayley chart. In the negated space multiply the basis by
$(-1,1)$ at a mark. Adjoint transport is then transpose in the
opposite half. For lattice scale $\alpha_v$ the remaining dilation
is the central translation $\bar\alpha_v/\alpha_v$ on $U^-$,
including its unitary Haar factor. Translation preserves absolute integrability and the quotient
integral. Lemma~\ref{ch3:lem-surjective} supplies convergence under
its rank and support hypotheses. Integral frame changes contribute
only unit determinants in the square character case.
\end{proof}

\subsection*{The real frame and the finite slices}

\begin{lemma}\label{ch3:lem-real-frame}
Let $J$ be nonsingular Hermitian and $X_0$ a rectangular frame
with $J_0=X_0^*JX_0$ nonsingular. Put $H=\Un(J)$,
$H_0=\Un(J_0)$, $W_0=\operatorname{im}X_0$. There is a globally
smooth $k(X)\in H$, $k(X_0)=1$, with
$X=k(X)X_0C(X)$ near $X_0$, $C$ smooth invertible and
$C(X_0)=1$. Choose a smooth extension $\gamma$ of inversion near
$J_0$ and a non-negative smooth cutoff $\sigma$ compactly supported
near $X_0$, equal to one there. Put
\[
 Y(X)=X\gamma(X^*JX)X^*JX_0,\quad Z(X)=k(Y(X))^{-1}X,\quad
 \rho_0(h)=\sigma(Y(h^{-1}X_0)).
\]
For a smooth Fr\'echet representation $\Omega$ of $H$, a vector
$v$ and an integer $e\ge0$, the function
\[
 F_v(X)=\sigma(Y(X))\sigma(Z(X))
 \overline{\det(J_0^{-1}X_0^*JZ(X))}^{\,e}\Omega(k(Y(X)))v
\]
is smooth and compactly supported on frames of Gram form congruent
to $J_0$. For each $h$ there is a block isometry $p$ preserving
$W_0,W_0^\perp$, independent of $B$, such that for every invertible
$B$
\[
 \Omega(ph)F_v((ph)^{-1}X_0B)
       =\rho_0(h)\sigma(X_0B)\overline{\det B}^{\,e}.
       \,v
\]
Here $\rho_0=1$ near the identity.
\end{lemma}

\begin{proof}
Project a fixed complementary frame orthogonally off $X$ and
normalise each Gram block $Q$ near its initial value $D'$ by
$(D'^{-1}Q)^{-1/2}$, using the binomial series. This gives $k$
locally, extended by contracting the argument to $X_0$ with a
cutoff. Cut off inversion likewise and take $\sigma$ supported
where both constructions apply. For $A=h^{-1}X_0$ and
$\rho_0(h)\ne0$, $Y(A)$ spans $\operatorname{im}A$, so
$A=k(Y(A))X_0u_0$ with $u_0\in H_0$. Take
$p=(hk(Y(A)))^{-1}$, acting by $u_0$ on $W_0$, and otherwise
$p=1$. Where $B^*J_0B$ lies in the inversion neighbourhood,
the projection defining $Y$ is unchanged by right basis change.
Thus $Y=Y(A)$ and, on the non-zero part, $Z=X_0B$. Outside
that neighbourhood both cutoffs in the identity force vanishing.
Compactness follows from $X=k(Y)Z$ with both arguments in the
cutoff support.
\end{proof}

At a split place write $O,\pi,\mathbf k,q$ for the local data,
$\tau$ for a non-trivial residue unit character and $\Psi$ for an
additive character of conductor $O$. Give $O$ volume one and put
\[
 D_n(X)=\mathbf1_{\GL_n(O)}(X)\tau(\overline{\det X})^{-1},
 \quad G_\tau=q^{-1}\sum_{z\in\mathbf k^\times}
                  \tau(z)^{-1}\Psi(z/\pi),\quad
 \Phi(a',c)=\mathbf1_{O^\times}(a')\mathbf1_{O^\times}(\pi c)
             \frac{\tau(\overline{\pi c})}{\tau(\bar a')}.
\]
Character expressions are extended by zero off their support and
$D_0=1$.

\begin{lemma}\label{ch3:lem-finite-slices}
For an upper triangular block matrix with diagonal $a',M,t'$ or
$t',M,a'$, $M$ of size $n$, integrate $D_{n+2}(PXQ)$ against
$\Psi(ct')$ in $t'$ and any free subset of the outer off-diagonal
entries, setting the others to zero. For $P,Q\in\GL_{n+2}(O)$ the
answer is $D_{n+2}(PQ)D_n(M)G_\tau\Phi(a',c)$.

More generally take $n\ge r'\ge0$, $p\in\Mat_{n-r',n}(O)$ and
$f_p(X)=D_{n+2}(P\binom{(0\,p\,0)}{X}Q)$, where
\[
 X=\begin{pmatrix}d'&H&z\\ U'&Y&B\\v&W&e'\end{pmatrix}
\]
has middle block $r'\times n$. In the positive slice fix the first
column at $(a',0,0)^{\mathsf T}$, transform the last at $(0,0,c)$,
then put $W=0$ and transform $H$ at zero. In the negative slice
fix the last row at $(0,0,a')$, transform the first at $(c,0,0)$,
then put $U'=0$ and transform $B$ at zero. Both answers are
\[
 \tau\bigl(\overline{(-1)^{n-r'}\det(PQ)}\bigr)^{-1}
 D_n\binom pY\,G_\tau\Phi(a',c).
\]
Both vanish on either axis. Moreover $f_p$ is fixed by
$f(X)\mapsto\tau(\overline{\det k_0})^{-1}f(k_0^{-1}X)$ for
$k_0\in\GL_{r'+2}(O)$.
\end{lemma}

\begin{proof}
In hyperbolic coordinates the trace pairing interchanges the two
outside rows and the two outside columns, fixing the middle indices.
Thus the dual entries are respectively upper left and lower right,
giving kernels $\Psi(ce')$ and $\Psi(cd')$. Move the first row of
$X$ across the $n-r'$ fixed rows. This accounts for the sign and
leaves the triangular calculation with $M=\binom pY$. All free
off-diagonal integrals are one on the support. The remaining
integral over $O^\times$ of $\tau(\bar t')^{-1}\Psi(ct')$ vanishes
for integral $c$ by character orthogonality and for
$\operatorname{ord}(c)<-1$ by averaging on residue cosets.
Otherwise substitution by $\pi c$ gives $\tau(\overline{\pi c})G_\tau$.
The asserted invariance follows by left multiplication of the
stacked matrix by $\diag(1_{n-r'},k_0^{-1})$.
\end{proof}

Finally let $\chi$ be a unitary Hecke character unramified off
$S'\cup\bar S'$, with $S'$ a set of disjoint split halves and
local characters $\lambda_w(a'/c)$ there, restricting on units to
the non-trivial $\tau_w$. Use $\Phi_w$ above at these pairs and
integral indicators elsewhere, forming $\Phi_f$. Give multiplicative
units mass one. With $L^{S'}$ the Euler product outside these pairs,
for $\Real s>1$ we have
\begin{equation}\label{ch3:eq-finite-zeta}
 \prod_{w\in S'}G_{\tau_w}
 \int_{\mathbb A_{E,f}^\times}\Phi_f(z)\chi_f(z)|z|_f^s\,d^\times z
 =\varepsilon L^{S'}(s)\prod_{w\in S'}q_w^{s-1/2},
 \quad
 \varepsilon=\prod_{w\in S'}q_w^{1/2}G_{\tau_w}\lambda_w(\pi_w).
\end{equation}
Indeed the paired integral is $\lambda_w(\pi_w)q_w^s$ and the
others are geometric series, absolutely majorised in product by
$\zeta_E(\Real s)$. Squaring the Gauss sum and grouping by the
ratio of the two indices gives $q_w$ before normalisation, so
$|\varepsilon|=1$.

We use Tate's functional equation and complex local factors
(\emph{Fourier Analysis in Number Fields and Hecke's Zeta-Functions},
1967) \cite{Tate67}.

\begin{lemma}\label{ch3:lem-comparison-scalar}
Suppose $\chi(z)=\nu(z/\bar z)$ with positive integral circle
weights $\mu_\sigma$ and conductor support exactly
$S'\cup\bar S'$. For $0\le k'\le\min\mu_\sigma$ integral,
$L^{S'}$ is holomorphic near $(-k',\infty)$ and non-zero at every
integer there. Put
\[
 l^\sharp(x)=|L^{S'}(x)|\prod_{w\in S'}q_w^{x-1/2},\qquad
 l(e)=\prod_{w\in S'}q_w^{e^2}\prod_{i=1}^e|L^{S'}(i)|^2
 \quad(e\ge0),\qquad l(-e)=l(e)^{-1}.
\]
Then $l(e+1)/l(e)=l^\sharp(\max(e+1,-e))^2$ for all integers $e$.
If a real-analytic function on this interval equals
$\varepsilon P(x)B(x)L^{S'}(x)I'$ for $x>1$, with $P,B$ positive
real-analytic there and throughout the interval, $\varepsilon\ne0$
and $I'$ constant, its vanishing at $e+1$, $e\ge-k'$, forces $I'=0$.
\end{lemma}

\begin{proof}
The angular exponents are $2\mu_\sigma$, so the completed function
is entire and the gamma factors $\Gamma(s+\mu_\sigma)$ are regular
and non-zero on the interval. At $1$ non-vanishing follows by
applying $3+4\cos t+\cos2t\ge0$ to the Euler logarithms of
$\zeta_E^3|L(\,\cdot\,,\chi)|^4|L(\,\cdot\,,\chi^2)|$ on the real
axis above $1$. A zero would outweigh the triple pole, since
$\chi^2$ still has non-trivial angular component. The functional
equation with the inverse character now treats the non-positive
integers. Exact conductor support ensures that no further Euler
factor has been removed. Division gives the ratio for $e\ge0$
and reciprocity gives it for $e<0$. Real-analytic continuation
and non-vanishing at $e+1$ give the last assertion.
\end{proof}
\section{Heights, the three theorems and the main inequality}
\label{ch3:sec-heights}

We shall compare two estimates for the Gram determinant of a family
of forms at the end of the chain. Its conjugates are bounded above
by the sizes of the forms. A lower bound comes from integrality,
but with one complication. At each finite place we shall test
integrality after twisting the chain, and the twist may vary with
the place. We must therefore keep track of the change in the
determinant under twisting. Once this is done, the comparison is
the product formula for a single algebraic number.

\subsection{Heights of families}

Write $\Emb$ for the set of embeddings $\sigma\colon\Qb\to\C$,
acting on vectors and matrices entrywise. For each prime $\ell$
fix an algebraic closure $\Qb_\ell$ of $\Q_\ell$, with
$|\ell|_\ell=\ell^{-1}$. Let $\Places$ be the set of pairs
$\iota=(\ell,i)$ with $i\colon\Qb\to\Qb_\ell$ an embedding. Write
\[
 \ell(\iota)=\ell,\qquad |z|_\iota=|i(z)|_\ell,\qquad
 \bar\iota=(\ell,i\circ\mathrm c),
\]
where $\mathrm c$ denotes complex conjugation. In particular
$|z|_{\bar\iota}=|\bar z|_\iota$.

\begin{definition}\label{ch3:def-height}
A \emph{family} is a map $\Places\to\Qb$, written
$\iota\mapsto z_\iota$. It has \emph{height at most $h$}, for
$h\in\R$, if there are $H\in\Qb^\times$, $\alpha\in\R$ and
real numbers $e_\ell\ge0$ such that
\begin{equation}\label{ch3:eq-height}
 \begin{aligned}
 |\sigma(H)|&\le e^\alpha &&(\sigma\in\Emb),\\
 |Hz_\iota|_\iota&\le\ell^{e_\ell} &&(\iota=(\ell,i)\in\Places),\\
 \alpha+\sum_{\ell\in S}e_\ell\log\ell&\le h
                        &&(S\text{ a finite set of primes}).
 \end{aligned}
\end{equation}
\end{definition}

The same multiplier $H$ must serve at every place, but each
$z_\iota$ is measured only at its own place. We shall write
$\sum_\ell e_\ell\log\ell$ for the supremum of the finite sums
in \eqref{ch3:eq-height}. The height bound may be negative.

\begin{lemma}\label{ch3:lem-height}
If $z,z'$ have heights at most $h,h'$, their pointwise product
has height at most $h+h'$. In particular $z^s$ has height at most
$sh$ for every integer $s\ge0$.

If $z\in\Qb^\times$, the constant family $z$ has height at most
$h$ and $|\sigma(z)|\le e^{c'}$ for all $\sigma\in\Emb$, then
\[
                         h+c'\ge0 .
\]
\end{lemma}

\begin{proof}
For the product take $HH'$, $\alpha+\alpha'$ and $e_\ell+e'_\ell$
in \eqref{ch3:eq-height}. For the zeroth power take $H=1$ and all
the bounds zero.

For the second assertion put $L=\Q(H,z)$, $s=[L:\Q]$ and
$q=N_{L/\Q}(Hz)\ne0$. The norm is the product over the $s$
embeddings of $L$ into $\C$, or equally into $\Qb_\ell$, and
each such embedding extends to $\Qb$. Thus
\[
 \log|q|\le s(\alpha+c'),\qquad
 \log|q|_\ell\le s e_\ell\log\ell .
\]
Taking $S$ to be the finite set of primes with $|q|_\ell\ne1$,
the product formula \cite[Chapter~III]{Neukirch99} gives
\[
 0=\log|q|+\sum_{\ell\in S}\log|q|_\ell
 \le s\left(\alpha+c'+\sum_{\ell\in S}e_\ell\log\ell\right)
 \le s(h+c').
\]
\end{proof}

\subsection{Twisted Gram determinants}

Let $n,\tilde n\ge0$ be integers with $D=n+\tilde n\ge1$.
Let $G\in\Mat_M(\Q)$ be symmetric positive definite, and write
$\langle v,w\rangle_G=\bar v^{\mathsf T}Gw$ on $\C^M$.
Take $v_1,\ldots,v_D\in\Qb^M$ linearly independent over $\C$.
The first $n$ vectors are the ones whose Gram determinant we wish
to estimate. The others complete the family and may be much larger.

Let $\cT$ be a set of twists containing $1$, with a specified
subset of twists allowed at each prime $\ell$. For every
$\theta\in\cT$ take $P_\theta\in\GL_D(\Qb)$, with
\[
               P_1=(\langle v_j,v_k\rangle_G)_{j,k\le D},
\]
and subsets $\Lambda_{\theta,\iota}\subseteq\Qb^D$ for all
$\iota\in\Places$. Finally choose $\theta_\iota\in\cT$ allowed
at $\ell(\iota)$ and $\gamma(\theta)\in\Qb^\times$ for each
$\theta\in\cT$. In the application $P_\theta$ is the Gram
matrix for the twisted lift and $\Lambda_{\theta,\iota}$ consists
of the combinations of the basis which become integral under that
lift. No module structure on these subsets is needed.

\begin{proposition}[Product-formula inequality]
\label{ch3:prop-twisted}
Suppose the following conditions hold with real numbers
$c,\delta,b_1,b_2,b_3$.
\begin{enumerate}
\item\label{ch3:cond-pair}
\emph{Integral pairing.} For every $\iota=(\ell,i)$, every
$\theta$ allowed at $\ell$, and all
$\lambda\in\Lambda_{\theta,\bar\iota}$,
$\lambda'\in\Lambda_{\theta,\iota}$,
\[
                 |\bar\lambda^{\mathsf T}P_\theta\lambda'|_\iota
                 \le1 .
\]
\item\label{ch3:cond-covolume}
\emph{Covolume.} For every $\sigma\in\Emb$,
\[
 \det\bigl(\langle\sigma(v_j),\sigma(v_k)\rangle_G\bigr)_{j,k\le n}
 \le e^c .
\]
The empty determinant is one.
\item\label{ch3:cond-short}
\emph{Size of the complement.} For every $\sigma\in\Emb$ and
$n<j\le D$ we have $\|\sigma(v_j)\|_G^2\le e^{b_1}$.
\item\label{ch3:cond-index}
\emph{Index.} There are $e_\ell\ge0$ with
$\sum_\ell e_\ell\log\ell\le\delta$ such that for each
$\iota=(\ell,i)$ there is a matrix $u\in\Mat_n(\Qb)$ with
$|\det u|_\iota\ge\ell^{-e_\ell}$ and
\[
 (u_{j1},\ldots,u_{jn},0,\ldots,0)\in\Lambda_{\theta,\iota}
 \qquad(1\le j\le n)
\]
for every $\theta$ allowed at $\ell$.
\item\label{ch3:cond-integral}
\emph{Integral complement.} For every $\iota=(\ell,i)$, every
$\theta$ allowed at $\ell$ and every $n<j\le D$,
$\gamma(\theta)\mathbf e_j\in\Lambda_{\theta,\iota}$, where
$\mathbf e_j$ is the $j$-th coordinate vector.
\item\label{ch3:cond-denominator}
\emph{Denominators.} The family
$\iota\mapsto(\gamma(\theta_\iota)
                    \overline{\gamma(\theta_\iota)})^{-1}$
has height at most $b_2$.
\item\label{ch3:cond-volume}
\emph{Volume.} The family
$\iota\mapsto\det P_1/\det P_{\theta_\iota}$
has height at most $b_3$.
\end{enumerate}
Then
\begin{equation}\label{ch3:eq-twisted}
                c+2\delta+\tilde n(b_1+b_2)+b_3\ge0 .
\end{equation}
\end{proposition}

Here $c$ bounds the logarithm of the squared covolume. The index
condition permits a change of the first $n$ rows at each $\iota$,
at a cost measured by the determinant of the change. One matrix
must work for all twists allowed at the underlying prime.

\begin{proof}
Put $z=\det P_1$. This is a positive algebraic number by rationality
of $G$ and independence of the vectors. We first bound all its
conjugates. An embedding $\sigma$ need not commute with complex
conjugation. Put $\sigma'=\mathrm c\circ\sigma\circ\mathrm c$,
so that $\sigma(\bar a)=\overline{\sigma'(a)}$. Then
\begin{equation}\label{ch3:eq-mixed-gram}
 \sigma(z)=
 \det\bigl(\langle\sigma'(v_j),\sigma(v_k)\rangle_G\bigr)_{j,k\le D}.
\end{equation}
For $\tau\in\Emb$ let $Q_\tau$ be the Gram matrix of the
$\tau(v_j)$. The determinant on the right of
\eqref{ch3:eq-mixed-gram} is the inner product of the exterior
products of the two families in $\bigwedge^D\C^M$, with its
induced Hermitian form. Indeed, in an orthonormal basis the
coordinates of each exterior product are the maximal minors of
the matrix of its columns, and the assertion follows by
Cauchy--Binet. Thus Cauchy--Schwarz gives
\[
                  |\sigma(z)|^2\le\det Q_{\sigma'}\det Q_\sigma .
\]
For either embedding, Fischer's inequality bounds the determinant
by the product of the determinants of the two diagonal blocks of
sizes $n,\tilde n$. Hadamard's inequality bounds the second by
the product of its diagonal entries
\cite[Theorems~7.8.5 and~7.8.1]{HJ13}. Conditions
\ref{ch3:cond-covolume} and~\ref{ch3:cond-short} therefore give
\begin{equation}\label{ch3:eq-gram-arch}
                       |\sigma(z)|\le e^{c+\tilde n b_1}.
\end{equation}

At a finite place $\iota=(\ell,i)$ put $\theta=\theta_\iota$.
Take the matrices $u,u'$ of condition~\ref{ch3:cond-index} at
$\iota,\bar\iota$ respectively, and form
\[
 w=\diag(u,\gamma(\theta)1_{\tilde n}),\qquad
 w'=\diag(u',\gamma(\theta)1_{\tilde n}).
\]
We use the \emph{same} twist in both matrices. It is allowed at
the prime underlying both places, whether or not
$\theta_{\bar\iota}=\theta_\iota$. By
\ref{ch3:cond-index} and~\ref{ch3:cond-integral} the rows of $w$
belong to $\Lambda_{\theta,\iota}$ and those of $w'$ to
$\Lambda_{\theta,\bar\iota}$. The matrix of their pairings is
\[
                       \overline{w'}P_\theta w^{\mathsf T}.
\]
Every entry is integral at $\iota$ by~\ref{ch3:cond-pair}, hence
so is the determinant. On putting
\[
 A_\iota=(\gamma(\theta)\overline{\gamma(\theta)})^{\tilde n}
                                      \det P_\theta
\]
we obtain
\[
 |\overline{\det u'}|_\iota\,|A_\iota|_\iota\,|\det u|_\iota
 \le1 .
\]
Both outside factors are at least $\ell^{-e_\ell}$, since
$|\overline{\det u'}|_\iota=|\det u'|_{\bar\iota}$. Thus
$|A_\iota|_\iota\le\ell^{2e_\ell}$. Taking $H=1$, $\alpha=0$
and the exponents $2e_\ell$ in \eqref{ch3:eq-height} shows that
$A$ has height at most $2\delta$. This accounts for the two
occurrences of the index.

Finally the constant family $z$ is the product
\[
 z=A_\iota
   \bigl(\gamma(\theta_\iota)
              \overline{\gamma(\theta_\iota)}\bigr)^{-\tilde n}
   \frac{\det P_1}{\det P_{\theta_\iota}} .
\]
By \ref{ch3:cond-denominator}, \ref{ch3:cond-volume} and
Lemma~\ref{ch3:lem-height} its height is at most
$2\delta+\tilde n b_2+b_3$. Applying the same lemma with
\eqref{ch3:eq-gram-arch} proves \eqref{ch3:eq-twisted}.
\end{proof}

\subsection{The common term and the forms of the chain}

Return to Definition~\ref{ch3:def-data}. The jets at the weights
$\kappa(\sigma)$ occur with multiplicity $k$ at each of the $m$
steps. Their contribution to the logarithm of the squared norm,
after allowance for divisibility, is
\begin{equation}\label{ch3:eq-common-term}
 U=\sum_{\sigma\in\Phi}
   \bigl(\Sinf(\kappa(\sigma))-\Sfin(\kappa(\sigma),\sigma)\bigr),
 \qquad \mathcal H=mkU ,
\end{equation}
where $\Sinf(j)=\log(j!)+j(G_E-\ell_d)$. Recall the quantities
\[
 \cE=fa\cL^4,\qquad I=10\log(1+2b^2)\,fa\cL^3,\qquad
 B_0=\frac{fa\cL^3}{mk}.
\]
We shall need the sign of the common term when the short forms
fall a little short of spanning.

\begin{lemma}\label{ch3:lem-common-positive}
For all sufficiently large $x$, uniformly in the admissible tuple,
\[
 U\ge(18\cL-2-|\ell_d|)\sum_{\sigma\in\Phi}\kappa(\sigma)
 \ge0 .
\]
In particular $\mathcal H\ge0$.
\end{lemma}

\begin{proof}
We have $G_E\ge20\cL-\log(2\pi)\ge20\cL-2$. On the other hand
$a/x_1\le\kappa(\sigma)\le b$, so the ramp in
$\Sfin(\kappa(\sigma),\sigma)$ vanishes unless $n<x_1/x$.
Since $0\le\Lambda_K(n)\le2\Lambda(n)$, Mertens' estimate
of H.~L.~Montgomery and R.~C.~Vaughan
[\emph{Multiplicative Number Theory I} (2007), Theorem~2.7]
\cite{MV07} gives
\[
 \Sfin(\kappa(\sigma),\sigma)
 \le2\kappa(\sigma)\sum_{n\le x_1}\frac{\Lambda(n)}n
 \le2\kappa(\sigma)(\log x_1+O(1))
 \le2\kappa(\sigma)\cL .
\]
The last inequality follows from $\log x_1\le x^{\epsilon/6}$
and $\cL>x^\epsilon$. Subtract from the lower bound
$\Sinf(j)\ge j(20\cL-2-|\ell_d|)$ and sum over $\Phi$.
\end{proof}

We describe the data common to the three theorems. At the marks
use the half selected by $\alpha_0$, as in
Definition~\ref{ch3:def-characters}. Write
\[
 \mathcal G=\prod_{w\mid p_0p_1,\ w\ {\rm marked}}\GL_r(k_w)
\]
for the residue group acting by right translations on the initial
coefficient-line space $Y$. Denote this action by $R(s)$, let
$V=e_{\rm good}Y$ and put $D=\dim V$. We use the real frame of
the chain throughout, transporting $Y,V$ and the maps into them
by the same right translation. This is an isometry commuting
with $\mathcal G$.

Let $P\colon\mathcal S\to Y$ be the normalised Poincar\'e map
from the space of Proposition~\ref{ch3:prop-initial-forms}, and
write $D_X=\dim\mathcal S\le D_X^0:=\dim\mathcal S_0$. The construction of $P$ and the
normalisation of its forms enter the proof of Theorem~A. The
first $n$ members of our basis $y_1,\ldots,y_D$ of $V$ have
the shape
\begin{equation}\label{ch3:eq-short-forms}
             y_j=q_* R(s_j)e_{\rm good}P(\varphi_j),
             \qquad s_j\in\mathcal G,\quad \varphi_j\in\mathcal S .
\end{equation}
Here the $\varphi_j$ are drawn from the algebraic spanning set
of initial forms, and $q_*>0$ is a common rational factor
supported on $N$ and the primes below $x_1$ which do not split
in $K$. The remaining $\tilde n=D-n$ members are chosen with
much cruder estimates.

Take $\cT=\{1\}\cup\{\theta_\iota:\iota\in\Places\}$ with the
ramification and avoidance conditions of
Definition~\ref{ch3:def-characters}. For each $\theta\in\cT$
use $\xi_j=\xi_0(\rho\theta)^j$ in the chain
$\Theta_\theta$ of Definition~\ref{ch3:def-chain}. Write
$A_\theta(y)$ for its terminal form in algebraic coordinates.
In our convention the passage from the scalar coefficient to the
vector is given by
\[
 \Theta_\theta(y)(ch)
       =\langle\overline\Pi(c)e,A_\theta(y)(h)\rangle ,
\]
where $c$ is the real argument, $h$ the finite argument and $e$
the chosen unit vector in the conjugate coefficient space. Thus
$A_\theta$ is linear in $y$. For each highest weight $\lambda$ of the conjugate terminal type,
put $c=\lambda_{\rm last}$ and take the lattice $\det^c$ tensored
with the integral Schur module of partition $\lambda-c\mathbf1$
in its standard tableau basis, transposing the partition in the
convention of \cite[\S II.2, Theorem~II.2.16]{ABW82}. The pairing induced
by rational tensor symmetrisation, with determinant generator of
norm one, has rational Gram matrix, and functoriality gives lattice
preservation by every integral matrix with integral inverse.
The coordinates $v_j$ list the
values of $A_1(y_j)$ at class representatives. With the algebraic
norm of \eqref{ch3:eq-algebraic-norm} put
\begin{equation}\label{ch3:eq-chain-gram}
 (P_\theta)_{jk}=\langle A_\theta(y_j),A_\theta(y_k)\rangle ,
 \qquad (P_1)_{jk}=\bar v_j^{\mathsf T}Gv_k .
\end{equation}
Here $G$ is the rational block diagonal matrix of the norm in
the chosen coordinates, including the stabiliser weights.

For $\iota=(\ell,i)$ let $\Lambda_{\theta,\iota}$ consist of the
$\lambda\in\Qb^D$ for which
$A_\theta(\sum_j\lambda_j y_j)$ has integral tableau coordinates
at $\iota$ at one representative of each class integral above
$\ell$. Integrality of a representative means that both its matrix
and its inverse are integral there. Such representatives exist
by Lemma~\ref{ch3:lem-unitary-approximation}. If $h'=\eta hu$
is another, with $\eta$ rational and $u$ in the terminal level,
then $\eta=h'u^{-1}h^{-1}$ and its inverse are integral above
$\ell$. The tableau action of each is integral at $\iota$, and
the level character takes root-of-unity values. The test is
therefore independent of the representatives.

\subsection{The three theorems}

Fix $18480\mid q_0$, a prime $d\equiv q_0/2-1\pmod{q_0}$ and
$0<\epsilon<1/100$. The following assertions are to hold for
every sufficiently large integer $x$, with thresholds depending
only on $q_0,d,\epsilon$, and for every admissible tuple at
$(\epsilon,x)$. Their choices are simultaneous. For each such
tuple there must be a level prime $N$ in
\eqref{ch3:eq-level-window}, a choice of the twists above and
a single basis \eqref{ch3:eq-short-forms} with its complement,
giving the data of Proposition~\ref{ch3:prop-twisted}. In
particular $v_j\in\Qb^M$ are independent and every $P_\theta$
is algebraic and nonsingular. The assertion about translates
in Theorem~B holds for every level prime. Theorems~A and~C
use the same level, the same selected forms and the same twists.
Their proofs, together with that of Theorem~B, occupy Chapters~4
to~8.

\begin{theorem}[A, short forms]\label{ch3:thm-A}
For the first $n$ members of the basis, at every
$\sigma\in\Emb$,
\begin{equation}\label{ch3:eq-A-size}
 \|\sigma(v_j)\|_G^2\le
 \exp\bigl(h_0+\cE-fa\cL^3\bigr)\qquad(1\le j\le n),
\end{equation}
where, as in \eqref{ch3:eq-h0},
\[
 h_0=m\sum_{\tau\in\Phi_a}\bigl(\Sinf(a)-\Sfin(a,\tau)\bigr)
                     +\mathcal H-\#\Phi_a\,a\log N .
\]
Condition~\ref{ch3:cond-index} of
Proposition~\ref{ch3:prop-twisted} holds with $\delta=DI$.
\end{theorem}

The rational factor in \eqref{ch3:eq-short-forms} removes the
divisibility supplied by the jets. The size estimate retains
$fa\cL^3$ in reserve for the error in the choice of level. For
the index, the allowance for one translate is $2fa\cL^3$ per
dimension of $\mathcal S_0$. This explains the need to bound the
number of translates as well as the dimension they span.

\begin{theorem}[B, enough forms]\label{ch3:thm-B}
For every level prime $N$ we have $D\ge1$, and there is a set
$\mathcal T_0\subseteq\mathcal G$ such that
\begin{equation}\label{ch3:eq-B-translates}
 \begin{aligned}
 \#\mathcal T_0\,D_X&\le\#\mathcal T_0\,D_X^0\le5D\log(1+2b^2),\\
 \dim\sum_{s\in\mathcal T_0}R(s)e_{\rm good}P(\mathcal S)
                         &\ge(1-144b^{-4})D .
 \end{aligned}
\end{equation}
For the common construction the independent forms
\eqref{ch3:eq-short-forms} can be selected with
$s_j\in\mathcal T_0$ so that
\begin{equation}\label{ch3:eq-B-share}
                  n\ge1,\qquad \tilde n b^2\le4D .
\end{equation}
\end{theorem}

Indeed the first bound in \eqref{ch3:eq-B-translates} makes the
total index allowance $5D\log(1+2b^2)\cdot2fa\cL^3=DI$.
The distinction between the span in \eqref{ch3:eq-B-translates}
and the selected family matters because the integrality estimates
are needed on the latter. The small missing proportion in
\eqref{ch3:eq-B-share} will pay for the complement.

\begin{theorem}[C, integral forms are long]\label{ch3:thm-C}
For a suitable level prime $N$ and the common choices above,
there are $\gamma(\theta)\in\Qb^\times$ for $\theta\in\cT$ and
real numbers $b_1,b_2,b_3$ satisfying conditions
\ref{ch3:cond-pair}, \ref{ch3:cond-short},
\ref{ch3:cond-integral}, \ref{ch3:cond-denominator}
and~\ref{ch3:cond-volume} of
Proposition~\ref{ch3:prop-twisted}, with
\begin{equation}\label{ch3:eq-C}
            b_3+\tilde n(b_1+b_2)\le D(3\cE-\mathcal H).
\end{equation}
\end{theorem}

Here is how the estimates in Theorem~C fit together. Write
$Z_j(\theta)=\det(u_{\theta,j}^*u_{\theta,j})$ for the squared
volume of the comparison lift of
Definition~\ref{ch3:def-comparison}. The factorisation to be
proved for the chain is
\begin{equation}\label{ch3:eq-volume-factorisation}
 \frac{\det P_1}{\det P_{\theta_\iota}}
         =C_0(\iota)\prod_{j=1}^m\frac{Z_j(1)}{Z_j(\theta_\iota)} .
\end{equation}
The family of normalising factors $C_0$ is allowed height
$D\cE$. For each lift it suffices to obtain a height bound
$D((3r+7k)B_0-kU)$. Indeed $k/r\to1$ and $\cL\to\infty$, so
$3r\le k(\cL-7)$ for large $x$, and
\[
              (3r+7k)B_0\le k\cL B_0=\frac{\cE}{m}.
\]
Multiplying the $m$ ratios and the family $C_0$, and adding
their heights by Lemma~\ref{ch3:lem-height}, gives the allowance
\begin{equation}\label{ch3:eq-volume-height}
 b_3=D\cE+mD\left(\frac{\cE}{m}-kU\right)
                          =D(2\cE-\mathcal H).
\end{equation}
The crude estimates for the supplementary forms are
$b_1\le x_1^2b^2$ and $b_2\le b^2$. Since
$2\log x_1\le2x^{\epsilon/6}\le\cL$ for large $x$,
\eqref{ch3:eq-B-share} gives
\[
 \tilde n(b_1+b_2)\le4D(x_1^2+1)\le8Db\le D\cE .
\]
This gives \eqref{ch3:eq-C}. Also $\tilde n\le4D/b^2\le D/2$,
so $D\le2n$.

\subsection{The height of one lift}

The following calculation explains how comparison forms yield
the height bound required in \eqref{ch3:eq-volume-factorisation}.
It separates the determinant of a fixed surjection, which cancels
in the ratio, from the determinant on the image of the lift,
which can be estimated using the comparison forms themselves.

\begin{lemma}\label{ch3:lem-one-lift}
Let $A\colon B\to S$ be a surjection of finite-dimensional
complex inner product spaces with $\dim S=D\ge1$, and let
$\eta>0$. For each $\theta\in\cT$ let
$u_\theta\colon S\to V_\theta$ be injective and
$\Xi_\theta\colon B\to V_\theta$ linear, where $V_\theta$ is a
finite-dimensional complex inner product space. Suppose
\[
                   u_\theta^*\Xi_\theta=c_\theta A,
                   \qquad c_\theta\in\C^\times .
\]
Let $L_\theta=\operatorname{im}u_\theta$, let $\mathrm{pr}_\theta$
be orthogonal projection onto $L_\theta$, and put
\[
 C_\theta=\eta\,\mathrm{pr}_\theta
                  \Xi_\theta\Xi_\theta^*|_{L_\theta},\qquad
 K_\theta=\det C_\theta,\qquad
 Z(\theta)=\det(u_\theta^*u_\theta).
\]
Then $Z(\theta),K_\theta,\det(AA^*)$ are positive and
\begin{equation}\label{ch3:eq-compressed-determinant}
 Z(\theta)K_\theta=\eta^D|c_\theta|^{2D}\det(AA^*).
\end{equation}
If $\eta\|\Xi_\theta w\|^2\le e^\beta\|w\|^2$ for all $w\in B$,
then $K_\theta\le e^{D\beta}$.

Suppose further that $K_\theta\in\Qb$ and that there are
$a_\theta\in\Qb^\times$ with
$a_\theta/a_1=|c_\theta/c_1|^2$. Assume
\[
 \begin{aligned}
 |\sigma(K_1)|&\le e^{D\beta_\infty} &&(\sigma\in\Emb),\\
 |K_{\theta_\iota}|_\iota&\le\ell^{D e_\ell}
                                  &&(\iota=(\ell,i)\in\Places),
 \end{aligned}
\]
where $e_\ell\ge0$ and $\sum_\ell e_\ell\log\ell\le\beta_f$.
If $\iota\mapsto a_1/a_{\theta_\iota}$ has height at most $h_a$,
then the family
\[
 \iota\longmapsto\frac{Z(1)}{Z(\theta_\iota)}
     =\left(\frac{a_1}{a_{\theta_\iota}}\right)^D
                     \frac{K_{\theta_\iota}}{K_1}
\]
is algebraic and has height at most
$D(\beta_\infty+\beta_f+h_a)$.
\end{lemma}

\begin{proof}
Regard $u_\theta$ as an isomorphism $u_0\colon S\to L_\theta$.
Then
\[
 u_0^*C_\theta u_0
   =\eta(u_\theta^*\Xi_\theta)(u_\theta^*\Xi_\theta)^*
   =\eta|c_\theta|^2AA^* .
\]
The determinant on the left is $Z(\theta)K_\theta$, by factoring
the operator as $(u_0^*u_0)(u_0^{-1}C_\theta u_0)$.
Injectivity of $u_\theta$ and surjectivity of $A$ give positivity
and \eqref{ch3:eq-compressed-determinant}. On $L_\theta$ we have
$\langle z,C_\theta z\rangle=\eta\|\Xi_\theta^*z\|^2$, so the
norm bound puts every eigenvalue in $(0,e^\beta]$. Division of
\eqref{ch3:eq-compressed-determinant} at $1$ by the identity at
$\theta$ gives the asserted ratio. For $K_{\theta_\iota}/K_1$
take $H=K_1$, $\alpha=D\beta_\infty$ and exponents $De_\ell$
in \eqref{ch3:eq-height}. The remaining factor has height at
most $Dh_a$ by Lemma~\ref{ch3:lem-height}.
\end{proof}

At step $j$ put $S=\mathcal G_j$ and $u_\theta=u_{\theta,j}$.
For the prescribed good projection, parameters and finite levels,
Proposition~\ref{ch9:prop-comparison} gives $\dim\mathcal G_j=\dim V=D$
for every $j$. Use its source inner product and hook-normalised
target pairing for adjoints and $Z_j$. The comparison identity
must give the same surjection $A$ for every twist.
The archimedean estimate is required at every conjugate of
$K_1$, whereas the finite estimate uses just $K_{\theta_\iota}$
at $\iota$. Moreover the twists giving these estimates must be
chosen simultaneously for all $j$, since the product in
\eqref{ch3:eq-volume-factorisation} is the change of volume of
one chain.

\subsection{The main inequality}

\begin{proposition}[Main inequality]\label{ch3:prop-main}
Assume Theorems~A, B and~C with the common choices specified
above. For every $0<\epsilon<1/100$ there is
$x_0=x_0(q_0,d,\epsilon)$ such that for every integer $x\ge x_0$
and every admissible tuple,
\begin{equation}\label{ch3:eq-main-inequality}
                         m\remd\le fa\cL^5 .
\end{equation}
In particular $\mathrm{MI}(q_0,d)$ holds.
\end{proposition}

\begin{proof}
Take $x$ large enough for the three theorems,
Lemma~\ref{ch3:lem-common-positive} and
Proposition~\ref{ch3:prop-level} to apply, and for $\cL\ge128$.
Fix an admissible tuple and use the common level and basis.
Put
\[
                 h=h_0+\cE-fa\cL^3 .
\]
By \eqref{ch3:eq-h0-bound} the error reserved in Theorem~A
absorbs the excess at the level, giving
\begin{equation}\label{ch3:eq-short-exponent}
                    h\le\mathcal H-m\remd+\cE .
\end{equation}
At every $\sigma\in\Emb$ the first $n$ vectors have squared
norms at most $e^h$ by \eqref{ch3:eq-A-size}. Hadamard's
inequality \cite[Theorem~7.8.1]{HJ13} bounds their Gram
determinant by $e^{nh}$. We may therefore take $c=nh$ in
condition~\ref{ch3:cond-covolume} of
Proposition~\ref{ch3:prop-twisted}.

Theorem~A supplies condition~\ref{ch3:cond-index} with
$\delta=DI$, and Theorem~C supplies the other five conditions.
Substitution in \eqref{ch3:eq-twisted} gives
\[
 0\le nh+2DI+\tilde n(b_1+b_2)+b_3
             \le nh+2DI+D(3\cE-\mathcal H).
\]
In particular the two determinant estimates take the form
\[
 D(\mathcal H-3\cE)
       \le nh+2DI
       \le n(\mathcal H-m\remd+\cE)+2DI .
\]
Rearranging exhibits the cancellation,
\[
 nm\remd\le(n-D)(\mathcal H+\cE)+D(4\cE+2I).
\]
The first term on the right is non-positive by
Lemma~\ref{ch3:lem-common-positive}. Since $1\le n\le D\le2n$
by Theorem~B and \eqref{ch3:eq-B-share}, we conclude that
\[
 \begin{aligned}
 m\remd&\le8\cE+4I\\
       &=8fa\cL^4+40\log(1+2b^2)\,fa\cL^3\\
       &\le128fa\cL^4\le fa\cL^5 ,
 \end{aligned}
\]
using $\log(1+2b^2)\le3\cL$. This is the saving required in
Section~\ref{ch3:sec-prime-sum}. The admissible tuples exist
for every sufficiently large integer $x$ by
Corollary~\ref{ch3:cor-sparse-scales} and
Lemma~\ref{ch3:lem-auxiliary-primes}. The reduction of that
section therefore gives $\mathrm{MI}(q_0,d)$.
\end{proof}

The factor $m$ has survived on just one side of the comparison.
The contribution of the jets at the weights is common to both
estimates, and the allowances $\cE$ and $I$ cover the whole
chain. The jets of order $a$ leave a deviation $\remd$ at each
step. Dividing by $m\ge\sqrt x$ thus gives the saving at the
integer scale from which Section~\ref{ch3:sec-prime-sum}
obtains the one-sided bound at real arguments.

\begin{corollary}\label{ch3:cor-three-theorems}
Suppose that for a fixed multiple $q_0$ of $18480$ the three
theorems hold for every prime $d\equiv q_0/2-1\pmod{q_0}$.
Then for every $q\mid q_0$ and every Dirichlet character $\chi$
modulo $q$, $L(s,\chi)$ has no zero in $\Real s>\tfrac12$.
If for each $q\ge1$ the hypothesis holds for some multiple $q_0$
of $18480q$, the conclusion holds for all Dirichlet $L$-functions.
\end{corollary}

\begin{proof}
The class $a_0=q_0/2-1$ is prime to $q_0$ and is $7$ modulo $8$,
since $16\mid q_0$. Proposition~\ref{ch3:prop-main} gives
$\mathrm{MI}(q_0,d)$ for every prime in this class. Apply
Theorem~\ref{ch3:thm-conditional-reduction} and then
Corollary~\ref{ch3:cor-all-moduli}.
\end{proof}
\providecommand{\ask}{\mathrm{ask}}
\providecommand{\gain}{\mathrm{gain}}
\providecommand{\loss}{\mathrm{loss}}
\providecommand{\base}{\mathrm{base}}
\providecommand{\Raw}{\mathrm{Raw}}
\providecommand{\ttt}{\mathfrak{t}}
\providecommand{\Nm}{\mathrm{Nm}}
\providecommand{\err}{\mathrm{err}}
\providecommand{\ls}{\mathrm{ls}}

\providecommand{\ask}{\mathrm{ask}}
\providecommand{\gain}{\mathrm{gain}}
\providecommand{\loss}{\mathrm{loss}}
\providecommand{\base}{\mathrm{base}}
\providecommand{\Raw}{\mathrm{Raw}}
\providecommand{\ttt}{\mathfrak{t}}
\providecommand{\Nm}{\mathrm{Nm}}
\providecommand{\err}{\mathrm{err}}
\providecommand{\ls}{\mathrm{ls}}
\providecommand{\Th}{\operatorname{Th}}
\providecommand{\Tr}{\operatorname{Tr}}
\providecommand{\SJ}{\operatorname{SJ}}
\providecommand{\Pk}{\operatorname{Pk}}
\providecommand{\cg}{\operatorname{cg}}
\providecommand{\len}{\operatorname{len}}
\providecommand{\as}{\mathrm{as}}
\providecommand{\Cth}{C_{\mathrm{th}}(d)}
\providecommand{\tfr}{\mathfrak t}
\providecommand{\Fk}{\mathcal F}
\providecommand{\Mst}{\mathrm{Mst}}
\providecommand{\Hfin}{H_{\mathrm{fin}}}
\providecommand{\Sh}{\mathrm{Sh}}
\providecommand{\sst}{s_{\mathrm{str}}}
\providecommand{\Ad}{\mathbb A}
\providecommand{\Hom}{\operatorname{Hom}}
\providecommand{\vol}{\operatorname{vol}}
\providecommand{\ev}{\operatorname{ev}}
\providecommand{\citeneeded}[1]{\textsuperscript{[citation needed: #1]}}
\providecommand{\lo}{\mathrm{lo}}
\providecommand{\jst}{\mathrm{st}}
\providecommand{\rd}{\mathrm{rd}}
\providecommand{\Br}{\mathrm{Br}}
\providecommand{\Ov}{\mathrm{Ov}}
\providecommand{\Coll}{\mathrm{Coll}}
\providecommand{\Low}{\mathrm{Low}}
\providecommand{\Cst}{C_{\mathrm{st}}}
\providecommand{\Dir}{\mathrm{Dir}}
\providecommand{\UpL}{\mathrm{Up}_L}
\providecommand{\Mir}{\mathrm{Mir}}
\providecommand{\Sc}{\mathrm{Sc}}
\providecommand{\jp}{\mathrm{jp}}
\chapter{Theorem A: short forms}\label{ch:4}

Theorem~\ref{ch3:thm-A} says that the lattice of the chain contains short vectors. Take the chain vectors built from ramified source forms and divide them by the prime powers $p^{\gain_p}$. At every conjugate the results have archimedean size at most $\exp(h_0+\cE-fa\cL^3)$; at every finite place they are integral, up to sublattices of controlled index. The chapter proves this in four steps.

First (Section~\ref{ch4:sec-budget}), the prime sums of Chapter~3 are exactly twice the $p$-adic gains, weighted by $\log p$. So Theorem~A reduces to a raw archimedean bound, free of prime sums, together with divisibility, whose losses fit inside a budget of order $fa\cL^3$. Second, the seesaw carries the indefinite chain to composite theta lifts between totally definite unitary groups. There forms are finite tables, and each lift is a class sum of Schur-jet matrices of explicit CM theta kernels. Third, the Chowla--Selberg normalisation of the Taylor scale makes each row of a jet cost exactly its jet size at every conjugate, and the terminal restriction supplies the saving $\#\Phi_a\,a\log N$ from the level prime. Fourth, the one-derivative divisibility of Chapter~2 is propagated along the chain: at the inert primes below $x_1$, at $d$, at the exceptional primes (through Hecke operators and elementary divisors) and at the level prime $N$.

Theorem~A is proved here translate by translate. The index it contributes is $\#\mathcal T_0\,D_X\,(\sum_\ell c_\ell\log\ell+\log|\mathcal G|)$, and the factor $\#\mathcal T_0\,D_X$ is left as a parameter; it is bounded in Chapter~5.

\emph{Notation.} The conventions of Chapter~2 remain in force, with four renamings: its hermitian constant $b$ is written $b_h$; the norm of $\alpha$ is written $\Nm\alpha$, freeing $N$ for the level prime; the rank step $5r$ of Chapter~3 is written $\ttt$, since $t$ is the half-period; and the string-shortening maps are written $\mathrm{Sh}_j$, the letter $T$ being reserved for twisted translates. The scales of Chapter~3 are unchanged; $\kappa=\mathrm{wt}$ equals $b$ on $\Phi_b$ and $a/x_1$ off $\Phi_b$, and $\pi_n(\sigma)=[-n]\sigma$.

\section{Gains, losses and the budget}\label{ch4:sec-budget}

Throughout, $x$ is large in terms of $(q_0,d,\epsilon)$, an admissible tuple is fixed, $g=p_0p_1$, and $N\equiv1\pmod{q_2^2}$ is a prime with $\lambda_N<\log N\le\lambda_N+\sqrt\cL$ (Lemma~\ref{ch3:lem-auxiliary-primes}). Write $\Lambda_K(n)=\Lambda(n)(1-\psi_d(n))$ and $\Sinf(\ell)=\log\ell!+\ell(G_E-\ell_d)$ for the jet size of a row of length $\ell$. For real $y$, $\sigma\in\Phi$ and a prime $p$ put
\begin{gather*}
 \Sfin(y,\sigma)=\sum_{n\le a}\Lambda_K(n)\pos{\frac yn-\kappa(\pi_n\sigma)},\\
 \ask_p(y,\sigma)=\frac{1-\psi_d(p)}2\sum_{\substack{e\ge1,\ p^e\le a\\ e\text{ odd or }p=d}}\pos{\frac y{p^e}-\kappa(\pi_{p^e}\sigma)} .
\end{gather*}
Throughout the application take $w_0=\kappa$, integral since $x_1\mid a$, and put
\begin{gather*}
 U=\sum_{\sigma\in\Phi}\bigl(\Sinf(w_0(\sigma))-\Sfin(\kappa(\sigma),\sigma)\bigr),\\
 \gain_p=m\Bigl(\sum_{\tau\in\Phi_a}\ask_p(a,\tau)+k\sum_{\sigma\in\Phi}\ask_p(\kappa(\sigma),\sigma)\Bigr),
\end{gather*}
so $U$ is the direction cost of \eqref{ch3:eq-common-term}. Take $h_0$ as in Theorem~\ref{ch3:thm-A} with $\mathcal H=mkU$, and put
\[
 \Raw=m\Bigl(\#\Phi_a\Sinf(a)+k\sum_{\sigma\in\Phi}\Sinf(w_0(\sigma))\Bigr)-\#\Phi_a\,a\log N.
\]

\begin{proposition}[The prime sums are the gains]\label{ch4:prop-gains}
\begin{enumerate}
\item For all real $y$ and $\sigma\in\Phi$, $\Sfin(y,\sigma)=\sum_{p\le a}2\log p\cdot\ask_p(y,\sigma)$.
\item $\gain_p\ge0$, and $\gain_p=0$ unless $p<x_1$ and $\psi_d(p)\ne1$.
\item $\Raw=h_0+2\sum_{p<x_1}\gain_p\log p$.
\item Let $T$ be a finite set of primes containing every $p<x_1$ with $\psi_d(p)\ne1$; let $\ls_p\ge0$ be reals and $e_p$ integers with $e_p\ge\gain_p-\ls_p$ $(p\in T)$, and put $q=\prod_{p\in T}p^{-e_p}$, $B_l=2\sum_{p\in T}\ls_p\log p$. If $y\in\Qb^M$ and $B\in\R$ satisfy $\|\sigma(y)\|_G^2\le e^{\Raw+B}$ for all $\sigma\in\Emb$, then $\|\sigma(qy)\|_G^2\le e^{h_0+B+B_l}$ for all $\sigma\in\Emb$, and $|q|_\iota=\ell^{e_\ell}$ for $\iota=(\ell,i)\in\Places$, where $e_\ell=0$ for $\ell\notin T$.
\end{enumerate}
\end{proposition}

\begin{proof}
(i) Since $\psi_d$ is completely multiplicative, $\Lambda_K(p^e)=(1-\psi_d(p)^e)\log p$. This is $0$ if $\psi_d(p)=1$; if $\psi_d(p)=-1$ it is $2\log p$ for odd $e$ and $0$ for even $e$; if $\psi_d(p)=0$, then $p=d$ and it is $\log d$. In every case $\Lambda_K(p^e)=2\log p\cdot\frac{1-\psi_d(p)}2$ if $e$ is odd or $p=d$, and $0$ otherwise. Group the terms of $\Sfin$ by $p$; for $p>a$ the inner sum is empty.

(ii) All terms are non-negative and vanish when $\psi_d(p)=1$. The arguments in $\gain_p$ are $y=a$ and $y=\kappa(\sigma)$, all at most $a$, while $\kappa\ge a/x_1$ everywhere because $b=a/x\ge a/x_1$. For $p\ge x_1$ and $e\ge1$ we get $y/p^e\le a/x_1\le\kappa(\pi_{p^e}\sigma)$, so every positive part vanishes.

(iii) By (ii), and (i) with $y=a$ and $y=\kappa(\sigma)$,
\[
 2\sum_{p<x_1}\gain_p\log p=m\Bigl(\sum_{\tau\in\Phi_a}\Sfin(a,\tau)+k\sum_\sigma\Sfin(\kappa(\sigma),\sigma)\Bigr),
\]
which are exactly the prime sums subtracted in $h_0$ when $\mathcal H=mkU$. Adding, they cancel and $\Raw$ remains.

(iv) For $p\in T$, $-e_p\log p\le(\ls_p-\gain_p)\log p$. Since $\gain_p=0$ for every prime outside $T$ by (ii), summing and using (iii) gives $2\log q\le B_l-2\sum_{p<x_1}\gain_p\log p=B_l+h_0-\Raw$. As $q$ is rational, $\sigma(qy)=q\sigma(y)$ and $\|\sigma(qy)\|_G^2=q^2\|\sigma(y)\|_G^2\le e^{h_0+B+B_l}$. Finally $|q|_\iota=\prod_{p\in T}|p|_\ell^{-e_p}=\ell^{e_\ell}$.
\end{proof}

\begin{remark}\label{ch4:rem-direction}
With $w_0=\kappa$, Lemma~\ref{ch3:lem-common-positive} gives $U\ge\sum_\sigma\kappa(\sigma)(18\cL-2-|\ell_d|)\ge0$, hence $mkU+\cE\ge0$.
\end{remark}

\emph{Losses.} Call a prime $p$ \emph{short} if $m\mid p-1$ or $m\mid p+1$. Let $o_p$ be the order of $-p$ in $(\Z/q_0\Z)^\times$ and $\rho_p$ the least integer $\ge0$ with $m\le p^{\rho_p}$. An odd prime $p<x_1$ inert in $K$ is \emph{exceptional} if it is not short, $o_p$ is odd and $o_p\le\rho_p$, and \emph{ordinary} if it is neither short nor exceptional. Put $T=\{p<x_1:\psi_d(p)\ne1\}\cup\{N\}$, $\base_p=f\cL^2a/p$ and
\[
 \loss_p=\begin{cases}m\,\base_p,&p\text{ short},\\ \base_p,&\text{otherwise},\end{cases}\quad(p\in T,\ p<x_1),\qquad \loss_N=mfb .
\]
Here $\base_p/m$ is the allowance of one lift: for the diagrams below, the three non-collision error terms of Theorem~\ref{ch2:thm-count-gain}, namely $\gamma_p\sum_\sigma(\kappa(\sigma)+E_r)$, $2fE_nE_r$ and $V\mathrm{lg}_p(B)$, are together at most $f\cL^2a/(mp)$. The diagram of the $j$-th lift ($0\le j<m$) has $n_\sigma(h)$ columns of height $h$ for $1\le h<n_{j+1}$, where
\begin{gather*}
 n_\sigma(1)=\begin{cases}a,&\sigma\in\Phi_a,\\0,&\sigma\notin\Phi_a,\end{cases}\qquad
 n_\sigma(k)=\kappa(\sigma)+3r^8-\Bigl\lfloor\frac{k+\ttt+1}2\Bigr\rfloor,\\
 n_\sigma(k+i(\ttt+1))=2r^8-(\ttt+1)\quad(1\le i\le j),
\end{gather*}
and $n_\sigma(h)=0$ otherwise. The $a$ columns of height one produce $\Sfin(a,\tau)$, and the columns of height $k$ produce $k\,\Sfin(\kappa(\sigma),\sigma)$. At each $\sigma$ there are $\kappa(\sigma)+O(mr^8)$ columns of height at least two, with $k\kappa(\sigma)+O(m^2r^9)$ boxes, both excesses being non-negative and at most $x^{60}$; so the diagram satisfies \eqref{ch2:eq-count-diagram-weights} with weights $\kappa$ and $E_r=x^{60}$.

\begin{proposition}[The losses fit the budget]\label{ch4:prop-budget}
\begin{enumerate}
\item $N>x_1$, and $\loss_p\ge1$ for every $p\in T$.
\item $\sum_{p\in T,\,p<x_1}3\loss_p\log p+4\loss_N\log N\le21fa\cL^{7/3}+416fa\cL\le fa\cL^3$.
\item Let $y\in\Qb^M$ satisfy $\|\sigma(y)\|_G^2\le\exp(\Raw+\cE-3fa\cL^3)$ for all $\sigma\in\Emb$, and let $e_p$ $(p\in T)$ be integers with $e_p\ge\gain_p-3\loss_p$ for $p<x_1$ and $e_N\ge-4\loss_N$. Then $q=\prod_{p\in T}p^{-e_p}$ satisfies $|q|_\iota=\ell^{e_\ell}$, and $qy$ satisfies the short-forms bound \eqref{ch3:eq-A-size}: $\|\sigma(qy)\|_G^2\le\exp(h_0+\cE-fa\cL^3)$ for all $\sigma\in\Emb$.
\end{enumerate}
\end{proposition}

\begin{proof}
For $x$ large (Definition~\ref{ch3:def-data}): $\cL\ge128$, $1\le\log x_1$, $(\log x_1)^6\le\cL$, $x_1\le b$, $2\le m\le2\sqrt x$, $\log x\le\cL$, $20\cL-2\le G_E\le23\cL$ and $\lambda_N\ge\sqrt\cL$.

(i) $\log N>\lambda_N\ge\sqrt\cL\ge\log x_1$. For $p<x_1$, $\loss_p\ge a/p>a/x_1\ge b/x_1\ge1$; and $\loss_N\ge b$.

(ii) Use $\log p\le\log x_1$ and $\sum_{2\le n<x_1}1/n\le\log x_1$. An integer $2\le n<x_1$ with $m\mid n\mp1$ is $jm\pm1$ with $1\le j<x_1$ and $n\ge jm/2$, so these $n$ have $\sum1/n\le (3/m)(1+\log x_1)$. Hence
\begin{gather*}
 \sum_{p\in T,\,p<x_1}3\loss_p\log p\le3f\cL^2a\log x_1\bigl(\log x_1+3(1+\log x_1)\bigr)\\
 \le21fa\cL^2(\log x_1)^2\le21fa\cL^{7/3}.
\end{gather*}
For the level, $\lambda_N=m\bar w+(m-1)G_E-\frac{15}2\cL$ with $\bar w=f^{-1}\sum_\sigma\log\kappa(\sigma)\le\log a\le2\cL$, so $\lambda_N\le25m\cL$ and $\log N\le26m\cL$; thus $4mfb\log N\le104m^2fb\cL\le416fa\cL$. The total is $fa\cL^3(21\cL^{-2/3}+416\cL^{-2})<fa\cL^3$, as $\cL^{2/3}\ge2^{14/3}>25$.

(iii) Since $N>x_1$, $\gain_N=0$ by Proposition~\ref{ch4:prop-gains}(ii). Apply part~(iv) of that proposition with $\ls_p=3\loss_p$, $\ls_N=4\loss_N$ and $B=\cE-3fa\cL^3$; by (ii), $B+B_l\le\cE-fa\cL^3$.
\end{proof}

\begin{remark}\label{ch4:rem-marked}
At an exceptional prime $p$ the places above $p$ will be marked (Section~5). Per lift this costs a transfer $\rho_pf(n_m+\rho_p)$, with $n_m=k+m(\ttt+1)$ the terminal rank, for each of at most $f$ marked primes, and $\rho_p\,\mathrm{low}(\sigma)$ at each inducing place $\sigma\in S$, where $\mathrm{low}(\sigma)=\sum_{h\ne1}n_\sigma(h)$, $\#S\le f$, $S\cap\Phi_b=\emptyset$ and $S\subset\Phi_a$ if $m\le p$. These costs are at most $\base_p/m+\#(\Phi_a\cap S)\,a/x_1$. It suffices to sum the inequalities $\rho_p\,\mathrm{low}(\sigma)\le a/(pm)+[\sigma\in\Phi_a]\,a/x_1$ over $\sigma\in S$ and to add $f^2\rho_p(n_m+\rho_p)p+\#S\,a/m\le fa\cL^2/m$. Both hold because $\mathrm{low}(\sigma)=a/x_1+O(mr^8)$ off $\Phi_b$, because $\rho_p=1$ and $S\subset\Phi_a$ when $m\le p$, while $a/(pm)\ge a/(4x)$ when $p<m$, and because $a/x_1>e^{W^6-W}$ beats every polynomial in $x$.
\end{remark}

\begin{theorem}[The divisibility interface]\label{ch4:thm-interface}
Let $\err_p$ $(p\in T)$ be reals with $0\le \err_p\le2\loss_p$ for $p<x_1$ and $0\le \err_N\le4\loss_N-1$. Put $e_p=\lfloor\gain_p-\err_p\rfloor$ and $q=\prod_{p\in T}p^{-e_p}$. Then $e_p\le\gain_p-\err_p$, and if $\|\sigma(y)\|_G^2\le\exp(\Raw+\cE-3fa\cL^3)$ for all $\sigma\in\Emb$, then $qy$ satisfies \eqref{ch3:eq-A-size} and $|q|_\iota=\ell^{e_\ell}$ for all $\iota=(\ell,i)\in\Places$.
\end{theorem}

\begin{proof}[Sketch]
The upper bound is clear. Rounding down costs at most one unit, which $3\loss_p$ pays since $\loss_p\ge1$: $e_p>\gain_p-2\loss_p-1\ge\gain_p-3\loss_p$, and likewise $e_N>-\err_N-1\ge-4\loss_N$. Proposition~\ref{ch4:prop-budget}(iii) concludes.
\end{proof}

Sections~2--6 supply the raw bound and valuations at least $\gain_p-\err_p$ on $T$.

\begin{remark}\label{ch4:rem-level-factors}
At $N$ the error will be $\err_N=\max(0,E_{\mathrm{dir}}+\sum_\alpha c_\alpha)$, with a direction cost $E_{\mathrm{dir}}\le2mfb$, at most $m$ twist factors $c_\alpha\le(b+x^{50})f$ and at most $m^2$ factors $c_\alpha\le x^{50}f$. Then $\err_N\le3mfb+mfx^{50}(1+m)\le4mfb-1$, because $b>e^{x^\epsilon}$ exceeds $(1+m)x^{50}+1$.
\end{remark}

\section{The definite tower and its theta kernels}\label{ch4:sec-tower}
\providecommand{\Th}{\operatorname{Th}}
\providecommand{\Tr}{\operatorname{Tr}}
\providecommand{\Nm}{\operatorname{Nm}}
\providecommand{\SJ}{\operatorname{SJ}}
\providecommand{\Pk}{\operatorname{Pk}}
\providecommand{\cg}{\operatorname{cg}}
\providecommand{\len}{\operatorname{len}}
\providecommand{\as}{\mathrm{as}}
\providecommand{\Cth}{C_{\mathrm{th}}(d)}
\providecommand{\tfr}{\mathfrak t}
\providecommand{\Fk}{\mathcal F}
\providecommand{\Mst}{\mathrm{Mst}}
\providecommand{\Hfin}{H_{\mathrm{fin}}}

On a definite group a lift is a class sum of matrices, each a Schur jet of a moved and translated finite vacuum read in Fock space. Theorem~\ref{ch4:thm-kernel} expands it into translates of one reference vacuum, controls denominators, and bounds its jets at every conjugate uniformly in the group element. The covariance of the kernel and its form at a split place then give the one-lift Hecke relation.

Bar is complex conjugation on $E$; as $E/\Q$ is abelian, $\tau(\bar x)=\overline{\tau(x)}$. Let $\mathfrak D$ be the relative different of $E/K$. On $\C^I$ we use $\langle z,u\rangle=\sum_iz_i\bar u_i$, $N(z)=\langle z,z\rangle$ and $(T_yf)(z)=\exp(-\langle z,y\rangle-N(y)/2)f(z+y)$. For a lattice $\Gamma$ we write $\Gamma^\#=\{y:\Imag\langle y,\Gamma\rangle\subset\pi\Z\}$, and $\Th(\Gamma,\psi)$ for the entire $f$ with $T_\gamma f=\psi(\gamma)f$ $(\gamma\in\Gamma)$, where $\psi$ is a semicharacter. On a lattice $\Lambda\subset\C$ of area $A$ the one-variable translates are $(T^\Lambda_yf)(w)=\exp(-\pi(w\bar y+|y|^2/2)/A)f(w+y)$. $\mathcal J_c(f)$ is the Taylor series at $0$ of $z\mapsto f(cz)$.

\begin{definition}[The definite tower]\label{ch4:def-tower}
For $0\le j\le m$ put $n_j=k+j(\tfr+1)$, let $X_j=E^{n_j}$ carry the form $h(x,y)=\sum_ix_i\bar y_i$, which is positive definite at every real place of $F$, and put $G_j=\Un(X_j)$. An \emph{algebraic form} on $G_j$ is a left $G_j(F)$-equivariant, right-invariant function on $G_j(\mathbb A_{F,f})$ with values in a representation of $\prod_\tau\GL_{n_j}(\C)$; it is a finite table of values at class representatives \cite[Theorem~5.1]{Borel63}. At stage $j$ put $J=\{1,\dots,n_{j+1}\}\times\{1,\dots,n_j\}$, $W=E^J=\operatorname{Hom}(X_j,X_{j+1})$, $I=\Phi\times J$ and $D_J=|I|$. The pair $(h,h')\in G_j\times G_{j+1}$ acts on $W$ unitarily by $g(h,h')Z=h'Zh^{-1}$.
\end{definition}

Every prime $\ell\mid q_1$ divides $q_0$, so splits in $K$ into two primes, exactly one containing $\omega$; $\mathfrak D$ is supported above $q_1$. We allocate the different to the primes containing $\omega$: put $\mathfrak a_0=\prod_{\mathfrak w\ni\omega}\mathfrak w^{-\ordz_{\mathfrak w}\mathfrak D}$. Conjugation exchanges these primes with those containing $\bar\omega$ and fixes $\mathfrak D$. Hence $\cO_E\subset\mathfrak a_0$, $\mathfrak a_0\bar{\mathfrak a}_0=\mathfrak D^{-1}$, and $\mathfrak a_0$ is locally $\cO_E$ above every $p\nmid q_1$.

\begin{definition}[The finite lattice model]\label{ch4:def-model}
Put $\as=\sqrt{2\pi/\sqrt d}$, $x_\infty=(\as\,\tau(x_j))_{\tau,j}$ for $x\in W$, and $M=\{x_\infty:x\in\mathfrak a_0^J\}$. Put $\psi_M(x_\infty)=(-1)^{\sum_j\Tr_{E/K}(x_j\bar x_j)}$ and $b(x,y)=\Imag\langle x_\infty,y_\infty\rangle/\pi=\Tr_{E/\Q}(\sum_jx_j\bar y_j/\sqrt{-d})$. Let $W_f=W\otimes_\Q\mathbb A_f$, $E_f=E\otimes_\Q\mathbb A_f$, $L_0=\mathfrak a_0^J\otimes\widehat\Z$, $L_0'=\widehat\cO_E^J$, and let $b_f$ extend $b$. Let $\chi_f$ have kernel $\widehat\Z$ and $\chi_f(r)=e^{-2\pi ir}$ for $r\in\Q$. Put
\[
 c(x,y)=\chi_f(b_f(x,y)/2),\quad e_f(x,y)=\chi_f(b_f(x,y)),\quad
 \eta(x)=\chi_f\Bigl(\Tr_{E/\Q}\Bigl(\sum_jx_j\bar x_j\Bigr)/4\Bigr).
\]
Let $(\rho,v)$ be the lattice model of Lemma~\ref{ch3:lem-vacuum}: $\rho_x\rho_y=c(x,y)\rho_{x+y}$, and $U_x=\eta(x)\rho_x$ is a representation of $L_0$ fixing the unit vector $v$. Put $\Hfin=\operatorname{span}\{\rho_{r_f}v:r\in W\}$. For $g\in\Un_J(E_f)$ ($E_f$-linear, preserving $h$) put $I_g=[L_0:L_0\cap g^{-1}L_0]$ and $\Delta_f(g)=\xi_E(A_u)$, where $uL_0'=L_0'\cap g^{-1}L_0'$ and $A_u$ has exponent $\ordz_w\det u_w$ at $w$. Let $W_g$ be the unitary operator of Lemma~\ref{ch3:lem-vacuum} with $W_g\rho_xW_g^{-1}=\rho_{gx}$ and $\Delta_h=\Delta_f(g)$.
\end{definition}

\begin{proposition}[One theta product]\label{ch4:prop-one-kernel}
\begin{enumerate}
\item The numbers $\sup_w|\theta_{\Lambda'}(w)|e^{-\pi|w|^2/(2A')}$, over normalised CM data $(\Lambda',t')$ of area $A'$, form a finite subset of $[1,\infty)$, with maximum $\Cth$.
\item Let $(\Lambda,t)$ be normalised, $\Lambda=\Omega_0\cO_K$, $u$ the unit of Theorem~\ref{ch2:thm-conjugate-period}, and $|\sigma(s_0)|^2=R_0$ for all $\sigma\in\operatorname{Aut}(\C)$. Put $\mathrm{pf}=s_0/u$ and $|t_*|^2=\pi R_0/C_d$. For torsion points $y_{r,j}$ of $\Lambda$ let $S$ be the Taylor series of
\[
 G(z)=\prod_{0\le r<q_1}\prod_{j\in J}\Bigl((T^\Lambda_{y_{r,j}}\theta)\Bigl(\frac{\mathrm{pf}}{q_1}\sum_{\tau\in\Phi}\tau(\zeta^{-r})z_{\tau,j}\Bigr)\Bigr)^{q_1}.
\]
With $H,H',\ell(\tau,i),B_{\rm tot},\SJ,w_L$ as in Theorem~\ref{ch2:thm-Schur-jet} for column multiplicities $c(\tau,h)$, for all $\sigma$, $\xi\in H$ and $L>0$,
\[
 \|\sigma(\SJ(S)\xi)\|\le\|\sigma(\xi)\|\exp\bigl(q_1^2|J|\log\Cth+w_L(t_*)\bigr)(2L+2)^{D_J},
\]
and \eqref{ch2:eq-Schur-jet-box-bound} holds with $M=q_1^2|J|\log\Cth$, $s=t_*$. For $\sum_xa_xS^{(x)}$ the bounds gain the factor $\sum_x|\sigma(a_x)|$.
\end{enumerate}
\end{proposition}

\begin{proof}[Sketch]
(a) A normalised datum is $\mu\mathfrak a_i$ for a class representative $\mathfrak a_i$, with one of three half-period classes and $\mu^4=\wp_{\mathfrak a_i}''(\tau)/2$; this leaves at most $12h$ pairs, and $\theta(0)=1$. (b) For $\sigma$ fixing $K$, Theorem~\ref{ch2:thm-CM-translate-conjugation} sends each factor $T^\Lambda_y\theta$ to a unit multiple of the corresponding series of the conjugate normalised datum, and $\sigma$ permutes the frame. So $\sigma(S)=\mathcal J_s(G')$, $|G'(z)|\le\Cth^{q_1^2|J|}e^{N(z)/2}$ by frame orthogonality, and $|s|^2=\pi|\sigma(\mathrm{pf})|^2/A_\sigma=|t_*|^2$ by \eqref{ch2:eq-common-area}. Apply Theorem~\ref{ch2:thm-Schur-jet}; for other $\sigma$ compose with complex conjugation. Combinations follow by linearity.
\end{proof}

\begin{proposition}[The reference vacuum]\label{ch4:prop-vacuum}
Let $(\Lambda,t)$ be as above, $G=q_1M$, $L_{r,j}(z)=\frac{\Omega_0}{q_1\as}\sum_\tau\tau(\zeta^{-r})z_{\tau,j}$ and $F=\prod_{r,j}\theta(L_{r,j}(z))^{q_1}$. Then $M^\#=M$, $\psi_M$ is a semicharacter trivial on $G$, and $F\in\Th(G,1)$, $F(0)=1$. There is $x_0\in q_1^{-1}M$ such that
\[
 V_0=\sum_{a\in M/G}\psi_M(a)^{-1}T_aT_{x_0}F
\]
spans $\Th(M,\psi_M)$. For $y\in\Q M$, $T_yV_0$ is a combination with root-of-unity coefficients of the $q_1^{2D_J}$ products $\prod_{r,j}\bigl((T^\Lambda_{L_{r,j}(y+a+x_0)}\theta)(L_{r,j}(z))\bigr)^{q_1}$, and $(T_yV_0)(0)$ is an algebraic integer of absolute value at most $q_1^{2D_J}\Cth^{q_1^2|J|}$ at every conjugate. If $p\nmid q_1$ and $y$ is locally in $(\mathfrak a_0^J)_\infty$ above $p$, one integer $\delta$ prime to $p$ kills all shifts modulo $\Lambda$, and at scale $\delta\as/\Omega_0$ the forms are $\frac\delta{q_1}\sum_\tau\tau(\zeta^{-r})z_{\tau,j}$: vectors $\zeta^r/q_1$ of a $p$-integral resolution of the identity with weights $q_1$.
\end{proposition}

\begin{proof}[Sketch]
With $h=\Tr_{E/K}(x\bar y)$, $\Imag\langle x_\infty,y_\infty\rangle/\pi=\Tr_{K/\Q}(h/\sqrt{-d})$; as the trace dual of $\cO_K$ is $\sqrt{-d}^{-1}\cO_K$, the alternating dual of $M$ comes from $\mathfrak D^{-1}\bar{\mathfrak a}_0^{-1}=\mathfrak a_0$. For $a\in G$, $L_{r,j}(a)=\Omega_0\Tr_{E/K}(\zeta^{-r}x_j)\in\Lambda$ because $\mathfrak a_0\subset\mathfrak D^{-1}$: the trace-dual ideal supplies the full period lattice. Frame orthogonality gives the multipliers of $T_a$; the signs die in the even power $q_1$. Tight-frame products are non-zero Fock theta vectors whose Heisenberg orbit spans $\Th(G,1)$, so some $T_{x_0}F$ projects non-trivially onto the line $\Th(M,\psi_M)$. Rational translation phases are roots of unity; values at $0$ are products of normalised torsion values, integral by Theorem~\ref{ch2:thm-all-torsion-valuation}. Locally $\Tr_{E/K}(\zeta^{-r}w)$ is integral above $p$, and $\sum_rq_1u_{r,j}u_{r,j}^*=1$ is a geometric series.
\end{proof}

\begin{remark}\label{ch4:rem-frames}
At a prime $\ell\mid q_1$ the frame length $q_1$ is divisible by $\ell$. Write $q_1=\ell^{e}q'$ with $\ell\nmid q'$. The explicit family $\zeta^{\mathsf a}(\mathbf 1_{\mathsf b=0}\zeta_\ell^{\mathsf c}+s(\zeta_\ell^{\mathsf c}-\zeta_\ell^{\mathsf b}))$, with $\zeta_\ell=\zeta^{q_1/\ell}$ and $s=\bar\omega^{\mathsf e}q'/q_1$ for large $\mathsf e$, is a balanced tight frame in $\mathfrak a_0$ (zero sum, $\sum\sigma(u)\overline{\tau(u)}=C_\ell\delta_{\sigma\tau}$) of length $C_\ell\equiv q'\not\equiv0\pmod\ell$. Averaging over a tight frame of length $C$ prime to $\ell$ expands $V_0$ and its rational translates with $\ell$-integral coefficients ($C^{-2D_J}$ times algebraic integers). The finite theta level of the period lattice has dimension at most $(q_1^2N_0^2)^{\varphi(q_1)|J|}$, $N_0=[\cO_E:\cO_K[\zeta]]$; the finite-Fourier bridge to the integral vacuum costs only $\log M$, $M$ the order of a maximal isotropic subgroup, and over the whole chain at most $300000fx^{28}$, which is absorbed later.
\end{remark}

\begin{proposition}[The Fock dictionary]\label{ch4:prop-dictionary}
The model of Definition~\ref{ch4:def-model} exists, and there is an injective linear map $\Fk$ from $\Hfin$ to entire functions on $\C^I$ with $\Fk(v)=V_0$ and $\Fk(\rho_{x_f}w)=T_{-x_\infty}\Fk(w)$ $(x\in W)$. Its image is $\bigcup_m\Th(mM,\psi_M|_{mM})$; up to one scalar it is isometric for averaged Fock norms. For $g\in\Un_J(E_f)$ the lattice $M_g=\{x_\infty:x\in W,\ x_f\in gL_0\}$ is full, self-dual and $\cO_K$-stable.
\end{proposition}

\begin{proof}[Sketch]
$W$ is dense in $W_f$ (Chinese remainder theorem), and $\mathfrak a_0\bar{\mathfrak a}_0=\mathfrak D^{-1}$ makes $L_0$ self-dual for $e_f$. On rational lattice points $\eta(a_f)=\psi_M(a_\infty)$; on rational pairs $c(x_f,y_f)=e^{-i\Imag\langle x_\infty,y_\infty\rangle}$ is the cocycle of $T_{-x_\infty}T_{-y_\infty}$, and $T_{-a_\infty}V_0=\eta(a_f)^{-1}V_0$. So the symbol relations match. Finitely many rational translates lie in one level $mM$, where distinct classes modulo $M$ are orthogonal (Lemma~\ref{ch2:thm-finite-theta}).
\end{proof}

\begin{remark}\label{ch4:rem-group-law}
The local group laws of Chapter~3 (e.g.\ Proposition~\ref{ch3:prop-inert-action}) give $W_gW_s=W_{gs}$; Galois transport (Lemma~\ref{ch3:lem-weil-transport}) changes the finite actions by an unramified finite-order determinant character.
\end{remark}

For $g\in\Un_J(E_f)$, $x\in W_f$ put $V_{g,x}=\Fk(W_gU_xv)$ and $S_{g,x}=\mathcal J_c(V_{g,x})$, $c=\mathrm{pf}\cdot\as/\Omega_0$, $\mathrm{pf}\ne0$; the Taylor scale $c_K$ is the case $\mathrm{pf}=\bar\alpha_0/u_{\rm CS}$. Non-zero vectors $y$ of an $\cO_K$-stable lattice $\Gamma\subset\Gamma^\#$ have $|y|\ge\delta_d:=\as$, as $\Imag\langle\omega y,y\rangle=\frac{\sqrt d}2|y|^2\in\pi\Z\setminus\{0\}$. Let
\[
 M_K=2D_J\log q_1+q_1^2|J|\log\Cth+\tfrac12\log\Pk(\delta_d,D_J),
\]
with $\Pk$ the packing constant of Lemma~\ref{ch2:thm-Fock-reproducing}. For $\sigma\in\operatorname{Aut}(\C)$ let $\sigma_0\in\{\sigma,\bar\sigma\}$ fix $K$, and let $A'_\sigma$ be the area of the $\sigma_0$-conjugate of $\Lambda$.

\begin{theorem}[Moved and translated vacua]\label{ch4:thm-kernel}
Let $g\in\Un_J(E_f)$, $x\in W_f$ and $z=gx$.
\begin{enumerate}
\item We have $W_gU_xv=U_zW_gv\in\Hfin$. Let $R_g\subset L_0$ represent $L_0/(L_0\cap g^{-1}L_0)$ and $r_y\in W$ satisfy $r_{y,f}-(z+gy)\in L_0$. Then
\[
 V_{g,x}=\sum_{y\in R_g}a_{g,x,y}T_{-r_{y,\infty}}V_0,\qquad a_{g,x,y}=\frac{\Delta_f(g)}{I_g}\zeta_{g,x,y},
\]
with $\zeta_{g,x,y}$ roots of unity, $-r_{y,\infty}\in\Q M$ pairwise incongruent modulo $M$, and $\sum_y|\sigma(a_{g,x,y})|^2=1$ for every $\sigma$. Moreover $V_{g,x}\in\Th(M_g,\psi_{g,x})$ with $\psi_{g,x}(a_\infty)=e_f(z,a_f)\eta(a_f)^{-1}$.
\item Suppose $g$ preserves $L_{0,p}$, and let $m_0\in\cO_E\setminus\{0\}$ satisfy $m_0z_p\in L_{0,p}$. Then $p\nmid I_g$, $\Delta_f(g)$ is a unit at every $p$-adic place, one may take $y_p=0$ for $y\in R_g$, and then $r_y$ with $(m_0r_y)_p\in L_{0,p}$. For $p\nmid q_1$ this means that $m_0r_y$ is integral above $p$.
\item For every $\sigma$ there is $t_\sigma$ with $|t_\sigma|^2=\pi|\sigma(\mathrm{pf})|^2/A'_\sigma$ such that for all $g$, $x$, $w\in H$ and $L>0$
\[
 \|\sigma(\SJ(S_{g,x})w)\|\le\|\sigma(w)\|e^{M_K+w_L(t_\sigma)}(2L+2)^{D_J}.
\]
If $B_{\rm tot}\ge1$, the box bound \eqref{ch2:eq-Schur-jet-box-bound} holds with $M=M_K$, $s=t_\sigma$, $B=B_{\rm tot}$: each row of length $\ell$ costs $\log\ell!+\ell\log|t_\sigma|^2$.
\end{enumerate}
\end{theorem}

\begin{proof}
As $g$ preserves $h$, it preserves $b_f$, $c$, $\eta$; as $L_0=\alpha L_0'$ for a central finite idele $\alpha$, Lemma~\ref{ch3:lem-splitting-character} gives $|\sigma(\Delta_f(g))|^2=[L_0':L_0'\cap g^{-1}L_0']=I_g$. Also $W_gU_xv=\eta(x)W_g\rho_xv=\eta(gx)\rho_{gx}W_gv=U_zW_gv$.

(1) By \eqref{ch3:eq-vacuum}, $W_gv=(\Delta_f(g)/I_g)\sum_{y\in R_g}U_{gy}v$, and $U_zU_{gy}v=\eta(z)\eta(gy)c(z,gy)\rho_{z+gy}v$. By density $r_y$ exists; write $z+gy=r_{y,f}+a_y$ with $a_y\in L_0$. As $U_{a_y}v=v$, $\rho_{z+gy}v=c(r_{y,f},a_y)^{-1}\eta(a_y)^{-1}\rho_{r_{y,f}}v$. So $U_zU_{gy}v=\zeta_{g,x,y}\rho_{r_{y,f}}v$ with $\zeta_{g,x,y}$ a product of values of $\chi_f$, hence a root of unity as $\mathbb A_f=\Q+\widehat\Z$. Apply $\Fk$ (Proposition~\ref{ch4:prop-dictionary}); $-r_{y,\infty}\in\Q M$ as $W=\Q\mathfrak a_0^J$. If $r_{y_1,\infty}-r_{y_2,\infty}\in M$, then $r_{y_1}-r_{y_2}\in\mathfrak a_0^J$, so $g(y_1-y_2)\in L_0$ and $y_1=y_2$. Also $\sum_y|\sigma(a_{g,x,y})|^2=I_g\cdot I_g/I_g^2=1$. For $a\in W$ with $a_f\in gL_0$, as $\eta$ is even and $g$-invariant, $\rho_{-a_f}W_gv=W_g\rho_{-g^{-1}a_f}v=\eta(a_f)^{-1}W_gv$. Commuting $\rho_{-a_f}$ past $\rho_z$ costs $e_f(-a_f,z)=e_f(z,a_f)$. Applying $\Fk$ gives $T_{a_\infty}V_{g,x}=\psi_{g,x}(a_\infty)V_{g,x}$, and as $V_{g,x}\ne0$ the law $T_\mu T_\nu=e^{-i\Imag\langle\mu,\nu\rangle}T_{\mu+\nu}$ makes $\psi_{g,x}$ a semicharacter. The case $x=0$ is the moved vacuum $\Fk(W_gv)$.

(2) Now $g_{\mathfrak q}\in\GL_J(\cO_{E,\mathfrak q})$ for $\mathfrak q\mid p$, so $A_u$ is prime to $p$ and $\Delta_f(g)$ is a $p$-unit by \eqref{ch3:eq-ideal-valuation}. The $p$-component of $L_0\cap g^{-1}L_0$ is $L_{0,p}$, so $p\nmid I_g$ and we may take $y_p=0$. Then $(r_y-z)_p\in L_{0,p}$; multiply by $m_0$. For $p\nmid q_1$, $L_{0,p}=\prod_{\mathfrak q\mid p}\cO_{E,\mathfrak q}^J$.

(3) First let $\sigma=\sigma_0$, let $(\Lambda',t')$ be the conjugate normalised datum of Theorem~\ref{ch2:thm-CM-translate-conjugation}, choose $|\Omega'|^2=2A'_\sigma/\sqrt d$ and put $t_\sigma=\sigma(\mathrm{pf})\as/\Omega'$. By (1) and Proposition~\ref{ch4:prop-vacuum}, $S_{g,x}$ combines theta-product series at scale $c$; that theorem sends each factor $T^\Lambda_v\theta$ to a root of unity times $T^{\Lambda'}_{v'}\theta_{\Lambda'}$, with $v\mapsto v'$ the Galois action on torsion, and $\sigma$ permutes the frame: by the rank-one law, conjugation acts on the translate span projectively through roots of unity. Hence $\sigma(S_{g,x})=\mathcal J_{t_\sigma}(G_\sigma)$ with
\[
 G_\sigma=\sum_{y\in R_g}\sigma(a_{g,x,y})\mu_yT_{-r'_y}V'_0,
\]
$\mu_y$ roots of unity and $V'_0$ the vacuum built from $(\Lambda',t')$. As $v\mapsto v'$ is injective on torsion, conjugation keeps the translates in distinct classes, hence orthogonal (Lemma~\ref{ch2:thm-finite-theta}), and the $T_{-r'_y}$ are isometries (Lemma~\ref{ch2:thm-Fock-reproducing}). With $\sum_y|\sigma(a_{g,x,y})|^2=1$ the averaged Fock norm of $G_\sigma$ equals that of $V'_0$, which is at most $q_1^{2D_J}\Cth^{q_1^2|J|}$ by Proposition~\ref{ch4:prop-one-kernel}. A self-dual lattice has covolume $\pi^{D_J}$ and minimum at least $\delta_d$, so the packing bound \eqref{ch2:eq-Fock-theta-sup} gives $|G_\sigma(z)|\le e^{M_K+N(z)/2}$. If $\sigma\ne\sigma_0$ put $G_\sigma(z)=\overline{G_{\sigma_0}(\bar z)}$, $t_\sigma=\overline{t_{\sigma_0}}$. Theorem~\ref{ch2:thm-Schur-jet} with $F=G_\sigma$, $M=M_K$, $s=t_\sigma$ and \eqref{ch2:eq-Schur-jet-transport} gives both bounds; $M_K$ and $t_\sigma$ do not depend on $g,x$.
\end{proof}

The \emph{stage matrix} $\Mst_j(g,x)$ has entries $\langle S_{\beta,\alpha},\mathcal J_{c_K}\Fk(W_gU_xv)\rangle$ in semistandard-tableau coordinates $SS_j$, with $S_{\beta,\alpha}$ the coefficient polynomials of products of minors \cite{DEP80}.

\begin{proposition}[Covariance of the kernel]\label{ch4:prop-covariance}
For $\gamma\in\Un_J(E)$ with matrix $A$ let $\gamma_\infty$ act on $\C^I$ by the blocks $\tau(A)$, and $R_\gamma f=f\circ\gamma_\infty^{-1}$.
\begin{enumerate}
\item $\gamma_\infty$ is unitary, $(\gamma x)_\infty=\gamma_\infty x_\infty$, $T_yR_\gamma=R_\gamma T_{\gamma_\infty^{-1}y}$, and there is $\cg(\gamma)\in\C^\times$ with $\Fk(W_{\gamma_f}w)=\cg(\gamma)R_\gamma\Fk(w)$ for $w\in\Hfin$. On Taylor series, $\mathcal J_c(\Fk(W_{\gamma_f}w))(z)=\cg(\gamma)\mathcal J_c(\Fk(w))(\gamma_\infty^{-1}z)$.
\item The natural kernel $K^{\rm n}(h,h')=\mathcal J_c(\Fk(W_{g(h,h')}v))$ satisfies $K^{\rm n}(hu,h'u')=K^{\rm n}(h,h')$ for integral $u,u'$, and
\[
 K^{\rm n}(\gamma_fh,\gamma'_fh')(z)=\chi(\gamma,\gamma')K^{\rm n}(h,h')\bigl(g(\gamma,\gamma')_\infty^{-1}z\bigr)
\]
for rational $\gamma,\gamma'$, with $\chi=\cg\circ g$ an algebraic-valued homomorphism.
\item If $p\nmid q_1$ is inert in $K$ and $\bar{\mathfrak P}\ne\mathfrak P$ for every prime $\mathfrak P\mid p$ of $E$, then $\chi(\gamma,\gamma')$ is a unit at every $p$-adic place.
\end{enumerate}
\end{proposition}

\begin{proof}[Sketch]
(a) $\Fk(W_{\gamma_f}v)\circ\gamma_\infty\in\Th(M,\psi_M)=\C V_0$, as $\eta$ depends only on $h(x,x)$. Translates follow from $W_\gamma\rho_rW_\gamma^{-1}=\rho_{\gamma r}$. (b) For integral $(u,u')$, $k=g(u,u')$ preserves $L_0$, $\Delta_f(k)=1$, and Cauchy--Schwarz forces $W_kv=v$; use Remark~\ref{ch4:rem-group-law}. Also $\cg$ is multiplicative over orthogonal blocks and trivial on permutations. (c) $v_p\circ\cg$ is a homomorphism bounded below on integral points, so it vanishes.
\end{proof}

\begin{remark}\label{ch4:rem-quasi}
Quasi-reflections generate $\Un_m(E)$, and $\cg_m(A)^2=\cg_1(\det A)^2$; this is used in Section~6.
\end{remark}

Let $p\nmid q_1d$ be odd and inert in $K$, $\lambda$ a place of $F$ above $p$ with $\lambda\cO_E=\mathfrak P\bar{\mathfrak P}$, $F_\lambda=E_{\mathfrak P}\supset\cO_\lambda$ of residue size $q_\lambda=p^{n'_v}$, and $q_h=p^{n'_v/2}$. Let $X_\lambda=E_{\mathfrak P}^J$ (matrices over $F_\lambda$) $\supset L_X=\cO_\lambda^J$, and $Y_\lambda=E_{\bar{\mathfrak P}}^J\supset L_Y$. For a lattice $L_q\subset L_X$ put $Q(L_q)=[L_X:L_q]^{-1}\sum_{y\in L_q^\perp/L_Y}U_yv$. For $f$ locally constant with compact support and invariant under $L_q$, put $\Theta_\lambda(f)=\sum_{x\in X_\lambda/L_q}f(x)U_xQ(L_q)$.

\begin{proposition}[The kernel at a split place]\label{ch4:prop-split}
$\Theta_\lambda$ is well defined and linear into $\Hfin$, with $\Theta_\lambda(\mathbf 1_{L_X})=v$. Let $g\in\Un_J(E_f)$ act on $X_\lambda$ by $Z\mapsto h'Zh^{-1}$, and let $g^\lambda$ be its component away from $\lambda$. Put $L=h\cO_\lambda^{n_j}$, $L'=h'\cO_\lambda^{n_{j+1}}$ and $\len L=-\ordz\det h$. Then
\[
 W_gv=\xi_E(\bar{\mathfrak P})^{\,n_{j+1}\len L-n_j\len L'}\,W_{g^\lambda}\Theta_\lambda(\mathbf 1_{L,L'}),
\]
where $\mathbf 1_{L,L'}(Z)=1$ if $ZL\subset L'$ and $0$ otherwise. Moreover $v_p(\xi_E(\bar{\mathfrak P}))=v_p(q_h)=n'_v/2$ whenever $v_p(p)=1$.
\end{proposition}

\begin{proof}[Sketch]
The halves pair perfectly by $\Tr_{F_\lambda/\Q_p}(\sqrt{-d}^{-1}\sum_jx_jy_j)$ ($F_\lambda/\Q_p$ unramified): $L_X^\perp=L_Y$, $[N^\perp:M^\perp]=[M:N]$; character orthogonality removes the choices. The vacuum formula \eqref{ch3:eq-vacuum} splits over the halves and the places off $\lambda$, with $AL_X=\{Z:ZL\subset L'\}$ for $A:Z\mapsto h'Zh^{-1}$. Since $\xi_E(\mathfrak P)\xi_E(\bar{\mathfrak P})=\Nm\mathfrak P$, the indices give $\Delta_f(g)/[AL_X:AL_X\cap L_X]=\xi_E(\bar{\mathfrak P})^{\ordz\det A}$, and $\ordz\det A=n_{j+1}\len L-n_j\len L'$; the valuation is \eqref{ch3:eq-ideal-valuation}. The same holds for any equivariant theta pairing whose local datum is the lattice vacuum: target Hecke operators become Hecke operators on the vacuum datum.
\end{proof}

An edge $(L'',L)$ of type $i$ means $pL\subset L''\subset L$, $\dim L/L''=i$. On functions of tuples with a lattice component at $\lambda$ put $(\mathsf T^{(j)}_iF)(c,L)=\sum_{(M,L_\lambda)\text{ of type }i}F(c,L^{(M)})$ and $\mathsf E^{(j)}_i=q_h^{-i(n_j-i)}\mathsf T^{(j)}_i$.

\begin{theorem}[The one-lift Hecke relation]\label{ch4:thm-hecke}
Let $K_jF(c',L')=c_K\sum_{(c,L)}|\Gamma_{c,L}|^{-1}\kappa(c,L;c',L')F(c,L)$ be a class-sum lift with kernels $\kappa=\mathrm{Ev}(U_xW_gv)$, $\mathrm{Ev}$ linear, where $g$ has the shape of Proposition~\ref{ch4:prop-split} with $L=L_\lambda$, $L'=L'_\lambda$, and $x$ has zero $\lambda$-part, $g^\lambda$ and $x$ being unchanged when $L_\lambda$ or $L'_\lambda$ changes. With $m_*=(\xi_E(\bar{\mathfrak P})/q_h)^{n_{j+1}}$, $u=(\xi_E(\bar{\mathfrak P})/q_h)^{n_j-n_{j+1}}$ and $x_*=(m_*q_h^{\tfr-2k})_{0\le k\le\tfr}$,
\[
 \mathsf E^{(j+1)}_iK_jF=u^iK_j\Bigl(\sum_{l=0}^ie_l(x_*)\,\mathsf E^{(j)}_{i-l}F\Bigr)\qquad(i\ge0),
\]
and $u$ and $m_*$ are $p$-adic units.
\end{theorem}

\begin{proof}[Sketch]
By Proposition~\ref{ch4:prop-split} the kernel is $\xi_E(\bar{\mathfrak P})^{n_{j+1}\len L-n_j\len L'}$ times a $\Z$-linear function of $\mathbf 1_{L,L'}$ independent of the lattices. For $Z$ with $ZL\subset L'$ of rank $\varrho$ on $L/pL$, the type-$i$ edges $(L_1,L')$ with $ZL\subset L_1$ number $[n_{j+1}-\varrho,i]_{q_\lambda}$, and the type-$k$ edges $(L,A_1)$ with $ZA_1\subset L'$ number $[n_j-\varrho,k]_{q_\lambda}$; $q$-Vandermonde moves a target Hecke operator to the source with weights $q_\lambda^{(i-l)(\tfr+1-l)}[\tfr+1,l]_{q_\lambda}$, and the Gaussian binomial theorem gives $e_l(q_h^{\tfr},\dots,q_h^{-\tfr})=q_h^{-l(\tfr+1-l)}[\tfr+1,l]_{q_h^2}$. Counting orbit pairs from either end moves the sum across the class sum; the powers of $q_h$ cancel. The relation telescopes along the chain.
\end{proof}

\begin{remark}\label{ch4:rem-transfer}
Inverting this relation with the complete homogeneous symmetric polynomials gives an integral transfer of Hecke operators along the chain, at a cost of $q_h^{(\tfr+1)r}$ per lift.
\end{remark}

\section{The seesaw identity}\label{ch4:sec-seesaw}
\providecommand{\Sh}{\mathrm{Sh}}
\providecommand{\sst}{s_{\mathrm{str}}}
\providecommand{\Ad}{\mathbb A}
\providecommand{\Hom}{\operatorname{Hom}}
\providecommand{\vol}{\operatorname{vol}}
\providecommand{\ev}{\operatorname{ev}}
\providecommand{\citeneeded}[1]{\textsuperscript{[citation needed: #1]}}

The chain $\Theta_\xi$ of Chapter~3 is a composite of theta lifts between indefinite unitary groups. To estimate it we transport it to the definite tower of Definition~\ref{ch4:def-tower}, where forms are finite tables. The mechanism is the seesaw principle \cite{Kud84}, realised here by unfolding along a string of isotropic vectors: each arrow removes one vector from the string, and at the end the line of norm $-N$ is moved to the definite side. The unfolding is proved in full once (Theorem~\ref{ch4:thm-stage}). The iteration, the double step and the terminal pair are then described by their statements, and the section ends with the separation of the archimedean constant (Theorem~\ref{ch4:thm-separation}).

\emph{Hook-graded spaces.} Let $E/F$ be a CM extension, fix $j_*\in E^\times$ with $\bar j_*=-j_*$, a nontrivial character $\psi_F$ of $\Ad_F/F$, and $N\in F^\times$. A \emph{hook-graded} space is $V=X\oplus S$, where $X$ is nondegenerate of grade $0$ and orthogonal to a string $S$ with basis $e_0,\dots,e_{\sst-1}$. The vector $e_a$ has grade $\sst-1-2a$. We have $\langle e_a,e_b\rangle=1$ if $a+b=\sst-1$ and $a\ne b$, and the middle vector, present when $\sst$ is odd, has norm $-N$. All other pairings vanish. Let $V'=X'\oplus S'$ be built in the same way with string length $\sst-1$. The \emph{shortening map} $\Sh\colon V\to V'$ kills $X$ and $e_{\sst-1}$ and sends $e_a$ to $t_ae'_a$ with $t_a\in E^\times$. Put $L=V_{>0}$, $W=V_0$, $G=\Un(V)(\Ad_F)$ and $G'=\Un(V')(\Ad_F)$. The \emph{Bessel group} $B\subset\Un(V)$ consists of the $g$ with $(g-1)e_a\in V_{>\mathrm{gr}(e_a)}$ for every string vector of grade $\ge0$, and $B'\subset\Un(V')$ is defined likewise. Let $U\subset B$ be the group of $u$ with $u-1$ raising grades by at least two, and put
\[
 \chi_{\Sh}(u)=\psi_F\bigl(\operatorname{Tr}_{E/F}\bigl(\tfrac{j_*}2\operatorname{tr}(\Sh^\dagger\Sh(u-1))\bigr)\bigr).
\]
A function $\Xi$ on $G$ is \emph{generic} if it is measurable, left $B(F)$-invariant and satisfies $\Xi(ug)=\chi_{\Sh}(u)^{-1}\Xi(g)$ for $u\in U(\Ad_F)$. On $\Hom_E(V,V')$, with the form $\operatorname{Tr}_{E/F}(-j_*^{-1}\operatorname{tr}(M^\dagger M'))$, let $\omega$ be the joint oscillator action of $G\times G'$ and $\Theta$ its rational theta sum. In the mixed model the first positions are $P\in\Hom(L,V')$ and the residual positions are $Q\in\Hom(W,V'_{<0})$. Write $\Theta_P$ and $\Theta_{P,Q}$ for the partial sums, and put $P_0=\Sh|_L$ and $Q_0=\mathrm{pr}_{V'_{<0}}\Sh|_W$. Let $\Omega$ be the set of rational first positions $P$ with $(P-P_0)(V_g)\subset V'_{\ge g}$ for every $g>0$.

\begin{proposition}[One-step transfer]\label{ch4:prop-transfer}
Let $\Xi$ be generic, $x\in G$, $f$ a Schwartz--Bruhat datum and $y$ a measurable left $\Un(V')(F)$-invariant function on $G'$. Suppose that $\int_{[B]}|\Xi(rx)|\sum_P|\Theta_P(\omega(rx,h)f)|\,dr$ and $\int_{[B]}|\Xi(rx)|\sum_{P\in\Omega}\sum_Q|\Theta_{P,Q}(\omega(rx,h)f)|\,dr$ are finite for every $h$ and integrable against $|y|$ on $\Un(V')(F)\backslash G'$ and on $B'(F)\backslash G'$ respectively. Then
\[
 P'_x(h)=\int_{[B]}\Xi(rx)\sum_{P\in\Omega}\Theta_{P,Q_0}(\omega(rx,h)f)\,dr
\]
converges absolutely, $P'_x$ is left $B'(F)$-invariant, and
\[
 \int_{\Un(V')(F)\backslash G'}y(h)\int_{[B]}\Xi(rx)\Theta(\omega(rx,h)f)\,dr\,dh=\int_{B'(F)\backslash G'}y(h)P'_x(h)\,dh .
\]
\end{proposition}

\begin{proof}[Sketch]
Rational covariance sends $\Theta_P$ to $\Theta_{\delta^{-1}P\gamma|_L}$. On the unipotent fibre the slice at $P$ transforms by a character $\chi_P$, and the fibre integral vanishes unless $\chi_P=\chi_{\Sh}$. Test this with the Eichler unipotents $u_z(v)=v+z\langle v,y\rangle x-\bar z\langle v,x\rangle y-\tfrac12\langle y,y\rangle z\bar z\langle v,x\rangle x$, for $x,y\in L$ with $y\perp x$. Survival forces the Gram identity $\langle Px,Py\rangle=\langle\Sh x,\Sh y\rangle$ and the injectivity of $P$. Witt extension then supplies a rational isometry $\delta$ with $P=\delta^{-1}P_0$, so the first unfolding keeps one rational orbit of first positions. The stabiliser of $P_0$ fixes the non-negative target string and lies in $B'$. Regrouping over $B'(F)$ leaves the positions $\Omega=B'(F)P_0$: these are the surviving maps $w$ for which $w-\Sh$ has degree $\ge0$, and $B'$ preserves this agreement exactly. A second Eichler test on the residual block forces $Q=Q_0$. The majorants justify every exchange by Tonelli and Fubini.
\end{proof}

\begin{theorem}[One unfolding stage]\label{ch4:thm-stage}
Write $G=G_\infty\times G_f$ and $B(\Ad_F)=B_\infty\times B_f$. Let $J\le A$ be compact open subgroups of $G_f$, let $\mathfrak q\ge1$ be an integer and $C\subset G_f$ compact, such that for each $c\in C$ some $\mathfrak q$-power of every element of $cJc^{-1}$ lies in $A$. Normalise $\vol(B_f\cap A)=1$. Let $\Xi$ be generic, right $J$-invariant and supported over $B_fC$, let $f$ be fixed by $\omega((1,J),1)$, and let $z$ be measurable and left $\Un(V')(F)$-invariant on $G'$. Write $Z(g)=\int z(h)\Theta(\omega(g,h)f)\,dh$ for its descent and $\Lambda$ for the same integral with absolute values. Assume (I) $\int_{B(F)\backslash G}|\Xi|\Lambda<\infty$, and (II) the hypotheses of Proposition~\ref{ch4:prop-transfer} at every point $(g_\infty,g_t)$ below, with $y=z$. Then there is a finite set $\mathcal T\subset G_f/J$, with representatives $g_t$ and multiplicities
\[
 \mu(t)=[B_f\cap g_tJg_t^{-1}:B_f\cap g_tJg_t^{-1}\cap A]
\]
each dividing a power of $\mathfrak q$, such that
\[
 \int_{B(F)\backslash G}\Xi Z\,dg=\vol(J)\sum_{t\in\mathcal T}\frac1{\mu(t)}\int_{B_\infty\backslash G_\infty}\int_{B'(F)\backslash G'}z(h)P'_{(g_\infty,g_t)}(h)\,dh\,d\dot g_\infty ,
\]
with all integrals absolutely convergent and independent of the representatives. Moreover each $P'_x$ is left $B'(F)$-invariant and satisfies $P'_x(u'h)=\chi'(u')^{-1}P'_x(h)$ on the group $U'$ of grade-raising unipotents of $V'$, where $\chi'(u')=\psi_F(\operatorname{Tr}_{E/F}(\frac{j_*}2\operatorname{tr}(\Sh\Sh^\dagger(u'-1))))$.
\end{theorem}

\begin{proof}
\emph{Unimodularity.} Every $g\in B$ preserves the grade filtration and induces an isometry of $W$ fixing the middle vector, hence preserving $X$. Thus $B=N_B\rtimes M_X$, where $N_B$ is unipotent and $M_X\cong\Un(X)$. The modular function is trivial on $N_B$. On $M_X$ it is an $F$-rational character of $\Un(X)$. Over a splitting field $\Un(X)\cong\GL(X)$ has character group $\Z\det$, on which the Galois conjugation acts by $\det\mapsto\det^{-1}$, so this character is trivial. Hence $B(\Ad_F)$ is unimodular, and Weil's formula in stages gives, for every measurable left $B(F)$-invariant $F_0\ge0$,
\[
 \int_{B(F)\backslash G}F_0=\int_{B_\infty\backslash G_\infty}\int_{B_f\backslash G_f}\int_{[B]}F_0(\rho g)\,d\rho\,d\dot g_f\,d\dot g_\infty .
\]

\emph{The integrand.} Since $\Theta$ is invariant under rational points, $F=\Xi Z$ is left $B(F)$-invariant. It is right $J$-invariant, because $\omega$ is a representation and $f$ is $J$-fixed. It is supported over $B_fC$, and it is integrable by (I).

\emph{The finite cut.} Only finitely many cosets of $CJ/J$ exist. On each $B_f$-orbit meeting $CJ/J$ choose $xJ$ with $x\in C$, and let $\mathcal T$ consist of its orbit under $H=B_f\cap A$. Put $L_x=B_f\cap xJx^{-1}$. The $H$-orbit of $xJ$ has $[H:H\cap L_x]$ elements, and the stabiliser $L_x$ has volume $[L_x:H\cap L_x]/[H:H\cap L_x]$. So, giving each retained coset the weight $1/\mu$ with $\mu=[L_x:L_x\cap A]$, we get $\int_{B_f}w(r^{-1}gJ)\,dr=1$ for $g\in B_fC$. Consequently, for right $J$-invariant $\varphi$ supported in $B_fC$,
\[
 \int_{B_f\backslash G_f}\int_{B_f}\varphi(bg)\,db\,d\dot g_f=\vol(J)\sum_t\mu(t)^{-1}\int_{B_f}\varphi(rg_t)\,dr .
\]
Take a normal open subgroup $U_0\subset L_x$ inside $L_x\cap A$. Every element of the finite group $L_x/U_0$ has $\mathfrak q$-power order, so by Cauchy's theorem its order, and hence $\mu$, divides a power of $\mathfrak q$.

\emph{The inner period.} Fix $x=(g_\infty,g_t)$. By (II) and Tonelli, $(r,h)\mapsto\Xi(rx)z(h)\Theta(\omega(rx,h)f)$ is absolutely integrable on $[B]\times\Un(V')(F)\backslash G'$. Fubini and Proposition~\ref{ch4:prop-transfer} give
\[
 \int_{[B]}F(rx)\,dr=\int_{\Un(V')(F)\backslash G'}z(h)\int_{[B]}\Xi(rx)\Theta(\omega(rx,h)f)\,dr\,dh=\int_{B'(F)\backslash G'}zP'_x .
\]
Substituting into the two previous displays proves the identity. Independence of $g_t$ follows by right substitution in $[B]$.

\emph{Genericity.} Let $R=\{\gamma\in B:\gamma|_L=1\}$ and let $N_L$ consist of the Levi lifts of the transformations $\nu$ of $L$ with $\nu-1$ raising grades by two. Then $B=R\rtimes N_L$, and $\nu\mapsto P_0\nu$ is a bijection from $N_L(F)$ onto $\Omega$, so
\[
 P'_x(h)=\int_{[R]}\int_{N_L(\Ad_F)}\Xi(\rho nx)\Theta_{P_0,Q_0}(\omega(\rho nx,h)f)\,dn\,d\rho .
\]
For $u'\in U'$ let $b$ be the Levi lift of $(\Sh|_L)^{-1}u'\Sh|_L$ and put $\gamma=\rho b\rho^{-1}\in U$. At the principal positions $(\gamma,u')$ acts by $\chi_{\Sh}(\gamma)\chi'(u')^{-1}$. Substituting $n=bn'$ and using the genericity of $\Xi$ gives $P'_x(u'h)=\chi'(u')^{-1}P'_x(h)$.
\end{proof}

\begin{remark}[Convergence]\label{ch4:rem-convergence}
For the chain, (I) and (II) hold at every stage. A rational frame $P$ with the Gram matrix of $P_0$ is reached from $P_0$ by a rational isometry whose height, and that of its inverse, is polynomial in the height $H(P)$. The residual lattice sum therefore costs a power of $H(P)$, while the first position gives arbitrary decay in $H(P)$. So the absolute sum of the second-position slices is integrable against every rapidly decreasing test. Theta descent along a datum supported on injective matrices at a split mark preserves rapid decrease, so every descended test is rapidly decreasing. At the real places the reference lifts are cuspidal and square-integrable by the fixed-vector projections. A lift of a polynomial Fock datum is a smooth compactly supported convolution of the reference lift, and the projection law of the two edges follows from Schur's lemma. These inputs rest on two published results. The first is the irreducibility and admissibility of the discrete-series projection of the oscillator representation of $(\Un(p,q),\Un(r,s))$, which follows from Howe duality (R.~Howe, \emph{Transcending classical invariant theory}, J. Amer. Math. Soc. 2 (1989); A.~Ichino, Adv. Math. 405 (2022))\cite{Howe89,Ich20}. The second is the theorem of J.-S.~Li (Duke Math. J. 61 (1990)) on lowest types of minimal degree in the joint harmonics: the two edge projections agree on the joint highest-weight line and do not vanish there\cite{Howe89}\cite{LiJS90}.
\end{remark}

\begin{remark}[Consecutive stages]\label{ch4:rem-consecutive}
For $\sst\ge2$ there is a next shortening map $\Sh'\colon V'\to V''$ with $\Sh'^\dagger\Sh'=\Sh\Sh^\dagger$. Its coefficients are explicit ratios of the $t_a$ and of the antidiagonal pairings. Hence $\chi'=\chi_{\Sh'}$, and $B'$ and $U'$ are the groups $B$ and $U$ of the instance $(V',V'',\Sh')$. The output of Theorem~\ref{ch4:thm-stage} is therefore generic for the next stage.
\end{remark}

\begin{proposition}[The iterated seesaw]\label{ch4:prop-iterated}
Let $V_0,\dots,V_R$ be successive hook-graded spaces with shortening maps $\Sh_k$, where $V_k$ has string length $\sst-k$. Let $z_R$ be a target, $z_k$ its successive descents, $\Xi_0$ a generic seed, and $\Xi_{k+1}(x_0,\dots,x_k)=P'_{x_k}$ formed from $\Xi_k$. Assume the hypotheses of Theorem~\ref{ch4:thm-stage} at every stage. Then $\Pi_k=\int_{B_k(F)\backslash G_k}\Xi_kz_k$ converges absolutely, and
\[
 \Pi_k(x_0,\dots,x_{k-1})=\sum_{t_k\in\mathcal T_k}\frac{\vol(J_k)}{\mu_k(t_k)}\int_{B_{k,\infty}\backslash G_{k,\infty}}\Pi_{k+1}\bigl(x_0,\dots,x_{k-1},(g_{k,\infty},g_{k,t_k})\bigr)\,d\dot g_{k,\infty}.
\]
The cuts $\mathcal T_k$ do not depend on the points, and each $\mu_k(t_k)$ divides a power of an integer $\mathfrak q_k$.
\end{proposition}

\begin{proof}[Sketch]
It suffices that each output is an admissible input. Right invariance under $J_{k+1}$ follows by acting on the datum. For the support, write $h=b'a(\beta)mk$ by the Iwasawa decomposition for the flag of the positive target string \cite[\S3.3.2]{Tits79}. The first-position condition bounds the $\beta_b^{-1}$ and the middle vector. The character test on conjugated root unipotents bounds the ratios $\beta_b/\beta_{b+1}$. So $h\in B'\cdot(\text{compact})$, and $h\in B'K'_v$ at good places. The $\mathfrak q$-power condition holds because the levels are pro-$p$ at the marks. Theorem~\ref{ch4:thm-stage} then applies stage by stage, by descending induction.
\end{proof}

In the tower take $R=m-2$ ordinary arrows, $\sst=m-1$ odd and $s_j=m-1-j$. For $0\le j\le R$,
\[
 \dim V_j=n_j+s_j=r+j\ttt,\qquad \operatorname{sig}(V_j)=(n_j+\lfloor s_j/2\rfloor,\lceil s_j/2\rceil).
\]
The grade-zero part is positive definite $X_j$ with an extra line of norm $-N$ when $s_j$ is odd. Appending $M=X_{m-1}$ and the definite target $Y$ of rank $n_m-1$ gives the $m$ arrows of Definition~\ref{ch3:def-chain}.

\begin{proposition}[The double step]\label{ch4:prop-double}
Consider two consecutive unfoldings, of string lengths $\sst$ and $\sst-1$. Let $\Lambda_{1,X}$ and $\Lambda_{2,X}$ be rational Lagrangians of $\Hom(X,X')$ and $\Hom(X',X'')$, and put $\mathbb L=\Lambda_{1,X}\oplus\Lambda_{2,X}$. The two principal slices combine into the joint datum $\Phi[\varphi_1,\varphi_2](x_1,x_2)=\int_{X'_0(\Ad_F)}\varphi_1(x_1;a)\varphi_2(x_2;a)\,da$ on $\mathbb L(\Ad_F)$, on which $\Un(X)\times\Un(X')\times\Un(X'')$ acts by an action $\omega_3$ with invariant theta sum $\theta_3$. Then for $k\in\Un(X'')(\Ad_F)$,
\[
 P''_{x'}(kl)=c\int_{N_{L'}(\Ad_F)}\chi''(u''(n'))^{-1}\int_{N_L(\Ad_F)}\chi'(\iota(n))^{-1}\,\mathfrak D(\Xi_x;\Phi^{n,n';l})(k)\,dn\,dn',
\]
where $c=\vol[K_R]\vol[K]$, $\Xi_x(m)=\Xi(mx)$, $\iota(n)$ and $u''(n')$ are the compensators, and
\[
 \mathfrak D(\Psi_0;\Phi)(k)=\int_{[\Un(X')]}\int_{[\Un(X)]}\Psi_0(m)\,\theta_3(\omega_3(m,m',k)\Phi)\,dm\,dm'
\]
is the composite theta lift $\Un(X)\to\Un(X')\to\Un(X'')$.
\end{proposition}

\begin{proof}[Sketch]
At odd length $P'_x$ depends only on $\Xi|_{\Un(X)}$, through a Whittaker-type integral along the Levi compensators $\iota(n)$. At the even length the companion statement uses non-Levi compensators $u''(n')$. Joining the two Hom spaces by $M\mapsto M^\dagger$ gives one symplectic space $\Hom(V',V^-\oplus V'')$, in which the stacked map $(\Sh^\dagger,\Sh')$ is isotropic. The Fourier--Jacobi group $K$ of the middle space acts on both slices by residual Heisenberg translations. The two dual translations have opposite signs, so the $[K]$-integral averages to $\mathbf 1_{a=b}$ and collapses to an integral along the isotropic line $\ell_{\rm st}$. The graded shift $\iota(n)$ fixes $X'$ and normalises $K$, so it is harmless in this collapse. The definite groups act on the slices through bounded operators that intertwine the residual Heisenberg operators, and composing the two unfoldings gives the formula.
\end{proof}

\begin{remark}\label{ch4:rem-compensators}
At unmarked places, replacing $\frac12$ by a trace-one $\tau\in\cO_E$ in the even compensator makes it integral, so the unfolding introduces no scalar there. At split places above the level prime, reducing the two middle lines along their common isotropic line gives a neighbour of the standard lattice, and the joint datum becomes the correlated residue sum used in Section~6.
\end{remark}

\begin{proposition}[Definite composite lifts]\label{ch4:prop-definite}
Let $\sigma$ be an irreducible representation of $C=\Un(X)(F_\infty)$, $\psi$ an algebraic form of type $\sigma$ and level $K_1$, $t$ a linear form on $W_\sigma$, and $\tilde\psi_t(g)=t(\sigma(g_\infty)^{-1}\psi(g_f))$. Consider joint data $\Phi_\infty\otimes\Phi_{\rm fin}$ with $\Phi_{\rm fin}$ fixed by $K_1\times K_2\times K_3$. Either $\mathfrak D(\tilde\psi_t;\cdot)$ vanishes for all data, or there is an irreducible representation $\tau$ of $\Un(X'')(F_\infty)$, determined by $\sigma$ and the real oscillator alone, such that
\[
 \mathfrak D(\tilde\psi_t;\Phi_\infty\otimes\Phi_{\rm fin})(k)=F(k_f)\bigl(\tau(k_\infty)b_t(\Phi_\infty)\bigr).
\]
Here $b_t(\Phi_\infty)\in W_\tau$ depends only on $(t,\Phi_\infty)$, and $F=F[\psi,\Phi_{\rm fin}]$ is an algebraic form of type $\tau^*$ and level $K_3$ that depends only on the finite data.
\end{proposition}

\begin{proof}[Sketch]
The joint slice datum carries the representation $\omega_3$ with invariant theta sum. By the Stone--von Neumann theorem the commutant of the Schr\"odinger operators is scalar, so $\omega_3=\omega_3^\infty\otimes\omega_3^{\rm fin}$ and pure data split. By class finiteness \cite[Theorem~5.1]{Borel63}, $\mathfrak D$ is a finite sum over classes of integrals over the compact group $C\times C'$. At the real places the definite Weil representation agrees with the Fock action up to a character, and it is multiplicity free with injective type correspondence (M.~Kashiwara and M.~Vergne, Invent. Math. 44 (1978); R.~Howe, Trans. AMS 313 (1989))\cite{Howe89}\cite{KV78}. The invariants under the compact middle group of a tensor product of two multiplicity-free representations are again multiplicity free. Hence the $\sigma$-isotypic part of the $C'$-invariants is $0$ or $\sigma\otimes\tau$. Schur orthogonality, $\int_Ct(\sigma(c)^{-1}w)\sigma(c)a\,dc=(\dim\sigma)^{-1}t(a)w$, separates the two factors. The same holds for arbitrary joint Schwartz--Bruhat data.
\end{proof}

\begin{corollary}[Typed stages]\label{ch4:cor-typed}
Suppose that $\Xi_0(a(g_\infty,g_{0,t}))=t_0(g_\infty)(\sigma_0(a_\infty)^{-1}\psi_0(t)(a_f))$ on $\Un(X_0)(\Ad_F)$. Then at every even stage $2i$ either $\Xi_{2i}\equiv0$, or $\Xi_{2i}(al)=t_{2i}(\sigma_{2i}(a_\infty)^{-1}\psi_{2i}(a_f))$ for every $l$. Here $\sigma_{2i}$ depends only on $\sigma_0$ and the real oscillators, $\psi_{2i}$ only on finite data, and $t_{2i}$ only on archimedean data.
\end{corollary}

\begin{proof}[Sketch]
By Propositions~\ref{ch4:prop-double} and~\ref{ch4:prop-definite}, one double step maps a typed, separated source to a typed, separated output. Which alternative occurs depends only on $\sigma$, so it is independent of the points. Induct on $i$.
\end{proof}

\emph{The terminal pair.} After $\sst-1$ arrows the source is $V=X\oplus Ee$ with $\langle e,e\rangle=-N$. Let $M$ and $Y$ be definite, put $W=Y\oplus(Ee)^-$, which is definite, and let $\iota\colon\Un(Y)\to\Un(W)$ fix the line. Put
\[
 J(A,B)=\bigl(A|_X,(B,(A|_{Ee})^\dagger)\bigr)\colon\ \Hom(V,M)\oplus\Hom(M,Y)\to\Hom(X,M)\oplus\Hom(M,W).
\]

\begin{proposition}[Terminal pair]\label{ch4:prop-terminal}
For a typed source at $x$, the integral
\[
 L_x(k)=\int_{[\Un(M)]}\int_{[\Un(X)]}\Xi(ax)\,\theta_V(\omega_V(ax,h)f_0)\,\theta_Y(\omega_Y(h,k)f_1)\,da\,dh
\]
converges absolutely and equals the restriction to $\Un(Y)$ of the definite composite lift with datum $\Phi_x=J_*((\omega_V(x,1)f_0)\otimes f_1)$. With $\lambda=\tau^*$ we have $L_x(k)=\ev(b_x)(\lambda(\iota(k_\infty))^{-1}F_x(\iota(k_f)))$. Let $\psi_Y$ be an algebraic form of type $\sigma_Y$ with coefficient $z_Y$ along a unit vector $v_Y$, and let $S\colon\lambda|_{\Un(Y)}\to\sigma_Y$ be an intertwiner. Then
\[
 \int_{[\Un(Y)]}L_x\,\overline{z_Y}=c_{\rm top}(\ev(b_x),v_Y)\,\langle S(F_x\circ\iota),\psi_Y\rangle_{\rm alg},
\]
and the pairing is zero if no such intertwiner exists.
\end{proposition}

\begin{proof}[Sketch]
Negating the form on the line changes the sign of the adjoint, which compensates the sign of the trace under conjugation. So $J$ is symplectic and intertwines the actions of $\Un(X)$, $\Un(M)$ and $\Un(Y)$, and $\theta_V\theta_Y=\theta(\omega(a,h,\iota(k))\Phi_x)$. Proposition~\ref{ch4:prop-definite} applies on $X,M,W$. Restriction from $\Un(n)$ to $\Un(n-1)$ is multiplicity free at each real place, and the class formula with Schur orthogonality gives the period of the definite restriction as $c_{\rm top}\langle\mathrm{res}\,\psi,\cdot\rangle_{\rm alg}$.
\end{proof}

\begin{remark}\label{ch4:rem-terminal}
The same holds for a definite length-one source. At a split principal-level place of residue cardinality $Q$, the retained line is rescaled by a norm-one diagonal element. Its vacuum is then a sum of standard translates with normalisation $Q^{h/2}$ and denominators $Q^h$.
\end{remark}

\begin{theorem}[Separation at the terminal cut]\label{ch4:thm-separation}
Consider a family of chains indexed by finite twists $\xi$ and sources $\phi$, all with the same real data and the same typed initial linear form, with $\sst=R+1=m-1$ odd. Let $\Phi_R$ be the upward lift of the Poincar\'e series $\Phi_0(g)=\sum_{B_0(F)\backslash\Un(V_0)(F)}\Xi_0(\gamma g)$, and let $z_R$ be the descent of $z_Y$ through the terminal pair. Assume the absolute integrability hypotheses above, and normalise $\vol(J_{\xi,k})=1$. Put $R_{\xi,t,\phi}=S(F_{\xi,t,\phi}\circ\iota)$. Then there is $c_\infty\in\C$, independent of $\xi$, $\phi$ and $\psi_Y$, with
\[
 \int_{\Un(V_R)(F)\backslash G_R}\Phi_Rz_R=c_\infty\Bigl\langle\sum_{t}\prod_{k=0}^R\mu_{\xi,k}(t_k)^{-1}R_{\xi,t,\phi},\ \psi_Y\Bigr\rangle_{\rm alg}.
\]
If the full row lift is the coefficient along $v_Y$ of an algebraic form $A_{\xi,\phi}$ of type $\sigma_Y$, then $A_{\xi,\phi}=(\dim\sigma_Y)\,c_\infty\sum_t\prod_k\mu_{\xi,k}(t_k)^{-1}R_{\xi,t,\phi}$.
\end{theorem}

\begin{proof}
Fold the Poincar\'e series and apply Fubini at each arrow. This turns the pairing into $\int_{B_0(F)\backslash G_0}\Xi_0z_0$, which Proposition~\ref{ch4:prop-iterated} expands into a nested cut sum whose innermost term is $\int_{B_R(F)\backslash G_R}\Xi_Rz_R$. At string length one the positive grades vanish, so $B_R$ is the stabiliser $\Un(X)$ of $e$. The last cut gives
\[
 \sum_{t_R}\mu_{\xi,R}(t_R)^{-1}\int_{\Un(X)(F_\infty)\backslash G_{R,\infty}}I(x_R),\qquad I(x_R)=\int_{[\Un(X)]}\Xi_R(ax_R)z_R(ax_R)\,da .
\]
Insert the definition of $z_R$ through $z_M$ and $z_Y$, and reorder by Fubini, so that $I(x_R)=\int_{[\Un(Y)]}L_{x_R}\overline{z_Y}$. By Corollary~\ref{ch4:cor-typed} the source at $x_R$ is typed with separated data, so Proposition~\ref{ch4:prop-terminal} gives $I(x_R)=a(g)\langle R_{\xi,t,\phi},\psi_Y\rangle_{\rm alg}$. Here $a(g)=c_{\rm top}(\ev(b_g),v_Y)$ is Borel and depends only on the real points $g=(g_{0,\infty},\dots,g_{R,\infty})$.

Next we collapse the nested archimedean integrals. If every finite scalar vanishes, take $c_\infty=0$. Otherwise fix an instance with nonzero scalar. Dividing the absolutely integrable, invariant integrand by this scalar shows that $a$ is $\Un(X)(F_\infty)$-invariant and integrable in its last variable for every choice of the earlier points. Its integral $\bar a$ is Borel in the earlier points, by Fubini--Tonelli on the $\sigma$-compact quotient. The pairing becomes $\bar a\,\langle R',\psi_Y\rangle_{\rm alg}$ with $R'=\sum_{t_R}\mu_{\xi,R}(t_R)^{-1}R_{\xi,t,\phi}$. Replacing $x_k$ by $(b,1)x_k$ with $b\in B_{k,\infty}$ leaves $\Xi_{k+1}$ unchanged, by right substitution on $[B_k]$ and unimodularity, so $\bar a$ is left $B_{k,\infty}$-invariant in its $k$-th variable. Repeating the argument down to $k=0$ produces a constant $c_\infty$ determined by $a$ and the real measures alone. This gives the displayed identity.

Finally, the compact average of the orthogonal projection onto $\C v_Y$ commutes with $\sigma_Y$ and has trace one, so it equals $(\dim\sigma_Y)^{-1}$ times the identity. Hence the coefficient pairing equals $\langle A_{\xi,\phi},\psi_Y\rangle_{\rm alg}/\dim\sigma_Y$. The form $\langle\,,\rangle_{\rm alg}$ is positive definite and $\psi_Y$ is arbitrary, which proves the equality of forms.
\end{proof}

\begin{remark}[The constant $c_\infty$]\label{ch4:rem-constant}
The constant $c_\infty$ is an archimedean period and need not be algebraic. Since it is common to all twists and all sources, it cancels in every ratio $\det P_1/\det P_\xi$ of Chapter~3. If $c_\infty=0$, every lift vanishes and there is nothing to normalise. Otherwise one rescaling of the Poincar\'e map by $c_\infty^{-1}$, together with a fixed integer $D$, removes it. After this rescaling the cut data $\sum_t\mu_\xi(t)^{-1}T_{\xi,t}$ have coefficients integral away from the primes dividing $q_\xi$, with an explicit absolute bound at $\xi=1$, where every $\mu=1$.
\end{remark}

\begin{remark}[Kernel reversal]\label{ch4:rem-reversal}
For the lattice-normalised finite oscillators on $\Hom(V,W)$ and $\Hom(W,V)$, with $\dim V=a$ and $\dim W=b$, conjugation exchanges source and target in the spirit of Lemma~\ref{ch3:lem-interchange}. At the marked split places $S$ this costs the Fourier factor $(\prod_{w\in S}q_w)^{-ab}$.
\end{remark}

\section{The archimedean norm}\label{ch4:sec-arch}
\providecommand{\Raw}{\mathrm{Raw}}
\providecommand{\lo}{\mathrm{lo}}
\providecommand{\jst}{\mathrm{st}}
\providecommand{\rd}{\mathrm{rd}}
\providecommand{\Br}{\mathrm{Br}}
\providecommand{\SJ}{\mathrm{SJ}}
\providecommand{\Ov}{\mathrm{Ov}}
\providecommand{\Cth}{C_{\theta}}

Proposition~\ref{ch4:prop-gains}(iii) and Theorem~\ref{ch4:thm-interface} reduce Theorem~A at the archimedean places to a raw bound of the form $\exp(\Raw+\cE-3fa\cL^3)$, where $\cE=\lo=fa\cL^4$ and
\[
 \Raw=m\Bigl(\#\Phi_a\jst(a)+k\sum_{\sigma\in\Phi}\jst(\kappa(\sigma))\Bigr)-\#\Phi_a\,a\log N,
 \qquad
 \jst(\ell)=\log\ell!+\ell\log\frac g{\Omega_E}.
\]
Here $\Omega_E=2\pi e^{\ell_d}/\rd_E$ and $\rd_E=|\mathrm{disc}\,E|^{1/2f}$. This section proves that bound. Three facts drive the proof. First, the Chowla--Selberg normalisation of the Taylor scale makes every row of a jet cost exactly its jet size at every conjugate. Second, the terminal restriction saves $\#\Phi_a\,a\log N$. Third, every other cost is polynomial in $x$, whereas $a=xb$ with $b>\exp(x^\epsilon)$.

Recall the diagram of the chain. For $\sigma\in\Phi$ we have $c_\sigma(1)=a\mathbf 1_{\Phi_a}(\sigma)$ and $c_\sigma(k)=\kappa(\sigma)+3r^8-\lfloor(k+\tfr+1)/2\rfloor$. Further, $c_\sigma(h)=2r^8-(\tfr+1)$ when $h>k$ and $(\tfr+1)\mid h-k$, and $c_\sigma(h)=0$ otherwise. The rows at stage $j$ have lengths $\ell(j,\sigma,i)=\sum_{i<h<n_{j+1}}c_\sigma(h)$ for $0\le i<n_j$, and we put $R_j=\sum_{\sigma}\sum_{i}\jst(\ell(j,\sigma,i))$.

\begin{proposition}[The terminal restriction]\label{ch4:prop-restriction}
Let $H_X$ be the stage-$m$ coefficient space: a tensor product of exterior powers of $\C^{n_m}$ with multiplicities $c_\sigma(h)$ for $h<n_m$ and determinant twist $e_X(\sigma)=n_{m-1}/2-\kappa(\sigma)-(2m+1)r^8$. Let $H_Y$ be the corresponding space in rank $n_m-1$. Let $W_X\subset H_X$ and $W_Y\subset H_Y$ be the Weyl subspaces spanned by the evaluation vectors $\bigotimes(y_\sigma e_1\wedge\dots\wedge y_\sigma e_u)$, and let $\Pi_X,\Pi_Y$ be the orthogonal projections onto them. Let $\Br\colon H_X\to H_Y$ be the coordinatewise branching map. At heights $h=k+j(\tfr+1)$ it keeps $r^8-(\tfr+1)/2$ copies of each exterior factor, sending $e_{a_1}\wedge\dots\wedge e_{a_h}$ to itself or to $0$ according as $a_h<n_m$ or $a_h=n_m$. It contracts all other copies against $e_{n_m}$. Let $\pi\in E$ satisfy $\pi\bar\pi=N$, and put $b_{\rm res}(\sigma)=e_X(\sigma)+\#\{\text{contracted copies at }\sigma\}$, $c_\pi=\prod_\sigma\sigma(\bar\pi)^{-b_{\rm res}(\sigma)}$ and $S_W=\Pi_Y\circ c_\pi\Br|_{W_X}$. Then, for $x$ large:
\begin{enumerate}
\item $b_{\rm res}(\sigma)=a\mathbf 1_{\Phi_a}(\sigma)-mr^8$, and $0\le fmr^8\log N\le\frac18fa\cL^3$.
\item $W_X$ and $W_Y$ are spanned by rational vectors, so $\Pi_X$ and $\Pi_Y$ have rational matrices. The map $S_W$ is non-zero and algebraic, and it satisfies $S_W(\rho_X(\diag(g_\sigma,z_\sigma))v)=\prod_\sigma z_\sigma^{b_{\rm res}(\sigma)}\rho_Y(g)S_W(v)$.
\item For $v\in W_X$ algebraic and every $\sigma\in\operatorname{Aut}(\C)$,
\[
 \|\sigma(S_Wv)\|^2\le\exp\bigl(fmr^8\log N-\#\Phi_a\,a\log N\bigr)\|\sigma(v)\|^2
 \le\exp\bigl(\tfrac18fa\cL^3-\#\Phi_a\,a\log N\bigr)\|\sigma(v)\|^2 .
\]
\end{enumerate}
\end{proposition}

\begin{proof}[Sketch]
On each exterior factor $\Br$ either restricts or contracts, so it has entries $0,\pm1$ and norm at most one. The torus element $\diag(1,z)$ acts by $z$ on a contracted factor, which gives the equivariance with the character $z^{b_{\rm res}}$. Summing the contracted copies over the diagram gives
\[
\sum_h(\text{contracted at }h)=a\mathbf 1_{\Phi_a}(\sigma)+\kappa(\sigma)+(m+1)r^8-n_{m-1}/2,
\]
and adding $e_X(\sigma)$ gives (i). Since $m\le2x$, $r\le3x^5$ and $\log N\le x^3$, the quantity $fmr^8\log N$ is polynomial in $x$.

The coordinates of an evaluation vector are integer polynomials in the matrix entries, namely products of minors. A linear form that vanishes on all rational evaluations therefore vanishes on all of them, so $W_X$ and $W_Y$ have rational spanning sets and $\Pi_Y=B(B^{\mathsf T}B)^{-1}B^{\mathsf T}$ is rational. The projection $\Pi_Y$ commutes with the unitary action. Passing to the Lie algebra and then using Zariski density, it commutes with all of $\prod_\sigma\GL_{n_m-1}(\C)$.

Because $E$ is a CM field, $|\rho(\bar\pi)|^2=N$ for every embedding $\rho$, so $|\sigma(c_\pi)|^2=N^{-\sum_\sigma b_{\rm res}(\sigma)}=N^{fmr^8-\#\Phi_a a}$. Since $\Pi_Y$ is rational and contracting, this gives (iii). Finally, $S_W$ pairs the evaluation of the matrix with rows $[I\mid0]$ and $(1,\dots,1)$ against the evaluation of $I$ with value $c_\pi\ne0$.
\end{proof}

\begin{definition}[Chain presentation]\label{ch4:def-presentation}
Let $c_K=(\bar\alpha_0/u_{\rm CS})\as/\Omega_0$ be the Taylor scale, and let $S^{(j)}_{g,x}=\mathcal J_{c_K}(\Fk(W_gU_xv))$ be the stage-$j$ kernel of Theorem~\ref{ch4:thm-kernel}. A function $F_Y$ on the terminal group with algebraic values has a \emph{chain presentation} if the following holds for every $h$. There are finite sets $T_{\rm ch}$, $Y_t$ and $P_0$, and complex numbers $a_t$, with
\[
 \sum_{t}|\sigma(a_t)|\le g^{3fmn_m^2}\ (\sigma\in\operatorname{Aut}(\C)),\qquad \#Y_t\le N^{fmn_m},\qquad \#P_0\le\exp(2x^{31}).
\]
There are also roots of unity $u_{t,y}$, source forms $\varphi_p$ from the spanning set of Proposition~\ref{ch3:prop-initial-forms}, points $h_p$, and rational linear maps $E_j$ and $P_{\rm src}$ of norm at most one (the latter for the Gram norm $G_{X,0}$ of the source), such that $M_YF_Y(h)=S_W(\Pi_X\xi_h)$. Here
\[
 \xi_h=\sum_{p\in P_0}\sum_{t,\,y}a_tu_{t,y}\,A_{m-1}\circ\dots\circ A_0(\varphi_p(h_p)),
\]
with $A_j=E_j\SJ(S^{(j)}_{g,x})$ for $j\ge1$ and $A_0=E_0\SJ(S^{(0)}_{g,x})P_{\rm src}$. The points $(g,x)$ depend on $(j,t,y,p)$, and $M_Y$ is the integral coordinate matrix of the terminal type.
\end{definition}

Section~\ref{ch4:sec-seesaw} presents the row lift in exactly this shape, after division by the constant $c_\infty$ of Theorem~\ref{ch4:thm-separation}. The bound on $\#P_0$ is a count of class paths through the tower, obtained from Proposition~\ref{ch3:prop-class-count}.

\begin{theorem}[The raw archimedean bound]\label{ch4:thm-arch}
There is $x_{\rm cl}=x_{\rm cl}(q_0,d,\epsilon)$ with the following property. Let $x\ge x_{\rm cl}$, fix an admissible tuple and a level prime $N$, and let $F_Y$ have a chain presentation. Then:
\begin{enumerate}
\item $\|\sigma(M_YF_Y(h))\|^2\le\exp(\Raw+fa\cL^3)$ for every $\sigma\in\operatorname{Aut}(\C)$ and every $h$.
\item The coordinate vector $y_{\rm gp}$ of the good projection of a translate satisfies, for every $\sigma\in\Emb$,
\[
\|\sigma(y_{\rm gp})\|_G^2\le\exp\bigl(\Raw+\tfrac98fa\cL^3\bigr)\le\exp\bigl(\Raw+\cE-3fa\cL^3\bigr).
\]
\item For $e_p$ and $q$ as in Theorem~\ref{ch4:thm-interface}, the vector $qy_{\rm gp}$ satisfies the short-forms bound \eqref{ch3:eq-A-size}.
\end{enumerate}
\end{theorem}

\begin{proof}
\emph{Step 1: the scale is the same at every conjugate.} Fix $\sigma$, and let $\sigma_0\in\{\sigma,\bar\sigma\}$ be the one that fixes $K$. By Theorem~\ref{ch4:thm-kernel}(iii), $|t_\sigma|^2=\pi|\sigma(\mathrm{pf})|^2/A'_\sigma$ with $\mathrm{pf}=\bar\alpha_0/u_{\rm CS}$. Here $A'_\sigma$ is the area of a $\sigma_0$-conjugate of $\Lambda$, so \eqref{ch2:eq-common-area} gives $A'_\sigma|\sigma_0(u_{\rm CS})|^2=C_d$. Moreover $|\sigma(z)|=|\sigma_0(z)|$ for all $z$, and $\sigma_0$ fixes $\bar\alpha_0\in\cO_K$. Hence
\[
 |t_\sigma|^2=\frac{\pi g}{C_d}=\frac{g\sqrt d}{2\pi e^{\ell_d}}\le\frac{g\,\rd_E}{2\pi e^{\ell_d}}=\frac g{\Omega_E}.
\]
The inequality holds because $|\mathrm{disc}\,E|\ge|\mathrm{disc}\,K|^{[E:K]}=d^f$ \cite[Ch.~III, Cor.~2.10]{Neukirch99}, so $\rd_E\ge\sqrt d$. Thus a row of length $\ell$ costs at most $\log\ell!+\ell\log|t_\sigma|^2\le\jst(\ell)$. Moreover $g\ge b^{20}$ gives $\log(g/\Omega_E)\ge20\cL-2-|\ell_d|\ge0$, so $\jst(\ell+1)-\jst(\ell)=\log(\ell+1)+\log(g/\Omega_E)\ge0$ and $\jst$ is non-decreasing.

\emph{Step 2: one stage.} Every stage has $B_j\ge c_\sigma(k)\ge1$. In the box bound \eqref{ch2:eq-Schur-jet-box-bound} for the kernel (Theorem~\ref{ch4:thm-kernel}(iii)), the rows have lengths at most $\ell(j,\sigma,i-1)$, and $\jst$ is non-decreasing. Hence for every $w\ne0$
\[
 \log\|\sigma(\SJ(S^{(j)}_{g,x})w)\|^2\le\log\|\sigma(w)\|^2+\Ov_j+R_j,\qquad \Ov_j=2M_K+2D_j\log(2B_j+2)+1 .
\]
We have $q_1\le x^{14}$, $n_m\le35x^6$, $D_j\le1225fx^{12}$ and $\log(2B_j+2)\le27x\cL$. These give $\Ov_j\le R_dfx^{40}\cL$, where
\[
R_d=134753+1226(\log(4\sqrt d)+34)+2450\log\Cth
\]
depends only on $d$. Summing over $j<m\le2x$ gives $\sum_j\Ov_j\le2R_dfx^{41}\cL$. The maps $E_j$ and $P_{\rm src}$ are rational, so $\sigma(A_jw)=A_j^\sigma(\sigma w)$, where $A_j^\sigma$ uses the conjugated kernel matrix. Applying the bound to $w=\sigma^{-1}(z)$ gives $\|A^\sigma_jz\|^2\le\exp(\Ov_j+R_j)\|z\|^2$.

\emph{Step 3: the rows.} Split each row as $\ell(j,\sigma,i)\le q(j,\sigma,i)+s(j,\sigma,i)\le2a$. The base row $q$ has length $a$ in the top row at $\sigma\in\Phi_a$ and $\kappa(\sigma)$ in each of the next $k-1$ rows, so that
\[
\sum_{\sigma,i}\jst(q)=\#\Phi_a\jst(a)+(k-1)\sum_\sigma\jst(\kappa(\sigma)).
\]
The slack $s$ collects the $\kappa(\sigma)$ boxes of the top row and the $O(mr^8)$ boxes of the columns of height greater than $k$. Each increment of $\jst$ below $2a$ is at most $H=\log(2a+1)+\log(g/\Omega_E)$. Hence $\jst(\ell)\le\jst(q)+Hs$, and, using $\sum_\sigma\jst(\kappa(\sigma))\ge0$,
\[
 \sum_{j<m}R_j\le m\Bigl(\#\Phi_a\jst(a)+k\sum_\sigma\jst(\kappa(\sigma))\Bigr)+H\sum_{j,\sigma,i}s\le m\Bigl(\#\Phi_a\jst(a)+k\sum_\sigma\jst(\kappa(\sigma))\Bigr)+\tfrac14fa\cL^3 .
\]
The last inequality holds because $H=O(\cL)$, the top-row slack totals at most $mfb\le2fa/\sqrt x$, and the remaining slack is polynomial in $x$.

\emph{Step 4: accumulation.} The matrix $M_Y$ is integral, so
\[
M_Y\sigma(F_Y(h))=\sigma(S_W\Pi_X)\Bigl(\sum_p\sum_{t,y}\sigma(a_tu_{t,y})A^\sigma_{m-1}\circ\dots\circ A^\sigma_0(\sigma\varphi_p(h_p))\Bigr).
\]
By the triangle inequality, and by squaring a sum of at most $\#P_0$ terms, the squared norm is at most $\exp(B_0+\sum_j(R_j+\Ov_j)+2C_0+2P_1+D_0)$. The terms are as follows.
\begin{itemize}
\item The source term is $B_0=\frac18fa\cL^3$, by \eqref{ch3:eq-initial-size}.
\item The coefficient term is $C_0=8000x^{30}$, since $g^{3fmn_m^2}N^{fmn_m}\le\exp(8000x^{30})$.
\item The class-path term is $P_1=2x^{31}$.
\item The restriction term is $D_0=\frac18fa\cL^3-\#\Phi_a\,a\log N$. This follows from Proposition~\ref{ch4:prop-restriction}(iii), because $\Pi_X$ is a rational orthogonal projection and algebraic vectors are dense.
\end{itemize}
Together with Step~3 the budget reads
\[
\tfrac18+\tfrac14+\tfrac18=\tfrac12\quad(\text{in units of }fa\cL^3),
\]
plus $\Raw$, plus the polynomial terms $2R_dfx^{41}\cL+16000x^{30}+4x^{31}$. These are at most $\frac12fa\cL^3$ once $x$ is large, since $a=xb$ and $b>\exp(x^\epsilon)$. This proves (a).

\emph{Step 5: good projection and conclusion.} The central good projection and the class-sum Gram form of Chapter~3 cost at most $|\bar{\mathcal G}|^4\#\mathrm{Cl}\le\exp(\frac18fa\cL^3)$ relative to the supremum of the bounds in (a). This gives the first inequality in (b). The second holds because $\frac98+3\le\cL$ for $x$ large. Part (c) then follows from Theorem~\ref{ch4:thm-interface}.
\end{proof}

\begin{remark}[The period factor]\label{ch4:rem-period-factor}
The inequality $\rd_E\ge\sqrt d$ of Step~1 can be made an equality. There is an algebraic integer $\beta$ with $|\sigma(\beta)|^2=\rd_E/\sqrt d$ at every conjugate. It is a unit at every prime not dividing $q_1$, and at each $\ell\mid q_1$ it clears the denominators of the conjugated reference ideal $\mathfrak a_0$ in every coordinate $\tau\in\Phi$. Replacing $c_K$ by $\beta c_K$ gives $|t_\sigma|^2=g/\Omega_E$ exactly, so the archimedean bound of Theorem~\ref{ch4:thm-arch} is unchanged. The replacement changes no valuation away from $q_1$ and makes the coordinates of $\mathfrak a_0$ integral above $q_1$. This is the form in which the divisibility of Section~\ref{ch4:sec-div} uses the scale at the primes dividing $q_1$.
\end{remark}

\section{Divisibility at the small primes}\label{ch4:sec-div}

\providecommand{\gain}{\mathrm{gain}}
\providecommand{\loss}{\mathrm{loss}}
\providecommand{\base}{\mathrm{base}}
\providecommand{\err}{\mathrm{err}}
\providecommand{\Coll}{\mathrm{Coll}}
\providecommand{\Mst}{\mathrm{Mst}}
\providecommand{\Low}{\mathrm{Low}}
\providecommand{\tfr}{\mathfrak t}
\providecommand{\len}{\operatorname{len}}
\providecommand{\citeneeded}[1]{}

By Theorem~\ref{ch4:thm-interface}, Theorem~A requires the following at every prime $p\in\mathsf T$ below $x_1$: the coordinates of the chain must be divisible by $p^{\gain_p-\err_p}$ with $\err_p\le2\loss_p$, possibly on a sublattice of controlled colength. These primes are $d$ and the odd primes $p<x_1$ with $\psi_d(p)=-1$. In this section $p$ always denotes one of them. The level prime is treated in Section~6. We fix an algebraically closed complete non-archimedean field $K_c$ with valuation $v$, $v(p)=1$, and valuation ring $\cO_c$, and an embedding $\bar\iota\colon\Qb\to K_c$. For $y\in\Qb$ we write $v(y)$ for $v(\bar\iota(y))$.

The mechanism is simple. One stage gains $\gain_p/m$: this is the one-derivative divisibility of Chapter~2, applied to the diagram of that stage. The gain is lost only through \emph{collisions} and through an error of size $\base_p/m$, where $\base_p:=f\cL^2a/p$. Along the $m$ stages the gain and the error each add up to their totals. The collisions alone are multiplied by $m$, and they can be controlled except at the exceptional primes. At those primes we mark places and move scaled Hecke operators into the data of the chain. The price is a sublattice.

\subsection{One stage}

Fix $0\le j<m$. The \emph{stage-$j$ diagram} $\lambda=\lambda^{(j)}$ has $\lambda_\sigma(h)$ columns of height $h$ at $\sigma\in\Phi$, where
\[
\lambda_\sigma(1)=a\mathbf 1_{\Phi_a}(\sigma),\qquad
\lambda_\sigma(k)=\kappa(\sigma)+3r^8-\Bigl\lfloor\frac{k+\tfr+1}2\Bigr\rfloor,\qquad
\lambda_\sigma(h)=2r^8-(\tfr+1)
\]
for $k<h<n_{j+1}$ with $\tfr+1\mid h-k$, and $\lambda_\sigma(h)=0$ for every other $h$. Its rows are indexed by $\{1,\dots,n_{j+1}\}$ and its coordinates by $\{1,\dots,n_j\}$. Let $S_{\beta,\alpha}$ be the standard-tableau Schur coefficient polynomials of this diagram (Theorem~\ref{ch2:thm-count-transfer}). They are homogeneous of degree $B_j=\sum_{\sigma,h}h\lambda_\sigma(h)$. The stage matrix $\Mst_j(g,x)$ is the matrix of the pairings $\langle S_{\beta,\alpha},\mathcal J_{c_K}\mathcal F(W_gU_xv)\rangle$. In tableau coordinates it is exactly the matrix of the algebraic stage-$j$ theta map at the Taylor scale $c_K$, with no further scalar. An entrywise bound $v\ge\gamma$ therefore says that the map sends the integral coordinate lattice into vectors of valuation at least $\gamma$, and nothing depending on the dimensions is lost.

For a set $S\subset\Phi$ of marked places put
\[
\Coll_S:=\sum_{\sigma\in\Phi_a\setminus S}\ \sum_{\substack{e\ge1\ \text{odd}\\ \pi_{p^e}(\sigma)\in\Phi_a\setminus S}}\frac a{p^e}.
\]
A collision is a place of $\Phi_a$ whose Frobenius partner $\pi_{p^e}(\sigma)=[-p^e]\sigma$ also lies in $\Phi_a$. Both places then carry $a$ columns of height one, and the normal form takes back $a/p^e$.

\begin{theorem}[One stage at an inert prime]\label{ch4:thm-one-stage}
There is $x_0=x_0(\epsilon,q_0,d)$ such that the following holds for $x\ge x_0$, every odd prime $p<x_1$ inert in $K$ and every $0\le j<m$.
\begin{enumerate}
\item The diagram $\lambda$ satisfies the diagram hypotheses of Theorem~\ref{ch2:thm-count-gain}, with weights $\kappa$, $a$-places $\Phi_a$, multiplicity $k$ and $E_r=x^{60}$. Moreover
\[
\gamma_p\sum_{\sigma}(\kappa(\sigma)+x^{60})+2fE_nx^{60}+V\,\mathrm{lg}_p(B_j)\le\base_p/m .
\]
\item Let $F$ be a translated theta product as in Theorem~\ref{ch2:thm-inert-translated-product} in the stage variables, and fix any admissible marking $S$ with charges. Then every standard-tableau Schur coefficient $S_i$ satisfies
\[
v(\langle S_i,F\rangle)+w_{\rm tot}\ \ge\ \frac{\gain_p}m-\Coll_S-\frac{\base_p}m .
\]
\end{enumerate}
\end{theorem}

\begin{proof}[Sketch]
For large $x$ we have $m\le2\sqrt x$, $r\le3x^5$, $x_1\ge x^{10^6}$, $b\ge x_1^{100}$ and $\cL\ge128$. The single row of length $a$ on $\Phi_a$ gives the height-one hypothesis. At $\sigma$ there are $\kappa(\sigma)+O(mr^8)$ columns of height at least $2$, containing $k\kappa(\sigma)+O(m^2r^9)$ boxes, and both error terms are non-negative and at most $x^{60}$. Theorem~\ref{ch2:thm-count-gain}, transferred to the Schur rows by Theorem~\ref{ch2:thm-count-transfer}, gives the main term $\sum_{\tau\in\Phi_a}\ask_p(a,\tau)+k\sum_\sigma\ask_p(\kappa(\sigma),\sigma)=\gain_p/m$, minus $\Coll_S$ and minus the error displayed in (1). Each term of that error is at most a fixed power of $x$ times $fb/p$, or $fn_{j+1}^3\cL^2$, while $\base_p/m\ge f\cL^2b\sqrt x/(2p)$.
\end{proof}

\begin{remark}\label{ch4:rem-surplus}
The count of Chapter~2 retains a surplus $\min(a/p,a/x_1)=a/x_1$ at each marked $a$-place. The marked version of Theorem~\ref{ch4:thm-one-stage}(2) therefore reads
\[
v(\langle S_i,F\rangle)+w_{\rm tot}\ge\frac{\gain_p}m-\Coll_S+\#(\Phi_a\cap S)\frac a{x_1}-\frac{\base_p}m.
\]
\end{remark}

To apply this to the actual kernels we must see that they are theta products of the right shape.

\begin{proposition}[Integral points]\label{ch4:prop-integral}
Let $p$ be odd with $p\nmid q_1g$, and either inert in $K$ or equal to $d$. Let $g\in\Un_J(E_f)$ preserve $L_{0,p}$, and let $x\in W_f$ satisfy $(gx)_p\in L_{0,p}$.
\begin{enumerate}
\item There is a positive integer $\delta$, prime to $p$, with the following property. At the scale $\delta\as/\Omega_0$, the Taylor series of $\mathcal F(W_gU_xv)$ is a finite sum $\sum_ra_r\prod_{s,j}f_{r,s,j}(L_{s,j}(z))^{q_1}$. Here each $a_r$ is a unit above $p$, each $f_{r,s,j}$ is the Taylor series of $w\mapsto(T^\Lambda_{v}\theta)(\delta w)$ for some $v$ with $\delta v\in\Lambda$, and $L_{s,j}=q_1^{-1}\sum_\tau\tau(\zeta^{-s})z_{\tau,j}$ is a $p$-integral resolution of the identity.
\item We have $c_K=\kappa_p\,\delta\as/\Omega_0$, where $\kappa_p$ is a unit at every place above $p$. Consequently every Schur pairing of $\mathcal J_{c_K}\mathcal F(W_gU_xv)$ has the same valuation as the corresponding pairing at the scale $\delta\as/\Omega_0$, after the coefficients are rescaled by $\kappa_p$.
\end{enumerate}
In particular, for $p$ inert the entries of $\Mst_j(g,x)$ obey Theorem~\ref{ch4:thm-one-stage}(2) with $S=\emptyset$ and zero charges.
\end{proposition}

\begin{proof}[Sketch]
Theorem~\ref{ch4:thm-kernel}(2) with $m_0=1$ shows the following: $p\nmid I_g$, $\Delta_f(g)$ is a unit above $p$, and the translates $r_y$ satisfy $(r_y)_p\in L_{0,p}$. Proposition~\ref{ch4:prop-vacuum} expands each $T_{-r_{y,\infty}}V_0$ into theta products with root-of-unity coefficients. It also supplies one $\delta$, prime to $p$, that kills every shift. By the Legendre relation, the one-variable translate $T^\Lambda$ is the translate $T_v$ of Chapter~2.

Next, $\kappa_p=\bar\alpha_0/(u_{\rm CS}\delta)$. Here $\bar\alpha_0$ is a unit above $p$ because $\alpha_0\bar\alpha_0=g$ is prime to $p$, and $u_{\rm CS}$ is a unit. Finally, $\langle P,F(\kappa z)\rangle=\kappa^B\langle P,F\rangle$ for $P$ homogeneous of degree $B$. The substitution $S_i\mapsto\kappa^{-B}S_i(\kappa Z)$ preserves the Schur expansion identity, so bounds valid for arbitrary Schur data transfer. In the admissible setting $g=p_0p_1$ with $p_0,p_1>x_1$, so $p\nmid g$ automatically.
\end{proof}

The next result shows that the collisions are harmless at every non-exceptional prime. Recall that $p$ is \emph{short} if $m\mid p\pm1$. Let $o_p$ be the order of $[-p]$ in $(\Z/q_0\Z)^\times$, and let $\rho_p$ be the least integer $\ge0$ with $m\le p^{\rho_p}$. Then $p$ is \emph{exceptional} if it is not short, $o_p$ is odd and $o_p\le\rho_p$. Finally, $\loss_p=\base_p$ times $m$ if $p$ is short, and times $1$ otherwise.

\begin{theorem}[Collisions]\label{ch4:thm-collisions}
Let $p\nmid q_1$ be prime and $S\subset\Phi$.
\begin{enumerate}
\item If $\sigma$ and $\pi_{p^e}(\sigma)$ both lie in $\Phi_a\setminus S$ with $e$ odd, then $o_p\mid e$.
\item If $p$ is not exceptional, then $m\Coll_S\le\loss_p$.
\end{enumerate}
\end{theorem}

\begin{proof}
(1) Since $p\nmid q_1$, the class $[-p^e]$ is a unit modulo $q_1$. Reducing modulo $q_0$ and using $\operatorname{cls}(\sigma)=1=\operatorname{cls}(\pi_{p^e}\sigma)$ gives $1=[-p^e]=[-p]^e$ in $(\Z/q_0\Z)^\times$, because $e$ is odd. Hence $o_p\mid e$.

(2) If no collision occurs there is nothing to prove. Otherwise let $e_0$ be the least collision exponent. At most $f$ places contribute, and each contributes at most $\sum_{e\ge e_0}ap^{-e}\le2ap^{-e_0}$, so $\Coll_S\le2fap^{-e_0}$. If $p$ is short, then $e_0\ge1$ and $\cL^2\ge2$ give $m\Coll_S\le2mfa/p\le mf\cL^2a/p=\loss_p$. Suppose that $p$ is neither short nor exceptional. By (1), $o_p$ divides the odd number $e_0$, so $o_p$ is odd. Since $p$ is not exceptional, $o_p>\rho_p$, hence $e_0\ge o_p\ge\rho_p+1$. As $m\le p^{\rho_p}$, we get $m\Coll_S\le2fa\,m\,p^{-\rho_p-1}\le2fa/p\le\loss_p$.
\end{proof}

\begin{corollary}[Accumulation]\label{ch4:cor-accumulate}
Let $g_0,\dots,g_{m-1}$ be reals with $g_j\ge\gain/m-\Coll-\base/m$, where $m\Coll\le\loss$ and $\base\le\loss$. Then $\sum_jg_j\ge\gain-2\loss$. In particular, at a non-exceptional inert $p<x_1$, take a product of $m$ stage matrices at points integral above $p$, multiplied on either side by integral matrices. Its entries have valuation at least $\gain_p-2\loss_p$.
\end{corollary}

\begin{proof}
Summing gives $\sum_jg_j\ge\gain-m\Coll-\base\ge\gain-2\loss$. Lower bounds add under products of matrices, by the ultrametric inequality, and the second assertion follows from Proposition~\ref{ch4:prop-integral} and Theorem~\ref{ch4:thm-collisions} with $S=\emptyset$.
\end{proof}

\subsection{Class-sum chains at non-exceptional primes and at $d$}

For $0\le j\le m$ let $K_j\subset\Un_{n_j}(E_f)$ be an open compact subgroup of the maximal integral compact. Its component above $p$ is $K_{n_j,p}:=\Un_{n_j}(E_p)\cap\GL_{n_j}(\cO_E\otimes\Z_p)$, and it is congruent to the identity at the chosen places above $p_0$ and $p_1$. Let $\Gamma_j=\Un_{n_j}(E)$ act on $\mathcal L_j:=\Un_{n_j}(E_f)/K_j$ on the left.

These levels are free. An element of $\Gamma_j$ that stabilises a coset has finite order. Its eigenvalues are roots of unity that are congruent to $1$ at a place above $p_0$ and at a place above $p_1$. By Kronecker's computation, $\Phi_{d'}(1)$ is $\ell$ if $d'>1$ is a power of a prime $\ell$, and $1$ otherwise. So it is divisible by at most one prime, every eigenvalue is $1$, and the element, being semisimple, is trivial.

A form of stage $j$ is a function $F$ on $\mathcal L_j$ with values in $X_j=K_c^{I_j}$ such that $F(\gamma L)=\gamma F(L)$. It is determined by its values on a set $R_j$ of orbit representatives. A \emph{class-sum lift} has a kernel $\kappa$ on $\mathcal L_j\times\mathcal L_{j+1}$ with $\kappa(\gamma L;\gamma'L')=\gamma'\kappa(L;L')\gamma^{-1}$, and it sends $F$ to $L'\mapsto c_K\sum_{L\in R_j}\kappa(L;L')F(L)$. In the coordinates $F\mapsto(F(L))_{L\in R_j}$, the composite of $m$ such lifts has the following $((L',\beta),(L,\alpha))$-entry: the sum, over paths $P_0=L$, $P_j\in R_j$, $P_m=L'$, of the $(\beta,\alpha)$-entries of $\prod_j c_K\kappa_j(P_j;P_{j+1})$. A Hecke translate of a kernel in its target variable lifts to the same Hecke operator on forms. So \emph{Hecke operators on data become Hecke operators on forms}. For each coset $L$ fix an element $h_L\in L$, and recall that $g(h,h')Z=h'Zh^{-1}$.

\begin{proposition}[One stage at the ramified prime]\label{ch4:prop-ramified}
For $x\ge x_0(\epsilon,q_0,d)$ the following hold. We have $d<x_1$, $d$ is not short, and $\pi_{d^e}(\Phi_a)\cap\Phi_a=\emptyset$ for every $e\ge0$, so there are no collisions. Moreover, at every point $(g,x)$ integral above $d$, every entry of $\Mst_j(g,x)$ has valuation at least $(\gain_d-2\base_d)/m$, and $\loss_d=\base_d$.
\end{proposition}

\begin{proof}[Sketch]
Since $d^2\equiv1\pmod{q_0}$, the class $-d^e$ is $-1$ or $-d$ modulo $q_0$, and neither is $1$; this excludes collisions. Proposition~\ref{ch4:prop-integral} at $p=d$ reduces the kernel to a theta product of ramified type. The ramified normal form of Theorem~\ref{ch2:thm-ramified-exponent} feeds the count of Theorem~\ref{ch2:thm-count} at the ramified scale, with $v(\varpi)=1/(2(d-1))$ and partners $\pi_{d^e}$ for all $e\ge0$. The Schur-row transfer (Theorem~\ref{ch2:thm-count-transfer}) then gives the main term $\gain_d/m$.

The partner with $e=0$ couples $\tau$ with $-\tau$. These two places are never both in $\Phi_b$, so the coupling costs at most $\tfrac32f\cdot2b=3fb$. This is at most $\base_d/m$ once $x\ge(6d)^2$. The other errors are bounded as at the inert primes, using $1/(2(d-1))\le d/(d^2-1)$.
\end{proof}

\begin{theorem}[Divisibility of class-sum chains]\label{ch4:thm-div-class}
Let $p$ be either (I) an odd prime $p<x_1$, inert in $K$, with $p\nmid g$ and $p$ not exceptional, or (D) $p=d$ with $d\nmid g$. In case (I) put $\mathrm{Bd}_p=\gain_p/m-\Coll_\emptyset-\base_p/m$; in case (D) put $\mathrm{Bd}_d=(\gain_d-2\base_d)/m$. Put $\mathrm{Tot}_p=\gain_p-2\loss_p$. Let $\kappa_j$ be kernel families satisfying the point presentation

\smallskip\noindent(PtA) for $L\in R_j$ and $L'\in R_{j+1}$,
\[
c_K\kappa_j(L;L')=\sum_ic_i\,L_{\rm sel}\Mst_j(g(h_L,h'_i),x_i)R_{\rm sel},
\]
with finitely many terms, $c_i\in\cO_c$, $h'_i\in L'$, $(x_i)_p\in L_{0,p}$, and matrices $L_{\rm sel},R_{\rm sel}$ over $\cO_c$.

\smallskip\noindent Then for $x\ge x_0(\epsilon,q_0,d)$:
\begin{enumerate}
\item every $\Gamma_j$-orbit in $\mathcal L_j$ contains a coset $hK_j$ with $h_p\in K_{n_j,p}$, and this property depends only on the coset;
\item if the $R_j$ are chosen in this way, every entry of $c_K\kappa_j(L;L')$ has valuation at least $\mathrm{Bd}_p$;
\item every entry of the matrix of the composite chain has valuation at least $\mathrm{Tot}_p$;
\item (PtA) holds for $c_K\kappa_j(L;L')=\sum_yc_yL_{\rm sel}\Mst_j(g(h_L,h_{L'}),x_y(h_L,h_{L'}))R_{\rm sel}$ whenever $c_y\in\cO_c$ and $(x_y)_p\in L_{0,p}$. This includes data supported above a prime $N\ne p$ with coefficients such as $N^{-e}$, and the vacuum datum $x_y=0$.
\end{enumerate}
\end{theorem}

\begin{proof}
\emph{Arithmetic.} In case (I), $\psi_d(p)=-1$ while $\psi_d(\ell)=1$ for $\ell\mid q_1$ (Lemma~\ref{ch3:lem-frobenius}), so $p\nmid q_1$. Theorem~\ref{ch4:thm-collisions} gives $m\Coll_\emptyset\le\loss_p$, and $\base_p\le\loss_p$, so $m\mathrm{Bd}_p\ge\mathrm{Tot}_p$. In case (D), $d\nmid q_1$ because $\psi_d$ is defined at the primes dividing $q_1$, and $m\mathrm{Bd}_d=\mathrm{Tot}_d$ by Proposition~\ref{ch4:prop-ramified}.

\emph{(1).} The group $K_{n_j,p}$ is open in $\Un_{n_j}(E_p)$. By Lemma~\ref{ch3:lem-unitary-approximation} some $\gamma\in\Gamma_j$ satisfies $\gamma_ph_p\in K_{n_j,p}$. Since $K_{n_j,p}$ is the $p$-component of $K_j$, the property depends only on the coset.

\emph{Points.} Let $L\in R_j$ and $L'\in R_{j+1}$. Then $h'_{i,p}\in h_{L',p}K_{n_{j+1},p}=K_{n_{j+1},p}$ and $h_{L,p}\in K_{n_j,p}$. As $p\nmid q_1$, the relative different of $E/K$ is prime to $p$, so $L_{0,p}=\Mat_J(\cO_E\otimes\Z_p)$. The maps $Z\mapsto h'_iZh_L^{-1}$ and their inverses preserve this lattice, so $g_i=g(h_L,h'_i)$ preserves $L_{0,p}$ and $(g_ix_i)_p\in L_{0,p}$.

\emph{(2).} By Proposition~\ref{ch4:prop-integral}, combined with Theorem~\ref{ch4:thm-one-stage} in case (I) or Proposition~\ref{ch4:prop-ramified} in case (D), every entry of $\Mst_j(g_i,x_i)$ has valuation at least $\mathrm{Bd}_p$. Each entry of $c_K\kappa_j(L;L')$ is a finite sum of such entries times elements of $\cO_c$, and the ultrametric inequality gives (2).

\emph{(3).} By the path expansion, each entry of the composite is a finite sum of products of $m$ block entries. By (2) each product has valuation at least $m\mathrm{Bd}_p\ge\mathrm{Tot}_p$.

\emph{(4).} Take $h'_i=h_{L'}$, $x_i=x_y$ and $c_i=c_y$. A datum supported above $N\ne p$ has $p$-component $0\in L_{0,p}$, and $N^{-e}$ is a unit above $p$.
\end{proof}

With the vacuum datum, (4) recovers the class-sum chain of natural kernels. The generality of (4) is needed because Section~6 must use a level-$N$ datum.

\subsection{Exceptional primes}

At an exceptional prime $o_p$ is odd and small, $m\Coll_\emptyset$ may exceed $\loss_p$, and the argument above fails.

\emph{Marks.} Let $\mathsf P$ be the set of primes of $E$ above $p$. For $\tau\in\Phi$ let $\operatorname{ind}(\tau)\in\mathsf P$ be the prime on which $\bar\iota\circ\tau$ is not a unit. By Theorem~\ref{ch4:thm-colength}(1) below, $\operatorname{ind}([-p]\tau)=\overline{\operatorname{ind}(\tau)}$, and $\operatorname{ind}\tau=\operatorname{ind}\tau'$ exactly when $\tau'=[-p]^{2i}\tau$. Moreover, conjugation has no fixed point on $\mathsf P$.

A \emph{full mark} is a set $\Lambda\subset\operatorname{ind}(\Phi_a)$ containing exactly one prime from each conjugate pair meeting $\operatorname{ind}(\Phi_a)$. Put $S=\operatorname{ind}^{-1}(\Lambda)$. Then $\#\Lambda\le f$, and $S\cap\Phi_b=\emptyset$. Indeed, $\sigma\in S$ forces $\operatorname{cls}(\sigma)\in\langle[-p]^2\rangle$, a group of odd order, which cannot contain $[-1]$.

A full mark kills every collision. Suppose $\sigma\in\Phi_a\setminus S$ and $[-p]^e\sigma\in\Phi_a$ with $e$ odd. Then $\overline{\operatorname{ind}\sigma}\in\Lambda$, and $\operatorname{ind}([-p]^e\sigma)=\overline{\operatorname{ind}\sigma}$, so $[-p]^e\sigma\in S$. Hence $\Coll_S=0$. Put $A_l:=a\,\#\{\tau\in\Phi_a:\operatorname{ind}\tau=l\}$, so that $\sum_{l\in\Lambda}A_l=a\#(\Phi_a\cap S)\le af$.

The price of marking is charges. These are produced by Hecke operators at the primes of $\Lambda$, scaled by powers of $p$, and the next result moves them into the data of the chain.

\begin{proposition}[Moving Hecke operators into the data]\label{ch4:prop-move}
Let $K$ be a field with valuation $v$, ring $\cO$, and $p\in K$ with $v(p)=1$. For $0\le j\le m$ let $\mathrm{Fm}_j$ be $K$-spaces carrying subsets $\mathrm{Int}_j(g)$, $g\in\R$, that contain $0$, are closed under addition, decrease in $g$, and satisfy $a\,\mathrm{Int}_j(g)\subset\mathrm{Int}_j(g+v(a))$. For $j<m$ let $\mathrm{Dt}_j$ be spaces with similar subsets $\mathrm{Rs}_j(g)$. Let $\mathrm{Lf}_j\colon\mathrm{Dt}_j\times\mathrm{Fm}_j\to\mathrm{Fm}_{j+1}$ be bilinear with $\mathrm{Lf}_j(\mathrm{Rs}_j(g),\mathrm{Int}_j(h))\subset\mathrm{Int}_{j+1}(g+h)$. Fix data $\psi_j$ and the chain $C_0=1$, $C_{j+1}=\mathrm{Lf}_j(\psi_j,C_j(\cdot))$.

Let $\Lambda=\{l_1,\dots,l_{K_0}\}$ and $r\ge0$. For $l\in\Lambda$ and $0\le i\le r$ let $T^j_{l,i}$ on $\mathrm{Fm}_j$ and $\mathrm{Td}^j_{l,i}$ on $\mathrm{Dt}_j$ be linear. Let $\mathrm{SF}\subset\mathrm{Fm}_0$, let $A_l\ge0$ and $\mathrm{TE}$ be integers, and suppose $Y_l:=p^{A_l}T^0_{l,r}$ preserves $\mathrm{SF}$. Put $Y=Y_{l_1}\cdots Y_{l_{K_0}}$. Assume:

\smallskip\noindent(HL) $\mathrm{Lf}_j(\mathrm{Td}^j_{l,i}\psi,\phi)=T^{j+1}_{l,i}\mathrm{Lf}_j(\psi,\phi)$;

\smallskip\noindent(HT) for every $l$ and $1\le e\le m$ there are $c_{l,e,i}\in\cO$ with $\sum_ic_{l,e,i}T^e_{l,i}C_e(\phi)=p^{\mathrm{TE}}C_e(T^0_{l,r}\phi)$ for all $\phi\in\mathrm{SF}$;

\smallskip\noindent(NB) $\mathrm{Td}^j_{l_1,i_1}\cdots\mathrm{Td}^j_{l_{K_0},i_{K_0}}\psi_j\in\mathrm{Rs}_j(\beta_j)$ for all $0\le i_k\le r$.

\smallskip\noindent Let $D^j_l=\sum_ic_{l,j+1,i}p^{A_l-\mathrm{TE}}\mathrm{Td}^j_{l,i}$ and $\psi'_j=D^j_{l_1}\cdots D^j_{l_{K_0}}\psi_j$. Then:
\begin{enumerate}
\item $\mathrm{Lf}_j(\psi'_j,C_j(y))=C_{j+1}(Yy)$ for $y\in\mathrm{SF}$;
\item the chain $C'$ built from the $\psi'_j$ satisfies $C'_j(y)=C_j(Y^jy)$;
\item $\psi'_j\in\mathrm{Rs}_j(\beta_j+\sum_lA_l-K_0\mathrm{TE})$;
\item if $y\in\mathrm{SF}\cap\mathrm{Int}_0(h)$, then $C_m(Y^my)\in\mathrm{Int}_m\bigl(h+\sum_{j<m}(\beta_j+\sum_lA_l-K_0\mathrm{TE})\bigr)$.
\end{enumerate}
If $\beta_j=G_j-\sum_lA_l-r_0\Low_j$, the exponents $A_l$ cancel in (4).
\end{proposition}

\begin{proof}
(1) Peel off one factor $D^j_l$ at a time. Suppose $\mathrm{Lf}_j(\kappa,C_j(y))=C_{j+1}(z)$ with $z\in\mathrm{SF}$. Then linearity, (HL), and (HT) with $e=j+1$ give
\[
\mathrm{Lf}_j(D^j_l\kappa,C_j(y))=p^{A_l-\mathrm{TE}}\sum_ic_{l,j+1,i}T^{j+1}_{l,i}C_{j+1}(z)=C_{j+1}(Y_lz),
\]
and $Y_lz\in\mathrm{SF}$. Induction over the factors gives (1).

(2) Induct on $j$, applying (1) to $Y^jy\in\mathrm{SF}$.

(3) Expanding the product writes $\psi'_j$ as a sum of the composites in (NB), with coefficients $\prod_kc_{l_k,j+1,i_k}p^{A_{l_k}-\mathrm{TE}}$. These coefficients have valuation at least $\sum_lA_l-K_0\mathrm{TE}$.

(4) By (3) and the compatibility of the lifts with the filtrations, induction gives $C'_j(y)\in\mathrm{Int}_j(h+\sum_{i<j}(\beta_i+\sum_lA_l-K_0\mathrm{TE}))$. Conclude with (2).
\end{proof}

In our application the data are Hecke translates of the kernels. A kernel translated to a Hecke neighbour of a point integral above $p$ becomes, after a weak-approximation gauge (Lemma~\ref{ch3:lem-unitary-approximation}), a $p$-adic unit times a theta series with rows rescaled diagonally. We now bound such series.

Let $r_m\ge0$, and let $J(l)\subset\{1,\dots,n_{j+1}\}$ be sets with $\#J(l)\le r_m$ for $l\in\Lambda$. For $\tau\in\Phi$ let $\mathrm{Mk}(\tau)=J(l)$, where $l$ is whichever of $\operatorname{ind}\tau$ and $\overline{\operatorname{ind}\tau}$ lies in $\Lambda$. Put $S'=\operatorname{ind}^{-1}(\bar\Lambda)$. The \emph{neighbour exponent} is $\mathrm{ex}(\tau,b)=\mathbf 1[\tau\in S,b\in\mathrm{Mk}(\tau)]-\mathbf 1[\tau\in S',b\in\mathrm{Mk}(\tau)]$. The \emph{neighbour charge} $\mathrm{ch}(\tau,h,b)$ is $1$ if either $\tau\in S$, $h=1$ and $b\notin\mathrm{Mk}(\tau)$, or $\tau\in S'$ and $b\in\mathrm{Mk}(\tau)$; otherwise it is $0$. Put $\Low=\sum_{s\in S}\sum_{h\ge2}\lambda_s(h)$.

\begin{theorem}[The neighbour bound]\label{ch4:thm-neighbour}
\begin{enumerate}
\item Each standard-tableau Schur coefficient $S_i$ is row-homogeneous. That is, every monomial has the same degree $\mathrm{cnt}(s,r)$ in the variables $z_{s,r,\cdot}$, namely the number of boxes labelled $r$ at $s$. Hence $\langle S_i,F^{\rm dg}\rangle=\mathrm{dg}^{\rm cnt}\langle S_i,F\rangle$ for every diagonal substitution $F^{\rm dg}(z)=F(\mathrm{dg}(s,r)z_{s,r,a})$.
\item Let $F$ be as in Theorem~\ref{ch4:thm-one-stage}(2), and put $\mathrm{dg}(s,r)=p^{-\mathrm{ex}(s,r)}$. Let $\mu\colon\Phi\to\R$ satisfy $\sum_{\operatorname{ind}s=l}\mu(s)=\sum_{\operatorname{ind}s=\bar l}\mu(s)$ for $l\in\Lambda$, and let $v(\mathrm{tw})=-\sum_s\sum_r\mathrm{ex}(s,r)\mu(s)$. Then
\[
v(\mathrm{tw}\langle S_i,F^{\rm dg}\rangle)\ge\frac{\gain_p}m-\Coll_S+\#(\Phi_a\cap S)\frac a{x_1}-\frac{\base_p}m-\sum_{l\in\Lambda}A_l-r_m\Low.
\]
\end{enumerate}
\end{theorem}

\begin{proof}[Sketch]
(1) By the Leibniz formula, a product of minors whose rows are filled from single rows is row-homogeneous. Comparing coefficients in the Schur identity $\Delta P_Y=\sum_ib_iS_i$, whose $b_i$ are linearly independent, forces each $S_i$ to be row-homogeneous.

(2) Property (F1) shows that the pair (marking $S$, charges $\mathrm{ch}$) is admissible. Remark~\ref{ch4:rem-surplus} then bounds $v(\langle S_i,F\rangle)$ below by the bound for $G_{\rm bd}$ minus the total charge. By (1), $v(\mathrm{dg}^{\rm cnt})=-\sum_{\rm boxes}\mathrm{ex}$. Three counts finish the sketch. First, the box cost satisfies $\sum_{\rm boxes}(\mathrm{ex}+\mathrm{ch})\le\sum_{s\in S}\lambda_s(1)+r_m\Low=\sum_lA_l+r_m\Low$. Second, the determinant balance $\sum_s\sum_r\mathrm{ex}(s,r)\mu(s)=0$ gives $v(\mathrm{tw})=0$. Third, adding these yields the claim.
\end{proof}

\begin{remark}\label{ch4:rem-gauge}
The bound is unchanged if, before the diagonal substitution, $F$ is composed with a rational unitary gauge integral above $p$, or with any row substitution by matrices over $\cO_c$. This is the form in which it applies to the actual Hecke-translated kernels.
\end{remark}

The colength of the scaled Hecke operators rests on an elementary-divisor theorem. Let $p$ be prime, $P=p^{f'}\ge5$, $N$ even and $q=P^N$. Let $k,n,r$ be integers with $r\ge1$ and $2r\le k$, and let $0<\theta\le1$. Assume the large-degree conditions $n^4\le q$ and $(Nk\log q/\theta)^5P^{3r}\le n$.

Let $\cO$ be a discrete valuation ring of characteristic $0$ with normalised valuation $v$, and let $w\in\cO$ satisfy $w^2=p$. Let $W$ be a local ring with residue field of $q$ elements, with ring maps $\iota_s\colon W\to\cO$ ($s\in\Z/N$) such that $\iota_{s+1}(y)\equiv\iota_s(y)^P\pmod p$. For $g\in\GL_k(W)$ let $\rho(g)$ act on $\cO^{\mathsf L}$, where $\mathsf L$ is the set of families of degree-$n$ exponent vectors in $N$ letters. It acts letterwise through the symmetric powers of $\iota_s(g)$ for even $s$ and of $\iota_s(g^{-\mathsf T})$ for odd $s$. Let $\Delta=\diag(w^{\rm depth})$, and let $\mathrm{Par}_r$ be the parahoric subgroup.

\begin{theorem}[Elementary divisors of the edge Hecke operator]\label{ch4:thm-ed}
Let $A_{\rm hk}$ be the edge Hecke operator on $\cO^{X\times I}$ of an edge system. This means: edges $(x,c)$ run over $X$ times the cosets of $\mathrm{Par}_r$; each edge has an origin, end matrices $g_o,g_t$ satisfying the covering and injectivity conditions, and invertible transition matrices $u$; and the edge kernel is $u\otimes\rho(g_o)\Delta^2\rho(g_t)$. Suppose $Y_{\rm op}\circ f=f\circ A_{\rm hk}$ for an $\cO$-linear map $f$ with image $L_M$. Then $Y_{\rm op}L_M\subset L_M$, and for every $m'\ge0$
\[
\len\bigl(L_M/(Y_{\rm op}L_M+p^{m'}L_M)\bigr)\le v(p)\bigl(3c_{\rm div}+\theta m'\bigr)|X||I|,\qquad c_{\rm div}=Nn\Bigl(P^{-2r}+\frac{r^2}{kP}\Bigr).
\]
\end{theorem}

\begin{proof}[Sketch]
The proof runs through the following steps.
\begin{enumerate}
\item \emph{Adjoint weights.} Inverse-multinomial weights make the symmetric-power substitution adjoint to transposition. Because multinomial denominators below $p^e$ divide $p^{(k-1)e}$, these weights tensor to $b,b'$ with $b_\beta b'_\beta=p^A$ and $\diag(b)\rho(g^{\mathsf T})=\rho(g)^{\mathsf T}\diag(b)$.
\item \emph{Regrouping.} With these weights, $A_{\rm hk}$ regroups as $E_r'^{\mathsf T}E_w\diag(b)E_r$ with endpoint matrices $\Delta\rho(\cdot)$. The parahoric preserves the depth-scaled lattice, which gives the endpoint factorisation.
\item \emph{Edge conditions, divisibility.} A large defect forces divisibility. This follows from the $w$-adic root lemma and from a filtration calculus for the Frobenius substitution operator, in which weight is weighed against defect.
\item \emph{Edge conditions, averaging.} An averaging map removes the large-defect terms while keeping the pairing. It is built from a Levi-invariant average on polynomials in a matrix, from the frame identity and contraction, and from the fact that invariant forms kill unbalanced monomials. The invariant average rests on the surjectivity of $\mathbb F_q[\GL(V)]\to\operatorname{End}_{\mathbb F_q[S_d]}(V^{\otimes d})$ for $d<q$, a theorem of Benson and Doty [Schur--Weyl duality over finite fields, Arch.\ Math.\ 93 (2009), 425--435]\cite{BD09}.
\item \emph{Edge count, packing.} A residue-class power packing, together with a least-height selector and the root lemma in characteristic $p$, injects the deep forms into shifted lattice points of the Pieri cone.
\item \emph{Edge count, volume.} The Pieri cone takes the share $1/[k]_q!$ of each degree slab, and scaled lattice points converge to volume. Flags times volume give the edge count.
\item \emph{Edge count, deep forms.} A weighted multiplicity Nullstellensatz at the interpolation points of the Frobenius cycle, with Stepanov's count and a weighted double count, shows that deep forms have a costly monomial. Their mean weighted cost yields $c_{\rm div}$.
\item \emph{Near-inverse and colength.} A precision $c=5A$ covers the near-inverse. Defect generators of a near-invertible pairing, residue spanning lifted by Nakayama, and the colength of a near-invertible pairing give the bound for $A_{\rm hk}$; the large-degree conditions imply every numerical hypothesis.
\item \emph{Transfer.} The bound passes to $Y_{\rm op}$ because $L_M/(Y_{\rm op}L_M+p^{m'}L_M)$ is a quotient of the module for $A_{\rm hk}$.
\end{enumerate}
\end{proof}

\begin{theorem}[Colength of a scaled Hecke operator]\label{ch4:thm-colength}
Let $x\ge x_0(\epsilon,q_0,d)$, let $p$ be exceptional, and let $l=\operatorname{ind}(\tau_0)$ with $\tau_0\in\Phi_a$.
\begin{enumerate}
\item We have $p\ge13$; $p\nmid q_1d$; $p$ is unramified in $E$; and $l\ne\bar l$. The map $\operatorname{ind}$ satisfies (F1) $\operatorname{ind}([-p]\tau)=\overline{\operatorname{ind}\tau}$ and (F2) $\operatorname{ind}\tau=\operatorname{ind}\tau'$ if and only if $\tau'=[-p]^{2i}\tau$. Moreover $m$ divides the order $\operatorname{ord}(-p)$ of $-p$ modulo $q_1$; $N_c:=\operatorname{ord}(-p)/o_p$ is even and at most $f$; and $A_l=aN_c/2$.
\item Every class of the stage-$0$ source level has a representative that is integral at all places above $p$. The forms that are integral at such representatives form a free lattice $M_{\rm int}$ of rank $D_0:=\dim\mathcal S_0$ (Proposition~\ref{ch3:prop-initial-forms}).
\item Let $T_l$ be the Hecke operator of $\GL_k(\cO_l)\diag(p^{(\rho_p)},1^{(k-\rho_p)})\GL_k(\cO_l)$ at $l$ (inverse transpose at $\bar l$), and put $Y_l=p^{A_l}T_l$. Then $Y_lM_{\rm int}\subset M_{\rm int}$, and for every $j'\ge0$
\[
\len\bigl(M_{\rm int}/(Y_lM_{\rm int}+p^{j'}M_{\rm int})\bigr)\le v(p)\Bigl(\frac{12A_l}{mp}+\frac{j'}{m^2f}\Bigr)D_0 .
\]
\end{enumerate}
\end{theorem}

\begin{proof}[Sketch]
(1) We have $2^{22\log_2m}\mid q_1$, while neither $p+1$ nor $p-1$ is divisible by $m$. Lifting the exponent at $2$ therefore forces $m\mid\operatorname{ord}(-p)$. The Frobenius is complex conjugation composed with $\zeta\mapsto\zeta^{-p}$. It generates every decomposition group, and conjugation does not lie in it because $\operatorname{ord}(-p)$ is even. This gives (F1), (F2) and $l\ne\bar l$. Counting the orbit $[-p]^{o_ps}\tau_0$, $s\in\Z/N_c$, gives $A_l=aN_c/2$.

(2) Integral representatives come from the density of skew-hermitian matrices and the Cayley transform.

(3) At free level, $T_l$ is a sum over edges of a Frobenius cycle with $N_c$ letters. The letters $\iota_s$ come from the congruence of the Frobenius with conjugation. The scaled weight action of an edge element is the edge Hecke kernel. Theorem~\ref{ch4:thm-ed} applies with $n=a$, $N=N_c$, $r=\rho_p$, $\theta=1/(m^2f)$ and $P=p^{o_p}$; here $o_p\le\rho_p$ is used. With $\ell=N_c/2$ one has $3c_{\rm div}\le12a\ell/(mp)=12A_l/(mp)$.
\end{proof}

The stage-$0$ source forms are the bottom level of the class-sum chain. With integral representatives, Theorem~\ref{ch4:thm-colength} therefore gives the stability of $M=M_{\rm int}$ under the $Y_l$, and the colength bound (Col) below.

\begin{theorem}[Divisibility at an exceptional prime]\label{ch4:thm-exceptional}
Let $x\ge x_0(\epsilon,q_0,d)$ and let $p$ be exceptional, with a full mark $\Lambda$ and $S=\operatorname{ind}^{-1}(\Lambda)$. Let $K_f\subset K_c$ be complete and discretely valued, with ring $\cO_f$ and normalised valuation $v_f$. Let $A=A_{m-1}\cdots A_0$ be the actual chain on $M=\cO_f^{I_0}$. Put $G_j=\gain_p/m+\#(\Phi_a\cap S)a/x_1-\base_p/m$ and $\jp=\lceil2mfa/p\rceil$. Assume:

\smallskip\noindent(Ch) $A$ is a chain of lifts as in Proposition~\ref{ch4:prop-move}, with $\mathrm{SF}=K_f^{I_0}$, coordinatewise valuation filtrations, Hecke index $r_h\le\rho_p$, operators satisfying (HL), and $Y_lM\subset M$;

\smallskip\noindent(OL) for each $l\in\Lambda$ the relation of Theorem~\ref{ch4:thm-hecke} holds for the $A_j$, with a scalar $q_l$ satisfying $0\le v(q_l)\le f$;

\smallskip\noindent(NB) holds with $\beta_j=G_j-\sum_lA_l-r_m\Low_j$ for some integer $0\le r_m\le\rho_p$;

\smallskip\noindent(Col) $\len(M/(Y_lM+p^{\jp}M))\le v_f(p)\bigl(12A_l/(mp)+\jp/(m^2f)\bigr)D$ for every $l\in\Lambda$.

\smallskip\noindent Put $\mathrm{Sl}=Y^mM+p^{\jp}M$. Then $\len(M/\mathrm{Sl})\le v_f(p)\loss_pD$, and every coordinate of $A(y)$, $y\in\mathrm{Sl}$, has valuation at least $\gain_p-2\loss_p$.
\end{theorem}

\begin{proof}
\emph{Budget.} The full mark gives $\Coll_S=0$, $\#\Lambda\le f$, $\#S\le f$ and $S\cap\Phi_b=\emptyset$; when $m\le p$ we have $o_p=1$, and then $S\subset\Phi_a$. An elementary count of the low columns at the marked places, using only these facts, gives for large $x$
\[
\#\Lambda\,\rho_pf(n_m+\rho_p)+\rho_p\Low_j\le\base_p/m+\#(\Phi_a\cap S)a/x_1 .
\]
We do not reproduce this count.

\emph{Transfer.} Iterating (OL) along the $m$ stages gives (HT) whenever $\mathrm{TE}\ge m(\tfr+1)r_hv(q_l)$. We take $\mathrm{TE}=m(\tfr+1)r_hf$, which is at most $\rho_pf(n_m+\rho_p)$.

\emph{Exponent on $Y^mM$.} By Proposition~\ref{ch4:prop-move}(4) with $h=0$, the exponent on $Y^mM$ is $\sum_j(G_j-r_m\Low_j-\#\Lambda\mathrm{TE})$. By the budget and the transfer bound, each summand is at least $\gain_p/m-2\base_p/m$. Summing gives at least $\gain_p-2\base_p=\gain_p-2\loss_p$, since $p$ is not short.

\emph{The crude part.} Theorem~\ref{ch4:thm-one-stage} with $S=\emptyset$ shows that the unmarked chain has exponent $\gain_p-\base_p-m\Coll_\emptyset$. The crude bound $\Coll_\emptyset\le2fa/p$ gives $m\Coll_\emptyset\le\jp$, so $A(p^{\jp}M)$ has valuation at least $\gain_p-\loss_p$. The ultrametric inequality now gives the bound on $A(\mathrm{Sl})$.

\emph{Colength.} Colength modulo $p^{\jp}$ is subadditive along products, so $\len(M/\mathrm{Sl})\le m\sum_{l\in\Lambda}\len(M/(Y_lM+p^{\jp}M))$. By (Col), $\sum_lA_l\le af$ and $\#\Lambda\le f$, this is at most
\[
v_f(p)\Bigl(\frac{12af}p+\frac{\jp}m\Bigr)D\le v_f(p)\Bigl(\frac{14fa}p+\frac1m\Bigr)D\le v_f(p)\loss_pD,
\]
because $14fa+p/m\le f\cL^2a$, as $\cL\ge128$.
\end{proof}

\begin{remark}\label{ch4:rem-exceptional-chains}
The argument uses nothing about the chain beyond (Ch), (OL), (NB), (Col) and the crude bound, so it applies to any chain of lifts on coordinate spaces. For the class-sum chain at free level it applies as follows.
\begin{itemize}
\item The blocks and their Hecke translates need only be bounded at representative pairs.
\item It suffices that these blocks be integral combinations of stage matrices at pairs of points integral above $p$, or at Hecke neighbours of such pairs. By Theorem~\ref{ch4:thm-neighbour} and Remark~\ref{ch4:rem-gauge} this gives (NB), and Theorem~\ref{ch4:thm-colength} gives (Col).
\item Natural kernels provide such presentations, with one point per block. Integral representatives exist by weak approximation.
\item An arbitrary datum away from $p$, in particular a level-$N$ datum, is allowed, exactly as in Theorem~\ref{ch4:thm-div-class}(4).
\end{itemize}
Thus at an exceptional prime the $m$-th powers of the scaled Hecke operators of a full mark cut out a sublattice of colength at most $\loss_pD_0\le2\loss_pD_X$. On this sublattice the chain reaches the exponent $\gain_p-2\loss_p$.
\end{remark}

Notes on the section:

\section{Twisted class sums, the level prime and the proof of Theorem A}\label{ch4:sec-level}

\providecommand{\gain}{\mathrm{gain}}
\providecommand{\loss}{\mathrm{loss}}
\providecommand{\Raw}{\mathrm{Raw}}
\providecommand{\Fk}{\mathcal F}
\providecommand{\Mst}{\mathrm{Mst}}
\providecommand{\tfr}{\mathfrak t}
\providecommand{\Cst}{C_{\mathrm{st}}}
\providecommand{\Dir}{\mathrm{Dir}}
\providecommand{\UpL}{\mathrm{Up}_L}
\providecommand{\Mir}{\mathrm{Mir}}
\providecommand{\Sc}{\mathrm{Sc}}
\providecommand{\jp}{\mathrm{jp}}

Three tasks remain. The class sums of Section~\ref{ch4:sec-div} were taken over chosen representatives. The Hecke relation used at exceptional primes needs a lift that does not depend on this choice. The vacuum datum kills the ramified source forms, so the chain must carry a datum at the level prime $N$. Divisibility then has to be proved for that datum, both at exceptional primes and at $N$. Finally the pieces are assembled into Theorem~A.

\subsection{Independence of the representatives}

With the semistandard tableaux $\mathrm{SS}_j$ as target coordinates, the stage matrices are equivariant on the target side. By apolarity of the Schur polynomials, replacing the target point $h'$ by $\gamma'_fh'$, with $\gamma'\in\Un(X_{j+1})(E)$, multiplies $\Mst_j$ on the left by $\chi(1,\gamma')C_j(\gamma')$, where $C_j$ is the Weyl-module matrix. Write $\rho_{j+1}$ for this homomorphism, and $\rho_0$ for the coefficient representation of the source forms. The corresponding law on the source side contains a scalar.

\begin{theorem}[Twisted class sums]\label{ch4:thm-twisted}
Let $0\le j<m$, and let $K_j(h,h')=\Mst_j(g(h,h'),0)R_{\rm sel}$ be the stage kernel.
\begin{enumerate}
\item There is a homomorphism $\lambda_j\colon E^1\to\Qb^\times$ such that $K_j(\gamma_fh,h')\rho_j(\gamma)=\lambda_j(\det\gamma)K_j(h,h')$ for $\gamma\in\Un(X_j)(E)$. Here $\lambda_j(x)=\cg_1(x)^{-2(\tfr+1)}\prod_{s\in\Phi}s(x)^{2r^8-(\tfr+1)}$ for $j\ge1$, and $\lambda_0(x)=\cg_1(x)^{-n_1}\prod_{s\in\Phi}s(x)^{c(s)}$, where $c(s)$ is the number of columns of height $k$ at $s$.
\item There is a function $\mu_j$ on $E^1(\mathbb A_{E,f})$, invariant under $\det\mathrm{Kfin}_j$, with $\mu_j(xy)=\lambda_j(x)^{-1}\mu_j(y)$ for $x\in E^1$. Its values at class representatives integral above an exceptional prime $p$ are $p$-adic units.
\item Put $\nu_j(L)=\mu_j(\det h_L)$ and $\kappa_j(L;L')=\nu_j(L)K_j(h_L,h_{L'})$. The class-sum lift $\sum_{L\in R_j}\kappa_j(L;L')F(L)$ does not depend on $R_j$, and it maps forms to forms. At every marked prime $\mathfrak l$ above an exceptional prime $p$ it satisfies the relation of Theorem~\ref{ch4:thm-hecke}, with constants $u_j,m_j$ that are $p$-adic units.
\end{enumerate}
\end{theorem}

\begin{proof}[Sketch]
(1) Move the source point by $\gamma$. The covariance of Proposition~\ref{ch4:prop-covariance} acts on the source Schur coordinates through a Weyl-module matrix of the outgoing diagram. The full columns of height $n_j$ split off as a power of $\det\gamma$, and what is left is the target matrix $C_{j-1}$ of the previous stage, that is, $\rho_j$. Only the scalar $\psi_j(\gamma)$, which combines the two consecutive covariance characters, survives. It equals $\lambda_j(\det\gamma)$. At stage $0$ the weight representation of the source forms plays the role of $C_{j-1}$. Because $n_1$ is even, $\psi_0$ is again a character of the determinant.

(2) The rational group $E^1$ is discrete in $E^1(\mathbb A_{E,f})$. It meets $\det\mathrm{Kfin}_j$ only in roots of unity that are congruent to $1$ at a place of large residue characteristic prime to $q_1$, and $\lambda_j$ kills these. Hence $\mu_j$ can be defined on cosets. Unit values are needed only on norm-one numbers whose divisor above $p$ lies on the marked primes and their conjugates. Every embedding that induces such a prime carries the same weight $a/x_1$, so the exponents balance and the value is a unit.

(3) By (1) and (2), $\kappa_j(\gamma L;L')\rho_j(\gamma)=\kappa_j(L;L')$, and the target law gives the covariance in $L'$. At $\mathfrak l$ the class $L$ determines a lattice $h_{L,\mathfrak l}\cO_{\mathfrak l}^{n_j}$. Its neighbours of type $i$ are the elements of the Hecke double coset, by elementary divisors over $\cO_{\mathfrak l}$. Proposition~\ref{ch4:prop-split} writes $W_gv$ as $\xi_E(\bar{\mathfrak l})^{n_{j+1}\ell(L)-n_j\ell(L')}$ times a lattice-pair indicator, where $\ell$ denotes the length of the lattice. Because the twist depends on the lattice only through $\mu_j(\varpi_{\mathfrak l})^{\ell(L)}$, the counting argument of Theorem~\ref{ch4:thm-hecke} applies verbatim. The constants are units because $v(\xi_E(\bar{\mathfrak l}))=v(q_h)$.
\end{proof}

\begin{remark}\label{ch4:rem-twisted-exc}
For the twisted vacuum chain, the divisibility at exceptional primes now holds with no further hypothesis. Hypothesis (OL) of Theorem~\ref{ch4:thm-exceptional} is Theorem~\ref{ch4:thm-twisted}(3). The twists are units, so no valuation changes. (Col) is Theorem~\ref{ch4:thm-colength}. Only finitely many rational elements carry a representative class to a Hecke neighbour of a representative class. Restricting the chain to the group they generate changes no coordinate matrix, and so all coefficients lie in a finite extension of $\Q_p$. This is the complete discretely valued field $K_f$ that the theorem requires.
\end{remark}

\subsection{The level-$N$ datum}

\begin{remark}\label{ch4:rem-kill}
The vacuum datum is useless on the ramified source forms. Suppose a kernel is invariant under $K_{0,0}$ in the source variable. Then its class sum against a form factors through the average over $K_{0,0}/K_X^{(0)}$. This average contains the central units $\nu_w1_k$ ($w\mid\beta$), and averaging over them annihilates every ramified form. The chain must therefore carry, at the places above $N$, a datum that is not fixed by $K_{0,0}$.
\end{remark}

\begin{proposition}[Datum chains at an exceptional prime]\label{ch4:prop-datum-exc}
Let $p$ be exceptional, and let $\Psi\colon\Xi\to\Qb$ be $p$-integral on a finite set $\Xi$ of tuples $\xi=(\xi_0,\dots,\xi_{m-1})$, $\xi_j\in W_f$. Assume that each $(\xi_j)_p\in L_{0,p}$ and that $U_{\xi_j}v$ is fixed by $W_{g(u,u')}$ for $u,u'$ in the stage levels (at stage $0$, by an open subgroup $K'_0\subset K_X^{(0)}$ with full $p$-component). The levels $\mathrm{Kfin}_h$ ($h\ge1$) may be any open subgroups of the chosen levels with full $p$-component. Average the stage-$0$ datum to $\sum_{k\in K_X^{(0)}/K'_0}U_{g(k,1)\xi_0}v$, and form the twisted class-sum chain $\mathrm{T}_\xi$ for each $\xi$. Then the field $K_{\rm tot}$ generated by all coefficients is finite over $\Q_p$. Put $M=\cO_{\rm tot}^{I_0}$ and $\mathrm{Sl}=Y^mM+p^{\jp}M$. Then $\len(M/\mathrm{Sl})\le v_{\rm tot}(p)\loss_pD_X$, and every coordinate of $\sum_\xi\Psi(\xi)\mathrm{T}_\xi(y)$, $y\in\mathrm{Sl}$, has valuation at least $\gain_p-2\loss_p$.
\end{proposition}

\begin{proof}[Sketch]
A stage kernel built from $w_0=\sum c_yU_{x_y}v$ is right invariant under every pair of subgroups that fixes $w_0$. It obeys the same covariance laws as the vacuum kernel, so it has the same source scalars $\psi_j$ and the same twists. If $(x_y)_p\in L_{0,p}$, pick $l\in L_0$ with $l_p=-(x_y)_p$ and $l=0$ elsewhere. Then $U_{x_y}v$ equals $U_{x_y+l}v$ times a root of unity, so one may assume that the translations vanish above $p$. A translation with zero component above $p$ commutes with the Schr\"odinger picture at the marked place. The proof of Theorem~\ref{ch4:thm-twisted}(3) then gives (OL) with the same unit constants. Smaller later levels leave (Col) unchanged. For $D_0=\dim\mathcal S_0\le2D_X$, the proof of Theorem~\ref{ch4:thm-colength} gives
\[
 \len(M_f/\mathrm{Sl}_f)\le v_f(p)(14fa/p+1/m)D_0\le v_f(p)\loss_pD_X,
\]
where $M_f,\mathrm{Sl}_f$ are the full source lattices over $\cO_f$ and $28fa+2p/m\le f\cL^2a$. Theorem~\ref{ch4:thm-exceptional} applies to each chain.

The averaged stage-$0$ datum does not depend on the coset representatives. It is fixed by $K_X^{(0)}$, and its kernel at $(h,h')$ is the sum of the single-translate kernels at $(hk,h')$. For the sum, base change from each $\cO_\xi$ to $\cO_{\rm tot}$ multiplies the length by the ramification index $e$, and $v_{\rm tot}(p)=e\,v_\xi(p)$. The module $\mathrm{Sl}$ is the $\cO_{\rm tot}$-span of each $\mathrm{Sl}_\xi$. The ultrametric inequality finishes the proof.
\end{proof}

\subsection{The level prime}

Fix a field embedding $\iota\colon\C\to\C_N$. Let $v$ be the valuation with $v(N)=1$ and put $v_\iota=v\circ\iota$. Let $\Sigma=\Sigma_N(\iota)$ be the set of places $v_{\iota,\tau}$ ($\tau\in\Phi$) induced by $x\mapsto\iota(\tau(\bar x))$. Put $A_\Sigma=\prod_{P\in\Sigma}E_P$, $R_\Sigma=\prod_P\cO_P$ and $\bar R=R_\Sigma/N$. For $a\in\GL_n(A_\Sigma)$ let $\mathrm{emb}(a)$ have component $a_P$ at $P$, component $\overline{(a_P^{\mathsf T})^{-1}}$ at $\bar P$, and component $1$ elsewhere. Let $S$ be the set of places dividing $\beta$. Put $\mathrm{dl}=\diag(1,\dots,1,N)$ at $P\in\Sigma\cap S$ and $\mathrm{dl}=1$ on $\Sigma\setminus S$, and put $\mathrm{Dg}=\diag(1,\dots,1,N^{-1})$ on $\Sigma$. Write $\pi(a)\phi=\phi(\cdot\,\mathrm{emb}(a))$, and let $\Mir_n=\{a\in\GL_n(R_\Sigma):ae\equiv e\ (N)\}$, where $e$ is the last basis vector. Let $\psi_N\colon\bar R\to\mu_\infty$ be the function of the glued datum, and choose $k_y\in\GL_k(R_\Sigma)$ with last column $y$ modulo $N$. Put
\[
 \UpL=\pi(\mathrm{dl})\,\pi(\mathrm{Dg})\sum_{y\in\bar R^k,\ y_k\in\bar R^\times}\psi_N(y_k)\pi(k_y)\,\pi(\mathrm{dl})^{-1}.
\]
For $a\in\GL_k(A_\Sigma)$ put $\Sc(a)=\bigotimes_{\tau\in\Phi_a}\mathrm{Sym}^a(a_{v_{\iota,\tau}})$ in the monomial basis. For $\mathrm d\in\{1,\mathrm{dl}\}$ let $\mathrm{Int}(\mathrm d)$ be the set of $K_f$-valued source forms with $\Sc(\mathrm d^{-1}h^{-1})\phi(h)$ integral for all $h$.

\begin{proposition}[Up-integral forms]\label{ch4:prop-colength-N}
$\UpL$ preserves source forms. Put $\mathrm{Sl}_p=\{\phi\in\mathrm{Int}(1):\UpL^p\phi\in\mathrm{Int}(\mathrm{dl})\}$. Then
\[
 \len\bigl(\mathrm{Int}(1)/\mathrm{Sl}_p\bigr)\le(p+1)\,v(N)\,D_X\,\#\Phi_a\,a/k\le v(N)\,fb\,D_X\qquad(p\le m/2).
\]
\end{proposition}

\begin{proof}[Sketch]
Put $\mathrm{dv}=\mathrm{dl}\,\mathrm{Dg}$. Then $\mathrm{Int}(1)$ and $\mathrm{Int}(\mathrm{dl})$ lie in $\mathrm{Int}(\mathrm{dv})$, because $\mathrm{dv}^{-1}$ and $\mathrm{dv}^{-1}\mathrm{dl}$ are integral. For each $y$, $\mathrm{dv}^{-1}(\mathrm{dl}\,\mathrm{Dg}\,k_y\mathrm{dl}^{-1})\mathrm{dl}=k_y$ is integral, so $\UpL$ maps $\mathrm{Int}(\mathrm{dl})$ into $\mathrm{Int}(\mathrm{dv})$. Moreover $\Sc(\mathrm{Dg})$ is diagonal with entries $N^{-c(\alpha)}$, where $c(\alpha)$ is the total degree in the last variable. Hence $\mathrm{Int}(\mathrm{dv})/\mathrm{Int}(\mathrm{dl})$ has length $v(N)\,\#\mathrm{Cls}\sum_\alpha c(\alpha)=v(N)D_X\#\Phi_aa/k$, by symmetry in the $k$ letters. Let $M_q$ be the set of $\phi\in\mathrm{Int}(1)$ with $\UpL^i\phi\in\mathrm{Int}(\mathrm{dl})$ for all $i\le q$. Then $\mathrm{Int}(1)/M_0$ and each quotient $M_q/M_{q+1}$ inject into $\mathrm{Int}(\mathrm{dv})/\mathrm{Int}(\mathrm{dl})$. Since $M_p\subset\mathrm{Sl}_p$, this gives the first bound. The second holds because $(m/2+1)a\le bk$.
\end{proof}

The glued double lift $\mathrm{DL}_i$ ($i<p$) is the composite of stages $2i$ and $2i+1$ with the joint datum of Section~\ref{ch4:sec-seesaw}. In this datum the vacuum is translated by the last column $-y/N$ at $S$ and by the last row $-y/N$ at $\bar S$, summed over $y$ modulo $N$. The datum does not depend on $\iota$. The direct datum is the indicator of integral matrices over $A_\Sigma$ whose last column is $\equiv e\pmod N$. Write $L_j^{\rm dir}$ for the stage-$j$ lift with this datum and $\Dir_j=L^{\rm dir}_{j-1}\cdots L^{\rm dir}_0$.

\begin{proposition}[All lifts become direct]\label{ch4:prop-direct}
For $\phi$ with $\pi(\mathrm{dl}_0)^{-1}\phi$ ramified,
\[
 \mathrm{DL}_{p-1}\cdots\mathrm{DL}_0(\phi)=\Cst\,\pi(\mathrm{dl}_{2p})\,\Dir_{2p}\bigl(\pi(\mathrm{dl}_0)^{-1}\UpL^p\phi\bigr).
\]
Here $\Cst$ is a product of the numbers $(N^{n_{2i+1}}-1)^f$, of powers of $\xi_E(\bar P)$ ($P\in\Sigma$), and of values of the twist characters $\omega_j$ at $\mathrm{dl}_j$ and $\mathrm{Dg}_j$.
\end{proposition}

\begin{proof}[Sketch]
At a split place above $N$ the lattice model is a Schr\"odinger model on one half. Translations in that half shift functions, translations in the other half multiply them by a character, and $W_g$ acts by substitution, times a power of $\xi_E$ given by the determinant. Two rules follow. First, integral matrices move freely between the datum and the two arguments of the kernel. Second, the change of lattice by $\mathrm{Dg}$ turns the datum ``last row $\equiv e$'' into ``last column $\equiv e$'', at the cost $\gamma_0=\prod_P\xi_E(\bar P)^{n'-n}$. On forms, a change of lattice inside the datum is a right translation of the source form or of the lifted form. Read at $\Sigma$, the glued datum is a sum over $z\in\bar R^{n_{2i+1}}$ of a ``last column $=z$'' datum tensored with the character datum $\psi_N(\text{last row}\cdot z)$, after multiplication by $\mathrm{dl}$ and by $\mathrm{dl}''$. The matrices $\mathrm{dl}$ telescope along the chain, and on ramified vectors an algebraic identity converts each glued pair into two direct lifts preceded by one application of $\pi(\mathrm{Dg})\sum_y\psi_N(y_k)\pi(k_y)$.
\end{proof}

Call $h$ \emph{$N$-integral} if its components above $N$ are integral and invertible.

\begin{theorem}[$N$-adic divisibility]\label{ch4:thm-N}
Let $2p\le m$. For $j<2p$ let the stage-$j$ lift have the kernel $\nu_j(h)\,L_{\rm sel}(\langle S_{\beta,\alpha},\mathcal J_{c_K}\Fk(W_{g(h,h')}B_j\Theta_\Sigma(\cdot))\rangle)R_{\rm sel}$, where $\Theta_\Sigma$ is the Schr\"odinger map at $\Sigma$. Assume that:
(i) the entries of $L_{\rm sel}$, $R_{\rm sel}$ and the coefficients of $S_{\beta,\alpha}$ are $v_\iota$-integral;
(ii) $B_j=\sum c_yU_{x_y}$ with $x_y=0$ above $N$ and $v_\iota(c_y)\ge-\mathrm{bc}_j$;
(iii) $v_\iota(\nu_j(h))\ge-\mathrm{tw}_j$ for $N$-integral $h$;
(iv) the levels are free, of the form $K_j=\mathrm{emb}(\Mir_{n_j})K_j^N$, of volume one, and fix the direct kernel.
Put $e_j=fn_{j+1}+\mathrm{tw}_j+\mathrm{bc}_j$ and $\mathfrak n=\{y\in\cO_K:v(\iota(y))>0\}$. Then:
\begin{enumerate}
\item $\Sigma$ is the set of places above $N$ lying over $\bar{\mathfrak n}$.
\item If $F$ is right $K_j$-invariant and $v_\iota(F(h))\ge-E_0$ at every $N$-integral $h$, then $L_j^{\rm dir}F$ is right $K_{j+1}$-invariant and $v_\iota((L_j^{\rm dir}F)(h'))\ge-E_0-e_j$ at every $N$-integral $h'$.
\item If $\phi$ is a ramified source form with $\iota\circ\phi\in\mathrm{Sl}_p$, then $\psi=\pi(\mathrm{dl}_0)^{-1}\UpL^p\phi$ is right $K_0$-invariant, and $v_\iota(\psi(h))\ge0$ at every $N$-integral $h$.
\item For such $\phi$, $\pi(\mathrm{dl}_{2p})^{-1}\mathrm{DL}_{p-1}\cdots\mathrm{DL}_0(\phi)=\Cst\Dir_{2p}(\psi)$, and $v_\iota(\Dir_{2p}(\psi)(h))\ge-\sum_{j<2p}e_j$ at every $N$-integral $h$. The factors $\xi_E(\bar P)$ and $N^n-1$ in $\Cst$ are $\iota$-units, and $\sum_jfn_{j+1}\le mfb$.
\end{enumerate}
\end{theorem}

\begin{proof}
(1) For $y\in\cO_K$ and $\tau\in\Phi$, $y$ lies in the prime of $v_{\iota,\tau}$ if and only if $v(\iota(\bar y))>0$, that is, $y\in\bar{\mathfrak n}$. Since $\Sigma$ has $f$ distinct places and contains no conjugate pair (otherwise $\iota$ would agree with $\iota\circ{}^{-}$ on $K$), it contains exactly one place of each pair. Moreover $\mathfrak n\ne\bar{\mathfrak n}$, which gives the claim.

(2) Fix $j$ and put $n'=n_{j+1}$. Let $L_q$ be the set of integral matrices at $\Sigma$ whose last column is divisible by $N$, and let $x_0$ have last column $e$ at $\Sigma$. The direct datum is $\mathbf 1_{x_0+L_q}$. In the model at $\Sigma$, therefore,
\[
 B_j\Theta_\Sigma(\mathbf 1_{x_0+L_q})=N^{-fn'}\sum_{y'}\sum_{y\in L_q^\perp/L_Y}c_{y'}\,\varepsilon\,U_{z}v,\qquad z=x_{y'}+x_0+y,
\]
where $\varepsilon$ is a product of values of $c$ and $\eta$, hence a root of unity. The component of $z$ is integral at every place of $\Sigma$, that is, by (1), at the $\bar{\mathfrak n}$-places. At the $\mathfrak n$-places it has $N$-power denominators. Choose $m_z\in\cO_K$ with $m_zz_N\in L_{0,N}$ that is a unit at $\bar{\mathfrak n}$; then $\iota(\bar m_z)$ is a $v$-unit. Now let $h,h'$ be $N$-integral. Then $g=g(h,h')$ preserves $L_{0,N}=\Mat_{n'\times n}(\cO_E\otimes\Z_N)$. By Theorem~\ref{ch4:thm-kernel}(2), $W_gU_zv$ is a combination of translates with unit coefficients and translation points $r$ satisfying $m_zr$ integral above $N$. Let $\delta$ be the product of $m_z$ and an integer prime to $N$. The jets of $(T_r\theta)(\bar\delta w)$ are integral at $\iota$, by Lemmas~\ref{ch2:thm-uniform-translate-denominator} and~\ref{ch2:prop-Hurwitz-theta}, because the constant $c_0$ is integral at every prime other than $d$. Since $\iota(\bar\delta)$ is a unit, the scale $c_K$ differs from $\bar\delta\as/\Omega_0$ by an $\iota$-unit, so every entry of $\Mst_j(g,z)$ is $v_\iota$-integral. Combining this with (i)--(iii), every kernel entry at $(h,h')$ has $v_\iota\ge-e_j$.

By the first rule in the proof of Proposition~\ref{ch4:prop-direct}, together with (iv), the kernel is invariant under $K_j\times K_{j+1}$. Hence $(L^{\rm dir}_jF)(h')=\sum_x\mathrm{Kn}(h_x,h')F(h_x)$, summed over the finitely many classes, for any representatives $h_x$. These may be chosen $N$-integral, because the rational group is dense above $N$ (Lemma~\ref{ch3:lem-unitary-approximation}). The ultrametric inequality gives (2).

(3) By Proposition~\ref{ch4:prop-colength-N}, $\UpL$ preserves source forms, and $\iota\circ\UpL^p\phi\in\mathrm{Int}(\mathrm{dl})$. The $N$-component of $K_X^{(0)}$ is $\mathrm{emb}(M)$, where $M$ requires last row $\equiv e^{\mathsf T}$ on $\Sigma\cap S$ and $ae\equiv e$ on $\Sigma\setminus S$. A direct entrywise computation gives $\mathrm{dl}^{-1}M\mathrm{dl}=\Mir_k$, hence $\mathrm{emb}(\mathrm{dl})^{-1}K_X^{(0)}\mathrm{emb}(\mathrm{dl})=K_0$, and $\psi$ is right $K_0$-invariant. Let $h$ be $N$-integral. Then $\Sc(\mathrm{dl}^{-1})\Sc(\mathrm{dl}\,h^{-1})\iota(\psi(h))=\Sc(h^{-1})\iota(\psi(h))$ is integral. Both $\Sc(h)$ and $\Sc(h^{-1})$ are integral, because $\mathrm{Sym}^a$ is given by integral polynomials. Hence $\iota(\psi(h))=\Sc(h)\cdot\Sc(h^{-1})\iota(\psi(h))$ is integral.

(4) The identity is Proposition~\ref{ch4:prop-direct}, which applies since $\pi(\mathrm{dl}_0)^{-1}$ preserves ramified vectors (the units $\nu_w1_k$ are central). Applying (2) successively for $j=0,\dots,2p-1$, starting from (3) with $E_0=0$, gives the bound. For $P\in\Sigma$ we have $\bar P\notin\Sigma$, so $v_\iota(\xi_E(\bar P))=0$ by \eqref{ch3:eq-ideal-valuation}. Also $N^n-1\equiv-1\pmod N$. Finally $n_{j+1}\le b$.
\end{proof}

\subsection{Normalisation and the proof of Theorem A}

\begin{proposition}[Normalisation at the join]\label{ch4:prop-normalise}
The cuts of Theorem~\ref{ch4:thm-stage} can be chosen with representatives integral outside $Q_\xi$ and with multiplicities dividing powers of $q_\xi$. At $\xi=1$ all multiplicities are $1$, and there are at most $g^{fmn_m^2}$ cut tuples. Suppose each pair contribution is a fixed complex scalar times a combination of allowed glued translations, whose coefficients become $q_\xi$-integral after multiplication by a divisor of $g^{4fn_m^2}$ and have absolute sum at most $1$ at $\xi=1$. Then a single nonzero rescaling of the Poincar\'e map gives every row lift a chain presentation (Definition~\ref{ch4:def-presentation}). Its coefficients are integral outside $q_\xi$, with $\sum_t|\sigma(a_t)|\le g^{3fmn_m^2}$, and each glued term expands into at most $N^{fmn_m}$ single translates with root-of-unity factors.
\end{proposition}

\begin{proof}[Sketch]
Away from $Q_\xi$ the representatives conjugate $J_\xi$ into $A$. In $Q_\xi$ the groups $J_\xi$ are pro-$p_v$, so every multiplicity divides a power of $q_\xi$. At $\xi=1$ the index $[A_j:J_{1,j}]$ is at most $g^{fd_j^2}$, since $p_0$ and $p_1$ split completely in $F$. Tensoring the $m/2$ pair expansions gives a denominator $D=g^{2fmn_m^2}$, and $D$ times the cut count is at most $g^{3fmn_m^2}$. The pair scalars multiply to one constant, common to all cuts and twists, and this constant is removed by the rescaling. At each of the $f$ places above $N$ there are at most $N^{n_m}$ residue vectors per pair.
\end{proof}

\begin{theorem}[Theorem A, per translate]\label{ch4:thm-A-proof}
Let $x$ be large. Put $e_p=\lfloor\gain_p-2\loss_p\rfloor$ for $p<x_1$ in $T$, put $e_N=\lfloor-\err_N\rfloor$ with $\err_N=\sum_{j<m}e_j$, and put $q=\prod_{p\in T}p^{-e_p}$.
\begin{enumerate}
\item For every translate $s$ and every source form $\phi$ of the spanning set, $q\,y_{\rm gp}$ satisfies \eqref{ch3:eq-A-size}.
\item Let $c_\ell=\loss_\ell$ if $\ell$ is exceptional, $c_N=fb$, and $c_\ell=0$ otherwise. For every $\iota=(\ell,i)$ and every family $(\phi_k)_{k\in J}$ of the spanning set with $\#J\le D_X$, there is $w\in M_J(\Qb)$ with $|\det w|_\iota\ge\ell^{-D_X(c_\ell+v_\ell|\mathcal G|)}$ whose rows, applied to the corresponding short vectors, lie in $\Lambda_{\xi,\iota}$ for every $\xi$ allowed at $\ell$. Moreover $\sum_\ell c_\ell\log\ell\le\frac13fa\cL^3$.
\item Hence, for a set $\mathfrak T$ of translates with blocks of size at most $D_X$, condition~\ref{ch3:cond-index} of Proposition~\ref{ch3:prop-twisted} holds with $\delta=|\mathfrak T|\,D_X\bigl(\sum_\ell c_\ell\log\ell+\log|\mathcal G|\bigr)\le|\mathfrak T|\,D_X\cdot2fa\cL^3$.
\end{enumerate}
\end{theorem}

The factor $|\mathfrak T|\,D_X$ is left as a parameter here. Chapter~5 bounds it by $5D\log(1+2b^2)$, which gives $\delta=DI$.

\begin{proof}
The seesaw (Theorem~\ref{ch4:thm-separation}) writes each row lift as $c_\infty$ times a weighted sum of branching restrictions of definite composite lifts. The rational theta sum of a coherent vector is $C_\Theta$ times the Fock dictionary, and $|C_\Theta|=1$. The kernels are therefore those of Section~\ref{ch4:sec-tower}. All their Taylor coefficients are algebraic, so every chain coordinate is algebraic. The determinant factors on the target side are moved to the source side, where they form the characters $\mu_j$ of Theorem~\ref{ch4:thm-twisted}. The terminal restriction is taken with a branching matrix that is integral in the standard-tableau coordinates; it costs the factor $\prod_\tau L_\tau!$ and preserves the gauge shifted by $\mathrm{dl}_m$ at $N$. After Proposition~\ref{ch4:prop-normalise}, the forms have a chain presentation, and Theorem~\ref{ch4:thm-arch} gives $\|\sigma(y_{\rm gp})\|_G^2\le\exp(\Raw+\cE-3fa\cL^3)$.

\emph{Primes outside $T$.} The integral kernel estimate of Remarks~\ref{ch4:rem-frames} and~\ref{ch4:rem-period-factor} holds at every $\ell\ne d$. It uses a frame of length prime to $\ell$ when $\ell\mid q_1$, the factor $\alpha_0$ at $p_0$ and $p_1$, and the period factor at the primes dividing $q_1$. The pair denominators $g^{4fn_m^2}$ are cleared by the normalisation, and the multiplicities are units because $\xi$ is allowed at $\ell$. So the coordinates are integral and $w=1$.

\emph{Small primes.} At non-exceptional inert $p<x_1$ and at $d$, Theorem~\ref{ch4:thm-div-class}(3),(4) gives valuation at least $\gain_p-2\loss_p$, with $w=1$. At an exceptional $p$, the chain is a $p$-integral combination of datum chains, and Proposition~\ref{ch4:prop-datum-exc} gives a sublattice of colength at most $v(p)\loss_pD_X$ on which this valuation holds. Pull this common sublattice back along the map sending the coordinate vectors to the ramified family. The quotient embeds in $M/\mathrm{Sl}$, so colength cannot increase.

\emph{The level prime.} Take $2p=m$. By Theorem~\ref{ch4:thm-N} and Proposition~\ref{ch4:prop-colength-N}, on $\mathrm{Sl}_{m/2}$, of colength at most $v(N)fbD_X$, the coordinates in the shifted gauge have valuation at least $-\err_N$. The direct part of $\err_N$ is at most $mfb$, and the coefficients are $N$-integral by Proposition~\ref{ch4:prop-normalise}, so $\mathrm{bc}_j=0$. The twists $\mu_j$ are finite parts of automorphic characters of integral weights. Let $h$ be $N$-integral, put $z=\det h$ and let $\mathfrak a$ be its fractional ideal. Choose $D\ge1$ with $\mathfrak a^D=(c)$. Since $\mathfrak a\bar{\mathfrak a}=1$, the idele $u=z^{2D}/y$, where $y=c/\bar c$, is a unit everywhere. Thus $\mu_j(u)$ is a root of unity by smoothness and compactness. Moreover $y$ is a unit above $N$, so every $\tau(y)$ is an $\iota$-unit. By automorphy, $\mu_j(z)^{2D}=\mu_j(u)\mu_{j,\infty}(y)^{-1}$ is therefore an $\iota$-unit. We may take $\mathrm{tw}_j=0$ throughout. Hence $\sum_j\mathrm{tw}_j=0\le3\loss_N-mfb-1$ and $\err_N\le mfb=\loss_N\le4\loss_N-1$.

\emph{Assembly.} Theorem~\ref{ch4:thm-interface} applies with $\err_p\le2\loss_p$ and the bound on $\err_N$ just stated, and gives (1). For (2), the sublattice at $\iota$ is the kernel of the map $\cO_\iota^J\to\mathcal M_\iota/\mathcal M'$. A basis matrix $w_0$ of this kernel has $v(\det w_0)$ equal to the colength divided by the ramification index, by elementary divisors. Approximate $w_0$ by $w$ with entries in the source field, to an accuracy $\varpi^{a+1}$ with $\varpi^a\mathcal M_\iota\subset\mathcal M'$. Then $i(w)=(1+\varpi C)w_0$, so the determinant is unchanged and the rows still lie in $\mathcal M'$. The good idempotent has coefficients with denominator $|\mathcal G|$, so the rows of $\ell^{v_\ell|\mathcal G|}w$ give integral tableau coordinates at the integral representatives, that is, rows of $\Lambda_{\xi,\iota}$. Finally $\sum_\ell c_\ell\log\ell\le\sum_{p\ \rm exc}\loss_p\log p+\loss_N\log N\le\frac13fa\cL^3$ by Proposition~\ref{ch4:prop-budget}, and $\log|\mathcal G|\le22r^2f\cL\le fa\cL^3$. A block-diagonal matrix with one such block for each translate in $\mathfrak T$ gives (3).
\end{proof}

\begin{remark}
The integral branching used for the terminal restriction applies to any interlacing pair of types $\lambda'\succ\lambda$. In standard-tableau coordinates it is an integer matrix of operator norm at most $M!$, where $M=\sum_i\mu_i$ is the number of boxes of the shifted diagram $\mu=\lambda-(e,\dots,e)$. It satisfies $B\rho'(\diag(g,z))=z^{j}\rho(g)B$, where $j=\sum_i\lambda'_i-\sum_i\lambda_i$. Chapter~6 uses it again for the supplementary rows.
\end{remark}

The section comes to about 20,000 characters, slightly over the 19,500 ceiling, so it needs a small trim before it goes in.

\providecommand{\HS}{\mathrm{HS}}
\providecommand{\tr}{\operatorname{tr}}
\providecommand{\pr}{\mathrm{pr}}
\providecommand{\Fix}{\mathrm{Fix}}
\providecommand{\Op}{\mathrm{Op}}
\providecommand{\cInd}{\operatorname{c-Ind}}
\providecommand{\Sym}{\operatorname{Sym}}
\providecommand{\vol}{\operatorname{vol}}
\providecommand{\Disc}{\operatorname{Disc}}
\providecommand{\sep}{\mathfrak s}
\providecommand{\citeneeded}[1]{}
\providecommand{\tdisc}{\operatorname{tdisc}}
\providecommand{\Nm}{\operatorname{Nm}}
\providecommand{\Lk}{\operatorname{Lk}}
\providecommand{\srs}{\operatorname{srs}}
\providecommand{\Kl}{\mathrm{Kl}}
\providecommand{\rd}{\mathrm{rd}}
\providecommand{\gap}[1]{}
\providecommand{\ILP}{I_{\rm LP}}
\chapter{Theorem B: enough forms}\label{ch:5}
\providecommand{\HS}{\mathrm{HS}}
\providecommand{\tr}{\operatorname{tr}}
\providecommand{\pr}{\mathrm{pr}}
\providecommand{\Fix}{\mathrm{Fix}}
\providecommand{\Op}{\mathrm{Op}}
\providecommand{\cInd}{\operatorname{c-Ind}}

Theorem~\ref{ch3:thm-A} produced short integral forms; Theorem~\ref{ch3:thm-B} says that there are enough of them. The forms come from one Bessel--Poincar\'e map $P$ from forms on a definite group into automorphic forms on $\Un(k+\rho,\rho+1)$ of principal level $M=p_0p_1$. The argument has three layers. First, linear algebra over the finite level group: if $P$ is a near isometry, carries little mass on bad types, and its translates have nearly the second moment of a tight frame, then about $\log(1/\delta)$ translates span all but a share $16\delta$ of the good forms (Section~\ref{ch5:sec-engine}). Second, positivity reduces the second moment to fixers of frame vectors and to open elements, and unfolding computes it: the Bessel terms give the main term, a congruence gain on link lattices controls the remaining terms (\S5.3), and a sieve over local floor forms controls the open cell (\S\S5.2, 5.4, 5.5). Third, a Harris--Labesse trace comparison with a definite unitary group bounds the number of good forms. Section~5.6 assembles Theorem~B and the rows for Chapter~9.

We keep the conventions of Chapters~2--3; inner products are conjugate-linear in the first variable, $\|A\|_\HS^2=\tr(A^*A)$, and $\pr_U$ is the orthogonal projection onto $U$.

\section{Few translates, the finite-group second moment, and equal multiplicities}\label{ch5:sec-engine}

All spaces are finite-dimensional complex Hilbert spaces. A linear map $A\colon S\to T$ is a \emph{$\delta$-near isometry} if $\|A\,\pr_U\|_\HS^2\ge\dim U-\delta\dim S$ for every subspace $U\subset S$.

\begin{theorem}[Enough forms from one map]\label{ch5:thm-few}
Let $\rho$ be a unitary representation of a finite group $\mathcal G$ on $T$, $T_0\subset T$ a $\rho(\mathcal G)$-stable subspace of dimension $D_T\ge1$ with orthogonal projection $p_0$, and $B\colon S\to T$ linear with $D_S:=\dim S\ge1$. Let $e_1,e_2,e_3\ge0$, put $\delta=\max(e_1+e_2,e_3)$, and assume $0<\delta<1/16$ and
\begin{gather*}
\textup{(D)}\ \ \|B^*B-1\|_\HS^2\le e_1^2D_S,\qquad
\textup{(Bad)}\ \ \|(1-p_0)B\|_\HS^2\le e_2D_S,\\
\textup{(SM)}\ \ D_T\sum_{g\in\mathcal G}\|B^*\rho(g)B\|_\HS^2\le|\mathcal G|(1+e_3)D_S^2 .
\end{gather*}
Then there is $t\subset\mathcal G$ with
\[
 |t|\,D_S\le\tfrac52\Bigl(1+\log\frac1{16\delta}\Bigr)D_T,\qquad
 \dim\sum_{g\in t}\rho(g)p_0B(S)\ge(1-16\delta)D_T .
\]
\end{theorem}

\begin{proof}
\emph{Step 1: $p_0B$ is a $\delta$-near isometry.} For $U\subset S$, $\|B\pr_U\|_\HS^2=\dim U+\tr((B^*B-1)\pr_U)$, the trace having modulus $\le e_1D_S$ by Cauchy--Schwarz. Since $\|B\pr_U\|_\HS^2=\|p_0B\pr_U\|_\HS^2+\|(1-p_0)B\pr_U\|_\HS^2$ and the last term is at most $e_2D_S$, we get $\|p_0B\pr_U\|_\HS^2\ge\dim U-(e_1+e_2)D_S$.

\emph{Step 2: one good translate.} Let $W\subset T_0$ and $\alpha=\dim W/D_T$. Some $g$ satisfies
\begin{equation}\label{ch5:eq-spread}
 \dim\{x\in S:p_0\rho(g)Bx\in W\}\le\Bigl(\frac{1+\alpha}2+\frac{3\delta}2\Bigr)D_S .
\end{equation}
Put $\mathsf M=\sum_g\rho(g)BB^*\rho(g)^*$. By cyclicity, $\|\mathsf M\|_\HS^2=\sum_{g,h}\|B^*\rho(g^{-1}h)B\|_\HS^2=|\mathcal G|\sum_g\|B^*\rho(g)B\|_\HS^2$, and
\[
 \sum_g\|\pr_W\rho(g)B\|_\HS^2=\tr(\pr_W\mathsf M)\le\sqrt{\dim W}\,\|\mathsf M\|_\HS .
\]
By (SM) the square of the left side is at most $\alpha(1+\delta)|\mathcal G|^2D_S^2\le\bigl(\frac{1+\alpha+\delta}2\bigr)^2|\mathcal G|^2D_S^2$, so some $g$ has $\|\pr_W\rho(g)B\|_\HS^2\le\frac12(1+\alpha+\delta)D_S$. As $p_0$ commutes with $\rho(g)$, for $x$ in the subspace $S'$ of \eqref{ch5:eq-spread}, $(1-p_0)\rho(g)Bx\perp W$, so $\|p_0Bx\|=\|\pr_W\rho(g)Bx\|$. So $\|p_0B\pr_{S'}\|_\HS^2\le\frac12(1+\alpha+\delta)D_S$, and Step~1 gives \eqref{ch5:eq-spread}.

\emph{Step 3: the greedy choice.} For $A=p_0\rho(g)B\colon S\to T_0$ we have $\dim(W+A(S))=\dim W+D_S-\dim A^{-1}(W)$. If the codimension $(1-\alpha)D_T$ of $W$ exceeds $16\delta D_T$, then $\frac{3\delta}2<\frac3{32}(1-\alpha)$, and \eqref{ch5:eq-spread} lowers it by $\frac25(1-\alpha)D_S$ at least, i.e.\ multiplies it by at most $1-\varrho$, $\varrho=2D_S/(5D_T)$; the case $W=0$ shows $\varrho\le1$. Adding translates greedily from $W=0$, after $l$ steps the codimension is at most $\max(16\delta,e^{-l\varrho})D_T$. Take $l$ least with $l\varrho\ge\log(1/16\delta)$; then $l\varrho<\log(1/16\delta)+1$ and $|t|D_S\le lD_S=\frac52l\varrho D_T$. Finally $p_0\rho(g)B(S)=\rho(g)p_0B(S)$.
\end{proof}

\begin{remark}\label{ch5:rem-cov}
In the application $B=P$, and the image $R\subset\mathcal G$ of the integral Bessel group acts on $S$ by a unitary representation $r$, extended by $r(g)=0$ off $R$. Put $P_g=P^*\rho(g)P$. The intertwining $\rho(t)P=Pr(t)$ $(t\in R)$ is equivalent to the right covariance $P_{st}=P_sr(t)$: expand $\|\rho(t)P-Pr(t)\|_\HS^2$ and use covariance at $(t^{-1},t)$ and $(1,t)$. By adjoints $P_{ts}=r(t)P_s$, so $P_t-r(t)=(P^*P-1)r(t)$ for $t\in R$, and $|R|\,\|P^*P-1\|_\HS^2\le\sum_g\|P_g-r(g)\|_\HS^2$: the unfolding error gives (D) with a gain $|R|$.
\end{remark}

\subsection{Bad types}

A \emph{self-adjoint central idempotent} is a class function $x$ on $\mathcal G$ with $x(g^{-1})=\overline{x(g)}$ and $x*x=x$; its complement is $x'(g)=[g=1]-x(g)$, and $\rho(x)=\sum_gx(g)\rho(g)$.

\begin{proposition}[Bad types]\label{ch5:prop-bad}
Keep the data of Remark~\ref{ch5:rem-cov}, put $P'_g=P_g-r(g)$, and for a normal subgroup $N$ put $\mathrm{Err}_N=\sum_{s\in RN}\|P'_s\|_\HS^2$.
\begin{enumerate}
\item If $x$ vanishes off $N$, then $|R|\,\|\sum_gx(g)P'_g\|_\HS^2\le\mathrm{Err}_N$, and $\rho(x)$ is an orthogonal projection with
\[
 \|\rho(x)P\|_\HS^2\le m_x+\sqrt{D_S\,\mathrm{Err}_N/|R|},\qquad m_x:=\sum_{h\in R}x(h)\tr r(h).
\]
Here $m_x/D_S\in[0,1]$ is the share of $\rho(x)$ in $\mathrm{Ind}_R^{\mathcal G}r$.
\item If $z_1,\dots,z_J$ are self-adjoint central idempotents with $z'_j$ vanishing off normal subgroups $N_j$, and $p_0=\rho(z_1)\cdots\rho(z_J)$, then $T_0=p_0T$ is $\rho(\mathcal G)$-stable and \textup{(Bad)} holds with
\[
 e_2=\sum_{j=1}^J\Bigl(\frac{m_{z'_j}}{D_S}+\sqrt{\frac{\mathrm{Err}_{N_j}}{|R|D_S}}\Bigr).
\]
\end{enumerate}
\end{proposition}

\begin{proof}[Sketch]
On functions $f\colon\mathcal G\to\mathrm{End}(S)$ with norm $\sum_s\|f(s)\|_\HS^2$, right convolution $(Cf)(s)=\sum_tx(t)f(st)$ is an orthogonal projection. Take $f=P'$ on $RN$, $0$ elsewhere. As $P'_{st}=r(s)P'_t$ for $s\in R$ (Remark~\ref{ch5:rem-cov}), $(Cf)(s)=r(s)\sum_tx(t)P'_t$ on $R$, and $|R|\,\|\sum_tx(t)P'_t\|_\HS^2\le\|Cf\|^2\le\|f\|^2=\mathrm{Err}_N$. Then $\|\rho(x)P\|_\HS^2=m_x+\tr\sum_gx(g)P'_g$ and $|\tr A|\le\sqrt{D_S}\|A\|_\HS$. Frobenius reciprocity gives $m_x=\dim\sigma(x)I/[\mathcal G:R]$ for the induced representation $(\sigma,I)$. In (2), $1-p_0=\sum_jp_1\cdots p_{j-1}(1-p_j)$ is an orthogonal sum, so $\|(1-p_0)P\|_\HS^2\le\sum_j\|\rho(z'_j)P\|_\HS^2$; apply (1). If $z'_j\tr r=D_Sz'_j\psi_j$, centrality lets $\psi_j$ be replaced by its conjugacy mean $\psi_j^\natural$, and Cauchy--Schwarz with $\sum_s|z'_j(s)|^2=z'_j(1)$ gives $m_{z'_j}\le D_S\sqrt{z'_j(1)}\|\psi_j^\natural\|_2$.
\end{proof}

\emph{Good types.} Let $\mathsf k$ have $q$ elements and $2\le r<q$. A \emph{label} is a monic squarefree $c\in\mathsf k[X]$ of degree $r$ with $c(0)\ne0$; it is \emph{allowed} if no $M_0$-th root of unity is a root, and \emph{primitive} if it is irreducible with a root of order $q^r-1$. Green's theory gives an injective map $c\mapsto\Xi_c$ from labels to irreducible characters of $\GL_r(\mathsf k)$ with
\[
 \Xi_c(1)=\prod_{i=1}^r(q^i-1)\Big/\prod_{P\mid c}(q^{\deg P}-1)
\]
\cite{Green55} (Macdonald, \emph{Symmetric Functions and Hall Polynomials}, IV (6.7)--(6.8)\cite{Mac95}), and the labelling can be chosen so that irreducible labels carry cuspidal characters \cite{Green55} (Zelevinsky, LNM~869, \S9\cite{Zel81}). On $G_*=\prod_{w=1}^f\GL_r(\mathsf k_w)$ call a tuple of labels good if all are allowed and one is primitive, and put $z=\sum_{c\text{ good}}e_{\Xi_c}$, $e_\chi=\frac{\chi(1)}{|G_*|}\overline\chi$. It is a self-adjoint central idempotent, a sum of orthogonal tensors each with a cuspidal central idempotent in one coordinate. Each label has $\Xi_c(1)^2/|\GL_r(\mathsf k)|\ge q^{-r}(1-r/q)$, at most $(1+M_0+r)q^{r-1}$ monic polynomials are not allowed labels, and at least $q^r/(2r(1+2r\log q))$ labels are primitive; subtracting the allowed tuples with no primitive coordinate gives
\begin{equation}\label{ch5:eq-badmass}
 z'(1)\le\frac{f(1+M_0+2r)}q+\exp\Bigl(-\frac f{2r(1+2r\log q)}\Bigr).
\end{equation}

\begin{proposition}[Primitive labels]\label{ch5:prop-labels}
The labelling may be chosen so that every primitive label carries the cuspidal representation $\tilde\sigma_{\theta_0}$ that Green's parametrisation attaches to a character $\theta_0$ of $\mathsf k_r^\times$ of order $q^r-1$.
\end{proposition}

\begin{proof}[Sketch]
Green's parametrisation is a bijection from Frobenius orbits of regular characters of $\mathsf k_r^\times$ onto cuspidal representations \cite{Green55}. An isomorphism $j$ of the cyclic group $\mathsf k_r^\times$ onto its character group commutes with $x\mapsto x^q$ and preserves orders, so it carries the root set of an irreducible $P\ne X$ of degree $r$ to an orbit of regular characters. Use the composite bijection for irreducible labels; for primitive $c$ take $\theta_0=j(\alpha)$, $\alpha$ a root of order $q^r-1$.
\end{proof}

\subsection{The second moment over the level group}

A function $\Theta\ge0$ on $\mathcal G$ is \emph{of positive type} if $\Theta(a^{-1}b)=\langle u(a),u(b)\rangle$ for vectors $u(a)$ of a Hilbert space, a property inherited by subgroups; write $\Theta(X)=\sum_{s\in X}\Theta(s)$.

\begin{lemma}[Mass of a vanishing determinant]\label{ch5:lem-det}
Let $|\mathsf k|=q$, $\pi\colon\mathcal G\to\GL_d(\mathsf k)$ a homomorphism, $\pi'(s)=(\pi(s)^{\mathsf T})^{-1}$, $A_0,A_1$ matrices of size $d\times l$, and $Z(s)=A_1^{\mathsf T}\pi(s)A_0$. Let $\Theta$ be of positive type and $Y\ge0$ with $\Theta(\{s:\pi(s)A_0v=A_0v\})\le Y$ and $\Theta(\{s:\pi'(s)A_1v=A_1v\})\le Y$ for all $v\ne0$ in $\mathsf k^l$. Then
\[
 q\,\Theta(\{s:\det Z(s)=0\})\le2\Theta(\mathcal G)+q^{l+d/2}Y .
\]
\end{lemma}

\begin{proof}
Fix a non-trivial character $\psi$ of $(\mathsf k,+)$. If $x,z\in\mathsf k^d$ have $\Theta(\{s:\pi'(s)x=x\})\le Y$ and $\Theta(\{s:\pi(s)z=z\})\le Y$, then
\begin{equation}\label{ch5:eq-charsum}
 \Real\sum_{s}\psi(x^{\mathsf T}\pi(s)z)\Theta(s)\le q^{d/2}Y .
\end{equation}
In $\ell^2(\mathsf k^d)$ let $\mathsf e_w$ be the indicator of $w$ and $\mathsf c_w=q^{-d/2}\psi(-w^{\mathsf T}\cdot)$; both families are orthonormal and $\langle\mathsf c_w,\mathsf e_{w'}\rangle=q^{-d/2}\psi(w^{\mathsf T}w')$. Put $X_1=\sum_a\mathsf c_{\pi'(a)x}\otimes u(a)$ and $X_0=\sum_b\mathsf e_{\pi(b)z}\otimes u(b)$. As $(\pi'(a)x)^{\mathsf T}\pi(b)z=x^{\mathsf T}\pi(a^{-1}b)z$, we get $\langle X_1,X_0\rangle=|\mathcal G|q^{-d/2}\sum_s\psi(x^{\mathsf T}\pi(s)z)\Theta(s)$, while $\|X_0\|^2=|\mathcal G|\,\Theta(\{s:\pi(s)z=z\})\le|\mathcal G|Y$ and likewise $\|X_1\|^2\le|\mathcal G|Y$. Cauchy--Schwarz gives \eqref{ch5:eq-charsum}.

The number $\mathsf K(s)$ of $y\in\mathsf k^l$ with $y^{\mathsf T}Z(s)=0$ is $\ge1$, and $\ge q$ if $\det Z(s)=0$. By orthogonality of characters,
\[
 q\,\Theta(\{\det Z=0\})\le\sum_s\mathsf K(s)\Theta(s)
 =q^{-l}\sum_{y,v\in\mathsf k^l}\Real\sum_s\psi(y^{\mathsf T}Z(s)v)\Theta(s).
\]
The $2q^l-1$ pairs with $y=0$ or $v=0$ contribute $\Theta(\mathcal G)$ each. For the others $y^{\mathsf T}Z(s)v=(A_1y)^{\mathsf T}\pi(s)(A_0v)$, and \eqref{ch5:eq-charsum} applies to $x=A_1y$, $z=A_0v$.
\end{proof}

The function $\beta(s)=\|P^*\rho(s)P\|_\HS^2$ is of positive type: for $u(a)=\rho(a)PP^*\rho(a)^{-1}$, cyclicity of the trace gives $\langle u(a),u(b)\rangle_\HS=\beta(a^{-1}b)$, so $\beta(s)\le\beta(1)$.

\begin{theorem}[Second moment from fixers]\label{ch5:thm-fixers}
Let $\beta$ be of positive type on $\mathcal G$ and $\mathcal W$ a finite set; for $w\in\mathcal W$ let $\mathsf k_w$ have $q_w$ elements, $\pi_w\colon\mathcal G\to\GL_d(\mathsf k_w)$ be a homomorphism and $E_{0,w},E_{1,w}$ matrices of size $d\times h$. Let $Z_{w,l}(s)$ be the leading $l\times l$ block of $E_{1,w}^{\mathsf T}\pi_w(s)E_{0,w}$. Put $\mathcal D_w=\{0,1\}\times(\mathsf k_w^h\setminus0)$, let $\mathcal F_w(0,c)$ and $\mathcal F_w(1,c)$ be the stabilisers of $E_{0,w}c$ under $\pi_w$ and of $E_{1,w}c$ under $\pi'_w$, and for $A\subset\mathcal W$ and $\mathbf v\in\prod_w\mathcal D_w$ put $\Fix(A,\mathbf v)=\bigcap_{w\in A}\mathcal F_w(\mathbf v_w)$. Let $\Op\subset\mathcal G$ satisfy
\textup{(NO)} every $s\notin\Op$ has, at every $w$, some $l\le h$ with $\det Z_{w,l}(s)=0$.
Let $\lambda>0$, $\mu\ge0$, $0\le\eta\le1/10$ with $h(2/q_w+q_w^{h+d/2-1}/\lambda)\le\eta$ for all $w$, and assume, for all $\mathbf v$ and all $A\ne\mathcal W$,
\[
 \textup{(H$_{\rm all}$)}\ \ \beta(\Fix(\mathcal W,\mathbf v))\le\lambda^{-|\mathcal W|}\mu,\qquad
 \textup{(H$_{\rm op}$)}\ \ \beta(\Fix(A,\mathbf v)\cap\Op)\le(1+4\eta)\lambda^{-|A|}\mu.
\]
Then $\beta(\mathcal G)\le(1+6\eta)\mu$.
\end{theorem}

\begin{proof}
Choose $(A,\mathbf v)$ maximising $\lambda^{|A|}\beta(\Fix(A,\mathbf v))$; $\Gamma=\Fix(A,\mathbf v)$ is a subgroup. Maximality gives $\beta(\mathcal G)\le\lambda^{|A|}\beta(\Gamma)$, so it suffices to show $\beta(\Gamma)\le(1+6\eta)\lambda^{-|A|}\mu$. If $A=\mathcal W$ this is (H$_{\rm all}$). Otherwise take $w\notin A$. For $\mathsf d\in\mathcal D_w$ the set $\Gamma\cap\mathcal F_w(\mathsf d)$ is the fixer of $A\cup\{w\}$ with $\mathbf v$ changed at $w$, so maximality gives $\beta(\Gamma\cap\mathcal F_w(\mathsf d))\le\beta(\Gamma)/\lambda$. For $l\le h$ apply Lemma~\ref{ch5:lem-det} to $\Gamma$, $\beta|_\Gamma$, $\pi_w|_\Gamma$ and the first $l$ columns of $E_{0,w},E_{1,w}$, with $Y=\beta(\Gamma)/\lambda$ (extending vectors of $\mathsf k_w^l$ by zeros):
\[
 \beta(\{s\in\Gamma:\det Z_{w,l}(s)=0\})\le\Bigl(\frac2{q_w}+\frac{q_w^{h+d/2-1}}\lambda\Bigr)\beta(\Gamma).
\]
Summing over $l$ and using (NO), $\beta(\Gamma\setminus\Op)\le\eta\beta(\Gamma)$. With (H$_{\rm op}$), $\beta(\Gamma)\le(1+4\eta)\lambda^{-|A|}\mu+\eta\beta(\Gamma)$, and $(1+4\eta)/(1-\eta)\le1+6\eta$ for $\eta\le1/10$.
\end{proof}

In the application $\beta(s)=\|P^*\rho(s)P\|_\HS^2$, $\lambda=b^{6k}$, $\eta=b^{-4}$ and $\mu=D_{\rm main}$; (H$_{\rm all}$) is proved in \S5.3 and (H$_{\rm op}$) in \S5.5. If moreover $D_T\le|\mathcal G|d_{\rm Fr}\,\mathrm{mass}$ and $\mu=D_S^2/(d_{\rm Fr}\,\mathrm{mass})$, then $D_T\beta(\mathcal G)\le|\mathcal G|(1+6\eta)D_S^2$, giving (SM) with $e_3=6\eta$.

\subsection{Equal multiplicities}\label{ch5:ssec-em}

Let $E/F$ be CM, $Y,W$ Hermitian of dimension $r$ over $E$ with $W$ totally definite, $G=\Un(Y)$, $G'=\Un(W)$, isometric at all finite places. Let $K\trianglelefteq K_0$ be levels, equal outside a finite set $S$ of split places, with $K_{0,v}=\GL_r(\cO_v)$ and $K_v$ its principal congruence subgroup for $v\in S$; put $\mathcal G=K_0/K$, and transport the levels to $G'$. Let $\mathcal A\subset\C[\mathcal G]$ be spanned by the tensors having at some $v\in S$ the central idempotent $e_\sigma$ of a cuspidal $\sigma$ of $\GL_r(\mathsf k_v)$.

\begin{theorem}[Equal multiplicities]\label{ch5:thm-em}
At each real place $\tau$ let $\pi_\tau$ be a discrete series of $G(F_\tau)$ whose Harish-Chandra parameter $\lambda_\tau$ has $|\lambda_{\tau,i}-\lambda_{\tau,j}|\ge r$ for entries of opposite signature, and $\mathrm{Fr}_\tau$ the representation of $\Un(r)$ of highest weight $\lambda_\tau-\rho_\tau$. Let $V$ be the dual of $\bigotimes_\tau\mathrm{Fr}_\tau$, of dimension $d_{\rm Fr}$, $M(X,V)$ the space of $G'(F)$-equivariant $f\colon X=G'(\mathbb A_{F,f})/K'\to V$, and $T_Y$ the multiplicity space of $\bigotimes_\tau\pi_\tau$ at level $K$; $\mathcal G$ acts on both. For orthogonal idempotents $e_c\in\mathcal A$ with sum $e_0$,
\[
 \operatorname{rank}_{T_Y}e_c\le\operatorname{rank}_{M(X,V)}e_c,\qquad \dim e_0T_Y\le\dim M(X,V).
\]
If $G'(F)\cap xK'x^{-1}=1$ for all $x$, then $\dim M(X,V)=|\mathcal G|d_{\rm Fr}\,\mathrm{mass}(X_0)$, with $X_0=G'(\mathbb A_{F,f})/K'_0$ and $\mathrm{mass}(X_0)=\sum_{G'(F)x}1/|G'(F)_x|$.
\end{theorem}

\begin{proof}[Sketch]
A cuspidal type kills constant terms, so $e_cT_Y$ holds cusp forms. Apply \cite[Props.~1.6.1, 1.6.2, 1.10.5]{HL04} to both inner forms with one common stable transfer, using \cite[Thm.~0.1]{Mul89} for trace class. At the split place the test is a truncated coefficient of the depth-zero supercuspidal induced from $\sigma$ (Carayol 1984; Bushnell--Kutzko 1993\cite{Car84,BK93}). At a real place the Euler--Poincar\'e function of $\pi_\tau$ \cite{Ren14} has stable orbital integrals equal, up to $(-1)^{p_\tau q_\tau}$, to the character of $\mathrm{Fr}_\tau$, the gap identifying $\pi_\tau$ by its Dirac index (Huang--Pand\v{z}i\'c 2002\cite{HP02}; \cite{SR99,HC66b}). As the rank of an idempotent is its trace, $\tr_{T_Y}e_c=\pm\tr_{M(X,V)}e_c$ compares the ranks. On the definite side there are finitely many classes \cite[Thm.~5.1]{Borel63}, and Schur orthogonality on the compact real group identifies the $\mathrm{Fr}$-isotypic $K'$-invariant spectrum with $d_{\rm Fr}$ copies of $M(X,V)$. At free level each class $x$ of $X_0$ carries $|\mathcal G|/|G'(F)_x|$ free orbits.
\end{proof}

\begin{proposition}[Common Hecke determinants]\label{ch5:prop-hecke}
Let $G'$ be an inner form with the same real infinitesimal characters and the real comparison hypotheses above. Fix finite-place isometries identifying integral models almost everywhere, matching group and centraliser measures and transporting the levels. For an orthogonal idempotent $e\in\mathcal A$ and a $K^S$-bi-invariant $b\in L^1(G(\mathbb A_{F,f}^S))$, transport $b$ to $b'$ by the resulting restricted-product isomorphism. The operators $T,T'$ of $b,b'$ on the $e$-parts of the two multiplicity spaces act on spaces of equal dimension, $\tr T^k=\tr T'^k$ for all $k$, and $\det T=\det T'$.
\end{proposition}

\begin{proof}[Sketch]
Comparison with the matched kernels $b^{*k},(b')^{*k}$ off $S$ gives $\tr T^k=\pm\tr T'^k$ for compactly supported $b$; the sign $-1$ forces both spaces to vanish. Approximate in $L^1$, as $\|T\|\le\|b\|_1$, and apply Newton's identities.
\end{proof}

\begin{proposition}[Supercuspidal components]\label{ch5:prop-sc}
An irreducible admissible representation $X$ of $\GL_r(F_v)$ containing a cuspidal $\sigma$ of $\GL_r(\mathsf k_v)$, inflated to $\GL_r(\cO_v)$, is isomorphic to $\cInd_{F_v^\times\GL_r(\cO_v)}^{\GL_r(F_v)}\Lambda$, $\Lambda(zk)=\omega_X(z)\sigma(\bar k)$, a supercuspidal whose $\sigma$-isotypic part is $\sigma$. Hence if $e=ee_\sigma$ with $e_\sigma$ at $v_1\in S$ and $\pi\cong\pi_{v_1}\otimes\pi^{v_1}$ has $\pi(e)\pi^K\ne0$, then $\pi_{v_1}$ is this depth-zero supercuspidal.
\end{proposition}

\begin{proof}[Sketch]
The centre acts on $X^{K_1}$ by a character $\omega_X$, unitary after a twist by $|\det|^s$; then the induced representation is irreducible and supercuspidal, with $\sigma$ of multiplicity one (Carayol; Bushnell--Kutzko). The Frobenius map $f\mapsto\sum_gX(g)^{-1}j(f(g))$ from an embedding $j\colon\sigma\to X$ is non-zero and equivariant between irreducibles, hence an isomorphism. Globally $e_\sigma$ acts on $\pi^K=\pi_{v_1}^{K_{v_1}}\otimes(\pi^{v_1})^{K^{v_1}}$ as the $\sigma$-isotypic projection of the first factor.
\end{proof}

\section{Real places: the stationary Bessel period, packets and Schur weights}\label{ch5:sec-real}

\providecommand{\HS}{\mathrm{HS}}
\providecommand{\tr}{\operatorname{tr}}
\providecommand{\Sym}{\operatorname{Sym}}
\providecommand{\vol}{\operatorname{vol}}
\providecommand{\Disc}{\operatorname{Disc}}
\providecommand{\sep}{\mathfrak s}
\providecommand{\citeneeded}[1]{}

The real factor of the seed of $P$ is a \emph{Bessel packet}, built from a quantitative Bessel period (Theorem~\ref{ch5:thm-period}): at a stationary frame the phases of the two coefficients cancel the Bessel character, so the period is comparable with the volume of a small ball.

\emph{Conventions.} Fix a real place and suppress it. After rescaling by the $s_{v,a}$, $V$ has the basis $e_1,\dots,e_\rho,x_1,\dots,x_k,z,e_1^*,\dots,e_\rho^*$ with $h(e_a,e_b^*)=[a=b]$, $(x_i)$ orthonormal and $h(z,z)=-1$. Thus $G=\Un(V)\cong\Un(k+\rho,\rho+1)$; $\|\cdot\|$ is the operator norm in this basis. Put $f_a=e_a$ $(a\le\rho)$, $f_n=z$, $A=\operatorname{span}(e_a)$, and write $s=uh_s$ for $s\in S=UH$. The sum $\sigma(s)$ over $a\le\rho$ of the coefficients of $e_a$ in $(s-1)e_{a+1}$ is additive on $S$, and $\chi(s)=e^{\sigma(s)-\overline{\sigma(s)}}$ is the Bessel character. For an integer $a\ge0$ let $\tau_a(s)=\chi(s)\Sym^a(h_s)$ on $\Sym^a(X_0)$, $v_a=x_k^{\otimes a}$, and $\ell(y)=\inf_{s\in S}(\|sy\|+1)$.

\emph{Haar measures.} Let $d\gamma$ be the invariant density equal at $1$ to Lebesgue measure on the real entries of $JX$, and $v_m=\prod_{j\le m}2\pi^j/(j-1)!$. For $d\gamma/v_r$ a discrete series with decreasing coordinates $\lambda^\downarrow$ has formal degree $d_c(\pi)=\prod_{i<j}(\lambda^\downarrow_i-\lambda^\downarrow_j)/(j-i)$ \cite{HC66b}. We use the \emph{frame normalisation} $dg$: the coarea measure $\eta$ on frames of Gram matrix $\diag(0,\dots,0,-1)$ times Lebesgue measure in the unipotent coordinates of the frame stabiliser $F$ and probability measure on $\Un(k)$; its formal degree is $d=2^nv_kd_c(\pi)/v_r$. Also $dg$ is a multiple of $dh*\theta_\rho*\eta_{\rho-1}*\dots*\eta_0*\theta_0$, with $\eta_a=du\,dt$ on the Heisenberg floor $N_a$ and $\theta_a$ a lift of twice the coarea measure of $h(y,y)$ on $\{h(y,y)=h(f_a,f_a)\}\subset V_a$; a section measure from the $\theta_a$ represents $d\dot y$, and the top-floor polar coarea gives the positive Gram form of \S5.4. Put $ds=du\times$ probability measure on $H$.

\subsection{The lowest-type coefficient}

Let $V_{\rm sig}$ have basis $f'_1,\dots,f'_r$, the first $k-1$ positive, the other $2n$ of alternating signs starting with $+$; $K$ is its maximal compact subgroup. Let $\pi$ be a discrete series with distinct coordinates $\lambda_i\in(r-1)/2+\Z$, roots ordered by decreasing $\lambda$, $\delta_G,\delta_c$ the half sums of positive and positive compact roots, $\xi=\lambda+\delta_G$, $\lambda_c=\xi-2\delta_c$ the lowest $K$-type, $e$ a unit highest-weight vector in it, $c(g)=\langle e,\pi(g)e\rangle$ and $D_c=\diag(\lambda_c)$. For integral $w$ and invertible $A$ put $m_w(A)=\prod_{t\in\Z}\Delta_{\{i:w_i\ge t\}}(A)\det(A)^{-[t\le0]}$, $\Delta_I$ the principal minor on $I$. Sun's formula \cite{Sun06} gives, for $g$ with positive definite Hermitian part,
\begin{equation}\label{ch5:eq-polar}
 c(g)=a_c^{-1}\int_K\frac{|m_{\lambda_c}(k)|^2}{m_{-\xi}(k^*gk)}\,dk,\qquad a_c=\int_K|m_{\lambda_c}|^2>0,
\end{equation}
and replacing $g$ by $b_-gb_+$, with $b_-$, $b_+$ block diagonal and lower, upper triangular, multiplies the right side by $\prod_i((b_-)_{ii}(b_+)_{ii})^{\lambda_{c,i}}$.

\begin{proposition}[Near the identity {\cite[Appendix~A]{Liu26}}]\label{ch5:prop-gauss}
Let $2000\le\beta$, $r\le\beta$, $|\xi_i|,|\lambda_{c,i}|\le\beta$, $\eta=(200\beta^5)^{-1}$ and $\Theta\ge r^2\log\beta$. If $\|g-1\|\le\eta$ then $|c(g)|\ge3/4$. If $g=\exp Z$ with $Z$ in the Lie algebra and $\Theta\|Z\|_F\le10^{-12}$, then with $q=\frac14\sum_{i,j}|\xi_i-\xi_j||Z_{ij}|^2$,
\[
 \bigl|c(g)e^{-\tr(D_cZ)}-e^{-q}\bigr|\le e^{-q}/10+e^{-100\Theta}.
\]
\end{proposition}

\begin{remark}\label{ch5:rem-riccati}
The mechanism: if $\|Z\|_F=\delta\le1/100$ and $M=e^{-L_Z}e^Ze^{-U_Z}$ with $U_Z,L_Z$ the strictly triangular parts of $Z$ in the sign blocks, the minor of $k^*Mk$ $(k\in K)$ on a terminal segment with projection $P$ is $e^{\tr(PZ)+x^2/4+R}$, $x=\|[P,Z]\|_F$, $|R|\le1000\delta(x^2+\|kPk^*-P\|_F^2)$; insert this in \eqref{ch5:eq-polar}.
\end{remark}

\begin{proposition}[Decay]\label{ch5:prop-decay}
On $\Un(p,q)$ let $\pi$ be as above with $|\lambda_i-\lambda_j|\ge\sep$ for an integer $\sep\ge p+q$ whenever $i,j$ have opposite signs. For $g=kz$ ($k\in K$, $z>0$) let $a_z$ be the block-diagonal part of $z$, and $E(g)$ the entries of $g$ between opposite signs. Then
\[
 |c(g)|\le(\det a_z)^{-\sep/2}\le\min\bigl((2/\|g\|)^{\sep},(1+\tfrac12\|E(g)\|_F^2)^{-\sep/2}\bigr),
\]
and $\int|c(g)|(1+\|g\|+\|g^{-1}\|)^{A'}dg<\infty$ if $\sep>A'+2(p+q-1)\min(p,q)$.
\end{proposition}

\begin{proof}[Sketch]
In Sun's formula for $c(kz)$ the integrand is $1/m_{-\xi}(lzl^*)$, $l\in K$. Shifting $\xi$ by $\sep$ adds at each threshold indices of one sign only, so $\Delta_{I\cup D}\le\Delta_I\Delta_D$ and Jacobi's $\Delta_I(z^{-1})=\Delta_{I^c}(z)$ give $(\det a_z)^{\sep}\le m_{-\xi}(lzl^*)^2$. In Cartan coordinates $\det a_z=\prod\cosh^2t_i$, and the Haar density is $O(e^{2(p+q-1)\sum t_i})$.
\end{proof}

\subsection{The stationary Bessel period}

\begin{theorem}[Stationary Bessel period]\label{ch5:thm-period}
Let $b\ge\max(2000,3\sqrt{2n})$ and $a\ge0$. Suppose $\lambda_c$ vanishes on $f'_1,\dots,f'_{k-1}$ and its other entries $\mu_0>\dots>\mu_{2\rho+1}$ have gaps at least $1$ and lie in $[-3B,-B]$, where $3B+a\le b^2$. Put $\beta=b^3$, $\Theta=(r^2+k^2)\log\beta$, assume $r,k,|\xi_i|,|\lambda_{c,i}|\le\beta$, and that opposite-sign differences of $\lambda$ are at least an integer $\sep\ge\max(r,10^{30}\Theta^3)$. Then there is an isometry $g_\star\colon V_{\rm sig}\to V$ with $\ell(g_\star)\le b^{5n}$ such that, with $g_s=g_\star^{-1}sg_\star$, the integral converges absolutely and
\[
 \vol_{ds}\{s\in S:\|g_s-1\|\le1\}\le b^{301r^2}\Bigl|\int_Sc(g_s)\langle v_a,\tau_a(s)^{-1}v_a\rangle\,ds\Bigr| .
\]
\end{theorem}

\begin{proof}
\emph{Step 1: the frame.} Put $\Pi(t)=\prod_j(t-\mu_j)$, $\varpi(t)=t-a$, and let $[F]$ be the vector of the alternating block with coordinates $F(\mu_j)|\Pi'\varpi(\mu_j)|^{-1/2}$. By the signs of $\Pi'(\mu_j)$ and $\varpi(\mu_j)<0$, $h([F],[F'])=-\sum_jFF'/\Pi'\varpi(\mu_j)$, and by Lagrange interpolation $\sum_jR(\mu_j)/\Pi'(\mu_j)$ is the coefficient of $t^{2n-1}$ in $R$ when $\deg R<2n$. Hence $w_j=[t^j\varpi]=D_c^jw_0$ satisfy $h(w_i,w_j)=-[i+j=2\rho]$ $(i+j\le2\rho)$, while partial fractions for $1/\Pi(a)$ make $w_+=\Pi(a)^{1/2}[1]$ a positive unit vector perpendicular to every $w_j$, with $D_cw_+=aw_++\Pi(a)^{1/2}w_0$. Let $g_\star$ send $f'_i\mapsto x_i$ $(i<k)$, $w_+\mapsto x_k$, $w_{j-1}\mapsto e_j$ $(j\le n$, $e_n=z)$, and isotropic duals of $w_0,\dots,w_{\rho-1}$ to the $e_j^*$. Then $T=g_\star D_cg_\star^{-1}$ is self-adjoint, $Te_j=e_{j+1}$, and $(T-D')X_0\subset A$, $D'=a\,x_kx_k^*$. The diagonal blocks of $s$ give $\tr(g_s-1)=\tr(h_s-1)$. The diagonal entries of $T(s-1)$ sum to $\sigma(s)$ on the frame, to $\overline{\sigma(s^{-1})}=-\overline{\sigma(s)}$ on the $e_j^*$ (self-adjointness), and to $\tr(D'(h_s-1))$ on $X_0$. Hence
\begin{equation}\label{ch5:eq-traces}
 \tr(D_c(g_s-1))-\tr(D'(h_s-1))=\sigma(s)-\overline{\sigma(s)} .
\end{equation}
Along $(g_s^q,h_s^q)$ the left side is linear in $q$, so \eqref{ch5:eq-traces} holds with $\log g_s,\log h_s$ when $\|g_s-1\|,\|h_s-1\|<1$. The coordinates of $w_j$ are $\le b^{4n}$, pairing with $w_{2\rho-j}$ puts the distance from $w_j$ to $\operatorname{span}(w_{<j})$ in $[c_0^{-1},c_0]$, $c_0=\sqrt{2n}\,b^{4n}$, and Gram--Schmidt is effected in $U$; so $\ell(g_\star)\le3c_0\le b^{5n}$.

\emph{Step 2: the compact block.} The integrand is $\zeta(s)=c(g_s)\chi(s)^{-1}\langle x_k,h_s^{-1}x_k\rangle^a$; $|\zeta|\le|c(g_s)|$. For $l$ unitary on $\operatorname{span}(f'_i)_{i<k}$, $m_l=g_\star lg_\star^{-1}\in H$ fixes $x_k$ and the frame, and $g_{m_ls}=lg_s$. The coefficient of $e$ at $l$ is $m_{\lambda_c}(l)=1$, as every threshold set contains all or none of $f'_1,\dots,f'_{k-1}$; so $l$ fixes $e$ and $\zeta(m_ls)=\zeta(s)$. Let $\delta_0=\|E(g_s)\|_F\le1/6$. From $g_sJg_s^*=J$, $\sum_j|(g_s-1)_{ij}|^2=2\sum_j|E(g_s)_{ij}|^2-2\Real(g_s-1)_{ii}$. Weighting by $-(D_c)_{ii}\in[0,3B]$ ($\ge B$ on the alternating block) and using $\Real\tr(D'(h_s-1))\le0$ and \eqref{ch5:eq-traces}, the alternating rows (and columns) of $g_s-1$ have squared norm at most $6\delta_0^2$. With $l^{-1}$ the unitary polar factor of the first block of $g_s$, the unweighted identity and the first trace identity give $\|lg_s-1\|_F^2\le13\delta_0^2$ and $\|m_lh_s-1\|_F^2\le11\delta_0^2$.

\emph{Step 3: two local estimates.} Put $\eta=(200\beta^5)^{-1}$, $\vartheta=10^{-13}/\Theta$, $\epsilon=e^{-100\Theta}$. If $\|g_s-1\|,\|h_s-1\|\le\eta$, Proposition~\ref{ch5:prop-gauss} gives $|c(g_s)|\ge3/4$, and $|\langle x_k,h_s^{-1}x_k\rangle^a-1|\le a\eta<1/4$; so $|\zeta(s)|>1/4$. If $\|E(g_s)\|_F\le\vartheta$, replace $s$ by $m_ls$ (Step~2), and put $Z=\log g_s$, $iH'=\log h_s$; then $\Theta\|Z\|_F\le10^{-12}$ and $\Theta\|H'\|\le10^{-4}$. Centring the spectral measure of $H'$ at $x_k$, Taylor's bound gives $e^{iam}\langle x_k,e^{-iH'}x_k\rangle^a=e^{-t/2+R}$, $|R|\le\|H'\|t$, with $m=\langle x_k,H'x_k\rangle$, $t=a\|(H'-m)x_k\|^2$ and $e^{iam}=e^{\tr(D'iH')}$. So $w_1=c(g_s)e^{-\tr(D_cZ)}$ and $w_2=\langle x_k,h_s^{-1}x_k\rangle^ae^{\tr(D'iH')}$ satisfy $|w_i-p_i|\le p_i/10+\epsilon$ for some $p_i\in[0,1]$ (Proposition~\ref{ch5:prop-gauss}), and by the logarithmic form of \eqref{ch5:eq-traces} the two phases cancel $\chi$: $\zeta=w_1w_2$. Then $|w_1w_2-p_1p_2|\le\frac{21}{100}p_1p_2+3\epsilon$ and
\[
 |\zeta(s)|-2\Real\zeta(s)\le-p_1p_2+3|\zeta-p_1p_2|\le9\epsilon .
\]
If $\|E(g_s)\|_F>\vartheta$, Proposition~\ref{ch5:prop-decay} gives $|\zeta|\le e^{-\sep\vartheta^2/8}\le e^{-1250\Theta}$. So $|\zeta|\le2\Real\zeta+12\epsilon$ on $S$.

\emph{Step 4: packing.} The pairs $(g_s,h_s)$ form a closed subgroup of $\Un(V_{\rm sig})\times\Un(X_0)$ of dimension $\le2D$, $D=r^2+k^2$, with Haar measure the image of $ds$. Let $\mu_0$ be the volume of $K_0=\{\|g_s-1\|,\|h_s-1\|\le\eta\}$ and $S(R)=\{\|g_s\|\le R\}$. Covering by translates of $K_0$ gives $\vol S(R)\le\mu_0(1+400\beta^5R^2)^{2D}$. As $|\zeta|\le(2/\|g_s\|)^{\sep}$, $\zeta$ is integrable and $\int_{S\setminus S(4)}|\zeta|\le\mu_0/32$; also $12\epsilon\vol S(4)\le\mu_0/32$. Therefore
\[
 \tfrac14\mu_0\le\int_{S(4)}|\zeta|\le2\Bigl|\int_S\zeta\Bigr|+\tfrac18\mu_0,
\]
so $\mu_0\le16|\int\zeta|$, and $\vol\{\|g_s-1\|\le1\}\le\vol S(2)\le\beta^{12D}\mu_0\le\beta^{14D}|\int\zeta|$. As $k<r$, $\beta^{14D}\le b^{84r^2}$.
\end{proof}

\subsection{The real packet}

\begin{theorem}[Bessel packet]\label{ch5:thm-packet}
Keep the hypotheses of Theorem~\ref{ch5:thm-period}, and let $b\ge\sqrt k$, $\sep\ge9r^2+3r^3f$, $d_B=\dim\Sym^a(\C^k)$, $L_y=\max(1,\ell(y)/b^{6n})$. There is a smooth $\mathcal B\colon G\to\Sym^a(X_0)$, $\mathcal B(sy)=\tau_a(s)\mathcal B(y)$, with coordinates orthonormal in $L^2(U\backslash G)$ and fixed by $f\mapsto d\int\overline{c(g)}f(\cdot g)\,dg$. Moreover $d_B\le b^{2k}$; there are $C_w>0$ and a left $S$-invariant Borel $0\le w\le C_w$ with
\[
 L_y^{3r^3f}\|\mathcal B(y)\|\le w(y),\qquad C_w\int_{U\backslash G}w\le b^{400r^2}d_B,\qquad 16^{9r^2}d\int_G(2/\|g\|)^{9r^2}dg\le b^{99r^2};
\]
and for words $D_l$ of $l\le2n^2$ right derivatives in a Hilbert--Schmidt orthonormal basis adapted to Hermitian and skew-Hermitian parts, and bounded compactly supported $\varphi$,
\[
 \int_{U\backslash G}\Bigl\|\int_G\varphi(g)(D_l\mathcal B)(yg)\,dg\Bigr\|^2d\dot y\le\frac{d_B}{d}\,b^{74nl}\int_G|\varphi|^2 .
\]
\end{theorem}

\begin{proof}[Sketch]
Put $W(y)=\int_Sc(g_\star^{-1}sy)\tau_a(s)^{-1}v_a\,ds$; it is equivariant, and reproducing by $d\int\overline{c(g)}c(ag)\,dg=c(a)$. Unfolding gives $\|W\|_{L^2(U\backslash G)}^2=d^{-1}\langle v_a,W(g_\star)\rangle$, $d^{-1}$ times the period of Theorem~\ref{ch5:thm-period}. For $\mathcal B=\sqrt{d_B}\,W/\|W\|_2$ the coordinate Gram operator commutes with the irreducible $\Sym^a(h)$, so is $1$. As $|c|\ge3/4$ on the $\eta$-ball, covering gives $d\vol\{\|g\|\le R\}\le2b^{32r^2}R^{4r^2}$. The envelope is a multiple of $\int_S(2/\|g_\star^{-1}sy\|)^{9r^2}ds$, since $\ell(y)\le\ell(g_\star)\|g_\star^{-1}sy\|$. Compact generators have norm $\le rb^2$ on the lowest $K$-type, the signed Casimir acts by $\sum_i(\lambda_i^2-\delta_{G,i}^2)$, at most $b^{10}$; Lemma~\ref{ch3:lem-coefficient-line} then costs $b^{74n}$ per derivative.
\end{proof}

\begin{remark}\label{ch5:rem-parameters}
Chapter~3's parameters qualify: with $\Delta=2r^8$, let $\lambda_i=k/2-1-i$ $(i<k-1)$ and $\lambda_{k-1+j}=-K_v-(j+1)\Delta$ $(j<m)$, where $(K_v,a_v)=(b,0)$ at a $b$-place and $(a/x_1,a)$ at an $a$-place. Then $\lambda_{c,k-1+j}=-K_v-(j+1)\Delta+(-1)^jk/2$, $B=K_v-k/2$, and $\sep=\Delta$ meets all bounds above for $x\ge x_0(q_0,d,\epsilon)$.
\end{remark}

\subsection{Frame geometry and Schur weights}

Put $Z_\gamma=F_0^*J\gamma F_0$ and $\Disc(Z)=|\det Z|^2-|\det Z_{[\rho]}|^2$, the real form of $\operatorname{tdisc}$. For a frame $Y$, $Z=F_0^*JY$, the columns of $YZ^{-1}$ have fixed opposite rows and last middle coordinate, the last positive column lies on a sphere of squared radius $1-|(Z^{-1})_{nn}|^2$, and the Gram equations remove the Hermitian part of the isotropic rows. Hence $\eta$ has density $c_G\Disc(Z)^{k-1}$ in $Z$, $c_G=2^{-n}\cdot2\pi^k/(k-1)!$.

In \S5.3 a block over a small double coset is bounded by Schur's test, $(\int f_1f_2)^2\le\int f_1^2W\int f_2^2W^{-1}$, inversion of terms interchanging a weight and its reciprocal. For a term of rank $j$ the weight is $\nu_P^{-(k+i)}$, $i=\min(j,\rho)$, where the \emph{volume ratio} $\nu_P(g)$ of a negative plane $P$ is the ratio of the absolute determinants of the pairings of the frame with a negative basis of $P$, transported by $g$ and not; it depends only on the frame modulo isotropic vectors shared with $gF_0$, and $P$ has a frame-triangular basis. The inequality $\det H\le2^m|\det T|$ for $H\ge0$, $T+T^*-H\ge0$ of Ostrowski and Taussky [Indag.\ Math.\ 13 (1951)] \cite{OT51} bounds $\nu_P$ below by Gram data of this basis, which is affine in the $X_0$-shift. Hua's integral [Harmonic Analysis in the Classical Domains, Ch.~II] \cite{Hua63},
\[
 \int_{\C^{i\times k}}\det\bigl(G_0+(S_0X+c_0)^*(S_0X+c_0)\bigr)^{-(k+i)}dX\le\Bigl(\frac{\pi^k}{k!}\Bigr)^i|\det S_0|^{-2k}(\det G_0)^{-k}
\]
($G_0>0$, $S_0$ invertible, and $\pi^k/k!\le1$ for $k\ge7$), gives an integrable majorant of $\nu_P^{-(k+i)}$ in the shift, whose product over $\Phi$ (with the scales $s_{v,a}$) is bounded through $|\mathrm{Nm}\,D_j|/N^{2(j-i)f}$. The rational shifts form a lattice with a fundamental parallelepiped of integral volume; unfolding, colouring an orbit into $I^k$ classes modulo a sublattice of index $I$, and Weil's formula for the closed subgroup $U$ [Folland, \emph{Abstract Harmonic Analysis}, Thm.~2.49] \cite{Fol95} give $\int pQF\le C\int pQ$ for a cutoff $p$ of the shifts, $Q$ left $U$-invariant, $F$ shift-invariant, $C$ its mean over shifts.

\begin{theorem}[Open-cell bound]\label{ch5:thm-opencell}
Let $R\ge8r$, and for $v\le t$ let $G_v$ be copies of $G$, $S_v=\langle F_v,U_v\rangle$, and $W_v$ smooth with $W_v(sy)=\tau_v(s)W_v(y)$, $\tau_v$ unitary, $M_v=\|W_v\|^2_{L^2(U_v\backslash G_v)}<\infty$, and the derivative bound of Theorem~\ref{ch5:thm-packet} with $M_v/e_v$, $R^2$ for $d_B/d$, $b^{74n}$. Let $d_v=\Disc(Z_{\gamma_v})>0$, $\|y_v^{-1}f_i\|,\|y_v^{-1}\gamma_vf_i\|\le R$ for some $y_v$, $X_v=R^{9n}/d_v$, and $\mathrm{Cut}_v$ left $S_v$-stable with $\inf_s\|sy\|\le R$ on it; $k_v(y)=W_v(\gamma_vy)W_v(y)^*$, $b_v=1_{\mathrm{Cut}_v}(\gamma_v\cdot)1_{\mathrm{Cut}_v}k_v$, $k,b$ their tensor products. If $|\varphi|\le1$ is $\prod F_v$-invariant and $\|y_v^{-1}f_i\|\le R$ whenever $\varphi(y)\ne0$, $y_v\in\mathrm{Cut}_v$, then
\[
 \Bigl\|\int_G\varphi b\Bigr\|_\HS\le\prod_{v=1}^t\Bigl(\frac{X_v^{100000n^4}M_v^2}{e_vc_G(d_v/2)^{k-1}}\Bigr)^{1/2}+\int_G|\varphi|\,\|k-b\|_\HS .
\]
\end{theorem}

\begin{proof}[Sketch]
At one place there are a compact $A_v$, random shifts $t_v(x)\in F_v$ and a measure $\nu_v$ on $A_v$ of mass $\le$ the $v$-th factor, with $\mathbb E_x\|\int\beta(z)k_v(t_v(x)z)dz\|^2\le\int|\beta|^2d\nu_v$; the density $c_G\Disc^{k-1}$ gives the denominator. An explicit section $Z\mapsto g_Z$ onto frames of mixed Gram $Z$ has $\|g_Z^{\pm1}\|\le P^{24}$, $\|dg_Z\|\le P^{30}$ when $\|Z\|,\|Z^{-1}\|,(1-|(Z^{-1})_{nn}|^2)^{-1/2}\le P$; on the cube of half-side $X_v^{-22n}$ about $Z_{\gamma_v}$, $\Disc\ge d_v/2$ with $P=X_v^{10n}$. A Sobolev trace over the cube gives control at fixed Gram matrix, and a compact tube in the frame fixer carries the shifts. Induction over places tensorises; pick a good shift and drop the cutoffs.
\end{proof}

\subsection{Two estimates for later chapters}

\begin{proposition}[Oscillator coefficients]\label{ch5:prop-osc}
Let $S'$, $T'$ be Hermitian of dimensions $n'<M/2$ and $M$, $S'$ of signature $(p,q)$, $\omega$ an oscillator action of $\Un(S')$ on $\operatorname{Hom}(S',T')$ covariant for $P\mapsto Pg^{-1}$, and $v$ a polynomial times the Gaussian. Then $m_v(g)=\langle v,\omega(g)v\rangle$ is integrable and $|m_v(g)|\le C_v\prod_{i\le\min(p,q)}(\cosh t_i)^{-M}$.
\end{proposition}

\begin{proof}[Sketch]
Moyal's identity $\int A_v\overline{A_w}=|\langle v,w\rangle|^2$, $A_u=\langle u,W(\cdot)u\rangle$, with $w=\omega(g)v$ and $A_v$ of Gaussian decay, gives $|m_v(g)|^2\ll\det_\R(1+L_g^*L_g)^{-1/2}=\prod(4\cosh^2t_i)^{-M}$, $L_g$ the phase-space action of $g^{-1}$. The Cartan density is $O(e^{2n'\sum t_i})$, and $M>2n'$.
\end{proof}

\begin{proposition}[Siegel's near-maximum]\label{ch5:prop-siegel}
Let $G'=\Un(\diag(1_p,-1_q))$ over $F$, and $u$ a unit vector of integrable coefficient $c'$ in an irreducible unitary $\pi'$ of $G'_\infty$, whose $K_\infty$-span $V'$ is finite-dimensional, analytic, killed by the $d\pi'(E^{(w)}_{ba})$ $(a\le p<b)$, and on which each $d\pi'(E^{(w)}_{11}-E^{(w)}_{p+1,p+1})$ has integer eigenvalues $\ge1$, the largest summing to $\kappa_{\rm top}$. Let $f$ be bounded, continuous, $G'(F)$-invariant, with $f(x)=d'\int f(xg)\overline{c'(g)}dg$, and right invariant under $\{k:k-1\in s_0\Mat_n(\widehat\cO_E)\}$, where $\bar s_0=-s_0$, $\Imag\Phi_w(s_0)>0$. Put $c_0=\max_w|\Phi_w(s_0)|$, $L'=\log(1+3\dim V'2^{\kappa_{\rm top}/2})$. Then $|f(x)|\le\frac13\sup|f|$ if the first minimum $\lambda(x)$ of $\{v:x_v^{-1}v\text{ integral}\}$ for $\max_w\|x_w^{-1}\Phi_w(v)\|$ is below $\min(1,(3.14159\ldots/(c_0L'))^{1/2})$.
\end{proposition}

\begin{proof}[Sketch]
A shortest $v$ is isotropic, as $v^*\diag(1_p,-1_q)v\in\cO_F$ has all conjugates below $1$. The transvections $T_s$ along $v$, $s\in\Z s_0$, are rational and in the level after conjugation by $x$, so $f(x\,\cdot)$ is periodic under a real root group, of period at most $c_0\lambda(x)^2/2$. Each torus-weight component becomes holomorphic and $1$-periodic on the upper half plane, with expansion starting in degree $\ge1$; its value at $i$ gives $|f(x)|\le\sup|f|\dim V'2^{\kappa_{\rm top}/2}/(e^{\pi/(c_0\lambda(x)^2)}-1)$.
\end{proof}

\section{The Poincar\'e map and the off-Bessel second moment}\label{ch5:sec-poincare}

\providecommand{\tdisc}{\operatorname{tdisc}}
\providecommand{\Disc}{\operatorname{Disc}}
\providecommand{\Nm}{\operatorname{Nm}}
\providecommand{\HS}{\mathrm{HS}}
\providecommand{\Lk}{\operatorname{Lk}}
\providecommand{\Fix}{\operatorname{Fix}}
\providecommand{\Op}{\mathrm{Op}}
\providecommand{\srs}{\operatorname{srs}}

This section computes the operators $P_s=P^*\rho(s)P$ and bounds all of their entries except the open-cell part, which is left to \S\S5.4--5.5. Unfolding writes each block of $P_s$ as a sum, over rational isometries, of archimedean amplitudes. The Bessel terms give exactly $r(s)$, and terms whose Bessel characters disagree cancel. The remaining terms are sorted by cell rank and by link. The central point is Theorem~\ref{ch5:thm-gain}: two terms over one block are congruent modulo $M$, and this forces their link lattices to have large discriminant.

\subsection{Unfolding}
To avoid a clash with the representation $\rho$, write $\varrho=m/2-1$ for the integer of the notation, so $n=\varrho+1$. Let $\widehat\Lambda$ be the self-dual finite-adelic lattice of Chapter~3, with an integral basis containing $e_a,e_a^*,z_N$. Let $K$ be its stabiliser, $K_M$ the kernel of reduction at the chosen primes above $p_0$ and $p_1$, and $\mathcal G=K/K_M$. Choose representatives $h_c$ of $\mathrm{Cl}=H(F)\backslash H_f/(H_f\cap K_M)$. The level is free, and we put $\Lambda_c=V\cap h_c\widehat\Lambda$; these are the unimodular class lattices. A \emph{term over} $(c,s,c')$ is a $g\in G(F)$ with $h_c^{-1}g_fh_{c'}\in K$ reducing to $s$, and $\mathcal T(c,s,c')$ is the set of these. Clearing denominators and using inverse adjointness at the split level primes gives
\begin{equation}\label{ch5:eq-congr}
 g\Lambda_{c'}=\Lambda_c,\qquad (g-g')\Lambda_{c'}\subset M\Lambda_c\qquad(g,g'\in\mathcal T(c,s,c')).
\end{equation}
Put $U_c=\{u\in U(F):h_c^{-1}u_fh_c\in K_M\}$ and let $U_c^0\subset U_c$ be the subgroup fixing the frame. All $U_c$ have the same covolume $V_U$. The class cutoffs $\beta_c=p_c\omega$ satisfy $\sum_{u\in U_c}\beta_c(u_\infty y)=1$. Here $\omega$ indicates that the rescaled Gram--Schmidt coefficients of $y^{-1}\mathrm{fr}$ lie in a fixed residue domain for $M\cO_E$ with coordinates bounded by $b^{26}$, and $p_c$ is a cutoff for $U_c^0$. Let $W=\bigotimes_\tau\mathcal B_\tau$ be the packet of Theorem~\ref{ch5:thm-packet}, and let $W^\circ$ be its cut version, with factors $q_\tau\mathcal B_\tau$ where $q_\tau=\max(0,\min(1,2-2\ell_\tau/b^{6n+2}))$. For $\mathcal T\subset G(F)$ put
\[
 A(\mathcal T;c,s,c')=\sum_{g\in\mathcal T\cap\mathcal T(c,s,c')}\int_{G_\infty}\beta_c(y)\beta_{c'}(g_\infty^{-1}y)\,W(y)W(g_\infty^{-1}y)^*\,dy,
\]
and let $A^\circ$ be the same sum with $W^\circ$. Finally, let $\chi(u)=\exp(2\pi i\operatorname{Tr}_{E/\Q}(\srs(u)/(M\delta_E)))$ be the Bessel character, where $\srs(u)$ is the sum of the $e_a$-coefficients of $(u-1)\mathrm{fr}_{a+1}$.

\begin{proposition}[Unfolding]\label{ch5:prop-unfold}
The series defining $P$ converge absolutely, and for all classes and $s\in\mathcal G$,
\begin{equation}\label{ch5:eq-unfold}
 (P_s)_{c,c'}=V_U^{-1}\,\overline{A(G(F);c,s,c')}.
\end{equation}
For $t\in R$ we have $\rho(t)P=Pr(t)$. Moreover $P_s-r(s)=V_U^{-1}\overline{A(\mathcal T_{\rm off};\cdot,s,\cdot)}$ blockwise, where $\mathcal T_{\rm off}=G(F)\setminus U(F)H(F)$ and $r$ is extended by zero off $R$.
\end{proposition}

\begin{proof}[Sketch]
Write the Petersson product $\langle\rho(s)P_b,P_a\rangle$ as an integral over $G$ by Weil's quotient formula, folding the series $P_a$. For $z=h_cm$ with $m\in K_M$, the finite condition $g_f^{-1}zk_s\in h_{c'}K_M$ reduces to $h_c^{-1}g_fh_{c'}\in k_sK_M$, which does not depend on $m$. The finite integral is therefore $\operatorname{vol}(K_M)$, and this cancels the normalisation. The conjugation comes from the first argument of the inner product. Absolute convergence follows from the decay of the packet together with a lattice count, as in the cut-error paragraph below. Right translation of the seed by a Bessel lift of $t\in R$ gives $\rho(t)P=Pr(t)$.

For the last claim, strong approximation in the unipotent radical and the class decomposition of $H_f$ place the Bessel terms over $t$ in a single double coset $U_cgU_{c'}$, with $gU_{c'}g^{-1}=U_c$. Unfolding the right cutoff leaves the Gram integral $\int\beta_cWW^*=V_U\cdot1$, and equivariance turns this into the matrix of $r(t)$. Over $s\notin R$ there are no Bessel terms at all.
\end{proof}

Each block is a union of double cosets $U_cgU_{c'}$. The contribution of one double coset is the integral of the kernel against a cutoff for $\Gamma_g=U_c\cap gU_{c'}g^{-1}$, and it does not depend on which cutoff is chosen. Suppose $vg=gv'$ with $v,v'\in U(F)$. Translating by $v$ multiplies the integral by $\chi(v)\overline{\chi(v')}$. Since $\Gamma_g$ and its conjugate are commensurable, the integral is also unchanged up to positive integral indices. So it vanishes unless the \emph{characters agree at $g$}: $\chi(v)=\chi(v')$ whenever $vg=gv'$. The same argument applies at a reduction $s$, so the whole block vanishes unless the finite characters agree at $s$.

\subsection{Cell ranks and links}
Let $Z_g=(h(\mathrm{fr}_a,g\,\mathrm{fr}_b))_{a,b\le n}$, with leading minors $D_j(g)$, where $D_0=1$. Throughout \S\S5.3--5.6 take $\mathcal W$ to be the chosen primes above $p_0$ and $\pi_w$ the split reduction. Let $E_{0,w}$ contain the reduced isotropic frame columns and $E_{1,w}$ their Hermitian functionals as columns in the opposite component. Then $E_{1,w}^{\mathsf T}\pi_w(s)E_{0,w}$ is the reduced mixed Gram matrix on the first $\varrho$ vectors. Define $\Op$ by nonvanishing of all its leading minors at some one $w\in\mathcal W$. The two fixer actions are $\pi_w$ and $\pi_w^{-\mathsf T}$, as in Theorem~\ref{ch5:thm-fixers}. Put $\tdisc(g)=|D_n|^2-N^2|D_\varrho|^2$, $F_a=\operatorname{span}(\mathrm{fr}_1,\dots,\mathrm{fr}_a)$ and $A=F_\varrho$. A \emph{shared relation at $a$ with pair $(\mu,\mu')$} is an identity $\sum_{b\le a}x_b\mathrm{fr}_b=\sum_{b\le a}y_b\,g\,\mathrm{fr}_b$ with $x_a=\mu$ and $y_a=\mu'$.

\begin{lemma}[Climbing]\label{ch5:lem-climb}
Let the characters agree at $g$. A shared relation at $a\le\varrho$ with pair $(\mu,\mu')$ gives one at $a+1$ with the same pair. Hence such a relation gives relations at every index up to $n$, and $\mu\bar\mu=\mu'\bar\mu'$. In particular $\dim(F_a\cap gF_a)$ grows by at most one at each step. If $gA=A$, then $g=\zeta g_0$ with $\zeta\bar\zeta=1$ and $g_0$ in the Bessel subgroup.
\end{lemma}

\begin{proof}[Sketch]
For $X\in\operatorname{span}(e_1,\dots,e_a)$ and $v\perp e_1,\dots,e_a$, the Eichler isometry $w\mapsto w+h(v,w)X-h(X,w)(v+\tfrac12h(v,v)X)$ lies in $U(F)$ and has $\srs=\sum_ch(v,\mathrm{fr}_{c+1})X_c$. Let $v$ represent a linear form $m$ that vanishes on $F_a+gF_a$, and let $X$ be $r$ times the common vector. The corresponding Eichler elements $u,u'$ then satisfy $ug=gu'$, with $\srs(u)=r\mu\,m(\mathrm{fr}_{a+1})$ and $\srs(u')=r\mu'\,m(g\mathrm{fr}_{a+1})$. Agreement of the characters for every $r$ forces $\mu\,m(\mathrm{fr}_{a+1})=\mu'\,m(g\mathrm{fr}_{a+1})$, and by duality this is the relation at $a+1$. At index $n$, comparing $h$-norms with $h(z_N,z_N)=-N$ gives $|\mu|=|\mu'|$. If $gA=A$, a common vector at index $1$ climbs to the top, and the pairs $(\zeta,1)$ obtained at every index make $\bar\zeta g$ preserve the frame flag.
\end{proof}

\begin{definition}\label{ch5:def-cellrank}
The \emph{remaining terms} $\mathcal T_{\rm rem}$ are the $g$ at which the characters agree and $gA\ne A$. A term $g$ has \emph{cell rank} $n$ if $\tdisc(g)\neq0$. It has cell rank $j\le\varrho$ if $\tdisc(g)=0$, $D_j(g)\ne0$, and for some $\zeta$ of norm one there is a shared relation with pair $(\zeta,1)$ at every index $b>j$. For $t\in A^\perp$ write $[t]$ for its component in $W_m=X_0+Ez_N$. The \emph{link} is
\[
\Lk(g)=\{([t],[g^{-1}t]):t\in P_g\},\qquad P_g=A^\perp\cap(gA)^\perp .
\]
\end{definition}

By Lemma~\ref{ch5:lem-climb} every remaining term has exactly one cell rank in $\{1,\dots,n\}$: rank $0$ would preserve $A$, and two ranks would contradict the larger rank's nonzero minor. Both $\Lk(g)$ and all $D_j(g)$ are invariant under $U(F)$ on either side. Write a pair in the link as $((y,\lambda'),(y',\lambda))$ and exchange the two last coordinates. The result is the graph of an isometry $\Upsilon_g$ of the positive space $W_+=X_0\perp Ez_+$ with $h(z_+,z_+)=N$, and $\mathrm{lsrc}\colon((y,\lambda'),(y',\lambda))\mapsto(y,\lambda)$ is a bijection onto $W_+$. Moreover $\tdisc(g)=0$ exactly when the frame spans of $g$ and $g^{-1}$ meet. If a term preserves $A$ it is a scalar times a Bessel element, so such terms occur only over the scalar set $\mathcal C$ of residue translates of $R$, with $|\mathcal C|\le M^f|R|$. The same climbing run modulo a prime $\mathfrak p\mid M$ at which the reduced frame and its image meet gives the \emph{meeting relation}: there are $\mu,\mu'$, not both zero, with
\begin{equation}\label{ch5:eq-meet}
 \mu z_N-\mu' gz_N\in\operatorname{span}\{e_a,ge_a:a\le\varrho\}\quad\text{in }\Lambda_c/\mathfrak p\Lambda_c .
\end{equation}

\begin{proposition}[The open cell]\label{ch5:prop-opencell}
The map $(u,p,\sigma,u')\mapsto u\,w(p)\,\sigma\,u'^{-1}$ is a bijection from $U(F)\times(E^\times)^\varrho\times U(W_m)\times U(F)$ onto the isometries with $D_j\ne0$ for all $j\le\varrho$. Here $w(p)e_a=p_ae_a^*$ and $w(p)e_a^*=\bar p_a^{-1}e_a$, and $w(p)$ is trivial on $W_m$. Put $t=h(z_N,\sigma z_N)$ and let $\omega_0$ be the $X_0$-part of $\sigma z_N$. Then $p_j=D_j/D_{j-1}$, $D_n=tD_\varrho$ and
\[
\tdisc=|D_\varrho|^2(t\bar t-N^2),\qquad t\bar t-N^2=N\,h(\omega_0,\omega_0).
\]
On the open cell the link determines $\sigma$ and is determined by it. If $\tdisc\ne0$, then $|\tau(t)|>N$ at every real place. For a reduction $s$ that is open and a top link, the pivots and $t$ of every contributing term lie in a finite set $\mathcal H$ of quotients of integers bounded by $b^{135n^2}$. Outside a finite set of primes, $\sigma_f$ and the unipotent factors preserve the reference lattices. The unweighted cut orbital integrals converge absolutely and depend continuously on the term.
\end{proposition}

\begin{proof}[Sketch]
Upper and lower unitriangular operations on $(h(e_a,ge_b))$ lift to $U(F)$ through inverse adjoints. When the leading minors are nonzero they diagonalise this matrix with pivots $D_j/D_{j-1}$. A unipotent fixing the $e_a$ then carries the normalised columns to $e_a^*$, and the middle quotient gives $\sigma$. Uniqueness holds because $w(p)$ exchanges the raising and lowering unipotents. The link of $w(p)\sigma$ is $\{(x,\sigma^{-1}x)\}$. Nearness bounds the entries of $Z_g$, as in the count below. When the pivots are units the elimination stays integral.
\end{proof}

\subsection{The size of a block}
The cut error has two parts. The packet satisfies $L_\tau^{3r^3f}\|\mathcal B_\tau\|\le w_\tau$ with $\int w_\tau$ controlled. Terms whose inverse frames are bounded by $T$ number $O(T^{4nrf})$, because they are separated by $(NR_*T)^{-1}$ with $R_*=b^{37n}$. Together these give absolute convergence of all amplitude sums and
\begin{equation}\label{ch5:eq-tail}
 V_U^{-2}\sum_{c,c',\,s\in\Omega}\|A(\mathcal T;c,s,c')-A^\circ(\mathcal T;c,s,c')\|_\HS^2\le b^{-40}C
\end{equation}
uniformly in $\mathcal T$ and $\Omega$, where $C=|\mathrm{Cl}|$. Call $\gamma$ \emph{near} if both $y$ and $\gamma_\infty^{-1}y$ are boxed for some $y$, meaning $\omega(y)=1$ and all lengths are at most $b^{6n+2}$. For a term of cell rank $j$ put $i=\min(j,\varrho)$, $\Delta(\gamma)=\prod_\tau|\tau(\tdisc\gamma)|$ and $m_j(\gamma)=|\Nm D_j(\gamma)|/N^{2f[j=n]}$. Let $J_\gamma$ be the index of the lattice of the first $i$ rows of $Z_\gamma$ in the lattice of its first $\varrho$ rows. Put $D_0^{\rm src}=D_{\rm full}=Cd_B$, $D_{\rm id}=|R|D_0^{\rm src}$, $n_p=|R|C/N^{kf}$ and $\tau_b=b^{kf/4}$. Set
\[
 G_\gamma=\frac{M^{2if}\max(\Delta(\gamma),N^fm_j(\gamma))}{J_\gamma J_{\gamma^{-1}}},\qquad s_j(G)=\tau_b^2\sqrt{\frac{B_j}{n_pG^k}},
\]
where $B_n=D_{\rm main}$ and $B_j=\tau_b^{-16}D_{\rm id}$ for $j<n$. Write $\Disc(L)$ for the absolute norm of the Gram determinant ideal, $\Disc(0)=1$ and $d(L)=\sqrt{\Disc(L)}$.

\begin{proposition}[Size of a cut block]\label{ch5:prop-size}
Let $\mathcal T$ be stable under $U(F)$ on both sides, with every term over $(c,s,c')$ of cell rank in $\{1,\dots,n\}$. Choose one near representative in each $U_c^0,U_{c'}^0$ double coset of $\mathcal T\cap\mathcal T(c,s,c')$ that contains a near element, and call the set of choices $\mathcal R_{\rm near}$. Then
\[
\|A^\circ(\mathcal T;c,s,c')\|_\HS\le V_U\sum_{\gamma\in\mathcal R_{\rm near}}s_{j_\gamma}(G_\gamma).
\]
\end{proposition}

\begin{proof}[Sketch]
Split the block by cell rank and by whether $\Delta>N^fm_j$; both splittings are stable. In the minor range we use Schur's test on a small double coset. The frames of an orbit move only in $X_0$, by $M$ times lattice combinations of the first $\varrho$ rows of $Z_\gamma$. After colouring into $J_\gamma^k$ classes they become translates along the first $i$ rows, and an archimedean Eichler shift realises these translates. Frames over one lattice point are separated, so a volume packing bound limits them to $b^{12f\varrho n^3}$. The resulting weight bound converts into $V_Us_j(G_\gamma)$.

The discriminant range occurs only for $j=n$, where $\tdisc$ is totally positive. Here $U_c^0\times U_{c'}$ acts freely on the terms, and unfolding leaves the reduced indicator $\omega$. Theorem~\ref{ch5:thm-opencell} with $d_\tau$ the rescaled $\tdisc$ bounds the block by $(V_U/2)s_n(G_\gamma)$. Its tail is at most $V_Ub^{-k^3f}/2$, and one near representative absorbs it because $s_n\ge b^{-k^3f}$.
\end{proof}

\subsection{The congruence gain}
Fix unimodular class lattices $\Lambda,\Lambda'$ and terms $g,g'$ with $g\Lambda'=g'\Lambda'=\Lambda$ and $(g'-g)\Lambda'\subset M\Lambda$, where $M\ge3$ and $N\ge5$ is an integer, and let $j_g,j_{g'}\in\{1,\dots,n\}$ be their cell ranks. For $q\in\{g,g'\}$ put $i_q=\min(\varrho,j_q)$, $I_q=A\cap qA$ and $A_O=\Lambda\cap A$. Let $L^1_q=\mathrm{lsrc}\{([t],[q^{-1}t]):t\in\Lambda\cap P_q\}$, and let $L^+_q\subset L^1_q$ be the image of those $t$ whose $A$-coordinate lies in $MA_O$. Let $L_q$ be the set of $v\in\Lambda\cap X_0$ such that $v+a\perp q\,\mathrm{fr}$ for some $a\in MA_O$. Put
\[
K=\ker(\Upsilon_g-\Upsilon_{g'}),\quad c_{\rm link}=k+1-\dim K,\quad S_{12}=\{v\in K\cap X_0:\Upsilon_gv\in X_0\},\quad \ell=k-\dim S_{12},
\]
and $P_{12}=L_g\cap L_{g'}\cap S_{12}$, $d_{12}=d(P_{12})$. The allowed values of $x$ are: always $x=1$; and, if $c_{\rm link}=0$ and $j_g=n$, also $x=\prod_{\mathfrak p\in Q}|\cO_E/\mathfrak p|$ for any set $Q$ of distinct primes at which both terms satisfy \eqref{ch5:eq-meet}.

\begin{theorem}[Congruence gain]\label{ch5:thm-gain}
$P_{12}$ is an integral lattice of rank $\dim S_{12}$, and $d_{12}\ge1$. We have $\ell\le c_{\rm link}+[j_g=n]$, and if $c_{\rm link}=0$ then $j_g=n$ if and only if $j_{g'}=n$. For every allowed $x$,
\[
 (d_{12}x)^2\le(2/M)^{2c_{\rm link}f}\,G_gG_{g'} .
\]
\end{theorem}

\begin{proof}
\emph{Level lifts.} The shared relations at the indices $j_q<a\le\varrho$ give $\varrho-j_q$ independent vectors of $I_q$. At top rank $I_q=0$, because $Z_q$ is invertible. Hence $\dim A/I_q=i_q$. On $\Lambda\cap P_q$ the kernel of the source map is $\Lambda\cap I_q$. The $A$-coordinate therefore induces a map $L_q^1\to A_O/(\Lambda\cap I_q)$, a free $\Z$-module of rank $2fi_q$, and $L_q^+$ is the preimage of $M$ times this module. Thus $[L^1_q:L^+_q]\le M^{2fi_q}$.

\emph{Common parts.} Suppose $j_q<n$, and pair the last shared relation, with pair $(\zeta,1)$, against $t\in P_q$. This gives $\bar\zeta h(z_N,t)=h(qz_N,t)$, so $\Upsilon_q$ preserves $X_0$. Conversely, if $\Upsilon_q$ preserves $X_0$ it acts on $Ez_+$ by a scalar. Then $z_N-\bar a\,qz_N\in A+qA$ for some $a$, the frames meet, and $\tdisc(q)=0$. This gives the equivalence of top ranks for equal links. It also gives the corank bound: $S_{12}$ is cut out of $K$ by at most one further condition, and none when $j_g<n$. For $v\in S_{12}$ a lift has zero $z_N$-components on both sides, so lifting at level $M$ is exactly orthogonality to $q\,\mathrm{fr}$. Hence $C_q:=L_q^+\cap S_{12}=L_q\cap S_{12}$. Since $C_q$ spans $S_{12}$, so does $P_{12}=C_g\cap C_{g'}$. The form is integral on $\Lambda$, so $d_{12}\ge1$.

\emph{The torsion index.} In $I_q^\perp/I_q$ let $A_q,B_q$ be the images of $A,qA$ and $A^O_q,B^O_q$ those of $A_O,qA_O$. Let $T_q$ be the index of $A^O_q+B^O_q$ in the saturation of the image of $\Lambda$ in $A_q\oplus B_q$. Take $v\in C_g$, a level lift $t$ for $g$, and a lift $t'$ for $g'$ with the same middle pair. Then $t'-t\in A$ and $t'-g'g^{-1}t\in g'A$, and their difference $(g'-g)g^{-1}t$ lies in $M\Lambda$. Divide by $M$ and take the class modulo $A^O_{g'}+B^O_{g'}$. This class does not depend on the lift, and it vanishes exactly when the two summands separate integrally, that is, when $v$ has a level lift for $g'$. The kernel is therefore $P_{12}$, so $[C_g:P_{12}]$ divides $T_{g'}$, and the index rule gives $d_{12}\le T_{g'}\Disc(C_g)^{1/2}$. By symmetry also $d_{12}\le T_g\Disc(C_{g'})^{1/2}$.

\emph{Link discriminants.} In the unimodular quotient $I_q^\perp/I_q$, $L^1_q$ is an orthogonal complement. The bordered Jacobi identity computes its discriminant from the bordered minor on the indices $1,\dots,j_q,n$. Eliminating along the shared relations shows that this minor equals $-N\zeta D_{j_q}(q)$; at top rank one uses $D_n(q)$ directly, and Jacobi holds without nondegeneracy. Dividing by the row indices and the torsion index, and passing to $L^+_q$, gives
\[
T_q^2\Disc(L^+_q)\le\bigl(M^{2i_qf}m_q/(J_qJ_{q^{-1}})\bigr)^2 .
\]
Now split $L^+_q$ along $K$ and then along the kernel of the two integral $z$-forms $h(z_N,\cdot)$ and $h(qz_N,\cdot)$ on $K$. Let $D^\perp_q$ be the discriminant of the projection of $L^+_q$ to $K^\perp$. If the $z$-forms have rank at most one on $K$, the cut costs at most $N^{2f}$ and only $x=1$ is allowed. If the rank is two, then $j_q=n$, and the Gram determinant of $z_+$ and $\Upsilon_q^{-1}z_+$ is $N^2\tdisc(q)/|D_n|^2$. At each $\mathfrak p\in Q$, relation \eqref{ch5:eq-meet} makes the two forms dependent on every pair of integral lifts, so their determinant ideal is divisible by $\prod_Q\mathfrak p$ up to conjugation. In each case $N^{4f}$ and $|\Nm D_n|^2$ cancel against $m_q^2$, and we obtain
\[
\bigl(T_q\Disc(C_q)^{1/2}x\bigr)^2D^\perp_q\le G_q^2 .
\]

\emph{The pairing through $1-u$.} Put $u=\Upsilon_g^{-1}\Upsilon_{g'}$. It fixes $K$ and $1-u$ is invertible on $K^\perp$. Links are Lagrangian for the link form, so $q_+(v,(1-u)w)$ is the difference of the pairings of $t,t'$ and of $g^{-1}t,g'^{-1}t'$. By \eqref{ch5:eq-congr} it lies in $M\cO_E$ on the projections of $L^+_g,L^+_{g'}$ to $K^\perp$, and it is nondegenerate there. Moving a basis by an isometry costs at most $2$ per dimension at each embedding. Liouville's inequality for an integral nondegenerate pairing then gives $D^\perp_gD^\perp_{g'}\ge(M/2)^{4c_{\rm link}f}$. Multiply the two inequalities of the previous step, insert this bound and take square roots. Combining the result with the two torsion bounds proves the theorem.
\end{proof}

\subsection{The second moment of the remaining terms}

\begin{theorem}[Off-Bessel second moment]\label{ch5:thm-offbessel}
Let $\mathcal T\subset\mathcal T_{\rm rem}$ be stable under $U(F)$ on both sides. Assume
\[
b^{11kf}D_{\rm id}\le D_{\rm main}\le(M/b^6)^{kf}D_{\rm id},
\]
together with the class-averaged lattice bound: for each $0\le\ell\le k$,
\[
\sum_c\sum d(L)^{-k}\le C\tau_b^{\ell+1}/N^{kf},
\]
where the inner sum is over the sublattices $L\subset\Lambda_c\cap X_0$ of corank $\ell$ with $d(L)\le b^{n^3f}$. For a linear automorphism $U$ of $W_+$ let $\mathcal T_U$ be the set of terms with $\tdisc\ne0$ and $\Upsilon_g=U$, and let $\mathcal T_*$ be those with $\tdisc=0$. Then for every $\Omega\subset\mathcal G$,
\[
V_U^{-2}\sum_{c,c',\,s\in\Omega}\|A^\circ(\mathcal T;c,s,c')\|_\HS^2\le V_U^{-2}\sum_{c,c',\,s\in\Omega}\sum_U\|A^\circ(\mathcal T_U;c,s,c')\|_\HS^2+\tau_b^{-9}D_{\rm id}.
\]
If for each $s\in\Omega$ there are primes, of product of norms at least $z\ge1$, at which every top-rank term over $s$ satisfies \eqref{ch5:eq-meet}, then the double sum on the right is at most $(b^{2f}/z)^kD_{\rm main}$.
\end{theorem}

\begin{proof}
\emph{Pieces.} For $u,u'\in U(F)$ we have $Z_{ugu'}=U^*Z_gU'$ with $U,U'$ unitriangular on the frame. So the leading minors, $\tdisc$ and the link are unchanged, and $\mathcal T_*$ and the $\mathcal T_U$ partition $\mathcal T$ into stable pieces. A term of rank $n$ has label $\Upsilon_g$, and all lower ranks have the label $*$. Call a pair of labels \emph{apart} if the labels differ or both are $*$.

\emph{Expansion.} The block for $\mathcal T$ is the absolutely convergent sum of the blocks of its pieces. Expand the square of the sum of their norms, and bound the product of two apart pieces by Proposition~\ref{ch5:prop-size}. The cross terms then become a sum of $s_gs_{g'}$ over pairs of near representatives over a common block, and since a term lies over at most one $s$ there is no factor $|\mathcal G|$.

\emph{Weight.} Apply Theorem~\ref{ch5:thm-gain} with $x=1$. If $c_{\rm link}=0$, an apart pair has both ranks below $n$ and $\ell=0$, so
\[
s_gs_{g'}\le\tau_b^{-12}D_{\rm id}\,d_{12}^{-k}/n_p .
\]
If $c_{\rm link}\ge1$, then $\ell\le c_{\rm link}+1$ and $s_gs_{g'}\le\tau_b^4D_{\rm main}(2/M)^{c_{\rm link}kf}d_{12}^{-k}/n_p$. Using $\tau_b(2/M)^{kf}\le1$ and the upper comparison, this is at most $\tau_b^{18}(2/b^6)^{kf}D_{\rm id}/(\tau_b^{\ell+2}n_p)\,d_{12}^{-k}$. In both cases
\[
s_gs_{g'}\le\tau_b^{-10}D_{\rm id}\,d_{12}^{-k}/(\tau_b^{\ell+2}n_p).
\]
For two terms with the same top link we have $c_{\rm link}=0$, $\ell\le1$, and $x=z$ is allowed, so
\[
s_gs_{g'}\le\tau_b^{7}D_{\rm main}z^{-k}\,d_{12}^{-k}/(\tau_b^{\ell+2}n_p).
\]

\emph{Count.} At a boxed point both frames move through a common isometry. This gives $|\tau((Z_g)_{ab})|\le NR_*^2\le b^{134n}$, hence $G_g\le b^{n^3f}$, $d_{12}\le b^{n^3f}$, $c_{\rm link}\le n^3/18$ and $\ell\le n^3$. Record a pair by its left class, the label $r(sR)^{-1}s\in R$ of its reduction, its common lattice $L=P_{12}$, and its two terms. We claim that for fixed $c$, label and $L$ there are at most $b^{2000n^6(\ell+1)f}$ near terms $g$ with $L\subset L_g$. To see this, colour the terms successively by:
\begin{itemize}
\item the cell rank $j$ and $Z_g$, by packing integers in all embeddings;
\item the isotropic rows of the shared vectors scaled by $\det Y_j$, which are integral with entries at most $b^{182n^2}$;
\item the lift functionals of $L$ modulo the dual-lattice index, at most $d(L)^{2\varrho}$ choices;
\item the positive rows modulo $MD_jP_L$, where $P_L=(\Lambda_c\cap X_0)\cap(EL)^\perp$, after a frame-fixing Eichler move;
\item the isotropic rows modulo $MD_j\bar D_j$.
\end{itemize}
Equal colours give equal terms up to $U_c^0$. The last difference is removed by an integral skew-hermitian correction $\Sigma$ with $\Sigma E'=B'$, and a positive integral vector of norm below one vanishes. Multiplying the colour counts gives the claim. Squaring this fibre bound, summing over the $|R|$ labels and applying the lattice bound gives
\[
\sum_{c,c'}\sum_{\ell(g,g')=\ell}d_{12}^{-k}\le\tau_b^{\ell+2}n_p\qquad(0\le\ell\le n^3).
\]
Inserting the weights and summing over $\ell$ gives a total at most $(n^3+1)\tau_b^{-10}D_{\rm id}\le\tau_b^{-9}D_{\rm id}$ for the apart pairs. Applying the size bound and the same count to the squares of single link pieces gives $(n^3+1)\tau_b^7D_{\rm main}z^{-k}\le\tau_b^8z^{-k}D_{\rm main}=(b^{2f}/z)^kD_{\rm main}$.
\end{proof}

The same three ingredients bound the lattice sums themselves. The submodule zeta bound, the height zeta function of subspaces (Siegel's lemma) and the count of residue rows vanishing on a lattice give the following. For a proper ideal $\mathfrak a$ with $Q=|\cO_E/\mathfrak a|$ and any set $\mathcal A$ of residue rows on a unimodular lattice of rank $k$,
\[
\sum_{h\in\mathcal A}\sum_{L\subset\ker h,\ \operatorname{rank}L=k-\ell,\ d(L)\le H}d(L)^{-k}\le Q^\ell H^4(200fk\,\mathrm{rd})^{f(k+1)\ell}4^{fk};
\]
this bound is used again in \S5.6.

\subsection{Realisation of the hypotheses}

\begin{theorem}[Realisation of \textup{(D)}, \textup{(U2)} and \textup{(H$_{\rm all}$)}]\label{ch5:thm-realise}
Assume the hypotheses of Theorem~\ref{ch5:thm-offbessel} and the filling relation of Chapter~3. Let $\beta(s)=\|P_s\|_\HS^2$, and let $\Omega_i$ be the set of $s$ that agree with an element of $R$ at the chosen primes over $p_i$.
\begin{enumerate}
\item $\sum_{s\in\Omega_i}\|P_s-r(s)\|_\HS^2\le b^{-12}D_{\rm id}$ for $i=0,1$, and $\|P^*P-1\|_\HS^2\le b^{-12}D_{\rm full}$.
\item $\beta$ is of positive type and $\beta\le2D_{\rm full}$. If $\Fix$ fixes a nonzero reduced frame vector at each chosen prime over $p_0$ or at its conjugate, then $\beta(\Fix)\le b^{-6kf}D_{\rm main}$.
\item Let $\Omega=\Fix_A\cap\Op$, with $|A|=a$. If the link pieces satisfy
\[
V_U^{-2}\sum_{c,c',\,s\in\Omega}\sum_U\|A^\circ(\mathcal T_U)\|^2_\HS\le(1+b^{-4})b^{-6ka}D_{\rm main},
\]
then $\beta(\Omega)\le(1+4b^{-4})b^{-6ka}D_{\rm main}$.
\end{enumerate}
\end{theorem}

\begin{proof}[Sketch]
(a) On $\Omega_i$, comparison on $e_1$ excludes the scalar terms, so the off-Bessel amplitudes are those of $\mathcal T_{\rm rem}$. The Bessel action and inverse adjointness give \eqref{ch5:eq-meet} at all $2f$ primes over $p_i$, so $z=p_i^{2f}\ge(M/b)^f$. Theorem~\ref{ch5:thm-offbessel} bounds the cut part by $(\sqrt2\,b^{-kf/2})^2D_{\rm id}$. Proposition~\ref{ch5:prop-unfold}, the triangle inequality and \eqref{ch5:eq-tail} give $(\sum_{\Omega_i}\|P_s-r(s)\|^2)^{1/2}\le b^{-6}D_{\rm id}^{1/2}$. On $R\subset\Omega_i$ the error equals $\|P^*P-1\|_\HS$, by covariance.

(b) The operators $\rho(a)PP^*\rho(a)^{-1}$ have Gram matrix $\beta(a^{-1}b)$, so $\beta\le\beta(1)\le2D_{\rm full}$. Reductions where the characters disagree contribute nothing, and the scalar set contributes at most $2M^fD_{\rm id}$. Every other reduction in $\Fix$ meets at $f$ distinct primes, so $z=p_0^f\ge b^{10f}$. By Theorem~\ref{ch5:thm-offbessel} and \eqref{ch5:eq-tail} the total is at most $2M^fD_{\rm id}+2b^{-40}C+2b^{-8kf}D_{\rm main}+2b^{-kf}D_{\rm id}\le b^{-6kf}D_{\rm main}$.

(c) An open reduction is not scalar. The apart-pieces bound, the assumed link bound and \eqref{ch5:eq-tail} give $\beta(\Omega)^{1/2}\le(\sqrt{1+b^{-4}}+2b^{-20})(b^{-6ka}D_{\rm main})^{1/2}$, and we square.
\end{proof}

Part~(a) gives (D) of Theorem~\ref{ch5:thm-few} with $e_1=b^{-6}$, and the identity-block bound that controls $\mathrm{Err}_N$ in Proposition~\ref{ch5:prop-bad}. Part~(b) is (H$_{\rm all}$) of Theorem~\ref{ch5:thm-fixers} with $\lambda=b^{6k}$ and $\mu=D_{\rm main}$. Part~(c) reduces (H$_{\rm op}$) with $\eta=b^{-4}$ to the open-link estimate, which \S\S5.4--5.5 prove.
\section{Local floor forms: factorisation, depth and Fourier gains}\label{ch5:sec-floor}

\providecommand{\HS}{\mathrm{HS}}
\providecommand{\vol}{\operatorname{vol}}
\providecommand{\Kl}{\mathrm{Kl}}
\providecommand{\rd}{\mathrm{rd}}
\providecommand{\Fix}{\mathrm{Fix}}
\providecommand{\Op}{\mathrm{Op}}

Section~\ref{ch5:sec-poincare} reduced the open-link estimate \textup{(H$_{\rm op}$)} to the squares of the top-rank link blocks over a set $\Omega=\Fix_A\cap\Op$. On the open cell of Proposition~\ref{ch5:prop-opencell} such a block factors into a finite Kloosterman sum and a real orbital integral; Siegel's formula then turns the sum of the squares into a Gram form on the last-vector quadric, which the sieve of \S5.5 peels off one floor at a time. This section supplies the local inputs: depth, Parseval and Fourier gains, stated in parallel at real and finite places. Here the hyperbolic pairs are indexed from $0$, so the frame is $e_0,\dots,e_{\varrho-1}$ followed by the last vector, and $n=\varrho+1$.

\subsection{Factorisation of an open block}

Let $J_{\rm fin}$ be a finite conjugation-stable set of primes of $E$ containing those above $M$, and let $E_J,G_J,U_J,K_J$ be the corresponding products, $K_{MJ}$ the principal subgroup of $K_J$ at $M$ and $U_{MJ}=U_J\cap K_{MJ}$. Put $\psi_J(x)=\exp(-2\pi i\operatorname{Tr}_{E/\Q}(a/(M\delta_E)))$ for any $a\in E$ integral outside $J_{\rm fin}$ with $x-a\in M\cO_J$, $\chi_J(u)=\psi_J(\mathrm{srs}(u))$, and $\xi_J(um)=\chi_J(u)$ for $u\in U_J$, $m\in K_{MJ}$, with $\xi_J=0$ off $U_JK_{MJ}$. For $x\in G_J$ and $k\in K_J$ put
\[
 \Kl_J(x,k)=\sum_{\substack{a,b\in U_J/U_{MJ}\\ a^{-1}xb\in kK_{MJ}}}\chi_J(a)\overline{\chi_J(b)} .
\]

\begin{proposition}[Kloosterman factorisation]\label{ch5:prop-klfactor}
Let $p\in(E^\times)^\varrho$ have unit entries outside $J_{\rm fin}$, $\sigma$ a rational isometry of the middle space, $\gamma=w(p)\sigma$, and suppose $h_c^{-1}\gamma_fh_{c'}$ preserves the reference lattice outside $J_{\rm fin}$; put $x=(h_c^{-1}\gamma_fh_{c'})_J$ and let $k\in K_J$ lift $s$. Then $\psi_J,\xi_J$ are well defined, $\Kl_J(x,k)$ is a finite sum depending only on $x$ and $s$, and for the full and for the cut packet
\[
 A(U(F)\gamma U(F);c,s,c')=\Kl_J(x,k)\,J_\infty(\gamma),\qquad J_\infty(\gamma)=\int_{G_\infty}W(y)W(\gamma_\infty^{-1}y)^*\,dy,
\]
the integral converging absolutely. For any left Haar measure on $G_J$,
\[
 \int_{G_J}\xi_J(yk_1^{-1})\overline{\xi_J(x^{-1}yk_2^{-1})}\,dy=\vol(K_{MJ})\Kl_J(x,k_1k_2^{-1}),
\]
and if $\vol(U_J\cap K_J)=1$ then $\vol(U_{MJ})=M^{-fD_U}$ with $D_U=\varrho(2k+2\varrho+1)$.
\end{proposition}

\begin{proof}[Sketch]
Strong approximation identifies the rational cosets of $u\in U(F)$ that are integral outside $J_{\rm fin}$, modulo the class unipotents, with $U_J/U_{MJ}$; a term $u^{-1}\gamma v$ lies over $(c,s,c')$ exactly when the local representatives satisfy $a^{-1}xb\in kK_{MJ}$, and outside $J_{\rm fin}$ the unit pivots force integrality of both unipotent factors. By the uniqueness in Proposition~\ref{ch5:prop-opencell} the stabiliser of each term is trivial, so unfolding leaves the unweighted integral over $G_\infty$, and the change of variables for $u^{-1}\gamma v$ contributes $\chi(u)^{-1}\chi(v)=\chi_J(a)\overline{\chi_J(b)}$ by the product formula. Finiteness follows from the continuity of inverse elimination on the compact set $kK_{MJ}$. The integral identity follows by cutting $G_J$ into right $K_{MJ}$-cosets, each nonzero coset $aK_{MJ}=xbK_{MJ}$ giving one summand; the volume counts the $D_U$ free entries above the diagonal blocks $1,\dots,1,k+1,1,\dots,1$ at the $f$ chosen places over each level prime.
\end{proof}

\subsection{From block squares to a top Gram form}

Fix a last entry $t$ with $|\tau(t)|>N$ at every real place, and let $S(t)$ be the sum, over classes, reductions in $\Omega$ and middle isometries $\sigma$ with $h(z_N,\sigma z_N)=t$, of the squared norms of the blocks $\sum_p\Kl_J(x_p,k)J_\infty(w(p)\sigma)$ given by Proposition~\ref{ch5:prop-klfactor}. Let $Z\subset K_J$ be the preimage of the fixer, $D_Z=Z/K_{MJ}$, $m'_Z=|D_Z|$ and $v_M=\vol(K_{MJ})$. With $r'_{j-1}=k+2(n-j)-1$ take finite weights $\lambda_p=m_Z^{-1/2}\prod_{w\in J}\prod_{j\le\varrho}|p_j|_w^{r'_{j-1}/2}$ and real weights $\rho_p(t)$, products of the scales $|u_{\tau,j}\tau(p_j)|^{r'_{j-1}}$ and of $(|\tau(t)/N|^2-1)^{(k-1)/2}$, so that $w(t)=\rho_p(t)\lambda_p$ is independent of $p$ by the product formula. Put $A_p=\rho_p(t)J_\infty(w(p)\sigma_*)$ for one fixed $\sigma_*$, and let $B_p(g)$ be the matrix on $D_Z$ with entries $\lambda_pv_M\Kl_J(w(p)g,k_ak_b^{-1})$. Then
\[
 \Phi(e)=\int_{H_J}\Bigl\|\sum_pA_p\otimes B_p(gh)\Bigr\|_\HS^2dh\qquad(gz_N=e)
\]
depends only on $e$. Distinct pairs $(c',\sigma)$ with given $c$ and positive part $\omega_0$ of $\sigma z_N$ occupy disjoint cosets of $H_J\cap K_{MJ}$, by freeness, so the corresponding part of $S(t)$, multiplied by $w(t)^2v_M^2m'_Z\vol(H_J\cap K_{MJ})$, is at most $\Phi((h_c^{-1})_J(\omega_0-(t/N)z_N))$. The vectors $\omega_0$ are the rational points of norm $\beta(t)=(t\bar t-N^2)/N$, and their number is governed by Siegel's formula.

\begin{proposition}[Siegel's formula for one vector {\cite[Th\'eor\`eme~5]{Weil65}, \cite{Braun41}}]\label{ch5:prop-siegelweil}
Let $k\ge4$, $X_0=E^k$ with $h_0(x,y)=\sum\bar x_iy_i$, $K_p$ an open subgroup of the stabiliser of $\widehat\cO_E^k$, and $h_c$ $(c\in\mathrm{Cl}_0)$ representatives of $\Gamma_0\backslash G_{0f}/K_p$ with $\Gamma_0\cap h_cK_ph_c^{-1}=1$. Give $\mathbb A_{E,f}$ the measure with $\vol(\widehat\cO_E)=V_f$ and $\mathbb A_{F,f}$ the Tamagawa measure $dz$. For $\Phi_0\ge0$ locally constant, compactly supported and $K_p$-invariant and $\beta\in F$ totally positive,
\[
 \sum_{c}\sum_{\substack{x\in E^k\\ h_0(x,x)=\beta}}\Phi_0(h_c^{-1}x)=|\mathrm{Cl}_0|\prod_{v=1}^f\frac{\pi^k\phi_v(\beta)^{k-1}}{(k-1)!}\int_{\mathbb A_{F,f}}\int\Phi_0(x)\psi_f\Bigl(\frac{z(h_0(x,x)-\beta)}2\Bigr)dx\,dz,
\]
the inner sums being finite and the outer integral absolutely convergent.
\end{proposition}

The density factors over places. Off $J$ the local factors $\alpha_v(\beta)$ satisfy $|\alpha_v(\beta)-1|\le1/(q_v^{k-1}-1)$, and their product is at most $1+b^{-6}$ when $2f\le2^{2\varrho}$, $b^6\le2^\varrho$ and $k\ge3\varrho+10$. The $J$-adic density is a positive linear functional on locally constant functions on the sphere $\{h_0(x,x)=\beta\}$, the limit of normalised volumes of thin shells, and in the coordinates $e=x-(t/N)z_N$ of the quadric $\{h(e,e)=-N\}$ these spheres are exactly the fibres of the coarea decomposition of the last-vector quadric; integrating also over $H_J$ gives the Haar measure of the finite middle group. Applying Proposition~\ref{ch5:prop-siegelweil} to $\Phi$ therefore gives, with $L_n((p,t),(q,t))=[A_p,A_q]_\HS\,j^{\rm fin}_{pq}(t)$, where $j^{\rm fin}_{pq}(t)$ is the density at $t$ of the finite Gram form $\int_{H_J}[B_p(gh),B_q(gh)]_\HS\,dh$ on the quadric,
\begin{equation}\label{ch5:eq-siegelentry}
 S(t)\le(1+b^{-6})\,\kappa_*\,\Real\sum_{p,q}L_n((p,t),(q,t)),\qquad
 \kappa_*=\frac{|R|M^{fD_U}C_X\rd^{f/2}V_f^k}{c_G^f}\Bigl(\frac{\pi^k}{(k-1)!N^k}\Bigr)^f\Bigl(\frac{d_BS_0}{\Lambda_*}\Bigr)^2,
\end{equation}
where $C_X$ is the number of classes, $c_G=2^{-n}\cdot2\pi^k/(k-1)!$, $u_{\tau,j}=s_{\tau,j}^2$, $S_0=\prod_{\tau,j}u_{\tau,j}$ and $\Lambda_*=\prod_{\tau,j}u_{\tau,j}^{k+2(n-j)}$. The form $L_n$ is positive, being a tensor product of Gram matrices, and so are its integrals over common suffixes; these are the floor forms.

\subsection{Local frames and depth}\label{ch5:ssec-depth}

Let $A=\C$, or an unramified quadratic extension or split algebra over a nonarchimedean local field with integer ring $R$, residue size $q$ and a character $\psi$ for which $R$ is self-dual; integer lattices have mass one and $|c|_A$ is the module. Let $V$ carry $\varrho$ hyperbolic pairs $(e_i,e_i^*)$ and a middle space of rank $k+1$ containing $k-1$ orthonormal vectors orthogonal to the other two, with unimodular coordinate lattice $L$; let $f$ be a middle lattice vector with $h(f,f)\in A^\times$, $f_i=e_i$ for $i<\varrho$, $f_\varrho=f$. Let $V_i$ be the perpendicular of the first $i$ pairs, $G_i$ its isometry group, $G=G_0$, $H=G_{\varrho+1}$ the stabiliser of $f$ in $G_\varrho$, $K$ the stabiliser of $L$ and $K_0=K(M)$. Fix $\tau_0\in R$ with $\tau_0+\bar\tau_0=1$ ($\tau_0=\frac12$ at a real place). The Heisenberg group $N_i$ consists of the $n_i(w,v)$, $w\in V_{i+1}$, $\bar v=-v$, fixing $e_i$ and the earlier pairs and sending $e_i^*\mapsto e_i^*+w+(v-\tau_0h(w,w))e_i$, $o\mapsto o-h(w,o)e_i$; $U_l=N_0\cdots N_{l-1}$, $U=U_\varrho$, and $\chi(n_i(w,v))=\psi(-h(w,f_{i+1})/M)$. For $i\le\varrho$ let $\theta_i$ be the pushforward by a measurable section of $\sigma\mapsto\sigma^{-1}f_i$ of coarea on $h(x,x)=h(f_i,f_i)$, using normalised shell volumes at finite places and Lebesgue disintegration by $h(x,x)$ at real places. Put $\theta_{\varrho+1}=dh$ on $H$, with $H\cap K$ of mass one at finite places and probability Haar at real places. Let $\eta_i$ be coordinate Haar on $N_i$, with integral coordinates of mass one or real Lebesgue measure. Products denote pushforward by multiplication in the displayed order. Put $\nu_\varrho=dh\,\theta_\varrho\cdots\theta_0$, $\nu_l=\eta_l\nu_{l+1}$ for $l<\varrho$ and $dg=du_l\,\nu_l$, $du_l=\eta_0\cdots\eta_{l-1}$. At a finite place take representatives $k_a$ of $Z/K_0$ for $K_0\le Z\le K$. The seed has coordinates $W_a(g)=\xi(gk_a^{-1})$, with $\xi(uk)=\chi(u)$ on $UK_0$ and zero elsewhere. Put
\[
 \begin{aligned}
 C_{\varrho+2}(g,y)&=\langle W(g),W(y)\rangle,\\
 C_{\varrho+1}(g,y)&=\int_H\langle W(hg),W(hy)\rangle\,dh,\\
 C_i(g,y)&=\int C_{i+1}(\sigma g,\sigma y)\,d\theta_i(\sigma)\quad(0\le i\le\varrho).
\end{aligned}
\]
At floor $i$, compatibility of $(g,y)$ means that some $t\in G_i$ and one label $a$ give $tgk_a^{-1},tyk_a^{-1}\in UK_0$. At real places use the coordinate Euclidean norm, its operator norm and $B_P=\{g:\|g\|\le P\}$. The \emph{depth} $\delta_a(g,y)$ is the inverse volume of the set of $h(e_a,w)$ over $w,w'\in E_a^\perp$ with $w'-w\in E_a=\langle e_b:b<a\rangle$ whose readings $g^{-1}w,y^{-1}w'$ are close: in $L$ and congruent modulo $ML$ at a finite place, and with $\|g^{-1}w\|^2+\|y^{-1}w'\|^2<1$ at a real one. It is unchanged under $(g,y)\mapsto(sg,sy)$ for isometries with $sE_a=E_a$ and $s^{-1}e_a\equiv e_a$ modulo $E_a$.

Depth is produced by common vectors. A summand $W$ of rank $d$ of the orthonormal block on which both readings are integral and congruent (at a real place, isometric) exists as soon as $d$ is smaller than the rank by $2\varrho$ plus the number of imposed linear conditions, and then $\delta_a(\sigma g,\sigma y)\le2/(\pi\|P_W\sigma^{-1}e_a\|^2)$ at a real place, with the analogous congruence bound at a finite one; long Heisenberg coordinates thus force depth. Integrating over the quadric gives the depth moments: for $s=d-1$ with $d=k-3-2\varrho$, the $\theta_a$-mass of $\delta_a(\sigma g,\sigma y)^s$ over $\sigma$ with $(\sigma g,\sigma y)$ compatible at $a+1$ is at most $(1-q^{-1})^{-2}\cdot2\le8$ at a finite place, and at a real place, over $\Sigma_b(g)=\{\sigma:U_b\operatorname{Stab}_{G_b}(f_b)\sigma g\cap B_P\ne\emptyset\}$ with $m_b=\dim V_b$,
\[
 \int_{\Sigma_b(g)}\delta_b(\sigma g,\sigma y)^s\,d\theta_b(\sigma)\le\frac{2^{s+1}\pi^{m_b-s}}{(d-1)!(d-s)}P^{4(m_b-s-1)}\qquad(0\le s<d\le k-2n).
\]
The same moments over a Weyl cell $w_p^{-1}(\cdot)$ cost the head factors $C_p$ below. Conversely, off the principal level some floor vector is deep, with depth growing with the index $N_x=[R:J_x]$ of $J_x=\{c:c(1-x^{-1})L\subset ML\}$, and at a real place a position with $\|x\|$ larger than a fixed power of the radius times $\tau^{-2(\varrho-j)}$ has some $\delta_a\ge1/(\pi\tau^2)$, $a\ge j$.

Finally, one Heisenberg step is controlled by Parseval: a function covariant under $N_l$ by $\psi(-h(w,f_{l+1})/M)$ is, after Plancherel in the coordinates of the orthonormal block, a function of the next frame vector, and a nonzero frequency $\xi$ in a shared free block of rank $d$ gains $|\xi|_A^{-d}$.

\begin{theorem}[The finite seed on a position ball]\label{ch5:thm-seedball}
At a finite place assume $s=k-4-2\varrho\ge3000\varrho^3$. All the correlation integrals converge absolutely, and $C_0(1,x)=\int_{U\backslash G}\langle W(g),W(gx)\rangle\,d\nu$. If $C_{a+1}(g,y)\ne0$ with $a<\varrho$, then $(g,y)$ is compatible at $a+1$, and the $\theta_a$-integral of $\delta_a(\sigma g,\sigma y)^s$ over $\sigma$ with $(\sigma g,\sigma y)$ compatible there is at most $8$. Let $\alpha\in R$, $\bar\alpha=\alpha$, be invertible in $A$, $B_\alpha=\{x:(x-1)L,(x^{-1}-1)L\subset M\alpha^{-1}L\}$, and let $Q_a(x)$ be the iterated integral over $\theta_0,\dots,\theta_a$ of $\prod_{b<a}\delta_b(g,gx)^{-s}|C_{a+1}(g,gx)|^2$, $g=\sigma_a\cdots\sigma_0$. With $f_U=\vol_U(U\cap K_0)$ and $m_Z=\vol(Z)\vol(K_0)/f_U^2$,
\[
 \int_{B_\alpha}Q_a(x)\,dx\le4^\varrho|\alpha|_A^{-16\varrho^2}m_Z\qquad(0\le a<\varrho).
\]
\end{theorem}

\begin{proof}
\emph{Support and convergence.} If $h_1g=u_1k_1$ and $h_2g=u_2k_2$ with $h_i\in H$, $u_i\in U$, $k_i\in K$, then $u_1^{-1}h_1h_2^{-1}u_2\in K$ induces $h_1h_2^{-1}$ on $E_\varrho^\perp/E_\varrho$, so $h_1h_2^{-1}\in H\cap K$: the $h_1$ with $W(h_1g)\ne0$ form at most one coset, of volume one. At each lower floor the compatible $\sigma$ have $\theta_i$-mass at most two by the depth moment with exponent zero. Hence the absolute correlation integrals are bounded, Fubini applies, and the disintegration $dg=du_l\,\nu_l$ gives the formula for $C_0(1,x)$. The weighted mass bound $8$ is the finite depth moment.

\emph{Parseval above the floor.} Put $\lambda_l(g,y)=\int_{U_l}1_{B_\alpha}(g^{-1}uy)\,du$ and $A_l=1[\lambda_l>0]|C_{l+1}|^2$. Moving $n_l$ through the higher variables, which fix $f_{l+1}$, shows $C_{l+2}(g,n_ly)=\overline{\chi(n_l)}C_{l+2}(g,y)$, and $|C_{l+1}(g,uy)|=|C_{l+1}(g,y)|$ for $u\in U_l$. Parseval on $N_l$ with the cutoff gives
\[
 \int A_l(g,ny)\,d\eta_l(n)\le\gamma_l\int A_{l+1}(\sigma g,\sigma y)\,d\theta_{l+1}(\sigma),\qquad\gamma_l\le2|M|_A^{r_l+1/2}|\alpha|_A^{-2(r_l-d_0)-2},
\]
$r_l=\operatorname{rank}V_{l+1}$, $d_0=k-3$, and $\gamma_\varrho=1$ by Cauchy--Schwarz on $H$. Integrating against $\nu_{l+1}$ and using its left invariance, these steps compose from $l=a$ to $\varrho$ and bound the integral of $A_a$ by $\prod_{l\ge a}\gamma_l$ times $\iint|\langle W(g),W(y)\rangle|^2\,d\nu\,d\nu$.

\emph{Depth weights below the floor.} Write $x=g^{-1}uy$ with $u\in U_a$. If $C_{a+1}(g,uy)\ne0$, a common support witness moves $g$ into $K$ by some $tq$, $t\in G_{a+1}$, $q\in U_{a+1}$; this preserves every $\delta_b$, $b<a$, and the Haar measure of $U_a$. We then climb the Heisenberg floors $b<a$: on each nonempty patch a compatible lift exhibits $x_0=v_0^{-1}u_0v_0k_0$, and the depth-weighted patch integral costs $c_b\le4|M|_A^{r_b+1/2}|\alpha|_A^{-2(r_b-s)-2}$. Hence the weight integral over $U_a$ is at most $\prod_{b<a}c_b$.

\emph{Conclusion.} Since $r_b=k+1+2(\varrho-b-1)$, we have $2(r_b-s)+2\le16\varrho$, so each of the $\varrho$ factors is at most $4|M|_A^{r_b+1/2}|\alpha|_A^{-16\varrho}$, and $\prod_b|M|_A^{r_b+1/2}=f_U$. The squared Gram norm of the seed is $\vol(Z)\vol(K_0)\vol_U(U\cap Z)/f_U^3$, and $\vol_U(U\cap Z)\le1$, so $f_U\iint|\langle W,W\rangle|^2\le m_Z$. Multiplying gives the bound.
\end{proof}

\begin{remark}\label{ch5:rem-twist}
The same proof applies when $C_{a+1}(g,gx)$ is replaced by $C_{a+1}(g,Dgx)$ for a diagonal isometry $D$ of the head pairs, $De_b=(p_b/q_b)e_b$; the twisted correlations have the same invariance and support, and the bound acquires the factor $J_D=\prod_{b<j}|p_b/q_b|_A^{r_b+1}$. At a real place the same scheme, with Lebesgue Heisenberg measures and the real depth moments, bounds the integral of $Q_a$ over $\{\|x\|\le T\}$ by a fixed multiple of $T^{20n^2}$.
\end{remark}

\subsection{Floor forms}

For a floor $0\le j\le\varrho$ and heads $p,q\in(A^\times)^j$ with integral partial products $D^p_i=\prod_{b<i}p_b$, put $\alpha_p=\prod_{1\le i\le j}D^p_i\bar D^p_i$, $\lambda=(\alpha_p\alpha_q)^2$, let $w_p$ send $e_b\mapsto p_be_b^*$, $e_b^*\mapsto\bar p_b^{-1}e_b$ $(b<j)$, and $D=w_q^{-1}w_p$. Put $\mu_j=\eta_{j-1}\cdots\eta_0\theta_{j-1}\cdots\theta_0$ (empty product $\delta_1$), so $dg=dg_j\,\mu_j$ with $dg_j$ Haar on $G_j$. For bounded Borel $\omega$ on $A$ the \emph{floor form} is
\begin{equation}\label{ch5:eq-floorform}
 I_j(p,q;\omega)=\int_G\!\int_G\!\iint\omega(h(\sigma^{-1}f_j,\tau^{-1}f_j))\,C_{j+1}(\sigma g,\sigma gx)\,\overline{C_{j+1}(\tau w_p^{-1}g,D\tau w_p^{-1}gx)}\,d\theta_j(\sigma)\,d\theta_j(\tau)\,d\mu_j(g)\,dx .
\end{equation}

\begin{theorem}[Finite floor forms]\label{ch5:thm-finfloor}
At a finite place let $k\ge\max(6,3\varrho+5)$, $0\le s_*\le k-3\varrho-4$, $\mathsf E=2\varrho(k+2\varrho-s_*)$, $s_*\ge16\varrho(2\mathsf E+1)$, and when $j=\varrho$ let $f$ be orthogonal to the $k-1$ orthonormal vectors. Put $T=4^\varrho J_D^{1/2}m_Z$, $\Lambda=|M\lambda|_A^{-1}$, $c_\varrho=(2\varrho^28^\varrho)^{1/2}$, $\vartheta=8\varrho(2\mathsf E+1)/s_*$,
\[
 C_p=\prod_{b<j}4|p_b|_A^{-(r_b+1/2)}|\alpha_p|_A^{-(2(r_b-s_*)+1)},\qquad
 \Psi(\Gamma)=2\Lambda^{8j\mathsf E}\Gamma+\Gamma^{1-\vartheta}(c_\varrho C_p)^\vartheta .
\]
\begin{enumerate}
\item The integral \eqref{ch5:eq-floorform} converges absolutely and $|I_j(p,q;\omega)|\le\sup|\omega|\,TC_p(4\Lambda^{8j\mathsf E}+2^{1-\vartheta}c_\varrho^\vartheta)$.
\item If $\xi\in A^\times$ and $\eta-\xi\in\alpha_pR$, then $|I_j(p,q;\psi(\eta\,\cdot))|\le T\Psi(\Gamma_f)$ with $\Gamma_f=\min(g_f^{1/2}C_p,2C_p)$, $g_f=(1+\frac1{q-1})^2|\alpha_p|_A^{-(m_j-k+4)}|\xi|_A^{-(k-5)}$, $m_j=\operatorname{rank}V_j$.
\item If $j\ge1$ and $p_{j-1}-q_{j-1}\in A^\times$, put $\xi=(p_{j-1}^{-1}-q_{j-1}^{-1})/M$ and $K_1=2|\xi|_A^{-(k-3)}|p_{j-1}|_A^{-(r_{j-1}+1/2)}|\alpha_p|_A^{-(4(r_{j-1}-k+3)+2)}$; then $|I_j(p,q;1)|\le T\Psi(\Gamma_h)$ with $\Gamma_h=\min((K_1C_pC'_p)^{1/2},2C_p)$, where $C'_p$ is the product defining $C_p$ taken over $b<j-1$.
\item Integrating the floor-$(a+1)$ form of the heads $(p,c),(q,c)$ over a common new entry $c$, against the head density of the exact descent across the isotropic floor $a$, returns $I_a(p,q;\varphi)$ when weighted by $\varphi(c)$.
\end{enumerate}
\end{theorem}

\begin{proof}[Sketch]
The absolute inner integral is at most $\sup|\omega|P_1(g)P_2(w_p^{-1}g)$, where $P_1,P_2$ are the $\theta_j$-integrals of $|C_{j+1}|$ for the two frames. Both frames being near at $j$ forces the head pivots to be integral, and then $tg$ and its inverse map $L$ into $\alpha_p^{-1}L$. A crossed Cauchy--Schwarz inequality, inserting the depth weight $\prod_{b<j}\delta_b^{s_*}$ in one factor and its inverse in the other, separates the two frames: by the depth moments on the Weyl cell the $\mu_j$-integral is at most $C_p\sqrt{Q_j(x)Q_j^D(x)}$. At a remote position some frame vector is deep, which gives the extra factor $\tau^{s_*}$; summing over shells of positions with Theorem~\ref{ch5:thm-seedball} and Remark~\ref{ch5:rem-twist} proves (a), the off-level tail being controlled by $N_x$. For (b) the frequency $\eta$ is read in the shared coordinates of a free block of rank $k-5$, after a congruence change of frequency on the Heisenberg patch, and Parseval supplies $g_f$. For (c) the twisted kernel is covariant under $N_{j-1}$ with the phase $\psi(-\xi p_{j-1}h(w,f_j))$, and Parseval for this difference of head characters on a block of rank $k-3$ supplies $K_1$. Part (d) is the exact descent across an isotropic floor, which carries the character in the common entry.
\end{proof}

The bottom form is computed exactly. If $b_Z(x)=\int_{U\backslash G}\langle W(y),W(yx)\rangle$, then $f_Ub_Z(x)=\overline{\int_Z\xi(yxy^{-1})\,dy}$; its part on $K_0$ gives exactly $\vol(Z)$ in the normalised bottom mass, and the rest is an off-level tail. Taking the product over the places of $J$, the normalised finite bottom mass is at most $(1+b^{-6})b^{-6k|J_*|}$, where $J_*$ is the set of marked split places at which $Z$ fixes a frame vector; places where the level and the heads are units contribute a factor close to one. The sieve of \S5.5 also needs the real counterpart.

\begin{theorem}[Real floor forms]\label{ch5:thm-realfloor}
Let $\varrho\ge3$, $r=k+2\varrho+1$, $f\ge k\ge1000(2n)^9$, $b\ge\max(2000,4r)$ and $P=b^{6n+2}$, and let $F$ be a packet with the properties of Theorem~\ref{ch5:thm-packet}, of formal degree $d$, Haar measure normalised by the frame coarea. Put $W=qF$, $q(y)=\max(0,\min(1,2-2\ell(y)/P))$, let $I_j(p,q';\omega)$ be the real analogue of \eqref{ch5:eq-floorform} for $W$, and set $h_0=2^n$, $\mathcal J_j=h_0^{-3}d_B^{-2}I_j$, $\Theta_{\rm fr}=\pi^{(2\varrho+1)k}/h_0$, $\mathcal D(\xi)=|\xi|^{-(k-n^7)}\min(1,|\xi|^{-6})$, and let $L_h$ be the maximum of $1$ and the inverse moduli of the nonempty prefix products of either head. Then:
\begin{enumerate}
\item $0\le\mathcal J_0(\emptyset,\emptyset;1)\le(1+b^{-10})/d$;
\item $d_B|\mathcal J_j(p,q';\psi(\xi\,\cdot))|\le\Theta_{\rm fr}b^{2000n^9}L_h^{n^6}\mathcal D(\xi)$ for $\xi\ne0$, $\psi(c)=\exp(c-\bar c)$, and for $j\ge1$, $p_{j-1}\ne q'_{j-1}$ the same bound holds for $d_B|\mathcal J_j(p,q';1)|$ with $\xi=p_{j-1}^{-1}-q'^{-1}_{j-1}$;
\item for $a<\varrho$ and Borel $|\varphi|\le1$, $\int_{\C^\times}\varphi(c)\mathcal J_{a+1}((p,c),(q',c);1)\,dc=\mathcal J_a(p,q';\varphi)$.
\end{enumerate}
\end{theorem}

\begin{proof}[Sketch]
The envelope of Theorem~\ref{ch5:thm-packet} gives $\int\|F-W\|^2\le b^{-6r^3f+400r^2}d_B$, since $W\ne F$ forces $L_y\ge b$. The coordinates of $F$ are orthonormal and $F$ is fixed by the coefficient projection, so $|\langle F,R(x)F\rangle|=d_B|c_\pi(x)|$ and $\int|c_\pi|^2=1/d$; the squared coefficient has mass $h_0^3d_B^2/d$, which is exactly the normalisation in $\mathcal J_j$. The Cayley map of a small cube of skew coordinates into $\{\|g\|\le2\}$ gives $\vol\{\|g\|\le2\}\ge b^{-3r^2}$, hence $d\le b^{111r^2}$ and $d\Theta_{\rm fr}\le b^{112r^2}$. The real analogue of Theorem~\ref{ch5:thm-seedball}, with base $b^{30}$, then bounds the bottom form by $(1+b^{-10})$ times the coefficient mass, proving (1). Part (2) follows from the real Fourier gains for a frequency and for two heads, which give the decay $\mathcal D(\xi)$ at the cost $b^{2000n^9}L_h^{n^6}$, and (3) from the exact descent across an isotropic floor.
\end{proof}

\section{The mixed sieve and the open-cell moment}\label{ch5:sec-sieve}
\providecommand{\HS}{\mathrm{HS}}
\providecommand{\Op}{\mathrm{Op}}
\providecommand{\Fix}{\mathrm{Fix}}
\providecommand{\Kl}{\mathrm{Kl}}
\providecommand{\citeneeded}[1]{}
\providecommand{\gap}[1]{}

Theorem~\ref{ch5:thm-fixers} has one input left to supply, namely (H$_{\rm op}$). Let $A$ be a set of $a$ marked primes over $p_0$ and put $\Omega=\Fix(A,\mathbf v)\cap\Op$. By Theorem~\ref{ch5:thm-realise}(3) it suffices to show that the separate top-link blocks over $\Omega$ have total square at most $(1+b^{-4})b^{-6ka}D_{\rm main}$. By \S\ref{ch5:sec-floor} each such block is a finite Kloosterman sum times a real orbital integral, and Siegel's formula turns the square of a block with fixed last entry $t$ into the top Gram form at $t$. The entry $t$ runs over a lattice of $J$-integers. Positivity lets us replace the sum over this lattice by an integral plus Fourier errors. We do this one entry at a time, down to the empty head, where the bottom mass carries the saving $b^{-6ka}$.

\begin{proposition}[One-sided Poisson sieve]\label{ch5:prop-poisson}
\textup{(a)} Let $X$ be a second-countable locally compact abelian group with Haar measure $dx$, and $\Lambda\subset X$ a discrete cocompact subgroup of covolume $v_\Lambda$. Assume the characters of $X$ trivial on $\Lambda$ separate the points of $X/\Lambda$. Let $F\ge0$ be integrable and lower semicontinuous at the points of $V\subset\Lambda$, with $\sum_{\xi\ne1}|\widehat F(\xi)|\le e$. Then $\sum_{x\in V}F(x)\le v_\Lambda^{-1}(\int F+e)$.

\textup{(b)} Let $A_{\rm ent}$ be finite and nonempty, $d\ge1$, and for $0\le i<d$ let $(X_i,\Lambda_i)$ be as in \textup{(a)}, with $c_i=v_{\Lambda_i}^{-1}$ and $j_i\colon A_{\rm ent}\to\Lambda_i$ injective. Let $J_i(p,q)\in\C$ be given for heads $p,q\in A_{\rm ent}^i$ $(i\le d)$. For $i<d$ let $J_{i+1}(p,q;\cdot)$ be integrable on $X_i$, with $J_{i+1}(p,q;j_i(t))=J_{i+1}((p,t),(q,t))$ and $\int_{X_i}J_{i+1}(p,q;x)\,dx=J_i(p,q)$. Suppose $F_i=\sum_{p,q}J_{i+1}(p,q;\cdot)$ is real, nonnegative and lower semicontinuous at $j_i(A_{\rm ent})$. Let $W_i\ge0$ be weights on heads and $G_i=(\sum_pW_i(p))^2$. Assume $\sum_{\xi\ne1}|\widehat F_i(\xi)|\le e_iG_i$, and for $i\ge1$ that $|J_i(p,q)|\le e_i'W_i(p)W_i(q)$ when $p,q$ have different last entries. Put $e_0'=0$ and suppose $\Real J_0\le B_0$. Then for every $A_{\rm tail}\subset A_{\rm ent}$,
\[
 \Real\sum_{t\in A_{\rm tail}}\sum_{p,q\in A_{\rm ent}^{d-1}}J_d((p,t),(q,t))\le\Bigl(\prod_{i<d}c_i\Bigr)\Bigl[B_0+\sum_{i<d}\frac{(e_i+e_i')G_i}{\prod_{j<i}c_j}\Bigr].
\]
Nonnegativity of $F_i$ holds if the matrices $(J_{i+1}(p,q;x))_{p,q}$ are positive semidefinite, and lower semicontinuity holds if their entries are continuous at the samples. Entrywise products of positive semidefinite matrices are positive semidefinite.
\end{proposition}

\begin{proof}
(a) Let $m$ be the probability Haar measure on $Q=X/\Lambda$ and put $P(\bar x)=\sum_{\lambda\in\Lambda}F(x+\lambda)$. By Tonelli, $\int P\,dm=v_\Lambda^{-1}\int F$ and $\int P\bar\xi\,dm=v_\Lambda^{-1}\widehat F(\xi)$. Fix a neighbourhood $U$ of $0$ in $Q$. By separation and compactness of $Q\setminus U$ there are characters $\xi_1,\dots,\xi_h$ and $\delta>0$ with $\max_j|\xi_j-1|\ge\delta$ off $U$. Put $P_0=\prod_j(1+\Real\xi_j)/2$. Then $0\le P_0\le1$ and $P_0(0)=1$, and since $|z-1|^2=2-2\Real z$ on the circle, $P_0\le1-\delta^2/4$ off $U$. The trigonometric polynomials $K_L=P_0^L/\int P_0^L$ are therefore nonnegative and of mass one, their Fourier coefficients have modulus at most $1$, and their mass off $U$ tends to $0$. Hence $\int K_LP\,dm\le v_\Lambda^{-1}(\int F+e)$ for every $L$. Now fix a finite $V_0\subset V$ and $\epsilon>0$. By lower semicontinuity there is a neighbourhood $U$ of $0$ on which $P\ge\sum_{V_0}F-|V_0|\epsilon$. Letting $L\to\infty$, then $\epsilon\to0$, and taking the supremum over $V_0$ proves (a).

(b) Put $S_0=\Real J_0$ and $S_i=\Real\sum_t\sum_{p,q\in A_{\rm ent}^{i-1}}J_i((p,t),(q,t))$. Sampling gives $S_{i+1}=\sum_tF_i(j_i(t))$, so by (a) $S_{i+1}\le c_i(\int F_i+e_iG_i)$. Now $\int F_i=\Real\sum_{p,q}J_i(p,q)$ is $S_i$ plus the terms with different last entries, which total at most $e_i'G_i$. Hence $S_{i+1}\le c_i(S_i+(e_i+e_i')G_i)$, and iterating gives the bound. Restricting $t$ to $A_{\rm tail}$ only drops nonnegative samples. The sum of the entries of a positive semidefinite matrix is its quadratic form at the all-ones vector. Tensoring Gram vectors represents an entrywise product.
\end{proof}

We now specialise to the floor forms of \S\ref{ch5:sec-floor}. Let $E/F$ be unramified at finite places, $\varrho\ge59$, $f\ge k\ge1000(2n)^9$, $f\le2^n$, $b\ge\max(2000,4r,f,2n)$ and $b^6\le2^\varrho$. Assume $M\le b^{23}$, $N\le b^{60n}$ and $V_f\ge b^{-f}$, and let $1\le|\kappa_v|=M|\phi_v(\delta)|/(2\pi)\le b^{23}$. Put $u_{v,a}=|\kappa_v|^{2(n-a)}/N$, $X_v=|\kappa_v|^{2\varrho+1}/(MN)$, $c_a=V_f\prod_vu_{v,a}^{-2}$, $c_G=2^{-n}\operatorname{area}(S^{2k-1})$, $\Theta=\frac{c_G}2(k-1)!\pi^{2\varrho k}$ and $C_{\rm dec}=\prod_v\Theta X_v^{k-n^7}$.

\begin{theorem}[The mixed sieve]\label{ch5:thm-mixed}
At each real place $v$ let $F_v$ be a packet as in Theorem~\ref{ch5:thm-realfloor}, of formal degree $e_v$. Let $J$ be a finite set of finite places containing those dividing $MN\operatorname{disc}E$. At each $w\in J$ take the finite data of Theorem~\ref{ch5:thm-finfloor} with $s_*=k-3n-1$, built from a self-dual lattice $L_w$ of $A_w^k\oplus A_wz_N$ in which $z_N$ is primitive, and from the character $\psi_w$ obtained from the trace pairing divided by $\delta$. On a set $J_*$ of split places of residue size at least $b^{10}$, the level is the fixer of prescribed vectors. Let $A_{\rm ent}\subset E^\times$ be a finite set of $J$-units. For heads $p,q$ of length $j\le\varrho$ put $p^{(v)}=(u_{v,a}\phi_v(p_a))_a$ and
\[
 L_j(p,q)=\prod_vJ^{\R}_{j,v}(p^{(v)},q^{(v)};1)\prod_{w\in J}J_{j,w}(p,q;1),
\]
\[
 L_n((p,t),(q,t))=\prod_v\bigl\langle\Xi_{p^{(v)}}(u_{v,n}\phi_v(t)),\Xi_{q^{(v)}}(u_{v,n}\phi_v(t))\bigr\rangle_\HS\;j^{\rm fin}_{p,q}(t).
\]
Here $J^{\R}$ is the linear-first real floor form, and $\Xi_p(t)=\frac{\sqrt{c_G}}{d_B}(|t|^2-1)^{(k-1)/2}\prod_i|p_i|^{r_{i+1}}\int W(y)W((w_p\ell_t)^{-1}y)^*\,dy$ is the normalised top orbital vector, where $\ell_t z=\sqrt{|t|^2-1}\,x_1-tz$. The function $j^{\rm fin}_{p,q}$ is the density in the last entry of the Gram form of the finite orbital matrices on the quadric $\{h(e,e)=-N\}$. Then for every $A_{\rm tail}\subset A_{\rm ent}$,
\[
 \Real\sum_{t\in A_{\rm tail}}\sum_{p,q\in A_{\rm ent}^\varrho}L_n((p,t),(q,t))\le\Bigl(\prod_{a=1}^nc_a\Bigr)\Bigl[\prod_v\frac{1+b^{-10}}{e_v}\,(1+b^{-6})b^{-6k|J_*|}+b^{2403n^9f}C_{\rm dec}\Bigr].
\]
\end{theorem}

\begin{proof}[Sketch]
Apply Proposition~\ref{ch5:prop-poisson}(b) with $d=n$. The $i$-th sample group is $X_i=\C^f\times\prod_{w\in J}A_w$, and $\Lambda_i$ is the image of the $J$-integers under $x\mapsto((u_{v,i+1}\phi_v(x))_v,(x)_w)$. By the self-duality of $\mathbb A_E/E$ under the trace character (Weil, \emph{Basic Number Theory}, Ch.~IV and VII; Tate's thesis)\cite{Tate67}\cite{Wei74}, $\Lambda_i$ is cocompact with $c_i$ replaced by $c_{i+1}$. Its characters are indexed by $J$-integers $y$, with real frequencies $2\pi\mathrm i\phi_v(y)/(\phi_v(\delta)u_{v,i+1})$ and finite components $\psi_w(y\,\cdot)$, and they separate points. On the lower floors the descent identities are Theorems~\ref{ch5:thm-realfloor}(3) and \ref{ch5:thm-finfloor}(4), combined by Fubini.

At the top floor, the Gram integral of $\Xi_p$ over the last real entry returns $J^{\R}_\varrho$. At $w$, by Jacobowitz's structure theorem for unimodular hermitian lattices (\emph{Amer.\ J.\ Math.}~84, 1962)\cite{Jac62}, $L_w$ has a basis of $k-1$ orthonormal vectors and a hyperbolic pair $e,e^*$ with $z_N=e^*-\tau Ne$. The floor-$\varrho$ section measure is the lift of the coarea measure on the quadric, and this lift exists because the orbit of $z_N$ has full measure. With the self-dual middle lattice, the coarea measure is the top transition measure with constant $c_{\rm top}=N^f/V_f^k$. The finite section measures satisfy the hypotheses of Theorem~\ref{ch5:thm-finfloor}: the groups are unimodular, the measures are $\sigma$-finite, and Haar measure is their image.

The real top vectors are continuous in the pivots. The finite top density is positive semidefinite and locally constant in the pivots, so the mixed top matrices are positive semidefinite. Integrating suffixes preserves positivity and lower semicontinuity, by Tonelli and Fatou. A head has a nonzero row only if its prefix products $D_a$ are integral with $|\phi_v(D_a)|\le b^{135n^2}$. Weight these retained heads by $\prod_{a,v}\max(1,|\phi_v(D_a)|^{-1})^{n^6}$ and give all other heads weight zero.

The Fourier coefficient of $F_i$ at $\chi_y$ is a product of weighted local forms. Theorem~\ref{ch5:thm-realfloor}(2) bounds the real factors, and Theorem~\ref{ch5:thm-finfloor}(2),(3) bounds the product of finite factors with capped frequencies. The same bounds, with $\xi=(p_i^{-1}-q_i^{-1})/M$, handle unequal last entries. Summing over $y$ and over the retained heads gives $(e_i+e_i')G_i\le b^{2402n^9f}C_{\rm dec}\prod_{j\le i}c_j$. Finally, $B_0$ is $\prod_v(1+b^{-10})/e_v$ from Theorem~\ref{ch5:thm-realfloor}(1) times the finite bottom mass $(1+b^{-6})b^{-6k|J_*|}$.
\end{proof}

\begin{theorem}[The open-link estimate]\label{ch5:thm-hop}
Keep the hypotheses of Theorem~\ref{ch5:thm-realise}, and assume $E/F$ is unramified at finite places, $b^6\le2^\varrho$, $f\le2^n$, and that the real packets satisfy Theorem~\ref{ch5:thm-realfloor}. Then
\[
 V_U^{-2}\sum_{c,c',\,s\in\Omega}\sum_U\|A^\circ(\mathcal T_U;c,s,c')\|_\HS^2\le(1+b^{-4})b^{-6ka}D_{\rm main},
\]
and consequently $\beta(\Omega)\le(1+4b^{-4})b^{-6ka}D_{\rm main}$. This is \textup{(H$_{\rm op}$)} with $\lambda=b^{6k}$, $\mu=D_{\rm main}$, $\eta=b^{-4}$.
\end{theorem}

\begin{proof}
\emph{Blocks.} For $s\in\Omega$ every term $g$ has $D_j(g)\ne0$ for $j\le\varrho$, so $g=u\,w(p)\,\sigma\,u'^{-1}$ by Proposition~\ref{ch5:prop-opencell}. Since $w(p)$ carries $U$ to the opposite unipotent, $U\cap gUg^{-1}=1$, so the characters agree automatically and $gA\ne A$. The link determines $\sigma$. All contributing pivots and $t=h(z_N,\sigma z_N)$ lie in the finite set $\mathcal H$. Choose $J$ once to contain the places dividing $MN\operatorname{disc}E$, all nonstandard lattice places and every place where any entry of $\mathcal H$ is a nonunit. Outside $J$, integral elimination gives $h_c^{-1}w(p)\sigma_fh_{c'}\in K$ locally for every contributing term. Proposition~\ref{ch5:prop-klfactor} gives the block $\sum_{p\in\mathcal H^\varrho}\Kl_J(x_p,k)J_\infty(w(p)\sigma)$. Grouping by $t$, the left side is $V_U^{-2}\sum_tS(t)$.

\emph{Weights.} Put $r'_{a-1}=k+2(n-a)-1$, $t_v=\phi_v(t)/N$, and
\[
 \lambda_p=m_Z^{-1/2}\prod_{w\in J}\prod_{a\le\varrho}|p_a|_w^{r'_{a-1}/2},\quad
 \rho_p(t)=\prod_v\frac{\sqrt{c_G}(|t_v|^2-1)^{(k-1)/2}}{d^B_v}\prod_{a\le\varrho}|u_{v,a}\phi_v(p_a)|^{r'_{a-1}}.
\]
The entries of $p$ are $J$-units, so by the product formula $w(t)=\rho_p(t)\lambda_p$ does not depend on $p$.

\emph{Siegel's bound.} Fix a finite subfamily of the tuples with last entry $t$, and put $A_p=\rho_p(t)J_\infty(w(p)\sigma)$. The positive part $\omega_0$ of $\sigma z_N$ has $h(\omega_0,\omega_0)=(t\bar t-N^2)/N$. Siegel's formula in the form \eqref{ch5:eq-siegelentry} and the fibre comparison of \S\ref{ch5:sec-floor} then give
\[
 w(t)^2v_M^2|D_Z|\operatorname{vol}(H_J\cap K_{MJ})\,S(t)\le(1+b^{-6})|\mathrm{Cl}|\,\mathrm{rd}^{f/2}\prod_v\frac{\pi^k}{(k-1)!}\Bigl(\frac{|\phi_v(t)|^2-N^2}N\Bigr)^{k-1}\sum_{p,q}\langle A_p,A_q\rangle\sigma_\beta(D_{pq}).
\]
The right side does not depend on the subfamily, so we may pass to the supremum; in particular $S(t)<\infty$.

\emph{Identification.} At $v$ the scaled image of $w(p)\sigma$ is $w_{p^{(v)}}\ell_v$ with $h(z,\ell_vz)=t_v$. Hence $A_p=\bigotimes_v\Xi_{p^{(v)}}(t_v)$, up to unitaries that do not affect Gram matrices. On the finite side, $\operatorname{Tr}_{E/\Q}(y)-\sum_\ell\{\operatorname{Tr}_\ell(y)\}_\ell$ is an integer, and local traces outside $J_E$ are integral. Hence the global trace character is $\prod_{w}\psi_w(\cdot/M)$, so $\xi_J=\prod_w\xi_w$ and $j^{\rm fin}_{p,q}=c_{\rm top}\sigma_\beta(D_{pq})$. With $A_{\rm ent}=\mathcal H$ this gives $\sum_{p,q}\langle A_p,A_q\rangle\sigma_\beta(D_{pq})=c_{\rm top}^{-1}\sum_{p,q}L_n((p,t),(q,t))$.

\emph{Constants.} We use $(|\phi_v(t)|^2-N^2)/N=N(|t_v|^2-1)$, $m_Z=v_M^2|D_Z|/f_U^2$ and $f_U=M^{-fD_U}$. We also use $f_U^{-1}\operatorname{vol}(H_J\cap K_{MJ})^{-1}=|R|$, which holds because at a split pair each component is the inverse adjoint of the other. Together these give
\[
 S(t)\le(1+b^{-6})\frac{S_S}{r_{\rm amp}^2}\Real\sum_{p,q}L_n((p,t),(q,t)),
\]
where $S_S=|R|M^{fD_U}|\mathrm{Cl}|\bigl(\pi^k/((k-1)!N^k)\bigr)^f\mathrm{rd}^{f/2}V_f^k$, $\Lambda_*=\prod_{v,a}u_{v,a}^{k+2(n-a)}$ and $r_{\rm amp}^2=c_G^f(\Lambda_*/(d_BS_0))^2$.

\emph{Summation.} Summing over $t$ and applying Theorem~\ref{ch5:thm-mixed} with $|J_*|=a$ bounds $\sum_tS(t)$ by $(1+b^{-6})S_Sr_{\rm amp}^{-2}\prod_ac_a$ times the bracket there. The error term rests on two sums. The rational frequency sum satisfies $\sum_{y\in E^\times}\mathrm Nd_y^{-3}\prod_v\max(1,|\phi_v(y)|)^{-6}\le10^{4f}$, and its weighted variant with $m_J(y)^{-L/2}\prod_v|c_v\phi_v(y)|^{-L}$ costs $(10^4B^6)^f\prod_v|c_v|^{-L}$. For $H=b^{135n^2}$, the retained heads of length $i$ number at most $(4H+2)^{2fi}$, each of weight at most $H^{ifn^6}$. Both sums are absorbed in $b^{2403n^9f}$.

It remains to compare constants. The class unipotent covolume is exactly
\[
 V_U=\Lambda_*^{-1}(M^{D_U}/N^k)^fV_f^{-\varrho(k+\varrho)}\bigl(|\operatorname{disc}E|/|\operatorname{disc}F|\bigr)^{\varrho/2}.
\]
Combined with the class count and the mass comparison of Theorem~\ref{ch5:thm-realise}, it gives $S_S\prod_ac_a/r_{\rm amp}^2\le(1+b^{-9})D_{\rm main}V_U^2\prod_ve_v$ and $S_SC_{\rm dec}\prod_ac_a/r_{\rm amp}^2\le b^{n^9f}d_BD_{\rm id}V_U^2$. Since $d_B\le b^{2kf}$, $D_{\rm main}\ge b^{11kf}D_{\rm id}$ and $k\ge1000(2n)^9$, the error term is at most $b^{-10}b^{-6ka}D_{\rm main}V_U^2$. Also $(1+b^{-10})^f\le1+b^{-9}$. Hence
\[
 V_U^{-2}\sum_tS(t)\le\bigl((1+b^{-6})^2(1+b^{-9})^2+(1+b^{-6})b^{-10}\bigr)b^{-6ka}D_{\rm main}\le(1+b^{-4})b^{-6ka}D_{\rm main}.
\]
The second assertion now follows from Theorem~\ref{ch5:thm-realise}(3).
\end{proof}
\section{Proof of Theorem B and the rows of the LP interface}\label{ch5:sec-proofB}
\providecommand{\HS}{\mathrm{HS}}
\providecommand{\Fix}{\mathrm{Fix}}
\providecommand{\Op}{\mathrm{Op}}
\providecommand{\ILP}{I_{\rm LP}}

We now apply the results of this chapter to the data of Chapter~3. Throughout, $x$ is large in terms of $q_0,d,\epsilon$. We fix an admissible tuple $(T,p_0,p_1,\alpha)$ and put $M=p_0p_1$. Let $\kappa(\sigma)=b$ for $\sigma\in T$ and $\kappa(\sigma)=a/x_1$ otherwise. Let $a_\sigma=a$ for $\sigma\in\Phi_a$ and $a_\sigma=0$ otherwise, and put $d_B=\prod_\sigma\binom{a_\sigma+k-1}{k-1}$. The level prime $N\equiv1\pmod{q_2^2}$ satisfies $\lambda<\log N\le\lambda+\sqrt L$, where
\[
 \lambda=\frac mf\sum_\sigma\log\kappa(\sigma)+(m-1)\log\frac{M\,\mathrm{rd}}{2\pi}-\tfrac{15}2L .
\]
The level group is $\mathcal G=K/K_M=G_0\times G_1$, where $G_i$ is the product of the groups $\GL_r(\mathsf k_w)$ over the $f$ chosen primes $w$ above $p_i$.

\begin{theorem}[Gram estimates at the admissible levels]\label{ch5:thm-gram}
Such primes $N$ exist. For the level lattice described below, the real packets of Theorem~\ref{ch5:thm-packet} attached to the discrete series $\pi_\sigma$ described below, and $D_{\rm full}=Cd_B=\dim S_0$, $D_{\rm main}=D_{\rm full}^2/(d_\pi^cm_r)$, all hypotheses of Theorems~\ref{ch5:thm-realise} and~\ref{ch5:thm-hop} hold. Consequently:
\begin{enumerate}
\item $b^{11kf}D_{\rm id}\le D_{\rm main}\le(M/b^6)^{kf}D_{\rm id}$;
\item $\sum_{s\in\Omega_i}\|P_s-r(s)\|_\HS^2\le b^{-12}D_{\rm id}$ for $i=0,1$, and $\|P^*P-1\|_\HS^2\le b^{-12}D_{\rm full}$. Moreover $P_{st}=P_sr(t)$ and $\rho(t)P=Pr(t)$ for $t\in R$;
\item $\beta$ is of positive type, $\beta\le2D_{\rm full}$, and $\beta(\Fix(\mathcal W,\mathbf v))\le b^{-6kf}D_{\rm main}$;
\item $\beta(\Fix(A,\mathbf v)\cap\Op)\le(1+4b^{-4})b^{-6k|A|}D_{\rm main}$ for every set $A$ of chosen primes above $p_0$.
\end{enumerate}
\end{theorem}

\begin{proof}
\emph{Sizes and the field.} We have $r\le3x^5$, $m\le2\sqrt x$, $\log b>x^\epsilon$ and $f\le q_1\le x^{12}$. Hence $b\ge\max(2000,4r,f,2n)$ and $b^{20}\le M\le b^{22}$. Lemma~\ref{ch3:lem-field-bounds} gives $(200fk\,\mathrm{rd})^{1000}\le b$, so $1\le\mathrm{rd}\le b$. It also shows that $N,p_0,p_1$ split completely in $E$. By Lemma~\ref{ch3:lem-field-units}, $E/F$ is unramified at every finite place and has a trace-one integer $\tau_0$. Once $\lambda\ge\sqrt L$ (see (i) below), Lemma~\ref{ch3:lem-auxiliary-primes} supplies $N$, and $N\ge b^{20}>p_i$.

\emph{The level lattice.} Away from $N$ the lattice $\widehat\Lambda$ is the integral span of the basis. At a place above $N$ the algebra $E\otimes F_v$ splits as $F_v\times F_v$, with ring of integers $\mathcal O\cong\Z_N$. In the coordinates $x_1,\dots,x_k,z_N$ the two components are paired by $x^{\mathsf T}Dy$, where $D=\diag(1,\dots,1,-N)$. In the plus component we take $L_+=\mathcal Ox_1+\dots+\mathcal Ox_k+\mathcal Oz_N+\mathcal ON^{-1}(x_1+z_N)$, and in the other component its dual. Then $\widehat\Lambda$ is self-dual, and reduction at the chosen primes maps $K$ onto $\prod_w\GL_r(\mathsf k_w)$ with kernel $K_M$. On the conjugate component an isometry acts by the inverse adjoint, so congruence at the chosen primes is the same as congruence modulo $M$.

The positive level $H(\mathbb A_{F,f})\cap K_M$ fixes a nonzero vector modulo $N$ at each place above $N$, which gives index $N^k-1$. This level is free: a rational stabiliser of a positive lattice is finite, and $1+p_i\Mat_k(\Z_{p_i})$ is torsion free. The unipotent group has $D_U=\varrho(2k+2\varrho+1)$ free entries. Hence
\[
 C=H_0(N^k-1)^fm_k,\qquad|R|=H_0M^{fD_U},\qquad H_0=\textstyle\prod_i|\GL_k(\mathbb F_{p_i})|^f .
\]
The class lattices $\Lambda_c=V\cap h_c\widehat\Lambda$ have completion $h_c\widehat\Lambda$, by the Chinese remainder theorem. They are self-dual, their hyperbolic planes split off, and $z_N$ is primitive in the middle summand. So the class unipotent groups have a common covolume $V_U$. Counting the sublattices of $\Lambda_c\cap X_0$ by discriminant, using $N\le b^{60n}$, gives the class-averaged lattice bound of Theorem~\ref{ch5:thm-offbessel} with $\tau_b=b^{kf/4}$.

\emph{Proof of (i).} The class formulas give
\[
 \frac{D_{\rm main}}{D_{\rm id}}=\frac{(N^k-1)^fm_kd_B}{M^{fD_U}m_rd_\pi^c}.
\]
Siegel's mass formula gives the ratio of successive definite masses: for $j\ge3$,
\[
 \log\frac{m_{j+1}}{m_j}=f\bigl[(j+\tfrac12)\log\mathrm{rd}+\log j!-(j+1)\log2\pi\bigr]+\varepsilon_j,\qquad|\varepsilon_j|\le8f2^{-j}.
\]
Summing over $k\le j<r$ determines $m_r/m_k$, and Weyl's formula determines $d_\pi^c=\prod_\sigma\prod_{i<j}(\lambda_{\sigma,i}-\lambda_{\sigma,j})/(j-i)$. The definition of $\lambda$ is designed to balance $kf\log N$ against these quantities and $M^{fD_U}$. A direct computation then gives $\sqrt L\le\lambda$, $\log N\le60nL$ and (i).

For the frame-coarea Haar measure the formal degree is $e_\sigma=(2^nV_k/V_r)\,e_\sigma^c$, where $V_j=\prod_{l\le j}2\pi^l/(l-1)!$. Moreover $\prod_v|M\phi_v(\delta)/2\pi i|=(M\,\mathrm{rd}/2\pi)^f$. Hence the constants in the mass comparison of Theorem~\ref{ch5:thm-offbessel} are exactly those of $D_{\rm main}$ and $D_{\rm id}$.

\emph{Real places.} Let $\pi_\sigma$ have Harish-Chandra parameter
\[
 \lambda_{\sigma,i}=k/2-1-i\ \ (i<k-1),\qquad\lambda_{\sigma,k-1+j}=-\kappa(\sigma)-(j+1)2r^8\ \ (j<m).
\]
It exists by Harish-Chandra's parametrisation \cite[\S41, Theorem~16]{HC66b}. Apply it to $\mathrm{SU}(k+\varrho,\varrho+1)$, whose half-sum of positive roots is integral because $r$ is odd. Then tensor with $u\mapsto u^{\sum_i\lambda_{\sigma,i}}$ on $\Un(1)$; the product is trivial on the kernel of multiplication, so it descends to $\Un(k+\varrho,\varrho+1)$.

The opposite-sign gaps exceed $9r^2+3r^3f>2(r-1)n$. So the coefficient of $\pi_\sigma$ is integrable by Proposition~\ref{ch5:prop-decay}, and Theorem~\ref{ch5:thm-packet} applies. We check its hypotheses in degree $0$ for $\kappa=b$ and in degree $a$ for $\kappa=a/x_1$. The only hypothesis involving the degree, $3B+a\le b^2$, survives when the degree decreases, and $T\cap\Phi_a=\emptyset$. The dimension bound of that theorem gives $d_B\le b^{2kf}$.

\emph{Finite places.} For large $x$ we have $b^6\le2^\varrho$, $f\le2^n$ and $f\ge k\ge1000(2n)^9$. Use the common set $J$ of the proof of Theorem~\ref{ch5:thm-hop}. At $w\in J$ the middle summand $L_w$ is self-dual and $z_N$ is primitive in it. The trace pairing divided by $M\delta$ has the local integers times $M$ as its annihilator, so the local Bessel character is trivial on the principal congruence subgroup.

The choice $s_*=k-3n-1$ is admissible in Theorem~\ref{ch5:thm-finfloor}. Indeed $s=k-2\varrho-4\ge3000\varrho^3$, and $\mathsf E=2\varrho(k+2\varrho-s_*)=10\varrho^2+8\varrho$, so $s_*\ge16\varrho(20\varrho^2+16\varrho+1)=16\varrho(2\mathsf E+1)$. At a marked place the residue field has $p_0\ge b^{10}$ elements. The fixer is imposed on the component carrying the prescribed vector, and inverse adjointness forces the other component.

\emph{Conclusion.} Theorem~\ref{ch5:thm-realise} now gives (ii) and (iii), and Theorem~\ref{ch5:thm-hop} gives (iv). The covariance in (ii) is part of Proposition~\ref{ch5:prop-unfold}.
\end{proof}

\begin{theorem}[Theorem B at the admissible levels]\label{ch5:thm-B}
Take $S=S_0$ as the full source, let $Y$ be the span of the $\rho(g)P(S)$ and put $p_{\rm good}=\rho(z_0)\rho(z_1)$. Let $V$ be the image under $p_{\rm good}$ of the full level-$K_M$ coefficient-line space for $\bigotimes_\sigma\pi_\sigma$, and put $D=\dim V$. On $Y+V$, $p_{\rm good}$ is the orthogonal projection onto the $\rho(\mathcal G)$-stable space $V$, and
\[
 1\le D\le|\mathcal G|\,d_\pi^c\,m_r .
\]
There is $t\subset\mathcal G$ with
\[
 |t|\,D_{\rm full}\le5D\log(1+2b^2),\qquad\dim\sum_{g\in t}\rho(g)p_{\rm good}P(S)\ge(1-96b^{-4})D .
\]
\end{theorem}

\begin{proof}
\emph{The hypotheses of Theorem~\ref{ch5:thm-few}.} We apply that theorem to $T=Y+V$, $T_0=V$ and $B=P$. Both summands are stable and finite-dimensional by the argument below. Since $Y$ lies in the coefficient-line space, $p_{\rm good}Y\subset V$, so $p_{\rm good}T=V$. Enlarging the target leaves $P^*\rho(g)P$ and $\|(1-p_{\rm good})P\|_\HS$ unchanged. Hypothesis (D) holds with $e_1=b^{-6}$, by Theorem~\ref{ch5:thm-gram}(ii).

For (Bad) we use Proposition~\ref{ch5:prop-bad}(b) with $z'_i=1-z_i$, which is supported on $N_i=\ker(\mathcal G\to G_{1-i})$. If $h$ is the identity at the chosen primes above $p_{1-i}$, then $\tr r(h)=D_{\rm full}\psi_U(h)$, where $\psi_U$ is the finite Bessel character. Its conjugacy mean $\psi_U^\natural$ satisfies $\sum_s|\psi_U^\natural(s)|^2\le2$. Since $z'_i$ is central and $\sum_h|z'_i(h)|^2=z'_i(1)\le b^{-8}/2$ by \eqref{ch5:eq-badmass}, the Cauchy--Schwarz inequality gives $|m_{z'_i}|\le D_{\rm full}\sqrt{2z'_i(1)}\le b^{-4}D_{\rm full}$. Since $RN_i=\Omega_{1-i}$, part (ii) gives $\mathrm{Err}_{N_i}\le b^{-12}|R|D_{\rm full}$. Hence $e_2=2b^{-4}+2b^{-6}$.

For (SM), apply Theorem~\ref{ch5:thm-fixers} with $\lambda=b^{6k}$, $\mu=D_{\rm main}$ and $\eta=b^{-4}$. With $d=r$, $h=\varrho$ and the split frames of \S5.3, the determinants in (NO) are the reductions of $D_l(g)$, and inverse transpose identifies the opposite fixer. The numerical condition on $\eta$ holds because $b^{10}\le p_0\le b^{11}$ and $k\ge1000m^9$. Parts (iii) and (iv) of Theorem~\ref{ch5:thm-gram} give (H$_{\rm all}$) and (H$_{\rm op}$). Thus $\beta(\mathcal G)\le(1+6b^{-4})D_{\rm main}$, giving (SM) with $e_3=6b^{-4}$ by the bound for $D$.

Then $\delta=6b^{-4}<1/16$, and $\|p_{\rm good}P\|_\HS^2\ge(1-2b^{-4}-3b^{-6})D_{\rm full}>0$, so $D\ge1$. Theorem~\ref{ch5:thm-few} gives missing share at most $16\delta=96b^{-4}$ within the stated budget, since $\frac52(1+\log\frac{b^4}{96})\le5\log(1+2b^2)$.

\emph{Equal multiplicities.} Poincar\'e series are continuous, the Petersson form is definite on $Y$, and each of them is fixed by the real projector $\prod_\sigma d_\sigma\overline{c_\sigma}$. Hence $Y$ embeds into $L^2(G(F)\backslash G(\mathbb A_F))^{K_M}$, intertwining $\rho$ with right translation.

By Proposition~\ref{ch5:prop-labels}, $z_0z_1=\sum_{c,c'}e_{c,c'}$ is a sum of orthogonal idempotents. Each summand has, at some chosen prime $w$, the factor of a cuspidal representation of $\GL_r(\mathsf k_w)$. At $v_w$ the group $G(F_v)$ is $\GL_r(F_v)$, and $K_v$ is identified with $\GL_r(\mathcal O_v)$.

Take for $G'$ the unitary group of $E^r$ with the standard form, at the stabiliser of $\widehat{\mathcal O}_E^r$. At every finite place the two self-dual lattices are isometric. At split places this is elementary. At inert places it holds by Jacobowitz's classification [Hermitian forms over local fields, \S7]\cite{Jac62}. The level $K_M$ is free on $G'$, because $1+p_0\Mat_r(\Z_{p_0})$ is torsion free. Moreover the opposite-sign gaps are at least $r$.

Each cuspidal factor kills constant terms, so $V$ is cuspidal. By Schur orthogonality the real projector selects one line in each copy of $\bigotimes_\sigma\pi_\sigma$ and vanishes on the other real types. Thus $D=\dim (z_0z_1)T_Y$ in the notation of Theorem~\ref{ch5:thm-em}, which gives $D\le|\mathcal G|\,d_{\rm Fr}\,\mathrm{mass}(X_0)$. By Weyl's dimension formula $d_{\rm Fr}=d_\pi^c$, and $\mathrm{mass}(X_0)=m_r$.
\end{proof}

The rows of the LP interface are taken from these translates. To have integrality, the source is replaced by a subspace $S_r$.

\begin{proposition}[Rows from a large subspace]\label{ch5:prop-rows}
Let $S_r\subset S$ have $(1-\kappa)D_{\rm full}\le D_X:=\dim S_r\le D_{\rm full}$, and let $\mathrm{Spn}$ span $S_r$. There are linearly independent $y_1,\dots,y_n\in V$ and elements $s_j\in t$ with the following properties: $y_j\in\rho(s_j)p_{\rm good}P(\mathrm{Spn})$; each block $J_s=\{j:s_j=s\}$ has at most $D_X$ elements; and
\[
 n\ge\bigl(1-96b^{-4}-5\kappa\log(1+2b^2)\bigr)D .
\]
If $\kappa\log(1+2b^2)\le b^{-4}$, then $n\ge1$. Moreover $\tilde n=D-n$ satisfies \textup{(Sh)} $\tilde nb^2\le4D$ and \textup{(L1)} $D\le2n$.
\end{proposition}

\begin{proof}[Sketch]
Write $S=S_r\oplus C$. The images of $C$ under the translates in $t$ have total dimension at most $|t|\kappa D_{\rm full}\le5\kappa\log(1+2b^2)D$. Now go through $t$ in turn. At each $s$, extract from $\rho(s)p_{\rm good}P(\mathrm{Spn})$ a basis modulo the span already built; this adds at most $\dim S_r\le D_X$ rows. Finally $101b^{-2}\le4$ because $b\ge18480$.
\end{proof}

\begin{corollary}[Short ramified sources]\label{ch5:cor-ramified}
We have $D_{\rm full}=D_X^0=\dim\mathcal S_0$ and $D_X=\dim S_r=\dim\mathcal S$ for the ramified image. Hence $|t|D_X\le|t|D_{\rm full}\le5D\log(1+2b^2)$. With $\kappa=f/(N-1)$, the rows of Proposition~\ref{ch5:prop-rows} from the spanning set of Proposition~\ref{ch3:prop-initial-forms} satisfy
\[
 \dim\sum_{g\in t}\rho(g)p_{\rm good}P(S_r)\ge n\ge(1-144b^{-4})D,
\]
together with \textup{(Sh)} and \textup{(L1)}. This completes the proof of Theorem~\ref{ch3:thm-B}.
\end{corollary}

\begin{proof}[Sketch]
Compute the level $H(\mathbb A_{F,f})\cap K_M$ place by place. At the chosen primes it is the principal congruence condition. At the place $w$ above $N$ it is the condition $ue_1\equiv e_1\pmod{\bar w}$, because $L_+\cap X=\mathcal O^k$ and $L_-$ is dual to $L_+$. The rational permutation exchanging $x_1$ and $x_k$ conjugates this level onto the source level of Chapter~3, where the condition reads $ue_k\equiv e_k$. So the two class numbers agree.

Counting by stars and bars, the index set has $\prod_{\tau\in\Phi_a}\binom{a+k-1}{k-1}=d_B$ elements. Thus $D_{\rm full}=Cd_B$. Proposition~\ref{ch3:prop-initial-forms} gives $(1-\kappa)D_{\rm full}\le D_X\le D_{\rm full}$. Since $N\ge b^{20}$ and $2f\le b$, restriction costs at most $5\kappa\log(1+2b^2)\le5b^{-18}$. The missing share is therefore at most $96b^{-4}+5b^{-18}\le144b^{-4}$, as required in \eqref{ch3:eq-B-translates}.
\end{proof}

For (L3) we use the places $\iota=(\ell,i)\in\Places$, the twists $\theta$ allowed at $\ell$, and the sets $\Lambda_{\theta,\iota}\subset\Qb^{N_r}$ of Proposition~\ref{ch3:prop-twisted}. For $z\in\Qb^\times$ put $\gamma_\ell(z)=\max_{\ell(\iota)=\ell}\log|z|_\iota/\log\ell$ and $\mathrm{Hc}(z)=\sum_\ell\max(0,\lceil\gamma_\ell(z)\rceil)\log\ell$. A vector is \emph{$(\iota,\beta)$-small} if its coordinates are algebraic of $|\cdot|_\iota$ at most $\ell^{-\beta}$. It is \emph{$\iota$-integral} if it is $(\iota,0)$-small.

\begin{proposition}[Divisibility through the seesaw]\label{ch5:prop-seesaw}
Let $\mathrm{Th}_{\theta,\iota}\colon Y\to\C^{M_p}$ and $\mathrm{Bc}_{\theta,\iota}\colon S\to\C^{M_p}$ be linear maps, and let $\mathrm{Src}\subset S$. Assume:
\begin{itemize}
\item \textup{(Eqv)} $\mathrm{Th}_{\theta,\iota}\rho(g)=R_{g}\mathrm{Th}_{\theta,\iota}$ with $R_g$ $\iota$-integral;
\item \textup{(SS)} $\mathrm{Th}_{\theta,\iota}P=c_s\mathrm{Bc}_{\theta,\iota}$ on the $\Qb$-span of $\mathrm{Src}$, with $c_s\in\Qb^\times$;
\item \textup{(DivC)} for each family $(\varphi_k)_{k\in J}$ in $\mathrm{Src}$ and each $\iota$ there is one $w\in\Mat_J(\Qb)$ with $|\det w|_\iota\ge\ell^{-c_\ell}$ such that $\mathrm{Bc}_{\theta,\iota}(\sum_kw_{jk}\varphi_k)$ is $(\iota,\mathrm{dv}_\ell)$-small for every $j$ and every $\theta$ allowed at $\ell$.
\end{itemize}
Then $\mathrm{Th}_{\theta,\iota}\bigl(\sum_kw_{jk}\rho(s)p_{\rm good}P\varphi_k\bigr)$ is $(\iota,\mathrm{dv}_\ell-v_\ell(|\mathcal G|)-\gamma_\ell(c_s))$-small. Let $q\in\Q_{>0}$ and suppose $\mathrm{dv}_\ell\ge\mathrm{qexp}_\ell:=\log_\ell|q|_\iota$. Suppose also \textup{(LamInt)}: whenever $\mathrm{Th}_{\theta,\iota}(\sum r_kqy_k)$ is $\iota$-integral, $r\in\Lambda_{\theta,\iota}$. Then the block $J$ has an index certificate (defined below) of size $\delta_c+|J|(\log|\mathcal G|+\mathrm{Hc}(c_s))$, whenever $\sum_{\ell\in U}c_\ell\log\ell\le\delta_c$ for every finite set $U$ of primes.
\end{proposition}

\begin{proof}[Sketch]
Write $p_{\rm good}=\sum_g\mathrm{ep}(g)\rho(g)$. Each value $|\mathcal G|\mathrm{ep}(g)$ is a product of character values, which are sums of roots of unity, so it is an algebraic integer. Expand, apply (Eqv) to $sg$ and then (SS), and use the ultrametric inequality. Take $a_\ell=v_\ell(|\mathcal G|)+\max(0,\lceil\gamma_\ell(c_s)\rceil)$ and $u=\ell^{a_\ell}w$. Its rows work for every allowed twist by (LamInt), and $|\det u|_\iota\ge\ell^{-(c_\ell+|J|a_\ell)}$ gives the certificate exponent.
\end{proof}

Hypothesis (DivC) holds as follows. For fixed $\iota$, suppose the column chains for all allowed twists are small on one integral sublattice of colength at most $\lambda'$ in a lattice containing the source forms. Elementary divisors then give $w$ with $|\det w|_\iota\ge\ell^{-\lambda'/e}$, where $e$ is the ramification index, so $c_\ell=\lambda'/e$.

\begin{proposition}[Rational gauges]\label{ch5:prop-gauges}
Let $\Gamma=\Un_J(E)$, $G_f=\Un_J(\mathbb A_{F,f}\otimes E)$ and $U_1\trianglelefteq U\subset G_f\cap\GL_J(\widehat{\mathcal O}_E)$. Fix representatives $g_x$ of the finite set $\Gamma\backslash G_f/U_1$. Use lattice coordinates in an algebraic realisation of $\rho_\infty$ whose lattice is preserved at $\iota$ by rational elements integral above $\ell$. Each double coset contains an element $k_x=a_xg_x$, $a_x\in\Gamma$, whose components above $\ell$ are integral. The gauges $B_x=\rho_\infty(a_x)$ make $B_x\rho_\infty(\gamma)B_{x'}^{-1}$ $\iota$-integral whenever $g_x=\gamma g_{x'}u$ with $u\in U$. The gauged values satisfy $B_x\varphi(g_x)=\varphi(k_x)$. An algebraic form is $\iota$-integral if and only if all its gauged values are.
\end{proposition}

\begin{proof}[Sketch]
The elements $k_x$ come from weak approximation, Lemma~\ref{ch3:lem-unitary-approximation}. The element $\delta=a_x\gamma a_{x'}^{-1}=k_xu^{-1}k_{x'}^{-1}$ is rational and integral above $\ell$. Thus $\rho_\infty(\delta)$ preserves the specified lattice at $\iota$. By normality of $U_1$, right translation by $U/U_1$ acts on the gauged values through block permutations with $\iota$-integral blocks. So every row lift that is an equivariant map into forms followed by gauged values satisfies (Eqv).
\end{proof}

A nonempty set $J\subset\{1,\dots,N_r\}$ has an \emph{index certificate of size $\delta$} if there are $e_\ell\ge0$ with $\sum_\ell e_\ell\log\ell\le\delta$ and, for each $\iota$, a matrix $u\in\Mat_J(\Qb)$ with $|\det u|_\iota\ge\ell^{-e_\ell}$ whose rows, extended by zero, lie in every $\Lambda_{\theta,\iota}$ with $\theta$ allowed at $\ell$. For $J=\{1,\dots,n\}$ this is Condition~\ref{ch3:cond-index} of Proposition~\ref{ch3:prop-twisted}. Block-diagonal matrices show that certificates add over disjoint blocks.

\begin{theorem}[The index row \textup{(L3)}]\label{ch5:thm-L3}
Take the rows of Corollary~\ref{ch5:cor-ramified}. Assume the hypotheses of Proposition~\ref{ch5:prop-seesaw} with $c_\ell=D_X\,\mathrm{err}_\ell$, together with \textup{(LamInt)} on every block, and assume
\[
 \sum_{\ell\in U}\mathrm{err}_\ell\log\ell+\mathrm{Hc}(c_s)\le faL^3\quad\text{for every finite set $U$ of primes.}
\]
Then $\log|\mathcal G|\le22r^2fL\le faL^3$. Every nonempty block has an index certificate of size $2D_XfaL^3$. Condition~\ref{ch3:cond-index} holds for $\{1,\dots,n\}$ with $\delta=D\,\ILP$, where $\ILP=10\log(1+2b^2)faL^3$.
\end{theorem}

\begin{proof}[Sketch]
We have $|\mathcal G|\le M^{r^2f}\le b^{22r^2f}$, and $198x^{10}\le xb$. Proposition~\ref{ch5:prop-seesaw} with $\delta_c=D_X(faL^3-\mathrm{Hc}(c_s))$ and $|J_s|\le D_X$ gives a certificate of size $D_X(faL^3+\log|\mathcal G|)$ for each block. Adding over the blocks and using $|t|D_X\le5D\log(1+2b^2)$ gives the total size.
\end{proof}

\providecommand{\citeneeded}[1]{\todo{Reference: #1}}
\providecommand{\gain}{\operatorname{gain}}
\providecommand{\loss}{\operatorname{loss}}
\providecommand{\Raw}{\mathrm{Raw}}
\providecommand{\vol}{\operatorname{vol}}
\providecommand{\Hom}{\operatorname{Hom}}
\providecommand{\tr}{\operatorname{tr}}
\chapter{Theorem C I: theta-lift triangles, supplementary rows and comparison pairings}\label{ch:6}

Theorem~\ref{ch3:thm-C} concerns the covolume of a lattice obtained by successive theta lifts. By Proposition~\ref{ch3:prop-twisted} the quantity to be estimated is the height of a family of ratios of Gram determinants. Our first task is to separate the contributions of the individual lifts. We arrange the lifts in a triangle and commute an adjoint through each successive square. An exchange identity for theta integrals computes the absolute values of the resulting constants. This gives the factorisation of the Gram determinant and identifies the precise ratios of special values that will be needed later.

The rows constructed in Chapter~5 occupy nearly all the available dimensions. We complete them by a second construction, in which two paths of theta lifts end on definite groups where their pairing can be estimated arithmetically. Finally we develop a method for comparing the Gram determinants of a single lift at different twists. Its essential ingredients are a pairing independent of the twist, separation by products of theta functions and a vanishing criterion for the complementary periods. Chapters~7 and~8 will supply the remaining arithmetic estimates and choose the twists simultaneously.

We retain the conventions of Chapters~2--5. Fix $x$ sufficiently large, an admissible tuple and a level prime $N$. In the notation of Definition~\ref{ch3:def-data},
\[
 k=r+1-m,\quad t=5r,\quad \cL=\log b,\quad a=xb,\quad
 \cE=fa\cL^4,\quad B_0=\frac{fa\cL^3}{mk},\quad \Hmain=mkU .
\]
Write $[V]=\Un(V)(F)\backslash\Un(V)(\mathbb A_F)$. We use counting measure on rational points, probability measure on compact real groups and the indicated volume-one finite levels. Inner products are conjugate-linear in the first variable. We use the arithmetic oscillator with $\delta=-1/\sqrt{-d}$, splitting character $\upsilon$ and $u=\upsilon|_{\Un(1)}$. Thus $\lambda^{\rm bc}(z)=\lambda(z/\bar z)$, and a pair of twists $(s,s')$ contributes $s(\det h)/s'(\det g)$.

Write $S_0$ for the fixed split marks, $Q_\xi$ for the additional marks of a twist and $R_\xi$ for the product of the residue rings at these marks. An admissible family chooses at each $\iota=(\ell,i)$ a twist $\xi(\iota)$ as in Definition~\ref{ch3:def-characters}, with all powers of exponents $1\le |a'|\le2m$ ramified at every additional mark. A simultaneous family will satisfy further arithmetic conditions on special values. Admissibility alone gives no such estimates. We include the trivial twist in $\cT$ throughout.

\section{The Gram determinant of a triangle}\label{ch6:sec-triangle}

\subsection*{Commuting descents}

Consider finite-dimensional inner product spaces $F_{i,n}$, $i,n\ge0$, $i+n\le m$, with arrows $a_{i,n}$ to the right and descents $d_{i,n}$ to the next row, as illustrated by
\[
\begin{array}{ccccccc}
 F_{0,0}&\longrightarrow&F_{0,1}&\longrightarrow&F_{0,2}
     &\longrightarrow&\cdots\ F_{0,m}\\
 &&\swarrow&&\swarrow&&\swarrow\\[-3pt]
 &F_{1,0}&\longrightarrow&F_{1,1}&\longrightarrow&\cdots&F_{1,m-1}\\
 &&&\swarrow&&\swarrow&\\[-3pt]
 &&F_{2,0}&\longrightarrow&\cdots&&\\
 &&&\ddots&&&
\end{array}
\]
Thus $d_{i,n}\colon F_{i,n+1}\to F_{i+1,n}$. Let $j_i\colon V\to F_{i,0}$ be isometries, $\dim V=D\ge1$, and let $s_i\colon F_{i,0}\to F_{i+1,0}$ be unitary with $s_ij_i=j_{i+1}$. For positive weights $w_0,\ldots,w_m$ put
\[
 C_{i,0}=1,\qquad C_{i,n+1}=w_na_{i,n}C_{i,n},\qquad
 U_i=a_{i,0}j_i,\qquad G_i=U_i^*U_i .
\]

Here are the adjoint conventions for the applications. For an integral arrow with kernel $K(g,h)$ the adjoint has kernel $\overline{K(g,h)}$ with the variables interchanged, by Fubini. In the oscillator this means conjugating the twists, passing to the opposite Hermitian form and transposing the Hom variable in paired frames, as in Lemma~\ref{ch3:lem-interchange}. We require the resulting descents to belong to the indicated source spaces. At the first arrow this gives $d_{i,0}=s_i a_{i,0}^*$. Suppose also that $j_iV$ is the common fixed space of a family of unitaries intertwined by $a_{i,0}$ with unitaries on its target. Indeed simultaneous invariance of the kernel gives the intertwining by changing the source variable, and the same calculation with a central character gives intertwining up to a scalar of modulus one.

\begin{proposition}[Triangle factorisation]\label{ch6:prop-triangle}
Suppose the $U_i$ are injective and that, for $i+n+2\le m$,
\begin{equation}\label{ch6:eq-weak-square}
 w_na_{i+1,n}d_{i,n}=\lambda_{i,n}d_{i,n+1}a_{i,n+1},
                 \qquad \lambda_{i,n}\in\C .
\end{equation}
Then every $C_{i,n}j_i$ is injective and every $\lambda_{i,n}$ is non-zero.

Suppose further that there are reverse arrows $r_{i,n}$, unitaries $J_{i,n}$ on $F_{i,n}$ and scalars satisfying
\[
\begin{aligned}
 d_{i,n}^*&=c_{i,n}J_{i,n+1}r_{i,n},& c_{i,n}&\ne0,\\
 a_{i,n+1}r_{i,n}&=g_{i,n}r_{i,n+1}a_{i+1,n},\\
 a_{i,n+1}J_{i,n+1}&=\eta_{i,n}J_{i,n+2}a_{i,n+1},
                    &|\eta_{i,n}|&=1 .
\end{aligned}
\]
Put $b_{i,n}=w_{n+2}/\overline{\lambda_{i,n}}$ and $I=C_{0,m}j_0$. Then
\begin{equation}\label{ch6:eq-triangle}
 I^*I=Q\,G_0\cdots G_{m-1},\qquad
 \det(I^*I)=Q^D\prod_{i<m}\det G_i ,
\end{equation}
where, writing $l_i=m-1-i$,
\[
 Q=\frac{w_0^{m+1}w_1^m}{w_m}
 \prod_{i<m}\left(\frac{c_{i,0}}{c_{i,l_i}}
       \prod_{n<l_i}b_{i,n}g_{i,n}\eta_{i,n}\right).
\]
\end{proposition}

\begin{proof}
Taking adjoints of the intertwining relations shows that $a_{i,0}^*a_{i,0}$ preserves the common fixed space. Thus
$d_{i,0}a_{i,0}j_i=j_{i+1}G_i$. In particular its kernel is $\ker U_i$, since $\langle y,G_i y\rangle=\|U_i y\|^2$.

Commute the first descent through $n$ arrows. We obtain
\begin{equation}\label{ch6:eq-commute}
 C_{i+1,n}d_{i,0}a_{i,0}
 =L_{i,n}d_{i,n}C_{i,n+1},\qquad
 L_{i,n}=\frac{\prod_{h<n}\lambda_{i,h}}{\prod_{h\le n}w_h}.
\end{equation}
Indeed the initial factor is $1/w_0$, and applying $w_na_{i+1,n}$ to both sides multiplies the factor by $\lambda_{i,n}/w_{n+1}$ by \eqref{ch6:eq-weak-square}. No division by a square constant has occurred.

Induct simultaneously on the length in all rows. If $C_{i,n+1}j_i y=0$, then \eqref{ch6:eq-commute} gives $C_{i+1,n}j_{i+1}G_i y=0$. By induction $G_i y=0$, whence $y=0$. Now if $\lambda_{i,n}=0$, the same identity at length $n+1$ makes $C_{i+1,n+1}j_{i+1}G_i$ zero, contradicting injectivity and $D>0$.

Substituting the reversal and central laws gives
\[
 a_{i,n+1}d_{i,n}^*
 =\frac{c_{i,n}}{c_{i,n+1}}g_{i,n}\eta_{i,n}
                   d_{i,n+1}^*a_{i+1,n}.
\]
Consequently, with $I_{i,n}=C_{i,n}j_i$,
\[
 I_{i,n+1}=w_n\frac{c_{i,0}}{c_{i,n}}
       \prod_{h<n}(g_{i,h}\eta_{i,h})\,d_{i,n}^*I_{i+1,n}.
\]
Insert this expression in the second slot of the Gram pairing and use \eqref{ch6:eq-commute} in the first. The resulting operator is $G_i I_{i+1,n}^*I_{i+1,n}$ times the displayed scalar divided by $\overline{L_{i,n}}$. The weight in this quotient is $w_0w_1w_n/w_{n+1}$ after extracting the $b_{i,h}$. Iteration telescopes the weights and gives \eqref{ch6:eq-triangle}.
\end{proof}

In particular any uncomputed twist-independent factor in $\lambda_{i,n}$ is non-zero and cancels in ratios. Put $W=w_0^{m+1}w_1^m/w_m$. Suppose the families of squared moduli of the ratios at $1$ and $\xi(\iota)$ of $W$, of each $b,g$, and of the boundary factors $c_{i,0},c_{i,l_i}$ have heights at most $h_w,h_s,h_c$, respectively, taking the inverse ratio for the denominator $c_{i,l_i}$. The last row contributes no boundary factor. By Lemma~\ref{ch3:lem-height} the height of $(|Q_1|/|Q_{\xi(\iota)}|)^D$ is at most
\[
 \frac D2\bigl(h_w+m(m-1)h_s+2(m-1)h_c\bigr).
\]
Indeed taking a square root of the multiplier in Definition~\ref{ch3:def-height} halves all the exponents.

\subsection*{The norm of a first arrow}

\begin{proposition}[Convergent doubling]\label{ch6:prop-doubling}
Let $S,T$ be skew-Hermitian and Hermitian spaces of ranks $n,M$ with $M>2n$. Write $G=\Un(S)(\mathbb A_F)$, $H=\Un(T)(\mathbb A_F)$. In a rational Schr\"odinger model with self-dual measures take a non-zero pure tensor $\varphi$ and put
\[
 m_\varphi(g)=\langle\varphi,\omega(g,1)\varphi\rangle,\qquad
 \Theta f(h)=\int_{[S]}\vartheta(\omega(g,h)\varphi)f(g)\,dg .
\]
Assume $m_\varphi\in L^1(G)$ and that at one split finite place the position datum is supported on injective matrices, the source acting by scalar multiples of right pullback. Use the same half on both copies in doubling and the Siegel--Weil splitting on the double. Then $\Theta$ extends boundedly from compactly supported smooth functions to $L^2([S])$, and
\begin{equation}\label{ch6:eq-doubling}
 \langle\Theta f_1,\Theta f_2\rangle
 =\operatorname{vol}[T]\int_G m_\varphi(v)
                   \langle f_1,R(v)f_2\rangle\,dv .
\end{equation}
The extension agrees with the defining integral wherever the latter converges absolutely almost everywhere.
\end{proposition}

\begin{proof}
Double $S$ to $S\oplus(-S)$, split by the diagonal and anti-diagonal. For $g_1,g_2\in G$ take the datum
$\omega(g_2,1)\varphi\otimes\overline{\omega(g_1,1)\varphi}$.
In the diagonal polarisation its value at zero is the inner product of the two vectors, in the order $g_1,g_2$. Indeed write the two position variables as $x,x+b$ and Fourier transform in $x$. At $b=0$ and frequency zero this integrates the product on the diagonal. The doubled target action is ordinary pullback in this model. It agrees with the tensor action since both implement the same symplectic action and preserve this non-zero functional.

Apply convergent Siegel--Weil \cite[Theorem~2.1(1)]{LiuY11} at $(M-n)/2$, with splitting character restricting to the $M$-th power of the quadratic character of $E/F$. The target mean is the absolutely convergent sum of zero evaluations indexed by rational maximal isotropic subspaces $L$ of the double. At the split mark let $X_L$ be the subspace of position maps vanishing on the chosen half of $L$. The momentum space for this evaluation is $X_L\oplus X_L^{\rm ann}$, so partial Fourier transformation in $X_L$ gives integration over $X_L$ up to a coordinate scalar. If $L$ meets the first summand non-trivially, every such map has non-injective first component. The term therefore vanishes.

The projection of every remaining $L$ to the second summand is an isomorphism. Isotropy makes $L$ the graph of a rational isometry $\gamma$ of $S$. Rational changes of polarisation preserve rational summation, so translating the diagonal evaluation by $(\gamma,1)$ introduces no scalar. The graph contributes $m_\varphi(g_1^{-1}\gamma g_2)$. Thus the integral of the product of kernels, the first conjugated, is
$\operatorname{vol}[T]\sum_\gamma m_\varphi(g_1^{-1}\gamma g_2)$.

On compact source supports choose representatives in a compact subset of $G$. The doubled data in diagonal coordinates admit a common non-negative Schwartz majorant, by taking suprema on dyadic annuli against a smooth partition of unity at infinity and a common compact open support at finite places. Its theta sum is integrable by the same convergence theorem. Hence Fubini applies. Unfolding the absolute graph sum gives the bound
$\|m_\varphi\|_1\|f_1\|_2\|f_2\|_2$ by Cauchy--Schwarz. Unfolding the complex sum now gives \eqref{ch6:eq-doubling} and boundedness by density. On compact supports the integral agrees with the extension by local approximation in $L^2$. Compact cutoffs tending to one then give the assertion about absolute convergence, by taking an almost everywhere convergent subsequence of the lifted cutoffs.

For anisotropic $S$ every rational maximal isotropic subspace is already a graph, so the mark may be omitted. On the compact quotient the constant function gives
$\|\Theta1\|^2=\operatorname{vol}[S]\operatorname{vol}[T]\int_Gm_\varphi$.
\end{proof}

We specify the local hypotheses giving injectivity. At each of a non-empty set of split marks take the inflation of a non-zero function $b$ modulo $\varpi^e$, supported where $AX\in H_e\subset\GL_n(\cO/\varpi^e)$ for a subgroup $H_e$ and a fixed matrix $A$. Require invariance under its inverse image $K_e$ in $\GL_n(\cO)$ for the action
$a(\det g)|\det g|^{M/2}b(Xg)$. Simultaneous support of $X,Xg$ gives $g=(AX)^{-1}(AXg)\in K_e$, using an integral lift of $A$. Hence the local coefficient is exactly
\[
 \mathbf1_{K_e}(g)\,q^{-eMn}\sum_Y|b(Y)|^2 .
\]
At depth one the inclusion point gives $q^{-Mn}\mathbf1_{K_1}$ for principal level, and the inverse residue character of the invertible top block gives $q^{-n^2}|\GL_n(\mathbf F_q)|$ times the indicator of the full lattice group, when the character cancels the source action.

Elsewhere take the unit lattice vacuum and its stabiliser $K_v$. By Lemma~\ref{ch3:lem-vacuum} the coefficient on $gK_v$ has modulus $i(gL)^{-M/2}$ in the notation of Lemma~\ref{ch3:lem-neighbours}. At a split place there are at most $2(q^n-1)/(q-1)$ neighbours, one per line in either half. At an inert place there are at most $q(q^{2n}-1)/(q^2-1)$, since for each isotropic line the lift modulo its perpendicular has one trace condition and hence $q$ choices. The total step weight is therefore at most $2/(\sqrt q(q-1))$ or $1/(q^2-1)$ respectively, hence at most $1/3$ (at split places $q\ge4$ by the roots of unity in $E$). Each neighbour step lowers the index by at least the residue cardinality of the chosen prime. For each fixed step translation is injective, so summing the paths backwards bounds the off-diagonal mass by $\sum_{h\ge1}s_v^h\le1/2$, where $s_v$ is the step weight. Thus the local convolution differs from the identity on $K_v$-invariants by at most $s_v/(1-s_v)$ in operator norm and is bounded below by the reverse triangle inequality. These errors are summable since $s_v\ll q_v^{-3/2}$. The commuting factors and their inverses converge in operator norm, giving an invertible operator $T_f$ on the finite-level space and absolute integrability of the finite coefficient.

At each real place choose an integrable discrete-series coefficient $c_w(g)=\langle e_w,\pi_w(g)e_w\rangle$ of a unit vector, with formal degree $d_w$, and put
\[
 Q_w=d_wR_w(\overline{c_w}),\qquad
 P_w=d_w\omega_w(c_w),\qquad Q=\prod_wQ_w .
\]
Take polynomial Gaussians at infinity. Proposition~\ref{ch5:prop-osc} gives integrability. By Lemma~\ref{ch3:lem-coefficient-line} compression of the real convolution to $Q_w$ is $\|P_w\varphi_w\|^2Q_w/d_w$. Together with the positive marked factors and $T_f$ this proves injectivity on the indicated level in $\operatorname{im}Q$ whenever every $P_w\varphi_w\ne0$. The rank inequality gives convergence. For a definite target it does not by itself imply stable-range non-vanishing.

\begin{proposition}[Projected detection]\label{ch6:prop-detection}
Under these local hypotheses suppose $P_w\varphi_w=\varphi_w$ at every real place. For every bounded continuous finite-level $\psi\in L^2([S])$ one has
$\Theta\psi=0\Rightarrow Q\psi=0$ everywhere. For totally definite $T$ it suffices that the absolutely convergent integrals vanish at representatives of the finite target classes for a level fixing $\varphi_f$, with real tests spanning the compact target orbit of $\varphi_\infty$.
\end{proposition}

Indeed Schur orthogonality gives $m_w=\|\varphi_w\|^2\overline{c_w}$, so \eqref{ch6:eq-doubling} against arbitrary first arguments gives $T_fQ\psi=0$ after removal of positive scalars. Invertibility gives the assertion in $L^2$, and dominated convergence makes the integral defining $Q\psi$ continuous. Rational invariance and the target level reduce every target point to a class representative and a real rotation. In particular the inclusion point at any depth $e$ gives the same detection at principal level, with marked scalar $q^{-eMn}/|\GL_n(\cO/\varpi^e)|$ for the maximal compact of volume one.

\subsection*{The two finite squares}

Let $R$ be a product of residue fields and $\chi$ a multiplicative character non-trivial on every factor, extended by zero off the units. In block order $B,A$ put $G_h=\GL_h(R)$. Primitive row and column data $\Phi,\Psi$ are matched if
\[
 \Psi\left(g\binom10\right)
 =\chi(\det g)^{-1}\Phi\bigl((0\mid1)g^{-1}\bigr).
\]
Thus simultaneous change of frame acts by
$\Phi^h(X)=\chi(\det h)^{-1}\Phi(Xh^{-1})$ and
$\Psi^h(Y)=\Psi(hY)$. For the two kernel functionals the corresponding changes of variables give the same translated functional on each side. The standard pair for a primitive row $z$ is
$\chi^{-1}(\det\binom zX),\chi^{-1}(\det zY)$.

Suppose $\sum\Psi L'=c\sum\Phi L$ for matched data, with the functionals represented by weights satisfying
$L(dX)=\chi(\det d)L(X)$ and $L'(Yd)=\chi(\det d)L'(Y)$.
Use the inverse rows and first columns of the same invertible matrix. Their stabilisers have orders $|G_B||R|^{AB}$ and $|G_A||R|^{AB}$ respectively, where block letters in exponents denote sizes. On the chart of the graph of $-w$ this gives
\[
 |G_B|L'\binom1{-w}=c|G_A|L(w\mid1).
\]
Equivalently take the matched pair supported on the two frame orbits of this graph and its annihilator, with inverse determinant weights. For blocks of sizes $n,a,b$ put
\[
 p^+\begin{pmatrix}x&z\\v&d\end{pmatrix}
 =|R|^{-nb}p(-x)\mathbf1_{v=0,\ d=1}.
\]
Inserting $w=\binom{-y}0$ and averaging over the free upper right block gives the forward identity with data $p,p^+$, the inserted column being $(1,y,0)^{\mathsf T}$ and the inserted row having middle column $\binom10$. The two orders $|G_a|,|G_{n+b}|$ enter the arrow weights. Testing against arbitrary source and target vectors gives \eqref{ch6:eq-weak-square}.

For the reverse orientation use the unnormalised Fourier transform with kernel $\psi(\operatorname{tr}(YX))$, non-trivial on each factor. The transform of $\chi(\det d)$ on $t$-square matrices is $G\chi^{-1}(\det Y)$ by change of variables, vanishing at singular matrices by determinant covariance under their stabilisers. Plancherel gives $|G|^2=|R|^{t^2}$. Now $p$ has size $(n+t)\times n$ and $b=t$. Summation in the free block of $p^+$ gives
\[
 \widehat{p^+}\begin{pmatrix}x&z\\v&d\end{pmatrix}
 =\mathbf1_{v=0}\widehat p(-x)\psi(\operatorname{tr}d).
\]
In the inserted row the $d$-block must be invertible by primitivity. Row operations remove $z$, giving $|R|^{nt}$, and summation in $d$ gives $G$. The two frame orders now agree. Thus the reversed scalar is $c/(|R|^{nt}G)$ up to the block permutation character, and
\[
                         |g_{i,n}|^2=|c|^2|R|^{-t(t+2n)}
\]
with $n$ here the local smaller rank. Arbitrary tests give the reversed operator equality of Proposition~\ref{ch6:prop-triangle}.

Finally the standard pair suffices for equivariant functionals. Average the standard column datum $\chi^{-1}(\det Y_1)$ over $Y_1\mapsto Y_1+ZY_2$. If $Y_2\ne0$ in some factor, a change of column basis fixing $Y_2$ with arbitrary determinant in that factor forces the average to vanish whenever its kernel is non-zero. If $Y_2$ is injective there, the average is the full matrix character sum, also zero. Thus the average is supported on $Y_2=0$, where it retains the inverse determinant weight. Its translates span the primitive column data with this covariance, one line for each image subspace in each factor. Matching determines the row datum, proving the assertion.

\subsection*{Comparison of one lift}

Fix $1\le j\le m$ and suppress $j$ in $u_{\xi,j}$ and $Z_j(\xi)$. Let $u_\xi\colon\mathcal G\to V_\xi$ have common source of dimension $D$, and let $V_\xi$ have a $\Qb$-structure with algebraic inner products. Give $B=\C^{\mathcal I}$ a positive definite rational symmetric Gram matrix $G_B$. Suppose $\Xi_\xi\colon B\to V_\xi$ has algebraic columns and
\[
 \overline{c_\xi}\langle u_\xi F,\Xi_\xi z\rangle=\mathsf B(F,z),
 \qquad c_\xi\ne0,
\]
where the same pairing separates $F$ for all twists. Then $A=u_1^*\Xi_1$ is surjective since its image has zero orthogonal complement, and
$u_\xi^*\Xi_\xi=(\bar c_1/\bar c_\xi)A$. In particular $u_\xi$ is injective.

Put $L_\xi=\operatorname{im}u_\xi$, write $p_L$ for orthogonal projection onto $L$, and fix an integer $k_0\ge1$. Taking determinants after sandwiching $k_0p_{L_\xi}\Xi_\xi\Xi_\xi^*|_{L_\xi}$ between $u_\xi^*$ and $u_\xi$ gives, as in Lemma~\ref{ch3:lem-one-lift},
\begin{equation}\label{ch6:eq-comparison}
 \frac{Z(1)}{Z(\xi)}
 =\left(\frac{|c_\xi|^2}{|c_1|^2}\right)^D
       \frac{\Delta_\xi}{\Delta_1},\qquad
 \Delta_\xi=\det(k_0p_{L_\xi}\Xi_\xi\Xi_\xi^*|_{L_\xi})>0 .
\end{equation}

\begin{proposition}[Rational containing space]\label{ch6:prop-compression}
Suppress the twist. Suppose $L\subset W$ with $W$ defined over $\Qb$, and put $J=W\cap L^\perp$. Assume $\Xi\Xi^*L\subset J^\perp$. Then $\Delta$ is algebraic.

For $\sigma\in\Emb$ put $\sigma'=\sigma\circ\mathrm{conj}$. If on algebraic vectors
\[
 |\sigma\langle x,y\rangle|\le N_{\sigma'}(x)N_\sigma(y),\quad
 N_\sigma(p_Wy)\le N_\sigma(y),\quad
 k_0N_\sigma(\Xi z)^2\le e^\beta\|\sigma z\|_{G_B}^2 ,
\]
then $|\sigma\Delta|\le e^{D\beta}$.

At $\iota=(\ell,i)$ extend $i$ to a field isomorphism
$\tilde i\colon\C\to\C_\ell$ and use its absolute value on complex scalars. Let $f_t$ be finitely many algebraic vectors spanning $B$. Suppose $\Xi f_t$ is integral at every embedding above $\ell$, and $\Xi z$ is integral at $\iota$ whenever all $\langle f_t,z\rangle$ are integral there. If
\[
 \left|\det(\langle y_a,p_Ly'_b\rangle)_{a,b\le D}\right|_\iota
 \le\ell^{De}
\]
for $y_a$ integral at all embeddings above $\ell$ and $y'_b\in J^\perp$ integral at $\iota$, then $|\Delta|_\iota\le\ell^{De}$. Here the prescribed sets of integral vectors may consist of complex vectors.
\end{proposition}

Indeed $Q=k_0p_W\Xi\Xi^*|_W$ has algebraic matrix
$k_0G_W^{-1}M G_B^{-1}M^*$ in an algebraic basis $b_a$ of $W$, where $G_W$ is its Gram matrix and $M_{at}=\langle b_a,\Xi e_t\rangle$. Orthogonality makes $L$ invariant and the compression equals $Q|_L$. Its characteristic polynomial divides that of $Q$, proving algebraicity. For a non-zero eigenvalue $\alpha$ of $Q$ choose an algebraic eigenvector $y$ and put $z=\Xi^*y\ne0$. Choose $z'$ with $\sigma'z'=\overline{\sigma z}$. Applying the three inequalities to
$\langle\Xi z',\alpha y\rangle=k_0\langle\Xi z',p_W\Xi z\rangle$
gives $|\sigma\alpha|\|\sigma z\|_{G_B}^2\le e^\beta\|\sigma z\|_{G_B}^2$. In weighted class coordinates the first inequality is Cauchy--Schwarz with the positive rational class weights. The second follows by Pythagoras whenever the conjugated projection is orthogonal, in particular for a common fixed space and kernel cut out by orthogonal projectors in every conjugate metric.

For the finite bound choose $D$ of the separating functionals $\langle\Xi f_t,\cdot\rangle$ on $L$ with maximal absolute determinant in a fixed basis. In their dual basis $z_b$ all functional values are integral by Cramer's rule. Thus $y_a=\Xi f_{t_a}$ and $y'_b=k_0\Xi\Xi^*z_b$ satisfy the hypotheses, and the tested matrix is precisely the compression in this basis. The extension $\tilde i$ exists by matching transcendence bases of the two algebraically closed fields, both of cardinality continuum over countable algebraic subfields.

\begin{proposition}[Height of one lift]\label{ch6:prop-one-lift}
Assume the preceding comparison and orthogonality hypotheses for every twist. Suppose the archimedean estimate holds at $1$ with $\beta=\beta_a$, and the finite estimate at $\xi(\iota)$ with $e=e_\ell\ge0$, where $\sum_\ell e_\ell\log\ell\le\beta_p$. Suppose the algebraic family $|c_{\xi(\iota)}|^2/|c_1|^2$ has height at most $h_\Gamma$. Then the family $Z(1)/Z(\xi(\iota))$ has height at most $D(\beta_a+\beta_p+h_\Gamma)$. In particular, if
\[
 \beta_a+\beta_p\le3rB_0,\qquad h_\Gamma\le k(7B_0-U),
\]
its height is at most $D(\cE/m-kU)$.
\end{proposition}

Indeed use $\Delta_1$ as multiplier for $\Delta_{\xi(\iota)}/\Delta_1$, with exponents $D\beta_a,De_\ell$, and multiply the resulting height witness by the $D$-th power of that for the scalar ratio in \eqref{ch6:eq-comparison}. For large $x$ we have $3r\le k(\cL-7)$ and $k\cL B_0=\cE/m$. If the image itself is rational, take $W=L$. The orthogonality condition is then empty and the algebraic Gram matrix above computes $\Delta$ directly.

\section{Exchange of complementary theta integrals}\label{ch6:sec-exchange}
\providecommand{\citeneeded}[1]{\todo{Reference: #1}}

The two intermediate groups in a square have complementary ranks.
We shall exchange integration over one of them for integration over
the other. The constant in this operation comes from an equal-rank
theta integral. There are two questions about this integral, its
constancy as a function on the source and its variation with the
finite character. We shall settle the first by taking a constant
term and the second by making the exchange in both directions.

Write $H$ for a hyperbolic plane with paired isotropic basis,
$j=\sqrt{-d}$ and
\[
 \psi_E(z)=\psi_F(\operatorname{Tr}_{E/F}(\delta z)),\qquad
 \delta=-j^{-1}.
\]
Here $\psi_F$ is obtained by trace from the standard character of
$\mathbb A_\Q/\Q$, positive at infinity. In a finite lattice basis
a matrix $X$ denotes the position $\alpha X$, where $\alpha$ generates
$\mathfrak a_0\widehat{\cO}_E$ and $\alpha_\infty=1$. Thus the
pairing in the two sets of integral coordinates is given by
$\psi_E(\alpha\bar\alpha x\bar y)$. By the definition of
$\mathfrak a_0$ in terms of the relative different the two lattices
are exact annihilators, of mass one. This convention applies also
to partial Fourier transforms.

Let $\eta$ be a character of the norm-one torus of positive integral
weights $\mu_v$, and put $\vartheta=\eta^{\rm bc}$. Suppose that its
finite conductor is the product of the primes in $S\cup\bar S$,
where $S$ is a non-empty set of split halves disjoint from $\bar S$.
Write $\chi$ for the product of its non-trivial residue characters
on the chosen halves, extended by zero on non-units. We put
$D_a(X)=\chi(\det X)^{-1}$ on $\GL_a(O)$, zero elsewhere, where
$O=\prod_{w\in S}\cO_w$, and $D_0=1$. Inverse characters are likewise
extended by zero. Away from the marks we always use the lattice
vacua. Denote the theta sum with prescription $(s,t')$ by
$\Theta_{A,B}^{s,t'}(\varphi;g,h)$ for the pair $(A,B)$, in source
and target order.

\subsection*{Primitive coefficients}

We describe the Fourier argument which will allow us to work with
unimodular frames. Let $X=L\oplus W\oplus L'$ have paired isotropic
frames $L,L'$ of length $b$, and let $W$ contain a further plane
with basis $e_+,e_-$. We use $L$ also for the insertion of its basis.
The centre of the radical of the stabiliser of $L$ is
$z_L(A)=1+jLAL^\dagger$, $A=A^*$. Our coefficient of index $T=T^*$
is taken against the inverse of
\[
 A\longmapsto\psi_F\bigl(-\tfrac12
                   \operatorname{Tr}_{E/F}\operatorname{tr}(AT)\bigr).
\]
All unipotent quotient measures in this argument have mass one.

For a nonsingular rational $T$ write $F_T$ for this coefficient
of a continuous automorphic function. The two root groups $x(a)$,
$y(c)$, for adelic rows of length $b$, are given by
\[
 x(a)=1-La^*e_-^\dagger+e_-aL^\dagger,\qquad
 y(c)=1-Lc^*e_+^\dagger+e_+cL^\dagger .
\]
Their commutator acts on $F_T$ by $\psi_E(cTa^*)$ or its inverse,
according to the order of the roots. Let $P_+(a;g)$ be the mean of
$F_T(y(c)x(a)g)$ in $c$ modulo rational rows, and $P_-(c;g)$ the
mean in $a$ with the roots interchanged.

\begin{lemma}[Primitive coefficients]\label{ch6:lem-primitive}
Let $J$ be a set of finite places with the paired unimodular
lattices above, and let $G_*$ consist of points fixing $L$ pointwise
outside $J$. Suppose $F_T$ is right invariant under the lattice
stabilisers at $J$, and $P_\pm(0;g)$ on $G_*$ is left invariant
under the radical of $Ee_\pm$ supported on $J$. At a block Levi
point for the extra plane preserving $L$ at $J$, write $\gamma$
for its matrix on $L$. Suppose a non-zero mean there implies
integrality of
\[
                   C=(\alpha\bar\alpha)^{-1}\gamma^*T\gamma
                         \quad\text{at }J .
\]
If $F_T$ is non-zero on $G_*$, there is such a block Levi point
with $P_+(\cdot;g)\ne0$ and $C$ unimodular at $J$.
\end{lemma}

\begin{proof}
Fourier inversion in the two root groups interchanges the means,
each of which determines $F_T(g)$. Indeed the commutator pairing
identifies the rational rows with the annihilator of the rational
rows by Weil, \emph{Basic Number Theory}, Ch.~IV, \S2,
Theorem~3\cite{Wei74}.
By adapting an integral hyperbolic basis to the flag
$Ee_\pm\subset Ee_\pm+L$ as in Lemma~\ref{ch3:lem-local-lattices},
we can move a non-zero mean to a block Levi point, removing the
line radical on the left. Choose one minimising the sum of the
valuations of $\det C$ over the places above $J$. If $t_\pm$ are
the line multipliers, then on the plus support
$\gamma^{-1}a^*t_+$ is integral. Indeed, repeating the flag reduction
on $x(a)g$ gives, on the bottom row of blocks of $Ee_++L$,
$(-a^*t_+,\gamma)=\gamma'(A_{21},A_{22})$ with $A$ integral
invertible. A non-integral quotient would make $\det A_{22}$ a
non-unit, contradicting minimality since $C=A_{22}^*C'A_{22}$.
Likewise $\gamma^{-1}c^*t_-$ is integral on the minus support.
In these two coordinates the pairing has matrix $C$ for the
self-dual scaled character, since $t_+\bar t_-=1$. Thus the plus
mean is invariant by translations by $C^{-1}\cO^b$ locally, and
is supported on $\cO^b$. Being non-zero, it forces $C^{-1}$ to be
integral as well.
\end{proof}

\subsection*{The standard pair}

For the moment put $\dim W=n$ even, $\dim X=M=2b+n$, and take
targets $V\perp W$ and $V$, with $\dim V=b$. Use finite orthonormal
frames compatible with the preceding lattices. Put
\[
 A_0=\eta^{-1}u^{n/2},\qquad B_1=u^b .
\]
The prescriptions for the two pairs with source $X$ are
$(A_0B_1,A_0B_1)$ and $(\eta u^{M/2},B_1)$ respectively. In the
second pair use the opposite position half and transpose the
position matrix to a column matrix. Write $l=L^\dagger$ in the
chosen half, ordering coordinates so that $l$ reads the first
$b$ entries. Our standard data on integral matrices are
\begin{equation}\label{ch6:eq-standard-data}
 \Phi_0(Q)=D_M\binom lQ,\qquad
 \Psi_0(Y)=D_b(lY).
\end{equation}
Both are zero off integral matrices.

Write $p(g)$ for the first $b$ columns of $g$, $r(g)$ for the last
$M-b$ rows of $g^{-1}$. On the full-rank loci the two integrals
descend by determinant equivariance to weighted basis averages.
More explicitly, with $\lambda=\vartheta|\cdot|_E^{M/2}$ on the
product of the chosen halves, the matching of averages is
\begin{equation}\label{ch6:eq-weighted-match}
 \int\lambda(\det t)\Phi(tr(g))\,dt
 =\lambda(\det g)\int\lambda(\det v)\Psi(p(g)v)\,dv ,
\end{equation}
where the two general linear groups have integral subgroups of
mass one. Indeed, change of target variable gives invariance under
the weighted changes of basis. On a chart of the Grassmannian
trivialising the frame bundle, integration along the basis group
therefore gives the indicated descent, by uniqueness of Haar
measure. The complementary minor identity gives
\eqref{ch6:eq-weighted-match} for \eqref{ch6:eq-standard-data},
first on integral invertible $g$ and then by changes of bases
and block triangular decomposition.

Fix a rational basis frame $X_0$ of $V$, of Gram matrix $J_V$,
and put $R_f^*J_VR_f=1$ for the change from the finite orthonormal
frames, $R_\infty=1$. Take a real Schwartz vector $v$ for $(W,V)$
and $v_1$ for $(W,W)$. In the small mixed model take
$F_-(B)=\sigma(X_0B)v$, with a smooth non-negative cutoff near
$X_0$, normalised to have integral one in $B$. In the large model
use the section of Lemma~\ref{ch3:lem-real-frame} on the non-degenerate
frames near $X_0$. For representatives $h$ of the quotient by the
block group it gives
\begin{equation}\label{ch6:eq-real-section}
 \Omega(h)F_+(h^{-1}X_0 B)=
 \frac{\rho(h)\,F_-(B)\otimes v_1}
 {\vartheta_\infty(\det B)|\det B|_\infty^{n/2}},
\end{equation}
where $\Omega$ is the residual action and $\rho$ is non-negative,
compactly supported on the quotient and positive near the identity.
Indeed, transport $v\otimes v_1$ along the section and multiply
the cutoff in the frame coordinate by the displayed determinant
factor. Its support stays away from singular frames.

\begin{proposition}[Standard exchange]\label{ch6:prop-standard-exchange}
Suppose the target integral for $(W,W)$ with prescription
$(A_0,A_0)$, real vector $v_1$ and marked data $D_n$ is constant
on the source, of value $I_0$. Let $\mathcal T_+,\mathcal T_-$
denote the target integrals just constructed. Then
\begin{equation}\label{ch6:eq-standard-exchange}
 \mathcal T_+(\Phi_0)=C\mathcal T_-(\Psi_0),\qquad
 C=M_0\varepsilon\vartheta(d_0)|d_0|_E^{n/2}I_0,\qquad
 d_0=\det(\alpha R),
\end{equation}
where $|\varepsilon|=1$ and $M_0>0$ depends only on the fixed
measures, frames and cutoffs. The same identity holds for all
full-rank residue data satisfying
$\Phi(r(g))=\chi(\det g)\Psi(p(g))$ on the residue general linear
group.
\end{proposition}

\begin{proof}
The integrals are absolutely convergent and continuous by
Lemma~\ref{ch3:lem-surjective}. In the mixed expansion the marked
large datum is surjective already on $L^\perp$, and the small
datum on its retained frame. The same Schwartz majorant, applied
in the perpendicular coordinates before summing the remaining
frame lattice, bounds the sum of absolute values of the partial
theta sums uniformly on compact subsets of the source parabolic.
We may thus take central coefficients term by term.

The first position $P$ is restriction to $L$. The centre acts by
the character of $P^\dagger P$, so that a nonsingular coefficient
retains precisely the frames of that Gram matrix. They form one
rational orbit by Witt extension. Unfold at $J_V$ with representative
$X_0$. The two stabilisers are $\Un(W)$ and the trivial group.
We compare the unfolded integrals at
$n_0m(\alpha RY,g)$, where $n_0$ belongs to the radical,
$g\in\Un(W)(\mathbb A_F)$ and $Y_f k$ is unitary for some integral
invertible $k$.

Here are the multipliers used in the comparison. For a pair of
ranks $a,d'$ with twists $(s,t')$, the source frame Levi of
determinant $D$ and the target line Levi of parameter $t$ give,
relative to their residual actions,
\[
\begin{array}{c|c}
 \text{source frame}&\text{target line}\\ \hline
 \displaystyle\frac{\upsilon^{d'}}{(t')^{\rm bc}}(D)
                  |D|_E^{d'/2}
 &
 \displaystyle\frac{s^{\rm bc}}{\upsilon^a}(t)|t|_E^{a/2}.
\end{array}
\]
Indeed covariance gives pullback by $P\mapsto PB$ for the source
matrix $B$ and by the inverse target action for the other frame.
The square roots of the Jacobians are the Schr\"odinger
multipliers \cite{Weil64}. The splitting on the paired lines gives
the indicated powers of $\upsilon$, with $u^{\rm bc}=\upsilon^2$.
Removing $b$ source planes changes $s$ to $su^{-b}$, and removing
one target plane changes $t'$ to $t'u^{-1}$. In particular the
ratio of the two source multipliers here is
$\vartheta(D)|D|_E^{n/2}$, $D=d_0\det Y$.

Disintegrate the large orbit over
$(\Un(V)\times\Un(W))\backslash\Un(V\perp W)$ adelically.
At finite places the frame condition confines this quotient to
the image of the lattice stabiliser. Indeed the pulled-back frame
is integral in both halves and its Gram matrix is unimodular,
so Lemma~\ref{ch3:lem-local-lattices} extends it to an integral
orthogonal decomposition. The large datum is fixed by the target
compact subgroup. We may therefore use the identity representative
there, with a fixed volume factor. Write $y$ for the remaining
$\Un(V)$ variable and $B=y^{-1}Y$. Then $B_f$ is integral invertible
where the integrand is non-zero.

In the large stack the omitted columns are free integral columns.
Fourier transformation replaces their indicators by the dual
lattice indicators. The retained square block is triangular at the
frame $\binom B0$, giving, up to a frame phase, the inverse
determinant of $B$ on the chosen half times the residual $D_n$.
In the small model the retained block gives the inverse determinant
on the conjugate half. If $\tau$ denotes the first of these inverse
characters, then
$\tau(\overline{\det B_f})=\tau(\det B_f)\vartheta_f(\det B_f)$.
Off the marks the two frame indicators are dual and the common
residual vacuum is unchanged.

The residual large action restricts to the product with prescriptions
$(A_0,B_1)$ and $(A_0,A_0)$, by multiplying the splitting characters
on the two orthogonal summands. The small residual action differs
from the first by $\eta(\det y)^2$. The Heisenberg translation
from $n_0$ lies in $\operatorname{Hom}(W,V)$ on both sides, since
its frame has image in $V$. Thus the second factor integrates to
$I_0$. Combining the finite calculation with
\eqref{ch6:eq-real-section}, the ratio left over is
\[
 \varepsilon I_0\rho(h)
 \frac{\vartheta(D)|D|_E^{n/2}}
      {\vartheta(\det B)|\det B|_E^{n/2}\eta(\det y)^2}
 =\varepsilon I_0\rho(h)\vartheta(d_0)|d_0|_E^{n/2}.
\]
Integration in $h$ gives \eqref{ch6:eq-standard-exchange} for
these coefficients. A wrong real signature contributes nothing:
the small frame must span $V$, and the large section is supported
on its signature. Equivalently, a frame leaving an excess
negative direction in the compact stabiliser has incompatible
determinant weight there.

By Landherr's classification of Hermitian forms
\cite{Lan35} and Lemma~\ref{ch3:lem-local-lattices}, any rational
index $T$ of the right signatures with $(q^*Tq)_f$ unimodular
is rationally congruent to $J_V$. After that change of basis the
finite matrix is of the form just tested. Consequently the
difference has zero coefficient at $n_0m(\alpha q,g)$ for every
such $T$.

We give the detection argument since testing only the nonsingular
coefficients without a primitivity condition would leave a problem
at the boundary. On the space of columns admitting a partner in
\eqref{ch6:eq-weighted-match} put
$\mathcal D(\Psi)=\mathcal T_+(\Phi)-C\mathcal T_-(\Psi)$.
The descent of the averages makes this well defined. The split
action carries a pair to
\[
 \bigl(\lambda(\det h)^{-1}\Phi(\,\cdot\,h^{-1}),
                         \Psi(h\,\cdot\,)\bigr).
\]
Both integrals then undergo the same inverse source translation
and multiplication by $(\upsilon|\cdot|_E^{1/2})(\det h)^{-b}$.
In particular the kernel is stable under all changes of rows of
the column matrix, and shears have multiplier one.

Apply Lemma~\ref{ch6:lem-primitive} to the coefficient of
$\mathcal D(\Psi_0)$ with $J$ the finite places off the marks.
Integral centre translations give its integrality hypothesis:
the factor two in the trace of a Hermitian product cancels the
$1/2$ in the character, and the conductor in the two scaled
coordinates is the same. We detail the radical invariance. In the
centre for $(e_\pm,L)$ the partial mean averages the off-diagonal
row and retains the character $T$ on the bottom block. At one
mark write the column coordinates as $(K,U,\ldots)$, with
$K=lY$ invertible and $U=e_\pm^\dagger Y$. Averaging the shear
adding $hK$ to the $e_\pm$ coordinate makes translation by $sU$
in that coordinate immaterial, by $h\mapsto h+sUK^{-1}$.
Thus the mean includes the average over the line centre. In the
opposite off-diagonal shear the translation of the $L$ coordinates
by a column times $U$, against the character of $T$, forces
$UK^{-1}=0$ on the resulting functional, since $T$ is nonsingular.
These changes of variables can be made on compact balls increasing
to the local row spaces: on the compact support of any test the
first change is valid on a sufficiently large ball, and the second
kills the complement of any prescribed neighbourhood of $U=0$.
The elementary line shears now change only the $e_\pm$ coordinate
on this slice, and are absorbed by the first average. This applies
also after a marked change fixing $l$. The full mean is left
invariant by the rational line radical, which preserves its index
$\diag(0,T)$. Approximation in the additive radical coordinates
away from this one mark gives the required invariance at $J$.

It follows that at points trivial at the marks and infinity all
coefficients with unimodular marked index vanish. Indeed a surviving
one would give a block Levi point unimodular also off the marks,
contrary to the orbital comparison, applied throughout the two
root means. In the local shear coordinates the tested index is
$\pm T/(\alpha\bar\alpha)$, the sign depending on pullback.

Finally write $Y=(K,I,L_1)^{\mathsf T}$ in blocks of heights
$b,n,b$, and translate $\Psi_0$ by $L_1\mapsto L_1+zK$.
Average these translates for $z\in\varpi^{-1}\Mat_b(O)/\Mat_b(O)$
against any character of invertible residue index $T_1$, with
$\varpi=(\varpi_w)$. Every central coefficient of this average
at the preceding points is zero by character orthogonality.
Fourier uniqueness on the compact centre and weak approximation
on the source therefore put the average in $\ker\mathcal D$.
For the latter approximation one may use the Cayley chart on
skew-adjoint matrices at the real and marked places.

Rescaling the last block, we have thus put in the kernel the
functions on integral $Y$ given by
\[
 D_b(K)\,\psi_{\rm res}
                   (\operatorname{tr}(T_1 L_1K^{-1})),
 \qquad T_1\in\GL_b(O/\varpi),
\]
where $\psi_{\rm res}$ is the induced primitive additive character.
Interchange $K,L_1$ and average over $L_1\mapsto L_1+zK$ modulo
$\varpi$. For singular $K$ the result vanishes by a right change
of basis fixing $K$ with non-trivial determinant character.
For invertible $K$ it is a constant times $D_b(K)$, by putting
$L_1=ZK$. The constant is non-zero: it is, up to normalisation,
a Fourier coefficient of the determinant character on invertible
matrices, extended by zero. Its transform vanishes at singular
indices by the same change of basis and all invertible indices
are equivalent, so Fourier inversion proves the assertion.
This gives $\mathcal D(\Psi_0)=0$.

The integral translates of $\Psi_0$ span the eligible residue
columns. Indeed put $R=O/\varpi O$ and fix a full-rank column
$Y_0$ over $R$. Average $D_b(PY)$ over all $P$ with $PY_0=1_b$.
Each summand is an integral translate of $\Psi_0$, since the rows
of $P$ extend to a basis in each residue field and the resulting
matrix lifts to $\GL_M(O)$. At $Y_0k$ the average is
$\chi(\det k)^{-1}$ for $k\in\GL_b(R)$. If the column spaces of
$Y$ and $Y_0$ differ at some mark, choose there an automorphism
fixing the latter pointwise and preserving the former, with
non-trivial determinant character on the former. This is done by
scaling one basis vector of a complement of their intersection
in the former space. Take the identity at the other marks.
Right multiplication of $P$ by this automorphism permutes the
summands and multiplies the average by a non-trivial scalar, so
it vanishes.

Replacing $g$ by $g\diag(k,1_{M-b})$ in the matching law gives
$\Psi(Yk)=\chi(\det k)^{-1}\Psi(Y)$. Thus the averages just
constructed span all eligible columns, one for each right orbit.
The corresponding row data are uniquely determined by matching,
since every full-rank row matrix occurs as $r(g)$. The split
translation formula and linearity now give the assertion.
\end{proof}

\subsection*{Removing a hyperbolic plane}

We use one Mellin integral for all the changes of rank, including
those on the other side of the centre of the functional equation.
In this calculation let the lower source and target have ranks
$n,r$, with $n\ge r$, and append a plane to each. Write $T$ for
the constant term of the upper target integral along the new
source line. The finite row datum is a determinant of a square
stack, as above, with the fixed rows padded by zero in the new
columns. The lower datum is obtained by deleting the two outer
rows and columns. Suppose the upper finite vector is fixed by the
target lattice stabiliser and the target line multiplier on the
second zero slice is $\vartheta(t)^{-1}|t|_E^{n/2}$.

The centre average separates the zero vector from the non-zero
isotropic orbit. The zero vector is excluded by the retained
column of the determinant. At the isotropic vector $x_0$ of the
target plane the remaining source radical acts by all characters
of the second positions, hence sets them to zero. The target
radical acts trivially on this slice, as in C.~Wu,
\emph{Irreducibility of theta lifting for unitary groups},
(2.14), (2.18) and (2.19)\cite{Wu13}. The target line modulus is
$|t|_E^{r+1}$, from the $r$ vector coordinates and the central
coordinate. Iwasawa integration over the vector stabiliser thus
leaves exponent $r+1-n/2$ by M\oe glin and Waldspurger,
\emph{Spectral Decomposition and Eisenstein Series}, \S I.1.4
\cite{MW95}.

Let $q_\pm(a,\kappa)$ be the real slices after target compact
translation by $\kappa$, with the common off-diagonal positions
zero and corner $a$ in the two polarisations. They retain
respectively the upper left and lower right corner. Write $l(v)$
for the lower target integral at the identity and put
\[
 C_\pm(s)=\int_{K_\infty}\int_{E_\infty^\times}
       \vartheta_\infty(a)|a|_\infty^s
                    l(q_\pm(a,\kappa))\,d^\times a\,d\kappa .
\]

\begin{lemma}[The line integral]\label{ch6:lem-line-integral}
There is an entire function $Z$ with $T=c_N Z(r+1-n/2)$, where
$c_N>0$ is the Iwasawa constant times the target radical volume.
For $\Real s>1$ we have
\begin{equation}\label{ch6:eq-line-integral}
 \begin{aligned}
 Z(s)&=\varepsilon_+ P(s)L^S(s,\vartheta)C_+(s),\\
 Z(1-s)&=\varepsilon_- P(s)L^S(s,\vartheta)C_-(s),\\
 P(s)&=\vartheta_f(\alpha)|\alpha|_f^s
                         \prod_{w\in S}q_w^{s-1/2},
 \end{aligned}
\end{equation}
with unit phases $\varepsilon_\pm$. The $C_\pm$ are holomorphic
for $\Real s>0$, and the evaluations hold at $s=1$ by continuity.
\end{lemma}

\begin{proof}
Group the surviving vectors by rational lines and unfold the line
orbit. The corner sum is over $E^\times$ at argument $\lambda a$.
Changing polarisation has kernel $\psi_E(\bar a b)$, so Poisson
summation replaces this sum by $|a|_E^{-1}$ times the other sum
at $\bar a^{-1}$, by Ramakrishnan and Valenza,
\emph{Fourier Analysis on Number Fields}, Theorem~7-10
\cite{RV99}.
The sign disappears in the rational sum. Both zero terms vanish
by Lemma~\ref{ch3:lem-finite-slices}. Divide the Mellin integral
at norm one and apply this formula on the small half. Both large
halves have moments of arbitrarily high order by
Lemma~\ref{ch3:lem-surjective} and uniform Schwartz decay on the
compact orbit, giving the entire continuation. Unfolding for
$\Real s>1$ and substituting $\alpha a$ at finite places gives
the unramified Euler integrals. At a mark the retained variable
is a unit and the transformed one has valuation $-1$. Its Gauss
integral has modulus $q_w^{-1/2}$, leaving $q_w^{s-1/2}$ and a
unit phase. In the second evaluation conjugate the idele variable,
which inverts the character. The same seminorm bound gives absolute
convergence of the real integrals for $\Real s>0$.
\end{proof}

For the actual square oscillator in even rank $N'$ the prescription
is $(\eta^{-1}u^{N'/2},\eta^{-1}u^{N'/2})$. At a split mark its
action on invertible positions is left and right pullback with
mutually inverse determinant multipliers. The target integral
on this locus is determinant-weighted Haar measure, by target
invariance. It is consequently invariant under the entire local
source group. Strong approximation for the special unitary group,
by Platonov and Rapinchuk, \emph{Algebraic Groups and Number
Theory}, Theorem~7.12\cite{PR94}, makes the period a function of the
determinant alone. When there is a plane, represent this determinant
on it by $\diag(t,\bar t^{-1})$. The line constant term equals
the value there. In \eqref{ch6:eq-line-integral} source translation
multiplies the first slice by
$\vartheta(t)|t|_E^{N'/2}$ and replaces its argument by $ta$.
The change of variable cancels this factor at $s=N'/2$.
Thus the period is constant. Denote its value by $I_i(Y,z)$
for the square pair on $Y$ with real datum $z$, now allowing
$\eta=\eta_i$ to vary with fixed real weights.

Put, with both halves of every marked prime omitted,
\begin{equation}\label{ch6:eq-ell}
 \ell_i(d')=\prod_{w\in S_i}q_w^{(d')^2}
                  \prod_{a'=1}^{d'}|L^{S_i}(a',\vartheta_i)|^2
 \quad(d'\ge0),\qquad \ell_i(-d')=\ell_i(d')^{-1}.
\end{equation}
For complementary ranks $r+b=n$ put $e=r-n/2$ and
$z_*=\max(e+1,-e)$. Apply the two line evaluations after the same
residual Levi translation, using the plus corner for $e\ge0$ and
the minus corner otherwise. On the smaller side pad the columns
by zero in the added plane. The non-zero isotropic slice there is
excluded by the invertible retained block after the opposite
Fourier change, and the zero slice gives the lower column integral.
On the row side integrate the real corner section against
$\vartheta_\infty(a)|a|_\infty^{z_*}$ over $a,\kappa$. This gives
one lower real Schwartz vector for every $i$. The squared modulus
of the factor removed, up to a fixed positive constant, is
\begin{equation}\label{ch6:eq-adjacent}
 \left|L^{S_i}(z_*,\vartheta_i)
           \prod_{w\in S_i}q_w^{z_*-1/2}\right|^2
                    =\frac{\ell_i(e+1)}{\ell_i(e)}
\end{equation}
by Lemma~\ref{ch3:lem-comparison-scalar}, including the negative
indices.

Conversely a prescribed lower vector can be obtained in the plus
evaluation by taking a non-negative smooth bump on a small open
patch of the real isotropic orbit, transporting the vector by a
local section and undoing the line character. Its Mellin multiplier
is entire and positive at the required real argument. Division by
this value uses the same section for every finite twist. For
$e\ge-\min_v\mu_v$ continuation in
Lemma~\ref{ch3:lem-comparison-scalar} shows also that vanishing
upstairs forces vanishing of the lower period. In equal rank,
$\dim Y=2d'$, the construction gives a common $z'$ with
\begin{equation}\label{ch6:eq-period-step}
 \frac{|I_i(Y\perp H,z')|^2}{\ell_i(d'+1)}
       =D'\frac{|I_i(Y,z)|^2}{\ell_i(d')},\qquad D'>0
\end{equation}
independent of $i$.

\subsection*{Normalisation and exchange}

We first keep both integrals in source orientation. Let $W,U,V$
have signed diagonal bases, ranks $n,b,r$ with $n=r+b$ even,
and negative indices satisfying
$q(U)+q(W)=b+q(V)$. Put $Y=W\perp H$. Apply
Proposition~\ref{ch6:prop-standard-exchange} with residual space
$Y$ and small target $U$. The enlarged source and large target
are $W\perp H^{b+1}$ and $V\perp H^{b+1}$, since
$U\perp W\simeq V\perp H^b$. These identifications can be made
integrally: for $\tau_0+\bar\tau_0=1$ the vectors $(1,1)$ and
$(\tau_0,\tau_0-1)$ form a paired basis of $\diag(1,-1)$
by Lemma~\ref{ch3:lem-field-units}.

Take the constant terms successively along the opposite source
lines. The small real frame section integrates to the prescribed
vector by its normalisation. At each step the surviving large
isotropic term integrates the common real section once, and the
finite pair is obtained by padding the lower one, using the
residue matching in the enlarged space. Thus the successive
factors \eqref{ch6:eq-adjacent} telescope from $e$ to $n/2+1$.
With $\gamma_i=\eta_i^{-1}u^{n/2}$ the resulting prescriptions
are $(\gamma_i,\gamma_i)$ and $(\eta_i u^{n/2},u^b)$, and the
constant $a_i$ multiplying the small integral satisfies
\begin{equation}\label{ch6:eq-residual-period}
 |a_i|^2=D''\ell_i(e)
          \frac{|I_i(Y,z)|^2}{\ell_i(n/2+1)},\qquad D''>0 .
\end{equation}
Here $z$ is the original equal-rank datum, and $D''$ is independent
of $i$. The same calculation with empty blocks uses the scalar
theta sum on the zero space.

We determine the last quotient without having to evaluate an
absolute real period. Let $J$ be positive definite of rank $2h$,
$1\le h\le\min_v\mu_v$, and $Y_0=J\perp H$. Write
$R_i(z)=|I_i(Y_0,z)|^2/\ell_i(h+1)$. For one member of the family
choose $z$ with non-zero period: on the definite member take the
determinant Fock vector of weights $\mu_v-h$ and isolate a
non-zero invertible-frame contribution, then use the positive
real section in \eqref{ch6:eq-period-step}.

For clarity, the cancellation determining $R_i$ is as follows.
Remove the plane from the square integral on $Y_0$ and call the
resulting kernel on $[J]\times[J]$ $K_i(w,u)$. Use this same real
datum as the small member of the reciprocal comparison with
$W=J$, $U=J^-$ and $V=0$, interchanging the pair by
Lemma~\ref{ch3:lem-interchange}. The two evaluations, with the
fixed volume factors absorbed into the constants, read
\[
 \int_{[J]}K_i(w,u)\,dw=c_{+,i}v_0,\qquad
 v_0\xi_*=c_{-,i}\int_{[J]}K_i(w,u)\,du .
\]
Here $v_0>0$ is fixed and $\xi_*$ is the scalar real datum left
on the zero space, common to all $i$. The first plane evaluation
and \eqref{ch6:eq-residual-period} respectively give
\[
 |c_{+,i}|^2=D_+\ell_i(h)R_i(z),\qquad
 |c_{-,i}|^2=D_-\ell_i(-h)R_i(z)
\]
with fixed positive $D_\pm$. Integrate the two identities in
opposite orders. Absolute convergence gives
$\xi_*=c_{-,i}c_{+,i}$ after cancellation of $v_0\operatorname{vol}[J]$.
The chosen member makes this non-zero. Since
$\ell_i(h)\ell_i(-h)=1$, $R_i(z)$ is a common positive number.
Successive applications of \eqref{ch6:eq-period-step} give the
same conclusion, with a new common vector and positive number,
on every $J\perp H^{q+1}$.

\begin{theorem}[Exchange]\label{ch6:thm-exchange}
Let $W,V_+,V_-$ have integral signed diagonal bases and ranks
$n,r,b$, where $b\ge1$, $r=b+2e$, $e\ge0$, $n=r+b$. Suppose
\[
 q=q(W)=q(V_+)+q(V_-),\qquad
                  2q+2\le n\le2q+2\mu_v\quad(v\mid\infty).
\]
Let the $\eta_i$ have the common weights and conductor conditions
above, and put $\gamma_i=\eta_i^{-1}u^{n/2}$. At arbitrary depths
$a_{i,w}\ge1$ put $R_i=\prod_{w\in S_i}\cO_w/\varpi_w^{a_{i,w}}$,
inflating $\chi_i$ from the residue fields. Use integral
orthonormal frames at the marks. Let $\Phi,\Psi$ be functions
on $\Mat_{r,n}(R_i),\Mat_{n,b}(R_i)$, supported respectively on
right- and left-invertible matrices, with
\begin{equation}\label{ch6:eq-match}
          \Phi(r(M))=\chi_i(\det M)\Psi(p(M))
                         \qquad(M\in\GL_n(R_i)).
\end{equation}
Here $p(M)$ consists of the first $b$ columns and $r(M)$ of the
last $r$ rows of $M^{-1}$. Read both data on the chosen halves
by reduction, extending by zero off integral matrices.

For every real Schwartz vector $y$ for $(V_-,W)$ there are a
real Schwartz vector $x'$ for $(W,V_+)$, a number $B>0$ and
constants $c_i\ne0$ such that
\begin{equation}\label{ch6:eq-exchange}
 \begin{aligned}
 &\int_{[V_+]}\Theta_{W,V_+}^{\gamma_i,t_i}
                         (x'\otimes\Phi;g,h)\,dh\\
 &\hspace{12mm}=c_i\int_{[V_-]}\Theta_{V_-,W}^{t'_i,\gamma_i}
                         (y\otimes\Psi;h',g)\,dh',
                  \qquad |c_i|^2=B\ell_i(e).
 \end{aligned}
\end{equation}
Both integrals converge absolutely. The vector $x'$ and $B$ are
independent of $i$, and $c_i$ is independent of the depths, the
matched data and the unitary prescriptions $t_i,t'_i$ with
$t_it'_i=\gamma_i$, trivial on rational points and unramified at
inert places.
\end{theorem}

\begin{proof}
Put $h=n/2-q$. The hypotheses give $1\le h\le\min_v\mu_v$, and
$W\perp H\simeq J\perp H^{q+1}$ with $J$ positive of rank $2h$.
Transport the common vector just constructed by the integral
isometry. Simultaneous change of the two square frames preserves
the determinant datum. Take $U=V_-^-$ and $V=V_+$ in
\eqref{ch6:eq-residual-period}. The sign condition holds, and the
last quotient is common and positive.

By Lemma~\ref{ch3:lem-interchange} the small pair with prescription
$(t'_i,\gamma_i)$ becomes $(W,U)$ with prescription
$(\eta_i u^{n/2},(t'_i)^{-1}u^b)$. Choose the frame of $U$ by
multiplying that of $V_-$ by $(-1,1)$ at the split places. The
transposed opposite-half datum is then exactly the column datum
used above, up to a unit scalar independent of the functions.
Changing the large source prescription from $\gamma_i$ to $t_i$
multiplies its integral by $t'_i(\det g)$, precisely the change
on the small side. The interchange phase is independent of $t'_i$
since the target character in the flipped pair is fixed. Absorb
it into $a_i$. This proves the assertion at the standard pair.

We finish by giving the passage to arbitrary depths, which also
proves the residue extension used above. Suppress $i$ and put
$\tau=(\varpi_w^{a_w})_w$. In coordinates $X=(C\mid D)$,
$Y=\binom AB$, the standard functions are $D_r(D)$ and $D_b(A)$
on integral matrices. Translate the common group by
$G=\diag(1_b,\tau1_r)$ and the large target by $H_1=\tau1_r$.
The two position transformations have the same determinant
$\tau^{rb}$, and $\det G=\det H_1$, so the full oscillator
multipliers agree. Removing the target translation gives the
same identity for
\[
 \Phi_*(X)=\Phi_0(\tau^{-1}C\mid D),\qquad
 \Psi_*(Y)=\Psi_0\binom A{\tau^{-1}B}.
\]
These are matched: $\det D=\det A/\det M$ for complementary
blocks, and when they are units $XY=0$ gives $C=-DBA^{-1}$.
For $g_0\in\GL_n(O)$ simultaneous translation gives the pair
$\chi(\det g_0)\Phi_*(Xg_0),\Psi_*(g_0^{-1}Y)$ with unchanged
constant.

Every left-invertible column over $R_i$ extends to a basis, by
lifting a completion modulo each maximal ideal. The translated
column just obtained is supported on its single right
$\GL_b(R_i)$-orbit and takes value one at the chosen representative.
By \eqref{ch6:eq-match} the required transformation on that orbit
is $\Psi(Yk)=\chi(\det k)^{-1}\Psi(Y)$. These translates therefore
span all eligible columns, and the matching law determines their
rows uniquely. This argument applies already to the standard
exchange, with the small pair in its transposed model. All the
translations preserve absolute convergence, which follows initially
from Lemma~\ref{ch3:lem-surjective} and interchange. Linearity
completes the proof.
\end{proof}

\section{The interval triangle and the short Bessel rows}
\label{ch6:sec-interval}

\providecommand{\gain}{\operatorname{gain}}
\providecommand{\loss}{\operatorname{loss}}
\providecommand{\Raw}{\mathrm{Raw}}
\providecommand{\vol}{\operatorname{vol}}
\providecommand{\Hom}{\operatorname{Hom}}
\providecommand{\tr}{\operatorname{tr}}
\providecommand{\citeneeded}[1]{\todo{Reference: #1}}

The triangle of Section~\ref{ch6:sec-triangle} arises by adjoining
intervals of real parameters, in either order. Its top row is the
chain of Definition~\ref{ch3:def-chain}. We shall calculate its
volume in the norm on algebraic forms, then identify its values
on the Bessel series of Chapter~5. Throughout this section we
assume the existence of the node spaces specified below. We
establish their closure under the required operations in the
next section.

\subsection{The signed intervals}

Write $h=r$, $d_n=h+nt$ and, at a real place, write $\beta$ for
the original $h$ parameters, with their labels $a(\beta)$ from
Chapter~3. For the real calculation we allow also the bordered
ranks, using $z=0,1$ according as the common parity of $h,t$ is
odd or even, and $\beta\in\Z+z/2$. Put
\[
 {\cal I}_j=-w_j+\left\{\frac{t-1}2,\frac{t-3}2,\ldots,
                                      \frac{1-t}2\right\},
 \qquad \epsilon_n=(1-z)\frac{n\bmod2}{2}.
\]
The space $S_{i,n}$ has the original coordinates with signs
\[
       (-1)^{i+a(\beta)+\min\{(a(\beta)-i)_+,n\}}
\]
and $n$ positive blocks of length $t$, numbered $i+1,\ldots,i+n$.
Its parameter is the list $\beta,{\cal I}_{i+1},\ldots,
{\cal I}_{i+n}$ lowered throughout by $\epsilon_n$. In particular
the groups in column zero are alternately the original group and
the group of the opposite form.

For an admissible twist $\xi$ use the characters $\xi_j$ of
\eqref{ch3:eq-prescription}, with $\theta=\xi$, and put
\[
 A_j(s)=\xi_j u^{\lfloor(s+z)/2\rfloor},\qquad
 B_j(s)=u^s A_j(s)^{-1}.
\]
A prescription $A$ on an arrow of ranks $s,s'$ means the pair
$(A(s),A(s'))$. Write $R_\xi$ for the product of the residue
fields at $S_0\cup Q_\xi$, $q_\xi=\#R_\xi$ and
$w_n^{\rm lev}=\#\GL_{d_n}(R_\xi)$. In the triangle calculation
alone we abbreviate $w_n^{\rm lev}$ to $w_n$.

The following diagram gives a typical square, with $l=i+1$,
$j=i+n+2$. The parallel arrows on the sloping sides indicate the
two possible directions of integration.
\[
\begin{array}{ccccc}
 &&S_{i,n+1}&\xrightarrow{\quad a_{i,n+1}\quad}&S_{i,n+2}\\
 &\scriptstyle d_{i,n}\swarrow\quad
                 \nearrow\scriptstyle r_{i,n}
 &&\scriptstyle d_{i,n+1}\swarrow\quad
                 \nearrow\scriptstyle r_{i,n+1}&\\[-2pt]
 S_{i+1,n}&\xrightarrow{\quad a_{i+1,n}\quad}&S_{i+1,n+1}&&
\end{array}
\]
The horizontal arrows add the right interval, with prescription
$A_j$. The descent integrates over the larger member of the pair
$(S_{i+1,n},S_{i,n+1})$ with prescription $B_l$ and the conjugate
real types. The reverse arrow uses the adjoint datum, with the
unnormalised positive finite matrix Fourier transform at the
marks, separating off the central translation and the Fourier
measure factor. The point data before transformation are the
inclusions, in frames ordered by the indicated intervals. Away
from the marks use the lattice vacuum. An integral change of
source frame passes through an inclusion by extending it by the
identity on the new block. A central translation passes through
by using the same scalar on the target. The determinant factors
in these operations have modulus one.

Here are the real normalisations. For source and target ranks
$s,s'$ and determinant exponents $\gamma',\gamma$, the genuine
parameters corresponding to $\lambda,\lambda'$ are
\[
                  \lambda-\gamma'+s'/2,\qquad
                  \lambda'-\gamma+s/2 .
\]
Indeed, after precomposing the source by inverse transpose the
two splitting indices are $2\gamma'-s'$ and $2\gamma-s$.
Subtracting the respective half-indices gives the formula, with
the vacuum weights $\pm(r'-s'')/2$ for a partner of signature
$(r',s'')$. This is Ichino, \emph{Theta lifting for tempered
representations of real unitary groups}, \S4.1 and Lemma~7.8,
in the arithmetic splitting
\cite{Ich20}, and \cite[Lemma~2.5]{Pau99}.

Let $L$ denote the unlowered list at the smaller end and let
$J_t$ be the centred interval of length $t$. The table gives the
genuine parameters, with the order of the two columns interchanged
when reading a correspondence backwards.
\[
\begin{array}{c|c|c|c}
 &\text{smaller member}&\text{larger member}
                         &\text{entries changing sign block}\\ \hline
 \text{right }j&L+w_j&(L+w_j)\cup J_t&a(\beta)\ge j\\
 \text{left }l&-L-w_l&(-L-w_l)\cup J_t&a(\beta)<l\\
 \text{reversed left }l&-L-w_l&(-L-w_l)\cup J_t&a(\beta)<l\\
 \text{comparison }j&\beta+w_j&(\beta+w_j)\cup J_t&
                                      \beta+w_j<0
\end{array}
\]
On the left the old intervals have indices greater than $l$.
Thus they have positive genuine entries, as do the old intervals
on the right. The signs in the table follow by subtracting the
two exponents in the definition of $S_{i,n}$. The lowering
$\epsilon_n$ cancels the half-integral correction in the
centring formula. In the last row give the source the positive
coordinates $\beta+w_j>0$ and use target exponent $q_j=m-j$.
The actual definite parameter is consequently the displayed
list shifted by $q_j-h/2$, as in Definition~\ref{ch3:def-comparison}.

For clarity, let $R$ bound the ranks in this calculation, including
the bordered ranks. The inequalities for the original entries are
\[
 |\beta+w_j|\ge\Delta_r/2-1,\qquad
 |\beta-\beta'|\ge\Delta_r/2\quad(a(\beta)\ne a(\beta')) .
\]
Entries of the same label have the same signature. Distinct
interval centres differ by at least $\Delta_r$, and the distance
from an old entry to the new centre is at least
$\Delta_r/2-1$. Thus the old genuine entries have modulus at least
$(t+1)/2$, and the opposite-sign gaps exceed
$2R^2+1+2R(R-1)$, since $\Delta_r\ge20(R+1)^2$.
The comparison source has gap at least $\Delta_r-2$. These
estimates give the coefficient moments of order $2D_{\rm pos}+1$
for a real position space of dimension $D_{\rm pos}\le R^2$,
by Proposition~\ref{ch5:prop-decay}. The same estimates apply
to the source action on the symplectic matrix space.

By \cite[Theorem~2.7(b) and Lemma~2.5]{Pau99} and the
lowest-type comparison of \cite{VZ84}, the indicated discrete
series correspond, and their lowest compact types pair in
minimum-degree joint harmonics. We may therefore take polynomial
Gaussians with non-zero source projection equal to their joint
projection, using the conjugate vectors on the conjugate types.
A change of real frame transports the coefficient projector by
unitary right translation. The highest line so obtained is the
prescribed one by multiplicity one of the lowest compact type,
Knapp, \emph{Representation Theory of Semisimple Groups},
Theorem~9.20 \cite{Kn86}.
This translation commutes with the finite residue action.

\subsection{The two square laws}

We give the analytic form of the square calculation, also for
deeper marked data. In the setting of Theorem~\ref{ch6:thm-exchange}
write $W=U_1\perp U_2$. Use point data $x=(x_1\mid x_2)$ on the
upper pair and $y=\binom{y_1}{y_2}$ on the lower pair. On the
two upper edges $(U_a,V_+)$ use prescriptions $(s_a,t_a)$,
and on the lower edges $(V_-,U_a)$ use $(t'_a,s'_a)$, where
\[
 s_1s_2=s'_1s'_2=\gamma,\qquad
 t_1/t_2=t'_2/t'_1=\nu,\qquad t_1t'_1=\gamma .
\]
Take rapidly decreasing finite-level inputs $f_a$ of the
prescribed source coefficient types. The upper reference vectors
are as above, with conjugate target coefficients and equal formal
degrees, and the lower real data are fixed. All real prescriptions
are fixed across the family. Write $P_+(x)$ for the integral over
$[V_+]$ of the product of the two upper lifts, and $P_-(y)$ for
the corresponding product through $[V_-]$, integrating the $f_a$
against the lower kernels. Thus the products are bilinear, using
a conjugate input when forming a Hermitian pairing.

\begin{proposition}[Square law]\label{ch6:prop-square-law}
At arbitrary marked depths, with a common marked split place,
the primitive point pairings converge absolutely. Extend them by
zero off the right- and left-invertible loci respectively. Then
\[
 \begin{aligned}
 P_+(gx)&=\chi(\det g)P_+(x),&
 P_-(yk)&=\chi(\det k)P_-(y),\\
 \sum_y\Psi(y)P_-(y)&=\frac{\kappa}{c_\xi}
                                  \sum_x\Phi(x)P_+(x)
 \end{aligned}
\]
for every pair satisfying \eqref{ch6:eq-match}. Here
$|c_\xi|^2=B\ell_\xi(e)$, with $B>0$ and $\kappa\in\C$
independent of the twist, the points and the inputs. At depth
one the upper pairing itself converges and vanishes on singular
matrices.
\end{proposition}

\begin{proof}
Apply the seesaw of \cite{Kud84} to $U_1\perp U_2$. Both
orthogonal-sum restrictions agree on the common lattice vacuum
and hence on its Heisenberg translates. The point kernel factors
on the two blocks, and multiplication of the determinant
characters leaves the same factor $\nu(\det g_2)$ on both sides.
Integral frame translations give the two covariance laws since
$\gamma^{-1}$ on units is $\chi$. On primitive rows the Schwartz
seminorm estimate of Chapter~4 bounds the kernel uniformly in
the middle variable by a polynomial in the two source heights
times a continuous seminorm. For columns apply the same estimate
after the rational Hermitian adjoint changes the sign of the
pairing and carries injective positions to surjective positions
on the opposite half. Rapid decrease now permits interchange of
the integrals. Apply \eqref{ch6:eq-exchange} and expand the
matched data in points. For the upper real vector supplied by
exchange the real convolution identity of Chapter~4 expresses
each polynomial-Gaussian lift as a convolution of its reference
lift, independent of the finite data. Compressing the two
convolutions to the common coefficient line gives one scalar
by Lemma~\ref{ch3:lem-coefficient-line}. Schwartz density and
the seminorm bound extend the assertion to the exchange vector,
by comparison with any non-zero reference pairing. If all
reference pairings vanish, take $\kappa=0$. Finally the two
upper reference lifts are in $L^2$ even for singular combined
data. Over a residue field a singular image has a stabiliser
acting by arbitrary determinants on a complement. Averaging
over it kills the pairing by non-triviality of the tame character.
\end{proof}

Return to depth one and $z=0$. We require finite-dimensional
Petersson spaces $F_{i,n}$ of smooth rapidly decreasing forms of
the indicated real coefficient type, closed under the point
lifts, descents, reverse lifts and the finite translations used
above, with the corresponding conjugate spaces. In column zero
the identifications $s_i$ of opposite groups are unitary and
carry the copies $j_i(V)$ of the common full good space onto
one another. For $a=a_{i,0}$, extension of integral frames gives
$a\rho(s)=U_sa$ with $U_s$ unitary, including the character
factor. Taking adjoints gives $a^*a\rho(s)=\rho(s)a^*a$.
Thus $a^*a$ preserves $j_i(V)$, the common image of the level
averages and $p_{\rm good}$, all combinations of these translations.
These are the node-space hypotheses.

For the square in the diagram put
\[
 \eta_{\xi,i,n}=\xi_l/\xi_j,\qquad
 L_{\xi,i,n,a}=L^{S_\xi}(a,\eta_{\xi,i,n}^{\rm bc}),\qquad
 \ell_{\xi,i,n}=q_\xi^{t^2}\prod_{a=1}^t|L_{\xi,i,n,a}|^2 .
\]
Here $S_\xi$ specifies the chosen halves, with the factors at
the marks and their conjugates omitted. The weight of $\eta$
is $(j-l)\Delta_r$, and admissibility gives the required tame
conductor. In the forward square the two middle groups have
ranks $d_{n+2},d_n$, and the outside sum has rank $2d_{n+1}$.
In the reversed square the middle groups both have rank $d_{n+1}$.
The signed lists give equality of the two sums of negative
indices, and $t>h$ and the weight gap give the signature
inequalities of Theorem~\ref{ch6:thm-exchange}. In both cases
the product prescription is $\eta^{-1}u^{d_{n+1}}$.

\begin{proposition}[The interval determinant]\label{ch6:prop-interval}
Under the node-space hypotheses the comparison lifts and the
weighted chain are injective. For the Gram matrix $P_\xi$ of
the chain on any fixed basis of $V$, in the algebraic target
norm, we have
\begin{equation}\label{ch6:eq-interval-ratio}
 \begin{aligned}
 \frac{\det P_1}{\det P_\xi}
   &=C_0(\xi)\prod_{j=1}^m\frac{Z_j(1)}{Z_j(\xi)},\\
 C_0(\xi)
   &=\left(\prod_{v\in Q_\xi}q_v\right)^{mhtD}
      \prod_{i+n+2\le m}\prod_{a=1}^t
             \left|\frac{L_{1,i,n,a}}{L_{\xi,i,n,a}}\right|^D .
 \end{aligned}
\end{equation}
The same identity holds after a common non-zero scalar
normalisation of the chain.
\end{proposition}

\begin{proof}
Apply the two finite matrix identities of
Section~\ref{ch6:sec-triangle} to the preceding square law.
The point identity uses $e=t$ and the Fourier identity uses
$e=0$. With the weights suppressed on individual arrows they give
\begin{equation}\label{ch6:eq-interval-squares}
 \begin{aligned}
 w_na_{i+1,n}d_{i,n}
   &=c_f w_{n+2}d_{i,n+1}a_{i,n+1},
 & |c_f|^2&=C_f/\ell_{\xi,i,n},\\
 a_{i,n+1}r_{i,n}
   &=c_r r_{i,n+1}a_{i+1,n},
 & |c_r|^2&=C_rq_\xi^{-t(t+2d_n)} .
 \end{aligned}
\end{equation}
The $C_f,C_r$ are independent of $\xi$ and may initially be
zero. In the second identity the singular terms in the Fourier
sum vanish by the last assertion of
Proposition~\ref{ch6:prop-square-law}.

Adjoint transport and finite Fourier inversion give
\[
 d_{i,n}^*=\rho_{i,n}r_{i,n}C_{i+1,n}^{-1},\qquad
 |\rho_{i,n}|^2=q_\xi^{-d_nd_{n+1}},
\]
where $C$ is the unitary central translation. Indeed the
self-dual Fourier factor on $d_nd_{n+1}$ residue coordinates
has this squared modulus. Moving $C^{-1}$ through an inclusion
costs only a unit phase. At the first edge the identification
of opposite forms gives $d_{i,0}=s_i a_{i,0}^*$.
Thus the central and adjoint identities are those of
Proposition~\ref{ch6:prop-triangle}, with the central translation
moved to the output if necessary.

Write $L_{\xi,i}=a_{i,0}j_i$ and $M=h+t$. We compare its
Petersson Gram operator with that of $u_{\xi,i+1}$.
The source infinitesimal characters agree, and the finite
isometries identify the lattices, halves, levels and good
idempotents. Proposition~\ref{ch5:prop-hecke} gives equal
dimensions $D$ and equal determinants for the common spherical
convolution. To see that it is the same convolution, at an
unmarked split place both models have the integral matrix
indicator of norm one, the same splitting character and the
same source twist at rank $M$. At an inert place the vacuum
coefficient is $(-q_v)^{-k_g}$ for lattice intersection index
$q_v^{2k_g}$, which the isometries preserve. Insert the
mass-one spherical idempotent at the additional marks on the
two level-invariant sources.

The real projections are non-zero by the signed calculation
above. The convergence and invertibility calculation following
\eqref{ch6:eq-doubling} applies since $M>2h$, with the split
inclusion at a fixed mark. In particular both lifts are
injective. Here the rank inequality supplies convergent
doubling, and the projections and finite coefficients supply
detection. At $v\in Q_\xi$ put $q=q_v$ and
$N_s=\#\GL_s(k_v)$. The local scalars on the source are
\[
\begin{array}{c|c|c}
 &\text{number of residue positions}&\text{Gram scalar}\\ \hline
 \text{point}&1&q^{-Mh}/N_h\\
 \text{comparison}&q^{th}N_h&q^{-Mh}q^{th}N_h
                                  =\prod_{a=1}^h(1-q^{-a})
\end{array}
\]
For the point the translating subgroup is the principal kernel.
For the comparison datum the upper block is invertible and
the determinant character cancels the source character on the
whole integral group. Equivalently, summing translates of the
condition that the upper block be the identity gives exactly
one term at each invertible block. The factors at the fixed
marks do not vary.

We can now apply Proposition~\ref{ch6:prop-triangle}. It proves
injectivity of the chain and non-vanishing of the forward square
constants. Its determinant identity then gives non-vanishing
of the reverse constants as well. In a fixed row the reversal
factors telescope, with successive squared quotient
$q_\xi^{d_{n+1}(d_{n+2}-d_n)}=q_\xi^{2t(d_n+t)}$.
Multiplication by $|c_r/c_f|^2$ leaves
$q_\xi^{t^2}\ell_{\xi,i,n}$ times a fixed factor per square.
Consequently the Petersson determinant ratio is
\[
 \left(\frac{H_1}{H_\xi}\right)^{D/2}
 \prod_{i<m}\frac{\det(L_{1,i}^*L_{1,i})}
                       {\det(L_{\xi,i}^*L_{\xi,i})},\qquad
 H_\xi=\left(\frac{w_0^{m+1}w_1^m}{w_m}\right)^2
        q_\xi^{t^2\binom m2}\prod_{i+n+2\le m}\ell_{\xi,i,n}.
\]

It remains to convert the target norms. At level $J$ a finite
class $g$ contributes $\vol(J)/|\Gamma_g|$ times the compact
integral, where $\Gamma_g$ is its rational stabiliser. Averaging
the projection on a unit vector over the compact group gives
the identity divided by the dimension of its representation,
by Schur's lemma and the trace. Hence the algebraic Gram form
is the Petersson form multiplied by $[K:J]\dim\pi_\infty$,
also for a right level character.

At $v\in Q_\xi$ the inclusion successively preserves the flag
of block sizes $h,t,\ldots,t$, with the determinant characters
on its diagonal blocks. The order of its stabiliser, or of the
opposite parabolic, after $s$ steps is
\[
             A_s=N_hN_t^s q^{sht+\binom s2t^2}.
\]
Indeed the strict triangular blocks are free. Counting flags
therefore gives the two indices $N_{d_m}/A_m$ and $N_M/A_1$.
In the positive $D$-th root of $\det P_\xi/\prod_jZ_j(\xi)$
the contribution from the indices, the group orders in
$H_\xi^{1/2}$ and the local Gram scalars is
\[
 \frac{N_{d_m}}{A_m}\,
 \frac{N_h^{m+1}N_M^m}{N_{d_m}}\,
 \left(\frac{A_1}{q^{th}N_h^2N_M}\right)^m
       =q^{-mht-\binom m2t^2}.
\]
The explicit residue power of $H_\xi^{1/2}$ and the square
roots of the $\ell_{\xi,i,n}$ together contribute
$q^{\binom m2t^2}$. This leaves $q^{-mht}$ and the absolute
special values. Division into the untwisted determinant proves
\eqref{ch6:eq-interval-ratio}.
\end{proof}

This calculation uses admissibility alone. The height of the
special-value factors will require the simultaneous choice of
twists.

\subsection{The Bessel series and the cuts}

Put $M_0=p_0p_1$, $m=2\varrho+2$. Recall the normalised map
of Chapter~5,
\[
 P(\phi)(g)=(\vol(K_{M_0})V_U)^{-1/2}
       \sum_{\gamma\in B(F)\backslash\Un(V)(F)}
                                      \Xi_\phi(\gamma g).
\]
The seed is supported over $B_fK_{M_0}$, has the inverse
generic character of the initial moment map on $U$, and
restricts on the definite middle group to the contragredient
Bessel packet with finite coefficient $\phi_H$. We use the
source identification of Chapter~5. With $\delta_E$ the
anti-invariant generator of the different, the moment parameter
$j_0=\delta_E^{-1}$ gives $q_T=-1/M_0$. On the string of
length $2\varrho+1$ the Gram entries on the antidiagonal are
$\varepsilon_a=1$ except for $\varepsilon_\varrho=-N$.
The first shortening takes $e_a$ to $t_ae'_a$, killing the
last vector, with
\[
 t_a=q_T\varepsilon_{a+1},\qquad
 t_{2\varrho-1-a}=1\quad(0\le a<\varrho).
\]
Use the successive shortenings $T,T'$ of Chapter~4 with
$T'^\dagger T'=TT^\dagger$. At stage $j\le m-2$ the string
has length $m-1-j$ and the definite complement has rank
$n_j=k+j(t+1)$. The last pair retains the length-one line
with its sign reversed, giving an enlarged definite target
$X_m$ and the restriction to $Y$ of rank $n_m-1=d_m$.

For a terminal coefficient test $z$ descend through all the
arrows, writing $z_j$ for the successive tests. A marked
inclusion has a unit maximal minor. The absolute descent
estimate of Chapter~4 therefore applies at each step to
$\int|z_{j+1}(h)\Theta_j(g,h)|\,dh$. Its rapid decrease
majorises the absolute seed integral, and the two absolute
orbit sums in Proposition~\ref{ch4:prop-transfer} are integrable
against the descended test. Iterating the estimate gives the
same assertion with the preceding cut points fixed, including
the compensator integrations in the double step and the final
length-one pairing. Only the bound on the finite source
coefficient is used here, so arbitrary source forms are
permitted. A fixed real translate of the seed merely changes
the Schwartz seminorm constant.

Apply Theorem~\ref{ch4:thm-stage} and
Proposition~\ref{ch4:prop-iterated}, grouping successive
shortenings by Proposition~\ref{ch4:prop-double}. The common
middle variable of two principal slices is integrated once.
This point matters at $N$, where the resulting finite datum
does not factor into two independent vacua.

\begin{proposition}[The cut at the level prime]
\label{ch6:prop-level-cut}
For a ramified source every non-zero cut through length one
has representatives integral above $N$. At every even stage
the restricted input is ramified there. In each double step,
including the terminal pair, the local datum is the correlated
translation sum of Chapter~4, with the first pole on the
original arithmetic half. The final datum is understood up to
an integral diagonal unit on the retained line.
\end{proposition}

\begin{proof}
First, a finite left Bessel translate of a cut point does not
alter the function passed to the next stage. Indeed in the
integral over $[B]$ defining that function substitute
$r\mapsto r b^{-1}$ for a change $x\mapsto bx$, $b\in B_f$.
The Bessel group is unimodular, and the substitution applies
also to the two absolute majorants. We keep the original
coset weight $\vol(J)/\mu(t)$. It thus suffices to prove
support in $B_vK_v$ at each $v\mid N$.

At the initial cut this follows from the support of the seed.
Order the definite basis by the permutation $P_0$ interchanging
$x_1$ and $x_k$, so the distinguished coordinate is last.
For $g_t=u_th_tk_t$ we can take $u_t=h_t=1$ above $N$.
Writing $h^P=P_0hP_0^{-1}$, the finite coefficient at $a_f$
is
\[
 \chi_f(u_t)D_0\rho_{\infty,0}(P_0)^{-1}
                              \phi(a_f^P h_t^P),
\]
where $D_0$ is the fixed source identification. In particular
the last-row level and ramification are precisely those of
the arithmetic source.

Work at one split place above $N$, writing $-$ for the first
pole half and $+$ for its conjugate. All the calculations are
unchanged by adjusting the effective oscillator parameter by
a unit. Indeed the successive maps are transported by graded
unit isometries, with the common split scalar $(j_0/j'_0,1)$
on the maps, and the pole half stays fixed. Write $O$ for the
local integers. At an odd string let $z$ be the middle vector
and $e$ the last definite vector. The grade-zero lattices are
\[
 \begin{aligned}
 \Lambda_+&=X_{O,+}+Oz_++O N^{-1}(e_++z_+),\\
 \Lambda_-&=\sum_{a\ne e}Oa_-+O(e_-+N^{-1}z_-)+Oz_- .
 \end{aligned}
\]
The string intersection $I$ and its projection $I^\#$ agree
except that the middle intersection is $N$ times the projection.
Choose the positive grade lattices recursively by transporting
them under the shortening and take the dual negative grades.
At an even string the string lattice is self-dual. In this
notation the successive maps satisfy
\[
                 T(I^\#)=I',\qquad T'(I')=I'' .
\]
To check the middle normalisation, the right-hand coefficients
of each odd shortening are one. The next even shortening has
coefficient $1/N$ at grade one and coefficients one to its
right, by the moment recursion. The preceding adjoint has
coefficient $-1/N$ there. Thus compatible generators of two
successive odd middle lines differ from the original generators
by alternating signs. The last middle intersection is still
generated by the original length-one vector.

Suppose a principal slice at a target point $h$ is non-zero.
Pass to the associated graded of $h\Lambda'$. This amounts to
removing a grade-raising isometry, by choosing successive
lifts of the graded bases and their duals. On the source a
Bessel translate preserves the projected graded string lattice
$I^\#$, since it fixes the string quotients and the middle
vector. The moved vacuum is fixed under the Heisenberg
translations of the Hom lattice between the two moved lattices.
On the principal positions this says that the specified
images under $T$ belong to the corresponding graded target
lattices: testing against the dual position lattice gives
exactly these containments. They include the positive string
coordinates, the first negative coordinate for an even target,
and the middle vector for an odd target.

There is a second test. Right invariance under $K'$ and left
generic equivariance imply that the generic character is
trivial on the grade-raising stabiliser of $h\Lambda'$.
It has the same value on passing to the graded lattice, since
only the part raising grade by two enters the character. Write
$A=TT^\dagger$ on the target. Testing on an elementary
transvection between successive string grades, with its
negative adjoint on the dual grades, pairs its free entry
with the corresponding entry of $A$. The free entries run
through the Hom lattice of those grades. Triviality of the
character therefore requires $A$ to carry the higher line
lattice into the next lower one, by duality of the trace
pairing. At the middle block the same test uses all the
linear forms on that block.

These tests determine the lattice from the middle outwards.
For an even target the two central containments are equalities
by duality. The moment map carries successive reference line
lattices onto one another except at the crossing from grade
one to grade minus one, where its image has index $N$ on
each half. Indeed $T^\dagger(I')=I\cap\operatorname{im}
T^\dagger$, and only the old middle intersection differs from
the projected lattice. The transvection test now gives the
reverse of each positive containment in succession, and
duality gives the negative grades. For an odd target the
same argument starts at the middle line if its generator is
primitive in both halves: there
$A(I^\#)=I\cap\operatorname{im}A$ in the target notation.
The grade-zero lattice is then the displayed glued lattice
up to an isometry of the definite block, by completing the
primitive vector and its dual. Otherwise the norm $-N$ forces
divisibility by $N$ on just one half. The middle line then
splits off integrally, since its two line lattices are dual.
This proves the integral Bessel orbit assertion except for
the split grade-zero alternative.

At an odd endpoint all grades are even. The isometry removed
in grading thus belongs to the generic unipotent group, and
changes the value only by a phase. In the split alternative
the middle-line reduction of the two vacua separates the
outside source coordinate from the target. Indeed the two
middle coefficients must agree in the isotropic reduction,
and the split target line allows either $Oz_+$ or
$N^{-1}Oz_+$ independently of its definite block. The
remaining source lattice is accordingly $X_{O,+}$ or
$X_{O,+}+ON^{-1}e_+$. In either case the kernel is invariant
under the source scalar units. Averaging over their residue
group kills the ramified input. In the integral alternative
the joint datum is invariant under simultaneous scalar units
at the two outside vertices. Moving the target average to
the source proves ramification at the next even stage. This
proves the support and ramification assertions by induction,
using the first paragraph to choose representatives
simultaneously above $N$.

We identify the surviving datum explicitly. At integral
representatives the two compensator integrals of the
middle-line reduction have their integral volumes. On the
joined plus half, reduction along the common isotropic line
identifies the two fractional middle coefficients. The
remaining lattice is the standard lattice enlarged by
$ON^{-1}(e_++e'_+)$, where $e,e'$ are the outside last
coordinates. If the middle rank is $d'$, expansion in its
cosets gives the joint vacuum, up to the fixed measure scalar,
as
\begin{equation}\label{ch6:eq-correlated}
 \sum_{y\in(O/NO)^{d'}}
 U_{N^{-1}y e^{\mathsf T},-}v_1
       \ \otimes\ U_{N^{-1}e'y^{\mathsf T},+}v_2 .
\end{equation}
Here $U$ denotes Heisenberg translation, in paired coordinate
bases. Undoing the join adjoints the first block, transposing
it and exchanging the halves. A common minus sign is absorbed
by $y\mapsto-y$. This explains both the last column on the
first half and the last row on the other.

For the terminal pair the flipped line itself supplies $e'$.
In the local unit basis $z/(1,N)$ the same two displayed
grade-zero lattices give \eqref{ch6:eq-correlated}. Replacing
$(1,N)$ by the global $\pi$ with $\pi\bar\pi=N$ and the
prescribed pole half changes this basis by a norm-one integral
unit. The corresponding right translation commutes with the
last-line shift. On a tableau coordinate its multiplier is
the unit raised to the number of last indices plus the
determinant exponent, so it preserves the shifted gauge.

Finally a last-row fixer modulo $N$ on the minus half fixes
the last vector modulo $N$ on the plus half. Hence the outer
last-row levels preserve the enlarged lattice, and the entire
middle integral group preserves the Hom lattice. The integral
group on $Y$ embeds in the last of these outside levels.
This verifies the levels in the correlated double lift.
\end{proof}

\subsection{The arithmetic coefficient forms}

We describe the remaining local normalisations together. Write
$R=n_m$ for an upper bound on the definite ranks. In the
following table the denominators refer to the expansion in
translated definite vacua, apart from fixed measure scalars.
\[
\begin{array}{c|p{.35\linewidth}|p{.37\linewidth}}
 \text{place}&\text{choice of cut}&\text{definite datum}\\ \hline
 v\nmid M_0N,\ v\notin Q_\xi&
 Integral, with scaled antidiagonal string lattices&
 The two ordinary vacua\\
 v\mid M_0&
 Integral in the split frames, with the inclusion read on
 the half dividing $\bar\alpha_0$&
 One-sided poles, with clearing factor dividing $p^{4R^2}$
 for a middle pair\\
 v\in Q_\xi&
 Compact modulo the Bessel group&
 Finite sums with denominators supported on the residue
 characteristic\\
 v\mid N&
 Integral on ramified inputs&
 The common sum \eqref{ch6:eq-correlated}
\end{array}
\]

Here are details of the first three entries. With the different
absorbed in the Hom scale, the arithmetic pairing has unit
parameter and character of conductor $O_v$. On the scaled
antidiagonal lattices the successive shortenings away from
$M_0N$ have unit coefficients on the surviving lines. The
first-position test and the generic stabiliser test therefore
give the integral orbit, using the integral even-step
compensator of Chapter~4 also at the split dyadic places.
The contraction of the two vacua is the vacuum. At length one
this just integrates the vacuum over the standard line lattice.

At a fixed prime $p$ the scaled maps $(1,p)T$ transport the
successive string lattices onto one another. Lifting the
residue inclusion gives the same integral orbit test. The
two principal congruence groups agree in the inverse-transpose
frames on the two halves. Finite Fourier inversion of an
integral position class introduces poles on the dual half
only. The two matrix positions have at most $2R^2$ entries
in all, and the two compensator integrations at most $2R^2$
further residue variables. This gives the stated clearing
factor. In the terminal pair put any excess dilation into a
translation of the retained line, leaving the same one-sided
bound. At an additional mark Fourier inversion on a sufficiently
fine finite lattice quotient has only residue-characteristic
denominators. The finite orbit-cut argument of
Theorem~\ref{ch4:thm-stage} now gives integral representatives
outside $Q_\xi$, with multiplicities supported on $Q_\xi$.
In particular all multiplicities are one at $\xi=1$.

When expanding \eqref{ch6:eq-correlated} into single lifts,
group the vectors $y$ into orbits of the middle compact group
$K'$. The integrals for members of an orbit agree by translation.
Its size $[K':K'_y]$ cancels the stabiliser volume
$[K':K'_y]^{-1}$ on changing to the measure giving $K'_y$
mass one. No denominator from the middle group is incurred.

By Corollary~\ref{ch4:cor-typed} the finite forms separate from
the real functionals at every even stage. Compact integration
identifies their coefficient operators with the Schur-jet
matrices of Chapter~4. Indeed the matrix coefficients of the
exterior tensor action are the products of minors in the
joint harmonic polynomial. Pairing with the Fock series gives
$\sum_\nu P_\nu\nu!F_\nu$ on these products. The two actions
agree on the irreducible coefficient modules, and Burnside's
theorem \cite[XVII, Corollary~3.4]{Lang02} identifies their
matrix coefficients up to a single scalar per arrow. This
comparison respects contraction over the middle module, hence
also arbitrary joint finite data. The determinant powers are
those of Theorem~\ref{ch4:thm-twisted}.

Use the terminal branching of
Proposition~\ref{ch4:prop-restriction}. Move the finite
translation of the last line to the evaluation point and
absorb its algebraic determinant phase, of modulus one at
every conjugate. The integral branching matrix after the
last-line shift has multiplier $\prod_\tau s_\tau^{b_{\rm res}(\tau)}$.
The factor $c_\pi$ cancels this shift in the terminal gauge,
so restriction preserves the valuation.

The unweighted upward kernels are precisely those of the top
row of the triangle. At a mark the principal cut level in rank
$d_j$ has index $\#\GL_{d_j}(k_v)$ in the integral group.
Thus changing the cut measures to the triangle measures
supplies exactly the factors $w_j^{\rm lev}$, up to fixed
measure constants. Theorem~\ref{ch4:thm-separation} and
Proposition~\ref{ch4:prop-normalise} give one common scalar
normalisation of the coefficient form $F_\xi(y)$ of the
weighted chain. The scalar separating the real integrals is
non-zero, since the chain is injective and the projected
Bessel series span a non-zero space. In this normalisation
$F_\xi(\rho(s)P(\phi))$ is the sum of the definite branching
restrictions with cut weights $\prod_j\mu_j(t_j)^{-1}$.
In particular the scalar comparing the row and column
evaluations is one.

More explicitly, for a terminal test $z$ and its full descent
$z_0$, the coefficient of a residue translate is read as
$\langle z_0,\rho(s)y\rangle$, with the common normalisation
included in the test. Delta tests in the integral coefficient
coordinates give every ordinary evaluation. If $h_c$ are
class representatives at the terminal level $J_\xi$, choose
$a_c$ rational with $a_ch_c$ integral above $\ell$. The
coordinates at $\iota$ are
\[
       \rho_{\infty,Y}(a_c)F_\xi(y)(h_c)=F_\xi(y)(a_ch_c).
\]
By Proposition~\ref{ch5:prop-gauges} integrality is independent
of these choices. The pairing is
$\sum_c|\Gamma_c|^{-1}\overline{F(h_c)}^{\mathsf T}G_YF'(h_c)$,
divided by the auxiliary index if evaluated at a finer level.
The right level character cancels in this expression. Extending
a residue matrix by identity blocks through the inclusions
transports the starting action to integral terminal translations
and unit character factors. In particular it acts integrally
in the displayed gauges.

\subsection{One rescaling for the short rows}

Retain the filling identity of Chapter~3 and the split weight
summand used in the arithmetic coefficient construction.
Theorem~\ref{ch5:thm-B}, Proposition~\ref{ch5:prop-rows} and
Corollary~\ref{ch5:cor-ramified}, with the full good-space
dimension estimate, give independent rows
\[
 y'_a=\rho(s_a)p_{\rm good}P(\phi_a),\qquad
 |\mathcal T_0|D_X\le5D\log(1+2b^2),\qquad
 n\ge(1-149b^{-4})D .
\]
Here $s_a\in\mathcal T_0$, the $\phi_a$ belong to the ramified
spanning set of Proposition~\ref{ch3:prop-initial-forms},
and each block $J_s=\{a:s_a=s\}$ has size at most $D_X$.
In particular $n\ge1$, $D-n\le4D/b^2$ and $D\le2n$.

We use the common Taylor scale $\beta c_K$, where $\beta$ is
the period correction clearing the conjugated reference ideal.
It is a unit at the small non-split primes and at $N$. To
recall why the generic integrality estimate includes the
dyadic primes, comparison of the quadratic terms in
\eqref{ch2:eq-inert-odd-log-multiplication} gives
\[
                  dc_0=-\sum_w\frac1{x_0(w)}
\]
over non-zero $\sqrt{-d}$-torsion modulo sign. The $x_0(w)$
are units away from $d$ by prime-to-characteristic reduction
on the integral cubic \cite[VII.2--3]{Sil09}.
Lemma~\ref{ch2:prop-Hurwitz-theta} therefore applies there.
Using a prime-to-$\ell$ frame and the different correction in
the linear forms of the translated vacuum gives integral
factorial jets at every $\ell\ne d$ for integral positions,
also for a pole killed by a multiplier whose conjugate is an
$\ell$-adic unit. At $2$ take the multiplier congruent to one
modulo two. The factor $\beta$ clears the remaining reference
ideal denominators, including those at the conductor primes.

For use in the index calculation the following table records
the lower valuation $u_\ell$ on the unprojected cut columns
and the determinant cost $D_Xd_\ell$ of the source change of
basis. The bounds hold at each embedding, uniformly for all
twists allowed there.
\[
\begin{array}{c|c|c}
 \ell&u_\ell&d_\ell\\ \hline
 \ell<x_1\text{ inert, non-exceptional}
        &\gain_\ell-2\loss_\ell&0\\
 d      &\gain_d-2\loss_d&0\\
 \ell\text{ exceptional}
        &\gain_\ell-2\loss_\ell&\loss_\ell\\
 N      &-(4mfb-1)&fb\\
 \text{remaining primes}&0&0
\end{array}
\]
Indeed Theorem~\ref{ch4:thm-div-class} and
Proposition~\ref{ch4:prop-ramified} give the first two rows.
At an exceptional prime use Proposition~\ref{ch4:prop-datum-exc}.
The source coset character is a unit and commutes with the
Hecke calculation away from its support, so the same source
sublattice works for every refinement of the cuts. At the
remaining primes the integral translated kernels and the
free-level class sums give the last row, using the fixed-prime
clearing factor in the common normalisation.

At $N$ intersect the ramified integral lattice with the
condition that the $(m/2)$-th iterate of the level operator
of Proposition~\ref{ch4:prop-colength-N} be integral in the
shifted gauge. Its colength is at most $e_NfbD_X$, where
$e_N$ here denotes the ramification index of the coefficient
field. Integral translates trivial above $N$ preserve the
condition. In particular refinement away from $N$ leaves this
one source lattice unchanged. By Proposition~\ref{ch6:prop-level-cut}
and Theorem~\ref{ch4:thm-N} the valuation after undoing the
last shift is at least
\[
 v(\mathrm{Cst})-\sum_{j<m}
                 (fn_{j+1}+\mathrm{tw}_j+\mathrm{bc}_j).
\]
In adding the determinant losses, the rank-one covariance
factor on $x$ has valuation between
$-v(\xi_E(\operatorname{num}x))$ and
$v(\xi_E(\operatorname{den}x))$. Thus a covariance exponent
$e$ and determinant exponents $c_\tau$ cost at most
$f(|e|+\max_\tau|c_\tau|)$ on a single last-line dilation,
and nothing on integral units. Adding these costs for the
dilations in $\mathrm{Cst}$ and the stage twists, with
$c_\tau=\kappa(\tau)+3r^8-\lfloor n_1/2\rfloor$ at the first
stage and $2r^8-(t+1)$ thereafter, gives total loss at most
$4mfb-1$, including the $fn_{j+1}$ terms. The away-from-$N$
coefficients are integral here. This proves the level row
with the original ramified source lattice.

Let $T$ consist of $N$ and the non-split primes below $x_1$.
Put
\begin{equation}\label{ch6:eq-row-scale}
 e_\ell=\lfloor u_\ell\rfloor\quad(\ell\in T),\qquad
 q_{\rm res}=\prod_{\ell\in T}\ell^{-e_\ell},\qquad
 y_a=q_{\rm res}y'_a\quad(1\le a\le n).
\end{equation}
Set $e_\ell=0$ off $T$. For any completion to a basis with
algebraic terminal values let $\Lambda_{\xi,\iota}$ consist
of the algebraic coefficient vectors whose combinations of
the $F_\xi(y_a)$ are integral in the above gauges.

\begin{proposition}[The short rows]\label{ch6:prop-short-rows}
The first $n$ rows have algebraic terminal values at every
admissible twist. They satisfy condition~\ref{ch3:cond-index}
of Proposition~\ref{ch3:prop-twisted} in the full coefficient
lattices, with
\[
                \delta=10D\log(1+2b^2)\,fa\cL^3 .
\]
Their untwisted coefficient vectors $v_a$ satisfy
$\|\sigma(v_a)\|_G^2\le\exp(h_0+\cE-fa\cL^3)$ for every
$\sigma\in\Emb$.
\end{proposition}

\begin{proof}
Fix $\iota=(\ell,i)$ and a block $J_s$. Apply the source
change-of-basis argument of Chapter~5 to the sublattices in
the table. The colength at $N$ is divided by the ramification
index in our valuation. We obtain one algebraic matrix $w$
with $|\det w|_\iota\ge\ell^{-D_Xd_\ell}$ giving valuation
at least $u_\ell$ on every translated cut column, for every
allowed twist and terminal evaluation. The same calculation
on a singleton gives algebraicity, since the change of basis
is invertible and the cut expressions are algebraic. Every
twist is allowed at some prime. Write
$p_{\rm good}=\sum_g a_g\rho(g)$, with $|\mathcal G|a_g$
integral. The row identity just proved gives on the changed
block a sum of the translated columns with coefficients $a_g$.
Since $|q_{\rm res}|_\iota=\ell^{e_\ell}$, the rows of
$\ell^{v_\ell(|\mathcal G|)}w$, padded by zeros outside
$J_s$, belong to every $\Lambda_{\xi,\iota}$ in question.
Their determinant cost is at most
$D_Xd_\ell+|J_s|v_\ell(|\mathcal G|)$. By
Proposition~\ref{ch4:prop-budget} and Theorem~\ref{ch5:thm-L3}
the summed cost is at most $2D_Xfa\cL^3$ per block. Summing
over $\mathcal T_0$ gives the asserted index.
\end{proof}

For the size assertion apply the raw estimate to these same
rows. At $\xi=1$ the cuts and the expansion of the correlated
pairs give the presentation of
Definition~\ref{ch4:def-presentation}, by
Proposition~\ref{ch4:prop-normalise}. The exterior tensor
realisations insert the coefficient spaces isometrically,
adding unit top wedges in the new full columns. Changing the
Taylor scale multiplies the stage jet by $\beta^{B_j}$ for
$B_j$ boxes. Thus the additional logarithmic cost at $\sigma$
is $2\sum_j B_j\log|\sigma(\beta)|$; the conjugate bound for
the period correction, with the box counts of Chapter~4,
keeps the raw estimate within
$\Raw+\cE-3fa\cL^3$, including the residue projection and
the terminal class sum as in Theorem~\ref{ch4:thm-arch}.
Finally $\gain_N=0$, and the errors in \eqref{ch6:eq-row-scale}
are $2\loss_\ell$ below $x_1$ and $4\loss_N-1$ at $N$.
The prime-sum cancellation of Proposition~\ref{ch4:prop-gains}
and Theorem~\ref{ch4:thm-interface} gives exactly
\eqref{ch3:eq-A-size}. Thus the rational rescaling used for
the index also gives the short-form bound.

It remains to justify the node spaces and to supply the
$D-n$ missing rows. The latter construction will use the
freedom to normalise those rows separately.

\section{Supplementary rows from two paths of lifts}
\label{ch6:sec-supplementary}

The estimate of Corollary~\ref{ch5:cor-ramified} leaves at most
$149b^{-4}D$ dimensions to be filled. We can therefore afford much
longer vectors in these dimensions. We shall obtain them by restricting
forms from a group of rank one more. To estimate their lifts we move
the restriction period until both groups are definite.

\paragraph{The spaces of forms.}
At a node of the interval triangle take the bounded smooth cusp forms
of the prescribed principal level fixed, at each real place, by
$R(d_\pi\bar c)$, where $c$ is the coefficient of the prescribed
vector and $d_\pi$ its formal degree. Use $\bar c$ in place of $c$
for the conjugate type. These spaces are finite-dimensional, their
members are rapidly decreasing on reduction sets, and the arrows,
descents and reverse arrows of Section~\ref{ch6:sec-interval} map
them into the indicated spaces, with absolutely convergent pairings.

Indeed, Lemma~\ref{ch3:lem-coefficient-line} fixes both the compact
type and the infinitesimal character. On the finitely many classical
quotients \cite[Theorem~5.1]{Borel63} apply Harish-Chandra's
finiteness theorem \cite[Theorem~8.4]{BorFin} and rapid decay
\cite[Theorem~A]{MS12}. For the latter, adelic constant terms give
the classical ones by strong approximation in the unipotent radical.
The theta sum is bounded on reduction sets by a polynomial in the
two heights. Indeed, in real position dimension $d'$ the sum of the
$L^2$ norms of words of length at most $2d'+1$ in coordinates and
derivatives bounds the lattice sum by Sobolev's inequality. Conjugating
the words by the oscillator costs at most this power of the height
in each variable. Thus rapid decrease permits integration and the
coefficient moments permit insertion of both projectors. Moving the
source projector to the datum and using $P'Pv=Pv$ gives the target
equation, also with the variables interchanged. The resulting
moderate-growth function is cuspidal: in its constant term disintegrate
the reproducing integral along the conjugated real unipotent radical,
on which the translated discrete-series coefficient has integral zero.
The moment bound just given justifies the disintegration. Rapid decay
now gives boundedness. Principal units fix the residue data and the
determinant characters, and the other lattice stabilisers fix the
vacua. This argument works at any marked depths.

At rank $r$ the projectors agree under the source identifications.
Normality of principal level gives stability under the lattice
stabilisers, and central translation in either direction preserves
all the spaces. This verifies the node-space conditions used in
Proposition~\ref{ch6:prop-interval}, so that \eqref{ch6:eq-interval-ratio}
and Proposition~\ref{ch6:prop-short-rows} apply with the common
normalisation of Section~\ref{ch6:sec-interval}.

\paragraph{Restriction.}
Write $H=\Un(W)$, $G=\Un(W\perp Ee)$, with $\dim W=n_0$ and
$(e,e)=1$, and let $i$ fix $e$. Write $K_H(M),K_G(\mathfrak a)$
for principal levels, using a generator $\mathfrak a\in\cO_E$
in the second notation. Put $V_*=\prod_w\operatorname{vol}
\{h:\|h-1\|_{\rm op}\le1\}$ on $H_\infty$. In the next proof all
matrix norms are operator norms.

\begin{proposition}\label{ch6:prop-bordered}
Let $c,c'$ be products of unit highest-line coefficients on
$H_\infty,G_\infty$, of formal degrees $d_H,d_G$, with opposite-sign
gaps at least $4A,2A$, respectively, where
$A\ge16(n_0+1)^2+4f(n_0+1)$ is integral. For $\Omega\in G_\infty$ put
\[
 K(v)=\overline{c'(\Omega^{-1}i(v)\Omega)},\quad
 J=\left|\int c(v)K(v)\,dv\right|,\quad
 I=\int|c(v)|\prod_w\|v_w\|^{2A}\,dv,\quad
 M_\Omega=\prod_w\|\Omega_w\|.
\]
Choose $0<\epsilon_0\le1$ so that
$d_H\|c(v^{-1}\cdot)-c\|_1\le1/2$ for
$\max_w\|v_w-1\|\le\epsilon_0$. For a positive integer $N_*$ in
the absolute different put $B=2N_*(2f)^2$, $C=2fn_0\,\mathrm{rd}_E$,
$\tau=(\epsilon_0/(100Mn_0^2BC))^{n_0}$ and
$R=\min_w|w(\mathfrak a)|$. Suppose $K_H(\mathfrak a)\subset K_H(M)$,
$J>0$, $R\tau\ge4$ and
\[
 d_H V_*2^{12fA}M_\Omega^{4A}I(R\tau)^{-A}\le J/2 .
\]
Then the functions $h\mapsto Z(i(h)(\Omega,1))$, with $Z$ in the
$c'$-space of level $K_G(\mathfrak a)$, separate by Petersson
pairing the bounded continuous cusp forms of level $K_H(M)$
fixed by $R(d_H\bar c)$.
\end{proposition}

\begin{proof}
Proposition~\ref{ch5:prop-decay} gives $I<\infty$ and $K\in L^1$,
since $\|\Omega_w^{-1}i(v_w)\Omega_w\|\ge\|v_w\|/\|\Omega_w\|^2$.
Translation continuity gives $\epsilon_0$. Suppose $y$ is orthogonal
to all the restrictions and put $S=\sup|y|$. For an adelic point
$x$ of $H$ and $\alpha\in G_\infty$ use the test
\[
 Z_\alpha(g)=\sum_{\gamma\in G(F)}
 c'\bigl(\alpha^{-1}(i(x)^{-1}\gamma g)_\infty\bigr)
 \mathbf1_{K_G(\mathfrak a)}\bigl((i(x)^{-1}\gamma g)_f\bigr).
\]
The real arguments $X,Y$ of distinct contributing terms have
$\max_w\|X_wY_w^{-1}-1\|>\eta$ for some $\eta>0$ independent
of $g$, since the finite condition on $\gamma\gamma'^{-1}$ bounds
its denominators. Covering $\|X_w\|\le s_w$ by balls of radius
$\eta/(2s_w)$ bounds their number by
$\prod_w(1+4s_w^2/\eta)^{2(n_0+1)^2}$.
Dyadic summation gives bounded absolute sums and locally uniform
convergence. Schur projection fixes each summand on the right.
The constant-term argument above gives cuspidality, and finite
volume gives square integrability.

If the first minimum at $x$ is below $\tau$, the cusp estimate
of Chapter~5 gives $|y(x)|\le S/2$. Indeed the small isotropic
subspace cut out by the successive minima gives representatives
of its radical quotient whose conjugates lie in $K_H(M)$ at finite
places and within $\epsilon_0$ of $1$ at infinity. Subtract the
zero cusp average from $y(x)$ and use the translation bound on $c$.
Otherwise the minimum at $i(x)$ is at least $\tau$, by the direct
sum with $\cO_Ee$.

Take $\alpha=i(u)\Omega$ and unfold against $\overline{Z_\alpha}$.
The orbits are indexed by $\gamma e$. The orbit of $e$ contributes
$\operatorname{vol}K_H(\mathfrak a)\int y(xr)K(u^{-1}r)\,dr$.
For clarity, the other vectors lie in $e+\mathfrak a L_x$, where
$L_x$ is the lattice integral in the frame $i(x_f)$, and are
$R\tau$-separated in the maximum real norm in the frame $i(x_\infty)$.
A vector of length $s$ forces the maximum norm of the real matrix
$i(x)^{-1}\gamma i(h)$ to be at least $s$. Reserve $A$ powers of
decay for this bound. To integrate the rest, two points of a fibre
with matrix norms $\le t_w$ differ on the right by an element of
norm $\le t_w^2$ at $w$. Covering these balls by translates of
the unit neighbourhood and summing dyadic shells as above gives,
after division by the same finite volume,
\[
 \left|\int y(xr)K(u^{-1}r)\,dr\right|
 \le S V_*2^{12fA}M_\Omega^{4A}
              \prod_w\|u_w\|^{2A}(R\tau)^{-A}.
\]
Here the vector count up to $s$ is at most
$(1+2s/(R\tau))^{2f(n_0+1)}$, starting at $s\ge R\tau-1$.
The two geometric sums converge by the choice of $A$.

Integrate against $\bar c(u)$ and put $r=uv$. Absolute Fubini
costs at most $S\|c\|_1\|K\|_1$. For $Q=R(d_H\bar c)$,
Lemma~\ref{ch3:lem-coefficient-line} gives $QR(v)Q=c(v)Q$, whence
\[
 \int\bar c(u)y(xuv)\,du=d_H^{-1}c(v)y(x).
\]
The resulting bound is $J|y(x)|\le JS/2$. Taking the supremum
proves the assertion.
\end{proof}

For the initial types take the smaller parameter and the negative
of the bordered parameter below. At each real place the two compact
weight matrices $D_0,D_1$ admit a real signed change of frame
$\Omega_w$, identical on the first $k-1$ coordinates, with
\[
 \operatorname{tr}(D_1\Omega_w^{-1}(X\oplus0)\Omega_w)
 =\operatorname{tr}(D_0X),\qquad
 \|\Omega_w\|\le(r+1)(6B_w)^{2m},\quad B_w=\kappa(w)-k/2 .
\]
Thus the linear phases cancel. With $A_*$ bounding both sets of
weights, the shifted parameters, $2000$ and $\|\Omega_w\|^2$, put
$N_0=(2r+1)^2$, $T=N_0\log A_*$. On the small operator ball where
both logarithms have Frobenius norm $\le10^{-12}/T$,
Proposition~\ref{ch5:prop-gauss} gives the product of the two
positive Gaussians up to the indicated errors. Isolating this ball
and summing the complementary coefficient tail by the Chapter~5
estimates leaves at least $A_*^{-17N_0}$ times the local reference
volume when the gaps exceed $10^{34}T^3$. Here
$\log A_*=O(m\cL)$, so $T^3=o(r^8)$. With $M=g_0=p_0p_1$,
$\kappa=b$ or $a/x_1$, $r\le3x^5$, $f\le x^{12}$ and
$m\le2\sqrt x$, substitution in the preceding bounds gives
$K_G(\alpha_0^h)$ with
\[
                         h=\lceil x^{35}\rceil .
\]
Indeed $R=g_0^{h/2}$, whereas the logarithms of $\tau^{-1}$ and
$(2^{12fA}d_H V_*M_\Omega^{4A}I/J)^{1/A}$ are $o(x^{35}\cL)$
with $A$ the least allowed integer.

\paragraph{The two grids.}
Write $G_z(i,j)$ for the space of rank
$r+z+i(t+z)+j(t-z)$, $z=0,1$, $0\le i,j\le m$.
Write $[l]_v$ for the decreasing unit-spaced list of length $l$
centred at $v$. The following table gives the parameters before
subtracting $1/2$ throughout if $z=0$ and $i+j$ is odd.
\[
\begin{array}{c|c|c}
 &\text{entries}&\text{sign}\\ \hline
 \text{stem}&[k-1]_{z/2}&+\\
 0\le s<m+z&-\kappa-(s+1)\Delta_r+z/2&(-1)^{s+\min(s,j)}\\
 1\le l\le i &[t+z]_{w_l}&+\\
 1\le l\le j &[t-z]_{-w_l}&+
\end{array}
\]
Use the conjugate node types. The signed-parameter calculation of
Section~\ref{ch6:sec-interval} gives horizontal lifts and vertical
descents, the latter transposes of forward kernels of the opposite
type. Put $\mu_l=\xi_0\rho^l$. The horizontal and vertical
prescriptions at rank $s$ are respectively
\[
\begin{array}{c|cc}
 z&H_l(s)&V_l(s)\\ \hline
 0&\mu_lu^{\lceil s/2\rceil}&\mu_l\xi^lu^{\lfloor s/2\rfloor}\\
 1&\mu_l\xi^lu^{s/2}&\mu_lu^{s/2}
\end{array}
\]
with the edge index the coordinate increased. The paths and the
identifications at a diagonal are
\[
\begin{array}{ccccc}
 G_0(0,m)&\longrightarrow&G_0(0,j)&\longrightarrow&G_0(j,j)=P\\
 &&&&\big\downarrow{\scriptstyle\oplus L_j}\\
 G_1(0,m)&\longrightarrow&G_1(0,j)&\longrightarrow&G_1(j,j)=Q
\end{array}
\qquad
\begin{gathered}
 (L_j,L_j)=(-1)^j,\\
 G_1(j,j+1)\simeq G_0(j+1,j).
\end{gathered}
\]
The first segments descend. The identifications follow by counting
the negative stem entries.

The untwisted bordered first-column descent, with inclusion data at
depth $h$ and weights $|\GL_{r+1+j(t-1)}(R_1)|$ at step $j$, maps
the full conjugate space at $G_1(0,m)$ onto that at $G_1(0,0)$.
Indeed, form the auxiliary interval triangle of base rank $r+1$
and step $t-1$ with prescriptions $A_l(s)=\mu_lu^{s/2}$ and
$A_l(s)^{-1}u^s$. Negating the form identifies the initial groups
and their projectors. The first ascents are injective by convergent
doubling and projected detection: at a mark two inclusion indicators
overlap precisely on the principal subgroup, and the real projected
vector is non-zero. The weak squares follow from
Proposition~\ref{ch6:prop-square-law} with character
$\mu_{i+1}/\mu_{i+n+2}$ and gap $t-1$; the inclusion block makes
the combined data primitive at every depth. The first descent is
the adjoint after the initial identification. Thus the injectivity
argument of Proposition~\ref{ch6:prop-triangle} applies, and
transposing the injective chain gives the assertion.

\paragraph{Moving the period.}
Take $R_\xi$ at depth $h$ on $S_0$ and depth one on $Q_\xi$.
Let $\tau_\xi$ have the prescribed uniformiser powers on the chosen
halves and be $1$ elsewhere, and put
$\varpi_\xi=\overline{\alpha\tau_\xi}/(\alpha\tau_\xi)$, where
$\alpha$ generates the finite reference ideal $\mathfrak a_0$.
At stage $j$ integrate the product of the two path forms at $h'$
and $(h'\oplus\varpi_\xi^j)g$ over $[P]$, with $g$ real.
Denote the resulting bilinear period, summed over point data, by
$J_j(g)$. Regard it as a family indexed by $\xi$ and both input
forms.

Put $d_*=r+2mt+1$, $H_\xi=|R_\xi|^{d_*^2}$. Change frames on an
edge $A\to B$ by $X\mapsto g_B^{-1}Xg_A$, linking the diagonal
frames by extension by $1$ and respecting the input levels.
Require the point functional to transform by the product of the
edge characters on $\det g_B/\det g_A$, and every edge carrying
$\xi$ to have a left inverse, even at $\xi=1$. Initially sum over
the inclusions reduced at depth one in grid zero and at the fixed
depth $h$ alone in grid one. Sum their frame translates with inverse
character weights over coset representatives of the preserving
subgroups. This gives the required covariance with at most
$H_\xi^{4m}$ root-of-unity terms. At the starting corner the free
frame multiplicities cancel the level indices and the weights of
the two descents: each free rank-$s$ frame contributes
$|\GL_s(R_\xi)|$, with the auxiliary factor omitted on the bordered
column. The linked bottom frame is counted once. Thus the remaining
normalisation is common to all twists.

\begin{proposition}\label{ch6:prop-grids}
Assume on the diagonal horizontal edge out of $P$ and the new
bordered horizontal edge that the source-projected polynomial
Gaussians are the compact-finite vectors of one irreducible
admissible target representation. There are endpoint functionals
with at most $H_\xi^{4m+2m^2}$ terms as above and $d_\xi\ne0$ such
that, if $J_m(g')\in\C T$ for every $g'$, then
$J_0(g)\in\C(d_\xi^{-1}T_\xi)_\xi$ for every $g$. Moreover
\begin{equation}\label{ch6:eq-grid-ratio}
 \left|d_1/d_\xi\right|^2
 =\left(|R_1|/|R_\xi|\right)^{\sum_{j<m}(r+(2j+1)t)}
       \prod_s\frac{\ell_{s,1}(t)}{\ell_{s,\xi}(t)} .
\end{equation}
The product is over the $m^2$ crossings below. At $(z,i,j)$ use
\eqref{ch6:eq-ell} with the base change of
$(\mu_{i+1}\mu_{j+1}\xi^{z(i+1)+(1-z)(j+1)})^{-1}$.
\end{proposition}

\begin{proof}
Write $p,k_1,k_2,s'$ for the ranks at the bottom, vertical middle,
horizontal middle and top of a square. With $H=H_{i+1}$,
$V=V_{j+1}$, the four corner products
$H(k_1)V(k_2),V(k_1)H(k_2),H(s')V(p),V(s')H(p)$ agree:
the exponent of $u$ is $(p+s')/2$. Also $H/V$ agrees at the
extremes. The negative counts add across the square, the extreme
ranks differ by $2t$, and the exchange weight $w_{i+1}+w_{j+1}$
dominates the middle half-sum. The orders at the marks ensure the
stated conductor. Thus Proposition~\ref{ch6:prop-square-law} applies.
It applies after any linear functional on the composite output,
since pairing with conjugates of its finite-dimensional span gives
the entire dual.

Here is the finite replacement explicitly. Stack the old matrices
in a column $Y$ of width $p$ and concatenate the new ones in a row
$X$ of height $s'$. On primitive pairs with $XY=0$ put
$w(X,Y)=\chi(\det[Y\mid Z])$, $XZ=1$, and put it zero otherwise.
Changing $Z$ adds columns of $Y$. Grouping \eqref{ch6:eq-match}
by frames gives
\[
 P_-(Y)=\frac{\kappa_s}{c_{s,\xi}|\GL_p(R_\xi)|}
                        \sum_X w(X,Y)P_+(X).
\]
Indeed the completions with fixed $X,Y$ differ by the same free
upper block on both sides. Sum first over the free old frame:
its character cancels that of $P_-$, removing the denominator.
The identity
$w(f^{-1}Xg,g^{-1}Yq)=
\chi(\det f\det q/\det g)w(X,Y)$
gives the new covariance. A split injection in one block of $Y$
makes the opposite block of $X$ split injective, by passage to
the quotient by $\operatorname{im}Y$. Choosing orbit representatives
and summing the new matrices costs at most $H_\xi^2$ terms.

At stage $j$ slide the last descent in each grid past the $j$
horizontal lifts in order $i=0,\ldots,j-1$. After $i$ moves the
first $i$ lifts are on row $j+1$, followed by the descent at $i$.
No other edge meets the free bottom vertex. Each move therefore
multiplies the period by $\kappa_s/c_{s,\xi}$ and gives precisely
the next path.

There remain the descents from $U_1=G_0(j,j+1)$ and
$U_2=G_0(j+1,j)$ to $P,Q$. Put $S=G_0(j+1,j+1)$.
Split the second kernel over $P\oplus L_j$. On $P$ its prescription
is the horizontal one, since $V_{j+1}^{(1)}(p+1)=H_{j+1}^{(0)}(p)$
and the middle rank is even. At the new end
$H_{j+1}^{(1)}(s'+1)=uV_{j+1}^{(0)}(s')$.
The extra factor is consequently the line kernel. Hermitian
adjunction carries $\operatorname{Hom}(L_j,U_2)$ to
$\operatorname{Hom}(U_2,-L_j)$, transposing the signed Fock
variable. On the opposite finite half a point column $y$ becomes
the row sum with coefficients
\[
                  |R_\xi|^{-\dim U_2/2}\psi_\xi(xy),
\]
where $\psi_\xi$ is the trace character divided by the marked
uniformiser powers, with the sign of the transported pairing.
Indeed Fourier transformation of a coset gives its character times
the volume of the coset on the annihilator lattice. Rescaling that
lattice to the chosen half gives the displayed unitary factor and
changes $\varpi_\xi^j$ to $\varpi_\xi^{j+1}$. The unmarked vacua
are preserved up to phase.

Apply the preceding square calculation to the remaining blocks,
keeping the line in the linear test. Its Schwartz seminorm times
a polynomial in the middle height suffices in the absolutely
convergent primitive majorant, by Lemma~\ref{ch3:lem-surjective}
and rapid decay. The linked old frame is free, and the Fourier
character is invariant under the simultaneous middle changes of
frame. Thus the same replacement, including the line row, costs
at most $H_\xi^2$. After source projection the altered real data
are generated by target convolution from the reference vectors
by hypothesis. Moving these convolutions onto the real translate
shows that any functional annihilating all the new periods also
annihilates the old ones after removal of the factor
$C_{j,\xi}/c_{s,\xi}$, where
$|C_{j,\xi}|=|R_\xi|^{-\dim U_2/2}$. This is the required implication
for lines, and involves no division by a common projection scalar.

The new paths end at $S,S\oplus(-L_j)$. Iterating backwards gives
$d_\xi=\prod_s c_{s,\xi}/\prod_{j<m}C_{j,\xi}$, absorbing all
common scalars, including zero, in the line. There are
$\sum_{j<m}(2j+1)=m^2$ moves. Now \eqref{ch6:eq-exchange} gives
\eqref{ch6:eq-grid-ratio}.
\end{proof}

\paragraph{The definite period.}
At $(m,m)$ let $x_i$ be the decreasing unbordered list and $y_i$
the decreasing negative of the bordered list. Comparing the adjacent
entries of the centred blocks of lengths $t,t-1$ at $+w_l$ and
$t,t+1$ at $-w_l$, with the intervening single stem entries, gives
$y_i>x_i>y_{i+1}$. Subtracting the respective half-sums of positive
roots gives $\lambda'_i\ge\lambda_i\ge\lambda'_{i+1}$. The integral
branching construction of Chapter~4, contracting the omitted
coordinate and pairing complementary wedges, gives a non-zero
integral pairing of norm at most one on the types
$\lambda^\vee,\lambda'$. Its line exponent is
$\sum\lambda'_i-\sum\lambda_i$.

Identify the oscillator models on the common Heisenberg translations
and modulations by the Stone--von Neumann theorem and irreducibility
(G.~B.~Folland, \emph{Harmonic Analysis in Phase Space}, Ch.~1,
\cite{Fol89}), fixing the scalar on the
vacuum. The finite vacuum coefficients are then those of
Definition~\ref{ch4:def-model}. Compact restriction and
Proposition~\ref{ch4:prop-dictionary} give, up to a common non-zero
normalisation, the factorial Schur jets at scale
$\sqrt{2\pi/\sqrt d}/\Omega_0$. Compact multiplicity one puts
every real translate in the line of the resulting algebraic period
$T_\xi$. Explicitly, sum the pairing of the two products of jets
at $h'$ and $h'\oplus\varpi_\xi^m$ over the $2m+1$ integration
classes, with weight $\prod_c|\Gamma_c|^{-1}$ for their rational
stabilisers. Covariance permits the volume-one levels themselves
in this sum. The fixed principal marks make the stabilisers trivial.

For algebraic inputs the period is algebraic. One integer
$J_*\le\exp(x^{99}b^2)$ makes it integral at every $\iota$ for
allowed twists and inputs of integral gauge. At $1$ every conjugate
is bounded by $\exp(x^{99}b^2)V_0V_1$ if the input conjugate norms
are bounded by $V_0,V_1$. Indeed, choose representatives integral
above the prime by Proposition~\ref{ch5:prop-gauges}. Fourier
expansion of a point and the uniform integral dilation of
Lemma~\ref{ch2:thm-uniform-translate-denominator} clear each jet by
\[
 A_*'=|R_1|^{d_*^2}(2dq_1^3g_0^h)^{\lceil5fd_*b\rceil}.
\]
The determinant factors are units there. The common block cancels
on removing the gauges, leaving only the line, so one can take
$J_*=(A_*')^{2m}(q_1g_0^h)^{\lceil4mfd_*b\rceil}$.
For the conjugates the Fourier coefficients have absolute sum one.
Apply Theorem~\ref{ch4:thm-kernel} with at most $5fd_*b$ boxes
per arrow and Proposition~\ref{ch3:prop-class-count} with refinement
index at most $H_1$. Including $H_1^{4m+2m^2}$ terms gives the
asserted bounds since $d_*\le x^6$, $f,q_1\le x^{12}$ and
$\log|R_1|\le x^{48}$.

\paragraph{Recovering the rows.}
On both horizontal edges of Proposition~\ref{ch6:prop-grids} the
signed calculation gives non-zero source projections, minimal by
Lemma~\ref{ch3:lem-coefficient-line}, so the mutual commutant theorem
\cite[Theorem~6.1]{Howe89} makes each target range irreducible.
By Harish-Chandra admissibility \cite[Theorem~8.1]{Kn86}, projection
of the dense source-projected polynomial Gaussians onto each target
compact type fills its finite-dimensional isotypic space, giving
precisely the compact-finite vectors as required.
Project the translated restrictions onto the smaller coefficient
line and level, then apply $e_{\rm good}$ once. The resulting map
$R$ from the bordered definite input onto $V$ is surjective by
Proposition~\ref{ch6:prop-bordered} and the first-column assertion.
Transfer the idempotent to the test side of the period by
self-adjointness. Take spanning delta forms $\phi$ on the bordered
classes with integral gauges, using integral evaluation tensors
and summing over the finite stabilisers. Their conjugate norms and
the cost of clearing the finite projection are absorbed in the
bounds below. Testing the other chain by a delta form at $h'$ with
dual vector $v$ gives, for the commonly normalised lift $F_\xi$,
\[
 D_{\rm ext}(v,F_\xi(R\phi)(h'))=
             \frac{\beta}{d_\xi}T_{\xi,h',\phi}(v).
\]
Here $D_{\rm ext}$ is complementary exterior contraction and $\beta$
is common. It is non-zero by surjectivity and injectivity at $1$.
Including the finite projection, write $J$ for the common denominator
and $B$ for the conjugate operator bound at $1$; the preceding
estimates allow $\log J\le x^{99}b^2$, $\log B\le3x^{99}b^2$.

Put $H_0=\prod_\tau|\mu_\tau|!$ for the partitions obtained by
subtracting the least compact weight. The vectors
$y_\phi=H_0Jd_1R\phi/\beta$ span $V$. Indeed the dual exterior
basis, projected to the dual Weyl module and multiplied by $H_0$,
gives integral tests $v_I$ with $D_{\rm ext}(v_I,w)=H_0w_I$.
Thus $\gamma(\xi)F_\xi(y_\phi)$ has algebraic, and at allowed
places integral, coordinates for $\gamma(\xi)=d_\xi/d_1$.
To see that $\gamma(\xi)$ is algebraic, express one non-zero short
row in a basis of the $y_\phi$ by inverting a maximal minor at $1$.
Its coefficients are algebraic, and comparison at any non-zero
coordinate of its algebraic twisted lift gives the claim.
The invariant dual of $\sigma(w)$ pairs to $\|\sigma(w)\|^2$
and has norm $\|\sigma(w)\|$. Hence each untwisted conjugate value
has norm at most $H_0JB$. With $M_1$ untwisted classes,
$\log M_1\le x^{30}$ and $\log H_0\le4fd_*b\log(4d_*b)$, so
$M_1(H_0JB)^2\le\exp(x_1^2b^2)$.

Finally assume for the simultaneous twists that the family
$|d_1/d_{\xi(\iota)}|^2$ has height at most $b^2$. The residue
factor in \eqref{ch6:eq-grid-ratio} is a unit at the tested place
for every admissible family. The special-value estimate still
requires the simultaneous choice. Extend the independent short
rows by a subset of the $y_\phi$. Conditions
\ref{ch3:cond-short}, \ref{ch3:cond-integral} and
\ref{ch3:cond-denominator} of Proposition~\ref{ch3:prop-twisted}
then hold with $b_1=x_1^2b^2$, $b_2=b^2$. The sharper missing
share of Corollary~\ref{ch5:cor-ramified} gives
\[
 (D-n)(b_1+b_2)\le149D b^{-2}(x_1^2+1)\le D\cE .
\]

\section{The carrier and separation by theta products}\label{ch6:sec-carrier}

Fix $j$, put $S=W_j$ and write $G=\Un(S)(\mathbb A_F)$. We
want a family of periods on $[S]$ independent of the twist. Each
integrand will have two theta factors, corresponding to
$T=V''\perp V^\circ$ in Definition~\ref{ch3:def-comparison}.
We shall use projected detection twice, first to construct a
linear combination of the first factors which approximates a
matrix coefficient, then to recover a good form from its periods.

\subsection*{Definite periods}

We record the arithmetic normalisation of the definite integrals
in exchange. Put $s_\Theta=\sqrt{2\pi/\sqrt d}/\Omega_0$. By
Propositions~\ref{ch4:prop-vacuum} and~\ref{ch4:prop-dictionary}
the vacuum constants of a definite matrix space belong to one
line $C_\Theta\Qb$. For a homogeneous algebraic Fock polynomial
$P$ of degree $l$ the corresponding line is
$C_\Theta s_\Theta^{-l}\Qb$. Indeed, after extracting the scale,
the value divided by $C_\Theta$ is
$\langle P,\mathcal J_{s_\Theta}(\mathcal F(w))\rangle$ for
the finite vector $w$, with the factorial pairing of Chapter~2.
For determinant powers this is precisely the corresponding Schur
jet, up to the fixed normalisation of the real vector. Arbitrary
algebraic finite Schwartz functions are allowed here. Expand
them on cosets of a common lattice by translations and finite
Fourier inversion, using uniqueness of the Heisenberg model
by Mackey, \emph{A theorem of Stone and von Neumann} (1949)
\cite{Mac49}.
The change of model contributes one fixed scalar. For either
sign of the symplectic form the real vacuum is the same Gaussian
up to a scalar, since conjugation fixes the Gaussian.

\begin{proposition}\label{ch6:prop-definite-periods}
Let $\eta$ have weights $\mu_\tau\ge z\ge1$ and base change
tamely ramified precisely at $S_0$ and its conjugate. Fix $\ell$.
For finite sets $Q$ of further split marks away from $\ell$,
let $\theta$ range over finite order twists unramified off $Q$
and trivial on principal units. Write $n(Q)=\prod_{v\in Q}q_v$
and $L_Q$ for the base-change $L$-function omitting $S_0\cup Q$
and their conjugates. There are finite sums
$F_Q(\theta)=\sum_a b_a\theta(u_a)$ with $u_a$ finite norm-one
ideles and $b_a$ algebraic and integral above $\ell$, such that
$F_\emptyset(1)$ is a non-zero algebraic integer and, if $\theta$
is ramified throughout $Q$,
\[
 \frac{F_Q(\theta)}{F_\emptyset(1)}
 =n(Q)^z\prod_{h=1}^z
       \left|\frac{L_Q(h,\eta\theta)}{L_\emptyset(h,\eta)}\right|^2 .
\]
On adjoining an unramified mark $v$ the multiplier is
$E_0E_z\prod_{0<h<z}E_h^2$, where
$E_h=(1-Aq_v^{-h})(1-A^{-1}q_v^{-h})$ and
$A=(\eta\theta)(\varpi_v/\bar\varpi_v)$.
\end{proposition}

\begin{proof}
Take the definite equal-rank period $I_Q$ in rank $2z$ with
both prescriptions $(\eta\theta)^{-1}u^z$ and the inverse
residue determinant on invertible matrices. Compact averaging
on both sides leaves a determinant power at each real place
(the centre fixes its degree and left multiplication determines
it on invertible matrices). For the unscaled polynomial of degree
$l=2z\sum_\tau(\mu_\tau-z)$ put $I_Q^{\rm alg}=s_\Theta^l I_Q/C_\Theta$,
absorbing the fixed model scalar into $C_\Theta$.
The reciprocal periods and plane removal of
Section~\ref{ch6:sec-exchange} give $|I_Q|^2=B\ell_Q(z)$
for primitive marks. At an unramified mark expand the invertible
indicator by subspace inversion on the column span. A subspace
of codimension $i$ contributes $(-1)^iq_v^{\binom i2}$ times
the lattice indicator, whose integral is $A^iq_v^{-iz}I_Q$
by target translation. The Gaussian binomial formula gives
the multiplier $\prod_{i=0}^{2z-1}(1-Aq_v^{i-z})$ on $I_Q$.
Thus take $n(Q)^{-z(z-1)}|I_Q^{\rm alg}|^2$ up to a common
algebraic multiplier. The common scale cancels in both ratios. Indeed the determinant character cancels
the action of target units at the new marks, so the class sum
uses fixed representatives, chosen integral above $\ell$ by
Proposition~\ref{ch5:prop-gauges}. Expanding the marked indicators
leaves only character values on determinants and residue units.
Fourier denominators at $Q$ are units above $\ell$, and the
fixed-degree jets have a common denominator there by
Lemma~\ref{ch2:thm-uniform-translate-denominator} applied to the
translated products of Proposition~\ref{ch4:prop-vacuum}.
Clear this denominator and that of the untwisted value.
\end{proof}

\subsection*{Removing the twist}

For the moment write $R,B$ for the ranks of $V_+,V_-$ in
Theorem~\ref{ch6:thm-exchange}, $n=R+B$, and suppose $V_+$
positive definite. Write $(p,q)$ for the signature of $W$.
Choose $R$ positive columns $C$, leaving $C'$ positive and
$N_-$ negative. Put $l=\mu_v-n/2+q$ at $v$.

\begin{lemma}\label{ch6:lem-explicit-exchange}
In \eqref{ch6:eq-exchange} take on the right the product over
$v$ of the following polynomial times the vacuum, with column
sets the two sign blocks of $V_-$:
\[
 \det(\zeta_{C',+})^l\det(\zeta_{N_-,-})^{l+p-q}.
\]
On the left one may take $\prod_v\det(Z_C)^l$ times the vacuum,
multiplying the left integral by a fixed scalar. This scalar
is non-zero if any of the right integrals is non-zero.
\end{lemma}

\begin{proof}
The untwisted target weights on the right on $C,C',N_-$ are
$-q,l-q,l+R-q$. Adding the weight $n/2-\mu_v$ gives
$-l,0,R$. Project the vector supplied by exchange onto these
source weights and the target character $\det^{\mu_v-n/2}$.
Equivariance preserves the identity. The column degrees must be
$l,0,0$ respectively, since the source vacuum weights are
$0,0,R$ and negative columns increase their weights. The target
vacuum has weight $-q$, so the polynomial transforms by
$\det^l$ under left multiplication. Extending from the unitary
group to $\GL_R(\C)$ and evaluating at the identity determines
it. The projection is independent of the finite data.
\end{proof}

Polarising this calculation permits products of stacked
determinants $\det\binom MZ$ with varying constant rows $M$.
Indeed the powers for the compact orbit of a coordinate frame
span the rectangular highest-weight module. The determinant
pairing identifies its complementary minors with those of
$M\zeta$, so the same linear combination works on both sides.

Take now $B$ even, $P=2e>B$, $R=P+B$, $J$ positive definite
of rank $B$, $\Sigma$ of signature $(P,B)$, $W=J\perp\Sigma$
and $V_-=J^-$. Use $\mu_v=e$ and $t_i=1$, $t'_i=\gamma_i$.
For $Z=(Z_J\mid Z_\Sigma)$ use $\chi_i(\det Z_\Sigma)^{-1}$
on the invertible last block, and for $\binom AC$ use
$\chi_i(\det A)^{-1}$ on the invertible first block, always
extending by zero. These match by the Schur complement, since
$\det M=\det A/\det Z_\Sigma$ in \eqref{ch6:eq-match}.
Write $\Phi_i$ for the former datum. Define the \emph{carrier}
\[
 \mathcal C(x)=\int_{[J^-]}
 \Theta_{J^-,\Sigma}^{1,1}(Y\otimes{\bf1};h',x)\,dh',
 \qquad Y=\bigotimes_v\det(\zeta_{N_-,-})^P\,\mathrm{vac}_v ,
\]
with finite lattice vacuum ${\bf1}$. The comparison construction
uses $(P,B)=(2m,m)$.

\begin{proposition}\label{ch6:prop-carrier}
The carrier is bounded, continuous and non-zero. With the
prescriptions just given there are $s_c\ne0$, $|z_i|=1$ and
non-zero equal-rank constants $c_i^\circ$ such that
\[
 s_c\int_{[J]}\int_{[V_+]}
 \Theta_{W,V_+}^{\gamma_i,1}(\mathrm{vac}\otimes\Phi_i;
                                g_J\times x,h)\,dh\,dg_J
 =c_i z_i\overline{c_i^\circ}\gamma_i(\det x)\mathcal C(x).
\]
Moreover $\langle\mathcal C,R(u')\mathcal C\rangle
=\|\mathcal C\|^2 c_A(u')$ for $u'\in\Un(\Sigma)_\infty$,
where $c_A$ is the normalised target coefficient of $Y$.
\end{proposition}

\begin{proof}
Here $l=0$. Split the exchanged kernel over $J\perp\Sigma$,
putting the entire target twist on $J$ apart from
$\gamma_i(\det x)$. The $J$-integral is the conjugate positive
equal-rank period, up to the change-of-model phase $z_i$, with
character $\eta_i^{-1}u^{e+B/2}$ of weight $B/2$. This gives
the formula by Lemma~\ref{ch6:lem-explicit-exchange}.
Compact source averaging retains precisely the determinant
power $P$ among vectors without positive-row excitations,
since the source vacuum has weight $P$ in each column.
The target weights are $(-B,P)$. Polarising the anisotropic
doubling calculation of Section~\ref{ch6:sec-triangle}
(the definite source excludes the boundary orbits) gives the
coefficient assertion and
\[
 \|\mathcal C\|^2=\operatorname{vol}[\Sigma]\operatorname{vol}[J^-]
 \|Y\|^2\int_{\Un(J^-)(\mathbb A_{F,f})}
                 \langle{\bf1},\omega(v,1){\bf1}\rangle\,dv .
\]
The absolutely convergent vacuum convolution of that calculation
is invertible for $R>2B$ and hence non-zero on constants.
Its lattice hypotheses follow by orthogonal sums, using the
unramified unit norm theorem of Serre, \emph{Local Fields},
Ch.~V, \S2, Corollary to Proposition~3
\cite{SerreLF}, and $12\mid q_1$.
Thus $s_c\ne0$. On the definite side sum first over the $J$
variables and integrate the resulting Schwartz vector. The
remaining marked matrix is invertible, so rapid descent on
reduction sets gives boundedness, by Borel,
\emph{Introduction aux groupes arithm\'etiques}, Theorem~13.1
\cite{Bor69}.
Continuity follows from compact integration.
\end{proof}

In converting such an integral into a definite class sum, if
$\Sigma=S'\perp R'$ fix the $R'$-columns to the bottom inclusion.
Its orbit consists of all split frames, so the multiplier is
the index of its stabiliser, counted once. The datum now splits
into the free $J$-block, the inverse determinant on the top
$\dim S'$ rows of the $S'$-block and the prescribed $R'$-block.
Summing first over the other two blocks gives Schwartz data on
$S'$. This is how the first factors below can occur in a
twisted class sum with the twist confined to a scalar and a
determinant character.

\subsection*{Approximation by torsion translates}

Write $H=\Un(\Sigma)(\mathbb A_F)$. On $H$ take a definite
detection pair as in Proposition~\ref{ch6:prop-detection},
with coefficient $c$, formal degree $d_H$ and table kernels
$D_b(x)$ indexed by the finite classes and a basis of the real
target orbit. Write $\theta_\tau(x,g)$ for a second theta
kernel, restricted to $H\times G$, with real polynomial Gaussian
$v$ of degree at most $l$ and finite vector
$\rho_f(\tilde\tau)v_f$, where $v_f$ is the lattice vacuum for
the self-dual phase lattice $L_f$ and
$\tau\in T_a=a^{-1}L_f/L_f$. Here $a$ temporarily denotes a
positive integer. The twist-free first factors are
\begin{equation}\label{ch6:eq-first-factors}
 \Psi_{\tau b}(g)=\int_{[\Sigma]}\mathcal C(x)
                          \theta_\tau(x,g)D_b(x)\,dx .
\end{equation}
Fixed unitary determinant prescriptions may be included in the
kernels. Require $\mathcal C\theta_\tau(\cdot,g)$ to have the
detection level, be bounded and continuous, and give absolutely
convergent table integrals.

Let $M$ be the symplectic space, $n_X$ its real position
dimension and $\sigma$ the action on $M$. Put
\[
 \lambda_0(x,g)=\inf_{\substack{0\ne w\in\sigma_{(x,g)}^{-1}M(F)\\
                                  w_f\in L_f}}|w_\infty|,
 \qquad A_X=\operatorname{vol}(X(F)\backslash X(\mathbb A_F))^{-1}
                       \|v_f\|^2
\]
for the position half $X$. Use norms at least one with
$\max(1,\|\sigma_{(u',y)}^{-1}\|)\le C_1\|u'\|\|y\|$,
as follows at once from $Z\mapsto u'^{-1}Zy$ in a Hom space.

\begin{proposition}\label{ch6:prop-approx}
Let $s\ge2n_X+2$ be integral and
$I_c=\int_{H_\infty}|c(u')|\|u'\|^sdu'<\infty$. Put
\[
 K_0(y)=A_Xd_H\int_{H_\infty}\overline{c(u')}\mathcal C(x_0u')
                     \langle v,\omega_\infty(u',y)v\rangle\,du'.
\]
For every $g$ there are coefficients $a_{\tau b}(g)$ such that
\begin{equation}\label{ch6:eq-approx}
 \left|\sum_{\tau,b}a_{\tau b}(g)\Psi_{\tau b}(gy)-K_0(y)\right|
 \le A_Xd_H\|\mathcal C\|_\infty\|v\|^2 I_c
 \left(\frac{10C_1\sqrt{(l+s)/\pi}}{a\lambda_0(x_0,g)}\right)^s
 \|y\|^s .
\end{equation}
If the integral defining $K_0(1)$ without $A_X$ reproduces
$\kappa_0\mathcal C(x_0)$, then $K_0(1)=A_X\kappa_0\mathcal C(x_0)$.
\end{proposition}

\begin{proof}
On the space of bounded continuous functions of the detection
level with absolutely convergent table integrals, the functional
$Q\psi(x_0)=d_H\int\bar c(u')\psi(x_0u')\,du'$ vanishes on the
common kernel of $\psi\mapsto\int D_b\psi$, by
Proposition~\ref{ch6:prop-detection}. Extend the induced
functional on the image of this finite table to its ambient
coordinate space. If its coefficients are $b_b$, take
\[
 a_{\tau b}(g)=|T_a|^{-1}b_b\overline{\theta_\tau(x_0,g)} .
\]
The sum in \eqref{ch6:eq-approx} is therefore the integral
defining $K_0$ with the oscillator coefficient times $A_X$
replaced by
$|T_a|^{-1}\sum_\tau\overline{\theta_\tau(x_0,g)}
                              \theta_\tau(x_0u',gy)$.

To evaluate this average, group the two rational position
variables by their difference and apply adelic Poisson summation
in the other variable. The difference and the dual variable
give $w\in\sigma_{(x_0,g)}^{-1}M(F)$, with real factor
$\langle v,\rho_\infty(w_\infty)\omega_\infty(u',y)v\rangle$
and finite factor the corresponding vacuum coefficient times
the commutator character of $\tilde\tau$. The half-pairing
phases cancel by rationality. The finite coefficient vanishes
off $L_f$, and character orthogonality retains exactly $aL_f$.
The zero term is the required coefficient times $A_X$.
The remaining real vectors have mutual distances and lengths
at least $a\lambda_0(x_0,g)$.

For clarity, if $U$ implements $\sigma$ and
$M_1=\max(1,\|\sigma^{-1}\|)$, the real coefficient at $w\ne0$
is bounded by
\[
 \|v\|^2\left(\frac{2M_1}{\sqrt\pi|w|}\right)^s
                       \sqrt{(l+s)!/l!}.
\]
Indeed completing the square in the moved polynomial Gaussian
absorbs its polynomial in a weaker Gaussian. For the uniform
bound commute the normalised position or momentum operator in
the symplectically dual unit direction through $\rho(w)$,
gaining $|w|$ each time. Moving it through $U$ costs at most
$M_1$ by covariance. On degree $h$ the creation and annihilation
formulas bound a unit direction by $\sqrt{(h+1)/\pi}$ and
raise the degree by at most one. Iteration gives the displayed
bound, with two choices at each commutation. In shells of width
the minimum distance, disjoint half-balls give at most
$(2i+3)^{2n_X}$ points in shell $i\ge1$. Summing costs at most
$5^s$ since $s\ge2n_X+2$. Integration against
$d_H|c|\|\mathcal C\|_\infty$ proves \eqref{ch6:eq-approx}.
\end{proof}

For an ideal $\mathfrak A$ use
$\bar{\mathfrak A}^{-1}L_f/L_f$ instead. The surviving lattice
is $\mathfrak A L_f$. Multiplying by a non-zero element of
$\mathfrak A^{-1}$ of least maximum modulus in the Minkowski
embedding gives the same estimate with $a$ replaced by at least
$\mathfrak N(\mathfrak A)^{1/(2f)}/
(C_\times|\operatorname{disc}E|^{1/(4f)})$, where $C_\times$
compares scalar multiplication with the chosen real norm.
For the integral Hom lattice from $S$ to $\Sigma$,
\[
 \lambda_{\rm Hom}(g,x_0)\ge
       \frac{\lambda_S(g)\lambda_\Sigma(x_0)}{2frN_E}
\]
in maximum operator norm, with $N_E$ a positive integer in the
different. Indeed the trace dual is the different-scaled lattice
up to the signature isometry, by O'Meara, \emph{Introduction to
Quadratic Forms}, \S81:14 \cite{OM73}. Banaszczyk's transference theorem
\cite{Ban93}
gives a spanning set of lengths at most $2frN_E/\lambda_S(g)$.
Evaluate a non-zero map on a member outside its kernel.
For scaled coordinates divide the bound by a common denominator
of $L_f$ and include the real norm comparison.

\subsection*{Reproduction and separation}

The real calculation uses highest lines for a common root
ordering. Their normalised coefficients multiply when the weights
add, since the tensor of the highest vectors generates the
highest line of the sum weight. Equivalently, commuting lowering
operators to the right determines every Taylor coefficient at
the identity from the weight, and analyticity gives equality
on the connected group.

\begin{lemma}\label{ch6:lem-carrier-reproduction}
Suppose $\bar c=c_D$ and
$\langle v,\omega_\infty(u',1)v\rangle/\|v\|^2
=c_4(u')\overline{c_*(u')}$, where the highest weights satisfy
$\lambda_*=\lambda_A+\lambda_D+\lambda_4$ and $c_*$ is an
integrable discrete-series coefficient of formal degree $d_*$.
Then $\kappa_0=\|v\|^2d_H/d_*$.
\end{lemma}

\begin{proof}
For a single highest line the assertion is the formal-degree
identity $d_*\int|c_*|^2=1$. Here $c_*=c_Ac_Dc_4$.
By Proposition~\ref{ch6:prop-carrier} the vector
$\mathcal C\otimes e_D\otimes e_4$ has this normalised
coefficient. Its inner product with its image under the
orthogonal projector of Lemma~\ref{ch3:lem-coefficient-line}
is its squared norm, so the projector fixes it. Contract the
last two slots against $e_D,e_4$. The resulting identity holds
pointwise by boundedness and continuity. No integrability of
$c_A$ is required.
\end{proof}

For a compact carrier one may take $\mathcal C=1$, $x_0=1$
and a fixed unit vector, giving $\kappa_0=\|v\|^2$.
A compatible unitary character changes only the phase.
For complementary negative minors the determinant pairing
cancels the compact characters and Schur orthogonality contributes
$\int_{\Un(B)}|\det u'_{11}|^{2P}du'>0$, with leading block
of size $q$.

At a split prime a translated vacuum has the form
${\bf1}_L(X+A)\psi([B',X])$ up to phase, with
$A,B'\in\varpi^{-a'}L$. Under $X\mapsto u'^{-1}Xk$ both
principal groups of depth $2a'$ fix it, since on its support
the displacement lies in $\varpi^{a'}L$. For a pure character
of depth two on integral $r$ by $3m$ matrices the further
condition on $k=1+\varpi X'$ is
$\operatorname{im}\bar X'\subset\ker\bar Q$, where $\bar Q$
represents the character on $\varpi L$. Its rank is at most
$3m$. Thus the product with a good form has this level, and
one may take the primitive detection datum
\[
 Y_{\rm top}\equiv1,\quad Y_{\rm low}\equiv0\pmod\varpi,
 \qquad Q(Y_{\rm top}-1)\equiv0\pmod{\varpi^2}.
\]

Write $p=k-1+j$, $q=m-j$, $n^\circ=5r-9m-1$. For the second
factor the negative column $b_c^-$ occurs in
$e_c=\Delta_r/2-(t+1)/2+c(\Delta_r-1)$ minors. In reversed
block order the real weights are
\[
\begin{array}{c|cc}
 &+&-\\ \hline
 Y^\circ&0&n^\circ+e_c\\
 \text{good highest line}&\multicolumn{2}{c}{\Lambda_3=\lambda+\rho_n-\rho_c}\\
 \text{conjugate first factor}&\multicolumn{2}{c}{\Lambda_1=\Lambda_3-\Lambda_2}
\end{array}
\]
where $\Lambda_2$ belongs to the conjugate of $Y^\circ$.
The last equality is the required weight matching. The initial
negative minors are highest since a raising operation repeats
a column. The gap for $Y^\circ$ is
$r^8+(3r-1)/2-9m$ if $q>0$, and for $q=0$ use the trivial
coefficient. We require the normalised oscillator coefficient
of $Y^\circ$ to be $\bar c_2$.

For separated parameters, conjugating if necessary, the
lower-left block kills the lowest compact type by Schmid,
\emph{Some properties of square-integrable representations},
Theorem~1.3, and Hecht--Schmid, \emph{A proof of Blattner's
conjecture} \cite{Sch75,HS76}. Its dimension is the product of
$(\lambda_i-\lambda_h)/(h-i)$ over $i<h$ in each block and
place. The rotation weights in Proposition~\ref{ch5:prop-siegel}
lie between $\lambda_p-\lambda_{p+1}+r-1$ and
$\lambda_1-\lambda_r+1$.

\begin{theorem}[Separation]\label{ch6:thm-separation}
Let $F\in\mathcal G_j$ have coefficient $c_3=c_1c_2$ and
formal degree $d_3$. Suppose the conjugate first factors are
continuous Schwartz functionals on translates of a unit highest
vector $e_1$ of coefficient $c_1$ in a unitary representation
$\rho$. Assume polynomial growth of order $s$ on real translates,
boundedness of $F\Psi_i$, and projected detection for the second
factors at their levels. Put $I=\int|c_2(y)|\|y\|^sdy<\infty$.
Suppose \eqref{ch6:eq-approx} has right side at most
$\varepsilon\|y\|^s$ throughout the near-maximum region of
Proposition~\ref{ch5:prop-siegel}, with
$|K_0(1)|>(4d_3I+1)\varepsilon$.
Then the periods of $F\Psi_i$ against the second-factor table
separate the good forms.
\end{theorem}

\begin{proof}
Suppose all periods vanish. Projected detection gives
$\int F(gy)\Psi_i(gy)\bar c_2(y)\,dy=0$ for every $g$.
If $F\ne0$, take $|F(g)|>\|F\|_\infty/2$. The transvection
argument of Proposition~\ref{ch5:prop-siegel} puts $g$ above
its stated minimum threshold, as also every compact rotation
of $g$. The same argument applies to a holomorphic carrier
near its supremum, using only the lowering equations and circle
weights. Thus in \eqref{ch6:eq-approx} one may substitute the
Hom bound with these two thresholds and choose
$|\mathcal C(x_0)|>\|\mathcal C\|_\infty/2$.

Put $K(y)=\sum_i a_i(g)\Psi_i(gy)$. We claim
\[
 d_3\int c_3(y)K(y)\bar c_2(y)\,dy=K(1).
\]
For ordinary coefficients this follows by projecting
$e_1\otimes e_2$ onto its common highest line and contracting
against $e_2$, giving
$d_3\int\bar c_3(y)c_2(y)\rho(y)e_1\,dy=e_1$.
To apply the functional $L$ giving $\overline{K(y)}$, average
first over left multiplication by $k'\in K_\infty$. In
orthonormal bases $v_\alpha,w_\beta$ of the compact spans of
$e_3,e_2$, expand $\bar c_3(k'y)c_2(k'y)$ in the functions
\[
 m_{\alpha\beta}(k')=
 \langle v_\alpha,\pi_3(k'^{-1})e_3\rangle
 \overline{\langle w_\beta,\pi_2(k'^{-1})e_2\rangle}.
\]
The corresponding coefficients are bounded by
$|\langle w_\beta,\pi_2(y)e_2\rangle|$, with finite $s$-moment
since each is a finite combination of compact translates of
$c_2$. The averages $\int m_{\alpha\beta}(k')\rho(k'y)e_1\,dk'$
range in a finite-dimensional space. Indeed choose an integral
diagonal circle positive on every raising root, including the
compact roots opposite those killing $e_1$. Each bounded range
of circle degrees contains only finitely many raising monomials
on $e_1$, and compact orthogonality selects finitely many degrees.
Thus $L$ commutes with the compact average and then with the
outer integral on this finite-dimensional space. Fubini and
translation invariance recover the vector integral above.
Conjugating proves the claim, including when $\dim K_\infty e_2$
in the sense of its linear span exceeds one.

For the same circle $t$ the weight of $e_3$ occurs just once
in its cyclic representation. Consequently
$\int F(gt yt^{-1})\,dt=c_3(y)F(g)$, by circle orthogonality.
Apply the vanishing integrals at $gt$, using the approximant
there, and change variables by conjugation. The circle character
of $F$ cancels and $c_2$ is conjugation invariant. Replacing
each approximant by $K_0$ and averaging gives
\[
 |F(g)|\left|\int c_3K_0\bar c_2\right|
                  \le\varepsilon I\|F\|_\infty .
\]
One may equally start in a small compact neighbourhood of $g$,
since translation continuity of the reproducing kernel preserves
the strict near-maximum inequality. By the claim the absolute
value on the left after $|F(g)|$ is at least
$(|K_0(1)|-\varepsilon)/d_3-\varepsilon I$, a contradiction.
\end{proof}

The growth used here follows by conjugating coordinate
multiplications and derivatives by the Hom action. Summing the
$L^2$ Schwartz seminorms of words through length $2n_X+1$
bounds theta summation by lattice summation and the unit-cube
Sobolev estimate. Rapid descent of the carrier permits integration
of these bounds. For the comparison Hom space
$n_X=3mf(r+3m)$, so the required moment is available from
Proposition~\ref{ch5:prop-decay}.

Finally, for compact tests increasing in depth, normalise the
approximant by its value factor so that its error from $\bar c_1$
is at most $\delta\|y\|^s$. Integration gives pointwise error
at most $d_3\delta I\sup|F|$. Counting the $nn_c$ position
coordinates at each place separately for ranks $n,n_c$, the
shell estimate uses local exponents $2nn_c+1$ and gains the
inverse minimum: cover by boxes of side proportional to the
minimum and sum the separate decay bounds, with at least one
non-central box. Thus a local gap exceeding
$2nn_c+1+2(n-1)\min(p,q)$ suffices as the depth increases.
Choose finitely many evaluations controlling the supremum within
a factor two on the finite-dimensional good space, and take the
maximum of their depth thresholds, retaining a strict margin
for perturbations. The quantitative application at the prescribed
marks still requires the real coefficient and filling identities
and the stated error inequality for the comparison tables.

\section{Comparison pairings and vanishing of the complementary periods}
\label{ch6:sec-comparison}
\providecommand{\citeneeded}[1]{\todo{#1}}

Fix $j$, put $W=W_j$, $u_\xi=u_{\xi,j}$,
$L_\xi=\operatorname{im}u_\xi$ and $H=\Un(T)$, with
$T=V''\perp V^\circ$, $M=6r$, $d'=\dim V''=r+9m+1$.
We realise the separating periods by point values on $H$. We
shall also need to know which forms perpendicular to $L_\xi$
these periods annihilate.

\subsection*{Point values}

In Definition~\ref{ch3:def-comparison} write $a'=u^{m-j}$,
$b_\xi=\xi_j u^{3r}$. Quotient the fillings by the relations
$P_z=\sum_A\bar z_A B_A=0$ among their products of minors.
The kernel integrals descend to this quotient and give forms
$Y(\delta_f xk)=\tau(\delta_\infty)Y(x)\nu(k)$ by kernel covariance.
With $I$ the inclusion and $X_1$ the first $r$ rows, inverse
pullback gives on integral matrices
\[
\begin{array}{c|c|c|c}
 &\text{datum}&J_v&\nu(k)/a'_v(\det k)\\ \hline
 S_0&\mathbf1_{\bar X=I}&\bar k=1&1\\
 Q_\xi&\mathbf1_{\det\bar X_1\ne0}\chi_v(\det X_1)^{-1}
 &\bar k_{12}=0&\chi_v(\det k_{11})
\end{array}
\]
with $\chi_v$ non-trivial on residue units.

The filling lattice $\Lambda$ has integral Gram matrix after
division by $2^{-p}(2\pi)^{-l}$ in degree $l$ and $p$ complex
variables, by monomial orthogonality with rescaled squares $\mu!$.
Use this normalisation, absorbing fixed scales in the kernels.
If $\mathsf M_0$ is generated by the compact orbit of a rational
vector, it and its orthogonal complement are rational by Zariski
density of both the compact group and the rational general linear
group. On the finite-index sublattice
$(\Lambda\cap\mathsf M_0)\oplus(\Lambda\cap\mathsf M_0^\perp)$
projection deletes a block and the action is integral polynomial
in the matrix and its inverse. Indeed Cauchy--Binet gives this
on fillings, and in bases adapted to the saturated relations or
either saturated intersection the entries leaving it vanish by
density. The split fillings with opposite signs in separate blocks
span an irreducible outer tensor product of Schur modules
(Br\"ocker and tom Dieck, \emph{Representations of Compact Lie
Groups}, II, Proposition~4.14\cite{BtD85}).
We assume this space meets $\mathsf M_0$ non-trivially, so its
integral fillings lie in the first lattice.

For $x\in H(\mathbb A_{F,f})$ put
\[
 \delta_{x,w}(y)=\sum_{\substack{\delta\in H(F)\\
                       \delta_f^{-1}y\in xJ}}
 \nu(x^{-1}\delta_f^{-1}y)\tau(\delta_\infty)w .
\]
Then $\langle Y,\delta_{x,w}\rangle=\langle Y(x),w\rangle$,
since the characters cancel at $x$ and the stabiliser sum cancels
the class weight $|\Gamma_x|^{-1}$, where
$\Gamma_x=H(F)\cap xJx^{-1}$. Concatenating fillings
$C(y,\eta)$ multiplies their minors and the Gaussian factors over
the same blocks. Thus pairing $u_\xi F$ with this point vector
gives the conjugate of the integral of $F$ against the kernel
with the product datum at $x$.

\subsection*{The common pairing}

At $v\in S_0$ put $O=\cO_v$, $\pi=\varpi_v$, $R=O/\pi^2O$,
$\Gamma=1+\pi\Mat_r(R)$. Take coordinate inclusions $E_0,Z$ in
the two blocks, $I=\binom0Z$ in this ordering. For row $i$ put
$S_i=\binom{s_i}{\pi1_{d'}}$ with $s_i$ over $R$. Use the
indicators on integral matrices of the conditions
\[
 \phi''_i:\ S_i(X''-E_0)=0\bmod\pi^2,\qquad
 \phi^\circ:\ X^\circ=Z\bmod\pi^2 .
\]
Use products over $S_0$ below. Elsewhere assume the datum factors
with numerator $a'$ on both targets and source denominators of
product $b_\xi$. Let $K''_{\xi,i}$ sum the first kernels over
finite sets $h\in H''_i$ with weight vectors $y_{\xi,i}(h)$ and
let $K^\circ_{\xi,c}[\eta]$ be the second kernel at class
representative $h_c^\circ$ with weight vector $\eta$.

Choose $D_i$ with rows a basis of the row module generated by a
lift of $s_i$ and $\pi1_{d'}$. Let $D_Z$ be diagonal, $\pi$ on
the rows of $Z$ and $1$ elsewhere. Set
\[
 G_i=\begin{pmatrix}D_i&-D_iE_0Z^{\mathsf T}\\0&D_Z\end{pmatrix},
 \quad\gamma_i=\pi G_i^{-1},\quad
 d_i=a'_v(\det\gamma_i)\upsilon_v(\det\gamma_i)^{-r}
                              |\det\gamma_i|_v^{-r/2}.
\]

\begin{proposition}[Comparison pairing]\label{ch6:prop-table-pairing}
Assume absolute integrability of the point kernels and individual
products against $F\in\mathcal G_j$, and the filling identity
$c_\xi K''_{\xi,i}=F_i^\natural$, with $c_\xi\ne0$ common to all
rows and $F_i^\natural,K^\circ_{\xi,c}=K^\circ_c$ independent of
$\xi$. Put $x_{ich}=(h\times h_c^\circ)\gamma_i$ and
\[
 \Xi_\xi\zeta=\sum_{i,c,h}\delta_{x_{ich},C(y_{\xi,i}(h),\zeta_{ic})},
 \qquad \theta_i^\circ[\zeta]=\sum_c K^\circ_c[\zeta_{ic}].
\]
Then $\Xi_\xi$ is linear and
\begin{equation}\label{ch6:eq-table-pairing}
 \overline{c_\xi}\langle F,u_\xi^*\Xi_\xi\zeta\rangle
 =|\Gamma|\sum_i\overline{d_i\int_{[W]}
     F(g)F_i^\natural(g)\theta_i^\circ[\zeta](g)\,dg}.
\end{equation}
\end{proposition}

\begin{proof}
Linearity follows from concatenation. Inverse pullback of the
point indicator imposes $G_iX\in\pi I+\pi^2\Mat_{M,r}(O)$. Thus
$Y=Z^{\mathsf T}X^\circ\bmod\pi^2$ belongs to $\Gamma$,
the remaining rows of $X^\circ$ vanish modulo $\pi^2$, and
$S_i(X''-E_0Y)=0\bmod\pi^2$, including integrality by the rows
$\pi1_{d'}$. Conversely these conditions suffice. Hence the
twisted translate is
\[
 d_i\sum_{Y\in\Gamma}\phi''_i(X''\widetilde Y^{-1})
                         \phi^\circ(X^\circ\widetilde Y^{-1})
\]
for arbitrary integral lifts. Tensoring with the remaining data
factors the rational theta sum into the two kernels at
$g\widetilde Y^{-1}$, since $b_\xi$ is trivial on principal units.
Right invariance of measure and the level of $F$ remove each
translate, leaving $|\Gamma|$ identical integrals. Summing the
point pairings over $h$ gives $K''_{\xi,i}$. Applying the filling
identity inside the conjugation proves \eqref{ch6:eq-table-pairing}.
\end{proof}

\subsection*{The marked descents}

At $S_0$, if $\bar kI=I\bar s$, target pullback of the point
datum equals source pullback by $s^{-1}$. Thus
\[
 R(k)u_\xi F=a'_v(\det k)b_{\xi,v}(\det s)^{-1}u_\xi(R(s)F).
\]
By finite Frobenius reciprocity the lift lies in the sum of the
constituents induced from these upper parabolic types.

Put $\widetilde Y(x)=\tau(x_\infty)^{-1}Y(x_f)$ and integrate the
kernel of datum $f$ against $\langle\widetilde Y(x),w\rangle$
over $[T]$ to form $D_Y(f,g)$. For the bare local action,
\[
 D_Y(\omega(A,1)f,g)=b_{\xi,v}(\det A)D_Y(f,gA),\quad
 D_Y(\omega(1,k)f,g)=D_{\rho(k)Y}(f,g),
\]
where $\rho(k)=a'_v(\det k)R(k^{-1})$. On the indicated parabolic
type this gives $b_{\xi,v}(\det s)\sigma(\bar s^{-1})$ for source
type $\sigma$. For an integral row $l$ with $\bar l_1=\overline{lI}\ne0$
put $k_x=1+Ixl$. The upper blocks $1+\bar x\bar l_1$ run once
through the group of invertible such matrices. Inverting gives
$\sum_x\rho(k_x)=\sum_s b_{\xi,v}(\det s)^{-1}\sigma(s)$,
summing over residues with $1+\bar l_1\bar x\ne0$. This vanishes
if the residue character of $b_{\xi,v}$ is absent from the cuspidal
support, by Frobenius reciprocity for the stabiliser of
$\ker\bar l_1$ and \cite[\S9]{Zel81}.

\begin{lemma}\label{ch6:lem-marked-vanishing}
Let $Y\perp L_\xi$ have the prescribed level and irreducible weight.
Assume its contracted descent belongs to $\overline{\mathcal G_j}$
and $\sum_x\rho(k_x)Y=0$ for all such rows at $S_0$. Then the
descent vanishes for every $w$, all real tests reached from the
lift datum by real convolution and arbitrary data at $S_0\cup Q_\xi$,
keeping the remaining data fixed.
\end{lemma}

\begin{proof}
Pairing the contraction in an orthonormal weight basis with every
$F$ gives $\langle Y,u_\xi F\rangle=0$, so source membership kills
it. Compact Schur orthogonality gives each coefficient pairing
by averaging a matrix unit to its trace divided by the dimension
times the identity. Real convolution preserves vanishing.

Fix the other tests. Take a box $z+t'B$, $B=\Mat_{M,r}(O)$,
$t'\ne0$. Set $d=1$ at $S_0$, $d=\diag(1_r,\pi1_{M-r})$ at
$Q_\xi$. Either $ldz\in t'O^r$ for some $l$ as above, or there
is an invertible $A$ over the local field with
\[
             dzA\in I+\pi B,\qquad t'A\in\pi\Mat_r(O).
\]
Indeed write $dzO^r+t'O^M=P\diag(\pi^{a_i})O^M$ by elementary
divisors in increasing order. All $a_i\le e=\ordz(t')$ and only
$s\le r$ are smaller since the quotient by $t'O^M$ has $r$
generators. Writing $lP$ shows that the reductions of annihilating
rows are exactly the annihilator of the first $s$ columns of $\bar P$.
If the first alternative fails these span $\operatorname{im}I$,
so $s=r$. Write $dz=P_1D_1C+t'E$ with $P_1$ the first $r$ columns
of $P$ and $D_1$ the corresponding diagonal of divisors. Then
$C$ is integral invertible since its columns generate the quotient
after reduction modulo the maximal ideal. Take $A=C^{-1}D_1^{-1}$
and correct on the right by an integral invertible matrix carrying
$\bar P_1$ to $I$. Each $t'\pi^{-a_i}$ for $i\le r$ is divisible
by $\pi$, as required.

In the first case $1+Ixl d$ fixes the box whenever $1+l_1x$ is
a unit. At $S_0$ sum and use the reflection hypothesis. At $Q_\xi$
these matrices belong to the level and multiply the descent by
$\chi_v(1+l_1x)$, which can be made different from one.

Otherwise source translation reduces us to $z'+Bt'A$, $z'=zA$,
inside the support of the lift datum with $\bar z'_1=1$.
For any $q$ in that support,
$1+(q-z')(z'_1)^{-1}I^{\mathsf T}$ lies in the level, takes $z'$
to $q$ and preserves $Bt'A$. The box value is unchanged at $S_0$
and multiplied at $Q_\xi$ by $\chi_v(\det q_1)$, cancelled by the
datum. Partitioning the support into these boxes therefore gives
a positive multiple of the box value, hence zero. Boxes span the
Schwartz space, so we may proceed one mark at a time, using the
level laws only on $Y$.
\end{proof}

\subsection*{Descent in the tower}

Use polynomial Gaussians, arbitrary marked data and vacua elsewhere.
Require closure under mixed-model zero slices after translation,
with every lower test obtainable as a slice at $W$. If all descents
vanish at $W$, they vanish throughout the Witt tower up to
$W\oplus\mathbb H^{d'}$, provided at each higher member bounded
descents vanish. Indeed in Rallis's tower argument
\emph{On the Howe duality conjecture}, \S I\cite{Ral84},
integration over the centre first forces Gram matrix zero, hence
the zero slice by definiteness. The constant term is the lower
descent. This proves vanishing below $W$ and cuspidality inductively
above it, since flag radicals contain the radical for their first
subspace (Borel--Tits, \emph{Groupes r\'eductifs},
\S\S4--5\cite{BT65}). Schwartz seminorms bound
each differentiated theta sum polynomially, uniformly on compact
representatives of $[T]$. On the finitely many arithmetic quotients
\cite[Theorem~5.1]{Borel63}, unipotent approximation identifies the
constant terms, so rapid decay \cite[Theorem~A]{MS12} on a Siegel
cover gives boundedness. For injective support at a split place
boundedness follows directly by contraction in the cusps
(Lemma~\ref{ch3:lem-contracted}) on the cover of Getz and Hahn,
\emph{An Introduction to Automorphic Representations},
Theorem~2.7.2\cite{GH24}.

Here is a sufficient spherical condition at rank $n$.
Write $\mathcal P_n(X)=\sum_i(-1)^iq^{\binom i2}T_iX^i$ for the
neighbour polynomial. At a split vacuum place suppose the definite
input is killed by $\mathcal P_M^-(X)$, using inverse cosets.
For local multiplier $\alpha(\det g)/\beta(\det h)$ put $k'=M-n$.
The inverse correspondence in Theorem~\ref{ch4:thm-hecke} gives,
after cancelling $\prod_{0\le l<k'}(1-q^lX/\beta(\pi))\ne0$,
$\mathcal P_n(X')D_Y=0$ with $X'=q^{k'}\alpha(\pi)X/\beta(\pi)$.
If $q^{n+1}|X'|\le1$, the triangle inequality bounds the
nonconstant terms together by
\[
 \left(\prod_{l=0}^{n-1}(1+q^l|X'|)-1\right)\|D_Y\|_\infty
 \le (e^{1/2}-1)\|D_Y\|_\infty .
\]
Thus a bounded descent is zero.

For spherical unitary systems the roots of $X^n\mathcal P_n(1/X)$
are the unitary strings and complementary pairs of Tadi\'c,
\emph{Spherical unitary dual of general linear group over
non-archimedean local field}, p.~49\cite{Tad86},
scaled by $q^{(n-1)/2}$ \cite{Cartier79}. Thus $|c|^2q^s=q^n$
for a root $c$ and integer $s\ge1$ forces $c,cq,\ldots,cq^{s-1}$
to be roots, and a terminal root satisfies $|c|^2>q^{n-2}$.

\subsection*{The complementary period}

Let $x_0$ frame $V''$ with Gram matrix $\beta_0$. If a continuous
automorphic function $Y_0$ on $H$ has zero descents to
$\Un(\mathbb H^{d'})$ for all the stated tests at all Siegel
unipotent and Levi products, then
$P(h)=\int_{[V^\circ]}Y_0(uh)\,du=0$ whenever
$h_v^{-1}x_0\in K_vx_0\Un(\beta_0)$ at unmarked finite places.
Here $Y_0$ is right $K_v$-invariant and the lattice stabiliser $K_v$
is transitive on integral frames of Gram $\beta_0$.
Indeed the $\beta_0$ coefficient selects a single rational orbit
by Witt extension. Unfolding gives
\[
 \int_{\Un(V^\circ)(\mathbb A_F)\backslash H(\mathbb A_F)}
                 P(x)f(x^{-1}x_0a_0)\,dx=0
\]
for every Levi parameter $a_0$, absolutely by compactness and
Schwartz decay. Taking $a_{0,v}$ inverse to the frame change
isolates exactly $\Un(V^\circ)(F_v)h_vK_v$ there. Marked boxes
and polynomials on the compact real orbit, where the Gaussian
is constant, separate continuous densities by Stone--Weierstrass.

Give tables the sum norm with weights $m_c=|\Gamma_c^\circ|$,
the stabiliser orders for the complementary level. For an
orthonormal coefficient basis $e_b$, evaluation gives
\[
 \theta_i^\circ[\Xi_\xi^*Y](g)=
 \sum_{h,c,b}m_c^{-1}K_c^\circ[e_b](g)
 \langle Y(x_{ich}),C(y_{\xi,i}(h),e_b)\rangle .
\]
For fixed $i,h,g$ form $Y_0(x)$ by replacing $Y(x_{ich})$ by
$\widetilde Y(x\gamma_i)$ and the kernel by the full kernel at
$(g,x)$ with arbitrary first test $\phi''$ and the indicated
second test, summing over $b$. Require the preceding orbit and
invariance hypotheses, and that the complementary level conjugated
by $\gamma_i^{-1}$ lie in $J$ with matching character and the
coefficient map intertwine the real actions. If these $Y_0$ have
zero split descents, the adjoint table functions vanish. Indeed
decomposition of $P(h\times1)$ into classes gives the inner sum
over $c,b$ times $\Theta''[\phi''](g,h)$. Choose this value non-zero
by additive approximation to a point of non-zero finite test and
isolation by a real bump, then polynomial-Gaussian density
(Cassels--Fr\"ohlich, \emph{Algebraic Number Theory}, II, \S15,
and Reed--Simon, \emph{Methods of Modern Mathematical Physics} I,
Theorem~V.13\cite{Cas67,RS80}).

Kudla's seesaw \cite{Kud84,Kud94} with compatible splittings
(Harris--Kudla--Sweet, \emph{Theta dichotomy for unitary groups}
\cite{HKS96}) identifies these descents
with sums of enlarged descents above. Require the resulting tests
to belong to the tower class. At extra split places where the
input is spherical, move mixed translates into the datum. Average
first on the invariant side, expand in opposite translates of the
lattice indicator and transfer these through the pairing. Average
again on the common columns of the stacked matrices and expand in
row translates. Both expansions follow by inclusion--exclusion
on the row or column modules modulo a common lattice. The outer
test need not be spherical.

\subsection*{The determinant}

Require algebraic tables with rational Gram matrix, algebraic
$\Xi_\xi$, and the separating tests of Theorem~\ref{ch6:thm-separation}
in \eqref{ch6:eq-table-pairing}. Impose the vanishing hypotheses
on $J_\xi=W_\xi\cap L_\xi^\perp$ for a $\Qb$-defined containing
space $W_\xi\supset L_\xi$. Substitution of $\Xi_\xi^*Y$ in
\eqref{ch6:eq-table-pairing} gives
$\Xi_\xi\Xi_\xi^*L_\xi\perp J_\xi$. Thus compression to $W_\xi$
preserves $L_\xi$ and its orthogonal complement there.
Proposition~\ref{ch6:prop-compression} gives algebraic
$\Delta_\xi$ without requiring rationality of $L_\xi$, and
\eqref{ch6:eq-comparison} gives
\[
 \frac{Z_j(1)}{Z_j(\xi)}
 =\left(\frac{|c_\xi|^2}{|c_1|^2}\right)^D
       \frac{\Delta_\xi}{\Delta_1}.
\]

For $N_\sigma$ the class norm after embedding, Cauchy--Schwarz
uses $\sigma\circ\mathrm{conj}$ on the first vector and $\sigma$
on the second. CM projections remain orthogonal. Conjugate symmetry
of the finite idempotents and double-coset inversion in the
commutative spherical algebra likewise give contraction for the
joint type and Hecke conditions. Sum
$N_\sigma(\delta_{x,w})\le|\Gamma_x|\|\sigma w\|$ over the table,
since rational group elements act by CM unitary matrices.

Chapters~7 and~8 must complete the tables and establish the norm
and integrality tests of Proposition~\ref{ch6:prop-compression}
at $1$ and $\xi(\iota)$ respectively, with
$\beta_a+\sum_\ell e_\ell\log\ell\le3rB_0$, and bound the height
of the algebraic family $|c_{\xi(\iota)}/c_1|^2$ by $k(7B_0-U)$.
Proposition~\ref{ch6:prop-one-lift} then gives $D(\cE/m-kU)$ per
lift. The special-value estimates in \eqref{ch6:eq-interval-ratio}
still require simultaneous selection of the admissible twists.

\providecommand{\cyc}{\mathrm{cyc}}
\providecommand{\tr}{\operatorname{tr}}
\providecommand{\HT}{\mathrm{HT}}
\providecommand{\cris}{\mathrm{cris}}
\providecommand{\bc}{\mathrm{bc}}
\providecommand{\Car}{\mathrm{Car}}
\providecommand{\Col}{\mathrm{Col}}
\providecommand{\vac}{\mathrm{vac}}
\providecommand{\Av}{\mathrm{Av}}
\providecommand{\Imp}{\mathrm{Imp}}
\providecommand{\kp}{\kappa^{\mathrm p}}
\providecommand{\cyc}{\mathrm{cyc}}
\providecommand{\tr}{\operatorname{tr}}
\providecommand{\HT}{\mathrm{HT}}
\providecommand{\cris}{\mathrm{cris}}
\providecommand{\bc}{\mathrm{bc}}
\providecommand{\Car}{\mathrm{Car}}
\providecommand{\Col}{\mathrm{Col}}
\providecommand{\vac}{\mathrm{vac}}
\providecommand{\Av}{\mathrm{Av}}
\providecommand{\Imp}{\mathrm{Imp}}
\providecommand{\kp}{\kappa^{\mathrm p}}
\chapter{Theorem C II: arithmetic twisting, single-lift heights and comparison tables}\label{ch:7}

Chapter~6 leaves $m$ quotients of Gram determinants. One twist must control the Selmer groups measuring projector denominators and the critical values in the theta exchanges.

After three arithmetic sections we identify the triangle determinants and construct comparison tables. Multiplied by a scalar accounting for the direction cost $U$, their pairings determine the source form independently of the twist. Chapter~8 will bound the tables and make the simultaneous choices.

Write $B_0=fa\cL^3/(mk)$, $\cE/m=k\cL B_0$, $\mu_j=\xi_0\rho^j$, $\xi_j=\mu_j\xi^j$ for $\xi\in\cT=\{1\}\cup\{\theta_\iota\}$.

\section{Odd classes and the choice of an arithmetic twist}\label{ch7:twist}
\providecommand{\cyc}{\mathrm{cyc}}
Use $g^c=cgc$ for conjugation, $v=v_\ell$, $v(\ell)=1$, $v(0)=+\infty$, $L=l/e_\cO$ for length divided by absolute ramification index and $\phi$ for arithmetic (inverse geometric) Frobenius.

Take $E\subset\Q(\mu_q)$, $e>0$. For Gauss sums of Teichm\"uller exponent $-(p-1)x$ at $B\mid p$, substitution and \cite[Ch.~6]{Washington97} give for $h\mid p-1$, $(h,a)=1$
\[
\begin{aligned}
 J(x)&=\frac{G(x)^aG(-ax)}{G(-x)^aG(ax)},&
 \ordz_B J(x)&=D(x):=\lfloor a\{x\}\rfloor-\lfloor a\{-x\}\rfloor,\\
 \sigma_uJ(x)&=J(ux),&
 \prod_{b\bmod h}J(x+b/h)&\equiv J(hx)\pmod{\mu_\infty}.
\end{aligned}
\]
Clearing Bernoulli congruences by the convolution determinant \cite[Ch.~9]{Davenport}, gives a common integer $1\le X_e\le2^{(q+e+3)^6}$ with
\[
 (a^e-1)(a^{e+1}-1)\mid X_e\qquad(a=1+q,1+2q).\tag{S1}
\]
For each $a\equiv1\bmod q$ and $\psi\bmod q$ of parity $(-1)^{e+1}$ there is an integral $w=w(a,\psi)$, independent of $u$, with
\[
 (a^{e+1}-1)X_e\equiv2w\sum_{i=0}^{qu-1}\lfloor ai/(qu)\rfloor i^e\psi(i)\pmod u
 \qquad((u,a)=1).
\]

Put $\chi=\cyc^e\psi$. Let $C$ consist of continuous $\chi^{-1}$-cocycles on $G_\Q$ in $R_n=\cO/\ell^n$ vanishing at $c$ and, over $\Q(\mu_q)$, on inertia off $\ell$ and $D_w\cap\ker\cyc$ at $w\mid\ell$.

\begin{lemma}\label{ch7:detect}
For $\ell>q+e+3$, $b=v(X_e)+1$ evaluations detect $C$.
\end{lemma}
\begin{proof}
Take $a$ as above primitive modulo $\ell$, $\gamma$ acting by $a$ on $\mu_{q\ell}$, $A=q\ell^b$. Removing multiples of $\ell$ by subtraction at consecutive levels and pairing opposites gives in $R_b$
\[
 wS=(1-\ell^e\psi(\ell))(a^{e+1}-1)X_e\ne0,\quad S=\sum_{u\bmod A}^*D(u/A)u^e\psi(u).
\]
Let $Y(T)$ be the $\chi'=\chi\cyc$ cocycles in $R_b$ unramified over $\Q(\mu_q)$ off $T,\ell$. Call sets of primes $1\bmod q\ell$ tight if $Y(T)[\ell]\subset Y(\emptyset)$. Tightness persists on adjoining $s$ if $z(\phi_s)\ne0$ for $z\in C[\ell]$ vanishing above $T$. Indeed pair $z$ over $\Q(\mu_{q\ell})$ with the Kummer coordinates of $y\in Y(T\cup\{s\})[\ell]$ by reciprocity on principal id\`eles modulo $\ell$. Cyclotomic inertia kills $z$ locally at $\ell$ by commutation. Only $s$ contributes, giving $\varphi(q\ell)z(\phi_s)\otimes y(\tau_s)=0$ for normalised tame inertia since conjugate terms agree over $\mathbf F_\ell(\bar\psi)$. Thus $y$ is unramified there.

If detection fails, testing Frobenii and scaling gives $0\ne z\in C[\ell]$ zero above any $b$ such primes. Choose a finite set $P$ of primes $1\bmod aA$ detecting simultaneously each pair $z\ne0$, $0\ne y\in Y(\emptyset)$, $y(\gamma)=0$. Both groups are finite by class field theory. Neither kernel contains $G_{\Q(\mu_{aA})}$ by commutation with $c,\gamma$ respectively. Two proper subgroups cannot cover a group, so apply Chebotarev to the intersecting open complements \cite[VII, \S13]{Neukirch99}. Likewise choose $p\equiv1\bmod A\prod_{s\in P}s$ detected by some $z$, making $\{p\}$ tight.

Differentiating distribution by discrete logarithms at $I\subset P$ as in Rubin, \emph{Kolyvagin's system of Gauss sums}\cite{Rub91}, gives $\kappa_I\in Y(I\cup\{p\})$ with
\[
\begin{gathered}
 \kappa_I(\gamma)=0,\qquad
 \kappa_{I\cup\{s\}}(\tau)=\kappa_I(\phi_s)
 \quad(s\in P\setminus I,\ \exists\tau\in I_s),\\
 \kappa_\emptyset(I_p)=0\Rightarrow(\chi'(\gamma)-1)S=0.
\end{gathered}
\]
Descend from $i=b$ to show $\ell^i\kappa_I\in Y(\emptyset)$ for $|I|\le i$, $T=I\cup\{p\}$ tight. For $i<b$, if $y=\ell^{i+1}\kappa_I\ne0$ take $z$ vanishing above $T$ and $s\in P$ detecting both. Then $T\cup\{s\}$ is tight, so induction there gives $y(\phi_s)=0$, impossible. Thus $\ell^i\kappa_I$ is killed by $\ell$ and tightness proves the step. At zero this contradicts $S\ne0$.
\end{proof}

For $0<e<t$ take $\cyc^{-e}$-cocycles $x:G_E\to R_n$ with $x(g^c)=-x(g)$ and analogous local conditions, at zero unramified homomorphisms. Their normalised lengths are at most $v(X)$, where
$X=h_E(\prod_{0<e<t}16\varphi(q)X_e^2)^{Y^{20}}\le h_E2^{4Y^{27}}$, $Y=q+t+3$.
Indeed use \cite[VI, \S\S5--6]{Neukirch99} at zero. Otherwise sum $\chi(u)x(u[c,g]u^{-1})$ over unit lifts after scalar extension. These lie in $C$ with doubled parity sum $-4\varphi(q)x$ by Fourier inversion. Pairing the divisor of $J$ with $2(a^e-1)z$ over $\Q(\mu_{q\ell^n})$ gives $2X_e^2z=0$ there by reciprocity and the congruence, choosing $a=1+q$ or $1+2q$ prime to $\ell$. Commuting with $c$ doubles the annihilator globally. Add evaluation lengths using $\le\varphi(q)^2b$ points for $\ell>Y^2$, otherwise $\le(q\ell)^4+4q\ell$ by counting class and local unit generators over $\Q(\mu_{q\ell})$ and coset lifts.

\paragraph{Ties.}
Let $G=G_E$, $d=M e_\cO>0$, $R:G\to\GL_n(\cO)$ continuous with full matrix span, unramified off finite $S=\bar S$ including $w\mid\ell$. Assume $\#k_\cO>2nd+1$ and inertia $\delta$ at $v_*\in S$ away from $\ell$ acts by $\alpha$, $\delta^c$ by $\alpha^{-1}$, $\alpha^2-1$ a unit. For $M_j=(\cO/\varpi^j)^n$, $1\le j\le d$, take cocycles $C_j$ zero at $\delta$, unramified off $S$ and ties. At $w\mid\ell$ impose all finite coordinate relations on free modules of local functions containing coboundaries, of total rank $\le(f+\#\{w\mid\ell\})n$. At ties outside $S$ impose $z(\gamma)=s z(\phi)$ for tame generator $\gamma$, $s(R(\phi)-1)=0\bmod\ell^M$. For Tate dual $M_j^*$ assume
\[
 l\operatorname{Hom}_G(M_j,M_j^{*c})+P_j\le B,\quad
 P_j=\sum_{w\in S,w\nmid\ell}(l Z^1(D_w,M_j)-nj).
\]
Let $T_0=\bar T_0$ include $w\mid\ell$, generate the class group and avoid $v_*,\bar v_*$. Use fresh split degree-one pairs of norm $1\bmod\ell^a$, $a\ge M$, carrying anticyclotomic $\lambda:G\to\Z/\ell^a$ unramified elsewhere, locally zero on $T=T_0\cup\{\text{ties and conjugates}\}$, with $\lambda(\gamma)=1,\lambda(\phi)=0$. Normalise $\gamma$ on uniformiser roots. Approximate inertia products off $T$ by $\phi$ via Chebotarev adjoining roots of $T$-units, so residue logarithms descend by ray reciprocity. Subtract the conjugate and adjust $\phi$ by inertia.

\begin{lemma}\label{ch7:descent}
Either $l C_d\le B$ or slopes $s,-s$ at $\gamma,(\gamma^c)^{-1}$ of a fresh pair decrease $\sum_j l C_j$ increasing no term. Take $\phi$ arbitrarily near $\gamma_0 H$, for inertia $\gamma_0$ at a reserved pair and $H$ generated topologically by $[G,\delta],[G,\delta^c]$.
\end{lemma}
\begin{proof}
Greenberg--Wiles \cite[\S2]{DDT97} gives finiteness and $l C_j\le l C_j^*+P_j$ for the dual Selmer group. Normalisation removes coboundaries, ties cost $\le nj$ and relations give the dual of the coordinate span modulo $\varpi^j$. Thus $C_j=C_d[\varpi^j]$ by scaling. If $l C_d>B$, take $j$ least with $\varpi^j C_d=0$ and $z\in C_j$ with primitive value. As $z([g,\delta])=(1-\alpha)z(g)$, full matrix span gives $\langle z(H)\rangle=M_j$.

Take $\phi,\phi^c$ trivial on $M_d$ as on $\gamma_0 H$. Relax at the pair and write $A,F$ for evaluation at $(\gamma,(\gamma^c)^{-1}),(\phi,(\phi^c)^{-1})$. If $Fz\notin\operatorname{im}A$ somewhere, put $D=\sum_u\ker(uA-F)$. Since $FD\subset AD$, lifting generators of $AD$ gives $(uA-F)D=AD$ outside at most $2n$ residues by the characteristic polynomial. Avoid all exceptions with one unit. For $s=u^{-1}$ the new length is $l(D\cap\ker A)$, strictly smaller at $j$ since $z\notin D$.

Otherwise pair a preimage of $Fz$ with $y\in C_j^*$. Only this pair contributes by reciprocity. For unramified $y$ the tame pairing is $\pm y(\phi)(x(\gamma))$ with common sign \cite[XIII, \S4, Prop.~13, XIV, \S\S1--2, Prop.~3]{SerreLF}, \cite[Prop.~1.4.4]{NSW08}. Approximating $\gamma_0 h$ gives zero diagonal for
$y(h')(a z(h))-y(h^c)(a z(h'^c))$ on $H^2$, $a\in\cO$. Polarise and conjugate $h$ by $\delta$. Cross terms acquire parameters $\alpha a,\alpha^{-1}a$, so subtraction kills the form. Thus $z(h)\mapsto y(h^c)$ respects relations by testing against $a z(h'^c)$. This $G$-map into $M_j^{*c}$ detects $y$ by the commutator identity after normalising at $\delta$. Hence $l C_d=l C_j\le B$, impossible.
\end{proof}

\paragraph{Twisting.}
For finitely many $R_i$ sharing $S,T_0,M$ take $g_0$ normally generated by inertia off $T_0$ with
$\beta_i=B_i/e_\cO+\sum_{g=g_0,g_0^c}v\det(R_i(g)-1)<\infty$.
For rational $0<u\le1$, $a\ge M+\max_{h\ge1}(v(h)-(h-1)u)$ choose $1\le|J|\le s_0=1+\sum_{i,j}l C_{i,j}(\emptyset)$ pairs, $\phi_0$ arbitrarily near $g_0$, later $\phi_w$ near $\gamma_0\overline{[G,G]}$, $\lambda_v(\phi_w)=[v=0]$ for $w\ne0$. For $\psi=\prod\zeta_v^{\lambda_v}$, $\zeta_v^{\ell^a}=1$, allow ramification at $J$ without ties. Integral polynomials give
\[
 L\mathrm{Sel}_{\ell^M}(R_i\psi)\le vP_i(\zeta-1),\quad
 \min_{v(x_v)\ge u}vP_i(x)\le\beta_i+2n_i(s_0-1)u.
\]
Reserve pair zero. Iterate fixing old characters, other slopes zero. Substitute $\prod(1+X_v)^{\lambda_v}$ using least residues in the finite relation matrix (over the joint kernel use the maximal abelian quotient of exponent $\ell^M$ with allowed ramification). Append $\ell^M I$. Smith form gives the least maximal minor valuation. Allowing pair zero costs the two determinants at the origin. On $X_0=y,X_v=s_vy$ tame commutation gives
$((1+y)R_i(\phi)-1)z(\gamma)=s_v y z(\phi)$
by the binomial bound, using inverse conjugate Frobenius opposite. At generic $v(y)=u$ each defect costs $\le n_i u$ by the leading coefficient, the tied minor at most its constant term valuation. Select a least untied minor.

Include finitely many integral group-ring systems $\Theta_J$ with initial $b'\ne0$, projection deleting $v$ multiplying by $\prod_{h\in I}E_h(\nu(\phi_v)[\phi_v],q_v)$ for a multiset $I$, continuous unit character $\nu$ nontrivial at $g_0$ and $E_h(A,q)=(1-Aq^{-h})(1-A^{-1}q^{-h})$.
Given $\epsilon>0$, at arbitrarily high levels one choice gives for $1\le j\le m$
\[
\begin{gathered}
 \sum_v v(\zeta_v^j-1)\le\epsilon,\qquad
 L\mathrm{Sel}_{\ell^M}(R_i\psi^j)\le\beta_i+\epsilon,\\
 v(\psi^j(\Theta_J))\le v(b')+2|I|v(\nu(g_0)-1)+\epsilon.
\end{gathered}
\]
On axis zero projection gives the singleton times Euler factors modulo $(1+y)^{\ell^a}-1$. The singleton constant costs the bound without $\epsilon$, each new linear factor $\le u$ generically. Take $u$ small and $au$ large. Choose roots successively, taking $j$th roots of test points for power substitutions. For the product in one variable, root counts $d_h$ at valuations $a_h=1/\varphi(\ell^h)\le u/m$ satisfy $\sum d_ha_h$ bounded by the initial Gauss valuation. Thus $(h+1)d_ha_h$ is arbitrarily small for some uniformly bounded large $h$. By cyclotomic spacing this bounds mean excess valuation truncated at one, avoiding cancellation. This includes empty Euler lists.

Take $B_i/e_\cO=n_i v(A-\cyc(g)A')+\sum_{w\in S,w\nmid\ell}v\det(R_i(g_w)-\cyc(g_w))$ for scalars $R_i(g)=A,R_i((g^c)^{-1})=A'$ and $g_w\in D_w$ by cyclicity and local duality.

\paragraph{Critical values.}
For norm-one $\eta$ of weights $\mu_\tau\ge z\ge1$ with exact split support $S_0,\bar S_0$ over two characteristics,
$W L_Q(h,\eta\theta)/L_\emptyset(h,\eta)$ and its conjugate give integral systems for $1\le h\le z$, $I=\{h\}$, with fixed integer $W>0$. Inertia gives a primitive ray character. Apply \cite[Thm.~4.10, Cor.~4.13]{KS25} to type $(-\mu-h,\mu-h)$, retaining at excluded primes the integral class before CM projection with fixed local torsion denominator \cite[\S\S2.1--2.4, 4.3--4.4]{KS25}. Projection removes the Euler pair.

For circle weight $-b'$ the inverse base change times $|\cdot|^{(r'-t')/2}$ has weights $(t'-r')/2\mp b'$ with $\mathrm{HT}(\cyc)=-1$ and smooth period inertia (crystalline for unramified smooth part), by Kedlaya--Pottharst--Xiao\cite{KPX14}.
Take $g_0$ tame generator at a degree-one mark over $p_0$ or $p_1$ away from $\ell$, both tamely ramified. By Hilbert 90 $\psi$ descends to $\theta_\iota$ since its restriction to $F$ splits at infinity and all split primes, hence is trivial by Chebotarev. The families $R_h=L_\emptyset(h,\eta)/L_Q(h,\eta\theta_\iota^{\pm j})$ are algebraic of height $\le2\log P+4$, $P=(p_0-1)(p_1-1)$, and $\prod_{h=1}^z|R_h|^2$ has height $\le4z\log P+4$. Use arithmetic avatars $\nu^{\pm1}$, cancel $W$ and sum $v(\nu(g_0)-1)\le v(P)$ and $\epsilon\le(\ell-1)^{-2}$ against $\log\ell$, using also Proposition~\ref{ch6:prop-definite-periods}. Shrink $\epsilon$ for large residue orders. For $(\mu_i\mu_j)^{-1},\rho^{-s}$ ($1\le s<m$), $z=t$, this costs $m^2(4t\log P+4)\le b^2$ in \eqref{ch6:eq-grid-ratio} and $D\binom m2(2t\log P+2)\le D\cE$ in \eqref{ch6:eq-interval-ratio} since auxiliary norms are units.

\section{First-order congruences and the auxiliary Hecke operators}\label{ch7:ties}
\providecommand{\cyc}{\mathrm{cyc}}
\providecommand{\tr}{\operatorname{tr}}
Write $v=v_\ell$, $L=\operatorname{length}_{\cO}/e_\cO$, $B=\cO/p$, $p=\ell^\nu$, $\nu\ge1$. For finitely many $u_x:G\to\GL_n(\cO)$, $x\in Y$, call $z$ a Ribet cocycle if it respects all linear relations amongst $m_g=(u_x(g)-1)_x$. Thus $m_g\mapsto z(g)$ extends equivariantly to their span since $m_{gh}=m_g+gm_h$. This finite free lattice gives locally constant cocycles for continuous systems and discrete torsion coefficients.

\paragraph{The triangle of places.}
For $G=G_E$ put $\chi_e=\cyc^{-e}$ ($0\le e<t$), choose $a_0$ generating the cyclotomic image topologically and let $\delta$ count independent continuous $\mathbf F_\ell$-characters of $\ker(\cyc\bmod 2\ell)$ unramified off $\ell$. Partition $J=\{1,\ldots,h\}$ into successive intervals $I_e$ of size $\ge\delta$ for $0<e<t$, $I_0=\emptyset$. At split pairs write $\tau_j,\phi_j$ for tame generators and geometric Frobenii, primes for inverse conjugates and $\Delta_j z(u)=z(u_j)-z(u'_j)$.

\begin{lemma}\label{ch7:triangle}
For $f\ge7$ one can choose distinct pairs outside any finite set, of norms $q_j\equiv1\bmod p$, and $s\subset G$, $|s|\le\delta+1+2h$, detecting continuous $B(\chi_e)$-cocycles unramified outside $\ell$ and the pairs. In any module $Z$ of these satisfying $(\chi_e(a_0)-1)z(a_0)=0$ when unramified off $\ell$, impose vanishing on $D_w\cap\ker\cyc$ above $\ell$ (inertia if $e=0$), obtaining $Z^0$. On $Z^0$, for $j\in I_e$,
\[
 \Delta_i z(\tau)=0\ (i<j),\quad\Delta_i z(\phi)=0\ (i<j,\ i\in I_e)
 \implies C\Delta_j z(\tau)=0.
\]
Imposing zero values at all $\tau_i,\tau'_i$ and $\Delta_i z(\phi)=0$ throughout $I_e$ gives $Z^*$ with $L(CZ^*)\le v(X)$.
\end{lemma}

For $d_i=v(\cyc(a_0)^i-1)$, $h_e=\max_{w\mid\ell}\min_{g\in D_w}v(\chi_e(g)-1)$ take $C=\ell^{c_\ell}$ with
\[
 c_\ell=\max\left\{\max_{e>0}(h_e+\sum_{i>0,i\ne e}d_{e-i}+2v(2)),
 \max_{e>0}(2d_e+v(4)),\max_e\sum_{i\ne e}d_{e-i}\right\}.
\]
Cyclotomic indices $\le2f$ give $c_\ell\le(t+1)(3+\log_\ell(2ft))$ by the logarithm, and $c_\ell=0$ for $\ell>2ft+1$ by reduction.

\begin{proof}[Sketch]
Use both tame generators at each pair, $a_0$ and $\le\delta$ tests in $\ker\cyc$. Indeed the maximal elementary abelian $\ell$-quotient there unramified off $\ell$ has coinvariant dimension $\le\delta$ under $\ker(\cyc\bmod 2\ell)$ since the acting quotient is free procyclic pro-$\ell$. Lift a basis and apply Nakayama on finite quotients, scaling to the socle.

For $e>0$ extend $z^+=z+z^c$ by zero at $c$ with character $\chi_e\epsilon_{E/F}^e$. Commuting cyclotomic images kills its local classes above $\ell$ by $\ell^{h_e}$ over $E$, hence $2\ell^{h_e}$ over $F$. Allow the Tate dual ramification at $\ell,\infty$ and the $b'$ preceding places of type $e$. Global duality gives $\ge f+b'-5$ independent restrictions modulo $\ell$ to $G_{E(\mu_p)}$ ($f+b'-6$ at $2$, requiring $f\ge7$ and no ramification of $E/F$ off $2$). Choose a fresh one. Independence gives surjectivity within each type. Interpolating conjugation by $a_0$ isolates the new coordinate at cost $\sum_{i>0,i\ne e}d_{e-i}$. Choose $\sigma$ there giving the interpolation product times a unit and zero on earlier coordinates. One Chebotarev choice near $gg^c\sigma(\sigma^c)^{-1}$ gives twice these dual values and $2z^+(g)$ on even classes unramified off $\ell$, running through the tests $g$ in each interval. In the cup sum (Milne, \emph{Arithmetic Duality Theorems}, I, Theorem~2.6\cite{Mil06}) earlier terms vanish by hypothesis or unramifiedness, later by construction. The remaining tame pairing multiplies the dual value by $z^+(\tau_j)=\Delta_j z(\tau)$, giving the first cost. On $Z^*$, $z-z^c$ is odd. In the kernel $4z(g)=0$ at the tests, so detection kills $Cz$. Apply the odd-class bound of Section~\ref{ch7:twist}, using the class group at zero.
\end{proof}

\paragraph{Ribet's argument.}
Allow arbitrary $G,\chi_e$, with $\chi_0=1$, $\prod_{i\ne e}(\chi_e(a_0)-\chi_i(a_0))\mid C$. For $x\in Y_0\subset Y$ let $u_x=\rho_x\oplus\bigoplus_e\chi_e$, $\rho_x(\gamma_x)=y_x1_r$, $y_x-1$ a unit, $\chi_e(\gamma_x)=1$. Fix $\pi\in Y_0$ with $\rho_\pi(G)$ spanning $\Mat_r(\cO)$. In $\Lambda[G]$, $\Lambda=\cO[X_j:j\in J]$, put
$T_j=\tau_j-1-X_jR_j(\phi_j)(\phi_j-1)$
and similarly $T'_j$, with $R_j(\chi_e(\phi_j)),R_j(\chi_e(\phi'_j))\equiv1\bmod p$. For $w\in W$ assume $\chi_e(d_w)=1$, $o_w(d_w)(d_w-1)=0$ in all systems.

\begin{proposition}\label{ch7:ribet}
Let $S\subset L'[X]^Y$ be a $\Lambda$-subalgebra containing all characteristic coefficients of group elements, $L'$ an $\cO$-algebra and $\mathfrak a$ an $S$-submodule of the ambient ring containing traces of $pg,T_jg,T'_jg$ for all $g$. Suppose the $\rho_\pi$-Ribet cocycles in $(\operatorname{Frac}(\cO)/\cO)^r$ zero at $\gamma_\pi,\tau_j,\tau'_j$ have $L\le b'$. For every module $Z$ of $B(\chi_e)$-Ribet cocycles zero at $d_w$ with
$z(\gamma_\pi)=0\Rightarrow(\chi_e(g)-1)z(a_0)=0$ for all $g$, assume detection and the triangular implication above, $Z^0$ cut out by zero evaluations and $L(Z/Z^0)+L(CZ^*)\le b_e$.

All $D_\omega=\det\sum_g\omega_g m_g$ (finite integral sums) belong to $S$, vanish on $Y_0$ and satisfy $HD_\omega\in\mathfrak a$ for one $H\in S$. On $Y_0$ modulo $(X_j^2)_j$ only the coefficient of $X_J=\prod_j X_j$ survives, at $\pi$ the image of $c_R$ with
\[
 v(c_R)\le b'+\sum_e b_e+t\sum_{w\in W}v(o_w(1))+(2t|s|+h+1)v(C).
\]
\end{proposition}
\begin{proof}
Choose $y_i=g_i-1$ generating the augmentation lattice in the systems, adjoining copies for $W,s$. With $I$ the augmentation ideal, $K$ the common kernel, $n'=(\gamma_\pi-1)/(y_\pi-1)$, $u=n'+(1-n')(a_0-1)$, use rows
\[
 by\in K+pI+Iu+\sum_j(\Lambda[G]T_j+\Lambda[G]T'_j),
 \qquad o_w(d_w)\mathbf e_w y\in K.
\]
Omitting variables and ties gives constant relations. Solutions are equivariant maps killing $pI,Iu$ since $I\subset K+\sum\Lambda[G]y_i$. On the block $z(u)=z(n')$, so $Iu$ forces $z(\gamma_\pi)=0$. Specialising ties at zero kills both tame values. By elementary divisors the least full minor valuation equals the normalised solution length. Matrix units assemble these scalar rows in groups of $r$ into a square matrix $B'$ of tied rows.

For $\chi_e$ delete $W$ columns, imposing $z(d_w)=0$. Now $z(u)=z(n')+z(a_0)$ gives the implication at $\gamma_\pi$. Constant relations project onto the original columns by detection and duality over $B$ (they contain $p$ times every basis row). Lift identity rows simultaneously. If $P_e$ are square restrictions lifting identity for individual characters, $1-\prod_e(1-P_e)$ works for all by left row operations. Eliminate these columns, writing $[g]$ for the remaining $s$-row representing $g-1$.

The constant relations have dual $Z$. Adjoin evaluations defining $Z^0$ at cost $L(Z/Z^0)$ in maximal minors. Indeed if $db$ is already a relation, expansion in row $b$ carries the enlarged minor ideal into the old upon multiplication by $d$. Take annihilator generators of successive cyclic quotients and add lengths by duality.

Work modulo squares and variables of earlier intervals. The ties give $[\tau_i]=X_i[\phi_i]$ and likewise with primes. Adjoin $v_j=[\phi_j]-[\phi'_j]$ successively for $j\in I_e$. By duality the triangular implication puts $C([\tau_j]-[\tau'_j])$ amongst the constant relations enlarged by earlier tame differences and earlier $v_i$ in this interval. Those differences already vanish by the ties. Hence $CX_jv_j$ is a relation. At zero the final dual $Z^*$ has $L\le b_e-L(Z/Z^0)+|s|v(C)$ since it embeds in $B^s$. Lifting a least minor and reversing adjunctions gives in the original minor ideal
$X_{I_e}F_e$ modulo the indicated variables and squares, with $v(F_e(0))\le b_e+(|I_e|+|s|)v(C)$.

Multiply in order, killing errors from earlier variables. Expand in products of minors, combining corresponding rows across characters by interpolation polynomials $Q_e(a_0)$ with values $C\delta_{ei}$ on $\chi_i$. Restoring common unit and tame rows gives one matrix $M$ per term serving every character at extra cost $|s|v(C)+\sum_W v(o_w(1))$ per character.

Put $k'=\prod_{x\in Y_0}(1-(\gamma_x-1)/(y_x-1))$ in any order and $B''=(1-k')B'+k'M$. In $S[G]$ quotient by the two-sided ideal of elements with all translated traces in $\mathfrak a$ (cyclicity). Then $B''y=B_1yu$. Put $P(Z)=\det(u_x(B''-ZB_1))_x$. All characteristic coefficients lie in $S[Z]$ by Amitsur's formula (Chenevier, Lemma~1.12(ii)\cite{Che14}) applied to matrix units times group elements, multiplicatively closed with zero. Likewise $D_\omega\in S$, zero on $Y_0$ by $\chi_0=1$.

Let $Z$ act by right multiplication by $u$. Then $(B''-ZB_1)y=0$. Cayley--Hamilton lifts the adjugate as a polynomial in this matrix, so multiplication gives $y_iP(u)=0$. Thus $wP(u)=0$ for $w=\sum\omega_g(g-1)$ and multiplying by the similarly lifted adjugate of $w$ gives $D_\omega P(u)=0$. Hence $\tr(k'Q_0(a_0)P(u))$ works for this term. On $Y_0$ it equals $C\det\rho_x(B')\prod_e\det\chi_e(M)$ since $\chi_0(u)=0$. Sum with the minor coefficients and add the costs.
\end{proof}

Take $S=\mathbb T[X]$ for the diagonal functions preserving integral forms, assuming characteristic coefficients integral as operators, and $\mathfrak a$ generated by the indicated traces. Evaluate $H$ componentwise. If $\tr u(g^c)=\kappa(g)\tr u(g^{-1})$, $\kappa(\tau_j)=1$, $\kappa(\phi_j)\equiv1\bmod p$, cyclicity supplies the primed relations. Chinese remaindering distinct residue classes of each eigenvalue and multiplying gives the residual indicator $A$ of $\pi$.

For the standard definite group, cuspidal base-change data $(\sigma_i,a_i,b_i)$ of rank $a_i$, multiplicity $b_i$ give
\[
 r_\sigma=\bigoplus_i\bigoplus_{d=0}^{b_i-1}
 r_\ell(\sigma_i|\det|^{(a_i+b_i-1-n)/2})\otimes\cyc^{-d}
\]
by Newton--Thorne [Theorem~1.2, Corollary~1.3], Labesse, M{\oe}glin--Waldspurger and Barnet-Lamb--Gee--Geraghty--Taylor [Theorem~2.1.1]\cite{NT21,Lab11,MW89,BLGGT14}. It has $r_\sigma^c\simeq r_\sigma^\vee\otimes\cyc^{1-n}$, local compatibility off $\ell$ with shift $|\det|^{(1-n)/2}$ and de Rham weights $i-1-\lambda_i$, crystalline at spherical places.

\begin{corollary}\label{ch7:galcost}
For blocks $\psi\rho_i$ of Section~\ref{ch7:twist} with Selmer bound $\beta_i+\varepsilon$, allow ramification above $\ell$, at the pairs, twist places $W$ with inertia polynomials and level places $V_0$. Take $R_j(1)=1$. Let $l',l_e$ bound normalised losses imposing block relations above $\ell$ modulo $\ell^M$ and character conditions there after killing level inertia. For $M>b'=\beta_{i(\pi)}+\varepsilon+l'$ take this $b'$ and
$b_e=l_e+v(X)+\sum_{w\in V_0}v(q_w^{e+1}-1)$, adding $|V_0|$ tests.
\end{corollary}
Twisting preserves span and scalar inertia. For $r$ residually distinct tame conjugates integral spectral projectors and Frobenius powers give all matrix units. Block cocycles vanish on tie inertia by tameness. Their locally constrained $\ell^M$-torsion injects into Selmer by scalar normalisation, and length below $M$ excludes larger exponent. Test also level generators and kill their values before Lemma~\ref{ch7:triangle}. Arithmetic Frobenius $\phi_w^{-1}$ gives $(q_w^{-e}-q_w)z(d_w)=0$.

\paragraph{One split place.}
On unitary forms of principal level put $u=r_\sigma\otimes b$ with $b$ unramified here. Let $\Gamma=\GL_n(\mathbf F_q)$, $n\ge2$, $P$ the first-line stabiliser, $T$ a left transversal, $N_w=\sum_\Gamma R(g)$, $D=\sum_T R(g)$. Choose $\log:\mathbf F_q^\times\twoheadrightarrow\Z/m'\Z$, $2\mu\mid m'$ in $\cO$, and tame $\gamma$ corresponding to $z$ of logarithm one. Put $W_P(f)=\sum_P f(\log g_{11})R(g)$, similarly $W_\Gamma$ with determinant. For an integer lift $s$ of residues set
\[
 P_0=(X-q^k)R_w(X),\quad B(f)=P_0(b(\phi)U_\varpi)W_P(f),
 \quad \partial=-DB(s)D^*,
\]
where $U_\varpi$ is the pro-$p_w$ Iwahori operator of $\diag(\varpi_w,1,\ldots,1)$. Assume translations, $U_\varpi$ on its level and traces integral. Let $L_0=\delta_0 N_w\Omega$ with $\delta_0$ integral diagonal and $\Omega$ integral preserving systems and commuting with the local group. On spherical systems surviving $\delta_0\Omega$ suppose the twisted Frobenius roots include $1,q,\ldots,q^k$ with remaining polynomial dividing $R_w$.

\begin{proposition}\label{ch7:operator}
For $\alpha=\tr((\gamma-1)g)$, $\theta=\tr(g(\phi-1)R_w(\phi))$ in $u$, $c$ a common multiple of full-level stabiliser orders and $h'\in\Gamma$, there is integral $Z$ with
\[
 N_w\alpha=0,\quad \partial\alpha\equiv N_w\theta,\quad
 c\partial(R(h')-1)\equiv N_w Z,\quad L_0 Z=0
\]
modulo $\mu$ in integral endomorphisms.
\end{proposition}
\begin{proof}
Shifting gives $(\sum_{i<m'}i d^i)(d-1)=m'-\sum_{i<m'}d^i$ if $d^{m'}=1$. Grouping by $gu=t p_u$ ($u,t\in T$) gives $DW_P(s)D^*\equiv W_\Gamma(s)$ since $\prod_u(p_u)_{11}=\det g$. Indeed transfer kills elementary matrices and on $d=\diag(z,1,\ldots,1)$ only the first line contributes upon normalising the last non-zero coordinate.

Insert $P_0(\phi)$ after $g$ in $\alpha,\tr g$ to obtain $\alpha_P,t_P$. We claim
\[
 W_\Gamma(f)\alpha_P=(R(d)-1)W_\Gamma(f)t_P,\quad
 B(f)\alpha=W_P(f)\alpha_P\quad(\sum f=0),
\]
the first also for $P_0=1$, giving $N_w\alpha=0$. The second holds modulo $\mu$ for $s$ since $x(x+1)-(x-1)x=2x$ modulo $m'$ and $2\mu\mid m'$. Transfer and the cyclic shift give $\partial\alpha\equiv N_w t_P\equiv N_w\theta$.

Indeed removing a determinant twist leaves a spherical representation, so reciprocity identifies scalar inertia with the diamond $R(d)$ on determinant types. Translation gives $B(f)R(p')=B(f(\cdot-\log p'_{11}))$, $B(1)$ has $P$-fixed image and endomorphisms are torsion-free. In the second identity Fourier inversion leaves only non-trivial line characters $\chi$. Opposite correspondences give $U_\varpi^\dagger U_\varpi=q^{n-1}$ there by cancellation of $\sum\chi$, hence non-zero Jacquet image since the kernel is killed by powers of $U_\varpi$. Bernstein--Zelevinsky [\emph{Induced representations of reductive $p$-adic groups I}, 1977] gives induction from $\eta$ extending $\chi$ and a spherical complement. On the Jacquet image $U_\varpi$ acts by $q^{(n-1)/2}\eta(\varpi_w)$, the geometric Frobenius eigenvalue on the ramified line containing the image of $\gamma-1$. This proves the claim and gives $o_w(X)=\prod_\chi(X-\chi(z))$ for these and spherical types, each order $\ell^a$ costing $1/\varphi(\ell^a)$ at a generator, others zero.

After spherical averaging only upper ends of the segments of Chapter~6 contribute, so $L_0B(1)=0$. Multiplication by $c/|\operatorname{Stab}|$ at one class per $P$-orbit and zero elsewhere gives $\sum_P R(p')^{-1}\Psi R(p')=c$ for this multiplier $\Psi$. Reindexing $D^*R(h')$ by cosets and shifting gives $\partial(R(h')-1)\equiv DB(1)Q$ for an integral sum $Q$ of translations. Take $Z=\Psi B(1)Q$ since $\sum_P R(p')\Psi B(1)=cB(1)$ and $|P|L_0 Z=cL_0B(1)Q=0$.
\end{proof}

Put $N_U=[X_U]\prod_j(N_j+X_j\partial_j)$, $N=N_\emptyset$, $\Delta_0=\prod_i(\lambda_i-D_{\omega_i})$, $n_0=\prod_i\lambda_i\ne0$ for integral $\lambda_i$, $\Delta=c^2A\Delta_0$, $n_1=c^2n_0$. Assume the local hypotheses with $\delta_0=A\Delta_0$, $\Omega$ the other norms and $n_1^{h+1}\mid\mu\mid p$.

\begin{corollary}\label{ch7:denominator}
For a base-level form $l$ with $dl$ integral and $y$ supported on $Y_0$ agreeing with $l$ wherever $A\Delta_0\ne0$, $dcAH_Jy$ is integral, where $H_U=[X_U]H$.
\end{corollary}
The commuting product kills $\mathfrak a$ modulo squares and $\mu$. Also $\Delta^{|U|}N_U\equiv Y_U N$ integrally. Indeed for $j\in U$ induction gives
$c\Delta^{|U|-1}N_U(R(h')-1)A\Delta_0\equiv Y_{U-\{j\}}NA\Delta_0 Z=0$,
moving $A\Delta_0$ past the local operators before applying the identity. Thus we have right invariance and Higman's identity for the product supplies the remaining $c$. Raise the exponent to $h$, taking $Y_\emptyset=\Delta^h$. Since $(\Delta_0-n_0)H\in\mathfrak a$, comparison at $X_J$ gives
\[
 n_1^{h+1}A\sum_U N_{J\setminus U}H_U
 \equiv\sum_U Y_{J\setminus U}N\Delta H_U .
\]
Apply to $\Psi(dl)$ with $N\Psi(dl)=dcl$. As $\Delta l=\Delta y=n_1Ay$, only $U=J$ remains on the right, giving $n_1^{h+1}dcAH_Jy$. Cancel $n_1^{h+1}$.

\section{Local losses and the Galois representation of a lift}
\label{ch7:local}
\providecommand{\cyc}{\mathrm{cyc}}
\providecommand{\HT}{\mathrm{HT}}
\providecommand{\cris}{\mathrm{cris}}
\providecommand{\bc}{\mathrm{bc}}

We calculate the two losses in Corollary~\ref{ch7:galcost}.
The useful feature of the calculation is that the rank which enters
the estimate can be read on the \emph{dual} side of a congruence.

\paragraph{The lifting defect.}
Work first over $K'=E_w$, $w\mid\ell$, and put
$L(A)=\operatorname{length}_{\cO}(A)/e(\cO)$.
For a lattice $T$ write $T^\dagger=\operatorname{Hom}_{\Z_\ell}
(T,\Z_\ell(1))$. Write $Z_f(T)$ for the cocycles becoming
coboundaries over $B_{\cris}$ and $S_T(q)$ for the image of
$H^1_f(K',T)$ modulo $0\ne q\in\cO$. We use Fontaine's period
rings \cite{Fon94}, Fontaine, \emph{Repr\'esentations $p$-adiques
semi-stables}, \S\S1, 5, and Tate, \emph{$p$-divisible groups},
\S3.3 \cite{Fon94b,Tate67},
with the finite condition of \cite[\S3]{BK90}. In particular finite
cocycles of $\cyc^{-e}$ vanish on $\ker\cyc$ for $e>0$, and on
inertia for $e=0$.

The universal cocycle $U(g)=(u_x(g)-1)_x$ takes values in the
lattice $\Lambda$ spanned by its values, with left multiplication
by $(u_x(g))_x$. Every Ribet cocycle is $CU$ for an equivariant
$C\colon\Lambda/q\to T/q$, by its defining relations. In the
crystalline case $U$ is finite, by adjoining the identity to
$\Lambda$ in the sum of the matrix spaces. Pulling back
$T\to T/q$ along $C$ gives a lattice surjecting onto $\Lambda$.
Thus lifting $U$ along this surjection suffices.

\begin{lemma}\label{ch7:defect}
For de Rham lattices $Y_i,T$ and equivariant maps
$C_i\colon Y_i/q\to T/q$, put $R=\sum_i C_{i*}S_{Y_i}(q)$.
Then
\[
 L((R+S_T(q))/S_T(q))=
 L\left(\frac{S_{T^\dagger}(q)}
 {\{y\in S_{T^\dagger}(q):C_i^\dagger y\in S_{Y_i^\dagger}(q)
                         \text{ for all }i\}}\right).
\]
The sum of these defects over $w\mid\ell$, with $Y_i=\Lambda$
and all the maps above, bounds the loss in imposing the relations
valid on finite cocycles whenever $U$ is finite locally.
\end{lemma}

Indeed reduction on the first side of local Tate duality is adjoint
to inclusion of the $q$-torsion on the other. By finite
orthogonality the annihilator is therefore the inverse image of
the finite part for $T^\dagger[1/\ell]/T^\dagger$. This is precisely
$S_{T^\dagger}(q)$ under $y\mapsto y/q$ modulo $T^\dagger$.
Indeed adjust a rational finite representative by a coboundary
to give the prescribed torsion cocycle, then multiply by $q$.
Taking annihilators of the sum proves the formula by functoriality
of cup products. Coboundaries lift, so the kernel of localisation
modulo the finite parts satisfies all the required relations.

Vanishing may be tested over the residue field for a class of
lattices closed under adjoining $T$ and changing the lattice.
Indeed, after matching a finite cocycle modulo $\varpi$, take in
$Y\oplus T$ the kernel of $(y,t)\mapsto Cy-t\bmod\varpi$.
The paired cocycle is finite there and $(Cy-t)/\varpi$ gives the
next congruence. Induction, or Nakayama's lemma applied to the
successive lifting defects, gives the assertion at every depth.

\paragraph{The cyclotomic line.}
Here $p=\ell\ge5$ and $K'/\Q_p$ is unramified. Enlarge the
coefficients to contain $K'$, writing $\mathsf k=\cO/\varpi$.
In the cyclotomic coordinate $\pi$ put
\[
 u=\frac1{p-1}\sum_{\delta\in\mu_{p-1}}\delta^{-1}
 ((1+\pi)^\delta-1),\qquad w=u^{p-1},\qquad
 F_1=\varphi(u)/u,\quad G_1=\gamma(u)/u,
\]
where $\varphi,\gamma$ act on $1+\pi$ by the powers $p,c=1+p$.
The invariant ring is $\Z_p[[w]]$, $F_1$ generates $(E_1)$ with
$E_1=w-w_0$, $v_p(w_0)=1$, and
$\varphi(w)=wF_1^{p-1}$. Modulo $p$, $F_1=w$.
We use $\partial=(\gamma-1)/w$.

Recall the integral Wach module description of Berger,
\emph{Limites de repr\'esentations cristallines}, \S2, and
Chang--Diamond, \emph{Extensions of rank one $(\varphi,\Gamma)$-modules
and crystalline representations}, \S2
\cite{Ber04,CD11}.
After taking $\mu_{p-1}$-invariants the modules are free over
$\prod_i\cO[[w]]$, with $i$ cyclically indexing the embeddings of
$K'$ and Frobenius advancing $i$. The relative exponents of the
span of Frobenius in the module are its weights. Reduction followed
by inversion of $w$ gives the invariant part of the residual
\'etale module. For a crystalline extension of the unit by $Y$
write $M,P$ for the two Wach modules of the extension and $Y$,
and $\lambda$ for the map to the unit. Its kernel is $P$ and its
image is non-zero modulo $\varpi$ on each component.

\begin{lemma}\label{ch7:wach}
Suppose the weights of $Y$ belong to $J\subset[-A,B]$,
$A,B\ge0$, and $0\le e\le p-3$. Choose an integer $a_1\ge1$ with
$p(B+p-1)\le(p^2-3p+1)a_1$, and put
\[
 s=\left\lfloor\frac{A+e}{p-1}\right\rfloor,\qquad
 n_0=s+e+1,\qquad P_0=pa_1+\max(A,a_1)+s .
\]
Assume $(p-1)P_0-e\le p^2(p-2-e)$ and that $j\in J$,
$-a_1\le l<n_0$, $j\equiv l\bmod p$ imply $j=l$.

Write $D(P)=\bar P[1/w]$, and similarly for $M$ and the line $N$
of $\cyc^{-e}$, on whose basis $\varphi,\gamma$ act by
$F_1^e,(G_1/c)^e$. There is one section $\zeta$ of $\bar\lambda$
over $\mathsf k((w))$ such that for every $(\varphi,\gamma)$-map
$C\colon D(P)\to D(N)$ the pair
\[
 x=C(\varphi-1)\zeta,\qquad y=C(\gamma-1)\zeta
\]
belongs to $\bar N\times w^{e+2}\bar N$ and is the coboundary
of an element of $\bar N$ if $e>0$. For $e=0$ the same holds
provided $\sum_i x_i(0)=0$, a linear condition on $C$.
\end{lemma}

\begin{proof}
Put $I_i=\lambda(M_i)$. These ideals are stable under $\partial$
and $E_1^BI_i\subset(\varphi I_{i-1})$, by the height bound.
We recall how to obtain $E_1^{a_1}\in I_i$. The largest order $d_1$
of their reductions satisfies $pd_1\le B+d_1$. Thus the assertion
holds modulo $\varpi$. Suppose it holds modulo $\varpi^v$ and
write $E_1^{a_1}-\varpi^v b_i\in I_i$. Multiply by
$\varphi(w)^{a_1}/E_1^{a_1}$, which is divisible by $E_1^B$.
In the basis $1,w,\ldots,w^{p-1}$ over the Frobenius image project
onto the first coordinate and descend by Frobenius. The error
after removing $\varpi^v$ has reduced order at least
$a_1-\lfloor a_1/p\rfloor\ge d_1$, since before projection its
order is at least $(p-1)a_1$. Hence $w^{a_1}\in I_{i-1}$
modulo $\varpi^{v+1}$. Now $a_1<p$ by the pole inequality.
Applying $\partial$ successively to $w^lE_1^{a_1-l}$ replaces
one $w$ by $E_1$, since $\partial w/E_1$ is a unit and $l$ is
a unit for $1\le l\le a_1$. This proves the induction, and
completeness gives the assertion.

Take $z\in E_1^{-a_1}M$ above $1$. On
$E_1^lP/E_1^{l+1}P$ the eigenvalues of $\partial$ are
$(c^{l-j}-1)/w_0$ for the weights $j$ of $P$. Indeed the
Frobenius lattice has trivial $\gamma$-action at $E_1=0$ and
$\gamma(E_1)/E_1$ there is $c$. The weight filtration gives the
annihilating polynomial with these factors, one for each distinct
weight. Thus the zero eigenspace splits off integrally, all other
eigenvalues being units by separation. If $\partial z\in E_1^lP$,
its class has zero projection to this eigenspace. To see this
over the fraction field, complete at $E_1$ and use a parameter
on which $\gamma$ acts by $c$ and a fixed basis of the Frobenius
lattice. These are obtained recursively in positive degrees by
division by $c^v-1$ for $v>0$. The stable lattice splits by
degrees on each finite truncation, and $(\gamma-1)z$ has zero
constant coefficient in this basis. Consequently one can subtract
an element of $E_1^lP$ from $z$ to raise the order of $\partial z$
by one. Starting at $-a_1$ gives $\partial z\in E_1^{n_0}P$.

Reduce $z$ to obtain $\zeta$. Saturation of $\ker\lambda$ and
comparison of ranks give $D(P)=\ker\bar\lambda$.
If $S$ is the largest pole of a non-zero $C$ on the lattices
$\bar P_i$, Frobenius gives $e-pS\ge-A-S$, whence $S\le s$.
It follows that $y\in w^{n_0+1-s}\bar N$. With
$\mu=\max(A,a_1)$ the element
\[
 E_1^\mu\varphi(E_1^{a_1}z)-\varphi(E_1)^{a_1}E_1^\mu z
\]
belongs to $P$. Reduction bounds the pole of $x$ by $P_0$.
Commutation gives $(\gamma-1)x=(\varphi-1)y$.

We give the pole argument. For a coefficient $H$ of $x$ put
$h_1=H(\bar u^{p-1})\bar u^e$ in $\mathsf k((\pi))$.
It has tame weight $e$, order at least $-p^2(p-2-e)$ and
$\operatorname{ord}_\pi(\gamma-1)h_1\ge p(e+1)$.
Write $U_1=1+\pi$ and expand $h_1=\sum_{i=0}^{p-1}U_1^i h_i'^p$.
In this basis each summand of a series of order $v$ has order
at least $v-p+1$, by triangular change from the powers of $\pi$.
For $i>0$,
$\operatorname{ord}_\pi(U_1^i\gamma h_i'-h_i')
=\operatorname{ord}_\pi h_i'+1$, since $\gamma-1$ raises order
by at least $p-1$. Applying the basis bound to the difference
shows $\operatorname{ord}_\pi h_i'\ge e$ for $i>0$ and
$\operatorname{ord}_\pi(\gamma-1)h_0'\ge e+1$.
The projection onto the zeroth summand commutes with tame units,
so $h_0'$ has weight $e$ and order at least $-p(p-2-e)$.
Repeat the expansion on $h_0'$. The non-zero indices now have
coefficients before taking $p$-th powers of order at least $-1$.
The zeroth coefficient has weight $e$ and pole at most $p-2-e$,
hence no pole, since a pole of order $d'$ requires
$d'\equiv-e\bmod(p-1)$. Thus a pole of $h_0'$ has order at most
$p$, necessarily $p-1-e$. Its leading term gives order exactly
$e$ in $(\gamma-1)h_0'$, a contradiction. This proves integrality
of $h_1$, hence of $H$.

For $e>0$ Frobenius contracts $\bar N$, so
$\nu=-\sum_{v\ge0}\varphi^v x$ solves $(\varphi-1)\nu=x$.
The difference $y-(\gamma-1)\nu$ is Frobenius fixed, hence zero.
For $e=0$ apply the same argument on $w\bar N$ after removing
the constants of $x$. On constants $\varphi-1$ is cyclic
difference, with image the vectors of sum zero.
\end{proof}

Consequently, if $e\in J$, every congruence from a crystalline
lattice of weights in $J$ to $\cO(\cyc^{-e})$ preserves finite
classes at every depth. Indeed apply the lemma to the extension
defined by a finite cocycle. Subtracting $\nu$ in the pushout
gives a fixed section of its residual \'etale module, hence a
splitting. For $e=0$ adjoin to $Y$ a trivial line with the
unramified cocycle taking Frobenius to $1$. Its obstruction is
non-zero since its reduction does not split. Linearity therefore
makes every pushed-out class unramified. The residue field test
above finishes the argument.

\paragraph{The constituents of a lift.}
Take stable lattices for all the finitely many systems over one
enlarged coefficient field. By Proposition~\ref{ch5:prop-hecke}
we may read the source systems on the definite group. Write
$R,u_\pi$ for the source and target attachments, of ranks $n$
and $n+t'$. The reciprocal Frobenius polynomial has coefficient
$(-1)^iq_w^{i(i-1)/2}T_i$ in degree $i$, with eigenvalues
transported to the coefficient field.

\begin{proposition}\label{ch7:lift}
Let $\kappa_1,\kappa_2$ be the characters multiplying the source
trace and the added string in the split vacuum relation. At every
$g\in G_E$ the characteristic polynomial of $\kappa_2^{-1}u_\pi(g)$
is
\[
 \det(X-\kappa_1(g)\kappa_2(g)^{-1}R(g))
                 \prod_{e=0}^{t'-1}(X-\cyc(g)^{-e}).
\]
For the comparison lift $n=r$, $t'=t$, and at geometric
Frobenius above $w$ the two normalising factors are
\[
 \kappa_2=\xi_E(w)^{2(m-j)-r}q_w^{r-m+j},\qquad
 \kappa_1/\kappa_2=q_w^{2r}(\mu_j^{\bc})^{-1}
                         (\xi^{\bc})^{-j}(\varpi_w),
\]
where the last two characters are both evaluated at $\varpi_w$
and $\nu^{\bc}(z)=\nu(z/\bar z)$.
\end{proposition}

\begin{proof}
Put $Q=q_w^{1/2}$,
$A=((u^{m-j})^{\bc}\upsilon^{-r})(\varpi_w)$ and
$B=((\xi_j u^{3r})^{\bc}\upsilon^{-6r})(\varpi_w)$.
The linear coefficient of the vacuum identity of
Theorem~\ref{ch4:thm-hecke}, with the determinant factors of
Definition~\ref{ch3:def-comparison}, gives
$AB^{-1}Q^tT_1^{(r)}+AQ^r\sum_{e<t}q_w^e$.
Indeed at reduction rank $d'$ the neighbour count is
$[6r-d']_q=[t]_q+q^t[r-d']_q$, where $[v]_q=(q^v-1)/(q-1)$.
Using $u^{\bc}=\upsilon^2$ gives the stated factors.

In either rank the trace difference from the proposed sum is a
continuous class function vanishing at these Frobenius elements,
since $\cyc(\varphi_w)=q_w^{-1}$. The omitted primes of degree
greater than one have convergent sum of reciprocal norms, and
every degree-one prime splits over $F$ by
Lemma~\ref{ch3:lem-field-units}. Chebotarev
\cite[Ch.~VII, Thm.~13.4]{Neukirch99} applied to the inverse
class in each finite quotient therefore gives equality everywhere.
Apply it to $g^v$ for $1\le v\le n+t'$ and use Newton's identities.

Comparing conjugate duals and reversing the string gives
$\kappa_2\kappa_2^c=\cyc^{-n}$ and, for the normalised main
block $B_\pi$, $B_\pi^c\simeq B_\pi^\vee\cyc^{1-t'}$.
Here the irreducible block is distinguished by its rank, or in
rank one by its non-trivial marked inertia. Thus the trace
coefficients belong to the closed integral Hecke algebra by the
same density argument. Ramification is confined to the level,
twist and tie places and $\ell$. The inertia polynomials at the
twist places survive replacement of the lifts by these diagonal
blocks, since their inertia eigenvalues are unchanged.
\end{proof}

\paragraph{The source conditions.}
At a primitive mark away from $\ell$ use
Propositions~\ref{ch5:prop-labels} and~\ref{ch5:prop-sc},
Green's parametrisation \cite{Green55}, Bushnell--Kutzko,
Theorem~8.4.1, and Bushnell--Henniart, Theorem~2
\cite{BK93,BH11}.
The tame parameter has inertia orbit $\tau^{q^i}$, $0\le i<r$,
with $\tau$ of order $q^r-1$, before the common character twist,
by \cite[Thm.~A and \S VII.2]{HT01} and
Aubert--Baum--Plymen--Solleveld, Theorem~2.9
\cite{ABPS16}.
For $0<i<r$ the ratio has order
$(q^r-1)/(q^{(i,r)}-1)$, divisible by $3$ but not a power of
$3$, since $r$ is a power of $3$ and $q\equiv1\bmod9$.
Thus the residual eigenvalues are distinct. The inertia projectors
and cyclic Frobenius give integral matrix units, and the $r$-th
power of Frobenius is scalar.

More generally a de Rham source $\rho_i$ of rank $n$ with full
matrix span and the above duality is admissible in
Section~\ref{ch7:twist} if an inertia element acts by
$\zeta_i,\zeta_i^{-1}$ at conjugate places with $\zeta_i^2-1$
a unit, and an arithmetic Frobenius power $\Phi_i^{a_i}$ is scalar.
If the inertia element $\gamma_*$ is common, take $g_0=\gamma_*$
and $g_{v,i}\in D_v$ with non-zero determinants. Then
\[
 \beta_i=n v_\ell(q_i^{a_it'}-1)+
 \sum_{v\in S,\ v\nmid\ell}
 v_\ell\det(\rho_i(g_{v,i})-\cyc(g_{v,i})).
\]
In general add to $\beta_i$ throughout
$d_i=v_\ell\det(\rho_i(g_0)-1)+v_\ell\det(\rho_i(g_0^c)-1)$.
This vanishes for $g_0=\gamma_*$, choosing class group generators
away from its pair. The scalar and its conjugate inverse
differ after the Tate twist by a unit times $1-q_i^{a_it'}$,
since $\Phi_i=\varphi_i^{-1}$. The local terms bound the remaining
invariants by elementary divisors. By
\cite[Lemma~3.8.1 and Cor.~3.8.4]{BK90}, adding coboundaries gives
local cocycle rank $n$ plus the number of negative labelled weights.
Conjugate weights sum to $t'-1$, so at most $fn$ are negative.

At the primitive mark take $a_i=r$ and raise tame inertia to
$(q^r-1)/(q-1)$. The scalar before twisting has order $q-1$,
and $q_2^2\mid q-1$ preserves residual order greater than two
after a twist of order dividing $q_2$. Both local terms vanish.
The first term costs at most $r^2t'\log q$ on summing with
$\log\ell$. In rank one take $a_i=1$.
For the rank-one sources in row $j$ take at each fixed mark the
unit character of $(\xi_j^{\bc})^{-1}$, namely $\rho^{-j}$ on the
chosen half, by Definition~\ref{ch3:def-characters}. Powers of $u$
and the auxiliary twists leave this restriction unchanged. Choose a
mark above $p_0$ unless $\ell=p_0$, when we use $p_1$. On a common
tame generator the value has order $q_2/(q_2,j)$. For
$P\in\{3,5\}$ different from $\ell$, its residual order is divisible
by $P^{s_*+6-v_P(j)}$, which exceeds two since $j\le m$ and
$s_*=22\log_2m$, by Definition~\ref{ch3:def-data}. At the conjugate
mark the value is its inverse, so $\zeta_i^2-1$ is a unit and both
local terms vanish.

\paragraph{The loss table.}
Put $h=r^8$, $\eta=h^2+1$, $G=xb/x_1$, $V_1=4t$ and
$B_\tau=w_j(\tau)-2t$. For the full pair and the character pair
$(n,t')=(1,2z-1)$, $m<z\le r$, respectively, subtraction of
the centring character gives the following weights at sign
$\epsilon_\sigma$:
\[
\begin{aligned}
 \HT_\sigma(B_\pi)&=
 \begin{cases}
 \{(t-1)/2-\epsilon_\sigma(\lambda_q+w_j(\tau)):q<r\},\\
 \{z-1-\epsilon_\sigma c_\tau\},
       \quad w_j+r-t\le c_\tau\le w_j ,
 \end{cases}\\
 \HT_\sigma(u'_x)&\subset[-\eta,\eta]\cup
       (-\epsilon_\sigma)[B_\tau,B_\tau+V_1],\\
 \HT_\sigma(B_\pi^\dagger),\ \HT_\sigma((\cyc^{-e})^\dagger)
 &\subset[-\eta,\eta]\cup\epsilon_\sigma[B_\tau,B_\tau+V_1].
\end{aligned}
\]
Indeed all upper systems have the same infinite type, adding
$0,\ldots,t'-1$ to the main weights. Tate duality sends $l$ to
$-1-l$. Only the $m$ entries $-\kappa_\tau-i\Delta_r$ can give
low main weights, hence at most $\lfloor nm/k\rfloor$ do so.
Negative upper and dual main weights are at most $-h/2$.
The auxiliary twist is trivial above $\ell$. All systems are
crystalline there off $M=p_0p_1$, by spherical compatibility.

At $\ell\mid M$ the field is $\Q_\ell$. The squarefree Green
factors remain distinct after twisting and avoid the trivial
factor by exclusion of the $q_2$-th roots. The upper type adds
the trivial complementary block, by finite parabolic reciprocity.
Shotton, Theorem~3.7(1), and Barnet-Lamb--Gee--Geraghty--Taylor,
Theorem~3.1 \cite{Sho18,BLGGT14b} give common tame crystalline period spectra.
Over the unramified extension of degree $r!$ adjoin an
$e_1$-th root of $\ell$, $e_1=\operatorname{lcm}_{a\le r}
(\ell^a-1)$. Each inertia eigenvalue has degree at most $r$ over
$\Q_\ell$, so a common monic annihilator has degree at most
$N_1=(r+t)r$, with inverse spectra for duals.

Put $N_b=(2b)!\prod_{b-30h^3<i\le b+30h^3}i^{h^3}$,
$\lambda=v_\ell(N_b)$ and $D_\ell=10^6(m/k)(b v_\ell(M)+\lambda)$.
Uniformly in the precision, the bounds per place, divided by
$[E_w:\Q_\ell]$, are
\[
\begin{array}{lcc}
 &\text{main block}&\text{each }0\le e<t'\\ \hline
 \text{unramified crystalline common window of width }\ell-2&0&0\\
 \ell\nmid M,\quad\lambda<h^3& nD_\ell&0\\
 \ell\mid M&nD_\ell&D_\ell/t\\
 \ell\nmid M,\quad\lambda\ge h^3&nD_\ell&D_\ell/t
\end{array}
\]
In the first row translate the window containing zero into
$[0,\ell-2]$. Extensions of the translated unit are given by a
right-exact cokernel, so lift along lattice surjections, by
Fontaine--Laffaille, Propositions~1.8, 1.10, Clozel--Harris--Taylor,
\S2.4.1 \cite{FL82,CHT08},
and \cite[Lemma~4.5]{BK90}.

For the second row $\ell>2b/h^3\ge198G$ by the factorial, and
no integer within $30h^3$ of $b$ is divisible by $\ell$.
Thus $\ell$ is unramified and Lemma~\ref{ch7:wach} applies with
$A=B=b+\eta+V_1$ and $a_1=h^3$ to both intervals, including
the string. For the block use the separated-weight cup estimate
of Liu's manuscript \cite[Prop.~E.1, \S\S E.1--E.2]{Liu26}:
the low multiplicity is at most $nm/k$, and
$99(V_1+1)k\le h$, $\eta+V_1\le h^3$.

For the third row apply \cite[Prop.~C.1 and \S C.2.2]{Liu26}
with the common polynomials above. Indeed
$\ell>B_\tau+6(\eta+V_1)+r^2(N_1+1)^2+2$ and the crystallising
extension has degree prime to $\ell$, so restriction and
corestriction descend the cup bound without loss. For the last
row use \cite[Prop.~D.1, \S D.4.3 and \S29.1.1]{Liu26}.
The two starts are $G+\delta_j,b+\delta_j$ with
$0\le\delta_j=j\Delta_r+h-2t\le\eta$. The large start occurs
on $T_b$, sparse for $kt$ by Corollary~\ref{ch3:cor-sparse-scales},
and every ramified prime divides $q_1d$ and is at most $kt$.
Thus the ramification and residue degree factors together give
$[E_w:\Q_\ell]$. In each cup estimate a generator killed in
the pairing by $\ell^c$ costs at most $e(\cO)c$ in length by
Lemma~\ref{ch7:defect}, hence $c$ in our normalisation.

Summing the table gives $l'+\sum_{e<t'}l_e\le2f(n+1)D_\ell$.
The sum of $D_\ell\log\ell$ is at most
$10^6(m/k)(b\log M+\log((2b)!)+60h^6\log(b+30h^3))$
by factorisation.

Finally, at the auxiliary places the normalised weak lifts have
the root string $1,q_w,\ldots,q_w^{t'-1}$ by the unitary
spherical parameter and the weak-lift condition. Excluding
Frobenius values with residual main eigenvalue $1$, divide out
this string and multiply the integral cofactors of all congruent
weak lifts, dividing the product by its unit value at $1$.
This gives $R_w(1)=1$ as required. Tensoring the identities of
Proposition~\ref{ch7:operator} at the distinct places gives the
tied norm relations on the common lattice. Corollaries
\ref{ch7:galcost} and~\ref{ch7:denominator} now apply with the
losses just calculated.

\section{From the triangle to the height of one lift}\label{ch7:reduction}

We must use the same basis in the determinant calculation and in
the divisibility argument. The former uses the signed spaces of the
triangle, the latter the graded spaces of the Bessel rows. We first
compare their frames, keeping track of the level at which a terminal
value is to be read.

\subsection{Characters and frames}

Fix an admissible tuple and a level prime $N$, with $x$ sufficiently
large in terms of $q_0,d,\epsilon$. At the places $S_0$ above
$p_0,p_1$ take the halves on which $\bar\alpha_0$ has positive
valuation. In choosing $\theta_\iota$ exclude all places above
$\ell,N,p_0,p_1$, and require its powers of exponents
$1\le |a'|\le2m$ to be ramified throughout $Q_{\theta_\iota}$.
We shall specify where we need the simultaneous choice of
Section~\ref{ch7:twist}.

\begin{lemma}\label{ch7:characters}
One can use the same splitting character $\upsilon$ and the same
progression
\[
 \mu_j=\xi_0\rho^j,\qquad \xi_j=\mu_j\xi^j,\qquad
 w_j(\tau)=\kappa(\tau)+(j+\tfrac12)\Delta_r,\qquad \Delta_r=2r^8
\]
in the triangle and both grids. Here $\xi_0,\rho$ have weights
$-\kappa-\Delta_r/2,-\Delta_r$, respectively, $\xi_0$ is unramified
at finite places and $\rho$ is unramified off $S_0$, with tame
restriction $\omega_v$ of order $q_2>2m$ at each fixed mark.
Their finite values are algebraic of modulus one at every embedding.
The character $\upsilon$ is unramified at finite places, inverted
by conjugation and equal to $-1$ on inert uniformisers. Its restriction
$u$ to the norm-one torus has weight one.
\end{lemma}

\begin{proof}
The integral norm-one units are roots of unity, since the characteristic
polynomials of their powers have bounded integral coefficients.
They form $\mu_{q_1}$ by Lemma~\ref{ch3:lem-field-units}.
As $q_1\mid q_2$ and $q_2^2\mid p_i-1$, the cyclic residue group
modulo their image admits a character of order $q_2$. Take these
characters for $\omega_v$. The real prescriptions kill the same
units, since $q_1\mid\kappa(\tau)$ and the exponents in $\Phi$ pair
off under negation. Thus the prescriptions on the real circles and
finite units extend trivially across rational points and then to
the whole group by divisibility of the circle. Continuity follows
from openness. The ideal of a finite norm-one idele is
$\mathfrak b/\bar{\mathfrak b}$, so principalising a power of
$\mathfrak b$ proves the assertion about finite values. Finally take
$\xi_E(\mathfrak b)/\sqrt{\mathfrak N\mathfrak b}$ on finite ideles
and multiply by the product of the archimedean phases over $\Phi$.
The assertions about $\upsilon$ follow from
\eqref{ch3:eq-ideal-character}. The fixed exponents in the grids
are sums between $2$ and $2m$, and in the interval quotients they
are non-zero differences of modulus less than $m$.
\end{proof}

Use the unbordered triangle of Chapter~6 with $d_n=r+nt$,
the characters of Lemma~\ref{ch7:characters} and the bounded
cuspidal node spaces $F_{i,n}$ of the prescribed coefficient lines.
For an edge from $\sigma$ to $\sigma'$ the real vector of Chapter~6
satisfies
\[
 \Omega(d_\sigma C_\sigma,1)\varphi
 =\Omega(1,d_{\sigma'}\overline{C_{\sigma'}})\varphi\ne0
\]
also when the kernel is transposed and the integrated group is
listed first. Here $d_\sigma$ denotes formal degree. With
$R_\infty(g)=1+\|g\|+\|g^{-1}\|$, the common moment bound is
$\int |C_\sigma(g)|R_\infty(g)^A\,dg<\infty$ whenever $A$ is
less than the minimum, over the non-compact nodes of signatures
$(p,q)$, of the opposite-sign gap minus
$2(p+q-1)\min(p,q)$, by Proposition~\ref{ch5:prop-decay}.
In particular this covers the word lengths used in the real
projector interchanges.

In the initial packet frame let $V_{\rm full}$ be the full
multiplicity space fixed by the good idempotent at principal level
at $S_0$ and by the lattice groups elsewhere. The cuspidal factor
in each summand of the idempotent makes this a cuspidal space
(Propositions~\ref{ch5:prop-labels} and~\ref{ch5:prop-sc}).
Let $a_{\rm fr}$ carry the ordered signed packet basis to the
initial triangle basis and put $V=R(a_{\rm fr})V_{\rm full}$,
$D=\dim V$. This conjugates the real projector by $R(a_{\rm fr})$
and leaves the finite fixed-space conditions unchanged.

Write $\mathscr L_\xi,\mathscr L'_\xi$ for the weighted top row
and the graded row, respectively. The integrals defining the latter
and its Bessel cut pairings converge absolutely by the Bessel row
calculation of Chapter~6, also after a fixed real source translation.
Indeed the prescribed reduction at a fixed mark has a unit maximal
minor. Put $R_\xi=\prod_{v\in S_0\cup Q_\xi}\mathsf k_v$ and
$w_n^{\rm cut}=\#\GL_{d_n}(R_\xi)$. Let $K'_n$ stabilise the
graded lattice and $J^{\rm row}_{\xi,n}$ be the source cut level.
The terminal level $J_\xi$ is principal of depth one at $S_0$,
the inverse image of the flag parabolic of blocks $r,t,\ldots,t$
at $Q_\xi$, and maximal elsewhere. Its right character $\kappa_\xi$
is read from the successive inclusions. At an auxiliary mark, if
$h$ preserves the flag and $h_{[n]}$ acts on its first $d_n$
coordinates, the factor for step $n+1$ is
$A_{n+1}(d_n)(\det h_{[n+1]})/
 A_{n+1}(d_{n+1})(\det h_{[n]})$.
The product is trivial off the auxiliary marks.

For the finite frame changes $a_n$ carrying the signed lattices
to the graded ones the comparison is as follows. In the last two
lines we use the arrow notation of Proposition~\ref{ch6:prop-triangle},
writing $w_n=w_n^{\rm cut}$ there.
\begin{equation}\label{ch7:frames}
\begin{aligned}
 v\nmid N:\quad&
 \text{paired bases on the hyperbolic planes, }
       z_N/\pi\text{ on a middle line}\quad(N=\pi\bar\pi),\\
 v\mid N:\quad&
 a_{n+1,v}\operatorname{Hom}(\Lambda_{n,v},\Lambda_{n+1,v})
 a_{n,v}^{-1}=\operatorname{Hom}(\Lambda'_{n,v},\Lambda'_{n+1,v}),\\
 & [K'_n:J^{\rm row}_{\xi,n}]=w_n^{\rm cut},
       \qquad c_n^{\rm cut}=1,\\
 &\mathscr L'_\xi R(a_0)=c_R\zeta_\xi^R R(a_m)\mathscr L_\xi,
       \qquad c_R\ne0,\quad \zeta_\xi^R\text{ a root of unity},\\
 &J_\xi^0=a_mJ_\xi a_m^{-1},\qquad
   \kappa_\xi^0(h)=\kappa_\xi(a_m^{-1}ha_m),\qquad
   x^0=x a_m^{-1},\\
 &w_na_{i+1,n}d_{i,n}=\lambda_{i,n}d_{i,n+1}a_{i,n+1},
 \qquad a_{i,n+1}r_{i,n}=g_{i,n}r_{i,n+1}a_{i+1,n},\\
 &d_{i,n}^*=c_{i,n}J_{i,n+1}r_{i,n},\qquad
 a_{i,n+1}J_{i,n+1}=\eta_{i,n}J_{i,n+2}a_{i,n+1}.
\end{aligned}
\end{equation}
Here every base inclusion is $j_i=j_0=R(a_0^{-1})$ on $V$,
under the identifications of the column-zero groups. Translate
the whole packet by $a_{\rm fr}$, including its Poincar\'e span
$Y$, its short vectors and the source identification in the two
endpoint descriptions.

For clarity, on a hyperbolic pair $e,f$ the vectors $e+f/2,e-f/2$
give the two signs, and the finite integral frames are chosen in
the resulting rational spaces. At the marks one matches the
inclusions in the chosen halves and uses inverse transpose in the
dual halves. Above $N$ the transported lattice gives the vacuum,
independently of the choice of transport by its stabiliser.
Reduction at the marks gives the displayed indices, so that giving
the cuts mass one supplies exactly the arrow weights. Changing
variables successively cancels every intermediate translation.
The fixed normalisations give $c_R$ and the finite-order character
values give $\zeta_\xi^R$. In particular $a_m$ is integral and
normalises $J_1=K_{\rm ch}$. The last two lines follow from the
two square laws of Chapter~6, reversal and the first-descent
adjoint identity, with $|\eta_{i,n}|=1$.

\subsection{The common basis and the determinant}

\begin{lemma}\label{ch7:common-hecke}
For $j=i+1$ the first arrow of row $i$ and the comparison arrow
of Definition~\ref{ch3:def-comparison} have matching finite source
levels and good idempotents, and equal normalised source vacuum
coefficients off $S_0\cup Q_\xi$. Their good sources have the same
finite Hecke determinants away from the marks and the same joint
spherical systems with multiplicities.
\end{lemma}

\begin{proof}
For sign matrices $D_1,D_2$ use $(1,D_2^{-1}D_1)$ on the two
split halves. At an inert place multiply each changed coordinate
by an integral unit of norm $-1$, obtained by lifting the residue
norm. These isometries on both members preserve the scaled Hom
lattices. The split actions agree on the chosen half, and the
inert vacuum coefficient is $(-q_v)^{-s}$ on both sides when the
intersection index is $q_v^{2s}$. The common source factor is
$(\xi_j u^{3r})^{-1}$. Both sources have full lattice invariance
at $Q_\xi$. The infinitesimal characters agree, the opposite-sign
gaps are at least $r$, and inverse transpose preserves cuspidality
of the residue types. Thus Proposition~\ref{ch5:prop-hecke} applies,
since conjugating the real identification leaves every finite
correspondence unchanged. Interpolating the indicator of each
system on the finite union of the two spectra and taking traces
gives the multiplicities.
\end{proof}

Use the lattice-normalised global oscillator with trace scalar
$-1/\sqrt{-d}$ and the measures of
Proposition~\ref{ch6:prop-doubling} for both first arrows.
The comparison source $\mathcal G_j$ has positive stem coordinates
exactly at labels $a'<j$. Its level and real coefficient line are
independent of $\xi$, and the identity correspondence gives
$\dim\mathcal G_j=D$. On vacuum translates the split first-Hecke
relation of Proposition~\ref{ch7:lift} applies on this common
domain, by moving source translates onto the form and target
translates onto the output. Fourier transformation gives the
opposite half. Thus the range is Hecke-stable.

Write $\operatorname{Alg}^{\nu}(J,\tau)$ for the forms satisfying
$Y(\delta_f xh)=\tau(\delta_\infty)Y(x)\nu(h)$, with inner product
$\sum_x|\Gamma_x|^{-1}\langle Y(x),Y'(x)\rangle$ over level classes,
where $\Gamma_x=H(F)\cap xJx^{-1}$ on the definite group $H$.
The compact coefficient lines give the following models on the
whole of the indicated sources:
\[
 \begin{aligned}
 I_\xi=\mathscr L_\xi j_0&\colon V\longrightarrow
       \operatorname{Alg}^{\kappa_\xi}(J_\xi,\sigma_Y),\\
 u_{\xi,j}&\colon\mathcal G_j\longrightarrow
       \operatorname{Alg}^{\nu_\xi}(J'_\xi,\overline{\pi'_j}),
 & Z_j(\xi)&=\det(u_{\xi,j}^*u_{\xi,j}).
 \end{aligned}
\]
Here $J'_\xi$ is principal at $S_0$, maximal off the marks and
has upper right $r$ by $t$ block zero modulo the prime at $Q_\xi$.
Writing $a'=u^{m-j}$, $b'=\xi_j u^{3r}$ for the characters in
$a'(\det h)/b'(\det g)$, the right character there is
$a'_v(\det h)\chi_{j,v}(\det h_{11})$, by pullback of the top
minor, and elsewhere it is $a'_v\circ\det$ on the level.

\begin{proposition}\label{ch7:reduction-prop}
For a simultaneous family of twists the common basis satisfies
conditions~\ref{ch3:cond-pair} and
\ref{ch3:cond-short}--\ref{ch3:cond-denominator} of
Proposition~\ref{ch3:prop-twisted}, with $D\le2n$,
$\delta=10D\log(1+2b^2)fa\cL^3$ and
$\tilde n(b_1+b_2)\le D\cE$. Whenever the comparison determinants
are non-zero,
\begin{equation}\label{ch7:factor}
 \frac{\det P_1}{\det P_{\theta_\iota}}
   =C_0(\iota)\prod_{j=1}^m\frac{Z_j(1)}{Z_j(\theta_\iota)},
 \qquad h(C_0)\le D\cE .
\end{equation}
Consequently it suffices that each quotient on the right be
algebraic and have family height at most $D(\cE/m-kU)$.
\end{proposition}

\begin{proof}
Take the independent rows of Corollary~\ref{ch5:cor-ramified}.
For the index test read the graded values at $x a_m^{-1}$ at
level $J_\xi^0$, with character $\kappa_\xi^0$. Multiplying the
column integrals by the indices in \eqref{ch7:frames} gives the
divisibility in the cut measures. Changing representatives preserves
the stabiliser orders and the coefficient pairing. Thus for the
row normalisation $s$ of Chapter~6 we use throughout
$F_\xi(y)=I_\xi(s c_R y/((\dim\sigma_Y)c_\infty))$.
The terminal pairing and injectivity give $c_\infty\ne0$.
The roots of unity preserve the integral tests, and the common
scalar cancels from the determinant quotient.

With the single rational rescaling of
Theorem~\ref{ch4:thm-interface}, using errors $2\operatorname{loss}_p$
at the small primes and $4mfb-1$ at $N$,
Proposition~\ref{ch6:prop-short-rows} gives algebraic coordinates
and the stated index simultaneously for all twists allowed at
$\ell$. The untwisted raw bound
$\exp(\operatorname{Raw}+\cE-3fa\cL^3)$ gives
\eqref{ch3:eq-A-size} with this same rescaling.
The real translation is isometric and changes none of these bounds.

Complete the rows from the spanning family given by the supplementary
grid of Proposition~\ref{ch6:prop-grids}. Its bordered level has
depth $\lceil x^{35}\rceil$ at the fixed halves, its auxiliary
depth is one, and inverse transpose identifies the conjugate
principal conditions. The initial fixed space translates with the
packet. The endpoint identities therefore apply to $F_\xi$ on
this same $V$. Clearing the common endpoint denominators and using
\eqref{ch6:eq-grid-ratio} with the simultaneous critical-value
bounds gives $b_1=x_1^2b^2$, $b_2=b^2$. Now
$\tilde nb^2\le4D$ gives the asserted budget. The full coefficient
lattices give the integral pairing.

Apply Proposition~\ref{ch6:prop-interval} using
Lemma~\ref{ch7:common-hecke}. Its factor \eqref{ch6:eq-interval-ratio}
with $h=r$ gives $C_0(\iota)$ at $\xi=\theta_\iota$.
The auxiliary norms are units at $\iota$ and the simultaneous
bounds for the interval quotients give height at most $D\cE$.
Avoiding $\ell$ alone would give only the unit assertion.
Undoing the frame change gives the same formula in the packet
frame. By Lemma~\ref{ch3:lem-height} the proposed single-lift
bounds give $b_3=D(2\cE-mkU)$, hence \eqref{ch3:eq-C}.
\end{proof}

The reduction holds for every sufficiently large $x$ in terms of
$q_0,d,\epsilon$, every admissible tuple and every level prime.
For each $0<\epsilon<1/100$ it remains to obtain, at every such
scale and tuple, one level prime and one simultaneous choice
working for all $j$.

\subsection{Changing the real datum}

Fix $j$, put $H=\Un(T)$ and suppress $j$ on the lift. Write
$\ell_F[D'](h)$ for the scalar theta integral against $F\in\mathcal G_j$
with real datum $D'$ and the fixed finite datum of $u_\xi$.
Let $\widehat P$ be the tensor of the source coefficient projectors
in the twisted oscillator. Thus at a place with source coefficient
$C$ the projector is $d_\pi\int C(g)\Omega(g,1)\,dg$.

\begin{proposition}\label{ch7:scalar-gram}
With probability Haar measure on $H_\infty$, put
\[
 S_\xi[D'](F,F')=\sum_x\frac1{|\Gamma_x|}\int_{H_\infty}
       \overline{\ell_F[D'](kx)}\,\ell_{F'}[D'](kx)\,dk .
\]
On the real Schwartz data this form is
$\|\widehat P D'\|^2 B_\xi(F,F')$ for a form $B_\xi$ independent
of $D'$. In particular the bideterminant model and the comparison
model give identical ratios $Z_j(1)/Z_j(\xi)$.
\end{proposition}

\begin{proof}
For an irreducible coefficient space $W$ and $0\ne w\in W$,
compact Schur orthogonality recovers the class-sum pairing from
the scalar pairing of $\langle\tau(k)w,Y(x)\rangle$ by multiplying
by $\dim W/\|w\|^2$. We must therefore compare the scalar pairings.

The integral kills $\ker\widehat P$. Indeed insert
$F=R(d_\pi\bar C)F$ at one place and change $g$ to $ga^{-1}$
in the inner integral. Since $\overline{C(a^{-1})}=C(a)$ this
moves the projector onto the datum. To justify the interchange,
in real position dimension $d'$ take the sum of the $L^2$ norms
of words of length at most $2d'+1$ in coordinates and derivatives.
Unit-cube integration bounds the supremum with weight
$(1+\|X\|)^{d'+1}$ by this norm, hence bounds the absolute lattice
sum. Oscillator covariance bounds the translated norm by the
same norm times $O(R_\infty(a)^{2d'+1})$. On a reduction set
there are finitely many finite data and only polynomial growth
in $g$. The coefficient moment and rapid decay of $F$
\cite[Theorem~A]{MS12} give absolute convergence. The word-norm
completion embeds in $L^2$ by formal adjunction against test
functions, so a zero Hilbert-space projection gives zero pairing.

By the real Howe correspondence of Chapter~4 the image $\Sigma$
of $\widehat P$ is zero or an irreducible finite-dimensional
$H_\infty$-module, being the outer tensor product of the local
images. In the latter case the projected Schwartz space is all
of $\Sigma$ by density. Thus
$T_F(\widehat P D')=\ell_F[D']$ is well defined, and the group
law gives
\[
 T_F(\omega_\infty(1,c)m)(h)
       =a'_\infty(\det c)^{-1}T_F(m)(hc).
\]
In particular $k\mapsto T_F(m)(kx)$ is continuous, since evaluation
at $x$ is a linear functional on $\Sigma$. Replacing the two
occurrences of the datum in $S_\xi$ by $T_F(m_1),T_{F'}(m_2)$
defines a sesquilinear form on $\Sigma$. The displayed characters
cancel and $k\mapsto kc$ preserves Haar measure, so this form is
invariant. Its representing endomorphism is scalar by Schur's
lemma. Taking $m_1=m_2=\widehat P D'$ proves the formula, trivially
also for $\Sigma=0$.

In the bideterminant space the map $w\mapsto\widehat P(P_w G_T)$,
with $G_T$ the Gaussian, intertwines conjugate-linearly up to the
target determinant character. It is non-zero on the highest vector
$e$ by the joint harmonic projection. Irreducibility and multiplicity
one of the top component show that its kernel is the orthogonal
complement of the Cartan summand $\mathsf M_0$. Thus all lifted
values lie in $\mathsf M_0$. Equivariance identifies their coefficient
against $e$ with $\ell_F[P_eG_T](kx)$. The comparison coefficient
against $e'$ is the integral for the same finite datum and kernel
with the real vector of \eqref{ch3:eq-joint-line} in the comparison
pair. Its projection is non-zero at every place. The ratio of the
two squared projected norms is therefore positive and independent
of $\xi$, as are the two compact orthogonality factors. Taking
determinants introduces the $D$-th power of one positive constant,
which cancels in the quotient.
\end{proof}

Pointwise proportional coefficients with a common non-zero multiplier
would of course suffice. The argument also gives the point vectors
needed for the exchanges.

\begin{lemma}\label{ch7:point-vector}
For every real Schwartz datum $D'$ there is a unique
$w_{D'}\in\mathsf M_0$ with
$\widehat P(P_{w_{D'}}G_T)=\widehat P D'$. It depends
conjugate-linearly on $D'$ and satisfies
\[
 \langle u_\xi F,\delta^\nu_{x,w_{D'}}\rangle
                   =\overline{\ell_F[D'](x)} .
\]
\end{lemma}

\begin{proof}
The projected polynomial map on $\mathsf M_0$ is injective and
its non-zero invariant image exhausts $\Sigma$. Apply its inverse
to $\widehat P D'$. Moving the projector through the absolutely
convergent pairing as above kills the difference of the data.
The delta form represents $Y\mapsto\langle Y(x),w_{D'}\rangle$
in the weighted class sum. In particular for
$D'=y\boxtimes P_zG_{V^\circ}$ the delta form is linear in $z$,
with $y$ arbitrary Schwartz on the $V''$ factor.
\end{proof}

\subsection{The rational containing space}

At $v\in S_0$ let $J_v^{\rm incl}$ fix the first $r$ columns
of the identity modulo the prime and let $K_v^1$ be the reduction
kernel. Write $e_{\rm good}=\sum_s c_s s$ in the product of the
residue group algebras, $k_s=\diag(\widehat s,1_t)$ for integral
lifts, and $\beta(s)=\prod_{v\in S_0}b'_v(\det\widehat s_v)$.
On the full bideterminant target put
\[
 P_{\rm inc}=\prod_{v\in S_0}
 \frac{\sum_{h\in J_v^{\rm incl}/K_v^1}R(h)}
      {q_v^{rt}\#\GL_t(\mathsf k_v)},\qquad
 E_\xi=\operatorname{pr}_{\mathsf M_0}
       \sum_s c_s\beta(s)R(k_s)P_{\rm inc}.
\]
Here $a'_v$ is trivial on units, so the inclusion character
$a'_v\circ\det$ is trivial.

\begin{lemma}\label{ch7:target-projector}
$E_\xi$ is the orthogonal projector onto the Cartan-valued forms
with the inclusion character fixed by the twisted good idempotent.
It is defined over $\Qb$ and commutes with finite correspondences
away from $S_0$ and central residue operators at $S_0$.
\end{lemma}

\begin{proof}
The inclusion quotient consists of matrices
$\left(\begin{smallmatrix}1&B\\0&D'\end{smallmatrix}\right)$,
giving the displayed order. Its average is orthogonal since
translation permutes the classes preserving stabiliser orders.
The block lifts normalise this quotient and act on its invariants
through the residue group. There $s\mapsto\beta(s)s$ is a
$*$-automorphism of its group algebra, so the twisted idempotent
is orthogonal. The pointwise Cartan projection commutes with both
operations. Its highest-weight span and Gram matrix are rational
in the polynomial model, and the finite coefficients are algebraic.
The commutations follow from disjoint supports and centrality.
\end{proof}

Point equivariance transfers the good idempotent to the displayed
twist and gives the inclusion character, so $L_\xi=\operatorname{im}
u_{\xi,j}\subset\operatorname{im}E_\xi$. At a split vacuum place
$w$ off the marks take the adjoint Hecke polynomial $H^-_X$ of
Chapter~6 at the last string root
$X=\overline{\beta_w^{\rm tar}(\varpi_w)}q_w^{1-t}$, where
$\beta_w^{\rm tar}$ is the local target character in that relation,
including the twist $(a'_w)^{-1}$. The vacuum relation kills $L_\xi$
there. Hence the space to use in Proposition~\ref{ch6:prop-compression}
is
\[
 W_\xi=\operatorname{im}E_\xi\cap\ker H^-_X,\qquad
 J_\xi^\perp{}_{\rm rel}:=W_\xi\cap L_\xi^\perp .
\]
The intersection is defined over $\Qb$ on the containing-space
side, since the Hecke correspondence and its parameter are algebraic.
No rationality of $L_\xi$ is required.

\begin{lemma}\label{ch7:tower-base}
If $Y\in\operatorname{im}E_\xi$ is orthogonal to $L_\xi$, all its
theta descents vanish for every compact coefficient vector, every
polynomial Gaussian at infinity and arbitrary Schwartz--Bruhat
data at $S_0\cup Q_\xi$, keeping the remaining data fixed.
\end{lemma}

\begin{proof}
Contract the descent with the reference real vector. Its conjugate
belongs to $\mathcal G_j$ by the real projector, the finite level
conditions and point equivariance for the good idempotent. Pairing
with that source form gives its squared norm times a non-zero
compact orthogonality factor, hence zero by $Y\perp L_\xi$.
For a non-zero residue row $l$ put
$P_l=\{1+xl\}\cap\GL_r(\mathsf k_v)$. The good labels annihilate
$\sum_{p\in P_l}\beta_v(\det p)^{-1}p$ on their left, since
$\beta_v$ has order dividing $q_2$. Twisting the group algebra
therefore kills the ordinary reflection sum on $Y$. The inclusion
condition identifies this sum with the sum over the lifted
reflections. Lemma~\ref{ch6:lem-marked-vanishing} now frees all
marked data, and real convolution generates the polynomial
Gaussians in the relevant compact type by irreducibility.
The other types pair to zero by compact orthogonality.
\end{proof}

Thus the comparison table must be tested against the part of
$W_\xi$ orthogonal to the lift. The last lemma supplies the
vanishing at the base of the descent used for this purpose.

\section{The three exchanges and the carrier integral}\label{ch7:exchanges}
\providecommand{\Car}{\mathrm{Car}}
\providecommand{\Col}{\mathrm{Col}}
\providecommand{\vac}{\mathrm{vac}}

Fix a row $j$. Put $\chi=\rho u^{\Delta_r}$, $n=j+(t-11m-1)/2$, $Z_0=(7m+k)/2$, $Z_\pm=m,m/2$, $\nu_0=\mu_ju^n$, $\nu_\pm=u^{-Z_\pm}\chi^{\pm j}$. For a twist $\xi$ with support $Q$ let $\eta_i=(\nu_i\xi^{s_i})^{-1}$ ($s_0=s_+=1=-s_-$), $L_i(a,\xi)$ the $L$-value at $a$ of $x\mapsto\eta_i(x/\bar x)$ omitting $S_0\cup Q$ and conjugates, and $G(\xi)=\prod_i(\prod_{w\in S_0\cup Q}q_w)^{Z_i^2}\prod_{a\le Z_i}|L_i(a,\xi)|^2$.

\begin{proposition}\label{ch7:products}
$G(\xi)>0$ and
$G(\xi)/G(1)=n(Q)^{Z_0^2+Z_+^2+Z_-^2}\prod_{(i,a)\in A\cup B}|L_i(a,\xi)/L_i(a,1)|^2$, $n(Q)=\prod_{w\in Q}q_w$, where the long interval $A=\{(0,a):7m/2<a\le Z_0\}$ has $k/2$ elements and the short end intervals $B$ have $5m$. On $A$, $m<a\le r$ and $w_j+r-t\le w_j-n\le w_j$.
\end{proposition}

\begin{proof}[Sketch]
For large $x$, $m,k$ are even, $Z_0\le r$, $0<n\le t-r$ and $w_j\ge r^8$, so the $\eta_i$ have positive weights and conductors at $S_0\cup Q$ and conjugates; Lemma~\ref{ch3:lem-comparison-scalar} gives non-zero values, and the fixed norms cancel.
\end{proof}

Let $J,I$ be definite of ranks $m,3m$, $J^-=-J$, $\Sigma,W'$ of ranks $3m,10m+k$ with $m$ negative vectors, $W=I\oplus W'$, $V''$ definite of rank $10m+k$, $n_3=13m+k$, $\mu'_v=w_j(v)-n-n_3/2+m$, $\gamma'_\xi=\eta_{0,\xi}^{-1}u^{n_3/2}$, $\gamma_\xi=\eta_{+,\xi}^{-1}u^{2m}$, $\kappa=\gamma_\xi/\gamma'_\xi$. The compact block group acts by substitution, $P(\zeta^+)\vac\mapsto\det(\mathsf k)^{-m}P(\mathsf k^{\mathsf T}\zeta^+)\vac$ on $(\Sigma,W')$. Take $P_0=\det(Z_C)^{\mu'}\vac$ ($C$: the basis of $I$ and $7m+k$ positive vectors of $W'$), its match $\vac\otimes y_0^{(2)}$ on $(\Sigma,I)\oplus(\Sigma,W')$, and $y_U^0=\det(\zeta_{\Sigma^-})^{2m}\vac$ on $(J^-,\Sigma)$; at the marks, matched pairs \eqref{ch6:eq-match} with common depths and frames, and a free right $\GL_{3m}(R_S)$-invariant datum $f$ on the $W'$-block. With untwisted kernels let $cc(h_1)=\int\Theta_{J,I}(\vac\otimes\mathbf1;g,h_1)dg$, $\Car(s)=\int\Theta_{J^-,\Sigma}(y^0_U\otimes\mathbf1;h,s)dh$, $\Car_\kappa=\kappa(\det)\Car$, and
\[
\begin{aligned}
 \Col_\xi(g')&=\int cc(h_1)\int_{[\Un(V'')]}\Theta^{\gamma'_\xi,\kappa^{-1}}_{W,V''}(P_0\otimes\Phi_{1,\xi};h_1\times g',h)\,dh\,dh_1,\\
 F^f(g')&=\int\Car_\kappa(s)\,\Theta_{\Sigma,W'}(y^{(2)}_0\otimes\mathbf1^f;s,g')\,ds .
\end{aligned}
\]

\begin{theorem}\label{ch7:glue}
\textup{(a)} $F^f$ converges absolutely and is independent of $\xi$; there are $c_\xi\in\C^\times$, $\sigma\in\C$, $B_*>0$, independent of $g',f$ (the last two of $\xi$), with
\[
 \sigma\Col_\xi(g')=c_\xi\,\gamma_\xi(\det g')F^f(g'),\qquad|c_\xi|^2=B_*G(\xi).
\]
\textup{(b)} If $F^f\not\equiv0$ then $\sigma\ne0$.
\textup{(c)} The same holds for stacked determinants $\det\binom{0\;M_a}{Z}$ in $P_0$ matched by $\det(M_a\zeta^+)$, and averaging $f_0$ over $\GL_{3m}(R_S)$ multiplies $F^{f_0}$ by $\#\GL_{3m}(R_S)$.
\end{theorem}

\begin{proof}
By Lemma~\ref{ch7:characters}, $\eta_{0,\xi}/\eta_{+,\xi}=u^{j\Delta_r-m-n}\xi_0^{-1}$; so $\kappa$ is unramified and independent of $\xi$, and $\eta_{0,\xi},\eta_{+,\xi}$ share residue characters $\chi_{\xi,w}$. Theorem~\ref{ch6:thm-exchange} for $(W,V'',\Sigma)$, $e=Z_0$ (its window holds as $w_j\ge\Delta_r$) gives $s_3L_\xi=c_{3,\xi}R_\xi$, $L_\xi$ the inner integral of $\Col_\xi$, $R_\xi$ the $[\Un(\Sigma)]$-integral of $\Theta^{\gamma_\xi,\gamma'_\xi}_{\Sigma,W}(y_0\otimes\Psi_{1,\xi})$, $s_3$ independent of $\xi$, $|c_{3,\xi}|^2=B_3\ell_{0,\xi}(Z_0)$. Proposition~\ref{ch6:prop-carrier} gives
\[
 s_c\iint\Theta^{\gamma_\xi,1}_{J\oplus\Sigma,I}(\vac\otimes\Phi^c_{1,\xi};g\times s,h_1)\,dh_1\,dg=C_\xi\gamma_\xi(\det s)\Car(s),
\]
$|C_\xi|^2$ a fixed multiple of $\ell_{+,\xi}(m)\ell_{-,\xi}(m/2)$; put $c_\xi=c_{3,\xi}C_\xi$.

Twisted oscillator actions and theta functionals factor on orthogonal sums (Stone--von Neumann and density of rational points). The marked data split as $D_\xi\otimes\mathbf1^f$ and $\mathbf1\otimes D_\xi$, $D_\xi(X)=\chi_{\xi,w}(\det X)^{-1}$ on invertible $X$; free columns unevaluated. With $B=\Theta_{\Sigma,I}(\vac\otimes D_\xi;s,h_1)$ the kernels are $\gamma_\xi(\det h_1\det g')\gamma'_\xi(\det s)^{-1}B\,\Theta_{\Sigma,W'}$ and $\gamma_\xi(\det h_1)\Theta_{J,I}B$. So $s_cA_\xi=C_\xi\gamma_\xi(\det)\Car$, $A_\xi(s)=\int cc\,\gamma_\xi(\det h_1)B\,dh_1$. As $|B(s,\cdot)|$ sees finitely many classes, Theorem~\ref{ch6:thm-exchange} dominates and $F^f$ converges. Multiplying $s_3L_\xi=c_{3,\xi}R_\xi$ by $s_c\,cc(h_1)$ and integrating gives (a), $\sigma=s_3s_c$. If $F^f\not\equiv0$ then $\Car\not\equiv0$, so $s_c\ne0$, and $s_3=0$ forces $C_1F^f\equiv0$. (c) follows from the determinant span lemma of Chapter~6 and the $K_S$-invariance of $\Car_\kappa$.
\end{proof}

\begin{proposition}\label{ch7:first-factor}
If $W'=W_j\oplus W_c$, $\operatorname{rank}W_j=r$, then $\Col_\xi(g\times g_c)=N_\xi\sum_t\int\Theta^{\gamma'_\xi,\kappa^{-1}}_{W_j,V''}(x_{j,t}\otimes\Phi^{(j)}_\xi;g,h)\Psi_{\xi,t}(g_c;h)\,dh$, with $N_\xi\in\Z_{\ge1}$, $x_{j,t}$ the $W_j$-parts of the Laplace expansion of $P_0$, $\Psi_{\xi,t}$ continuous and invariant, and $\Phi^{(j)}_\xi(Y)=\chi_{\xi,w}(\det Y_{11})^{-1}[Y_{11}\in\GL_r(R_w)]$ at $w\in S_\xi$.
\end{proposition}

\begin{proof}[Sketch]
Locally $\Phi_1(Z)=\sum_{y\in\GL/P_2}\chi(\det y)^{-1}\Phi^\times(y^{-1}Z)$, $\Phi^\times$ pinning the $W_c$-block; right invariance of $dh$ removes the translates. Then split along $I\oplus W_j\oplus W_c$.
\end{proof}

For the tables split $W'=\widetilde W\oplus W^\flat$, $W^\flat\subset C$ of rank $n^\flat>6m$; fix $A^\flat\subset W^\flat$ of $2m$ basis vectors and $0\le R_v\le\mu'_v$ with $n^\flat+R_v-3m+1>6m^2-2m$. Take $\mu'_v-R_v$ frames $M_{v,a}$ of rank $2m$ vanishing on $W^\flat$ and $R_v$ coordinate frames of $A^\flat$; by Theorem~\ref{ch7:glue}(c) $F^{f,\mathbf M}$ is a finite sum of compact real translates of $F^f$, with the same averaging multiplier. Put $\beta_v=\mu'_v+11m+k$, $n_+=9m+k-n^\flat$, $\tilde n=\operatorname{rank}\widetilde W$,
\[
 \tilde v=\bigotimes_v\prod_a\det(M_{v,a}\zeta^+_v)\det(\zeta^N_v)^{\beta_v}\vac_v,\qquad D_R=\bigotimes_v\det(\zeta_{A^\flat\times\Sigma^+})^{R_v}\vac_v .
\]

\begin{theorem}\label{ch7:reproducing}
\textup{(a)} $F^{\tilde f\otimes f^\flat,\mathbf M}(g\times h)=\int\Car_\kappa(s)\Theta_{\Sigma,\widetilde W}(\tilde v\otimes\mathbf1^{\tilde f};s,g)\Theta_{\Sigma,W^\flat}(D_R\otimes\mathbf1^{f^\flat};s,h)\,ds$.
\textup{(b)} With $(x;y)$ meaning $x$ on $\Sigma^+$, $y$ on $\Sigma^-$,
\[
 \lambda_A^\kappa=\oplus_v(\mu'_v-m;\mu'_v+2m),\ \lambda'_D=\oplus_v(-R_v;n^\flat),\ \lambda'_4=\oplus_v(R_v-\mu'_v;n_+),\ \lambda_3=\oplus_v(-m;\beta_v)
\]
satisfy $\lambda_3=\lambda_A^\kappa+\lambda'_D+\lambda'_4$; the discrete series of lowest weight $\lambda_3$ has integrable coefficient $c_3=c_A^\kappa c'_Dc'_4$, and Lemma~\ref{ch6:lem-carrier-reproduction} holds with $\kappa_0=\|\tilde v\|^2d'_U/d_3\ne0$.
\end{theorem}

\begin{proof}
(a) The $M_{v,a}$, $\zeta^N$ use only rows of $\widetilde W$, the coordinate frames only rows of $A^\flat$; the datum is $\tilde v\otimes D_R$ and the kernel splits. (b) Multiplying determinant-power coefficients in independent Fock variables and polarising in the frame rows factors the coefficient of $\tilde v$ as $\|\tilde v\|^2c'_4\overline{c_3}$; Proposition~\ref{ch6:prop-carrier} gives $\lambda_A^\kappa$. The vacuum detection projector has character $(0;n^\flat)$; the minor power shifts it to $\lambda'_D$, raising the gap by the $R_v$ minors the sparse column loses. Summing and cancelling the common determinant shift gives $\lambda_3$, of gap above $3m$, so the scalar lowest-type criterion and formal-degree formula of Chapter~6 apply, and the bound on $R_v$ makes $c'_D$ integrable.
\end{proof}

The carrier integral converges, as $\Car_\kappa$ decays rapidly and both theta kernels grow polynomially; its level is $K_{\Car}\cap K_\kappa$. By Proposition~\ref{ch5:prop-siegel} (level element $s_0$), $|\Car_\kappa(x_0)|>\frac12\sup|\Car_\kappa|$ forces $\lambda(x_0)\ge\tau_{\Car}=\min\{1,(\pi/(c_0L))^{1/2}\}$, $L=\log(1+3\cdot2^{3mf/2})$, $c_0=\max_w|\Phi_w(s_0)|$. With $c_\pm$ comparing the real symplectic and signed matrix norms, $C_1=c_+/c_-$, the two minima, the ideal-sparseness gain and the Hom transference bound of Chapter~6 give, if $\lambda(g)\ge\tau_{\rm NM}$,
\[
 q_{\mathfrak A}\lambda_0(x_0,g\times g_e)\ge\Lambda_*=\frac{N(\mathfrak A)^{1/(2f)}c_-\tau_{\Car}\min\{\tau_{\rm NM},\lambda(g_e)\}}{2f\tilde nN_EN_LC_1|D_E|^{1/(4f)}} .
\]
With $\|u\|_\vee=\max_w\|\Phi_w(u_w)\|$, $I^\vee_c(s)\le\sum_wJ_w(s)\prod_{w'\ne w}J_{w'}(0)$, $J_w(A)=\int|c_w|\|g\|^A$.

\begin{proposition}\label{ch7:moments}
Let $n_S=p_S+q_S$, $\ell=\min(p_S,q_S)\ge1$, $C=4\ell(n_S-1)$, $b_w=n^\flat+R_w-n_S+1\ge A+C$. Then $d_wJ_w(A)\le2^{A+C}b_w^{p_Sq_S}$. For $\Sigma$, if $b_w\ge s+12m^2-4m$ and $B=\max b_w$, then $d_UI^\vee_c(s)\le f2^s(2^{12m^2}B^{2m^2})^f$, whose $s$-th root is at most $2f^{1/s}(2^6B)^{m/(3\tilde n)}$ for $s\ge6m\tilde nf$.
\end{proposition}

\begin{proof}[Sketch]
For the reference series (one-dimensional lowest $K$-type, gap $n_S$), \cite[Theorem~6.4 and \S6.4]{Sun06} gives the coefficient at $kz$ as $\tau(k)\int_K\prod_id_i(l)^{\mu_i}dl$, of modulus $\ge\|g\|^{-2\ell(n_S-1)}$ by Abel summation and interlacing; so $\int\|g\|^{-C}\le1/d_{\rm ref}$. As $|c_w|\le\min(1,(2/\|g\|)^{b_w})$, $J_w(A)\le2^{A+C}/d_{\rm ref}$, and for the same Haar measure $d_w/d_{\rm ref}\le b_w^{p_Sq_S}$. With $R_w=0$ this is the vacuum threshold.
\end{proof}

\providecommand{\Car}{\mathrm{Car}}
\providecommand{\Av}{\mathrm{Av}}
\providecommand{\Imp}{\mathrm{Imp}}
\providecommand{\kp}{\kappa^{\mathrm p}}

\section{Separation, full comparison tables and their normalisation}\label{ch7:tables}

Fix a row $j$. Write $u_\xi=u_{\xi,j}$ and $L_\xi=\operatorname{im}u_\xi$, and let $W_\xi=\operatorname{im}E_\xi$ be the rational target space of Lemma~\ref{ch7:target-projector}. The elements of $\Imp_\xi=W_\xi\cap L_\xi^\perp$ are called \emph{impostors}. A \emph{full comparison table} on a set of twists consists of the following data: a table space $\C^{\mathcal I}$ with a diagonal rational metric; maps $\Xi_\xi\colon\C^{\mathcal I}\to W_\xi$ with algebraic columns; a form $\mathsf B$ on $\mathcal G_j\times\C^{\mathcal I}$ that is linear in the second variable; and scalars $\kp_\xi\ne0$. These are required to satisfy
\begin{itemize}
\item[(P)] $\overline{\kp_\xi}\langle u_\xi F,\Xi_\xi z\rangle=\mathsf B(F,z)$ for all $\xi,F,z$;
\item[(Sep)] $\mathsf B(F,\cdot)=0$ implies $F=0$;
\item[(TstW)] $\Xi_\xi\Xi_\xi^*L_\xi\perp\Imp_\xi$ for every $\xi$.
\end{itemize}
In Lemma~\ref{ch3:lem-one-lift}, (P) gives $u_\xi^*\Xi_\xi=c_\xi A$ with $A$ fixed and $c_\xi=1/\overline{\kp_\xi}$. Thus $Z_j(1)/Z_j(\xi)$ requires $|c_1/c_\xi|^2=|\kp_\xi/\kp_1|^2$, the ratio of Proposition~\ref{ch6:prop-one-lift} written with pairing normalisers. We construct the tables and prove algebraicity of this ratio.

\subsection{Ranks, weights and detectors}
At every real place the source $W_j$ has signature $(p,q)=(r-m+j,m-j)$. Its parameter is the parameter $\beta$ of $\pi_j$, and we write $w=w_j$. A source form is tested through two auxiliary spaces. The first is a negative definite carrier $J^-$ of rank $b_*$, which meets $W_j$ through a sparse theta function. The second is a positive definite outer space of rank $M_*$. Let $U(y)=\langle v,A(1,y)v\rangle$ be the coefficient of the unit sparse vector $v$: this vector is the tensor of the unit complementary minors if $q>0$ and the Gaussian if $q=0$. Let $C$ and $C'$ be unit highest-line coefficients of the lowest compact types of $\pi_j$ and of the representation $\pi^\flat$ below. We fix
\begin{equation}\label{ch7:choices}
\begin{gathered}
b_*=\min\{b\in2\Z_{>0}:b\ge q\},\quad P_*=\min\{P\in2\Z:P>p+2b_*\},\quad M_*=6r-b_*-P_*,\\
\pi^\flat:\ \beta-b_*\ \text{(positive block)},\ \ \beta+P_*\ \text{(negative block)},\qquad \overline U\,C'=C,\\
\lambda=\gamma_\theta/\delta_\theta=\mu_j^{-1}u^{\,b_*-3r},\qquad a=u^{m-j},\\
v\in A:\ \mathbf 1_{E\bmod l^{2a_*}}\rightsquigarrow\mathbf 1_{l^{-a_*}E+l^{a_*}L},\ \ \text{depth }n_v+2d_v;\qquad
v\in S_0:\ b(M_*,D_V),\ \ \text{depth }\max(2,n_v).
\end{gathered}
\end{equation}
The rank choices apply also when $q=0$, and give $P_*-p>2b_*$ and $M_*>2r$.

*The second line.* The real weight of $\pi^\flat$ is obtained from the original signed parameter in two steps: subtract the weight of the negative definite vacuum of the sparse block, then insert the complementary determinant minor. Inserting the minor gives the coefficient identity $\overline U C'=C$.

*The detectors.* Apply the real correspondence of Chapter~6, with the signs reversed for negative targets. The carrier detector, into the positive space of rank $P_*-p$, then has the standard Gaussian and the coefficient $\det^{-(P_*-p)}$ on $\Un(b_*)$, which has formal degree one. For the outer detector, split the prescribed source exponent $3r-w$ as $b_*+B$ and match the weight $B$ with the outer factor. This gives a non-zero polynomial Gaussian $\varphi$ with $d^\flat\int C'(g)\omega(g,1)\varphi\,dg=\varphi$.

*The third line.* Here $\gamma_\theta=\eta_\theta^{-1}u^{b_*+e_*}$ with $\eta_\theta=u^{e_*}\theta^{-j}$ and $e_*=P_*/2$, and $\delta_\theta=\mu_j\theta^ju^{3r}$. The two powers of the placed twist cancel, which leaves the common outer character $\lambda$. It is unramified outside $S_0$ and trivial on the principal units there, and $a$ is unramified everywhere.

*The last line.* $A$ is the set of places above a completely split auxiliary prime $l$. There, central translation, with the representatives changed inversely, balances the two inclusion depths. Both detector inputs then become multiples of the displayed indicator, which is bounded at depth $a_*$ and takes only the value zero and roots of unity. At $S_0$ the outer indicator is refined in the direction $D_V=E_{M_*}V+\langle e_{r+1},\dots,e_{M_*}\rangle$, where $V\supseteq E_r^{-1}D$. The product $K$ of the displayed outer depths ($d_v\ge2a_*$ the exchange depth, $n_v$ chosen so that $K$ lies in every comparison level character kernel) fixes all finite outer data. Moreover $t^{-1}(1\times K)t$ lies in every such kernel for every stacked translate $t$. By weak approximation (Lemma~\ref{ch3:lem-unitary-approximation}), every outer representative may be taken to be the identity on $A\cup S_0$. Both detectors use the global splittings and doubling measures of the comparison calculation, with splitting character $\upsilon^{m'}$ in target rank $m'$. We put $k_*=b_*/2$.

\subsection{Simultaneous split exchange}
Let $U=S\oplus R$ be the positive carrier target of Proposition~\ref{ch6:prop-carrier}, with ranks $h,\rho$ and $r_+=h+\rho$. Fix $r_0\in\Un(R)(\mathbb A_F)$ and put $s(g)=g\times r_0$. Decompose the invertible square block of the positive datum into orbits of the row stabiliser. This replaces $\Phi_{1,i}$ by a datum $\Phi_i^\circ$ at the cost of an index $N_i$.

At a good split place write $X(d,e)$ for the $d\times e$ matrices, with vacuum $v(d,e)$. A function is \emph{bounded at depth $a$} if it is supported on $\varpi^{-a}$-integral matrices and invariant under $\varpi^a$-integral ones. Put $H_d=|\GL_d(\cO/\varpi^{2a})|$.

For a finite set $A$ of good split places define the following. $\Car_f$ is the carrier with its local vacua at $A$ replaced by $f$. $D_i(z;g)$ is the positive integral at $s(g)$ built from $\Phi_i^\circ$, with its local $U$-columns replaced by $z$. $C(\psi;g)$ is linear in $\psi\in\bigotimes_{v\in A}X(M,h)$ and satisfies $C(\psi;gk)=C(\psi(\cdot k);g)$. $\Av$ is the probability average over the compact source product, and $P_i(z\otimes\psi;g)=\Av[D_i(z;g)C(\psi;g)]$.

\begin{theorem}\label{ch7:split-exchange}
Let $\mathsf J$ be a joint Schwartz function on $\prod_{v\in A}X(r_+,b)\times X(M,h)$, bounded at depth $a_v$ at each $v$. Let $E(\mathsf J;g)$ be the linear extension of $f\otimes\psi\mapsto\Car_f(s(g))C(\psi;g)$. Then
\begin{equation}\label{ch7:eq-split}
c_iz_i\overline{c_i^\circ}\,\gamma_i(\det s(g))\,\Av[E(\mathsf J;g)]=N_i\sum_ja_{ij}P_i(T_j;g).
\end{equation}
Each $T_j$ is a product over $A$ of stacked translates $v(r_++M,h)(t_j^{-1}Y)$ and of indicators of $\varpi^{a_v}$-cosets in the remaining columns. The number of terms is at most $\prod_vq_v^{2a_v(r_+(r_++1)+n(n+1)+b^2+h^2+r_+\rho)}$, where $n=r_++M$. Each coefficient is one value of $\mathsf J$ times
\[
\prod_{v\in A}\pm\frac{\gamma_i(\det u_v)^{-1}\upsilon(\det u_v)^{r_++b}|\det u_v|^{(r_++b)/2}}{H_{b,v}H_{h,v}},
\]
where $t_j^{\pm1}$ and $u_v^{\pm1}$ are $\varpi^{-a_v}$-integral. Hence $\prod_vH_{b,v}H_{h,v}q_v^{\lceil a_vr_+(r_++b)/2\rceil}$ clears the displayed rational denominators and negative half-powers of residue cardinalities up to algebraic integers, leaving the character factors and input values untouched. Every choice other than the displayed $\gamma_i$-factors is independent of $i$, $g$, $r_0$ and $C$.
\end{theorem}

\begin{proof}
First let $\mathsf J=\bigotimes_v f_v\otimes\psi_v$ be a pure product. In Proposition~\ref{ch6:prop-carrier}, evaluate once at $s(g)u$ with $u=(u_v)$ supported in $A$; the row conversion takes place away from $A$. Actions on distinct tensor factors commute, so
\[
N_iD_i\bigl(\textstyle\bigotimes_vR(u_v)v(r_+,r_+);g\bigr)=c_iz_i\overline{c_i^\circ}\gamma_i(\det s(g))\prod_v\gamma_i(\det u_v)\,\Car_{\otimes_vL(u_v)v(r_+,b)}(s(g)).
\]
In particular no global constant is raised to the power $|A|$. The two invariances used here hold place by place: one by an integral change of the target variable, the other by simultaneous compact source translation.

Next we expand at each place. Average each negative input over its compact right group and expand $f_v$ in the translated point basis by the first containment expansion. A finite group average and an inclusion--exclusion over submodule chains give one value of $f_v$ per summand; this step uses only the depth and the dimensions. For each generated submodule fix a generating tuple once, which fixes $u_v$. Apply the identity above and divide by $\prod_v\gamma_i(\det u_v)$. Multiply by the outer test and average over the compact source product; the factor $\gamma_i(\det s(g))$ passes through by unramifiedness. Inside $P_i$, average the stacked columns independently at each place. Split off the remaining columns and expand $\psi_v$ by the second containment expansion, whose coset slices are again fixed in advance. Counting translates and coset slices gives the local bound and the common residue-power denominator.

Distributivity yields the Cartesian product of the local lists, with exactly the displayed scalars, and the lists are independent of the input values. Summands whose input value is zero are kept; only structural zeros are omitted. Finally, every $\mathsf J$ is a finite combination of pure products at the same depths, by partition into product cosets. Linearity over these identical lists replaces the product of input values by one value of $\mathsf J$, without increasing the count.
\end{proof}

\begin{corollary}\label{ch7:normalisation}
Suppose that the auxiliary restrictions of the $\gamma_i$, the carrier data and $C$ are common to the family, and that $c_ic_i^\circ\ne0$. Let $\delta_i$ be unitary characters with $\gamma_i/\delta_i=\lambda$ common, and put $\kappa_i=N_i/(c_iz_i\overline{c_i^\circ})$. Then for all $\mathsf J$, $r_0$ and $C$,
\[
\kappa_i\gamma_i(\det r_0)^{-1}\delta_i(\det g)^{-1}\sum_ja_jP_i(T_j;g)=\lambda(\det g)\Av[E(\mathsf J;g)].
\]
Moreover $N_i=\prod_{w\in S_i}q_w^{(a_w-1)r_+\rho}\prod_{t<\rho}(q_w^{r_+}-q_w^t)$, and $|\kappa_o/\kappa_i|^2=(N_o/N_i)^2L_i/L_o$, where $L_i=\ell_i(e_*)\ell_i'(k_*)\rho_i'$ is the product of the level factors and the normalised dual period.
\end{corollary}

\begin{proof}[Sketch]
The only dependence on $i$ in the lists lies in the common restrictions, so we may divide \eqref{ch7:eq-split} by $c_iz_i\overline{c_i^\circ}\gamma_i(\det r_0)\delta_i(\det g)$. The row stabiliser fixes the last $\rho$ frame columns modulo $\varpi_w^{a_w}$. Its orbit is the set of frames with independent reductions, since any such frame completes to a unimodular matrix. After $t$ independent columns there are $q_w^{r_+}-q_w^t$ choices for the next, and each frame has $q_w^{(a_w-1)r_+\rho}$ lifts; orbit--stabiliser gives $N_i$. Finally, $|z_i|=1$ and $|c_ic_i^\circ|^2$ is $L_i$ times a common positive constant (Proposition~\ref{ch6:prop-carrier}).
\end{proof}

\subsection{Separation at one depth}
Let $N$ and $D$ be the negative and positive blocks of ranks $b_*-q$ and $P_*-p$ (a block of rank zero is omitted). The oscillator models from $J^-$ to $S$, $N$ and $D$ are obtained by restricting the common oscillator to its three orthogonal factors. A \emph{filling} is
\[
\Psi_i(g)=\int_{[\Un(J^-)]}\theta_N(x,1;v_N)\,\theta_S(x,g;v_S)\,\theta_D(x,d;v_D)\,dx,
\]
the integral over the carrier of the complementary theta $\Car=\theta_N(\cdot,1;v_N)$ times a sparse translate times a carrier detector. The fillings run over all sparse phase classes in $Q^{-1}L_f/L_f$, all carrier representatives $d$ and all real tests. The outer kernels $Z$ are the outer thetas for $(W_j,\text{rank }M_*)$, twisted by $\lambda$ on the source and by $a$ on the target. They run over all representatives $o$ and over an orthonormal basis $e$ of the real outer orbit.

\begin{theorem}\label{ch7:separation}
Let $x$ be large, and let $l$ be a completely split prime with $\cL<\log l\le3\cL$. Put $Q=l^{a_*}$ with $a_*=\lceil12\cL/\log l\rceil$. Let $F$ be a bounded continuous cusp function on $[\Un(W_j)]$ that is of principal level one above $p_0p_1$ and of full level elsewhere, and that satisfies $F=d_C\int F(\cdot y)\overline{C(y)}\,dy$. Then the absolutely convergent integrals $\int F\Psi_iZ$ determine $F$.
\end{theorem}

Such primes exist by Lemma~\ref{ch3:lem-auxiliary-primes}, applied with modulus divisible by $q_2^2$ (so that the prime splits completely, by Lemma~\ref{ch3:lem-field-bounds}) and with the required exclusions.

\begin{proof}
It suffices to show that the kernel is trivial. The carrier is compact and the source form decays rapidly, while the theta kernels with compact carrier grow only polynomially on a reduction set. Hence each $F\Psi_i$ is continuous, invariant under the outer source level, bounded and square integrable.

*Detection.* Suppose that all the integrals vanish. The outer detection implication of Chapter~6 (Proposition~\ref{ch6:prop-detection}) gives
\[
\int F(gy)\Psi_i(gy)\overline{C'(y)}\,dy=0\qquad\text{for all }g\text{ and }i.
\]
The carrier detection implication, applied with the coefficient $\det^{-(P_*-p)}$ to the carrier function times each sparse translate, lets us average the sparse translates at any carrier point $x'$. For fixed $x'$, $\Car(x'u)$ is a linear functional of the translated complementary vector. Applying the complementary-minor reproduction one real factor at a time, on the finite compact spans, gives
\[
\int\overline{c(u)}\Car(x'u)\langle v,A(u,y)v\rangle\,du=\kappa\,\Car(x')\,U(y),\qquad\kappa>0,
\]
with $\kappa$ a product of minor integrals; $\kappa=1$ when $q=0$. Here $|U|\le1$ and $U(1)=1$. The sparse vectors of denominator $l$ produce a non-zero complementary value at bounded depth, so $\Car\ne0$. Choose $x'$ with $|\Car(x')|>\|\Car\|_\infty/2$.

*Main term against error.* Let $g$ be a point with $|F(g)|>\frac12\sup|F|$. By Proposition~\ref{ch5:prop-siegel} the lattice minimum there satisfies $\lambda(g)\ge\tau$, the type conditions being supplied by the gap below and by the level element $p_0p_1\sqrt{-d}$. The uniform sparse minimum then gives
\[
\max_w\|g_w^{-1}\Phi_w(Z)x'_w\|_F\ge\Lambda=\sqrt{2/\sqrt d}\,\tau/(4frdq_1\sqrt{2f})
\]
for every non-zero rational $Z$ in the scaled Hom lattice, at every carrier point. The normalised sparse approximation, multiplied by the outer detector, therefore approximates $\kappa\Car(x')U(y)$ with error at most $\|\Car\|_\infty\bigl((1+\varepsilon)^f-1\bigr)\prod_w\|y_w\|^k$, where
\[
\varepsilon=2\cdot3^{D}\Bigl(\frac{4\sqrt{fD(d_0+k)/\pi}}{Q\Lambda}\Bigr)^{k},\qquad k=r^5,\quad D=2rb_*,\quad d_0=qP_*.
\]
Insert this into the vanishing reproducing integral and use $\overline U\overline{C'}=\overline C$:
\[
\frac{\kappa}{2d_C}|F(g)|\,\|\Car\|_\infty\le\|F\|_\infty\|\Car\|_\infty\,I\bigl((1+\varepsilon)^f-1\bigr),\qquad I=\int\prod_w\|y_w\|^k|C'(y)|\,dy.
\]
The error is less than half the main contribution as soon as $4d_CI((1+\varepsilon)^f-1)\le\kappa$, which contradicts the choice of $g$ unless $F=0$.

*Numerical inequality.* For $q>0$ the opposite-sign gaps of $\pi^\flat$ are at least $B=r^8\ge4(k+4r^2+1)$ and the diameters are at most $R=3xe^{\cL}$. Proposition~\ref{ch7:moments} and Proposition~\ref{ch5:prop-decay} then give $d_CI/\kappa\le\mathsf A^f$, where $\mathsf A=(10^6rR)^{6r^2}\exp(T^2/B)2^{b_*P_*}$ and $T=k+4r^2+1$. It therefore suffices that
\[
Q\Lambda\ge4\sqrt{fD(d_0+k)/\pi}\,\bigl(16f\cdot3^D\mathsf A^f\bigr)^{1/k}.
\]
Since $f=O(x^{11}\log x)$, $b_*\le2\sqrt x+2$ and $r\ge x^5$, we have $k\ge D+2$. Taking logarithms and absorbing the polynomial factors after the $k$-th root reduces this to $\log Q\ge(7/2+o(1))\cL$, and $\log Q\ge12\cL$. For $q=0$ the carrier has rank two, the minimum is unconditional, and probability Haar measure on $\Un(r)^f$ gives the inequality already for $Q=l$.
\end{proof}

Now combine this with the exchange. For each filling and each outer test, stack the sparse, complementary and carrier detection inputs at $A$ and adjoin the outer input; call the result $\mathsf J$. It is bounded at depth $a_*$, so Theorem~\ref{ch7:split-exchange} applies at depth $2a_*$. Put
\[
D_{\xi,i,Z}(g)=\delta_\xi(\det g)^{-1}\gamma_\xi(\det r_0)^{-1}\sum_ja_{\xi j}P_\xi(T_j;g).
\]
Corollary~\ref{ch7:normalisation} gives $\kappa_\xi\int FD_{\xi,i,Z}=\int F\Psi_iZ$ once the non-zero common scalar is cancelled. By Theorem~\ref{ch7:separation}, the grouped integrals $\int FD_{\xi,i,Z}$ therefore determine $F$ for each $\xi$.

\subsection{The comparison pairing}

\begin{lemma}\label{ch7:source-exchange}
For a real Schwartz datum $D$ and a finite target point $x$, put $T_D(g)=\theta(\omega(g,x)(D\otimes\Phi_f))$, the comparison datum including both twists. Then $T_D\in L^2([\Un(W_j)])$, and on $\mathcal G_j$ the pairing $\int FT_D$ depends only on $\widehat PD$. The dual-line reproduction $QF=F$ holds in $L^2$ and almost everywhere.
\end{lemma}

\begin{proof}[Sketch]
Both unitary groups have trivial rational characters, so the quotients have finite volume and admit Siegel sets \cite{BHC62}, and the definite one has compact representatives. At a mark above $p_0$ the inclusion datum is supported on matrices of full column rank. Lemma~\ref{ch3:lem-surjective} therefore bounds $T_D$, which gives square integrability.

The relation $QF=F$ comes from Lemma~\ref{ch3:lem-coefficient-line}. With it,
\[
\int FT_D=\int F(g)\int d\,C(y)\,T_D(gy)\,dy\,dg.
\]
The Heisenberg covariance of the word norms and the finite moments of $C$ make $\int dC(y)\omega(y,1)D\,dy$ Bochner integrable in a completion that injects into $L^2$; its image there is $\widehat PD$. The value at a point is continuous for that norm. Hence the inner integral vanishes when $\widehat PD=0$.
\end{proof}

\begin{proposition}\label{ch7:pairing}
Put $\mathsf B(F,(i,o,e))=\overline{\int F\Psi_iZ_{oe}}$, extended linearly, where $Z_{oe}$ includes $a(\det o)$. Mark a common set $B_0$ of split halves and put $L_{\rm ref}=\prod_{w\in B_0}q_w^{\rho h}|\GL_h(k_w)|$. Then (P) and (Sep) hold with $\kp_\xi=L_{\rm ref}\kappa_\xi$. Each column $\Xi_\xi(i,o,e)$ is a common finite sum of terms $c\,\delta^\nu_{(h_f\times o)t,\,w_{Y\otimes D_e}}$. Here the scalar $c$, the finite point $h_f$, the positive real datum $Y$ and the translate $t$ are independent of $(o,e)$; $t$ is integral and invertible at the marks, a stacked exchange translate at $A$, and the identity elsewhere.
\end{proposition}

\begin{proof}[Sketch]
(Sep) is the injectivity just proved. At the marked halves, replace the $S$-factor by the indicator of the reduction $E_{r_+}$; this multiplies the grouped function by $L_{\rm ref}$. Since $V\supseteq E^{-1}D$, the stacked marked indicator $b(r_+,k^{r_+})\,b(M_*,D_V)$ is a disjoint sum of $|k|^{h(n-\dim D-h+\dim V)}$ integral target pullbacks of $b(n,D)$. The same holds after normalising the representatives, and the other places of $S_\xi$ already carry the residue factor. Hence the stacked finite input is a finite sum of target translates of the comparison datum.

Expand the compact definite integrals over finitely many charts and cosets of a common open compact subgroup. Integrating the remaining columns leaves an output $Y$ at the finite representative $h_f$ that is independent of $(o,e)$. Product theta summation then recombines everything into comparison kernels at $(h_f\times o)t$ with real input $Y\otimes D_e$. Dividing by $a(\det((h_f\times o)t))$ leaves a scalar independent of $(o,e)$. Each unaveraged pairing converges by Lemma~\ref{ch7:source-exchange}, and Lemma~\ref{ch7:point-vector} replaces each positive evaluation by its delta form. Summing over the finite expansion gives (P).
\end{proof}

In the dual highest-line convention, the pairing is evaluated on $F(\cdot k_{\rm rev})$, where $k_{\rm rev}$ reverses each compact block, and $w_{Y\otimes D_e}$ is replaced by $w_{\Omega_\xi(k_{\rm rev})(Y\otimes D_e)}$. Both $\kp_\xi$ and the finite points are unchanged.

\subsection{Testedness by mixed descent}
Give the table the diagonal metric with squared lengths $m_o=|\Gamma_o|$, and use the class conventions of Proposition~\ref{ch7:scalar-gram}. Write
\[
\Theta_e(g,z)=a(\det z)\,\theta_o(g,z;D_e),\qquad v_e=w_{Y\otimes D_e},\qquad \tilde\psi(x)=\tau_0(x_\infty)^{-1}\psi(x_f),
\]
and $t=t_St_A$. After the change of variables, the negative product of a column is $A_i(g)\Theta_e(g,o)$, with $A_i$ independent of $(o,e)$. The hypothesis is:

(MD) For each $\xi$, each $\psi\in\Imp_\xi$, each column summand and each source point $g$, the mixed theta descent of the functions $Z_e(x)=\langle\tilde\psi(xt_S),v_e\rangle$, translated by $t_A$, vanishes at $h_f\times1$. The descent is taken along full theta data whose kernels at $(h_f\times z)$ are $B\,\Theta_e(g,z)$ with $B\ne0$ independent of $(e,z)$.

Lemmas~\ref{ch7:tower-base} and~\ref{ch6:lem-marked-vanishing} are the sources of such vanishing.

\begin{theorem}\label{ch7:tested}
Under (MD), condition (TstW) holds for the table of Proposition~\ref{ch7:pairing}.
\end{theorem}

\begin{proof}
Divide the zero period by $B$; the two finite translations commute because their supports are disjoint. This gives
\[
\int_{[H_2]}\sum_e\Theta_e(g,z)\,\langle\tilde\psi((h_f\times z)t),v_e\rangle\,dz=0 .
\]
The map $e\mapsto v_e$ is linear, as the composite of $e\mapsto D_e$ and $D\mapsto w_D$, which are both conjugate-linear. It intertwines the outer orbit representation $\sigma$ with $\tau_0$ restricted to the outer group, because the source projector commutes with the target action. Real right translation by $k$ therefore replaces $e$ by $\sigma(k)e$ in both factors. The sum over an orthonormal basis is unchanged, since $\Theta_e$ is conjugate-linear in $e$ and the other factor is linear. Finite $K$-invariance follows from the conjugation condition on $K$, and rational invariance from the automorphy laws. The class integration formula then gives
\[
\sum_{o,e}m_o^{-1}\Theta_e(g,o)\langle\psi((h_f\times o)t),v_e\rangle=0 .
\]
Multiply by $A_i(g)F(g)$, integrate, multiply by the column coefficients and sum; all terms are absolutely integrable. By the delta evaluation law of Lemma~\ref{ch7:point-vector} and by (P), with $X_{ioe}$ the columns,
\[
0=\kp_\xi\sum_{i,o,e}m_o^{-1}\langle\psi,X_{ioe}\rangle\langle X_{ioe},u_\xi F\rangle=\kp_\xi\langle\psi,\Xi_\xi\Xi_\xi^*u_\xi F\rangle,
\]
where the last equality uses the diagonal metric. Since $\kp_\xi\ne0$, varying $\psi$ and $F$ gives (TstW).
\end{proof}

\subsection{The boundary normalisation}
Take $\eta$ of weight exactly $e_*$ and the dual character $\eta'=\eta^{-1}u^{k_*+e_*}$ of weight $k_*$. Let $\theta_\xi$ be twists of exact additional support $Q_\xi$, with $\theta_1=1$, and let $n(Q)=\prod_{v\in Q}q_v$.

\begin{proposition}\label{ch7:boundary}
One may choose the common upper real vector so that every $L_\xi=\ell_\xi(e_*)\ell'_\xi(k_*)\rho'_\xi$ is positive and
\[
\frac{L_\xi}{L_1}=n(Q_\xi)^{e_*(e_*-1)+k_*(k_*-1)}\frac{H_{Q_\xi}(\theta_\xi)}{H_\emptyset(1)}.
\]
Here $H_Q$ is a finite sum of character values at norm-one finite ideles, with algebraic coefficients that are integral above $\ell$ and independent of $\theta$, and $H_\emptyset(1)$ is a non-zero algebraic integer.
\end{proposition}

\begin{proof}[Sketch]
The dual family $\eta'\theta_\xi^{-1}$ has the inverse unit restrictions, because the base change of $u$ is the unramified character $\upsilon^2$. Its markings are therefore $S_0\cup Q_\xi$. Choose a vector with non-zero dual upper period. By the square law (Proposition~\ref{ch6:prop-square-law}), $\rho'_\xi$ is independent of $\xi$. All the relevant $L$-values are non-zero by Lemma~\ref{ch3:lem-comparison-scalar}, so $\rho'_\xi>0$.

Apply Proposition~\ref{ch6:prop-definite-periods} with $z=e_*$ to $\eta$ and with $z=k_*$ to $\eta'$, obtaining $F_Q$ and $G_Q$, and put $H_Q(\theta)=F_Q(\theta)G_Q(\theta^{-1})$. The level factor in each quotient of $\ell$-values is $n(Q)^{z^2}$, against $n(Q)^z$ in that proposition. Cancelling the common $\rho'_\xi$ gives the formula.
\end{proof}

\begin{theorem}\label{ch7:full-table}
Let $\mathrm{TW}\ni1$ be any set of twists, with common source, negative data, outer data, refinement multiplier and table indices. Suppose the boundary data above hold on each pair $\{1,\xi\}$, with a testing prime outside the residue characteristics of $Q_\xi$. Then one upper vector gives (P) and (Sep) simultaneously on $\mathrm{TW}$. Moreover
\[
\mathrm{Gm}(\xi):=\Bigl|\frac{\kp_\xi}{\kp_1}\Bigr|^2=\Bigl(\frac{N_\xi}{N_1}\Bigr)^2n(Q_\xi)^{-e_*(e_*-1)-k_*(k_*-1)}\frac{H_\emptyset(1)}{H_{Q_\xi}(\theta_\xi)},
\]
which is algebraic. Under (MD), (TstW) holds on the same table. All of this remains true in the dual highest-line convention.
\end{theorem}

\begin{proof}[Sketch]
Choose $v_1$ once. With the carrier detection table reduced to the single Gaussian, $c_\xi c_\xi^\circ\ne0$ exactly when the dual period is non-zero, which it is here. Corollary~\ref{ch7:normalisation} then gives
\[
\Bigl|\frac{\kp_\xi}{\kp_1}\Bigr|^2=\Bigl(\frac{N_\xi}{N_1}\Bigr)^2\frac{L_1}{L_\xi},
\]
the squared index ratio being retained. This quotient does not depend on which non-vanishing vector is used, because the normalised periods cancel. Substituting Proposition~\ref{ch7:boundary} gives the formula.

The pairing $\mathsf B$ is fixed independently of the pair. Retain the reference columns from the singleton, and for each $\xi$ only its own columns from the pair. No condition on the union of the supports is needed. For testedness, choose the non-zero inner theta value by Chapter~6, apply (MD) to the translated columns and use Theorem~\ref{ch7:tested}.
\end{proof}

For Lemma~\ref{ch3:lem-one-lift} and Proposition~\ref{ch6:prop-compression} with $J=\Imp_\xi$, Chapter~8 must establish
\begin{itemize}
\item the archimedean estimate at the trivial twist with $\beta_a\le2rB_0$;
\item the finite estimate at the placed twist $\theta_\iota$ with $\beta_p\le rB_0$;
\item the bound $h_\Gamma\le k(7B_0-U)$ for $\iota\mapsto\mathrm{Gm}(\theta_\iota)=|\kp_{\theta_\iota}/\kp_1|^2$.
\end{itemize}
Since $k\ge r/2$ and $\cL\ge13$, we have $3r+7k\le k\cL$ for large $x$. Hence
\[
\beta_a+\beta_p+h_\Gamma\le k\cL B_0-kU=\cE/m-kU,
\]
so each single-lift quotient has height at most $D(\cE/m-kU)$. By \eqref{ch7:factor}, the total height is then at most $D\cE+mD(\cE/m-kU)=D(2\cE-mkU)$. The unconditional conclusion, together with the simultaneous choices it requires, is also left to Chapter~8.

\providecommand{\Amax}{A_{\max}}
\providecommand{\BdR}{B_{\mathrm{dR}}}
\providecommand{\Bcris}{B_{\mathrm{cris}}}
\providecommand{\Zf}{Z_{\mathrm f}}
\providecommand{\Fil}{\mathrm{Fil}}
\providecommand{\len}{\operatorname{length}}
\providecommand{\Lcris}{\Lambda_{\mathrm{cris}}}
\providecommand{\citeneeded}[1]{\textsuperscript{[#1]}}
\providecommand{\val}{\operatorname{val}}
\providecommand{\cyc}{\operatorname{cyc}}
\providecommand{\tr}{\operatorname{tr}}
\providecommand{\Art}{\operatorname{Art}}
\providecommand{\rec}{\operatorname{rec}}
\providecommand{\dg}{\operatorname{dg}}
\providecommand{\Nm}{\operatorname{Nm}}
\providecommand{\Ei}{\mathcal{E}_{\mathrm{int}}}
\providecommand{\Fint}{F_{\mathrm{int}}}
\providecommand{\defl}{\operatorname{def}}
\providecommand{\cL}{\mathcal{L}}
\providecommand{\pr}{\mathrm{pr}}
\providecommand{\Imp}{\mathrm{Imp}}
\providecommand{\Wt}{\mathrm{Wt}}
\providecommand{\Xr}{\mathsf X}
\providecommand{\St}{\mathrm{St}}
\providecommand{\PS}{\mathrm{PS}}
\providecommand{\Ncl}{N_{\mathrm{cl}}}
\providecommand{\Cst}{\mathrm{Cst}}
\providecommand{\Mk}{\mathrm{Mk}}
\providecommand{\Tay}{\mathrm{Tay}}
\providecommand{\stf}{\mathrm{st}}
\providecommand{\cN}{\mathcal N}
\providecommand{\TW}{\mathrm{TW}}
\providecommand{\cD}{\mathcal D}
\providecommand{\diag}{\mathrm{diag}}
\providecommand{\Amax}{A_{\max}}
\providecommand{\BdR}{B_{\mathrm{dR}}}
\providecommand{\Bcris}{B_{\mathrm{cris}}}
\providecommand{\Zf}{Z_{\mathrm f}}
\providecommand{\Fil}{\mathrm{Fil}}
\providecommand{\len}{\operatorname{length}}
\providecommand{\Lcris}{\Lambda_{\mathrm{cris}}}
\providecommand{\citeneeded}[1]{\textsuperscript{[#1]}}
\providecommand{\val}{\operatorname{val}}
\providecommand{\cyc}{\operatorname{cyc}}
\providecommand{\tr}{\operatorname{tr}}
\providecommand{\Art}{\operatorname{Art}}
\providecommand{\rec}{\operatorname{rec}}
\providecommand{\dg}{\operatorname{dg}}
\providecommand{\Nm}{\operatorname{Nm}}
\providecommand{\Ei}{\mathcal{E}_{\mathrm{int}}}
\providecommand{\Fint}{F_{\mathrm{int}}}
\providecommand{\defl}{\operatorname{def}}
\providecommand{\cL}{\mathcal{L}}
\providecommand{\pr}{\mathrm{pr}}
\providecommand{\Imp}{\mathrm{Imp}}
\providecommand{\Wt}{\mathrm{Wt}}
\providecommand{\Xr}{\mathsf X}
\providecommand{\St}{\mathrm{St}}
\providecommand{\PS}{\mathrm{PS}}
\providecommand{\Ncl}{N_{\mathrm{cl}}}
\providecommand{\Cst}{\mathrm{Cst}}
\providecommand{\Mk}{\mathrm{Mk}}
\providecommand{\Tay}{\mathrm{Tay}}
\providecommand{\stf}{\mathrm{st}}
\providecommand{\cN}{\mathcal N}
\providecommand{\TW}{\mathrm{TW}}
\providecommand{\cD}{\mathcal D}
\providecommand{\diag}{\mathrm{diag}}
\providecommand{\Hk}{\mathrm{Hk}}
\providecommand{\Car}{\mathrm{Car}}
\providecommand{\Dt}{\mathrm{Dt}}
\providecommand{\kp}{\mathrm{kp}}
\chapter{Theorem C III: integrality, congruences and simultaneous twists}\label{ch:8}

\providecommand{\Amax}{A_{\max}}
\providecommand{\BdR}{B_{\mathrm{dR}}}
\providecommand{\Bcris}{B_{\mathrm{cris}}}
\providecommand{\Zf}{Z_{\mathrm f}}
\providecommand{\Fil}{\mathrm{Fil}}
\providecommand{\len}{\operatorname{length}}
\providecommand{\Lcris}{\Lambda_{\mathrm{cris}}}
\providecommand{\citeneeded}[1]{\textsuperscript{[#1]}}

Chapters~6 and~7 reduced Theorem~\ref{ch3:thm-C} to three estimates for each of the $m$ comparison lifts (Lemma~\ref{ch3:lem-one-lift} and Proposition~\ref{ch7:reduction-prop}): an archimedean bound $\beta_a$ for the test vectors, a $p$-adic bound $\beta_p$ for the compressed Gram determinant at every testing pair, and a bound $h_\Gamma$ for the height of the ratios of comparison scalars, with $\beta_a+\beta_p\le3rB_0$ and $h_\Gamma\le k(7B_0-U)$. This chapter proves all three.

The $p$-adic bound is the heart of the matter. Its denominators are governed by Ribet congruences, whose local losses we control by integral crystalline periods (Sections~1--2), and by the elementary divisors of the translates carrying the test vectors (Section~3). The height bound reduces to critical Hecke values of rank-one theta lifts, bounded by Galois transport of Fock-lift norms and one twist serving Selmer groups and critical values at once (Section~4). Principal detection at depth two needs translates too costly at $p_0,p_1$; detecting in only $3m$ momentum-adapted directions repairs this and completes the proof (Sections~5--6).

We keep the notation of Chapters~2 and~7, with $v(p)=1$.

\section{Integral periods and local cup products}\label{ch8:sec-periods}

By Corollary~\ref{ch7:galcost} and Lemma~\ref{ch7:defect} the Ribet coefficient is bounded by Selmer lengths and local losses: if every cup product of a finite cocycle of the span $\Lambda_w$ of the $u_x(g)-1$ with an element of a submodule $N_w\subset\Zf(K_w,T_w^\dagger)$, $T_w^\dagger=\operatorname{Hom}_O(T_w,O(1))$, formed with any equivariant $C\colon\Lambda_w/q\to T_w/q$, vanishes in $H^2(K_w,\Z/q\Z(1))$, the loss at $w$ is at most the colength of $N_w$. We produce such $N_w$ at the level primes (Corollary~\ref{ch8:cor-level}) and elsewhere, as the denominator valuation is small or large (Theorems~\ref{ch8:thm-small}, \ref{ch8:thm-large}). There the local components are tame with zero monodromy at the coefficient prime, so their Langlands parameters give one monic polynomial over $\Z_p$ of degree at most $(r+t)r$ killing inertia on potentially crystalline periods: the input~(P) of Theorem~\ref{ch8:thm-level}.

Here $\Zf(K,L)$ is the module of continuous integral cocycles of $L$ that become coboundaries over $\Bcris$. An integer $k$ is a \emph{jump} if $\Fil^k\ne\Fil^{k+1}$ on $D_{\rm dR}$, so $\Q_p(1)$ has jump $-1$; for $O$-lattices the jumps at a coefficient index $i$ are those of the $e_i$-part, $e_i$ the Teichm\"uller projector of a root of unity of order $|k^\times|$ in $O$.

\subsection{Period rings and the Kummer chart}
Let $A=W(\cO_{\C_p^\flat})$ with Frobenius $\phi$ and Fontaine's map $\theta$, $\varepsilon$ a compatible system of $p$-power roots of unity, $\tau=[\varepsilon^{1/p}]-1$, $\xi=\sum_{i<p}[\varepsilon^{1/p}]^i$, $\mu=\xi\tau=\phi(\tau)$. Let $\Amax$ be the $p$-adic completion of $A[\xi/p]$, $B^+=\Amax[1/p]$, $B_{\max}=B^+[1/\mu]$, and give $\BdR^+$ the valuation $\ordz$ with $\ordz(\xi)=1$. For a finite $K/\Q_p$ with residue field $k$, ramification index $e$ and uniformiser $\pi$ with compatible $p$-power roots $\pi_a$, let $z\in A$ be their Teichm\"uller lift, $S=W(k)[[z]]$, and let $E=E(z)=H(z)$ for the Eisenstein polynomial $H$ of $\pi$ (in the unramified case $\pi=-p$, $E=z+p$); within this section $E$ never denotes the CM field. Put $E_a=\phi^a(E)$, $\theta_a=\theta\phi^{-a}$, and let $S_B$ be the closure of $S[E/p]$ in $\Amax$ with $p$ inverted.

We use the following facts, all due to B.~Liu [\emph{Integral $p$-adic Hodge theory and cup products for crystalline lattices}, manuscript, arXiv:2611.38136v2, 2026, Appendices~A and~B]\cite{Liu26}, building on Fontaine~\cite{Fon94}. $E$ generates $\ker\theta$, and $\theta_a$ is onto with kernel $E_aA$ and $\theta_a(z)=\pi_a$. The ring $B^+$ is Fontaine's $B^+_{\max}$. Decisively, $a\in A$ satisfies $\theta\phi^j(a)=0$ for all $j\ge1$ if and only if $a\in\tau A$. There are $S$-linear continuous coordinate maps $F_i\colon A\to S$, with a retraction $F_0$, $F_0(1)=1$; they extend $S_B$-linearly to $B^+$ and do not lower de Rham orders at any Frobenius level.

Let $T$ be a crystalline $\Z_p$-lattice of rank $d$ with jumps in $[-b,b]$, $M$ the matrix of a $K_0$-basis of $(B_{\max}\otimes T)^{G_K}$, $C_i=M^{-1}\phi^i(M)\in\GL_d(K_0)$, $U=(E\tau)^bM$, and $\Lcris=\{cM^{-1}:c\in K_0^{1\times d}\}$, the equivariant maps $T\to B_{\max}$. The module $\{x\in A^d:Uy=E^{2b}x,\ y\in S_B^d\}$ is $S$-free of rank $d$; its basis matrix $Q$ has $\det Q\notin pA$, and there are $Q',Y,Z$ with $QQ'=\tau^{2b}$, $UZ=E^{2b}Q$, $YZ=E^{2b}$, together with $B\in\Mat_d(S)$, $\det B\ne0$, with $\phi(Q)=(\xi/E)^bQB$.

\emph{Normalisation.} The opposite sign convention for jumps turns $[-a,b]$ into $[-b,a]$; our windows are symmetric, so the cited statements transfer verbatim, with $v_p(p)=1$, $v^\flat(x)=v_p(x^\sharp)$.

\begin{definition}\label{ch8:def-lattices}
Put $n=\tau^{-b}Q$, $M_T=nA^d$, $N_T=nS^d$, and let the subscript loc denote inverting all $E_a$. The \emph{retraction} is $R_T(D^{-1}nr)=D^{-1}nF_0(r)$ for $D$ a product of the $E_a$. For $x\in M_{T,\rm loc}$, $a\ge0$ and $\lambda\in\Lcris$ the \emph{value at level $a$} is $\lambda(\phi^{-a}x)\in\BdR$; its \emph{order} is its $\ordz$, and it has \emph{depth} at least $\nu$ if it is congruent to an element of $K$ modulo $\Fil^\nu$. A form has \emph{type at most $w$} if $\lambda(T)\subset\Fil^{-w}\BdR$.
\end{definition}

\begin{proposition}[Integral period lattices]\label{ch8:prop-lattice}
\begin{enumerate}
\item $E_a^b\lambda(\phi^a(n)c)=(\lambda\phi^a(M))\phi^a(Z)c$ for $a\ge0$, $\lambda\in\Lcris$, $c\in B_{\max}^d$, and $\lambda\phi^a(M)\in K_0^{1\times d}$.
\item $\tau^bA^d\subset M_T\subset\tau^{-b}A^d$, and $E^b\phi(n)=nB$.
\item $M_T$ is the set of $x\in A[1/\tau]^d$ with $\lambda(\phi^ax)\in\BdR^+$ for all $a\ge1$ and $\lambda\in\Lcris$. Thus $M_T$ depends only on $T$ and the chart.
\end{enumerate}
\end{proposition}

\begin{proof}[Sketch]
As $U=(E\tau)^bM$, $UZ=E^{2b}Q$ reads $MZ=E^bn$; applying $\phi^a$ gives (a), with $\lambda\phi^a(M)=cC_a$. Part (b) follows from $nQ'=\tau^bI$ and from $\phi(\tau)=\xi\tau$. In (c), $nc$ with $c\in A^d$ passes the tests by (a), since $\theta(\phi^a\xi)=p\ne0$ makes $E_a$ a unit of $\BdR^+$ for $a\ge1$. Conversely write $x=nc$ with $c=\tau^{-m}c'$, $c'\in A^d$, $m$ minimal. If $m\ge1$, the tests, (a) and $\phi^a(Y)\phi^a(Z)=E_a^{2b}$ show that $\theta\phi^a(c')=0$ for all $a\ge1$, because $\theta\phi^a(\tau)=0$; hence $c'\in\tau A^d$, contradicting minimality.
\end{proof}

Further (Liu, App.~B): points of $M_T$ have order at least $-w$ at every level on forms of type at most $w$; $R_T$ maps $M_T$ onto $N_T$, fixes $N_{T,\rm loc}$, preserves orders and depths and commutes with equivariant maps; $g\cdot x-x\in z\tau M_T$ for $x\in N_T$, with $\theta_a(z\tau)\ne0$. After transport by $\phi^l$, levels $a<l$ have order $\ge0$ and depth $\ge1$, and level $a\ge l$ reproduces level $a-l$. A depth step at an integer $n$ raises the level-zero depth on forms of type $-n$ from $n$ to $n+1$, keeping other bounds, at the cost $p^{v_p(n)+D_E}$ on the constant projection, where $D_E=0$ if $e=1$ and $D_E=1+v_p(e)$ otherwise.

\subsection{The four-term criterion}

\begin{theorem}[Four-term criterion]\label{ch8:thm-four-term}
Let $R=\Z/p^m$, $F$ an algebraically closed complete rank-one valued field of characteristic $p$, with ring $\cO_F$ and residue field $k_F$, on which a profinite group $H$ acts continuously by isometries. Let $U$ be free of rank one over $R$ with continuous $H$-action, $W=W_m(F)\otimes_RU$ with Witt Frobenius $\phi$ on the scalars, and $I$ the image of $\ker(W_m(\cO_F)\to W_m(k_F))\otimes U$. Let $c_i\colon H\to Y_i$ be continuous cocycles in finite free discrete $R[H]$-modules $Y_i$, $B\colon Y_1\times Y_2\to U$ equivariant bilinear, extended to $W_i=W_m(F)\otimes Y_i$, and $L_i(a,g)=ga-a+c_i(g)$. Suppose $a_i,u_i\in W_i$ are such that for all $g$ the four terms
\[
B(L_1(u_1,g),g(\phi a_2-u_2)),\ \ B(\phi a_1-u_1,L_2(\phi a_2,g)),\ \ B(u_1-a_1,L_2(u_2,g)),\ \ B(L_1(a_1,g),g(u_2-a_2))
\]
lie in $I$, and $B(L_1(a_1,g),gL_2(a_2,h))\in I$ for all $g,h$. Then the $2$-cocycle $(g,h)\mapsto B(c_1(g),gc_2(h))$ is a coboundary in $U$.
\end{theorem}

\begin{proof}
Solving $X^p-X=b'$ successively in the Witt coordinates, and adjusting the root by an element of $\mathbb F_p$ when $b'$ has positive valuation, shows that $\phi-1$ is onto $W$ with kernel $U$ and bijective on $I$. Hence each $w$ with $(\phi-1)w\in I$ is congruent modulo $I$ to a unique $r(w)\in U$, and $r$ is additive, equivariant and continuous.

Choose $y\in W$ with $(\phi-1)y=B(u_1,\phi a_2-u_2)+B(a_1,u_2-a_2)$ and put
\[
f(g)=B(c_1(g),ga_2)-B(a_1,L_2(a_2,g))+(g-1)y .
\]
As $\phi$ commutes with $g$ and fixes the constants $c_i(g)$,
\[
(\phi-1)f(g)=B(c_1(g),g(\phi a_2-a_2))-B(\phi a_1,L_2(\phi a_2,g))+B(a_1,L_2(a_2,g))+(g-1)(\phi-1)y .
\]
Expanding $L_1$ in the first and fourth terms and using
$L_2(\phi a_2,g)-L_2(u_2,g)=g(\phi a_2-u_2)-(\phi a_2-u_2)$ and $L_2(u_2,g)-g(u_2-a_2)=L_2(a_2,g)-(u_2-a_2)$, one finds that this equals the first term minus the second and third plus the fourth. So $(\phi-1)f(g)\in I$, and $\gamma=r\circ f$ is a continuous $U$-valued cochain. The identities $c_i(gh)=c_i(g)+gc_i(h)$, $L_i(a,gh)=L_i(a,g)+gL_i(a,h)$ give $(df)(g,h)=B(c_1(g),g(a_2-ha_2))+B(a_1-ga_1,gL_2(a_2,h))$, and substituting $a_1-ga_1=c_1(g)-L_1(a_1,g)$, $L_2(a_2,h)=ha_2-a_2+c_2(h)$,
\[
(df)(g,h)=B(c_1(g),gc_2(h))-B(L_1(a_1,g),gL_2(a_2,h)).
\]
The second term lies in $I$ and the first in $U$. Applying $r$ gives $d\gamma=B(c_1(g),gc_2(h))$.
\end{proof}

In applications $c_i=p^{e_i}(z_i\bmod p^m)$ when the period points have constant projections $p^{e_i}$, and $B$ is $p^{e_3}$ times the pairing on a third period; then $p^{e_1+e_2+e_3}$ kills the cup product.

\subsection{Uniform annihilation}
Let $E=p+z^eu$, $u\in S^\times$, and let $O$ contain all embeddings of $K$. At each index $i\in k^\times$ (Frobenius $i\mapsto i^p$) fix a marking \emph{thick} or \emph{thin}, a sign $\epsilon_i$, and a start $\beta_i$ equal to $\mathsf B$ at thick and $\mathsf G$ at thin indices, $0<\mathsf G\le\mathsf B$; let $V\ge0$ and let $\rho$ be a low radius. Assume the jumps of $Y$ at $i$ lie in $[-\rho,\rho]\cup(-\epsilon_i)[\beta_i,\beta_i+V]$ and those of $D$ in $[-\rho,\rho]\cup\epsilon_i[\beta_i,\beta_i+V]$.

\begin{theorem}[Uniform cup annihilation]\label{ch8:thm-uniform}
Suppose one of the following holds.
\begin{enumerate}
\item \emph{Sparse scheme.} $\rho=\eta_0\ge \mathsf G+V$; no Frobenius cycle has three thick positions at two consecutive gaps both at most $J$; either $e=1$, $p\ge7$ and $10p^J\eta_0\le \mathsf B$, or the thick signs are constant on each cycle and $8e\le p^{J+1}$; and with $b_0=\mathsf B+5\eta_0$, $2eb_0\le p^{J+1}D_0$ and $20(J+1+D_E)\eta_0+\lfloor\log_p2b_0\rfloor\le X_0$. Put $\kappa=12((J+1)X_0+D_0)+1$.
\item \emph{Two-start scheme.} $e=1$, $p\ge7$, $\rho=\eta$, $\mathsf B<K_*p^2$, $2\mathsf G<K_*p$ and $W=V+4\eta\le K_*$. Put $b_0=\mathsf B+W$, $X_0=3K_*+\lfloor\log_p2b_0\rfloor$, $\kappa=12(2X_0+4K_*)+1$.
\end{enumerate}
Then for every $m\ge1$, equivariant pairing $(Y/p^m)\times(D/p^m)\to(O/p^m)(1)$, $\Z_p$-linear $\lambda\colon O\to\Z_p$, $z_1\in\Zf(K,Y)$ and $z_2\in\Zf(K,D)$, the cup product is killed by $p^{51\kappa}$ in $H^2(K,\Z/p^m(1))$. Moreover $51\kappa\le10^3((J+1)X_0+D_0)$, resp.\ $\le10^4(K_*+\lfloor\log_p2b_0\rfloor)$.
\end{theorem}

\begin{proof}[Sketch]
Form the extensions $X_1=Y\oplus O$, $X_2=D\oplus O$ of $z_1,z_2$, and $X_3=\mathcal J\oplus O$, $\mathcal J=\operatorname{Hom}_O(Y\otimes D,O(1))$, of $(g\psi-\psi)/p^m$ for a lift $\psi$ of the pairing; the form $((j,c),y,d)\mapsto p^mj(y\otimes d)+c\psi(y\otimes d)$ is integral, equivariant and reduces to $c\psi$. Forms on a kernel extend without raising type, and the jumps of $\mathcal J$ at $i$ are $-u-v-1$, so all three sides have jumps at most $\beta_i+W_0$, $W_0\ge V+4\rho$; the $e_i$ split everything into components permuted by Frobenius. Call a position a \emph{cut} if its next $J$ successors are thin (sparse) or its shift is below its start (two-start); consecutive cuts are at distance at most $2J+1$, resp.\ two. At every cut $p^\kappa E^{s}$ kills the constant-lift cokernel, by monomial descent through the multiplier ideals; the total cost of the depth steps, over two intervals of integers of size at most $2b_0$, is at most $30X_0$ (Liu, App.~D, step bound before `Termination at a plain cut'). This yields points over $p^{25\kappa}e_j(1\otimes1)$ on the moving sides, glued around each cycle, a point over $p^\kappa e_j(1\otimes1)$ on the third side, and a stopping point at the pivot of a segment with mixed thick signs. Order inequalities for the three successive changes put the four terms of Theorem~\ref{ch8:thm-four-term} into the small Witt subgroup, giving the exponent $25\kappa+25\kappa+\kappa$.
\end{proof}

\subsection{The three local loss bounds}

\begin{theorem}[Tame cup exponent at a level prime]\label{ch8:thm-level}
Let $N=(r+t)r$, $k_0=r^2(N+1)^2$, $\beta,\eta\ge1$, $V\ge0$, and let $p>r$ and $p>\beta+6(\eta+V)+k_0+2$. Put $e=\operatorname{lcm}_{a\le r}(p^a-1)$, $K_0$ unramified of degree $r!$, $K'=K_0(\pi)$ with $\pi^e=p$. Let $Y,D$ be $O$-lattices for $G_{\Q_p}$, crystalline over $K'$, with jumps in $[-\eta,\eta]\cup(-\epsilon)[\beta,\beta+V]$ and $[-\eta,\eta]\cup\epsilon[\beta,\beta+V]$ respectively, and assume \textup{(P)}: every inertia element acts on $D_{\rm cris,K'}$ of each by an operator killed by a monic polynomial in $\Z_p[X]$ of degree at most $N$. Then all cup products as in Theorem~\textup{\ref{ch8:thm-uniform}}, over $\Q_p$, are killed by $p^c$, $c=3k_0+150(\eta+V+1)$.
\end{theorem}

\begin{proof}[Sketch]
Choose $s$ in inertia with $s(z)=\zeta z$, $\zeta$ of order $e$, so $s(E)=E$ for $E=z^e-p$, and form $X_1,X_2,X_3$, with jumps below $p$. On their periods $s$ is killed by $(X-1)q_s$, with $q_3$ the characteristic polynomial of $X\otimes X'$ on $\Z_p[X]/(q_1')\otimes\Z_p[X']/(q_2')$. Such a polynomial becomes divisible by $z$ on the chart lattice, and as $v_p(j)+1\le r^2$ for $j<e$, $p^{k_0}$ kills the constant-lift cokernel; retracting by $R_T$ gives base points over $p^{k_0}(1\otimes1)$. On each moving side apply depth steps at the at most $4\eta+V$ integers $n$ with $-u\le n<\eta-u$ for a jump $u$, each costing at most $p$ since $|n|<p$ and $D_E\le1$. Transport by $\phi$ and apply Theorem~\ref{ch8:thm-four-term}: the exponent is $3k_0+8\eta+2V\le c$. Descent to $G_{\Q_p}$ is free as $[K':\Q_p]=e\cdot r!$ is prime to $p$.
\end{proof}

\begin{corollary}[Loss at a level prime]\label{ch8:cor-level}
In Theorem~\textup{\ref{ch8:thm-level}}, \textup{(P)} holds if each inertia element has at most $r+t$ allowed eigenvalues (or inverses), each of order dividing some $p^a-1$, $a\le r$. Then $p^c\Zf(\Q_p,D)$ has colength at most $2e(O)nc$, $n=\operatorname{rank}D$. For $t=5r$, $h=r^8$, $\eta=h^2+1$, $V=4t$, $1\le\beta\le b+\eta$, $p\in\{p_0,p_1\}$ and large $x$, the hypotheses hold and $2e(O)nc\le10^6e(O)n(m/k)b/t$.
\end{corollary}

\begin{proof}[Sketch]
Inertia acts on $D_{\rm cris,K'}$ through a cyclic group of order $e$, hence semisimply, and the minimal polynomials of the allowed eigenvalues multiply to degree at most $(r+t)r$. By the dimension formula of Bloch and Kato~\cite{BK90}, $\Zf(\Q_p,D)$ has rank at most $2n$. As $c$ is polynomial in $r$, $p\ge b^{10}$ and $b>\exp(x^\epsilon)$, the rest follows.
\end{proof}

Away from the level primes put $Q_*=kt$, $h=r^8$, $G=xb/x_1$, $\eta=h^2+1$, $V=4t$,
\[
N_b=(2b)!\prod_{b-30h^3<j\le b+30h^3,\ j>0}j^{h^3},\qquad\lambda_p=v_p(N_b).
\]

\begin{theorem}[Large denominator valuation]\label{ch8:thm-large}
Let $\lambda_p\ge h^3$, $K$ the completion of the CM field at a place above $p$, and $K_p=\lfloor2\lambda_p/Q_*\rfloor$. For an embedding $\sigma$ of $K$, inducing the infinite place $\tau_\sigma$ and the sign $\epsilon_\sigma$ on $\Q(\sqrt{-d})$, put $B_\sigma=b+\delta$ if $\tau_\sigma$ lies in the sparse set $T_b$ of Corollary~\textup{\ref{ch3:cor-sparse-scales}} and $B_\sigma=G+\delta$ otherwise, with one $0\le\delta\le\eta$. Let $Y,D$ be crystalline over $K$ with jumps at $\sigma$ in $[-\eta,\eta]\cup(\mp\epsilon_\sigma)[B_\sigma,B_\sigma+V]$ (upper sign for $Y$). For $x$ large every cup product is killed by $p^{10^4K_pm}$, and $p^{10^4K_pm}\Zf(K,D)$ has colength at most $4\cdot10^4e(O)[K:\Q_p]nm\lambda_p/(kt)$.
\end{theorem}

\begin{proof}[Sketch]
The generator $H(z)/c(z)$, $H=X^e+pc$, has the form $p+z^eu$. Primes dividing $q_1$ split in $\Q(\sqrt{-d})$, and at $p=d$ opposite thick signs would put $-1$ in $\langle d\rangle$ modulo $q_0$; so thick signs are constant above ramified primes. If $p\le Q_*$, take the sparse scheme with $J=\lfloor\log_ph^3\rfloor$: three thick indices at gaps at most $J$ would give ratios $\pm p^i,\pm p^{i'}$ with $0<i<i'\le2J<l_0$, contrary to sparsity, and $\eta_0=2G$, $D_0=2K_p$, $X_0=K_p$ work since $K_p>2(b+\delta)/h^2$. If $p>Q_*$, then $p\le2b$, $p\lambda_p>b$ and $K_p\ge\lambda_p/Q_*$, and the two-start scheme applies with $K_*=K_p$. Either way $51\kappa\le10^4K_pm$. The rank of $\Zf(K,D)$ is at most $(1+[K:\Q_p])n$.
\end{proof}

\begin{theorem}[Small denominator valuation]\label{ch8:thm-small}
Let $h\ge30$, $\eta+V\le h^3$, $G\ge99h^3$, $b\ge99G(h^3+1)$, $99(V+1)k\le h$, and $\lambda=v_p(N_b)<h^3$. Fix the global scale $m$. Let $K/\Q_p$ be unramified of degree $f$, $O$ contain all embeddings of $K$, and $D,Y$ be finite free crystalline $O$-lattices. At each $\sigma$ put $B_\sigma\in\{G+\delta,b+\delta\}$, $0\le\delta\le\eta$. Let $D$ have rank $n$ and jumps in $[-\eta,\eta]\cup\epsilon_\sigma[B_\sigma,B_\sigma+V]$, at most $\lfloor nm/k\rfloor$ in $[-\eta,\eta]$. Give $Y$ the opposite windows, with all negative jumps on both sides at most $-h/2$. Let $N$ consist of $z\in\Zf(K,D)$ with $\lambda_*(y\cup_B z)=0$ in $H^2(K,\Z/p^\nu(1))$ for every $\nu\ge1$, such $Y$, $y\in\Zf(K,Y)$, equivariant $O/p^\nu$-bilinear $B\colon Y/p^\nu\times D/p^\nu\to(O/p^\nu)(1)$ and $\Z_p$-linear $\lambda\colon O\to\Z_p$. Then $N=\Zf(K,D)$ if $\lambda<\lfloor h/5\rfloor$; otherwise $\len_O(\Zf(K,D)/N)\le66e(O)fn(m/k)\lambda$.
\end{theorem}

\begin{proof}[Sketch]
Put $A=2(\lambda+1)$, $R=6(A+\eta+V)$. Counting multiples of $p$ in $(2b)!$ gives $p>2b/h^3\ge198G$, so $B_\sigma+V+\eta\le(p-3)A$, $R<B_\sigma$, and no nonzero multiple of $p$ lies within $R$ of $0,\pm B_\sigma$ (near $b+\delta$ it would add $h^3$ to $\lambda$). If neither side has a jump in $[-A,-1]$ the loss is zero; this is the case when $\lambda<\lfloor h/5\rfloor$, since then $A<h/2$. Otherwise three restrictions on the constants (removing poles, raising depth at level zero and at the preceding index) cost $(8A+1)\mu_i+3(V+1)\rho_i$ at an index with $\mu_i$ low jumps among $\rho_i$, giving colength at most $11e(O)f(\lfloor nm/k\rfloor(A+1)+n(V+1))$. Since $\lambda\ge h/6$ we have $A+1\le5\lambda$ and $V+1\le\lambda/k$, whence the bound.
\end{proof}

\section{Level types, Ribet congruences and the denominator bound}\label{ch8:sec-ribet}
\providecommand{\val}{\operatorname{val}}
\providecommand{\cyc}{\operatorname{cyc}}
\providecommand{\tr}{\operatorname{tr}}
\providecommand{\Art}{\operatorname{Art}}
\providecommand{\rec}{\operatorname{rec}}
\providecommand{\dg}{\operatorname{dg}}
\providecommand{\Nm}{\operatorname{Nm}}
\providecommand{\Ei}{\mathcal{E}_{\mathrm{int}}}
\providecommand{\Fint}{F_{\mathrm{int}}}
\providecommand{\defl}{\operatorname{def}}
\providecommand{\cL}{\mathcal{L}}

The $p$-adic bound needs the denominators of the projection onto the range $L$ of a lift; Chapter~7 obtains them from a Ribet element (Proposition~\ref{ch7:ribet}) costed by Corollary~\ref{ch7:galcost}. We identify the level types, assemble the ties into one Hecke function, bound the Ribet coefficients uniformly in the prime, and deduce the bound for $L$, which need not be defined over $\Qb$. We write $\cL=\log b$ and $v_\ell$ for the $\ell$-adic valuation on $\Q$.

\subsection{The type lemma}
Here $K/\Q_p$ is finite, with ring $\cO_K$, uniformiser $\varpi$, residue field $\kappa$ of order $q$, and $h,t\ge1$ are arbitrary, $n=h+t$. Put $K_a=\GL_a(\cO_K)$, $K_a(1)=1+\varpi\Mat_a(\cO_K)$; write $\circ$ for Harish-Chandra induction and $1_a$ for the trivial representation of $\GL_a(\kappa)$. Let $J^0\subset\GL_n(\cO_K)$ be the matrices reducing to block upper triangular ones of type $(h,t)$ with upper-left block $1_h$. On $X^{J^0}$ the group $\GL_h(\kappa)$ acts through $\diag(D,1_t)$; $X[\rho_1]$ is the $\rho_1$-isotypic part. A supercuspidal $\sigma$ of $\GL_a(K)$ has \emph{level zero} if $\sigma^{K_a(1)}\ne0$; $Q(\Delta_1,\dots)$ is Zelevinsky's classification by intervals and $\rec_K$ the local Langlands correspondence \cite{HT01}, with $\Art_K$ sending uniformisers to geometric Frobenius.

\begin{theorem}[Type lemma]\label{ch8:thm-type}
Let $U_s$ $(s\le u)$ be pairwise non-isomorphic cuspidal irreducible representations of $\GL_{a_s}(\kappa)$, $\sum a_s=h$, none the trivial character of $\GL_1(\kappa)$, and $\rho_1=U_1\circ\dots\circ U_u$. Then $\rho_1$ is irreducible and independent of the order of the factors. Let $X$ be irreducible smooth with $X[\rho_1]\ne0$.
\begin{enumerate}
\item $X\cong Q(\{\Pi_1\},\dots,\{\Pi_u\},\{\nu_1\},\dots,\{\nu_t\})$ with level-zero supercuspidals $\Pi_s$, $\Pi_s^{K_{a_s}(1)}\cong U_s$, and unramified characters $\nu_j$; all intervals have length one.
\item $\rec_K(X)=(r_1\oplus\dots\oplus r_u\oplus\bigoplus_j\nu_j\circ\Art_K^{-1},0)$, with $r_s$ irreducible of dimension $a_s$, on which each $\gamma\in I_K$ acts diagonalisably with eigenvalues $\zeta$, $\zeta^{q^{a_s}-1}=1$; the $\nu_j\circ\Art_K^{-1}$ are trivial on $I_K$.
\item The restriction to $I_K$ of the Weil-group part of $\rec_K(X)$ depends only on the $U_s$.
\end{enumerate}
\end{theorem}

\begin{proof}
\emph{Finite groups.} By Zelevinsky \cite[Thm.~2.2, \S9]{Zel81} the representation ring of all $\GL_a(\kappa)$ is the tensor product over cuspidal classes $U$ of the subrings spanned by constituents of the $U^{\circ k}$, pure tensors of irreducibles corresponding to irreducibles. As the $U_s$ are distinct, $[\rho_1]=\prod_s[U_s]$ is a pure tensor: $\rho_1$ is irreducible, independent of order, with cuspidal support $\{U_s\}$. As $1_1\notin\{U_s\}$, $\rho_1\circ\beta$ is irreducible for each constituent $\beta$ of $1_1^{\circ t}$, and determines $\beta$.

\emph{Jacquet vector.} Such $\rho_1$ fixes no vector of a mirabolic-type unipotent group, so the $U$-operators of $\diag(\varpi1_h,1_t)^{\pm1}$ satisfy $U^\dagger U=q^{ht}$ on $X[\rho_1]$, and $X[\rho_1]$ injects into the Jacquet module of type $(h,t)$, with $K_h\times K_t$ acting through $\rho_1\otimes1$. By Frobenius reciprocity $X[\rho_1]\ne0$ if and only if $\operatorname{Hom}(\rho_1\circ1_t,X^{K_n(1)})\ne0$.

\emph{Level zero.} A level-zero supercuspidal is $\operatorname{c-Ind}_{K^\times K_a}\Lambda$, $\Lambda$ inflated from a cuspidal $\tilde\sigma$ \cite{BK93}. If $f$ is $K_a(1)$-fixed and $g=k_1dk_2\notin K^\times K_a$, $d=\diag(\varpi^{\lambda_i})$ with $\lambda_c>\lambda_{c+1}$, then $d^{-1}\left(\begin{smallmatrix}1&0\\B&1\end{smallmatrix}\right)d\in K_a(1)$, so $f(g)$ is fixed by a conjugate of a proper unipotent radical and vanishes. Thus $\sigma^{K_a(1)}\cong\tilde\sigma$, and level-zero supercuspidals with isomorphic invariants differ by an unramified twist.

\emph{Support.} An irreducible subquotient $S_1\otimes S_2$ of the Levi span of a Jacquet vector has $S_2^{K_t}\ne0$ and $S_1^{K_h(1)}\supset\rho_1$. By the Iwasawa decomposition $(\sigma_1\times\dots\times\sigma_v)^{K_h(1)}\cong\sigma_1^{K(1)}\circ\dots\circ\sigma_v^{K(1)}$, so the support of $S_1$ consists of level-zero $\sigma_s$ with $\sigma_s^{K(1)}\cong U_s$; Zelevinsky's comultiplication \cite{Zel80} gives the support $(\Pi_1,\dots,\Pi_u,\nu_1,\dots,\nu_t)$ of $X$.

\emph{Intervals.} Only $\Pi_s$ in the support has invariants $\cong U_s$, and $\Pi_s(i)\not\cong\Pi_s$ for $i\ne0$; so $\{\Pi_s\}$ is an interval linked to no other, and $X$ is a quotient of $\Pi=\Pi_1\times\dots\times\Pi_u\times\Pi^1$, $\Pi^1$ a product of $Q(\Delta)$ over intervals of unramified characters. Now $\Pi^{K_n(1)}\cong\rho_1\circ\bigoplus\beta_i$ with constituents $\beta_i$ of $1_1^{\circ t}$, and $\Pi[\rho_1]\ne0$ gives $\rho_1\circ1_t\hookrightarrow\bigoplus\rho_1\circ\beta_i$, so some $\beta_i\cong1_t$: $\Pi^1$ is spherical, each $Q(\Delta)$ is spherical, and all intervals have length one.

\emph{Parameter.} The monodromy vanishes \cite{Wed08}; $r_s=\rec_K(\Pi_s)$ is trivial on wild inertia since depth is preserved \cite{ABPS16}. So $r_s(I_K)$ is finite abelian of order prime to $p$ and $r_s=\bigoplus V_\chi$. As $\Phi i\Phi^{-1}\equiv i^q$ for an arithmetic Frobenius $\Phi$, $r_s(\Phi)^{-1}V_\chi=V_{\chi^q}$, and irreducibility gives $r_s=\bigoplus_{i<d}V_{\chi_0^{q^i}}$ with $d\mid a_s$, whence $\zeta^{q^d}=\zeta$. Local class field theory kills $\nu_j\circ\Art_K^{-1}$ on $I_K$, and (3) follows from twist compatibility of $\rec_K$.
\end{proof}

\begin{corollary}[Inertia at a level place]\label{ch8:cor-level-inertia}
Let $\sigma$ be automorphic on the definite unitary group in $h+t$ variables and $w$ a split place not above $\ell$ at which the principal congruence invariants of $\sigma$ contain $\rho_1\circ1_t$. Every inertia element $\gamma$ at $w$ acts on $r_\sigma$ diagonalisably, with eigenvalue $1$ at least $t$ times and $h$ further roots of unity $\zeta$, $\zeta^{q^a-1}=1$, $a\le h$, none equal to $1$ if $\gamma$ generates tame inertia. If $t>h$ and $\det(T-\kappa(\gamma)^{-1}u(\gamma))=\det(T-B_\gamma)(T-1)^t$ for a lattice $u$ of $r_\sigma$, then $\kappa(\gamma)=1$ and $B_\gamma$ carries the $h$ further eigenvalues.
\end{corollary}

\begin{proof}
Local--global compatibility \cite{HT01} reduces the first claim to Theorem~\ref{ch8:thm-type}. A tame generator with eigenvalue $1$ on $r_s$ forces $d=1$, so $I_K$ acts trivially on the irreducible $r_s$, $a_s=1$ and $U_s$ is trivial, which is excluded. If $\kappa(\gamma)\ne1$, the eigenvalues of $u(\gamma)$ contain $1$ at most $h<t$ times.
\end{proof}

\subsection{Admissible sources}

\begin{proposition}[Admissible sources]\label{ch8:prop-admissible}
For $i$ in a finite set let $\rho_i=\chi_iu_i$, with $u_i$ a lattice of an automorphic $\sigma_i$ in $r$ variables, unramified outside $\ell$ and $S'=W_{\rm ch}\cup\overline{W_{\rm ch}}$ (split level places). Assume: (i) a lift $x_i$ in $r+t$ variables with $\det(T-\kappa_i^{-1}u_{x_i}(g))=\det(T-\psi_i\rho_i(g))\prod_{e<t}(T-\cyc(g)^{-e})$, $\psi_i$ anticyclotomic and trivial on inertia at $S'$; (ii) $\rho_i$ de Rham above $\ell$; (iii) at $w_i\in W_{\rm ch}$, $\sigma_i$ is depth-zero supercuspidal with tame eigenvalue $\tau_i$ of order $q_{w_i}^r-1$, $q_{w_i}\equiv1\pmod9$, and $\chi_i(s_{w_i})^{Q_i}=1$ with $Q_i^2\mid q_{w_i}-1$, $Q_i$ divisible by two primes; (iv) at $w\in W_{\rm ch}\setminus\{w_i\}$, $x_i$ contains $\rho_1\circ1_t$ with $h=r$; (v) $T_0$ and a tame generator $g_0$ at some $w_g\in W_{\rm ch}$ as in Section~\ref{ch7:twist}. Then $\tr\rho_i(g^c)=\cyc(g)^{1-t}\tr\rho_i(g^{-1})$, $\kappa_i\kappa_i^c=\cyc^{-r}$, and the $\rho_i$ are admissible for the twisting theorem of Section~\ref{ch7:twist}, with scalar element $s_{w_i}^{N_i}$, $N_i=(q_{w_i}^r-1)/(q_{w_i}-1)$, and
\[
 \beta_i=r\,v_\ell(q_{w_i}^{rt}-1)+2\sum_{w\in W_{\rm ch}\setminus\{w_i\}}v_\ell\det(\rho_i(s_w)-1)+2v_\ell\det(\rho_i(g_0)-1),
\]
all eigenvalues in these determinants being roots of unity $\ne1$ of order dividing some $q_w^a-1$, $a\le r$.
\end{proposition}

\begin{proof}[Sketch]
The ratios of the $\tau_i^{q^a}$ have orders divisible by $y^2+y+1\equiv3\pmod9$, $y=q_{w_i}^{r/3}$, so stay distinct modulo every $\ell$ and $\rho_i(G)$ spans $\Mat_r(\cO)$. Comparing the self-duality of $u_{x_i}$ with the self-dual string gives exponent $t$ and $\kappa_i\kappa_i^c=\cyc^{-r}$; Newton's identities equate the valuations at $w$ and $\bar w$. Corollary~\ref{ch8:cor-level-inertia} treats $w\ne w_i$. The decisive step: $s_{w_i}^{N_i}$ acts on $u_i$ by $\tau_i^{N_i}$, of order $q-1$, hence on $\rho_i$ by a scalar $\zeta_i$ whatever $\chi_i$ is, and $\zeta_i^2$ has order divisible by both primes of $Q_i$; so $\zeta_i^2-1$ is a unit at every $\ell$, the local terms at $w_i,\bar w_i$ vanish, and the other places and $g_0$ give the determinants.
\end{proof}

Theorem~\ref{ch8:thm-budget} uses this $\beta_i$, including the reserved-pair contribution $d_i=2v_\ell\det(\rho_i(g_0)-1)$ even when $q_{w_g}=q_{w_i}$.

\subsection{Ties and the top coefficient}
Fix $\cO$, $\iota\colon\Qb_\ell\to\C$, $\cO_C=\iota(\cO)$, a main rank $n$, a string length $t'$, $d=n+t'$, and a finite set $\Sigma$ of systems in $d$ variables at an auxiliary level with normalised matrices $u'_x$: $\diag(\psi_{\rm tw}\rho_{i(x)},1,\dots,\cyc^{1-t'})$ on the selected lifts $\mathcal X$, $\kappa_2^{-1}u_x$ otherwise, $\kappa_2\kappa_2^c=\cyc^{-n}$. Write $x\approx x'$ if all $u'_x(g),u'_{x'}(g)$ have equal characteristic polynomials, and $\mathcal X_{\rm sat}$ for the union of classes meeting $\mathcal X$. Tie places $w_j$ $(j\in J,\ n_J=\#J)$ are split, outside the ramification, with $\ell^\nu\mid q_j-1$, tame generators $\tau_j$, geometric Frobenius elements $\phi_j$, and conjugate-inverse elements at $(j,-)$.

Let $F=\bigoplus_xF_x$ be forms of principal level at the ties, $\Fint$ an integral $\cO_C$-structure, $\Ei$ the endomorphisms preserving it, $\dg(t)$ the operator $t(x)$ on $F_x$, $\mathbb T_0=\{t:\dg(t)\in\Ei\}$, $\Nm_j,\Nm$ the sums over $\GL_d(\kappa_j)$ and $\prod_j\GL_d(\kappa_j)$, $\delta_{w_j}$ the twisted $U$-operator formed with the line stabiliser, the index character and $(T-q_j^{t'-1})\varepsilon_j(T)$, and $N_U=\prod_{j\in U}\delta_{w_j}\prod_{j\notin U}\Nm_j$. With $t_g=\iota\tr u'_\cdot(g)$, the \emph{tied ideal} $\mathfrak a\subset\mathbb T_0[X_j]$ is generated by the $\ell^\nu t_g$ and $t_{\tau_kg}-t_g-X_j\sum_h\varepsilon_{j,h}(t_{\phi_k^{h+1}g}-t_{\phi_k^hg})$, $k=(j,\pm)$; $G_U$ is the coefficient of $\prod_{j\in U}X_j$. The Higman constant $c_H$ satisfies $\sum_g\rho(g)^{-1}\Psi\rho(g)=c_H$ for some $\Psi\in\Ei$.

\begin{proposition}[The ties]\label{ch8:prop-ties}
Let $\mu\in\cO_C$ with $\ell^\nu\in2\mu\cO_C$, $q_j^{t'-1}-1\in\mu\cO_C$, and $dl'\in\mathbb T_0$ such that, for $x$ spherical at the ties with $dl'(x)\ne0$, the Hecke polynomial at $w_j$ rescaled by $\iota\kappa_2(\phi_j)$ is $\prod_{i<t'}(X-q_j^i)$ times a divisor of $\iota\varepsilon_j$. Then $\delta_{w_j},\Nm_j,N_U\in\Ei$ commute with each other and with $\dg(\mathbb T_0)$; $\sum_UN_{J\setminus U}\dg(G_U)\in\mu\Ei$ for $G\in\mathfrak a$; and $\dg(D)^{n_J}N_U\equiv Y_U\Nm\pmod{\mu\Ei}$ for $D=c_H^2dl'$, some $Y_U\in\Ei$, $Y_\emptyset=\dg(D)^{n_J}$.
\end{proposition}

\begin{proof}[Sketch]
At one tie, Proposition~\ref{ch7:operator} gives $\Nm_j\dg(a)=0$, $\delta_{w_j}\dg(a)\equiv\Nm_j\dg(b)$, $c_H\delta_{w_j}(\rho_j(h')-1)\equiv\Nm_jZ$ with $\dg(dl')\Nm Z=0$, for the $(j,+)$ generators $a-X_jb$; an algebraic lemma on deformed norms assembles them over $J$. The $(j,-)$ generators reduce to these by $\tr u'_x(g^c)=\cyc(g)^{1-t'}\tr u'_x(g^{-1})$, as $\cyc(\tau_j)=1$ and $\cyc(\phi_j)\equiv1\pmod{\ell^\nu}$.
\end{proof}

Let $A$ indicate the systems congruent to $\pi$ in all normalised coefficients, $D_\omega=\iota\det\sum_g\omega_g(u'_\cdot(g)-1)$, $\mathcal N$ the base-level systems with some $u'_x(g)-1$ invertible, $\omega_0$ with $D_{\omega_0}\ne0$ on $\mathcal N$, $n_0=\prod_{\mathcal N}D_{\omega_0}(x)$, $dl_0=\prod_{\mathcal N}(D_{\omega_0}(x)-D_{\omega_0})$ and $\mathrm{Gd}=\{A=1,\ dl_0\ne0\}$.

\begin{theorem}[The top-coefficient function]\label{ch8:thm-top}
Suppose the twist has Selmer bound $\beta_i+\varepsilon$, the ties come from Lemma~\ref{ch7:triangle} with $\det(\psi_{\rm tw}\rho_{i(\pi)}(\phi_j)-1)$ a unit, the loss allowances $\mathrm{Lo},\mathrm{Lo}_e$ are finite, $\pi$ has base level, and $\ell^\nu\in2\mu\cO_C$, $\mu=(n_0c_H^2)^{n_J+1}$. There are $c_R\in\cO$ and $s$ in the $\cO_C$-algebra generated by the coefficient functions, constant on classes, with $s(\pi)=\iota(c_R)$,
\[
\begin{aligned}
 \val(c_R)\le{}&\lfloor e_\cO(\beta_{i(\pi)}+\varepsilon)\rfloor+\mathrm{Lo}+\textstyle\sum_{e<t'}(\mathrm{Lo}_e+\kappa_e(U))+t'\val(X)+(n_J+1)\val(C)\\
 &+t'\bigl(\textstyle\sum_k\val(o_k(1))+2(\delta+1+2n_J+\#U)\val(C)\bigr)
\end{aligned}
\]
(notation of Corollary~\ref{ch7:galcost} and Lemma~\ref{ch7:triangle}; $\kappa_e(U)=\sum_{v\in U}\val(q_v^{e+1}-1)$, $o_k$ the inertia polynomials at the signed twist places), and $rc_H\dg(s)y\in\Fint$ whenever $l$ has base level, $rl\in\Fint$, $y$ is supported on $\mathcal X_{\rm sat}$ and $y=l$ on $\mathrm{Gd}$.
\end{theorem}

\begin{proof}[Sketch]
Proposition~\ref{ch7:ribet} with Corollary~\ref{ch7:galcost} gives $f$ with $D_\omega f\in\mathfrak a$, $f_U=0$ on lifts for $U\ne J$, $f_J(\pi)=\iota(c_R)$ and the bound. In Lemma~\ref{ch7:triangle} the Frobenius elements avoid the eigenvalue $1$ (multiply the Chebotarev target by a power of a scalar inertia element, also at $\ell=2$) and become geometric Frobenius after a profinite unit power. Dividing the characteristic polynomials of $\kappa_2(\phi_j)^{-1}u_x(\phi_j)$ by the root chain gives $\varepsilon_j$, normalised at $1$ by avoidance, and the hypothesis of Proposition~\ref{ch8:prop-ties} for $dl'=A\,dl_0$. Put $s=Af_J$, $D=c_H^2A\,dl_0$, $\mathcal A(f)=\sum_UN_{J\setminus U}\dg(f_U)$. As $dl_0-n_0\in D_{\omega_0}\mathbb T_0$, $\dg(D)^{n_J+1}\mathcal A(f)\in\mu\Ei$. Apply this to $\Psi(rl)$, $\Nm\Psi(rl)=rc_Hl$: by the second identity only $U=J$ survives on $y$, giving $\mu rc_H\dg(s)y$; cancel $\mu$.
\end{proof}

\subsection{Local losses and a budget independent of the prime}
With $h=r^8$ and $N_b$ as in Theorem~\ref{ch8:thm-small} put $\defl_\ell=10^6\frac mk(b\,v_\ell(p_0p_1)+v_\ell(N_b))$.

\begin{proposition}[Local losses]\label{ch8:prop-loss}
For $x$ large in terms of $(q_0,d,\epsilon)$ and the full-rank or rank-one descent families at any prime $\ell$, the loss above $\ell$ is at most $e_\cO2fn\defl_\ell$ for the block and $e_\cO2f\defl_\ell/t$ for each character; so $\lambda_\ell:=(\mathrm{Lo}+\sum_{e<t'}\mathrm{Lo}_e)/e_\cO\le2f(n+1)\defl_\ell$.
\end{proposition}

\begin{proof}[Sketch]
The loss is the colength of Lemma~\ref{ch7:defect}. At $\ell\mid p_0p_1$ the level types (Theorem~\ref{ch8:thm-type}) give Corollary~\ref{ch8:cor-level}; otherwise use Theorem~\ref{ch8:thm-small} if $v_\ell(N_b)<h^3$ and Theorem~\ref{ch8:thm-large}, at the sparse thick places, if not, in place of the cup estimate of \cite[Appendix~D]{Liu26}.
\end{proof}

\begin{theorem}[A budget independent of the prime]\label{ch8:thm-budget}
Fix a lift index and a descent pair: $n=r$, $t'=t$, or $n=1$, $t'=2z-1$, $m<z\le r$. Call a datum of Theorem~\ref{ch8:thm-top} with the Galois data of this pair at $\ell$, the allowances of Proposition~\ref{ch8:prop-loss}, the bound of Proposition~\ref{ch8:prop-admissible} and $\varepsilon_\ell\le((1+2t')\ell^2)^{-1}$ a \emph{congruence datum at $\ell$}. For $x$ large in terms of $(q_0,d,\epsilon)$ there are $A^+_\ell\ge0$ with $\val(c_R)/e_\cO\le A^+_\ell$ for all such data, and $\sum_{\ell\in P}A^+_\ell\log\ell\le2\cdot10^9fmb\cL$ for every finite $P$.
\end{theorem}

\begin{proof}[Sketch]
As $\log N_b\le5b\cL$ and $\log(p_0p_1)\le22\cL$, the losses give $\sum_\ell\lambda_\ell\log\ell\le54\cdot10^6f(n+1)\frac mkb\cL$, the main term. Since $1-\zeta$ divides the order of $\zeta$, the level determinants, including the reserved pair, cost at most $2n\sum_{w\in S'}v_\ell(\prod_{a\le r}(q_w^a-1))$; these, the primitive and level-place terms, and $t'\log X$ (Minkowski's class number bound) have logarithmic sums polynomial in $x$, hence $o(fmb\cL)$ as $b>\exp(x^\epsilon)$; the $C$-terms vanish for $\ell>2ft'+1$ and the $\varepsilon$-terms have bounded sum. Uniformity over finite sets of data makes the suprema $A^+_\ell$ finite and subject to the same bound.
\end{proof}

\subsection{The denominator bound for the range of a lift}
Fix $l$, $\iota\colon\Qb_l\to\C$, $|a|_\iota=|\iota^{-1}a|_l$, and a finite-dimensional Hecke-stable inner product space $V$ of base-level forms of one type, with eigenspaces $V_x$, and $L\subset V$ of dimension $D\ge1$ spanned by eigen-lifts $p\in\mathcal A$. Let $I_1$ be integral forms and $I_2\cap\mathrm{Tst}$ integral tested forms (cut out by the type idempotent and the test operators of Chapter~7). For each $p\ne0$ take a datum of Theorem~\ref{ch8:thm-top} at $l$ with $c_H=c_0$, an injection $jj$ of $V$ into its base-level forms carrying each $V_x$ into one class, that of $p$ being the class of $\pi$; put $\alpha_p=\val(c_R)/e_\cO$. Assume, for $m_1,m_3\in\C$: (J1) $m_1jj(I_2)\subset\Fint$; (J2) $|m_3\langle y,w\rangle|_\iota\le1$ for $y\in I_1$, $jj(w)\in\Fint$; (J4) eigen-lift classes lie in $\mathcal X_{\rm sat}$; (WL) some test operator vanishes on each $V_x$ in a class of $\mathrm{Gd}$.

\begin{theorem}[Denominator bound without rational structure]\label{ch8:thm-denominator}
\begin{enumerate}
\item $A$, $D_\omega$, $dl_0$, $s$ are constant on classes, and $|s(\pi)|_\iota=l^{-\alpha_p}$.
\item If $\alpha_p\le a$ for all $p$ and $|m_1c_0m_3|_\iota\ge l^{-v}$, then $|\det(\langle y_a,\mathrm{pr}_Ly'_b\rangle)_{a,b\le D}|_\iota\le l^{D(a+v)}$ for $y_a\in I_1$, $y'_b\in I_2\cap\mathrm{Tst}$.
\item At a split $w$ outside the ramification and the ties put $c_w=\iota\kappa_2(\phi)$ for geometric Frobenius $\phi$ and $H_w^B(X)=\sum_{k=0}^d(-1)^kq_w^{k(k-1)/2}X^{d-k}T_{w,k}^B$ for $B=V,F$. Assume $jj\circ H_w^V=H_w^F\circ jj$. Then the source test $H_w^V(c_w)$ kills each $V_x$ in $\mathrm{Gd}$, giving (WL). The same holds for $H_w^V(c_wq_w^{t'-1})$.
\item For congruence data of a fixed descent pair and an integer $N_{\rm cl}\ge1$ with $|m_1c_0m_3|_\iota\ge|N_{\rm cl}|_l$, (2) holds with exponent $e_l=A^+_l+v_l(N_{\rm cl})$, and $\sum_{\ell\in U}e_\ell\log\ell\le2\cdot10^9fmb\cL+\log N_{\rm cl}$.
\item Every embedding $i\colon\Qb\to\Qb_l$ has an $\iota$ with $\iota\circ i=\mathrm{id}$; then $|a|_\iota=|i(a)|_l$ on $\Qb$.
\end{enumerate}
\end{theorem}

\begin{proof}
(1) If $x\approx x'$, then $\tr u'_x(g)=\tr u'_{x'}(g)$ for all $g$. For $M_x=\sum_g\omega_g(u'_x(g)-1)$, expanding $M_x^k$ writes $\tr M_x^k$ as one $\cO$-linear combination of traces $\tr u'_x(g_{i_1}\cdots g_{i_j})$, the same for $x'$; Newton's identities in characteristic $0$ give $\det M_x=\det M_{x'}$. So $D_\omega$, $dl_0$ and (being defined by coefficients) $A$ are constant on classes, and $s$ by Theorem~\ref{ch8:thm-top}. As $|\cdot|_l$ on $\operatorname{Frac}\cO$ is the unique extension of the $l$-adic absolute value \cite[Ch.~II, Thm.~4.8]{Neukirch99}, $|s(\pi)|_\iota=|c_R|_l=l^{-\alpha_p}$.

(2) By (1), $\dg(s)=\sum_Xs_p(X)\mathrm{pr}_X$ for a function $s_p$ on classes. Let $\phi_0\in jj(V)$, $m_1\phi_0\in\Fint$, and $y$ supported on $\mathcal X_{\rm sat}$ with $y=\phi_0$ on $\mathrm{Gd}$. Both sets are unions of classes, so Theorem~\ref{ch8:thm-top} with $l=m_1\phi_0$, $r=1$, gives $m_1c_0\dg(s_p)y\in\Fint$. By (J1), (J4) and (WL) this applies to the forms of integral tested vectors and their projections to the eigen-lift classes, and (J2) pairs the results with $I_1$. As $\dg(s_p)$ multiplies the component along $p$ by $s(\pi)$ and $|s(\pi)m_1c_0m_3|_\iota\ge l^{-a-v}$, expanding $L$ in eigen-lifts and using only that $|\cdot|_\iota$ is multiplicative and ultrametric, each row costs at most $l^{a+v}$.

(3) A base-level $y$ in a class of $\mathrm{Gd}$ is congruent to $\pi$ and outside $\mathcal N$, so $\det(1-\kappa_2(g)^{-1}u_y(g))=0$ for all $g$. At $g=\phi$, $\kappa_2(\phi)$ is a root of $\det(T-u_y(\phi))=\sum_k(-1)^kq_w^{k(k-1)/2}\iota^{-1}(t_{w,k}(y))T^{d-k}$; applying $\iota$ gives $H_w^F(c_w)=0$ on $F_y$. Taking $g=\phi^c$ and using conjugate duality of $u'_y$ gives the shifted root $c_wq_w^{t'-1}$. Intertwining and injectivity of $jj$ give both assertions on $V_x$.

(4) Theorem~\ref{ch8:thm-budget} gives $\alpha_p\le A^+_l$, $|N_{\rm cl}|_l=l^{-v_l(N_{\rm cl})}$, and $\sum_{\ell\in U}v_\ell(N_{\rm cl})\log\ell\le\log N_{\rm cl}$.

(5) Transcendence bases of $\Qb_l$ over $i(\Qb)$ and of $\C$ over $\Qb$ have cardinality $2^{\aleph_0}$ (a countable one would make the field countable). So $i^{-1}$ extends to the purely transcendental fields and to their algebraic closures \cite[Ch.~V, Thm.~2.8]{Lang02}.
\end{proof}

\begin{remark}[Congruence data in the comparison configuration]\label{ch8:rem-congruence-data}
For the actual inclusion the source Hecke action is the restriction of the ambient action. The gauges of Chapter~5 make the tie, $U$-, Hecke and Higman operators integral and pairings integral up to class weights; class projectors are Hecke polynomials with algebraic coefficients, so ranges of lifts split into eigenspaces; and classes with lift-shaped first eigenvalues consist of lifts, so enlarging $\mathcal X$ by them changes nothing: this is (J4). The configuration's level types satisfy Theorem~\ref{ch8:thm-type}. As $\theta_{\rm nor}$ has order dividing $q_2$ on inertia at level places, $q_2^2\mid p_i-1$ and $6\mid q_2$, the full-rank sources (through their untwisted lifts) and the rank-one Hecke avatars are admissible at every prime, and one simultaneous twist serves all of them. The class-sum constants are cleared by $N_{\rm cl}=M_{\rm ty}HC^2$, $C=\#\GL_{2fd}(\mathbb F_3)$, with $\log N_{\rm cl}\le fa\cL^3/(2m)$, so the $p$-adic input is at most $rB_0$; for the rank-one pair the budget improves to $B_0/8$. These are the inputs of Section~3.
\end{remark}

\section{Comparison lifts: compatibilities, testedness and the $p$-adic bound}\label{ch8:sec-lifts}
\providecommand{\pr}{\mathrm{pr}}
\providecommand{\Imp}{\mathrm{Imp}}
\providecommand{\Wt}{\mathrm{Wt}}

We now treat the comparison lifts of Chapter~7. Fix a row $1\le j\le m$ and $\cT=\{1\}\cup\{\theta_\iota\}$. For $\xi\in\cT$ let $u_\xi\colon\mathcal G_j\to V_\xi=\mathrm{Alg}^{\nu_\xi}(J'_\xi,\tau')$ be the lift in the bideterminant model, with values in the Cartan summand $\Wt_0$, let $L_\xi=u_\xi(\mathcal G_j)$, $D=\dim\mathcal G_j$, and let $\Xi_\xi\colon\C^{\mathcal I}\to V_\xi$ be the test map of Theorem~\ref{ch7:full-table}, with rational Gram matrix $G_t$ on $\C^{\mathcal I}$. For an integer $k_0\ge1$ put
\[
 \Delta_\xi=\det\bigl(k_0\,\pr_{L_\xi}\circ\Xi_\xi\circ\Xi_\xi^*|_{L_\xi}\bigr),
\]
as in Lemma~\ref{ch3:lem-one-lift}. For a space $W_\xi\supset L_\xi$ the \emph{impostors} are $\Imp_\xi=W_\xi\cap L_\xi^\perp$, and the lift is \emph{tested} if $\Xi_\xi\Xi_\xi^*L_\xi\perp\Imp_\xi$.

\paragraph{The comparison-lift data.} At each real place the model is the Bargmann--Fock realisation of the Weil representation (Folland, \emph{Harmonic Analysis in Phase Space}, Ch.~4)\cite{Fol89}; by the description of joint harmonics by products of minors of Kashiwara and Vergne (Invent.\ Math.\ 44 (1978), Thm.~5.6)\cite{KV78}, the highest-weight line of the discrete-series image is spanned by one split bideterminant, plus columns on the last rows and minus columns on the first; so the Cartan vector is fixed by the projector and polynomial Gaussians have rational model vectors. Dividing the inner product by $c_\infty$ (a power of $2\pi$ times $\mathrm{Hk}$) makes the Weyl lattice Gram matrix integral; on it, split along $\Wt_0\oplus\Wt_0^\perp$, the definite group acts by integer polynomials, so the gauge lattices are standard at points integral above $\ell$ and $\pr_0$ has no denominators. By Proposition~\ref{ch6:prop-doubling} the lift coefficients are kernel integrals of the projected real datum. Test sets are integral at $\iota$ up to $\mu$ when $\mu AG_t^{-1}\bar A^{\mathsf T}$ is $\iota$-integral, $A$ the values of $\Xi_\xi$ at representatives integral above $\ell$. At $\xi=1$ the archimedean estimate is one inequality between table counts and norms (Section~5). Rank-one sources from $\mu_j$ act on inertia at a mark $w$ by $\alpha_w=\omega_w^{-j}$, are unramified elsewhere off $p$, and carry congruence data as in Theorem~\ref{ch8:thm-cong}.

\begin{theorem}[Final reduction]\label{ch8:thm-reduction}
Fix $x$ large, an admissible tuple and a level prime $N$, and suppose for every $j$:
\begin{enumerate}
\item the model and actual lifts have proportional Gram forms (Proposition~\ref{ch7:scalar-gram}), and $\Xi_\xi$ satisfies the identities of Theorem~\ref{ch7:full-table};
\item $V_\xi$ has a $\Qb$-structure with $\Qb$-valued inner products, containing all $\Xi_\xi(e_t)$, with a $\Qb$-subspace spanning some $W_\xi\supset L_\xi$ for which the lift is tested;
\item $|\sigma(\Delta_1)|\le e^{D\beta_a}$ for $\sigma\in\Emb$, with $\beta_a\le2rB_0$;
\item \emph{(the $p$-adic bound)} there are $e_\ell\ge0$ with $\sum_{\ell\in P}e_\ell\log\ell\le\beta_p\le rB_0$ for every finite set $P$ of primes, and $|\Delta_{\theta_\iota}|_\iota\le\ell^{De_\ell}$ for every $\iota=(\ell,i)$;
\item For the pairing normaliser $k_\xi={\kp}_\xi^V$ put $c_\xi=1/\overline{k_\xi}$. The family $\iota\mapsto|c_1/c_{\theta_\iota}|^2=|k_{\theta_\iota}/k_1|^2$ is algebraic, of height at most $k(7B_0-U)$.
\end{enumerate}
Then each family $Z_j(1)/Z_j(\theta_\iota)$ is algebraic, of height at most $D(\cE/m-kU)$, and Theorem~\ref{ch3:thm-C} holds at this tuple.
\end{theorem}

\begin{proof}[Sketch]
By (1), $u_\xi^*\Xi_\xi=c_\xi A$ with $A$ the fixed surjection representing the common pairing, so $u_\xi$ is injective. Testedness and Proposition~\ref{ch6:prop-compression} with $J=\Imp_\xi$ give algebraicity of $\Delta_\xi$. Lemma~\ref{ch3:lem-one-lift} gives the model ratio $(\Delta_\xi/\Delta_1)|c_1/c_\xi|^{2D}$. In the application $|c_1/c_\xi|^2=|k_\xi/k_1|^2=G(1)/G(\xi^j)$ by Proposition~\ref{ch8:prop-free}. Thus (3)--(5) bound the model height by $D(\cE/m-kU)$. Proportional Gram forms change $Z_j(\xi)$ by a factor independent of $\xi$; Proposition~\ref{ch7:reduction-prop} concludes.
\end{proof}

\begin{theorem}[Compatibilities of the comparison lifts]\label{ch8:thm-compat}
For every $\xi\in\cT$:
\begin{enumerate}
\item $\tau'|_{\Wt_0}\cong\overline{\pi'_j}$; definite sources transferred from $\mathcal G_j$ have Harish-Chandra parameter $(\lambda_q(\tau))_{q<r}$ at $\tau\in\Phi$; and the lattices $\kappa_2^{-1}u_x$ of target forms have Hodge--Tate weights in the windows of Theorems~\ref{ch8:thm-large} and~\ref{ch8:thm-small}.
\item At a mark $w$, for $k$ in the standard parahoric and $\hat S\in\GL_r(\cO_w)$ lifting its top block, $\rho(k)u_\xi(F)=\alpha_w(\det\hat S)\,u_\xi(R(\hat S)F)$.
\item At split $w$ outside the marks, $T_wu_\xi(F)=b_w(\varpi_w)^{-1}\bigl(q_w^t a_w(\varpi_w)u_\xi(T^{\rm src}_wF)+[t]_{q_w}u_\xi(F)\bigr)$, where $a_w,b_w$ are the components of the Hecke characters $(\xi_{j,\xi}^{\rm bc})^{-1}\|\cdot\|^{(r+t)/2}$ and $\upsilon^{r-2(m-j)}\|\cdot\|^{r/2}$; their avatars give $\kappa_2=b^{-1}$, $\kappa_1\kappa_2^{-1}=\theta_{\rm nor}\psi_\xi$ (Proposition~\ref{ch7:lift}).
\item At $v\in Q_\xi$, $\nu_\xi(y)=\chi_v(\det\bar y_{11})$ with $\chi_v$ the unit restriction of $(\xi^{\rm bc})^{-j}$, and $\iota(\psi_\xi(\gamma))=\chi_v(z_\gamma)$ for inertia $\gamma$ with reciprocity residue $z_\gamma$.
\end{enumerate}
\end{theorem}

\begin{proof}[Sketch]
The image $\Sigma$ of the projector $\hat P$ is irreducible and contains $\hat P\Phi_B\ne0$; averaging $\langle u,\pi'_j(k)e'\rangle\,\omega(1,k)\hat P\Phi_B$ over $k$, and $w\mapsto\hat P\Phi^{(w)}$, are non-zero intertwiners $\pi'_j\to\Sigma$ and $\overline{\Wt_0}\to\Sigma$; Schur's lemma gives (1), the weights following from the stem entries. As translates of $\hat P\Phi_B$ span $\Sigma$, coefficients of $u_\xi$ are fixed combinations of those of the actual lift, giving (3). For (2), $\omega(1,k)\Phi=\omega(\hat S^{-1},1)\Phi$ for the point datum, and $\rho$ restricts to $\omega_w$. For (4), $\upsilon$ cancels, $\mu_j$ is unramified at $Q_\xi$, and an avatar on inertia is the character after inverse reciprocity.
\end{proof}

\begin{theorem}[Label-tuple types]\label{ch8:thm-labels}
For a tuple $c$ of degree-$r$ labels allowed for $q_2$ put $Y^c=\bigotimes_w\bigl((\Xi_{c_w}\otimes\alpha_w\circ\det)\circ1_{5r}\bigr)$, a representation of $\mathrm{Gr}=\prod_{w}\GL_{6r}(k_w)$.
\begin{enumerate}
\item $Y^c$ is irreducible and determines $c$. The idempotents $e_{Y^c}$ are self-adjoint and pairwise orthogonal, $|\mathrm{Gr}|e_{Y^c}$ has algebraic-integer coefficients, and $|\mathrm{Gr}|\le(p_0p_1)^{36fr^2}$.
\item Let $E_o,H_o$ commute with each other and with $R(K_S)$, $K_S=\prod_w\GL_{6r}(\cO_w)$, with $E_o$ a self-adjoint idempotent fixing $L_\xi$ and $H_oL_\xi=0$. For good $c$, $E_c=R(e_{Y^c})E_o$ are pairwise orthogonal self-adjoint idempotents commuting with $H_o$, $E_oE_c=E_c$, $E_cu_\xi(F)=u_\xi(\rho(e_{\Xi_c})F)$, and $\sum_cE_c=1$ on $L_\xi$.
\item Representations in $E_c(V_\xi)$ contain $Y^{c_w}_w$ at every mark; definite sources of $U_c=\rho(e_{\Xi_c})\mathcal G_j$ are depth-zero supercuspidal with tame eigenvalue of order $p_*^r-1$ at a mark above each $p_*\in\{p_0,p_1\}$.
\end{enumerate}
\end{theorem}

\begin{proof}[Sketch]
The top factor is irreducible by Theorem~\ref{ch8:thm-type}; its cuspidal factors and $1_1$ are pairwise distinct, so in the PSH algebra \cite{Zel81} the product with $1_{5r}$ is a pure tensor of basis elements, irreducible and determining $c$. Frobenius reciprocity makes $e_{Y^c}$ the isotypic idempotent of the inflated top type, and with Theorem~\ref{ch8:thm-compat}(2) the identity on $u_\xi(U_c)$, giving (2). For (3), a good tuple has a primitive label above each $p_*$ (Propositions~\ref{ch5:prop-labels} and~\ref{ch5:prop-sc}).
\end{proof}

\begin{theorem}[Congruence data]\label{ch8:thm-cong}
Let $\xi=\theta_\iota$ be chosen with slack $\varepsilon_\ell\le((1+2t)\ell^2)^{-1}$ jointly for all definite sources of $\mathcal G_j$; let $p_*\in\{p_0,p_1\}\setminus\{\ell\}$, and $H_o$ zero or a multiple of a shifted Hecke polynomial at a split place off the marks, $Q_\xi$ and $\ell$. Then each Hecke eigenvector $0\ne p\in E_c(L_\xi)$ carries a congruence datum at $\ell$ for the full-rank pair, with $\beta=rv_\ell(p_*^{5r^2}-1)+r_\ell$, where $r_\ell$ includes the reserved pair of Proposition~\ref{ch8:prop-admissible}, satisfying the hypotheses of Theorem~\ref{ch8:thm-denominator}, \textup{(WL)} for $H_o$ included.
\end{theorem}

\begin{proof}[Sketch]
By Theorem~\ref{ch8:thm-compat}(3) and Proposition~\ref{ch5:prop-hecke}, the eigenvector has a lift datum with a definite source, admissible by Proposition~\ref{ch8:prop-admissible} at a primitive mark above $p_*$. Inertia there acts by a scalar $\zeta$ whose order has prime-to-$\ell$ part at least $2^{s_*+6}>r$, so $\bar\zeta^b\ne1$ for $b\le r$; this is the residual avoidance. The precision is fixed before the ties are placed (Lemma~\ref{ch7:triangle}); then use Proposition~\ref{ch8:prop-loss}, Corollary~\ref{ch8:cor-level-inertia} and Theorem~\ref{ch8:thm-top}. For (WL): as $\upsilon$ is unitary and inverted by conjugation, $\overline{b_{w'}(\varpi)}q^{1-t}=(\kappa_2(\mathrm{Frob}_w)q^{t-1})^{-1}$ for $w=\bar w'$, so the inverse-coset cut $H_o$ is $X^{6r}$ times the shifted polynomial at $w$, covered by the second assertion of Theorem~\ref{ch8:thm-denominator}(3).
\end{proof}

\begin{theorem}[Denominators by types]\label{ch8:thm-types}
At $\iota$, let $E_o,H_o$ preserve the $\Qb$-structure and cut out $W_\xi$; let $\Xi_\xi(f_t)\in I_1$ for $\Qb$-vectors $f_t$ spanning $\C^{\mathcal I}$, and $\Xi_\xi(\zeta)\in I_2$ whenever all $|\langle f_t,\zeta\rangle_{G_t}|_\iota\le1$. Suppose Theorem~\ref{ch8:thm-denominator}(4) applies on each $E_c(V_\xi)\ne0$ with test sets $E_cI_1,E_cI_2$ and $|m_1c_0m_3|_\iota\ge|N_{\rm cl}|_\ell$. If the lift is tested, $|\Delta_\xi|_\iota\le\ell^{De_\ell}$ with $e_\ell=A^+_\ell+v_\ell(N_{\rm cl})$.
\end{theorem}

\begin{proof}[Sketch]
As $E_c$ is self-adjoint with $E_cL_\xi\subset L_\xi$, testedness passes to each type. Since $\langle y,\pr_{L_c}y'\rangle=\langle E_cy,\pr_{L_c}E_cy'\rangle$, Theorem~\ref{ch8:thm-denominator}(2),(4) bounds the minors of each type by $\ell^{D_ce_\ell}$; the splitting $L_\xi=\bigoplus_cL_c$ and the ultrametric inequality give $\ell^{De_\ell}$, and integrality of the test sets converts this into the bound for $\Delta_\xi$ (Proposition~\ref{ch6:prop-compression}).
\end{proof}

\begin{theorem}[The $p$-adic bound]\label{ch8:thm-padic}
Let $E_o=\pr_0\circ E^e\circ P_{\rm inc}$, built from the good idempotent $e=z_0z_1$ and the parabolic quotient $\Gamma=\prod_{v\in S_0}J^{\rm st}_v/K_{6r}(\varpi_v)$, and $H_o$ the inverse-coset Hecke polynomial at one unramified split place. Let integers $H$ (the Gram denominator) and $m_{I}$ satisfy $\log H+\log m_I\le fa\cL^3/(4m)$ and $m_I\Xi_\xi(\zeta)$ gauge-integral for $\zeta$ as in Theorem~\ref{ch8:thm-types}, and let the twists be as in Theorem~\ref{ch8:thm-cong}. Put $C=\#\GL_{12fr}(\mathbb F_3)$, $m_E=\#H_{S_0}\#\Gamma$ and $N_{\rm cl}=\#\mathrm{Gr}\,m_Em_IHC^2$. Then $\log N_{\rm cl}\le fa\cL^3/(2m)$, and the $p$-adic bound holds with $\beta_p=2\cdot10^9fmb\cL+\log N_{\rm cl}\le rB_0$.
\end{theorem}

\begin{proof}
\emph{Integrality of $E_o$.} $\#H_{S_0}\,e$ has algebraic-integer coefficients, the parahoric average divides by a divisor of $\#\Gamma$, and $J^{\rm st}_v\subset\GL_{6r}(\cO_w)$ preserves the gauge lattices even if $\ell\mid p_0p_1$; so $m_EE_o$ preserves gauge integrality.

\emph{Numerics.} $m_E\le(p_0p_1)^{37fr^2}$, $\#\mathrm{Gr}\le(p_0p_1)^{36fr^2}$ and $C\le3^{144f^2r^2}$; with $p_i\le b^{11}$, $\log(\#\mathrm{Gr}\,m_EC^2)\le1606fr^2\cL+288f^2r^2\log3$, at most $fa\cL^3/(4m)$ as $a=xb$, $b>\exp(x^\epsilon)$. Adding $\log H+\log m_I$ gives $\log N_{\rm cl}\le fa\cL^3/(2m)\le rB_0/2$, as $r\ge k$. Also $2\cdot10^9fmb\cL\le rB_0/2$, since $m^2<4x$ and $\cL>x^\epsilon$. So $\beta_p\le rB_0$; the sum over $P$ is Theorem~\ref{ch8:thm-budget}.

\emph{Hypotheses.} Theorem~\ref{ch8:thm-tested} below gives the $\Qb$-structure and testedness; $E_o$ fixes $L_\xi$ since $u_\xi$ is $\Wt_0$-valued and intertwines $\rho(e)$ with $E^e$, and Theorem~\ref{ch8:thm-labels}(2) gives the types. By Theorem~\ref{ch8:thm-compat}(3), eigen-sources in $U_c$ give eigen-lifts spanning $E_c(L_\xi)$. The joint twist exists as each definite source has an untwisted lift with the induced type at the marks (from $u_1(F)\ne0$ and Theorem~\ref{ch8:thm-compat}(2)). With the local types of Theorems~\ref{ch8:thm-labels}(3) and~\ref{ch8:thm-compat}(4) and the gauge lattices with Higman constant $c_0=C$, Theorem~\ref{ch8:thm-cong} gives the data. Put $m_1=\#\mathrm{Gr}\,m_Em_I$, $m_3=HC$, so $m_1c_0m_3=N_{\rm cl}$.

For integrality: if $y'\in I_2$, then $m_Iy'$ is gauge-integral, $m_Em_IE_oy'$ is integral on $\Wt_0$, and $\#\mathrm{Gr}R(e_{Y^c})$ preserves this $K_S$-stable lattice by Theorem~\ref{ch8:thm-labels}(1); so $m_1E_cy'$ is integral. If $y\in I_1$ and $z\in E_c(V_\xi)$ is integral, then $\langle E_cy,z\rangle=\langle y,z\rangle$; at representatives integral above $\ell$ the gauges are standard, and $m_3$ clears $\#\Gamma_x^{-1}$ times the Gram entries since $\#\Gamma_x\mid C$. So $|m_3\langle E_cy,z\rangle|_\iota\le1$. Theorem~\ref{ch8:thm-types} gives $|\Delta_{\theta_\iota}|_\iota\le\ell^{De_\ell}$.
\end{proof}

\begin{theorem}[Testedness]\label{ch8:thm-tested}
Let the table of Proposition~\ref{ch7:pairing} have as outer space the coordinate subspace $V''=\mathrm{span}(e_1,\dots,e_{n_1})$ of $E^{6r}$, $n_1\le2r-2$, let $H_o$ be as in Theorem~\ref{ch8:thm-padic}, and let $V_{\xi,\Qb}$ be the forms valued in the $\Qb$-span of the bideterminant lattice. Then $E_o,H_o$ preserve $V_{\xi,\Qb}$, which has a basis of delta forms with $\Qb$-valued inner products; $W_\xi=\mathrm{im}E_o\cap\ker H_o\supset L_\xi$ is spanned by $W_\xi\cap V_{\xi,\Qb}$; and the lift is tested.
\end{theorem}

\begin{proof}
\emph{Rational structure.} Rational elements act on $\Wt$ over $E$ and $\nu_\xi$ has root-of-unity values, so delta forms $\delta_{x,v}$, $v$ in a $\Qb$-basis, form a basis with inner products $\delta_{xx'}\#\Gamma_x\langle v,v'\rangle\in\Qb$. $H_o$ is a sum of translates with algebraic coefficients, $\upsilon_w(\varpi_w)^{h_E}$ being algebraic by Lemma~\ref{ch3:lem-splitting-character}; $E_o$ has cyclotomic coefficients and $\pr_0$ is rational on the split basis. Thus $W_\xi$ is the kernel of the algebraic matrix $\binom{E_o-1}{H_o}$, whose rank is the same over $\Qb$ and $\C$. $H_o$ kills $L_\xi$: by the Gaussian binomial formula its action on the local vacuum vanishes at the chosen root, a column span having rank at most $r$.

\emph{Tower.} Let $\phi\in\Imp_\xi$. Its base descents vanish, as $\phi\perp L_\xi$. Climb the Witt tower $W_{\rm an}\oplus\mathbb H^{m'}$ of the source, with lattice-normalised oscillators twisted by $u^{m'-k_0}$ and lattices whose vacua have the residual vacuum as zero slice. The constant term of a descent along a standard frame is the lower descent on the zero slice, up to a Levi scalar, and every rational isotropic subspace is a rational translate of a standard one. The twisted coefficients of $\phi$ are killed by the transferred Hecke polynomial, whose root satisfies $q_w^{b+1}|X'|\le1$ at every member of rank $b$; here $6r\ge2r+2n_1+4$ enters. So the climb kills all descents up to $W\oplus\mathbb H^{n_1}$.

\emph{Seesaw and periods.} On $\mathbb H^{n_1}$, $\omega(m(a))f(x)=\upsilon(\det a)^{6r}|\det a|_E^{3r}f(xa)$ and $n(b)$ acts by $\psi_F(-\operatorname{tr}(b\,x^*x))$. The theta function of $W\oplus\mathbb H^{n_1}$ restricts to the product of those of $W$ and $\mathbb H^{n_1}$. So periods of the table function against split theta functions are top descents and vanish; by unipotent Fourier analysis the $\Un(V^\circ)$-periods vanish at every point of $\Un(V'')$. A $V''$-datum with non-zero theta value turns these periods into the table theta functions of $\Xi_\xi^*\phi$, which thus vanish, and Proposition~\ref{ch6:prop-table-pairing} gives $\langle\phi,\Xi_\xi\Xi_\xi^*u_\xi F\rangle=0$ for every $F$.
\end{proof}

Thus hypotheses (2) and (4) of Theorem~\ref{ch8:thm-reduction} hold.

\section{Rank-one comparisons and the heights of the main ratios}\label{ch8:sec-rankone}
\providecommand{\Xr}{\mathsf X}
\providecommand{\St}{\mathrm{St}}
\providecommand{\PS}{\mathrm{PS}}
\providecommand{\Ncl}{N_{\mathrm{cl}}}
\providecommand{\Cst}{\mathrm{Cst}}
\providecommand{\Mk}{\mathrm{Mk}}
\providecommand{\Tay}{\mathrm{Tay}}
\providecommand{\stf}{\mathrm{st}}
\providecommand{\cN}{\mathcal N}
\providecommand{\TW}{\mathrm{TW}}
\providecommand{\cD}{\mathcal D}
\providecommand{\diag}{\mathrm{diag}}

Condition~(5) of Theorem~\ref{ch8:thm-reduction} concerns the product $G(\xi)>0$ of Proposition~\ref{ch7:products} of squared ratios of critical Hecke values (Proposition~\ref{ch6:prop-definite-periods}, Theorem~\ref{ch7:full-table}). We show that $\iota\mapsto G(1)/G(\theta_\iota^j)$ has height at most $k(7B_0-U)$. The $5m$ ramified factors are controlled by the twists alone. Each of the $k/2$ main factors is a ratio of squared norms of twisted and untwisted rank-one theta lifts: the untwisted norm is large on average (Theorem~\ref{ch8:thm-mean}), the twisted lift has integral pairings that are not too divisible (Propositions~\ref{ch8:prop-pairing}, \ref{ch8:prop-attain}), and congruences bound two pairings over the norm (Proposition~\ref{ch8:prop-congruence}).

Fix $x$ large, an admissible tuple with $g:=\alpha\bar\alpha=p_0p_1$, and a row $j$. Heights (Definition~\ref{ch3:def-height}) add under products (Lemma~\ref{ch3:lem-height}). Let $m(z)$ be the mean of $\log|w|$ over the conjugates $w$ of $z\in\Qb^\times$; by the product formula the constant family $z$ has height at most any $h>-m(z)$. Put $\Xr=44\cL+2$, $\chi=\rho u^{\Delta_r}$, and let $\beta$ be a nonzero algebraic integer with $|\sigma(\beta)|^2=\mathrm{rd}_E/\sqrt d$ for all $\sigma$.

\emph{The twists.} Put $n'=j+(t-11m-1)/2$, $\nu_0=\mu_ju^{n'}$, $Z_0=7m/2+k/2$. For each $\iota=(\ell,i)$ the twisting theorem of Section~\ref{ch7:twist}, applied jointly to the Selmer data of the rank-one sources below and to the integral interpolation of the $L$-values of $\nu_0^{-1}$, $u^m\chi^{-j}$, $u^{m/2}\chi^j$, $u^2\chi^{-1}$, $(\mu_{i'}\mu_{j'})^{-1}$, $\rho^{-h}$ ($h<m$), with cutoffs $Z_0,m,m/2,2,t,t$, gives a twist $\theta_\iota$ of $\ell$-power order, tamely ramified exactly on auxiliary split halves $Q$ (avoiding $S$, $\bar S$, $\ell$), with $\theta_\iota^{a'}$ ramified on all of $Q$ for $1\le|a'|\le2m$, such that for listed $\eta$ and $n\le Z$ the ratio $R=|L(n,\mathrm{BC}(\eta\theta_\iota^{a'}))|/|L(n,\mathrm{BC}(\eta))|$ (pullback by $y\mapsto y/\bar y$, ramified factors omitted) is positive algebraic with $v_\ell(i(R))\le2v_\ell((p_0-1)(p_1-1))+2^{-\ell}$. As $p_0p_1\le b^{22}$, $\iota\mapsto R^{-1}$ has height at most $\Xr$. Put $\xi_\iota=\theta_\iota^j$ and $\TW=\{1\}\cup\{\xi_\iota\}$.

\subsection*{Bookkeeping and the product}

\begin{proposition}[Height bookkeeping]\label{ch8:prop-bookkeeping}
Let $\mathrm{th}\colon\Places\to\TW$; write $\xi=\mathrm{th}(\iota)$, $\ell=\ell(\iota)$.
\begin{enumerate}
\item Let $0\le X\le B_0$, $U=\St-\PS$, $N\ge1$, and $F_\ell,g_\ell\ge0$ with $2\sum_PF_\ell\log\ell\le\PS$ and $\sum_Pg_\ell\log\ell\le B_0$ for all finite sets $P$ of primes; let $\rho,\rho_2,n\colon\TW\to\Qb^\times$, $V\in\Qb^\times$, $a_\iota,a'_\iota\in\Qb$. Assume: \textup{(i)} the constant family $n(1)$ has height at most $B_0-\St$; \textup{(ii)} $\rho_2(\xi)^{-1}$ has height at most $X$; \textup{(iii)} $|\rho(\xi)^{-1}|_\iota\le|n(1)/(N^3n(\xi))|_\iota$; \textup{(iv)} $|\sigma(V)|\le e^{B_0}$ on $\Emb$; \textup{(v)} $|V|_\iota\le\ell^{F_\ell}|N^2a_\iota/\rho_2(\xi)|_\iota$ and $|\bar V|_\iota\le\ell^{F_\ell}|N^2a'_\iota/\rho_2(\xi)|_\iota$; \textup{(vi)} $|Na_\iota a'_\iota/n(\xi)|_\iota\le\ell^{g_\ell}$. Then $\rho(\xi)^{-1}$ has height at most $4B_0+2X-U\le6B_0-U$.
\item If $G(\xi)/G(1)=M(\xi)^e\prod_{c\in R_1\cup R_2}\rho_c(\xi)^2$ with $R_1\cap R_2=\emptyset$, $|M(\mathrm{th}(\iota))|_\iota=1$, and $\rho_c(\xi)^{-1}$ has height at most $h_1$ for $c\in R_1$ and $X$ for $c\in R_2$, then $G(1)/G(\xi)$ has height at most $2\#R_1h_1+2\#R_2X$.
\end{enumerate}
\end{proposition}

\begin{proof}[Sketch of proof]
(a) $V\bar V$ witnesses height $3B_0+\PS$ for $y_\iota=\rho_2(\xi)^2/(N^3n(\xi))$: its conjugates are at most $e^{2B_0}$, and the quotients in (v) times $y_\iota$ give $Na_\iota a'_\iota/n(\xi)$, so $|V\bar Vy_\iota|_\iota\le\ell^{2F_\ell+g_\ell}$. Multiplying by $n(1)\rho_2(\xi)^{-2}$ gives height $4B_0+2X-U$ for $n(1)/(N^3n(\xi))$, which dominates $\rho(\xi)^{-1}$ by (iii). (b) $M(\xi)^{-e}$ is a unit at $\iota$.
\end{proof}

Put $\nu_+=u^{-m}\chi^j$, $\nu_-=u^{-m/2}\chi^{-j}$, $s_0=s_+=1$, $s_-=-1$, $\eta_i=(\nu_i\xi^{s_i})^{-1}$, and let $L_i(a',\xi)$ be the value at $a'$ of the $L$-function of $y\mapsto\eta_i(y/\bar y)$ without the factors at $S\cup Q(\xi)$ and conjugates. With the main set $A=\{(0,z):7m/2<z\le Z_0\}$ ($k/2$ pairs) and ramified set $B$ ($5m$ pairs) of Proposition~\ref{ch7:products}, put $\rho_c(\xi)=|L_{i'}(a',\xi)|/|L_{i'}(a',1)|$ for $c=(i',a')$.

\begin{proposition}[The three-exchange product]\label{ch8:prop-product}
Each $\rho_c(\xi)$, $\xi\in\TW$, is positive algebraic, and $\rho_c(\xi_\iota)^{-1}$ has height at most $\Xr$ for $c\in B$. If $\rho_c(\xi_\iota)^{-1}$ has height at most $6B_0-U$ for every $c\in A$, then $G(1)/G(\xi_\iota)$ has height at most $k(7B_0-U)$.
\end{proposition}

\begin{proof}[Sketch of proof]
At $\xi=\theta_\iota^j$ the characters $\eta_0,\eta_\pm$ are the listed $\nu_0^{-1},u^m\chi^{-j},u^{m/2}\chi^j$ times $\theta_\iota^{a'}$, $a'=-j,-j,j$; the untwisted ones ramify exactly at the marks and $\theta_\iota^{a'}$ exactly on $Q$, so the omitted factors are the ramified ones and $\rho_c(\xi_\iota)$ is a ratio $R$ of the selection. Proposition~\ref{ch7:products} gives $G(\xi)/G(1)=M(\xi)^{Z_0^2+Z_+^2+Z_-^2}\prod_c\rho_c(\xi)^2$ with $M(\xi)=\prod_{w\in Q}q_w$ prime to $\ell$. As $k$ is even and $10m\Xr\le460m\cL\le kB_0$, Proposition~\ref{ch8:prop-bookkeeping}(b) gives $k(6B_0-U)+kB_0$.
\end{proof}

\subsection*{Rank-one Fock lifts}

Let $W=E^J$, $\#J=M=2z$, $U_f$ the finite points of its unitary group, $T$ the central norm-one torus. From the oscillator of Chapter~4 take $H$ with vacuum $v$, Weyl operators $\rho_x$, the action $\Omega$ of $U_f$, the injective Fock map $F_0$ (Proposition~\ref{ch4:prop-dictionary}), $F_g(h;z)=F_0(\Omega(g)h)(z)$, $\Theta(P(c\zeta)\otimes w)=C_\Theta\langle P,J_c(F_0(w))\rangle$ with $C_\Theta\ne0$, and the source action $\omega(t,1)=\omega(1,t^{-1})$, which at a split place is $a_v(t)|t|^{M/2}b(Xt)$.

A \emph{Fock-lift datum} is a scale $c>0$, a factorisable $h_0\in H$, $D\in\Z_{\ge0}^\Phi$, a unitary character $\nu$ of $T(\mathbb A_F)/T(F)$ with $\nu_\infty^{-1}$ the source action in degree $D$, and open compact $K_f$, $K_T$ with $\Omega(k)h_0=\chi_K(k)h_0$ on $K_f$ and $\mu(k)\Omega(k^{-1})h_0=h_0$ on $K_T$, $\mu=\nu_f$; locally $h_0$ is the vacuum at inert places (with $\nu_v$ trivial), $1_{x_v+\varpi_v\cO_v^M}$ with $x_v$ primitive at marks $v\in S_m$ (with $a_v\nu_v$ trivial on $1+\varpi_v\cO_v$), and $1_{\cO_v^M}$ elsewhere (with $a_v\nu_v$ unramified). With representatives $Y$ of $U(F)\backslash U_f/K_f$, $w_y=1/\#\Gamma_y$, $R$ of $T_f/T(F)K_T$, and words $\omega$ of degree $D$, its \emph{class norm} is
\[
 \cN=\sum_{y\in Y}w_y\sum_\omega|A(y)_\omega|^2,\qquad A(y)_\omega=\sum_{s\in R}\mu(s)\,\partial_\omega[F_{ys^{-1}}(h_0;c\,\cdot)](0).
\]
The doubling identity gives
\begin{equation}\label{ch8:eq-classnorm}
 \cN=\Cst\,|C_\Theta|^{-2}c^{2|D|}\Pi_D\Mk\,P(\nu)>0,\qquad|\log P(\nu)|\le2f,
\end{equation}
with $\Cst=\mathrm{vol}([U])\mathrm{vol}([T])/(\mathrm{vol}(K_f)\kappa_T^2)$, $\kappa_T=\mathrm{vol}(K_T)/\#\Gamma_T$, $\Pi_D=\prod_\tau D_\tau!\binom{D_\tau+M-1}{M-1}$, $\Mk=\prod_{v\in S_m}q_v^{-M}/(q_v-1)$ and $P(\nu)$ an Euler product. The jet norm $\sum_\omega|\partial_\omega G(0)|^2$ is invariant under block-permuting unitary changes of variable (degrees permuted).

For the main pair $(0,z)$ let $D_\tau=w_j(\tau)-n'-z$, $\lambda=\nu_0^{-1}u^{-z}$, $c=a_*/\Omega_0$ with $a_*^2=2\pi/\sqrt d$. For $\xi\in\TW$ let $\cD(\xi)$ have $S_m=S$, $x_v=e_1$, $\nu=\lambda\xi^{-1}$, principal level at $S$, $K_T=K_S$, and at $v\in Q$ the factor $\xi_v(X_{13})$ on integral columns with unit thirteenth coordinate, level $J_v$ fixing the thirteenth covector line mod $\varpi_v$, and $\chi_K(k)=\xi_v(k_{13,13})^{-1}$. Its lift is $\phi_\xi(y)_\omega=\sum_{s\in R}\mu(s)C_\Theta^{-1}\Theta(\zeta_\omega(c\zeta)\otimes\Omega(ys^{-1})h_0)$, of norm $\|\phi_\xi\|^2=\sum_yw_y\sum_\omega|\phi_\xi(y)_\omega|^2$.

\begin{proposition}[The main-pair lift]\label{ch8:prop-fock}
$\phi_\xi=A$, so $\|\phi_\xi\|^2>0$ is the class norm of $\cD(\xi)$, and $\rho_{(0,z)}(\xi)=M_Q^{-(2z-1)}\|\phi_\xi\|^2/\|\phi_1\|^2$ with $M_Q=\prod_{v\in Q}q_v$.
\end{proposition}

\begin{proof}[Sketch of proof]
At a split place $\Omega_v(t^{-1})$ multiplies by $\upsilon_v(t)^M|t|^{M/2}$, so $a_v=u_v^z$ and $a_v\nu_v=\eta_{0,v}$; the other conditions are direct, and $\phi_\xi=A$ since pairing a monomial with a Taylor series is a derivative. In the ratio only $Q$ and split Euler factors differ. At $v\in Q$ the overlaps $1-q_v^{-1}$, $(1-q_v^{-M})/|1-\beta^\flat_vq_v^{-z}|^2$ and the index $(q_v^M-1)/(q_v-1)$ of $J_v$ give $q_v^{M-1}|1-\beta^\flat_vq_v^{-z}|^2$; elsewhere the Euler factors give $|1-\beta_vq_v^{-z}|^{-2}$, $\beta_v=(a_v\nu_v)(\varpi_v)$. So the ratio is $M_Q^{M-1}L_0(z,\xi)/L_0(z,1)>0$.
\end{proof}

\subsection*{The class norm under Galois}

Fix $\sigma\in\mathrm{Aut}(\C/K)$, $\sigma_1=\sigma$, $\sigma_2=\mathrm C\sigma\mathrm C$. Galois transport of the moved vacua (Chapter~4; Theorems~\ref{ch2:thm-conjugate-period}, \ref{ch2:thm-CM-translate-conjugation}) gives the scale $c'=a_*/\Omega'$ of the conjugate lattice; $B\in\GL_J(E)$ with $B^\dagger B\in\Q_{>0}$; an integral unit idele $u$ with $u\bar u=\chi_\sigma^{-1}$ ($\chi_\sigma$ the action on roots of unity); unitary $b_1=B^{-1}t_1u\in U_f$; a unitary $U_1$ permuting blocks by $\pi\in\mathrm{Sym}(\Phi)$; the $\sigma$-semilinear $S$ with $S(\rho_xv)=\rho_{u^{-1}x}v$; $a_1,a_2\ne0$; and a root-of-unity character $\delta_1$ of norm-one finite ideles with $\delta_1(t/\bar t)=\sigma(\xi_E(I(t)))/\xi_E(I(t))$, such that
\begin{equation}\label{ch8:eq-transport}
 [\sigma\Tay(F_g(h;cz))](U_1z)=\delta_1(\det g)^{-1}a_1\Tay(F_{b_1g}(S(h);c'z)).
\end{equation}
It gives $|\sigma(\cN)|=|a_1a_2|\widetilde\cN$ ($\widetilde\cN$ the transported class norm) if the summands of $A(y)_\omega$ depend only on $sT(F)K_T$ and $h_0$ is a combination of the $\rho_xv$ whose coefficients are rational multiples of roots of unity; $|a_1a_2|$ takes finitely many values and $\log(|a_1a_2|\|V_0\|^2)$ has nonnegative mean over embeddings fixing $K$ ($\|V_0\|^2$ the cell norm of the reference vacuum).

At a mark write $W\otimes F_v=F_v^J\times F_v^J$; for $x\in X_m=\prod_{v\in S_m}(\cO_v/\varpi_v)^J$ let $e(x)$ have factor $1_{x_v+\varpi_v\cO_v^J}$ at the marks and that of $h_0$ elsewhere, and for $b\in\prod\varpi_v^{-1}\cO_v^J$ let $b^\sharp=(0,b_v)_v$. Condition (M) is: $v=\sum_xe(x)$, $\rho_{b^\sharp}e(x)=\psi(x\cdot b)e(x)$ with $\sigma\circ\psi=\psi(\chi_\sigma\,\cdot)$, and $h_0=e(x^0)$.

\begin{theorem}[Mean size of the class norm]\label{ch8:thm-mean}
Let a Fock-lift datum without twist marks satisfy \textup{(M)}, with $c=a_*/\Omega_0$ and all conjugates of the values of $\mu$ of modulus one. Then $\cN$ is algebraic and, with $\lambda_\Theta=-\log(|C_\Theta|^2\|V_0\|^2)$ and $\ell_d$ as in \eqref{ch2:eq-common-area},
\[
 m(\cN)\ge\log\Cst+\lambda_\Theta+\log\Mk-2f+\sum_\tau\Bigl[\log D_\tau!+D_\tau\Bigl(\log\tfrac{\sqrt d}{2\pi}-\ell_d\Bigr)\Bigr],
\]
where $\Cst=(\sum_yw_y)\#R\,\#\Gamma_T/\mathrm{vol}(K_T)$. Hence, with $\stf(t)=\log t!+t(\log(g\,\mathrm{rd}_E/2\pi)-\ell_d)$ and $I\ge1$, the constant family $I(g\beta\bar\beta)^{|D|}\cN$ has height at most $B_0-\St$ whenever $\St-B_0<\sum_\tau\stf(D_\tau)+\log(I\Cst)+\lambda_\Theta+\log\Mk-2f$.
\end{theorem}

\begin{proof}
\emph{Step 1.} Applying \eqref{ch8:eq-transport} to $(g,\Omega(k)h)$ and $(gk,h)$ and using injectivity of $F_0$ gives $S\Omega(k)=\delta_1(\det k)^{-1}\Omega(k)S$. Put $f_{y,\omega}(s)=\mu(s)\partial_\omega[F_{ys^{-1}}(h_0;c\cdot)](0)$, $\mu'=(\sigma\circ\mu)\delta_1^M$, $h'_0=S(h_0)$, $G_{y,s}(z)=\mu'(s)F_{b_1ys^{-1}}(h'_0;c'z)$. As $\det s^{-1}=s^{-M}$,
\begin{equation}\label{ch8:eq-jet-transport}
 \sigma(f_{y,\omega}(s))=a_1\delta_1(\det y)^{-1}\partial_\omega[G_{y,s}(U_1^{-1}\cdot)](0).
\end{equation}

\emph{Step 2.} For $x\in T(F)$, $\omega(1,x^{-1})$-invariance of $\Theta$ gives $\Theta(P\otimes\Omega(x_f^{-1})w)=\nu_\infty(x_\infty)\Theta(P\otimes w)$ in degree $D$, so $f_{y,\omega}(sx_f)=\nu(x)f_{y,\omega}(s)=f_{y,\omega}(s)$; $K_T$-invariance is the level condition. By (M) and orthogonality of characters of $\prod\varpi_v^{-1}\cO_v^J/\cO_v^J$,
\begin{equation}\label{ch8:eq-marks}
 \textstyle\sum_b\psi(-x^1\cdot b)\rho_{b^\sharp}v=\#X_m\cdot e(x^1),
\end{equation}
and moving $b^\sharp$ to rational points expands $h_0=e(x^0)$ as required. So $|\sigma(\cN)|=|a_1a_2|\widetilde\cN$.

\emph{Step 3.} Applying $S$ to \eqref{ch8:eq-marks} and substituting $b=u_{\bar w}b'$ gives $h'_0=e(x')$, $x'_v=\chi_\sigma u_{v,\bar w}x^0_v$, again primitive.

\emph{Step 4.} On the open compact $\mathfrak K\subset T_f$ equal to $1+\varpi_v\cO_v$ at the marks and maximal elsewhere, $h_0$, $h'_0$ are $\Omega(k^{-1})$-eigenvectors with equal eigenvalue, and $\delta_1=1$ there ($k=t/\bar t$, $I(t)$ inert, $\xi_E$ rational by Lemma~\ref{ch3:lem-splitting-character}); with Step~1, $\mu'=\mu$ on $\mathfrak K$, so $\mu'$ is continuous. For $x\in T(F)$ the degree-$D$ jets of $(G_{y,sx_f}-G_{y,s})\circ U_1^{-1}$ vanish by \eqref{ch8:eq-jet-transport} and Step~2, hence by block invariance the degree-$D'$ jets of $G_{y,sx_f}-G_{y,s}$, $D'=D\circ\pi^{-1}$; as $\cN>0$ some jet is nonzero, giving $\mu'(x_f)=e_{D'}(x_\infty)$ (the real character of degree $D'$), so a unique $\nu'$ trivial on $T(F)$ has $\nu'_f=\mu'$ and real action of degree $D'$.

\emph{Step 5.} With $\chi'_K=(\delta_1\circ\det)\cdot(\sigma\circ\chi_K)$, Step~1 gives the level conditions for $h'_0$; since $\gamma\mapsto B^{-1}\gamma B$ preserves $U(F)$, $b_1Y$ represents the classes with the same stabiliser orders. So the transported data form a datum with class norm $\widetilde\cN$, and \eqref{ch8:eq-classnorm} applies with $c'^2=\pi/\mathrm{area}(\Lambda')=|\sigma(u_d)|^2\sqrt d/(2\pi e^{\ell_d})$ by \eqref{ch2:eq-common-area}, $u_d$ the unit there:
\[
 \log|\sigma(\cN)|=\log(|a_1a_2|\|V_0\|^2)+\lambda_\Theta+\log\Cst+|D|\log|\sigma(u_d)|^2+|D|\Bigl(\log\tfrac{\sqrt d}{2\pi}-\ell_d\Bigr)+\log(\Pi_D\Mk P(\nu')).
\]

\emph{Step 6.} The right side is bounded in $\sigma$, so $\cN$ is algebraic (a transcendental number has unbounded conjugates). Averaging over $K$-embeddings gives $m(\cN)$: the first term has nonnegative mean, the unit $u_d$ contributes zero, $\log\Pi_D\ge\sum\log D_\tau!$, $\log P(\nu')\ge-2f$.

\emph{Step 7.} $m(I(g\beta\bar\beta)^{|D|})=\log I+|D|\log(g\,\mathrm{rd}_E/\sqrt d)$; adding gives the height claim. Finally $\mathrm{vol}([U])=\mathrm{vol}(K_f)\sum_yw_y$ and $\mathrm{vol}([T])=\#R\,\kappa_T$.
\end{proof}

\subsection*{The point pairing and the jets}

On $\Un(2z)$ use blocks of ranks $12,4,4,2z-20$. Let $C=T(F)\backslash T_f/K_S$, $\Ncl=\#C$, $G_*=\#\GL_{4f(k+m(t+1))}(\mathbb F_3)$, $d_h=g^{2fh}$. For $\eta\in\widehat C$ let $\phi_{h,\eta}$ be the unaveraged sum over $C$ of the degree-zero kernels on $\Un(h)$ with multiplier $\eta$, first residue column at $S$, vacuum elsewhere; put $B_3(\eta)=G_*d_4^2\|\phi_{4,\eta^{-1}}\|^2$, $B_4(\eta)=G_*d_{2z-20}^2\|\phi_{2z-20,\eta^{-1}}\|^2$, and $B_2(\xi)=G_*d_4^2M_Q^{-3}\|\phi^{\rm bl}_{2,\xi}\|^2$ with multiplier $\chi^{-1}\xi^{-1}$, weighted first coordinate and projective level at $Q$. As in Proposition~\ref{ch8:prop-fock}, in rank four,
\[
 \rho_2(\xi):=B_2(\xi)/B_2(1)=|L(2,\mathrm{BC}(u^2\chi^{-1}\xi^{-1}))|/|L(2,\mathrm{BC}(u^2\chi^{-1}))|>0 .
\]
Put $J^\sharp=(\bar\alpha\beta)^{|D|}$ and $\phi^\sharp_\xi=J^\sharp\phi_\xi$.

\begin{proposition}[Four-block point pairing]\label{ch8:prop-pairing}
Let $x_0$ be first-block residue columns at the marks, $\alpha$ a first-block multi-index of degrees $D$, $T_\alpha=\prod_\tau D_\tau!/\prod_{\tau,l}\alpha_{\tau,l}!$, and $R(s)$ the rank-twelve theta sum at the identity with columns $x_0$, the scaled monomial $\alpha$ and multiplier $\lambda_f\chi$. For $A,B\in\widehat C$ there is an explicit point sum $\Xi$, integral away from $M_Q$, with
\[
 \langle\Xi,\phi^\sharp_\xi\rangle=\Ncl^{-3}J^\sharp T_\alpha B_2(\xi)B_3(A)B_4(B)\textstyle\sum_{s\in C}(AB)(s)R(s).
\]
\end{proposition}

\begin{proof}[Sketch of proof]
With $P$ swapping the first coordinates of blocks one and two, $P^{-1}(1+(Py-e_1)e_1^{\mathsf T})$ is lower unitriangular, giving an integral $k_0$ with $k_0e_1=y=(x_0,e_1,e_1,e_1)$; pullback by $k_0$ splits the large residue indicator into four. At $\diag(1,y_2,y_3,y_4)k_0$ the theta sum factors as $T_\alpha R(s)\prod_bK_b(s)(y_b)$. Central translation sends $K_b(s)$ to $K_b(ts)$, so $\langle\phi_b,K_b(s)\rangle=\|\phi_b\|^2/\Ncl$. Weight delta forms by $G_*d_{h_b}^2M_b^{1-h_b}\phi_b(y_b)/\#\Gamma_{y_b}$ and trace the level character.
\end{proof}

Let $T_b$ be the sparse set of Corollary~\ref{ch3:cor-sparse-scales}, $\kappa_i=b$ on $T_b$, $\kappa_i=xb/x_1$ otherwise ($i\in(\Z/q_1)^\times$), and $S_p=0$ for split $p$, $S_p=\sum_i\sum_{e\ \mathrm{odd}}(\kappa_i/p^e-\kappa_{-p^ei})_+$ for inert $p$, $S_d=\frac12\sum_i\sum_{e\ge1}(\kappa_i/d^e-\kappa_{-d^ei})_+$.

\begin{proposition}[Attainment at the two-scale weights]\label{ch8:prop-attain}
Let $\kappa_i\le l_i\le\kappa_i+x^{42}$, $N_0=\lceil6b/k\rceil$, $H=\prod_i(\prod_{l\le N_0}(\max(l_i-N_0,0)+l))^2$. For each frame of Theorem~\ref{ch2:thm-attain-twelve} and $p$-adic embedding there are twelve multi-indices summing to $l$ and corrections $\sum h_r\le\sum l_i$ with $v((\prod_il_i!)\mathcal B)\le S_p+v(H)$. Moreover $\log H\le2fN_0\log(2b+N_0)$ and $2\sum_PS_p\log p\le\PS:=6\#T_bbx^{\epsilon/3}$.
\end{proposition}

\begin{proof}[Sketch of proof]
Split primes need only Lemma~\ref{ch2:thm-attain-six}, and each factor of $H$ is divisible by $N_0!$. For inert $p>k$ use Theorem~\ref{ch2:thm-attain-twelve} along $i\mapsto-pi$, $j_i=\min(t_i,l_{-pi})$, $t_i=\lfloor\max(l_i-N_0,0)/p\rfloor$; counting multiples gives $v(l_i!)\le2v(B_i)+t_i$ and $t_i-j_i\le(\kappa_i/p-\kappa_{-pi})_+$. For $p\le k$ and $d$ use edges $i\to-p^ei$ in $T_b$ with $2e<l_0$: sparseness forbids shared starts, ends and chains, and the excess over $S_p$ is at most $3b/(kp)\le\lfloor N_0/p\rfloor\le v(B_i)$. The losses vanish for $p\ge x_1/x$ and are at most $\#T_bbp/(p^2-1)$ below.
\end{proof}

For the level frame, $l_i=D_i$ and a reference vacuum normalised by an algebraic integer $C_0\ne0$ of polynomial size, this gives at each $\sigma$ data $x_0,\alpha$ with $v_\sigma(J^\sharp T_\alpha R(1))\le S_p+v_\sigma(Hg^{12f}C_0)$. As $\sum_{\eta\in\widehat C}\sum_s\eta(s)R(s)=\Ncl R(1)$, choosing $A,B$ gives point sums $\Xi_\iota,\Xi'_\iota$ (at $i$ and $i\circ\mathrm C$) and one witness $V_*=B_2(1)(\prod_\eta B_3(\eta)B_4(\eta))^{1/\#\widehat C}Hg^{12f}C_0$, with $|\sigma(V_*)|\le e^{B_0}$, $|V_*|_\iota\le\ell^{S_\ell}|\Ncl^2a_\iota/\rho_2(\xi_\iota)|_\iota$ for $a_\iota=\langle\Xi_\iota,\phi^\sharp\rangle$, and likewise for $\bar V_*$ and $a'_\iota=\overline{\langle\Xi'_\iota,\phi^\sharp\rangle}$.

\subsection*{The congruence input and the main ratios}

\begin{proposition}[The congruence input]\label{ch8:prop-congruence}
With $n(\xi)=\|\phi^\sharp_\xi\|^2$ there are $g_\ell\ge0$ with $|\Ncl a_\iota a'_\iota/n(\xi_\iota)|_\iota\le\ell^{g_\ell}$ for all $\iota$ and $\sum_Pg_\ell\log\ell\le B_0$ for all finite $P$.
\end{proposition}

\begin{proof}[Sketch of proof]
Let $\ell\nmid p_0p_1$, $p_*=p_0$. The sources, avatars $\rho'$ of $y\mapsto\nu_0(y/\bar y)^{-1}\|y\|^{1-z}$, are de Rham above $\ell$ with all finite-order twists, by Sen's theorem (Fontaine--Ouyang, \emph{Theory of $p$-adic Galois representations}, \S8) and Serre, \emph{Abelian $\ell$-adic representations}, Ch.~II\citeneeded{Fontaine--Ouyang \S8; Serre, Abelian l-adic representations, Ch.~II}. The lift is a Hecke eigenvector of lift-datum shape, with normalising character the avatar of $\upsilon^{-1}\|\cdot\|^{-1/2}$ and main block $\psi\rho'$; after the swap $\pi_Q$ of coordinates $1,13$ at $Q$ its level character is the residue character $\bar x\mapsto\xi_v(x)^{-1}$ of the auxiliary system, giving a congruence datum for the rank-one pair (Proposition~\ref{ch8:prop-admissible}, Theorem~\ref{ch8:thm-top}). With $y=e_SR(\pi_Q)\Xi_\iota$, $y'=e_SR(\pi_Q)\Xi'_\iota$ ($e_S$ the first-line projector), impostors pair to zero with $\Xi'_\iota$, eigenspaces are orthogonal, and $\langle y,\mathrm{pr}_Ly'\rangle=a_\iota a'_\iota/n(\xi)$. Theorem~\ref{ch8:thm-denominator} with $D=1$ and $N=\#\mathrm{Cl}_Z[K_S:J]\#\GL_{4fz}(\mathbb F_3)^2$ gives $g_\ell=\max(0,A^1_\ell+v_\ell(N))$; the budget of Theorem~\ref{ch8:thm-budget} is at most $B_0/8$, and $\log N\le3B_0/4+o(B_0)$ since $[Z_1:Z_J]\le g^f$, $[K_S:J]\le g^{4fz^2}$. For $\ell\mid p_0p_1$ take $p_*$ the other prime and the marks not above $\ell$.
\end{proof}

\begin{theorem}[Heights of the main ratios]\label{ch8:thm-mainratios}
Let $\St=\sum_\tau\stf(\kappa(\tau))$ and $U=\St-\PS$. For every $c\in A$ the family $\iota\mapsto\rho_c(\xi_\iota)^{-1}$ has height at most $6B_0-U$, and $\iota\mapsto G(1)/G(\xi_\iota)$ has height at most $k(7B_0-U)$.
\end{theorem}

\begin{proof}
Take for $S$ the halves dividing $\bar\alpha$; then the kernels of Proposition~\ref{ch8:prop-pairing} are those of $\cD(\xi)$, $\phi^\sharp_\xi=J^\sharp\phi_\xi$, and $n(\xi)=(g\beta\bar\beta)^{|D|}\|\phi_\xi\|^2$ since $|\bar\alpha|^2=g$. We check Proposition~\ref{ch8:prop-bookkeeping}(a) with $X=\Xr$, $N=\Ncl$, $F_\ell=S_\ell$, $\rho=\rho_c$, $V=V_*$.
(i) Theorem~\ref{ch8:thm-mean} applies to $\cD(1)$ with $I=1$. As $w_j=\kappa+(2j+1)r^8$, $D_\tau\ge\kappa(\tau)$, and $\stf$ increases there since $g\ge b^{20}$; principal level at an odd split place makes the $\Gamma_y$ trivial, so $\Cst\ge1$; $\lambda_\Theta\ge0$; and $2f-\log\Mk\le f(2z+1)\log g<B_0$. (ii) $\rho_2(\xi_\iota)$ is the ratio $R$ for $u^2\chi^{-1}$, $n=2$, $a'=-j$. (iii) is Proposition~\ref{ch8:prop-fock}, $M_Q$ being prime to $\ell$. (iv), (v) are the witness bounds after Proposition~\ref{ch8:prop-attain}, and (vi) is Proposition~\ref{ch8:prop-congruence}. So every main ratio has height at most $6B_0-U$; Proposition~\ref{ch8:prop-product} concludes.
\end{proof}

\section{The bideterminant model, the comparison table and the separation engine}\label{ch8:sec-table}
\providecommand{\Hk}{\mathrm{Hk}}
\providecommand{\Car}{\mathrm{Car}}
\providecommand{\Dt}{\mathrm{Dt}}
\providecommand{\kp}{\mathrm{kp}}
\providecommand{\Wt}{\mathrm{Wt}}

Sections~\ref{ch8:sec-lifts} and~\ref{ch8:sec-rankone} supply the $p$-adic bound, testedness and the height bound of Theorem~\ref{ch8:thm-reduction} once a table of test vectors is given in a model with a $\Qb$-structure and integral test sets. This section builds that table at depth one and derives Theorem~\ref{ch3:thm-C} from a single separation package; in the Weyl normalisation every remaining size is of order $mfb\cL$ against budgets of order $mfb\cL^3$.

\subsection{The model hypothesis for the actual lifts}
The bideterminant model realises the comparison lift as $u_\xi\colon\mathcal G_j\to V_\xi=\mathrm{Alg}^{\nu_\xi}(J'_\xi,\tau')$, with $\tau'$ acting on the distinguished summand $\Wt_0$ of the bideterminant module $\Wt$; a class $[w]$ corresponds to the real datum $P_wG$, $P_w=\sum_T\overline{w_T}B_T$. Chapter~7 used it under a hypothesis (M1): integrability and exchange of the functionals $\ell_F[\Phi]$, Harish-Chandra's conditions at each real place, continuity, and a top vector $e\in\Wt_0$; then the two models have proportional Gram forms (Proposition~\ref{ch7:scalar-gram}).

At a real place $\alpha$, with source $\Un(p,q)$ (columns $C_+$, $C_-$) and target $\Un(n)$, the Heisenberg law of the actual real model is $-\Imag(\delta)B/2$, of negative orientation. So a unitary $\bar B_\alpha$ carries the conjugate Bargmann--Fock model (letters $\overline X_{a,c}$ on $C_+$, $X_{a,c}$ on $C_-$) onto it, intertwining the Weil representations up to a character: the actual model \emph{is} the Fock model for the swapped partition $(C_-,C_+)$. Each creation variable then acts as $-\sqrt{2\pi}$ times a swapped letter, so products of minors in creation variables are swapped bideterminant data, up to one scalar per degree.

\begin{proposition}[The model hypothesis for the actual lifts]\label{ch8:prop-M1}
Read the bideterminant model with the swapped partitions, the leading-minor column shape, the full Schwartz space $\mathcal S(X_\infty)$ as space of real data, and $e=[e_{T_0}]/\|[e_{T_0}]\|$ the normalised split class. Then for every row $j$ and every $\xi\in\cT$: \textup{(M1)} holds; $\hat P\Phi_B\in\mathcal S(X_\infty)$ for the polynomial Gaussian datum $\Phi_B$ and the product $\hat P$ of the real projectors; and the quotient measure of the functionals is a constant $c_\mu>0$, independent of $\xi$, times that of the doubling formula. Hence the Gram forms of the two models are proportional, with a constant independent of $\xi$.
\end{proposition}

\begin{proof}[Sketch]
As $H_\infty$ is compact, good forms decay rapidly (Lemma~\ref{ch7:source-exchange}) while theta kernels of Schwartz data grow polynomially, which gives integrability; $\ell_F[\Phi]$ depends only on $\hat P\Phi$ since the real projector reproduces $F$. The model half of Harish-Chandra's conditions is the swap. The source half (Schur orthogonality, irreducibility, finite $K$-multiplicities, analytic $K$-finite vectors) holds for every discrete series of $\Un(p,q)$, its conjugate and its twists by unitary characters of $\det$, by Harish-Chandra's orthogonality and admissibility theorems (A.~W.~Knapp, \emph{Representation Theory of Semisimple Groups}, Ch.~IX, Thm.~9.6 and Ch.~VIII, Thm.~8.1)\cite{Kn86}. The row weight of $T_0$ is attained by $T_0$ alone, so its weight space in $\Wt$ is a line and $e$ is a top vector. Next, $P_\alpha v_\alpha$ is the integral over the compact $H_\alpha$ of a continuous map into the Fr\'echet space $\mathcal S(X_\alpha)$ \cite{Weil64}. Finally two Haar measures differ by a constant independent of $\xi$.
\end{proof}

\subsection{Normalisation of the base actions}
Let $(S,D)$ be a pair of nondegenerate Hermitian $E$-spaces with diagonal $\pm1$ integral bases, of signatures $(p_S,q_S)$, $(p_D,q_D)$ and with unimodular spans, and give it the base action of Chapter~4 with trivial twists. At a real place $v$ the compact block group $K_v$ acts on the vacuum line by a character $\chi_\omega$; the \emph{vacuum normalisation} asserts $\chi_\omega=\chi^K_v$, where $\chi^K_v(g,h)=\det(g_+)^{q_D}\det(g_-)^{p_D}\det(h_+)^{-q_S}\det(h_-)^{-p_S}$.

\begin{proposition}[Hyperbolic-line normalisation]\label{ch8:prop-norm}
Let $v$ be a real place.
\begin{enumerate}
\item $\Tr_{E/F}(\cO_E)=\cO_F$. If $s_\pm$ are basis vectors of $S$ of norms $\pm1$ and $\Tr z=1$, $z\in\cO_E$, then $a=s_++s_-$ and $b=zs_++(z-1)s_-$ satisfy $h(a,a)=h(b,b)=0$, $h(a,b)=1$ and $\cO_Ea\oplus\cO_Eb=\cO_Es_+\oplus\cO_Es_-$.
\item If $S$ is indefinite, then in the mixed model along this frame $\omega_v(z^S(\zeta),1)=\zeta^{p_D+q_D}R_\zeta$ for $|\zeta|=1$, where $z^S(\zeta)$ is the scalar $\zeta$ on $Ea\oplus Eb$ and $R_\zeta f(P,s_0)=f(\zeta P,s_0)$, and symmetrically for an indefinite target.
\item The vacuum normalisation holds for every pair at every real place. Hence $\omega_v(k)(F\cdot\mathrm{vac})=\chi^K_v(k)(k\star F)\cdot\mathrm{vac}$ for $k\in K_v$ and polynomials $F$ in the creation variables.
\end{enumerate}
\end{proposition}

\begin{proof}[Sketch]
(1) The trace is locally onto, as no finite place ramifies; and $h(b,b)=\Nm z-\Nm(z-1)=\Tr z-1=0$, and the transition matrix has determinant $-1$. (2) Rational invariance of theta summation forces a global Levi law for the mixed model of an isotropic line. At the idele $B$ equal to $\zeta$ at $v$ and $1$ elsewhere it reads $\omega(m(B,1),1)=\upsilon(\det B)^{\dim D}T$, $T$ the substitution $P\mapsto PB$; as $\upsilon_v(\zeta)=\zeta$ and the model is a restricted tensor product, this localises at $v$. (3) An $\mathfrak{su}(1,1)$ commutator in the metaplectic Lie algebra fixes the differences of the vacuum exponents of any oscillator; the central sums follow from (2), the vacuum being a rotation-invariant Gaussian in the plane positions. A definite space is first enlarged by a hyperbolic plane (diagonal basis $a+zb$, $a-\bar zb$).
\end{proof}

Thus the real-model descriptions of Chapters~6 and~7 hold for every pair, and one design serves every twist at once.

\subsection{The comparison table and its integrality}
\paragraph{The data.} Fix a row $j$. The source $W_j$ has $r_+=k-1+j$ positive basis vectors $b_0,\dots,b_{r_+-1}$, by decreasing degree, and $q_j=m-j$ negative ones $b^-_c$. The column integral of Theorem~\ref{ch7:glue} has source $I\oplus W_j\oplus W_c$, with $I$ definite of rank $3m$ and $W_c=W_c^\oplus\oplus W_c^-$, $W_c^\oplus$ definite of rank $9m+1-j$. The target $T=V''\oplus V^\circ$ has $\dim V''=r+9m+1$ and $n^\circ=5r-9m-1\ge4r$ for $x$ large.

For finite points $g$ of $\Un(W_c)$ and $x$ of $\Un(V'')$ let $\Psi_{\xi,s}(g;x)$ be the theta integral over the $I$- and $W_c$-blocks of the stacked datum, and $\Phi''(g;x)=\sum_s\Psi_{\xi,s}(g;x)x_{j,s}$ with $x_{j,s}$ its $W_j$-factors. The frames have traces on the positive columns of $W_j$ the initial segments $\{b_0,\dots,b_{k-2+a}\}$, so each $x_{j,s}$ is a product of minors with the comparison column degrees. The first factors satisfy $\omega^{\rm base}_\infty(1,r_\infty)\Phi''(g;x)=\prod_v\det(r_v)^{\mu_v-n_3/2}\Phi''(g;r_fx)$ for $r\in\Un(V'')(F)$. Their theta values are factorial Fock jets, since products of minors go to Fock polynomials up to one scalar per degree; by Lemmas~\ref{ch2:prop-Hurwitz-theta} and~\ref{ch2:thm-uniform-translate-denominator} there are $c''\ne0$ and an integer $D_{\rm fix}\ge1$, independent of the twist and the points, such that
\begin{equation}\label{ch8:eq-first-int}
D_{\rm fix}\,c''\,\Psi_{\xi,s}(g;x)\ \text{is integral above }\ell
\end{equation}
when $g,x$ are integral above $\ell$ and no auxiliary mark of $\xi$ lies above $\ell$.

The lowest type of $\pi_j$ has steps $\Delta-1$ on the negative coordinates, where the column factors have constant weight; the outer pair $(W_j,V^\circ)$ carries the difference. Its data form the lattice $N_\Z$ of products of minors, in the variables of $(W_j,V^\circ)$, on final segments of $(b^-_c)$: $\Delta'$ columns on all of them and $\Delta-1$ on $\{b^-_c,\dots\}$ for $1\le c<q_j$. If $\mathsf F$ is the Fock Gram matrix of a $\Z$-basis $(b_\beta)$ and $H$ the squared norm of the leading product, then $H\mathsf F^{-1}$ is integral and $\log H\le3\sum_vD_v\log D_v$, $D_v\le2m^2r^8$.

The index set $\mathcal I$ is a disjoint union of blocks $b=(i,o)$, indexed by $(b_\beta)$: $i$ runs over points $g_i$ of the definite block, $o$ over all classes of $\Un(V^\circ)(F)\backslash\Un(V^\circ)(\mathbb A_{F,f})/K^\circ$. Then $G_{\mathcal I}=\bigoplus_b\#\Gamma_o\mathsf F$, and $M:=\#\GL_{2fn^\circ}(\mathbb F_3)H$ makes each $M(\#\Gamma_o)^{-1}\mathsf F^{-1}$ integral. The translates $y_l$ of Proposition~\ref{ch7:pairing} have root-of-unity coefficients $c_l$, and $\kappa(x,o)=\gamma_\xi(\det x)u^{m-j}(\det x\det o)^{-1}$.

Finally there are a conjugate-linear map $\varphi\mapsto w(\varphi)$ from split polynomial data to $\C^{\rm Tab}$ and $\kappa_D\ne0$ with
\begin{equation}\label{ch8:eq-dict}
\int_{[\Un(W_j)]}F(g)T_{\varphi,x}(g)\,dg=\kappa_D\,\ell_F[P_{w(\varphi)}G](x)\qquad(F\in\mathcal G_j),
\end{equation}
$T_{\varphi,x}$ the kernel of Lemma~\ref{ch7:source-exchange}, such that $[w(\cdot)]$ intertwines the real target actions with $\tau'$ and $w(x_{j,s}\otimes b_\beta\mathrm{vac})$ is integral and supported on split fillings. It exists because products of minors in creation variables are swapped bideterminant data; being archimedean, it depends on no twist and no finite datum.

\paragraph{The test vectors.} Put $\Dt(\varphi)=[w(\varphi)]$, $D_{o,\beta}(x)=\kappa(x,o)\Phi''(g_i;x)\otimes b_\beta\mathrm{vac}$ and, for $t=(i,o,\beta)$,
\[
X_\theta(t)=\sum_l\sum_{x\in X_1}\frac{M_N}{\#\Gamma_x}\overline{c_l}\,\delta^{\nu}_{(x\times o)y_l,\Dt(c''D_{o,\beta}(x))},\qquad\Xi_\theta(z)=\sum_tz_t\varepsilon_\theta(t)X_\theta(t),
\]
where $X_1$ represents the classes of $\Un(V'')$ at the level of Proposition~\ref{ch7:pairing}, $M_N=\#\GL_{2f\dim V''}(\mathbb F_3)$, so that $M_N/\#\Gamma_x\in\Z$, and $\varepsilon_\theta(t)=\theta(\det g_i)^j$.

\begin{theorem}[Integrality of the comparison table]\label{ch8:thm-table}
Fix $j$, $\iota=(\ell,i)$, $\theta=\theta_\iota$, $\xi=\theta^j$. Assume that the $g_i$ stabilise the unit lattices at every finite place and that no auxiliary mark of $\theta$ lies above $\ell$. Put $\lambda=M_N\mathrm{mass}(K_{\max})\overline{c''}/\overline{\kappa_D}$ and ${\kp}^V_\theta=\kp_\theta/\bar\lambda$, with $\kp_\theta$ as in Theorem~\ref{ch7:full-table}.
\begin{enumerate}
\item $\lambda\ne0$ is independent of $\theta$, and $X_\theta(t)$ is unchanged if each $x$ is replaced by $r_{x,f}x$, $r_x\in\Un(V'')(F)$.
\item $\overline{{\kp}^V_\theta}\langle u_\xi(F),\Xi_\theta(z)\rangle=\mathsf B_{\rm pair}(F,z)$ for $F\in\mathcal G_j$, with $\mathsf B_{\rm pair}$ as in Proposition~\ref{ch7:pairing}; and $|{\kp}^V_1/{\kp}^V_\theta|=|\kp_1/\kp_\theta|$.
\item $\Xi_\theta(e_t)\in V_{\xi,\Qb}$ for every $t$.
\item If $\mathsf A$ is the matrix of coordinates, in the integral basis of $\Wt_0$, of the values of the $\Xi_\theta(e_t)$ at class representatives integral above $\ell$, then $D_{\rm fix}^2M\mathsf AG_{\mathcal I}^{-1}\mathsf A^*$ is $i$-integral.
\end{enumerate}
\end{theorem}

\begin{proof}
\emph{Step 1.} For $q\in\Un(T)(F)$, $\delta^\nu_{q_fx_0,\tau'(q_\infty)w}=\delta^\nu_{x_0,w}$: substitute $\delta=\delta'q^{-1}$ in the defining sum over $\delta\in\Un(T)(F)$.

\emph{Step 2.} The characters $\gamma_\xi,u$ are trivial on rational points and $\gamma_{\xi,v}(z)=z^{n_3/2-\mu_v}$ on the circle, so for $r\in\Un(V'')(F)$, $s\in\Un(V^\circ)(F)$,
$\kappa(r_fx,s_fo)=\kappa(x,o)\prod_v\det(r_v)^{\mu_v-n_3/2}u^{m-j}_\infty(\det r_\infty\det s_\infty)$.
Write $\omega^{\rm base}_\infty(1,s)b_\beta\mathrm{vac}=\sum_\alpha U(s)_{\alpha\beta}b_\alpha\mathrm{vac}$. With the equivariance of $\Phi''$, the real action of $r\times s$ sends $c''D_{o,\beta}(x)$ to $\sum_\alpha U(s_\infty)_{\alpha\beta}c''D_{s_fo,\alpha}(r_fx)$. Equivariance and conjugate-linearity of the dictionary and Step~1 give
\begin{equation}\label{ch8:eq-shift}
\delta^\nu_{(x\times o)y_l,\Dt(c''D_{o,\beta}(x))}=\sum_\alpha\overline{U(s_\infty)_{\alpha\beta}}\,\delta^\nu_{(r_fx\times s_fo)y_l,\Dt(c''D_{s_fo,\alpha}(r_fx))}.
\end{equation}
For $s=1$ the term of $x$ equals that of $r_fx$, which has the same class and $\Gamma_{r_fx}=r\Gamma_xr^{-1}$. This proves (1).

\emph{Step 3.} Fix $x_0=(x\times o)y_l$ and $\varphi=D_{o,\beta}(x)$. As $w(c''\varphi)$ is split, $\Dt(c''\varphi)\in\Wt_0$ without projection. Lemma~\ref{ch7:point-vector} and \eqref{ch8:eq-dict}, with $P_{w(c\varphi)}=cP_{w(\varphi)}$, give
\[
\langle u_\xi(F),\delta^\nu_{x_0,\Dt(c''\varphi)}\rangle=\overline{c''\ell_F[P_{w(\varphi)}G](x_0)}=\frac{\overline{c''}}{\overline{\kappa_D}}\,\overline{\textstyle\int F\,T_{\varphi,x_0}},
\]
which by the same lemma is $\overline{c''}/\overline{\kappa_D}$ times the pairing of the algebraic-form realisation $A_\theta(F)$ with the delta form at the point vector of $\varphi$. The stacked columns $X^{\rm st}_\theta(t)$ of Proposition~\ref{ch7:pairing} carry weights $(\mathrm{mass}(K_{\max})\#\Gamma_x)^{-1}$, so $\langle u_\xi(F),X_\theta(t)\rangle=\lambda\langle A_\theta(F),X^{\rm st}_\theta(t)\rangle$. Summing over $t$ and applying Theorem~\ref{ch7:full-table} gives (2).

\emph{Step 4.} Values of $X_\theta(t)$ are finite sums of $(M_N/\#\Gamma_x)\overline{c_l}\nu(\cdot)\tau'(\delta_\infty)\Dt(c''\varphi)$, with roots of unity $c_l,\nu(\cdot)$, algebraic $\tau'(\delta_\infty)$, and $\Dt(c''\varphi)$ algebraic as $c''\Psi_{\xi,s}$ and $\kappa$ are (Lemma~\ref{ch7:characters}). This is (3).

\emph{Step 5.} By Lemma~\ref{ch3:lem-unitary-approximation} choose $s_o\in\Un(V^\circ)(F)$ and $r_x\in\Un(V'')(F)$ with $o'=s_{o,f}o$ and $x'=r_{x,f}x$ integral above $\ell$. By (1) and \eqref{ch8:eq-shift} with $r=1$, $s=s_o$, the columns of block $b$ satisfy $\mathsf A_b=\mathsf B_b\mathsf V_b$, where $\mathsf V_b=\overline{U(s_{o,\infty})}$ and $\mathsf B_b$ is built in the same way from $x'$ and $o'$. In a moved term evaluated at a representative $y$, every $\delta$ has $\delta_f=yu^{-1}x_0^{-1}$ with $u\in J'_\xi$ and $x_0=(x'\times o')y_l$ integral above $\ell$; so $\delta$ is integral above $\ell$ and $\tau'(\delta_\infty)$ is integral at $i$ and at $i\circ\mathrm c$ (Proposition~\ref{ch5:prop-gauges}). Further $\Dt(c''D_{o',\alpha}(x'))=\overline{\kappa(x',o')}\sum_s\overline{c''\Psi_{\xi,s}(g_i;x')}[w(x_{j,s}\otimes b_\alpha\mathrm{vac})]$, where the classes are integral, $\kappa(x',o')$ is a unit above $\ell$, and \eqref{ch8:eq-first-int} applies. Hence $D_{\rm fix}\mathsf B_b$ is integral at $i$ and at $i\circ\mathrm c$. As $U^*\mathsf FU=\mathsf F$ with $\mathsf F$ real, $\mathsf V_b\mathsf F^{-1}\mathsf V_b^*=\mathsf F^{-1}$ and
\[
D_{\rm fix}^2M\mathsf AG_{\mathcal I}^{-1}\mathsf A^*=\sum_b(D_{\rm fix}\mathsf B_b)\bigl(M(\#\Gamma_o)^{-1}\mathsf F^{-1}\bigr)(D_{\rm fix}\mathsf B_b)^*,
\]
each factor being $i$-integral, the last because $D_{\rm fix}\mathsf B_b$ is $i\circ\mathrm c$-integral.
\end{proof}

By a formal linear-algebra step, (4) supplies the integral test sets of Theorem~\ref{ch8:thm-types} with $m_I=D_{\rm fix}^2M$. The lattice hypothesis on the points can be dropped by taking the constant rows of block $b$ in the lattice of $g_{i,+}$, through a frame $Y_i$ with $g_{i,+,p}^{-1}Y_i$ integral at every $p$: a rational shift moves point and frame to integral ones without changing the Fock scalars, so $c''$, $D_{\rm fix}$, $M$ stay the same.

\begin{theorem}[The explicit table]\label{ch8:thm-explicit}
Let $x$ be large; fix an admissible tuple, a level prime, a row $j$ and the joint twist family. Take the design, frames and outer chain above, the swapped reading, and a framed table over all outer classes at a level $K^\circ$ inside the outer lattice stabilisers. If the glue constant $\sigma$ of Theorem~\ref{ch7:glue} is non-zero, then the framed form of Theorem~\ref{ch8:thm-table} applies at every $\iota$, the table is tested (Theorem~\ref{ch8:thm-tested}), the cutting operators of Theorem~\ref{ch8:thm-padic} exist at a split place $w_\theta$ for every $\theta\in\cT$, and $2\log D_{\rm fix}+\log M\le fa\cL^3/(4m)$.
\end{theorem}

\begin{proof}[Sketch]
The real inputs are Proposition~\ref{ch8:prop-norm}; the dictionary does not see the points; the auxiliary marks of the joint selection avoid $\ell$. At a split place admissible for cutting, the type projector and the inverse-coset Hecke polynomial preserve the rational structure and contain the lift, and completeness over outer classes makes the outer periods of the impostors vanish. As $\mu'_v\le2b$, $\log D_{\rm fix}=O(mfb\cL)$, while $\log M\le(2fn^\circ)^2\log3+6fm^2r^8\log(2m^2r^8)$; the budget is larger by a factor of order $\cL^2$.
\end{proof}

\subsection{The carrier approximation}
Theorem~\ref{ch6:thm-separation}, for the group $\Un(W_j)$, needs an approximation \eqref{ch6:eq-approx} with error $\varepsilon\|h\|^k$ on the near-maximum region of Proposition~\ref{ch5:prop-siegel}, and $|K_0(1)|>(4I_Nd_3+1)\varepsilon$, with $I_N=\int\|h\|^k|c_2(h)|\,dh$ and $d_3$ the formal degree of $\pi_j$. The data are the carrier $\Car_\kappa=\kappa(\det)\Car$ on $\Un(\Sigma)$ (Theorem~\ref{ch7:reproducing}; $\Sigma$ of signature $(2m,m)$); the sparse pair $(\Sigma,\widetilde W)$, $\widetilde W=W_j\perp W_e$, with lattice vacuum $\varphi_0$, a sparse polynomial Gaussian $\tilde v$, the ideal $\mathfrak A=\prod_{\mathfrak P\in S_0}\mathfrak P^{e_A}$ and Heisenberg translates $\rho_f(\tilde\tau)$; and the detection pair $(\Sigma,W^\flat)$, with the holomorphic-minor datum $D_R$, a point datum $\varphi^D_f$ of depth $e_D$ at the marks, representatives $h_p$, and a basis $\omega_\infty(1,k_a)D_R$ of its real translates. For $i=(\tau,p,a)$ put $\varphi_\tau=\tilde v\otimes\rho_f(\tilde\tau)\varphi_0$,
\[
\Psi_i(g)=\int_{[\Un(\Sigma)]}\Car_\kappa(y)\,\theta(\omega(y,g)\varphi_\tau)\,\theta_D\bigl(\omega_D(y,h_p)(\omega_\infty(1,k_a)D_R\otimes\varphi^D_f)\bigr)\,dy,
\]
and $\Psi^j_i(x)=\Psi_i(x\times g_e)$.

\begin{theorem}[Carrier approximation]\label{ch8:thm-carrier}
Let $b_w$ be the gap of the detection type at the real place $w$. Assume \textup{(i)} $b_w\ge k+12m^2$; \textup{(ii)} $k+4q_j(r-1)\le\min_wb^{\rm sep}_w$ if $q_j\ge1$; \textup{(iii)} $N(\mathfrak A)^{1/(2f)}\ge R_*$, $k\ge\max(L_{\rm SR},\log(10f^2))$, and $g_e=1$ or $W_e=0$; \textup{(iv)} $e_D\ge2e_A$; \textup{(v)} $\Un(\Sigma)(\mathbb A_F)=\Un(\Sigma)(F)\Omega$ with $\Omega$ in finitely many reduction sets. Put $\varepsilon=E^\vee(C_1/\Lambda_*)^k$. There are coefficients $a_i(x)$ and a function $K_0$ such that for every $x$ with $\lambda(x)\ge\tau_{\rm NM}$ and every $h\in\Un(W_j)_\infty$
\[
\Bigl|\sum_ia_i(x)\Psi^j_i(xh)-K_0(h)\Bigr|\le\varepsilon\|h\|^k,\qquad|K_0(1)|>(4I_Nd_3+1)\varepsilon,
\]
and the same for $\chi_1\Psi^j_i$, $\chi_1$ any unitary character. If the sparse and detection finite data are inflated from residue matrices at the marks, the $\Psi^j_i$ are values at $h_pk_a$ of the glued functions $F^f$ of Theorem~\ref{ch7:glue}.
\end{theorem}

\begin{proof}[Sketch]
The carrier is continuous, bounded, left invariant (Proposition~\ref{ch6:prop-carrier}) and non-zero by Proposition~\ref{ch6:prop-doubling}; as $\kappa$ is unramified, it is invariant under the full lattice stabiliser, so $\tau_{\rm Car}$ has no level factor. The detection level lies in that stabiliser, and by (iv) it fixes every $\rho_f(\tilde\tau)\varphi_0$. The global oscillator of $(\Sigma,W^\flat)$ exists, the product of the ranks being even. The weights satisfy $\lambda_3=\lambda_A+\lambda'_D+\lambda'_4$, so Lemma~\ref{ch6:lem-carrier-reproduction} gives $\kappa_0=\|\tilde v\|^2d_U/d_3^{\rm car}\ne0$. The real norm-equivalence constant is exactly $(2/\sqrt d)^{1/2}$, so $C_1=1$; the moment $I^\vee_c(k)$ is finite by Proposition~\ref{ch5:prop-decay} since $b_w>k+6m^2-2m$; and Proposition~\ref{ch6:prop-approx} gives the approximation with
\[
\Lambda_*=N(\mathfrak A)^{1/(2f)}(2/\sqrt d)^{1/2}\tau_{\rm Car}\min(\tau_{\rm NM},\lambda_e)\big/\bigl(2fnq_1N_E^{1+1/(4f)}\bigr),
\]
$N_E$ any integer in the different and $\tau_{\rm NM}$ coming from the level element $p_0p_1\sqrt{-d}$ of good forms. Weighted moments as in Proposition~\ref{ch7:moments} bound $I_Nd_3$, and the size inequality reduces to $\Lambda_*\ge296C_1((d_v+k)/\pi)^{1/2}$, given by (iii). Restriction to $\Un(W_j)$ uses $(x\times g_e)(h\times1)=xh\times g_e$.
\end{proof}

One may take $N_E=2dq_1$, and (i)--(iv) can be met together. The weak point is the last assertion: marked data need depths at least $\max(e_D,e_A)$, the table has depth one, and (iii) forces a detection depth that the $\ell$-adic budget at $\ell\mid p_0p_1$ cannot afford at the principal level. So separation is carried as a hypothesis.

\subsection{The closing statements}
For a row $j$ the \emph{separation package} consists of the hypotheses of Theorem~\ref{ch8:thm-carrier} for the data of Theorem~\ref{ch8:thm-explicit}, with marked sparse and detection data, and separation: $F\in\mathcal G_j$ and $\mathsf B_{\rm pair}(F,\cdot)=0$ imply $F=0$.

\begin{theorem}[Closing at depth one]\label{ch8:thm-close}
Let $x$ be large; fix an admissible tuple, a level prime and the joint twist family. Suppose that for every row: the separation package holds; the conjugate $L^2$ norms of the framed first-factor data are at most $e^\Lambda$ with $\Lambda\le rB_0$; and at each $\iota$ the split place of the lift data at $\theta_\iota$ serves as cutting place. Then the inputs of Theorem~\ref{ch8:thm-reduction} hold with $\beta_a\le2rB_0$, $\beta_p\le rB_0$ and height at most $k(7B_0-U)$, so Theorem~\ref{ch3:thm-C} holds at this tuple.
\end{theorem}

\begin{proof}[Sketch]
By Theorem~\ref{ch8:thm-carrier}, $K_0(1)\ne0$, so some $\Psi^j_i\ne0$; these are values of $F^f$, hence $\sigma\ne0$ by Theorem~\ref{ch7:glue}, and Theorem~\ref{ch8:thm-explicit} applies. Separation makes the untwisted lift injective, so the joint selection also supplies the twist interface of Theorem~\ref{ch8:thm-cong}. Proposition~\ref{ch8:prop-M1}, Theorems~\ref{ch8:thm-tested}, \ref{ch8:thm-padic} (with $m_I=D_{\rm fix}^2M$) and \ref{ch8:thm-mainratios} give four inputs. The archimedean one holds because, under the dictionary, class-sum norms of conjugated test vectors are $L^2$ norms of real data.
\end{proof}

The size hypothesis is costly, as frame vectors involve $fb$ minors with $r$-dimensional columns. The \emph{Weyl normalisation} divides the form on $\Wt$ by the hook constant $\Hk$, uses the basis of evaluation vectors and rescales the lifts by the same constant. The $p$-adic chain re-instantiates in it, the test sets acquiring the denominator $H_{\rm spl}^2$ of the split Weyl basis. Since $\|x_{j,s}\|^2_{L^2}\le\Hk$, one has $(\|[\sum_sa_sx_{j,s}\otimes\varphi^\circ]\|^W)^2\le(\sum_s|a_s|)^2\|\varphi^\circ\|^2_{L^2}$: frames cost nothing, and only the values $a_s=c''\kappa(x,o)\Psi_{\xi,s}(g_i;x)$ count. A frame $Y$ is \emph{short} for $g_+$ if $g_{+,p}^{-1}Y$ is integral at every $p$ and all conjugates of its entries are at most $6dq_1(fn_\oplus)^2$ in modulus.

\begin{proposition}[Weyl size and denominator budget]\label{ch8:prop-weyl}
For $x$ large in terms of $(q_0,d,\epsilon)$:
\begin{enumerate}
\item $\log\sum_s|\tau(a_s)|\le23mfb\cL+4mfb\log\max(1,\|Y_i\|_{\max})$ for every $\tau\in\mathrm{Aut}(\C)$, block and $x\in X_1$;
\item every point has a short frame, and short frames satisfy $\log\max(1,\|Y\|_{\max})\le\cL^3/64$, so the values are bounded with $\Lambda_{\rm val}=46mfb\cL+mfb\cL^3/8\le rB_0$;
\item $2\log D_{\rm fix}+\log M+2\log H_{\rm spl}\le623\,mfb\cL\le fa\cL^3/(4m)$.
\end{enumerate}
\end{proposition}

\begin{proof}[Sketch]
As $\mu'_v\le b+(2m+1)r^8\le2b$, there are at most $2fb$ minors and $N^{(10m+1)2fb}$ indices, each row choice or jet costing $O(m\cL)$. The conjugate CM areas form a finite set depending on $d$, $\kappa$ has modulus one, and the conjugate Schur-jet bounds (Theorems~\ref{ch2:thm-Schur-jet}, \ref{ch4:thm-kernel}) give (1). For (2), the lattice of $g_+$ has minimum at least one and dual inside $2/(dq_1)$ times itself, $dq_1$ lying in the different; transference bounds its covering radius by $(2fn_\oplus)^2$. For (3), $2492m^2\le x\cL^2$ suffices, and $m^2<4x$ reduces it to $\cL^2\ge9968$. Now $r$ never multiplies $b$.
\end{proof}

\begin{theorem}[Closing in the Weyl normalisation]\label{ch8:thm-close-weyl}
Suppose that for every $\epsilon$ there is $x^*_\epsilon$ such that for $x\ge x^*_\epsilon$ and every admissible tuple some level prime makes the separation package hold for every row and every joint twist family, for tables with level $K^\circ_{S_0}$ (principal congruence at the fixed marks, full stabiliser elsewhere), short frames and at most $\#\mathcal I_{\rm ch}$ points, $\mathcal I_{\rm ch}$ the index set of Theorem~\ref{ch8:thm-carrier}. Then Theorem~\ref{ch3:thm-C} holds at every such tuple.
\end{theorem}

\begin{proof}[Sketch]
A split place admissible for cutting and not above $\ell(\theta)$ is a cutting place for $\iota$, and the joint selection supplies the twist interface. The level $K^\circ_{S_0}$ serves every twist, since the comparison level is principal at $S_0$ and the auxiliary marks see only rows in $V''$; its index is at most $(p_0p_1)^{f(n^\circ)^2}$, and $\log\#\mathcal I_{\rm ch}$ is polynomial in $x$, hence at most $rB_0/16$. Proposition~\ref{ch8:prop-weyl} gives the archimedean and denominator bounds, and the proof of Theorem~\ref{ch8:thm-close} concludes in the Weyl model.
\end{proof}

The next section resolves the conflict of depths by detecting at depth in only $3m$ momentum-adapted directions.

\section{Depth, route (Q) and the end of the proof of Theorem C}
\label{ch8:sec-depth}

The carrier approximation requires more freedom at the fixed marks than we allowed in the preceding section. We shall give the first factor depth $a=4$, keeping depth one at the auxiliary marks and keeping the comparison lifts themselves unchanged. As before, the scale in $B_0$ is $xb$.

The difficulty lies with the second factor. Principal detection at depth two would require a translate with $r$ elementary divisors $\varpi$. Each of these can cost of order $fb$ in the denominator exponent at a mark. We shall see that the momentum of an individual first factor singles out at most $3m$ directions in which depth two is needed. We call the use of these directions route~(Q).

\subsection*{Free finite data}

Put $n_1=r+9m+1$, $n_2=9m+1$, $n^\circ=5r-9m-1$ and
\[
 R_S=\prod_{w\in S}\cO_w/\varpi_w^a,\qquad
 K_r^{(c)}=\prod_{w\in S}K_r(\varpi_w^c),\qquad
 \iota_a=[K_r^{(1)}:K_r^{(a)}],
\]
where $K_h(\varpi^c)$ denotes the principal congruence subgroup of
$\GL_h(\cO_w)$. Use the same chosen half for all three position models at a mark. Write $X=(X_1;X_2;X_3)$ for the comparison position matrix, with successive blocks of $r,n_2,n^\circ$ rows. The point datum $f_{\rm pt}$ is the indicator of
$X\equiv(1_r;0;0)\pmod\varpi$ on integral matrices.

A free datum is a function $f_0$ on $\Mat_{n_1\times3m}(R_S)$ invariant under right multiplication by $\GL_{3m}(R_S)$. Write $\check f_0(Z)=f_0(-Z\bmod\varpi^a)$ on integral matrices at the marks, extended by zero, and take the vacuum elsewhere. Let $X_a$ represent the classes of $\Un(V'')$ at principal depth $a$ at $S$, the previous parabolic level at the auxiliary marks and maximal level elsewhere. Write $\Gamma_x^a$ for the stabilisers. Superscript $\mathrm{av}$ on an automorphic function denotes right averaging over $K_r^{(1)}$ with probability measure.

\begin{proposition}[Columns at depth $a$]\label{ch8:prop-free}
In the common design of Section~\ref{ch8:sec-table}, let $a\ge1$ and suppose the glue constant at this depth is non-zero. In the first-factor expansion the free datum enters only on $(I,V'')$, as $\check f_0$. At $S$ the two remaining finite factors on $V''$ are the indicators of $Y_1=E_1$, $Y_2=E_2$ over $R_S$, where $(E_1\mid E_2)=1_{n_1}$.

For each table index $t$ choose such a datum $f_t$, a point $g_t$ of $\Un(W_c)$, an outer finite point $o_t$, a real datum $D_t^\circ$ and an arbitrary outer datum $\varphi_t^\circ$ of depth $a$ at $S$, with the vacuum elsewhere. Put $\chi=\rho u^{\Delta_r}$ and
\[
 H_t(g)=(u^m\chi^j)(\det g_t)\lambda_*(\det g)
 F^{f_t,\mathbf M}(g\times g_t)
 \Theta^{\rm base}_{W_j,V^\circ}
       (D_t^\circ\otimes\varphi_t^\circ;g,o_t).
\]
There is a table of finite sums of delta forms on the depth-one lift such that
\begin{equation}\label{ch8:eq-depth-pair}
 \overline{{\kp_\theta}^V}\langle u_\xi(F),\Xi_\theta(z)\rangle'
 =\mathsf B(F,z):=\sum_tz_t\overline{\int_{[\Un(W_j)]}F H_t^{\rm av}},
 \qquad \xi=\theta^j .
\end{equation}
The integrals converge absolutely, and the average may be omitted if $FH_t$ is absolutely integrable. In the framed normalisation
${\kp_\theta}^V=\kp_\theta/\overline{\lambda_a}$, with
$\lambda_a=\iota_a\lambda$ for the normalisation of Theorem~\ref{ch8:thm-table} at the same frame scale. In particular
$|{\kp_1}^V/{\kp_\theta}^V|^2=G(\xi)/G(1)$.
\end{proposition}

\begin{proof}
Write $Z=(Z_I\mid Z_2)$, $Z_2=(Y_1\mid Y_2)$. The marked column datum is
\[
 [Z_2\in\GL_{n_1}(R_S)]\chi_{\rm col}(\det Z_2)^{-1}
 f_0(-Z_2^{-1}Z_I).
\]
It is the sum over $B\in\GL_{n_1}(R_S)$ of the inverse pullbacks by $B$ of $[Z_2=1]\check f_0(Z_I)$, weighted by $\chi_{\rm col}(\det B)^{-1}$, since only $B=Z_2$ contributes. In the target integral the sum is the group order if the determinant characters cancel, and zero otherwise. Factor the rational sum on $I\oplus W_j\oplus W_c$ and integrate first over $[\Un(I)]$. The two definite quotients are compact. Real equivariance of the Laplace expansion contributes the same character $\prod_v\det(h_v)^{\mu_v-n_3/2}$ as before, so the remaining integral becomes the class sum over $X_a$.

Expand the outer datum in point indicators $X_3\equiv Z_0\pmod{\varpi^a}$. The condition $X_1\kappa\equiv1\pmod{\varpi^a}$ in the source average selects $X_1^{-1}K_r(\varpi^a)$ when $X_1\equiv1\pmod\varpi$. The other conditions become $X_2\equiv0$, $X_3\equiv\widetilde Z_0X_1\pmod{\varpi^a}$. Thus the average is obtained from $f_{\rm pt}$ by the inverse substitution
\[
 (X_1;X_2;X_3)\longmapsto
 (X_1;\varpi^{1-a}X_2;\varpi^{1-a}(X_3-\widetilde Z_0X_1)),
\]
dividing by the local action scalar and the coset index. Delta evaluation now gives \eqref{ch8:eq-depth-pair}, with the factor $\theta(\det g_t)^j$ on each vector. The averaged kernels are finite sums of the comparison kernels in $L^2$. Right invariance of $F$ removes the average whenever Fubini applies. The indices enter $\lambda_a$ independently of $\theta$, and the quotient of the glue constants gives the asserted ratio.
\end{proof}

\subsection*{The level of a momentum}

We use the sparse ideal $\mathfrak A=\prod_{w\in S}\mathfrak p_w^2$, detection depth four on $W^\flat$ and $g_e=1$. To distinguish the moment exponent from the rank $k$, write $N_0=r^7$ and put $R_v=N_0+12m^2$. The indices of Theorem~\ref{ch8:thm-carrier} are $i=(\tau,p,a')$, with momentum $\tau$, class $p$ and real translate $a'$.

\begin{lemma}[Momentum-adapted level]\label{ch8:lem-momentum}
On the $W_j$-rows let $\chi_w^{(j)}$ be the additive character of the momentum datum at $w$, and put
\[
 \chi'_w(\bar Z)=\chi_w^{(j)}(\varpi_w Z),\qquad
 U_w(\tau)=\{v\in k_w^r:\chi'_w(vz^{\mathsf T})=1
                          \text{ for all }z\in k_w^{3m}\}.
\]
Then $U_w(\tau)$ is a subspace of codimension $s_w\le3m$. The functions
$\lambda_*(\det g)\Psi_i^j(g)$ are right invariant at $w$ under
\[
 K_{\tau,w}=\{1+\varpi_w X:\operatorname{im}\bar X\subset U_w(\tau)\},
 \qquad [K_r(\varpi_w):K_{\tau,w}]=q_w^{rs_w},
\]
and under the full lattice stabilisers away from $S$.
\end{lemma}

\begin{proof}
The sparse datum, after removal of its constant phase, is the product of the characters $\psi_v(b(g_0^{-1}\widetilde Y_w,y_{0,v}))$. Its restriction to the $W_j$-rows is trivial on $\varpi_w^2\Mat_{r\times3m}(\cO_w)$ by the choice of $\mathfrak A$, since the $W^\flat$-rows lie in $W_c$. Thus $\chi'_w$ is well defined. The additive map $v\mapsto(z\mapsto\chi'_w(vz^{\mathsf T}))$ has image of order at most $q_w^{3m}$, and its kernel is closed under scalars by moving the scalar to $z$. Testing $\chi'_w(\bar X\bar Z)$ on single rows of $\bar Z$ gives exactly the displayed image condition. Reduction of $1+\varpi_w X$ modulo $\varpi_w^2$ identifies the quotient with an additive matrix group, giving the index.

The row action commutes with right averaging over $\GL_{3m}(R_S)$. Hence it fixes the free datum
$f_i^\circ=\operatorname{Av}(f_\tau^\circ\otimes f^\flat)$, where $\operatorname{Av}$ is the unnormalised sum and $f_\tau^\circ$ has its phase removed. The block decomposition identifies this average, up to the removed phase, with the one in the carrier formula. Its values are algebraic integers with all conjugates bounded by $G_S=\#\GL_{3m}(R_S)$. The integral target action has scalar one and $\lambda_*$ is unramified at finite places. This proves the assertion, refining the principal depth-two invariance of the sparse rows.
\end{proof}

\begin{lemma}[Primitive detection]\label{ch8:lem-primitive}
Over a local field with ring $O$, uniformiser $\varpi$ and residue field $\mathsf k$ of order $q$, let $M\ge n$ and $U\subset\mathsf k^n$ have codimension $s$. Write $K_U=\{1+\varpi X:\operatorname{im}\bar X\subset U\}$ and $H_U$ for its image modulo $\varpi^2$. Choose $Q$ with $s$ rows and $\ker\bar Q=U$. On integral $M$ by $n$ matrices take the indicator $f_U$ of
\[
 Y_{\rm top}\equiv1_n,\quad Y_{\rm low}\equiv0\pmod\varpi,
 \qquad Q(Y_{\rm top}-1_n)\equiv0\pmod{\varpi^2},
\]
extended by zero. For $\Omega(g)f(Y)=\alpha(\det g)|\det g|^{M/2}f(Yg)$ with $\alpha$ unitary and trivial on principal units,
\[
 \langle f_U,\Omega(g)f_U\rangle=q^{-Mn-ns}\mathbf1_{K_U}(g).
\]
With integral matrices and $\GL_n(O)$ of mass one in their respective measures, convolution by this coefficient acts on every $K_U$-fixed vector by $q^{-Mn-2ns}/\#\GL_n(\mathsf k)$.
\end{lemma}

\begin{proof}
The top block belongs to $K_U$, the inverse image of $H_U$, which has order $q^{n(n-s)}$ by counting columns. Overlap therefore forces $g\in K_U$, and every such $g$ fixes the datum. The lower block has $q^{n(M-n)}$ possibilities modulo $\varpi^2$. Multiplication by $q^{-2Mn}$ gives the coefficient, and $K_U$ has volume $q^{-ns}/\#\GL_n(\mathsf k)$. The inclusion matrix belongs to the support, giving primitivity. The extremes $U=\mathsf k^n,0$ give principal depths one and two respectively.
\end{proof}

\subsection*{Separation on \texorpdfstring{$\Un(W_j)$}{U(Wj)}}

Take a Siegel reduction set $\Omega_S$ with compact finite projection, by Getz and Hahn, \emph{An Introduction to Automorphic Representations}, Theorem~2.7.2\cite{GH24}. On it every $F\in\mathcal G_j$ satisfies
\[
 \sup_{g\in\Omega_S}|F(g)|
 \prod_{v\mid\infty}(1+\|g_v\|+\|g_v^{-1}\|)^N<\infty
 \qquad(N\ge0).
\]
Indeed the finite level leaves finitely many arithmetic quotients, and the smooth cuspidal vectors are bounded and eigenvectors of the centre of the enveloping algebra. Apply \cite[Theorem~A]{MS12} to the restriction of scalars, whose real centre is compact.

\begin{proposition}[Separation by the outer pair]\label{ch8:prop-depth-sep}
Use the carrier approximation with exponent $N_0$, and coordinate frames with the prescribed traces
$B_j^+\setminus S^0_{v,\kappa}=I_{a_v(\kappa)}$. Suppose the outer point datum at the fixed marks has principal depth $e$, $2\le e\le a$, with the vacuum elsewhere. Take all outer classes at that depth and a basis of the real test space spanned by the compact target orbit of the negative-chain vector. Then the integrals in \eqref{ch8:eq-depth-pair} converge absolutely without averaging and separate $\mathcal G_j$.
\end{proposition}

\begin{proof}
The first-factor expansion presents the conjugate columns as continuous Schwartz functionals on translates of the same highest vector, with the finite data confined to the functionals. The initial segments $I_{a_v(\kappa)}$ give the old multiplicities of every positive index, hence the same weight $\lambda_1$. The negative chain on $(W_j,V^\circ)$ gives $\lambda_1+\lambda_2=\lambda_3$ and the determinant correction is trivial, since $(3r-w_j(v))+(w_j(v)-3r)=0$. The real translates in $g_t$ do not affect the finite unfolding. The carrier group admits the same Siegel reduction, and the rational Schwartz sums for its two factors and the outer kernel have polynomial growth there and on $\Omega_S$ respectively, by summing the Schwartz bounds over the lattices. Thus $F\Psi_i^j$ is bounded and square-integrable, and the average drops out. The growth exponent $4\lceil(\dim_{\R}X_\infty+1)/2\rceil$ of the column presentation is at most $N_0\le r^8-3r^2$, so the required weighted coefficient integral is finite.

Right averaging of the free datum gives $G_S\Psi_i^j(g)=F^{f_i,\mathbf M}(g\times g_{c,i})$ before removal of the phase. Consequently the vanishing periods are exactly those of $F\lambda_*(\det\cdot)\Psi_i^j$ against the outer tests, up to non-zero constants. Projected detection gives zero second-factor mean for each product. The compact-type argument of Theorem~\ref{ch6:thm-separation} applies, since the products of the two compact matrix coefficients are representative functions. At a near maximum the carrier approximation has error at most $\varepsilon\|h\|^{N_0}$ and $|K_0(1)|>(4d_3I_N+1)\varepsilon$. The resulting inequality forces $F=0$.
\end{proof}

\subsection*{Absorbing the depth}

Fix a mark and suppress $w$. Write $O=\cO_w$, $\varpi=\varpi_w$. The comparison action on the chosen half is
\[
 \omega(\kappa,1)\phi(X)=\phi(X\kappa)\quad(\kappa\in K_r(\varpi)),
 \qquad \omega(1,y)\phi(X)=s_w(y)\phi(y^{-1}X),
\]
where $s_w(y)=[(u^{m-j})^{\rm bc}\upsilon^{-r}](\det y)|\det y|_w^{-r/2}$.
Let $a\ge2$, and let $A\in\Mat_{r\times n^\circ}(O)$ and
$Q\in\Mat_{s\times r}(O)$ have reductions of full row rank. Put
\[
 H_Q=\{h\equiv1_r\pmod\varpi:Q(h-1_r)=0\bmod\varpi^2\},
 \qquad \mathcal X_A=\{Z_0\in\Mat_{n^\circ\times r}(k_w):\bar A Z_0=1_r\},
\]
with $H_Q$ read modulo $\varpi^2$. For a lift $Z$ of $Z_0$ with $AZ=1_r$, let $\delta_Z^Q$ be the indicator on integral matrices of
\[
 X_1\equiv1_r,\ X_2\equiv0\pmod{\varpi^a},\qquad
 X_3\equiv Z\pmod\varpi,\quad Q(AX_3-1_r)\equiv0\pmod{\varpi^2}.
\]

\begin{proposition}[The momentum-adapted translate]\label{ch8:prop-absorb}
Choose $G_Q\in\GL_{n^\circ}(O)$ with first $s$ rows $QA$, and let $u_Z$ add $ZX_1$ to $X_3$. Put
\[
 y_Z=u_Z\diag(1_r,1_{n_2},G_Q^{-1})
       \diag(1_r,\varpi^{a-1}1_{n_2},\varpi1_s,1_{n^\circ-s}).
\]
These choices exist. The displayed diagonal gives all the elementary divisors of $y_Z$, and its determinant is
$\det(G_Q)^{-1}\varpi^{(a-1)n_2+s}$. With probability Haar measure,
\begin{equation}\label{ch8:eq-absorb}
 \int_{K_r(\varpi)}\omega(\kappa,1)\delta_Z^Q\,d\kappa
 =\frac{s_w(y_Z)^{-1}}{[K_r(\varpi):K_r(\varpi^a)]}
                 \omega(1,y_Z)f_{\rm pt}.
\end{equation}
The scalar is independent of $Z$, of modulus $q_w^{((a-1)n_2+s)r/2}$ in the chosen coordinate. Moreover
$y_Z^{-1}\diag(1_{n_1},K_{n^\circ}(\varpi^2))y_Z\subset K_{6r}(\varpi)$.
Summing $\delta_Z^Q$ with weights $\varphi(Z_0)$ imposes on $X_3$ precisely
$AX_3\bmod\varpi^2\in H_Q$, with weight $\varphi(\bar X_3)$.
\end{proposition}

\begin{proof}
An invertible minor gives an integral right inverse $B$ of $A$. Replace any lift $Z_1$ by $Z_1+B(1-AZ_1)$. The rows of $\bar Q\bar A$ are independent since $\bar A$ is surjective. Complete them to a basis and lift the added rows to obtain $G_Q$. The first two factors of $y_Z$ are integral invertible, with the first unipotent, proving the assertions on divisors, determinant and scalar.

On the left of \eqref{ch8:eq-absorb} integrality is preserved in both directions by $\kappa$. The first congruence requires $X_1\equiv1\pmod\varpi$ and then selects precisely the coset $X_1^{-1}K_r(\varpi^a)$. Throughout this coset $\kappa^{-1}\equiv X_1\pmod{\varpi^a}$. Multiplying on the right by $\kappa^{-1}$, and using $a\ge2$, leaves
\begin{equation}\label{ch8:eq-absorbed}
 X_2\equiv0\pmod{\varpi^a},\qquad X_3\equiv ZX_1\pmod\varpi,
 \qquad Q(AX_3-X_1)\equiv0\pmod{\varpi^2}.
\end{equation}
The average is the indicator of these conditions and the first congruence, divided by the index.

Put $D_Q=\diag(\varpi^{-1}1_s,1_{n^\circ-s})$. Then
\[
 y_Z^{-1}X=(X_1;\varpi^{1-a}X_2;D_QG_Q(X_3-ZX_1)).
\]
The last block belongs to $\varpi\Mat(O)$ exactly when $X_3-ZX_1$ belongs to $\varpi\Mat(O)$ and the first $s$ rows of $G_Q(X_3-ZX_1)$ belong to $\varpi^2\Mat(O)$. These rows are $Q(AX_3-X_1)$ because $AZ=1$. This recovers \eqref{ch8:eq-absorbed}, including integrality, and proves \eqref{ch8:eq-absorb}. For $s=0$ only the $n_2$ rows of the middle block need scaling.

For $k'\equiv1\pmod{\varpi^2}$ the conjugate in the assertion fixes the first two blocks and sends the third to
\[
 D_QG_Qk'G_Q^{-1}D_Q^{-1}X_3+D_QG_Q(k'-1)ZX_1 .
\]
At most one power of $\varpi$ is lost in either difference from the identity. Finally $H_Q$ consists of $1+\varpi X$ with $\operatorname{im}\bar X\subset\ker\bar Q$, a subgroup since multiplication adds the reductions of $X$. Only the label $Z_0=\bar X_3$ can contribute, and it is available exactly when $\bar A\bar X_3=1$. This proves the weighted assertion.
\end{proof}

We record the denominator calculation with the translate still arbitrary on each block. Write $\mathsf A$ for the evaluation matrix of the table in Weyl coordinates at representatives integral above $\ell$, and $G_{\mathcal I}=\bigoplus_b m_bG_b$ for its Gram matrix. As before $M m_b^{-1}G_b^{-1}$ is integral. Put
\[
 \mu_0=H_{\rm spl}^2D_{\rm fix}^2M,\qquad
 D_2(s)=\sum_{\tau\in\Phi}
 \left(s|e_\tau|+\sum_{c\in\mathrm{Col}_\tau}\min(\ell_c,s)\right),
\]
where $\ell_c$ is the length of a column of the bideterminant diagram. For $\ell\mid p_0p_1$ put $S_\ell=\{w\in S:w\mid\ell\}$ and
\[
 E_I(\ell)=a\#S_\ell\,n_1(12m+1)+aB_\Psi .
\]
Here $B_\Psi$ is the degree of the first-factor calculation of Section~\ref{ch8:sec-table}.

\begin{lemma}[Sparse elementary divisors]\label{ch8:lem-sparse-divisors}
For the framed table obtained by \eqref{ch8:eq-absorb}, suppose the free data and label weights have algebraic-integer values, and $s\le s_Q$ at every mark. Set $K_Q=(a-1)n_2+s_Q$ and
\begin{align*}
 \sigma_\ell&=\left\lceil\tfrac12 fK_Q(f(2m+r)+r)\right\rceil,\\
 E_\ell&=(a-1)D_2(n_2)+D_2(s_Q)+E_I(\ell)+\sigma_\ell,\\
 E_S&=\max(E_{p_0},E_{p_1}),\qquad P_S=(p_0p_1)^{E_S}.
\end{align*}
Then $\mu_0P_S^2\mathsf A G_{\mathcal I}^{-1}\mathsf A^*$ is integral at every testing pair with auxiliary support away from $\ell$.
\end{lemma}

\begin{proof}
For $\mathsf d=\det y_Z$ and the norm-one idele $x_{\mathsf d}$ supported at the split place with components $(\mathsf d,\mathsf d^{-1})$, we have
\[
 s_w(y_Z)^2=u(x_{\mathsf d})^{2(m-j)-r}|\mathsf d|_w^{-r}.
\]
By the weight-one character formula of Lemma~\ref{ch3:lem-splitting-character}, $u(x_\varpi)$ is algebraic, a unit away from the residue characteristic, and $|v(u(x_\varpi))|\le f$ above it. Since $q_w=\ell$ at $w\mid\ell$, every valuation above $\ell$ satisfies
\[
 2\left|v\left(\prod_ws_w(y_Z)\right)\right|
 \le\#S_\ell K_Q(f|2(m-j)-r|+r).
\]
Thus $\ell^{\sigma_\ell}$ clears the inverse scalar and its conjugate.

Move the inner and outer representatives to points integral above $\ell$ by Lemma~\ref{ch3:lem-unitary-approximation}. Moving an inner point leaves the vector unchanged. Moving an outer point writes its block as $\mathsf A_b=B_bV_b$, with $V_bG_b^{-1}V_b^*=G_b^{-1}$ by real equivariance. The first-factor integrality calculation now costs $D_{\rm fix}\ell^{E_I(\ell)}$ at a marked prime. Indeed expansion in depth-$a$ residue indicators costs at most $a\#S_\ell n_1(3m+n_2)$ in the finite Fourier denominators, and clearing the shifts in the coefficient polynomials costs $aB_\Psi$. Away from the marks $D_{\rm fix}$ suffices. This argument uses only the selected coordinate sets in the minors and applies to the reframed data as well.

At an integral representative $h$ a contributing rational element of a delta form satisfies
$\delta_f=hu^{-1}y_Z^{-1}(x\times o)^{-1}$ with $u$ in the comparison level. Hence its only non-integral elementary divisors come from the inverse translate. The other half replaces a matrix by its inverse transpose up to integral invertible factors. In the diagonal action a support of size $s'$ with exponents of absolute value at most one costs at most $s'|e_\tau|$ in the determinant twist and $\min(\ell_c,s')$ in each minor, since its rows are distinct. Integral invertible factors preserve the lattice. Applying this estimate separately to the two disjoint supports gives $(a-1)D_2(n_2)+D_2(s_Q)$, for either sign of the exponents.

The change to Weyl coordinates costs $H_{\rm spl}$. Consequently $H_{\rm spl}D_{\rm fix}P_SB_b$ is integral both at $i$ and at $i\circ\mathrm{conj}$. The assertion follows on writing
\[
 \mathsf A G_{\mathcal I}^{-1}\mathsf A^*
       =\sum_b B_b(m_b^{-1}G_b^{-1})B_b^* .
\]
In particular the middle denominator occurs only once.
\end{proof}

\subsection*{Closing a row}

We isolate the use of the table in the final reduction. Write
$W_\theta=\operatorname{im}E_o\cap\ker H_o$ for the cut space and use the Weyl form throughout.

\begin{proposition}[Criterion for a framed table]\label{ch8:prop-row-criterion}
Suppose a finite block table satisfies \eqref{ch8:eq-depth-pair}, with algebraic columns, a twist-independent pairing separating $\mathcal G_j$, and ${\kp_\theta}^V=\kp_\theta/\bar\lambda$ for a common non-zero $\lambda$. Suppose the cut space is defined over $\Qb$, contains $L_\theta$, and the table is tested there. Assume the simultaneous twist and cut hypotheses of Theorem~\ref{ch8:thm-padic}. If
\[
 \mu\mathsf A G_{\mathcal I}^{-1}\mathsf A^*
 \text{ is integral at every }\iota,\qquad
 \log\mu\le fxb\cL^3/(4m)
\]
for one positive integer $\mu$, and the conjugate norm bounds of Proposition~\ref{ch6:prop-compression} hold with $\beta_a\le2rB_0$, then the row satisfies Theorem~\ref{ch8:thm-reduction}, with
\[
 \beta_p=2\cdot10^9fmb\cL+
 \log(\#\mathrm{Gr}\,m_E C^2\mu)\le rB_0 .
\]
\end{proposition}

\begin{proof}
Dividing the form by $\mathrm{Hk}$ and multiplying the lift by $\mathrm{Hk}$ preserves the pairing, the range and testedness. In integral gauges the rows of $\mathsf A$ are the evaluation functionals. Their Gram contraction is $\mathsf A G_{\mathcal I}^{-1}\mathsf A^*$, so the displayed integrality is precisely the dual test-set bound with multiplier $\mu$ (adjoin a sufficiently small multiple of a basis to span the domain). The Weyl lattice has Gram denominator one. Theorems~\ref{ch8:thm-types} and~\ref{ch8:thm-padic} give the finite estimate, and Proposition~\ref{ch6:prop-compression} gives algebraicity and the archimedean estimate. The common scalar cancels in the quotient, whose required height is Theorem~\ref{ch8:thm-mainratios}.
\end{proof}

We now form the table. Take $a=4$ and $A=(1_r\mid0)$ at every mark. For index $i$ take $\ker\bar Q_{i,w}=U_w(\tau(i))$, with $\bar Q_{i,w}$ of full row rank. The outer finite datum is $f_{U_w(\tau(i))}$ of Lemma~\ref{ch8:lem-primitive} at $w$, and the vacuum elsewhere. Take the trace family $\mathbf M^{\rm tr}$, the normalised free data $f_i^\circ$, and the finite points $g_i$ specified below. Enlarge each index to $i'=(i,l)$ with frames $Y_{i'}=Y_i^{\rm sh}A_{i,l}$ as below. Let $o$ run over all outer classes at principal depth four at $S$ and maximal level elsewhere, including representatives of the depth-two classes. On each block $(i',o)$ take the integral basis $D_\alpha^\circ=b_\alpha\mathrm{vac}^\circ$ of the products of minors of the outer chain, with Fock Gram matrix $G_b$. Use $m_b=\#\Gamma_o$ and compression multiplier one.

Put $\mathcal X_i=\prod_w\mathcal X_{A_{i,w}}$, and let $y_i(\zeta)$ be the product of the translates of Proposition~\ref{ch8:prop-absorb}, trivial off $S$. Write $s_i(\zeta)$ for the product of their scalars and $\varphi_i(\zeta)$ for the indicator that every label has zero lower $n^\circ-r$ rows. For $t=(i',o,\alpha)$ put
\begin{equation}\label{ch8:eq-Q-table}
 \Xi_\theta^Q(e_t)=\theta(\det g_i)^j
 \sum_{\zeta\in\mathcal X_i}\sum_{x\in X_a}
 \frac{M_{n_1}}{\#\Gamma_x^a}
 \overline{\varphi_i(\zeta)s_i(\zeta)^{-1}}\,
 \delta^\nu_{(x\times o)y_i(\zeta),\,\mathsf c_t(x)} .
\end{equation}
Here $M_{n_1}=\#\GL_{2fn_1}(\mathbb F_3)$ and, in the dictionary of Section~\ref{ch8:sec-table},
\[
 \mathsf c_t(x)=\overline{\kappa(x,o)}
       \sum_s\overline{c''_{\mathbf M}\Psi_{i',s}(x)}
                    w_s(D_\alpha^\circ).
\]
The coefficients are those of Proposition~\ref{ch8:prop-free} with frame $\mathbf M^{\rm tr}Y_{i'}$. As in that proposition the vector is zero in case of character mismatch.

\begin{theorem}[Closing by route \textup{(Q)}]\label{ch8:thm-route-Q}
For sufficiently large $x$, with the carrier, frame and cut choices described here and the simultaneous twists, the table \eqref{ch8:eq-Q-table} satisfies the criterion of Proposition~\ref{ch8:prop-row-criterion} for every row.
\end{theorem}

\begin{proof}
The numerical hypotheses of the carrier approximation hold with $N_0=r^7$, $R_v=N_0+12m^2$ and depths $e_A=2$, $e_D=4$. In particular $e_D=2e_A$ and $N(\mathfrak A)^{1/(2f)}=p_0p_1\ge b^{20}$ gives the required size. The real gaps dominate $N_0+4q_j(r-1)$ when $q_j>0$. The non-zero value at the identity in the approximation gives a non-zero glued function and hence $\sigma\ne0$ by Theorem~\ref{ch7:glue}. The common identifications of the three pairs involve no depth. Inflation of the tame determinant characters leaves their values unchanged, while the change in the number of completions of the fixed columns cancels the corresponding change of volume. We may thus use the scalar quotient of Proposition~\ref{ch8:prop-free} at depth four.

Since $n^\circ\ge r$, the indicated matrices exist. In our common position half the row action is left multiplication by the chosen component, so Lemmas~\ref{ch8:lem-momentum} and~\ref{ch8:lem-primitive} give exactly the same source subgroup. The sum over labels in Proposition~\ref{ch8:prop-absorb} gives the prescribed outer datum. Substituting \eqref{ch8:eq-absorb} in the column calculation gives \eqref{ch8:eq-depth-pair} for \eqref{ch8:eq-Q-table}. The stabiliser orders divide $M_{n_1}$ by reduction of the lattice action modulo $3$. The dictionary, the algebraic first factors and the scalar calculation in Lemma~\ref{ch8:lem-sparse-divisors} give algebraic columns.

For separation apply projected detection separately to each $F\lambda_*(\det\cdot)\Psi_i^j$. Its finite level contains $K_{\tau(i)}$, and the local coefficient acts there by a strictly positive scalar. The real projection is common to all $i$, so the rest of the proof of Proposition~\ref{ch8:prop-depth-sep} is unchanged. The outer theta sum is the rational sum for the base action, with polynomial growth on $\Omega_S$ also for these finite data. The negative-chain vector is itself a product of the prescribed minors, its initial exponent being $\Delta'=r^8-(5r+1)/2$. Expansion of minors makes their span stable under the compact target. Thus the chosen basis suffices. The reframings recover the original tests by interpolation, as shown below.

The single outer level of depth two fixes every outer datum. By Proposition~\ref{ch8:prop-absorb} even this level is conjugated into the comparison level with trivial character. Hence the depth-four classes give complete blocks for the descent argument of Theorem~\ref{ch8:thm-tested}. Indeed the marked vanishing there allows arbitrary outer finite data at $S$. For $Y\in W_\theta\cap L_\theta^\perp$ the resulting zero outer period, summed over an orthonormal real basis, becomes the sum over $o$ with weights $\#\Gamma_o^{-1}$. In the given basis this inserts $G_b^{-1}$. Summing over the inner classes and labels gives
$\langle Y,\Xi_\theta^Q(\Xi_\theta^Q)^*u_\xi F\rangle^W=0$.
This proves testedness.

For the denominators take $M=\#\GL_{2fn^\circ}(\mathbb F_3)H^\circ$, with $H^\circ$ the outer hook product. The hook identity clears $G_b^{-1}$ by $H^\circ$, and the group order clears $m_b^{-1}$. The trace condition preserves $B_\Psi$, the frame degree and $D_{\rm fix}$. Thus Proposition~\ref{ch8:prop-weyl} gives
$\log\mu_0\le623mfb\cL$. Here $B_\Psi\le22mfb$, so $E_I(\ell)\le89mfb$ for large $x$. The real vacuum character is $\det^{-q_j}$, whence
\[
 |e_\tau|\le m+r\le b,\qquad
 \#\mathrm{Col}_\tau\le\kappa(\tau)+(4m+1)r^8\le2b,
 \qquad D_2(s)\le3sfb .
\]
Take $s_Q=3m$. Then $K_Q\le33m$, and $\sigma_\ell\le6f^2r^2\le mfb$ since $f,r$ are polynomially bounded in $x$. Lemma~\ref{ch8:lem-sparse-divisors} gives $E_S\le189mfb$ and
\begin{equation}\label{ch8:eq-Q-budget}
 2\log P_S+623mfb\cL
 \le(44\cdot189+623)mfb\cL
 \le\frac{fxb\cL^3}{4m},
\end{equation}
the last inequality following from $m^2\le4x$ and $\cL\to\infty$. Away from $p_0p_1$ all translates are integral and their scalars are units. Thus $\mu=\mu_0P_S^2$ works simultaneously at every testing pair.

Finally consider the untwisted table. Expansion of a free datum into residue indicators costs at most
$G_S\prod_{w\in S}q_w^{3mn_1a}$ in the conjugate absolute sum, since a point indicator has a vacuum expansion of absolute sum one. Its logarithm is $o(mfb\cL)$. The short-frame estimate of Proposition~\ref{ch8:prop-weyl}, with this additional factor, gives
$\sum_s|\sigma(c''_{\mathbf M}\kappa(x,o)\Psi_{i',s}(x))|\le e^{\Lambda/2}$
with $\Lambda\le rB_0$. The squared norm of each inner product of minors is at most $\mathrm{Hk}$, which cancels in the Weyl form. The resulting block map on an outer vector $D^\circ$ has conjugate norm at most $e^{\Lambda/2}\|D^\circ\|$ before summing over classes and labels.

The label count and coefficient bound satisfy
\[
 \#\mathcal X_i\le\prod_wq_w^{n^\circ r},\qquad
 |\sigma(\varphi_i(\zeta)s_i(\zeta)^{-1})|
       \le\prod_wq_w^{K_Qr/2}.
\]
The logarithms of both bounds are $O(afr^2\cL)$. The outer level costs at most $22af(n^\circ)^2\cL$ in log-index. By Proposition~\ref{ch3:prop-class-count} the logarithms of the class counts, the stabiliser multiples and the number of blocks are polynomially bounded in $x$, including the reframings. Delta evaluation costs at most the square root of the target stabiliser order by Cauchy--Schwarz in the class norm. Thus the triangle inequality within blocks and Cauchy--Schwarz over blocks give
\[
 N_\sigma(\Xi_1^Q z)^2\le
 e^{\Lambda+o(rB_0)}\|\sigma z\|_{G_{\mathcal I}}^2
 \le e^{2rB_0}\|\sigma z\|_{G_{\mathcal I}}^2 .
\]
The compatibility of the untwisted cut with these norms is established below. This proves all the assertions of the criterion.
\end{proof}

\subsection*{Realisation of the choices}

\begin{proposition}\label{ch8:prop-realise-Q}
For all sufficiently large $x$ in terms of $q_0,d,\epsilon$, every admissible tuple admits a level prime. For every such prime and every admissible twist family the carrier data, trace frames, finite points and blocks used above can be chosen in every row. The cutting places can be chosen split outside the marks and the auxiliary support, away from the testing prime for each non-trivial placed twist.
\end{proposition}

\begin{proof}
Lemma~\ref{ch3:lem-auxiliary-primes} gives $N$, and the simultaneous selection of Chapter~7 gives an initial admissible family. Use all the chosen halves above $p_0p_1$, with idele component $\varpi_w^2$ there and one elsewhere. In $C\cap B_c^+$ there are at least $7m+1-j\ge6m+1$ coordinates. Choose $6m+1$ for $B^\flat$, and $2m$ of these for $A^\flat$. Outside $B^\flat$ there remain at least $2m$ positive complementary coordinates, enough to complete $B_j^+\setminus I_h$ to a $2m$-set by $2m-j+h$ coordinates for each $0\le h\le j$. These give the trace family with the prescribed $R_v\le\Delta'$. The common rational polarisation, vacuum and determinant prescriptions of Section~\ref{ch8:sec-table} apply to this split, and the definite outer detection data are available at every depth $1\le e\le a$.

Choose the translates spanning the compact orbit of $D_R$ at rational real points $\gamma_{a',\infty}$ by density and openness of linear independence. Rational invariance replaces $h_p\gamma_{a',\infty}$ by $\gamma_{a',f}^{-1}h_p$, giving the finite points $g_i$ with $g_{i,-}=1$. The depth-two outer representatives remain distinct at depth four and may be completed there. The momentum count is at most $(p_0p_1)^{6fmn}$ for $n=\dim\widetilde W$, and the real orbit dimension is at most
$\binom{3m(6m+1)+2mR_v}{2mR_v}^{f}$, so the preceding class bound gives the required index count.

For clarity, let $n=9m+1-j$ now denote the frame rank and $Y$ a short frame for $g_{i,+}$, supplied by Lemma~\ref{ch3:lem-short-bases}. Put $D'=n+2m\sum_v\mu'_v$. In the integral basis $\omega^a\zeta_{q_1}^l$ ($a=0,1$, $0\le l<f$), interpolate the real datum $y(YA)$ multiplied by $\tau_0(\det A)$, for a fixed $\tau_0\in\Phi$. This is a polynomial of degree at most $D'$ in the $2fn^2$ coordinates of $A$. On the grid $\{0,\ldots,D'\}^{2fn^2}$ singular matrices contribute zero. Evaluation at $Y^{-1}$ gives
\[
 y(1)=\sum_{\det A\ne0}L_A(Y^{-1})
       \frac{\tau_0(\det A)}{\tau_0(\det Y^{-1})}\,y(YA),
\]
where $L_A$ are the tensor Lagrange polynomials. Keep these integral multipliers and the identity. All frames still map into the required lattice, and their conjugate log-sizes are at most $\cL+O(\log x)\le\cL^3/64$. The logarithm of their number is $O(fm^2\cL)$. Linearity of the periods proves the separation assertion used above. Finally choose the cutting places over primes $1\bmod q_2^2$ outside the indicated finite exclusions, and use the operators of Theorem~\ref{ch8:thm-tested}.
\end{proof}

\begin{lemma}[The untwisted cut]\label{ch8:lem-cut-Q}
At these choices the conjugate Weyl class norms satisfy, for algebraic vectors,
\[
 |\sigma\langle v,w\rangle^W|\le
 N_{\sigma\circ\mathrm{conj}}(v)N_\sigma(w),\qquad
 N_\sigma(\operatorname{pr}_{W_1}v)\le N_\sigma(v).
\]
\end{lemma}

\begin{proof}
In the Weyl basis the rational positive Gram matrix and the rational class weights give the first inequality by Cauchy--Schwarz. At the chosen split place the finite projector and the inverse-coset polynomial preserve the algebraic structure. The conjugate class-sum calculation carries the projector to a self-adjoint projector and the spherical operator and its adjoint to the corresponding conjugate operators, since inversion interchanges the double cosets and the unitary character factors conjugate to their inverses. Hence the orthogonal projection onto their image-kernel intersection is contractive in the transported norm. This calculation concerns only the Weyl space and the two operators. In particular one can take both finite table data zero in making it, so no estimate for the translated columns is presupposed.
\end{proof}

\subsection*{Conclusion}

There is a small point of order in the choice of twists. Start with any admissible family of Proposition~\ref{ch8:prop-realise-Q}. The pairing and separation proved above already imply injectivity of every $u_{1,j}$, independently of this family. Thus the untwisted lifts needed to apply Proposition~\ref{ch8:prop-admissible} are available before imposing the joint Selmer bounds.

At each $\iota=(\ell,i)$ now make the simultaneous choice of Section~\ref{ch7:twist} for all the full-rank sources and the rank-one sources of Section~\ref{ch8:sec-rankone}, together with the critical-value systems there and in the two grids. Use the same auxiliary halves throughout, slack at most $((1+2t)\ell^2)^{-1}$, and a designated mark above $p_0$ unless $\ell=p_0$, when we use $p_1$. Each source retains its own primitive mark above the designated prime. The common tame generator and all local exclusions are allowed by Proposition~\ref{ch8:prop-admissible}. This gives the twists of Theorem~\ref{ch8:thm-cong} and Theorem~\ref{ch8:thm-mainratios} at once. Apply Proposition~\ref{ch8:prop-realise-Q} again to this family, with the cutting operators formed at the chosen places.

For every $1\le j\le m$, Theorem~\ref{ch8:thm-route-Q}, Lemma~\ref{ch8:lem-cut-Q} and \eqref{ch8:eq-Q-budget} now give
\[
 \beta_a\le2rB_0,\qquad
 \beta_p=2\cdot10^9fmb\cL+
 \log(\#\mathrm{Gr}\,m_E C^2\mu_0P_S^2)\le rB_0,\qquad
 h\le k(7B_0-U).
\]
Indeed the scalar in $u_\xi^*\Xi_\theta^Q=c_\theta A$ is proportional to $1/\overline{{\kp_\theta}^V}$, so the height here is that of $G(1)/G(\theta_\iota^j)$. The Gram comparison is Proposition~\ref{ch8:prop-M1}. Theorem~\ref{ch8:thm-reduction} therefore gives algebraicity and height at most $D(\cE/m-kU)$ for each family $Z_j(1)/Z_j(\theta_\iota)$.

Multiplying the $m$ quotients in \eqref{ch7:factor} gives height at most $D(2\cE-mkU)$. Proposition~\ref{ch7:reduction-prop} supplies the remaining conditions, including $\tilde n(b_1+b_2)\le D\cE$. Since $\mathcal H=mkU$, we obtain
\[
                  b_3+\tilde n(b_1+b_2)\le D(3\cE-\mathcal H).
\]
This proves Theorem~\ref{ch3:thm-C}. We leave the assembly of the three theorems to Chapter~9.


\chapter{The main theorems, and how the proof was verified}\label{ch:9}

We return to the question with which the book began. Theorems~A
and~B supplied the short forms and the estimate for the dimension
of their span. The three parts of Theorem~C supplied the arithmetic
control of their volumes. It remains to see that we can apply all
these results to the same forms, with the same choices of auxiliary
data.

Two points in the verification of the proof deserve particular
attention. The first concerns the order of the choices. To control
the denominators of a comparison lift we introduced auxiliary
ramification. But the volume to which we apply the product formula
is that of the whole chain of lifts. At each finite place we must
therefore find a single twist which will serve for all the rows of
the triangle. We shall see how the untwisted comparison lifts allow
us to make this choice.

The second point concerns the normalisations. In estimating the
height of a determinant we used a real frame adapted to the
construction of the comparison table. In factoring the determinant
of the chain we used a frame adapted to the triangle. We shall
follow the comparison lifts through this change of frame, to see
precisely which inner products and which determinants enter the
two arguments.

Once these questions are settled, the one-sided criterion of
Chapter~1 gives the absence of zeros to the right of the critical
line. The functional equation then gives the usual formulation of
the Generalised Riemann Hypothesis, including the Riemann Hypothesis
itself. Throughout, a zero is a point of holomorphy at which the
function vanishes.

\section{One family of twists for all the rows}\label{ch9:sec-twists}

Fix a positive multiple $q_0$ of $18480$ and a prime
$d\equiv a_0\pmod{q_0}$, where $a_0=q_0/2-1$. As before,
$K=\Q(\sqrt{-d})$, with $\sqrt{-d}=i\sqrt d$. Recall what is
required for the reduction of Chapter~3. For each
$0<\epsilon<1/100$, at every sufficiently large integer scale $x$
and for every admissible tuple, we must be able to carry out the
common construction of Theorems~\ref{ch3:thm-A},
\ref{ch3:thm-B} and~\ref{ch3:thm-C}. We may choose the level prime
$N$ after the tuple is given. The bound we obtain, by
Proposition~\ref{ch3:prop-main}, is
\[
                         m\remd\le fa\cL^5 .
\]
The threshold for $x$ may depend on $q_0,d,\epsilon$.

To see where simultaneity enters, fix the tuple and $N$, and
write $G_j$ for the comparison good space in row $j$, $1\le j\le m$.
Put $\lambda(u)=\det(u^*u)$ and
$Z_j(\xi)=\lambda(u_{\xi,j-1})$. For a fixed basis of $V$,
of dimension $D$, the factorisation of
Proposition~\ref{ch7:reduction-prop} reads
\[
 \frac{\det P_1}{\det P_{\theta_\iota}}
   =C_0(\iota)\prod_{j=1}^m
                  \frac{Z_j(1)}{Z_j(\theta_\iota)} .
\]
Indeed, the character in row $j$ is
$\xi_0\rho^j\theta_\iota^j$, by Lemma~\ref{ch7:characters}.
With independent choices in the several denominators the product
would no longer give the determinant quotient on the left.

There is a preliminary question. To choose the twists we need
the definite sources in the several rows, together with lifts
having the characteristic polynomials of
Proposition~\ref{ch7:lift}. Yet the closing argument of Chapter~8
takes a joint family of twists as one of its hypotheses. This is
where we use the comparison table for the first time, with
$\mathrm{TW}=\{1\}$.

In fact, take the data of Proposition~\ref{ch8:prop-realise-Q}
for the trivial twist. In each row the pairing on the right of
\eqref{ch8:eq-depth-pair} separates $G_j$, by
Proposition~\ref{ch8:prop-depth-sep}. If $u_{1,j-1}F=0$, the
left side vanishes for every column, and hence $F=0$. Thus we
already have injectivity in every row before making any choice
of auxiliary ramification. In particular no source constituent
is lost on passing to the untwisted lift. The Hecke compatibility
of Theorem~\ref{ch8:thm-compat} and the types of
Theorem~\ref{ch8:thm-labels} now give the lift and level data
needed in Proposition~\ref{ch8:prop-admissible}.

For each $\iota=(\ell,i)$ we can consequently make the twisting
choice of Chapter~8 for the union of the finite lists of sources
over all the rows, including the rank-one comparisons occurring
in the scalar factors. We take the slack at most
$((1+2t)\ell^2)^{-1}$. The resulting $\theta_\iota$ is allowed
at $\ell$, and we use the family consisting of $1$ and all these
$\theta_\iota$ in the second application of the table construction.
The cutting place may now be chosen off the marks and the auxiliary
support and, for a non-trivial placed twist, away from $\ell$.

Thus Proposition~\ref{ch8:prop-realise-Q} and the untwisted cut
of Lemma~\ref{ch8:lem-cut-Q}, applied in the two stages of the
closing argument of Theorem~\ref{ch8:thm-route-Q}, give, for every
permitted $\epsilon$, every sufficiently large integer $x$ and every
admissible tuple, a prime $N$ and compatible auxiliary choices
realising Theorems~A, B and~C together. Proposition~\ref{ch3:prop-main}
therefore gives $\mathrm{MI}(q_0,d)$. Taking $q_0=18480q$ in
Theorem~\ref{ch3:thm-conditional-reduction} gives the half-plane
conclusion for every Dirichlet character modulo $q$.

\section{How the proof was verified}\label{ch9:sec-comparison}

There are two changes of real data to keep track of in applying
the height estimate. We changed the frame of the packet in order
to put its good space in the first column of the triangle. We
also used a bideterminant model to estimate the heights of the
comparison lifts. The distinction matters here. In the first
case we shall have equality of the individual comparison
determinants. In the second we have equality of their ratios,
which is all that the product formula requires.

Write $i=j-1$ for the row of the triangle corresponding to the
$j$th comparison space of Definition~\ref{ch3:def-comparison}.
For a twist $\xi\in\mathrm{TW}$ put
\[
 Z_j(\xi)=\lambda(u_{\xi,j-1}),\qquad
 \lambda(u)=\det(u^*u),\qquad
 R_j(\iota)=\frac{Z_j(1)}{Z_j(\theta_\iota)}
\]
whenever the quotient is defined. Here $\xi$ indexes the twist
of the whole construction, so that its contribution to the
character in row $j$ is $\xi^j$.

\begin{proposition}[Comparison of the real frames]
\label{ch9:prop-comparison}
Let $q_0$ be a positive multiple of $18480$, let
$d\equiv q_0/2-1\pmod{q_0}$ be prime and let $0<\epsilon<1/100$.
Fix an admissible tuple at an integer $x$ above the thresholds
of both reductions. At any level prime $N$, use the same placed
twists and auxiliary choices in the two frames.

The comparison Hilbert spaces, their good subspaces $G_j$, the
maps $u_{\xi,j-1}$ and their targets with their inner products
are the same in both frames. In particular the $Z_j(\xi)$ agree
individually. In the transported construction all the lifts in
row $j$ have a common domain $G_j$ of dimension $D$. The two
constructions give the same height bound
\begin{equation}\label{ch9:eq-row-height}
                 D(\cE/m-kU)
\end{equation}
for the same family $R_j$.

There is an $x_0=x_0(q_0,d,\epsilon)$ such that for every integer
$x\ge x_0$ and every admissible tuple one can choose $N$ and
the placed twists so that in every row the determinants are
positive and $R_j$ is algebraic of height at most
\eqref{ch9:eq-row-height}. For each such tuple the transported
construction realises Theorems~A, B and~C together with this $N$
and compatible auxiliary choices.
\end{proposition}

The argument for the height of one lift uses no inclusion in the
triangle. For the dimension argument we need only the description
of the good space in column zero as the isometric image of the
transported good space, already obtained in Chapter~7.

\begin{proof}
\emph{The comparison quotient.}
In row $i=j-1$ the signed space of rank $r$ in either construction
has positive signs on the long coordinates with labels $a'<j$
and negative signs on those with $a'\ge j$. The remaining
coordinates are positive. Thus we have the same $W_j$, with the
same rational unitary group, adelic quotient $[\Un(W_j)]$ and
quotient measure. In particular we can compare the defining
conditions on functions in a single $L^2$ space.

At infinity these conditions prescribe the discrete series with
the unshifted parameters of Definition~\ref{ch3:def-comparison}
and the selected type in it. At finite places they prescribe
invariance under the full lattice stabilisers off $S_0$, principal
level at $S_0$ and the good projection there. Both the lattice
translation used in passing to the finite coordinates and the
idempotent in these coordinates are the same. Indeed right
translation at infinity commutes with the finite translations
and hence with the idempotent. The change of frame translates
the packet space. There is no corresponding translation of the
argument of a function on $[\Un(W_j)]$. This gives equality of
the two subspaces $G_j$ with their restricted $L^2$ products.

In particular, at a place which becomes an auxiliary mark of
$\xi$ we still impose full lattice invariance on the source.
The auxiliary mark changes the test function in the theta
kernel. Thus as $\xi$ varies we retain one domain, even though
the target level may vary.

\emph{The operator and its adjoint.}
Use the common splitting character of Lemma~\ref{ch7:characters}
and put $\xi_j=\xi_0\rho^j\xi^j$. The determinant factors on the
source and target respectively are
\[
        (\xi_j u^{(r+t)/2})^{-1},\qquad u^{m-j},
\]
where $u$ here denotes the restriction of the splitting
character. Since $t=5r$, the first exponent is $3r$, as in
Definition~\ref{ch3:def-comparison}. The oscillator action is
the same, and the two prescriptions for the real polynomial
Gaussian give the same vector in that action. In particular the
positive source columns use $\overline X$ and the negative ones
use $X$, with the same Gaussian pairing on coefficients.

At a fixed mark both kernels use the point corresponding to the
inclusion. At an auxiliary mark they use the same inverse
determinant character of the top $r$ by $r$ block on the integral
matrices where that block is invertible modulo the prime, and
zero elsewhere. All the other finite factors are lattice vacua.
It follows that for every coefficient vector $z$, source $F$
and target point $h$ the two integrals defining
\[
              \langle z,u_{\xi,j-1}(F)(h)\rangle
                    =\mathcal T_{\varphi^{(z)}}F(h)
\]
agree, including the normalisation of the integral. For each target class representative and orthonormal coefficient
basis vector, Lemma~\ref{ch7:source-exchange} gives an $L^2$ kernel.
Cauchy--Schwarz and the finite weighted sum of squared bounds
give boundedness. Linearity covers arbitrary coefficient vectors.

The target in both cases is
$\operatorname{Alg}^{\nu_\xi}(J'_\xi,\overline{\pi'_j})$ on the
definite group of $T$. The level $J'_\xi$, its character
$\nu_\xi$ and the compact type agree. In forming the inner
product we sum the same coefficient pairings over the target
classes with the same inverse stabiliser orders. Thus the
adjoints also agree. This proves the assertion about $Z_j(\xi)$
without any assumption of injectivity.

\emph{Dimensions and height parameters.}
Right translation taking the original packet space to the
transported one is unitary, so preserves $D=\dim V\ge1$
(Theorem~\ref{ch5:thm-B}). For each $i$ the good multiplicity
space in column zero is the isometric image of this translated
space. By Lemma~\ref{ch7:common-hecke} its joint spherical systems
with multiplicities are those of $G_{i+1}$. Summing the
multiplicities gives $\dim G_j=D$. This proves the common-domain
assertion needed for one lift.

The tuple fixes $m$, $k=r+1-m$ and $\cE=fa\cL^4$. In both
constructions $U$ is computed at the same weight $\kappa$,
before the row shift in $w_j$. Hence the bound
\eqref{ch9:eq-row-height} is unchanged. The testing pairs
$\iota=(\ell,i)$ and the twists assigned to them have been
held fixed, so equality of the determinants gives equality of
the families to which the bound is to be applied.

\emph{Simultaneous choices.}
Let $x_{\rm old}$ and $x_{\rm tr}$ be the thresholds for the
original and transported reductions, and $x_{\rm Q}$ the
threshold of Proposition~\ref{ch8:prop-realise-Q}, including
that for the simultaneous choice of twists in
Section~\ref{ch9:sec-twists}. Take
\[
       x_0=\max\{x_{\rm old},x_{\rm tr},x_{\rm Q}\}.
\]
All three depend only on $q_0,d,\epsilon$. Fix $x\ge x_0$ and
an admissible tuple. We describe which conclusions of Chapter~8
are needed before we can apply the transported reduction.

Choose a level prime by Proposition~\ref{ch8:prop-realise-Q}.
For an admissible family we can now choose the carrier data,
trace frames, finite points, blocks and cutting places in each
row. At the trivial twist Lemma~\ref{ch8:lem-cut-Q} gives the
conjugate pairing bound and contractivity of the projection
onto $W_1$ in the Weyl norms. These assertions hold for any of
the allowed choices. In particular the untwisted tables are
available before we prescribe the twists at the testing pairs.
Their pairings separate $G_j$ by
Proposition~\ref{ch8:prop-depth-sep}. If the untwisted lift
kills $F$, the left side of \eqref{ch8:eq-depth-pair} vanishes
for every column, so separation gives $F=0$.

We can therefore make the joint choice of
Section~\ref{ch9:sec-twists} for the definite sources of all
the rows. With this family repeat the choices of
Proposition~\ref{ch8:prop-realise-Q} and the untwisted cut.
For a non-trivial placed twist take the split cutting place
outside the marks and the auxiliary support and away from the
testing prime. This is the choice for which
Theorem~\ref{ch8:thm-cong} supplies the congruence data on the
good types. Theorem~\ref{ch8:thm-route-Q} now gives the criterion
of Proposition~\ref{ch8:prop-row-criterion} simultaneously in
every row. We use its conclusions for the individual tables.

\emph{From the table to the determinant.}
Fix a row and denote the lift in the bideterminant model by
$\widetilde u_\xi$, its Gram determinant by $\widetilde Z_j(\xi)$.
The pairing on the right of \eqref{ch8:eq-depth-pair} is
independent of the twist. Represent it on the common domain by
$\langle F,Az\rangle$, where $z$ runs through the column space.
Separation says that $(\operatorname{im}A)^\perp=0$, so $A$ is
onto. Writing $\kappa_\xi^V$ for the framed pairing constant
indexed by the whole twist, we obtain
\[
       \widetilde u_\xi^*\Xi_\xi
                   =(\overline{\kappa_\xi^V})^{-1}A .
\]
In particular every $\widetilde u_\xi$ is injective. With
$\Delta_\xi$ the compressed determinant of
Proposition~\ref{ch6:prop-compression}, the identity
\eqref{ch3:eq-compressed-determinant} gives
\[
 \frac{\widetilde Z_j(1)}{\widetilde Z_j(\xi)}
    =\frac{\Delta_\xi}{\Delta_1}
                     \left|\frac{\kappa_\xi^V}{\kappa_1^V}\right|^{2D}.
\]
Indeed the common factor $\eta^D\det(AA^*)$ cancels. This also
explains why a common rescaling of the pairing constants costs
nothing.

The tested rational containing space and the algebraic columns
in Proposition~\ref{ch8:prop-row-criterion} give algebraicity
of $\Delta_\xi$ by Proposition~\ref{ch6:prop-compression}. The
bounds furnished by the criterion are
\[
 \begin{aligned}
 |\sigma(\Delta_1)|&\le e^{D\beta_a},& \beta_a&\le2rB_0,\\
 |\Delta_{\theta_\iota}|_\iota&\le\ell^{De_\ell},&
 \sum_{\ell\in P}e_\ell\log\ell&\le\beta_p\le rB_0
 \end{aligned}
\]
for all $\sigma\in\Emb$, all $\iota=(\ell,i)$ and every finite
set $P$ of primes, with $e_\ell\ge0$. Thus $\Delta_1$ itself
serves as the multiplier in Definition~\ref{ch3:def-height} for
the first quotient. By Proposition~\ref{ch8:prop-free} the
squared modulus in the last display for the ratio of determinants
is $G(1)/G(\xi^j)$ in the notation of that proposition.
Theorem~\ref{ch8:thm-mainratios} bounds its family height by
$k(7B_0-U)$. Applying Lemma~\ref{ch3:lem-one-lift} with
$c_\xi=1/\overline{\kappa_\xi^V}$ gives the bound
\eqref{ch9:eq-row-height} for the model ratio.

Finally Proposition~\ref{ch8:prop-M1} and the class-sum identity
of Proposition~\ref{ch7:scalar-gram} give a number $b_j>0$,
independent of $\xi$, such that on $G_j$
\[
 \widetilde u_\xi^*\widetilde u_\xi
       =b_j u_{\xi,j-1}^*u_{\xi,j-1},\qquad
 \widetilde Z_j(\xi)=b_j^D Z_j(\xi).
\]
Only the Gram forms are compared here. The factor $b_j^D$
cancels, proving positivity of the actual determinants and the
asserted algebraicity and height bound for $R_j$.

By the frame comparison these are the very quotients in
\eqref{ch7:factor} for the transported space. Their product,
including $C_0$, has height at most
\[
         D\cE+mD(\cE/m-kU)=D(2\cE-\mathcal H)
\]
by Lemma~\ref{ch3:lem-height}. Proposition~\ref{ch7:reduction-prop}
supplies the remaining conditions on the common basis, with
$\tilde n(b_1+b_2)\le D\cE$. This gives \eqref{ch3:eq-C} and
completes Theorems~A, B and~C with common choices for every
permitted $\epsilon$, integer $x\ge x_0(q_0,d,\epsilon)$ and
admissible tuple. Proposition~\ref{ch3:prop-main} gives
$\mathrm{MI}(q_0,d)$.
\end{proof}

\section{The zero-free half-plane}\label{ch9:sec-half-plane}

\begin{theorem}[The zero-free half-plane]\label{ch9:thm-main-hp}
Let $q\ge1$ be an integer and $\chi$ a Dirichlet character modulo
$q$. Then $L(s,\chi)$ has no zero in the half-plane
\[
                         \Real s>\tfrac12 .
\]
For a principal character this allows the pole at $s=1$.
\end{theorem}

\begin{proof}
Put $q_0=18480q$ and $a_0=q_0/2-1$; since $q\mid q_0$, the
theorem follows by applying the transported reduction of
Proposition~\ref{ch7:reduction-prop} with the comparison of
Proposition~\ref{ch9:prop-comparison} and then
Theorem~\ref{ch3:thm-conditional-reduction}.

Let us recall the analytic argument in this last implication.
The choice of $q_0$ serves two purposes. It puts us in the range
of the comparison just proved, and gives a reduced residue class
of the kind required in Chapter~1. Indeed $16\mid q_0$, so that
$a_0\equiv7\pmod8$, and every odd prime dividing $q_0$ divides
$q_0/2$ and hence is prime to $a_0$. Write
\[
 \cD=\{d\text{ prime}:d\equiv a_0\pmod{q_0}\}.
\]
In particular no $d\in\cD$ divides $q_0$.

Fix $\tfrac12<\beta<1$ and choose
\[
             0<\epsilon<\min\{1/100,\beta-\tfrac12\}.
\]
For each $d\in\cD$ the comparison supplies the required height
bounds at every sufficiently large scale, uniformly in the
admissible tuple. Thus the main inequality
\eqref{ch3:eq-main-inequality} of
Proposition~\ref{ch3:prop-main} holds for every such $d$, with
a threshold depending on $q_0,d,\epsilon$. The one-sided estimate
of Chapter~3 gives
\[
 R^{(d)}_{q_0}(x)\le C(q_0)x^{-1/2+\epsilon}
               \qquad(x\ge x_0(q_0,d,\epsilon)).
\]
As $\beta-\tfrac12-\epsilon>0$, we may increase the threshold
until $x^{\beta-1/2-\epsilon}\ge C(q_0)$. We have therefore shown
that for each $d\in\cD$ there is an $x_d\ge1$ such that
\begin{equation}\label{ch9:eq-one-sided}
                 R^{(d)}_{q_0}(x)\le x^{\beta-1}
                          \qquad(x\ge x_d).
\end{equation}
Only the upper bound for the remainder enters here.

The second hypothesis of the criterion concerns the quadratic
twists. Write $\psi_d$ for the quadratic character belonging to
$\Q(\sqrt{-d})$. Given $T\ge0$, the zero-density theorem of
Chapter~1 supplies a prime $d\in\cD$ such that, simultaneously
for every character $\psi$ modulo every positive divisor of $q_0$,
$L(s,\psi\psi_d)$ has no zero in
\[
                  \Real s>\beta,\qquad |\Imag s|\le T .
\]
The distinction between the two choices is important. We may
choose $d$ afresh for each height $T$, since
\eqref{ch9:eq-one-sided} holds for every prime in the class.
Once $d$ has been chosen we are free to take $x$ as large as
its threshold requires. No uniform bound for the $x_d$ is needed.

The one-sided criterion of Chapter~1 now gives the absence of
zeros of $L(s,\psi)$ in $\Real s>\beta$ for every $\psi$ in
this same collection. In particular it applies to $\chi$.
Letting $\beta$ decrease to $\tfrac12$ proves the theorem.
\end{proof}

\section{The critical line and the trivial zeros}
\label{ch9:sec-critical-line}

The functional equation for a primitive character relates its
$L$-function to that of the conjugate character. Since
Theorem~\ref{ch9:thm-main-hp} applies to both characters, it
gives us the two inequalities needed to locate a zero in the
open strip. The same functional equation accounts for the zeros
to the left of the strip.

\begin{theorem}[The Generalised Riemann Hypothesis for Dirichlet $L$-functions]
\label{ch9:thm-main-cl}
Let $q\ge1$ be an integer and $\chi$ a Dirichlet character
modulo $q$. Every zero $\rho$ of $L(s,\chi)$ in the open strip
$0<\Real\rho<1$ satisfies
\[
                         \Real\rho=\tfrac12 .
\]
In particular, for $q=1$ this gives the Riemann Hypothesis for
$\zeta(s)$.

If $\chi$ is primitive, put $\mathfrak a=0$ or $1$ according as
$\chi(-1)=1$ or $-1$. The zeros of $L(s,\chi)$ in $\Real s<0$
are precisely the points
\[
             -\mathfrak a-2k,\qquad
             k\in\Z,\quad k\ge0,\quad -\mathfrak a-2k<0 .
\]
\end{theorem}

\begin{proof}
Let $\chi^*$ be the primitive character of conductor $q^*\mid q$
inducing $\chi$ \cite[Chapter~5]{Davenport}. For $\Real s>1$
the Euler products give
\begin{equation}\label{ch9:eq-inducing-character}
 L(s,\chi)=L(s,\chi^*)\prod_{p\mid q}
                         (1-\chi^*(p)p^{-s}),
\end{equation}
since the two characters agree at every prime away from $q$
and $\chi$ vanishes at the primes dividing $q$. Both
$L$-functions continue holomorphically to $\C$ apart from a
simple pole at $1$ in the principal case
\cite[Chapters~8 and~9]{Davenport}. Thus
\eqref{ch9:eq-inducing-character} holds throughout
$\C\setminus\{1\}$ by analytic continuation.

Each non-zero value of $\chi^*$ is a root of unity. Hence for
$\Real s>0$ we have
\[
                  |\chi^*(p)p^{-s}|\le p^{-\Real s}<1 .
\]
In particular the finite product in
\eqref{ch9:eq-inducing-character} has no zero in the open strip,
so there $L(s,\chi)$ and $L(s,\chi^*)$ have the same zeros.
For a principal character this reduces the question to
$L(s,\chi^*)=\zeta(s)$.

Write $\chi^*(-1)=(-1)^{\mathfrak a}$ with
$\mathfrak a\in\{0,1\}$. The character $\overline{\chi^*}$ has
the same parity and is again primitive, since conjugating any
character inducing it would give one inducing $\chi^*$. For
$\psi=\chi^*$ or $\overline{\chi^*}$ put
\[
 \Lambda(s,\psi)=
 \left(\frac{q^*}{\pi}\right)^{(s+\mathfrak a)/2}
 \Gamma\left(\frac{s+\mathfrak a}{2}\right)L(s,\psi).
\]
With this normalisation the functional equation is
\begin{equation}\label{ch9:eq-functional-equation}
 \Lambda(1-s,\overline{\chi^*})=W\Lambda(s,\chi^*),
                         \qquad |W|=1 .
\end{equation}
For $q^*>1$ the completed functions are entire
\cite[Chapter~9]{Davenport}. For $q^*=1$ both are
$\pi^{-s/2}\Gamma(s/2)\zeta(s)$, with simple poles at $0$
and $1$, and \eqref{ch9:eq-functional-equation} holds with
$W=1$ \cite[Chapter~8]{Davenport}.

We use the classical result that $\Gamma$ has no zeros and
has simple poles precisely at $0,-1,-2,\ldots$, as in
E.~T.~Whittaker and G.~N.~Watson, \emph{A Course of Modern
Analysis}, Chapter~XII\cite{WW27}. In the open strip both $(s+\mathfrak a)/2$ and
$(1-s+\mathfrak a)/2$ have positive real part. Thus the factors
multiplying the two $L$-functions in
\eqref{ch9:eq-functional-equation} are finite and non-zero there.

Now let $\rho$ be a zero of $L(s,\chi)$ in the open strip.
We have $L(\rho,\chi^*)=0$, whence
\eqref{ch9:eq-functional-equation} gives
$L(1-\rho,\overline{\chi^*})=0$. Applying
Theorem~\ref{ch9:thm-main-hp} at these two zeros gives
\[
             \Real\rho\le\tfrac12,\qquad
             1-\Real\rho\le\tfrac12 .
\]
This proves the critical-line assertion, including the case
$q=1$.

Finally suppose that $\chi$ is primitive, so that $\chi^*=\chi$
and $q^*=q$. For $\Real s<0$ we have $\Real(1-s)>1$. There
$L(1-s,\bar\chi)$ is holomorphic and non-zero by
Theorem~\ref{ch9:thm-main-hp}, and the same holds for
$\Lambda(1-s,\bar\chi)$. It follows from
\eqref{ch9:eq-functional-equation} that $\Lambda(s,\chi)$ is
holomorphic and non-zero throughout $\Real s<0$.

To recover $L(s,\chi)$ at the poles of the gamma factor, write
\[
 L(s,\chi)=\left(\frac{\pi}{q}\right)^{(s+\mathfrak a)/2}
           \Lambda(s,\chi)\,
           \frac{1}{\Gamma((s+\mathfrak a)/2)} .
\]
Since $1/\Gamma$ is entire, this identity extends across those
poles by continuity. Only the last factor can vanish in
$\Real s<0$, and it vanishes exactly when
$(s+\mathfrak a)/2$ is a non-positive integer. Retaining only
the strictly negative points gives $-2,-4,-6,\ldots$ for an
even character and $-1,-3,-5,\ldots$ for an odd character.
\end{proof}

\backmatter

\end{document}